\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareFontFamily{U}{euf}{}
\DeclareFontShape{U}{euf}{m}{n}{<-> eufm10}{}
\DeclareFontShape{U}{euf}{b}{n}{<-> eufb10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Mahler towers}}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\theoremstyle{definition}
\newtheorem{example}[lemma]{Example}
\newtheorem{problem}[lemma]{Problem}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\DD}{\mathbb D}
\newcommand{\PP}{\mathbb P}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\Cq}{\mathbb C_q}
\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\capa}{cap}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Spec}{Spec}
\newcommand{\dlog}{\delta}            
\newcommand{\rhof}{\rho_f}            
\newcommand{\rhol}{\rho_\lambda}      
\newcommand{\rhog}{\rho_g}            
\newcommand{\lamp}{\lambda_p}         
\newcommand{\upsp}{\upsilon_p}
\providecommand{\troot}{t_{\mathrm{root}}}      
\providecommand{\tfwd}{t_{\mathrm{fwd}}}        
\providecommand{\upspone}{\upsilon_{p,1}}       
\providecommand{\Gbar}{\overline{\Gamma}}       
\providecommand{\cJ}{\mathcal J}                
\providecommand{\cZ}{\mathcal Z}                
\providecommand{\fU}{\mathfrak U}               
\providecommand{\Ozero}{\mathcal O_0}           
\providecommand{\nrm}[1]{\lVert #1\rVert}
\providecommand{\Shell}{\mathrm{Sh}}
\providecommand{\clm}{\operatorname{cl}}
\providecommand{\ev}{\operatorname{ev}}
\providecommand{\Mer}{\operatorname{Mer}}
\providecommand{\Leb}{\operatorname{Leb}}
\providecommand{\supp}{\operatorname{supp}}
\providecommand{\Frac}{\operatorname{Frac}}
\providecommand{\lc}{\operatorname{lc}}
\providecommand{\trdegw}{\operatorname{trdeg}}
\providecommand{\Lw}{\mathbb{L}}
\providecommand{\Aw}{\mathfrak{A}}
\providecommand{\Pw}{\mathcal{P}}
\providecommand{\Jw}{\mathcal{J}}
\providecommand{\Zw}{\mathcal{Z}}
\providecommand{\Vw}{\mathcal{V}}
\providecommand{\Mw}{\mathfrak{M}}
\providecommand{\Kw}{\mathfrak{K}}

\providecommand{\tw}{\mathfrak{t}}
\providecommand{\Gbar}{\overline{\Gamma}}
\providecommand{\onev}{\mathbf{1}}
\providecommand{\zK}{\mathbb K}                 
\providecommand{\zk}{\mathsf k}                 
\providecommand{\zclos}{\operatorname{clos}}    
\providecommand{\zFib}{\operatorname{Fib}}      
\providecommand{\zNorm}{\operatorname{Norm}}
\providecommand{\zJ}{\mathcal J}                
\providecommand{\zJW}{\mathcal J_W}             
\providecommand{\zZ}{\mathcal Z}                
\providecommand{\zGbar}{\overline{\Gamma}}      
\providecommand{\zA}{\mathsf A}
\providecommand{\zB}{\mathsf B}
\providecommand{\zKK}{\mathsf K}
\providecommand{\zL}{\mathcal L}               
\providecommand{\zW}{\mathcal W}
\providecommand{\zF}{\mathbb F}

\providecommand{\zr}{\mathfrak r}               
\providecommand{\zBan}{\mathfrak B}             
\providecommand{\zT}{\mathsf T}                 
\providecommand{\zR}{\mathsf R}                 
\providecommand{\zU}{\mathfrak U}               
\providecommand{\za}{\mathfrak a}               
\providecommand{\zp}{\mathfrak p}               
\providecommand{\zm}{\mathsf m}                 
\providecommand{\zDisc}{\mathsf D}              
\providecommand{\zTr}{\operatorname{Tr}}
\providecommand{\zadj}{\operatorname{adj}}
\providecommand{\zdisc}{\operatorname{disc}}
\providecommand{\zdist}{\operatorname{dist}}
\providecommand{\zspan}{\operatorname{span}}
\providecommand{\zarea}{\operatorname{area}}
\providecommand{\zM}{\mathcal M}                
\providecommand{\zN}{\mathcal N}                
\providecommand{\zLL}{\mathcal L}               
\ifcsname thmwfoura\endcsname\else
\theoremstyle{plain}
\newtheorem{thmwfoura}[lemma]{Theorem}
\theoremstyle{definition}
\fi
\providecommand{\Crit}{\operatorname{Crit}}
\providecommand{\CV}{\mathrm{CV}}
\providecommand{\lc}{\operatorname{lc}}
\providecommand{\PGL}{\operatorname{PGL}}
\providecommand{\Norm}{\operatorname{Norm}}
\providecommand{\End}{\operatorname{End}}
\providecommand{\Aut}{\operatorname{Aut}}
\providecommand{\Puis}{\mathfrak{P}}            
\providecommand{\Zalg}{\mathcal{Z}}             
\providecommand{\Jet}{\mathcal{J}}              
\providecommand{\PGL}{\operatorname{PGL}}
\providecommand{\TTw}{\mathfrak T}                 
\providecommand{\rmax}{r_{\max}}
\providecommand{\Zalgv}{Z_{\mathrm{alg}}}
\providecommand{\EI}{E_{\mathrm{I}}}
\providecommand{\EII}{E_{\mathrm{II}}}
\providecommand{\Mwv}{\mathbf M}
\providecommand{\Sw}{\mathsf S}
\providecommand{\Tbw}{\textup{(T1b)}}
\providecommand{\wGbar}{\overline{\Gamma}}
\providecommand{\wcJ}{\mathcal J}
\providecommand{\wcZ}{\mathcal Z}
\providecommand{\wcP}{\mathcal P}
\providecommand{\wcA}{\mathcal A}
\providecommand{\wcT}{\mathcal T}
\providecommand{\wcB}{\mathfrak B}
\providecommand{\wLL}{\mathbb L}
\providecommand{\wfA}{\mathfrak A}
\providecommand{\wKq}{\mathfrak K_q}
\providecommand{\wOq}{\mathcal O}
\providecommand{\wph}{\varphi}
\providecommand{\wOk}{\mathcal O_K}
\providecommand{\wOzero}{\mathcal O_0}

\title[Values of nonlinear Mahler functions]{On the algebraic independence of values of functions satisfying nonlinear Mahler equations}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 23, 2026}

\begin{document}

\begin{abstract}
Let $p$ be a rational map with coefficients in a number field and a superattracting fixed point at $0$, of local degree $k$ and degree $d$. Let $f_1,\dots,f_n$ be power series that are algebraically independent over $\mathbb C(z)$ and linked by an algebraic correspondence between $f(z)$ and $f(p(z))$. We prove an explicit inequality between the root degree of the correspondence, a size factor, the numbers $k$ and $d$, and the exponent of a Siegel lemma, which implies that the values $f_1(\alpha),\dots,f_n(\alpha)$ at an algebraic point $\alpha$ of the basin with nondegenerate orbit have transcendence degree at least $r$. The same inequality holds at every finite place. For a single function with $G(z)=\varphi(z,G(z^d))$, where $\varphi$ is a polynomial of degree $t$ in the second variable, it gives the transcendence of $G(\alpha)$ for $d>t^{\sqrt2}$. For $G(z)=z+G(z^d)^t$ the published condition is $d>t^2$. For triangular towers over $z^d$ whose fibers have degrees multiplying to $t$, the condition is $(n+1)\rho^2-(n-r)\rho-(n+1-r)<0$ with $\rho=\log_dt$. The proof rests on an interface theorem proved by a Jensen formula on analytic cycles, a zero estimate deduced from algebraic independence alone, and a Siegel exponent computed from conformal and arithmetic radii. A criterion for the algebraic independence of solutions of nonlinear Mahler equations supplies the hypothesis of independence for jets, H\'enon-type towers and M\"obius fibers. Above the threshold, for $G(z)=z+G(z^d)^t$, the integers $b$ at which $G(1/b)$ has an algebraic approximation of bounded degree and small height are sparse: the sum of $\log b$ over them is at most $KT^{\eta}$ with $\eta<1$. This gives a transcendence measure uniform in $b$ for $d>t^{\sqrt2}$, and a lower bound for the height of algebraic values above it. Over $z^d$ the constant of the zero estimate is made explicit. For $G$ the constant $dt$ is the least one valid for every degree, and it is attained in degree $1$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The results}

Mahler's method proves the transcendence and the algebraic independence of values of functions that satisfy functional equations relating $f(z)$ and $f(z^d)$. The basic example is $U(z)=\sum_{i\ge0}z^{d^i}$. It satisfies $U(z)=z+U(z^d)$, and Mahler proved in 1929 that $U(\alpha)$ is transcendental for every algebraic $\alpha$ with $0<|\alpha|<1$. In the classical theory the equation expresses $f(z^d)$ as a rational function of $z$ and $f(z)$. Then the values along the orbit $\alpha,\alpha^d,\alpha^{d^2},\dots$ are rational functions of the value at $\alpha$, and their heights grow in a controlled way.

This paper treats equations in the other direction. The value $f(z)$ is a polynomial in $f(z^d)$, but $f(z^d)$ is determined by $f(z)$ only up to a choice among several roots. Such equations form a special case of Mahler's third problem of 1969 \cite{Mahler69}. Our first result is the following.

\begin{theorem}\label{intro:thm:scalar}
Let $K_0$ be a number field, $d\ge2$ and $t\ge2$ integers, and $\varphi\in K_0[z][Y]$ a polynomial of degree $t$ in $Y$, with leading coefficient $\varphi_t(z)$. Let $G\in K_0[[z]]$ be a power series with positive radius of convergence, transcendental over $\C(z)$, with
\[
G(z)=\varphi\bigl(z,G(z^d)\bigr).
\]
Then $G$ extends to a holomorphic function on the unit disc. Let $\alpha$ be algebraic with $0<|\alpha|<1$, and assume that
\[
\varphi_t(\alpha^{d^l})\neq0\quad\text{and}\quad\frac{\partial\varphi}{\partial Y}\bigl(\alpha^{d^l},G(\alpha^{d^{l+1}})\bigr)\neq0\qquad\text{for all } l\ge0.
\]
If $d>t^{\sqrt2}$, then $G(\alpha)$ is transcendental.
\end{theorem}

For $G(z)=z+G(z^d)^t$ the conditions on $\alpha$ say that $G(\alpha^{d^l})\neq0$ for $l\ge1$. When $d>t^{\sqrt2}$ they hold at every algebraic $\alpha$, because $G$ is transcendental over $\C(z)$ (Proposition~\ref{p7:prop:5.5}) and, for $d>t^{\sqrt2}$, $G$ has no algebraic zero in the punctured disc (Theorem~\ref{p9:thm:A4}). So for $d>t^{\sqrt2}$ the number $G(\alpha)$ is transcendental at every algebraic $\alpha$ with $0<|\alpha|<1$. For $t=2,3,4,5,6$ the least admissible $d$ is $3,5,8,10,13$. The published condition $d>t^2$, discussed below, gives $5,10,17,26,37$.

Theorem~\ref{intro:thm:scalar} is the case $n=1$, $r=1$ of the general theorem below. For $\varphi=a+bY^t$ with $a,b\in\Ozero[z]$ it coincides with the case $n=1$ of the following statement on towers. Let $\Phi$ be the quadratic polynomial
\[
\Phi(n,r,\rho):=(n+1)\rho^2-(n-r)\rho-(n+1-r).
\]

\begin{theorem}\label{intro:thm:towers}
Let $K_0$ be a number field with ring of integers $\Ozero$, and $d\ge2$. Let $f_1,\dots,f_n\in K_0[[z]]$ have positive radius of convergence and satisfy
\[
f_i(z)=a_i\bigl(z;f_{<i}(z^d)\bigr)+b_i\bigl(z;f_{<i}(z^d)\bigr)\,f_i(z^d)^{e_i}\qquad(1\le i\le n),
\]
with $a_i,b_i\in\Ozero[z][Y_1,\dots,Y_{i-1}]$, $b_i\neq0$ and $e_i\ge1$. Put $t:=e_1\cdots e_n$ and $\rho:=\log_dt$, and assume $t\ge2$ and that every right-hand side has total degree at most $t$ in $Y_1,\dots,Y_n$. Assume that $z,f_1,\dots,f_n$ are algebraically independent over $\C$. Let $\alpha$ be algebraic with $0<|\alpha|<1$, and assume that $b_i(\alpha^{d^l};f_{<i}(\alpha^{d^{l+1}}))\neq0$ for all $l\ge0$ and all $i$, and $f_i(\alpha^{d^{l+1}})\neq0$ for all $l\ge0$ whenever $e_i\ge2$. Let $1\le r\le n$. If $\Phi(n,r,\rho)<0$, then
\[
\trdeg_\Q\Q\bigl(f_1(\alpha),\dots,f_n(\alpha)\bigr)\ge r.
\]
The $n$ values are algebraically independent if $d>t^{\sqrt{n+1}}$.
\end{theorem}

The largest admissible $r$ is about $n(1-\rho^2/(1+\rho))$ (Corollary~\ref{p6:cor:6.4}). Two examples show the shape of the result. Let $W(z)=U(z)+W(z^d)^t$. Then $U(\alpha)$ and $W(\alpha)$ are algebraically independent for $d>t^{\sqrt3}$, at every algebraic $\alpha$ in the punctured disc (Corollary~\ref{p9:thm:C1}). For $t=2$ this means $d\ge4$. Let $G(z)=z+G(z^2)^2$ and $\delta=z\,d/dz$. Then for every $k\ge3$ and every algebraic $\alpha$ with $0<|\alpha|<1$ and $G(\alpha^{2^l})\neq0$ for $l\ge1$, for instance every real $\alpha$,
\[
\trdeg_\Q\Q\bigl(G(\alpha),\delta G(\alpha),\dots,\delta^{k-1}G(\alpha)\bigr)\ge\bigl\lfloor(k-1)/2\bigr\rfloor
\]
(Theorem~\ref{p8:thm:8.1} and Table~\ref{p8:tab:8.1}). Here $d=t$, far below the range $d>t^2$ of the theorems of Nishioka and Becker for a single function. Further families, among them the parameter derivatives of $W$ and the mixed jets, are treated in Section~\ref{p8:sec:8}.

\emph{Above the threshold.} For $G(z)=z+G(z^d)^t$ and $2\rho^2>1$ the transcendence of a single value $G(1/b)$ is not known. The next theorem shows that the integers $b$ at which $G(1/b)$ has a good algebraic approximation are sparse. For $r\ge1$, $T\ge1$, $C>0$ and $e>0$ let $E_r(T;C,e)$ be the set of integers $b\ge2$ for which some real algebraic number $\xi$ satisfies
\[
[\Q(\xi):\Q]\le r,\qquad h(\xi)\le T\log b,\qquad|\xi-G(1/b)|\le b^{-CT^e}.
\]

\begin{theorem}\label{intro:thm:heights}
Let $d,t\ge2$, let $G\in\Z[[z]]$ be the solution of $G(z)=z+G(z^d)^t$ with $G(0)=0$, and put
\[
\rho=\log_dt,\qquad a=\frac{1+2\rho}{1+\rho},\qquad\eta_1=\frac{2\rho^2-1}{(1+\rho)^2}.
\]
For every $r\ge1$ there are constants $C_r$ and $K_r$, depending on $d$, $t$ and $r$, such that for every $T\ge1$ the following holds.
\begin{enumerate}
\item[(a)] If $\rho\le(1+\sqrt5)/2$, then $\sum_{b\in E_r(T;C_r,a)}\log b\le K_rT^{\eta_1}$.
\item[(b)] For every $\rho$, $\sum_{b\in E_r(T;C_r,1)}\log b\le K_rT^{\rho/(1+\rho)}$.
\end{enumerate}
Consequently $\sum_{b\in E_r(T;C_r,a)}\log b\le K_rT^{\eta(d,t)}$, where $\eta(d,t)=\eta_1$ if $\rho\le(1+\sqrt5)/2$ and $\eta(d,t)=\rho/(1+\rho)$ otherwise. One may take $C_r=C\,r^{2+\rho}$ and $K_r=K\,r^{1+\rho}$, with $C$ and $K$ depending only on $d$ and $t$.
\end{theorem}

The exponent $a$ is the Siegel exponent $a(\rhog)$ behind Theorem~\ref{intro:thm:scalar}, for $n=1$ and $\rhog=\rho$. The exponent $\eta_1$ is negative exactly when $2\rho^2<1$. There Theorem~\ref{intro:thm:heights} gives a transcendence measure for $G(1/b)$ that is uniform in $b$ (Corollary~\ref{h:cor:values}(a)). For $2\rho^2>1$ it gives $h(G(1/b))\ge c_r(\log b)^{1+1/\eta(d,t)}$ whenever $G(1/b)$ is algebraic of degree at most $r$. It also shows that the product of the integers $b\ge2$ for which $G(1/b)$ is rational with denominator at most $b^T$ is at most $\exp(KT^{\eta(d,t)})$ (Corollary~\ref{h:cor:values}(b), (c)). For $(d,t)=(2,2)$ the exponent is $1/4$, and for $(7,4)$ it is $0.0051$ (Table~\ref{h:tab:eta}). The theorem decides no single base above the threshold.

Theorems~\ref{intro:thm:scalar} and~\ref{intro:thm:towers} are special cases of a general theorem (Theorem~\ref{intro:thm:general}). It concerns a correspondence over a rational map $p$ with a superattracting fixed point, with coefficients in a number field, and it holds at every place (Theorem~\ref{intro:thm:places}). We describe it after the review of the literature.

\subsection{Earlier work}

\emph{The classical theory.} Mahler's papers of 1929 and 1930 prove the transcendence and the algebraic independence of values of functions of several variables with $f(\Omega z)=R(z,f(z))$, for $R$ rational. He gave an account of them in 1969 \cite{Mahler69}. For an equation $f(z^d)=A(z,f(z))/B(z,f(z))$ of degree $m<d$ in $f(z)$, his theorem gives the transcendence of $f(\alpha)$ when $f$ is not algebraic and the orbit of $\alpha$ avoids the zeros of the resultant of $A$ and $B$ \cite[Theorem~1]{Mahler69}. Kubota \cite{Kubota77} developed the theory of systems, linear and nonlinear, in several variables. For nonlinear forward transformations by forms of degree less than the spectral radius of the matrix he proved the transcendence of one value. For linear systems over $z^d$ no condition on $d$ is needed \cite{Kubota77,Nish94,AF}, and the relations among the values come from relations among the functions \cite{Philippon15,AF18}. The surveys \cite{Adamczewski19,Nesterenko19} describe the theory.

\emph{Mahler's third problem.} In 1969 Mahler posed three problems \cite{Mahler69}. The third asks for the transcendence of $F(z_0)$ at suitably restricted algebraic points, for a transcendental power series $F$ with algebraic coefficients that satisfies an algebraic equation $P(F(\Omega z),F(z),z)=0$. Mahler wrote that ``new ideas will be necessary'' for it. His example is $F(z)=j(\log z/2\pi i)-1/z$, built from the modular invariant. The problem is open in general.

\emph{Equations solved for $f(z)$.} For one variable and a polynomial transformation $T$ with a zero of order at least $2$ at $0$ in place of $z^d$, Ku. Nishioka proved the transcendence of $f(\alpha)$ for $P(z,f(z),f(Tz))=0$ under a degree condition and a growth condition on the coefficients \cite[conditions (1.3) and (1.4), p.~387]{Nishioka82}. She later deduced the growth condition from the equation \cite{Nishioka83}. Becker \cite{Becker93} treated algebraic transformations $T$. His condition (2) bounds $h(T)\max\{h(T),h_w(P)\}(d(T)d_w(P))^2$ by $(\ord T)^3$. After his examples he asked for a transcendence theorem with a milder form of this restriction \cite[p.~119]{Becker93}. T\"opfer called his own result for linear equations over polynomial transformations a first answer to Becker's question \cite{Topfer95acta}. For the equation $G(z)=z+G(z^d)^t$, Nishioka's condition (1.4) with $L=1$ and Becker's condition (2) both read $d>t^2$. Theorem~\ref{intro:thm:scalar} replaces this by $d>t^{\sqrt2}$. For the transformation $z^d$ and equations solved for $f(z)$, this is a milder condition of the kind Becker asked for. Nishioka's theorem allows a coefficient growth with a parameter $L$ that Theorem~\ref{intro:thm:scalar} does not consider. Our comparison is with her case $L=1$.

\emph{Systems.} Greuel proved a lower bound for the transcendence degree of the values of several functions satisfying implicit equations \cite[Theorem~1]{Greuel}. In his systems the equation of $f_j$ is a polynomial equation in $z$, the unshifted values $f(z)$ and the single shifted function $f_j(z^d)$, with leading coefficient in $\Q[z]$. His condition relates $d$ to the degrees of the equations. In a remark after his theorem he explains that the condition comes from the length of a sequence of auxiliary polynomials that must be built, and that an improvement of the method would give the condition of Nishioka. The pair $U,W$ and the H\'enon-type pair $F,F(z^d)$ with $F(z)=z+F(z^d)^2+F(z^{d^2})$ satisfy systems of this shape (Remark~\ref{p8:rem:henon}). The jets of $G$ do not, because the equation for $\delta G(z^d)$ also contains $G(z^d)$. Nor do fibers whose leading coefficient is a transcendental function, such as the M\"obius fiber $K_c$ over $U$ below.

\emph{Zero estimates.} Nishioka \cite{Nishioka90acta} and T\"opfer \cite{Topfer98} proved zero estimates for forward systems $f_i(Tz)=A_i/A_0$ under a condition of the form $t^m<\ord T$. For one function satisfying $P(z,f(z),f(Tz))=0$, T\"opfer proved a bound $c_1M(N+m)$ for the order of $R(z,f(z))$ when $R$ has degree at most $N$ in $z$ and at most $M$ in $f$, with an effective constant $c_1$, under a condition relating $\ord T$ to the degrees of $P$ \cite{Topfer96}. For $G(z)=z+G(z^d)^t$ this condition reads $d>t$. Zorin \cite{ZorOrd,Zorin12} proved estimates with the optimal exponent $n+1$, unconditionally for linear systems and under a condition on invariant subvarieties for nonlinear ones. Theorem~\ref{p3:thm:3.1} gives the zero estimate with exponent $n+1$ for every correspondence over $p$, with algebraic independence as the only hypothesis. Over $z^d$ we compute the constant (Section~\ref{p3:sec:3.9}). For one function given by a rational transport, the constant is $dt+s+1$, where $s$ bounds the degree in $z$. There is a bidegree form, and no condition relating $d$ and $t$ is needed. For $G$ the least constant valid for every degree is $dt$. It is attained in degree $1$, and the asymptotic constant is not known. For several functions we obtain a constant polynomial in $d$ and $t$ when $(n-2)\log_dt<1$, without the condition on invariant subvarieties.

\emph{Algebraic values at many points.} Bombieri and Pila \cite{BombieriPila} bounded the number of rational points of height at most $H$ on the graph of a transcendental analytic function by $C_\varepsilon H^\varepsilon$, and Pila \cite{Pila09} proved the analogous bound for algebraic points of bounded degree. Applied to $G$ on $[0,1/2]$, these bounds show that at most $C_\varepsilon B^{\varepsilon T}$ integers $b\le B$ give a value $G(1/b)$ of degree at most $r$ and height at most $T\log b$. Polylogarithmic counts were obtained by Masser for the values of the Riemann zeta function \cite{Masser11}, by Boxall and Jones \cite{BoxallJones15}, and by Boxall, Jones and Schmidt for functions on the unit disc \cite{BJS22}. Their method combines a precise zero estimate with one auxiliary polynomial that vanishes at many points, and Section~\ref{sec:heights} follows this strategy. Their hypotheses do not cover $G$. Corollary~\ref{h:cor:values}(c) gives a count with an exponent $\eta(d,t)<1$, and a bound for the product of the bases. Theorem~\ref{intro:thm:heights} applies to approximations and not only to exact values. The bases are charged through the factors $b^{d^n}z-1$ of one polynomial, after a descent along the tower of the functional equation. At a fixed point, Bell, Bugeaud and Coons proved that the value $F(1/b)$ of a Mahler function $F\in\Z[[x]]$ satisfying a linear equation is not a Liouville number \cite{BBC15}. T\"opfer proved simultaneous approximation measures at a fixed point for solutions of $P(z,f(z),f(Tz))=0$, with constants depending on the point \cite{Topfer96}. We know of no earlier bound for the number of bases at which a nonlinear Mahler function takes algebraic values.

\emph{Linear and forward systems.} For linear systems over a polynomial $p$, T\"opfer \cite{Topfer95acta} and Zorin \cite{Zor} proved bounds for the transcendence degree of the values. Zorin's theorem gives at least $n+1-\lfloor\lamp\rfloor$, with $\lamp=\log d/\log k$, and full independence for $\lamp<2$ \cite[Theorem~1, Corollaries~3 and~4]{Zor}. This is stronger than what our theorem gives for linear systems over $p$ (Section~\ref{p8:sec:8.7}). For linear systems over $z^d$ the published theorems need no condition on $d$ at all \cite{Kubota77,Nish94,AF}, while our inequality does. For a single forward equation $f(z^d)=R(z,f(z))$, Nishioka's condition (1.4) with $L=1$ reads $m<d^2$, where $m$ is the largest total degree of the numerator and the denominator of $R$ \cite{Nishioka82}. Our forward inequality (Corollary~\ref{p6:cor:6.5}) is weaker there. Becker's theorem gives the transcendence of the B\"ottcher coordinate at algebraic points of the basin for $d<k^{3/2}$ \cite[p.~112]{Becker93}. The contribution of this paper lies in the root direction and in mixed correspondences. In the forward and linear cases its results serve as consistency checks.

\emph{Independence of functions.} The value theorems need the algebraic independence of the functions. For autonomous equations $f(p(z))=q(f(z))$ the results concern hypertranscendence: Becker and Bergweiler \cite{BB95}, Aschenbrenner and Bergweiler \cite{AschenbrennerBergweiler}, and the survey of Fernandes \cite{Fernandes}. For linear Mahler equations the difference Galois theory of Dreyfus, Hardouin, Roques, Adamczewski and Wibmer decides hypertranscendence and algebraic independence \cite{DHR,ADH,ADHW}. Medvedev, Nguyen and Scanlon proved that a $p$-Mahler and a $q$-Mahler function of nonexceptional polynomial type are algebraically independent when $p$ and $q$ are multiplicatively independent \cite{MNS}. The criterion of Section~\ref{p7:sec:7} treats the complementary case of one base, with nonlinear fibers whose coefficients may contain other Mahler functions such as $U$.

\emph{Finite places.} Flicker proved algebraic independence over completions of number fields, $p$-adic ones included, for the solutions of functional equations of Mahler's linear kind with matrix transformations \cite{Flicker79}. Theorem~\ref{intro:thm:places} gives the general theorem at every finite place, with the same inequality as at the complex place.

\emph{What this paper does not do.} It does not solve Mahler's third problem. It treats equations solved for $f(z)$, that is $P(z,u,w)=u-\varphi(z,w)$ in the case of one function, and correspondences that are algebraic over both sides. A degree condition remains in every statement. Mahler's modular example lies outside its range, because the modular equation has degree larger than the base. To the author's knowledge, no published theorem gives a lower bound for the transcendence degree of values of nonlinear towers in the root direction outside the shape of Greuel's systems, such as the jets of $G$.

\subsection{What is needed beyond the existing method}

In Mahler's method one constructs an auxiliary polynomial $Q(z,Y)$ of degree $\ell$ such that $Q(z,f(z))$ vanishes at $0$ to order about $\ell^{n+1}$. At the point $x_j=p^j(\alpha)$ the value $Q(x_j,f(x_j))$ is then very small, of size $\exp(-c\,\ell^{n+1}k^j)$. A lower bound from arithmetic gives the contradiction.

For an equation solved for $f(z)$ the values $f(x_j)$ at level $j$ are algebraic over the field generated by the values at $\alpha$, of degree up to $t^j$. The heights of the points $x_j$ grow like $d^j$, while the analytic gain grows like $k^j$. For $n=1$ the comparison runs roughly as follows. A Liouville inequality at level $j$ costs the degree $t^j$ once. It gives a contradiction when $\ell$ exceeds $t^j$. The degree $\ell$ is limited by the size of the coefficients of $Q$. If they have logarithmic size $\ell^a$, then $\ell^a$ may grow only up to $k^j$. So the method succeeds when $k^{1/a}>t$. Siegel's lemma in its classical form gives $a=n+1=2$, and over $z^d$ this is the condition $d>t^2$.

So two things are needed. The first is an exponent $a<n+1$ in Siegel's lemma. The second, for $n\ge2$ and transcendence degree $r\ge2$, is an elimination argument in which the degree $t^j$ of the level field is paid only once, whatever the transcendence degree of the values. Two further inputs are needed for the general theorem. One is a zero estimate with the optimal exponent $n+1$ for nonlinear correspondences, with no condition relating the degrees. The other is the algebraic independence of the functions, which the value theorems take as a hypothesis.

\subsection{The new ideas}

\begin{enumerate}
\item \emph{A chain of cuts with a Jensen formula on cycles.} Suppose the values have transcendence degree $s$ and choose a transcendence basis $\theta$. At level $j$ the values become holomorphic functions of $T$ near $\theta$, algebraic over $\Q(T)$ of degree $B$. The level functions $Q^{(\ell)}(x_j,\cdot)$ evaluated on these branches are very small at $\theta$. We cut a polydisc around $\theta$ successively by their zero sets. At each cut a Lelong--Jensen formula on the analytic cycle compares the closeness of the cycle to $\theta$ with its degree and its arithmetic size. After $s$ cuts one reaches finitely many algebraic points, where a Liouville inequality applies. The result is the interface theorem (Theorem~\ref{p2:thm:interface}): $D^{n+1}N\le C(D\varpi)^{s+1}BU$, where $N$ is the gain, $D\varpi$ a degree, $B$ the degree of the level field and $U$ a unit of height. The degree $B$ enters to the first power only.
\item \emph{The interface between geometry and tower.} From a correspondence we construct, for every large $j$, the data of the interface theorem. The branches come from a quantitative implicit function theorem along the orbit, with the Jacobian of the correspondence as constant. Their radius is $\exp(-C(j+1))$ when the limit point is nondegenerate and $\exp(-Ck^j)$ otherwise. Two scales are kept apart: the analytic scale $k^j$ of the gain and the radius, and the arithmetic scale $d^j$ of the heights. A resolution of the correspondence measures the degree of a level-$j$ value in the level-$0$ data by its size factor $\lambda$. The result is the exponent $\rhof+r\rhol+\upsp$ in the general theorem.
\item \emph{A zero estimate from algebraic independence alone.} For every correspondence over $p$ with $z,f_1,\dots,f_n$ algebraically independent we prove $\ord_0P(z,f)\le C\ell^{n+1}$ for all nonzero polynomials $P$ of degree at most $\ell$ (Theorem~\ref{p3:thm:3.1}). There is no condition relating the degrees, and no transference lemma or multiplicity estimate from the literature is used. The proof follows Puiseux points close to the germ through the substitution $z\mapsto p(z)$ and uses a bound for the Hilbert function.
\item \emph{The Siegel exponent and the defect.} The size of the auxiliary polynomials is governed by the Taylor coefficients of the functions at every place. We attach to a tower a datum of conformal radii at the complex places, arithmetic radii at the finite places, and a growth exponent $\rhog$ near the boundary. If its defect $\kappa=-\delta_0^{-1}(\sum_\tau\log R_\tau+\sum_v\log R_v)$ is at most $0$, Siegel's lemma holds with the exponent $a(\rhog)=(1+(n+1)\rhog)/(1+\rhog)<n+1$ (Theorem~\ref{p4:thm:4.6}). The defect of an independent tower is never negative. It vanishes over $c\,z^k$ for the natural datum (Theorem~\ref{p4:thm:4.9}), and for polynomial transports the growth exponent is automatic (Theorem~\ref{p12:thm:A}). This is the source of the improvement from $t^2$ to $t^{\sqrt2}$.
\item \emph{A criterion for the independence of functions.} Call a field $\Lambda$ of Puiseux series a base if it is stable under the Mahler operator $\tau$ and has no proper finite $\tau$-stable extension. For a fiber $\tau f=\psi(f)$ over a base, the algebraic solutions are the $\Lambda$-rational ones (Proposition~\ref{p7:prop:2.1}). A tower of such fibers is algebraically independent if and only if no fiber has its solution in the closure of the field generated by the earlier ones, and this closure is described explicitly (Theorem~\ref{p7:thm:B}). Jets are independent in the absence of an invariant affine connection on the fiber, with an analysis of the resonant case (Theorems~\ref{p7:thm:4.3} and~\ref{p7:thm:4.7}). These statements supply the hypothesis (Ind) for the families of Section~\ref{p8:sec:8}.
\item \emph{One auxiliary polynomial for many bases.} Above the threshold a single base cannot be decided. Following the strategy of Masser and of Boxall and Jones \cite{Masser11,BoxallJones15}, for $G(z)=z+G(z^d)^t$ we build one auxiliary polynomial $P(z,Y)$ that serves every base at once. A block of its coefficients is a nonzero polynomial $Q(z)$, protected by a power of $z$ that divides the rest of $P$. The zero estimate in bidegree form makes the block cheap. At every base $b$ with a good approximation of $G(1/b)$ the product formula forces $Q(b^{-d^n})=0$. The approximation is first followed down the tower of the functional equation to the level $n$. The factors $b^{d^n}z-1$ of $Q$ are then paid for together by the Mahler measure of $Q$ (Section~\ref{sec:heights}).
\end{enumerate}

\subsection{The general theorem}

The general theorem concerns power series $f_1,\dots,f_n$ with coefficients in a number field $K_0$ and a rational map $p$ over $K_0$ with $p(0)=0$, of local degree $k\ge2$ at $0$ and degree $d$. The series are linked by polynomial equations $R_i(z;f(z),f(p(z)))=0$ whose Jacobian in the shifted variables does not vanish. This correspondence contains the equations solved for $f(z)$, the forward equations $f(p(z))=\Psi(z,f(z))$, and mixtures of both. Three numbers measure it. The root degree $\troot$ is the number of choices for $f(p(z))$ given $f(z)$. The size factor $\lambda$ measures how the degree of the values grows when one passes from level $j$ to level $0$. The degree $d$ of $p$ measures the growth of heights along the orbit. With $\rhof=\log_k\troot$, $\rhol=\log_k\lambda$ and a unit exponent $\upsp$ determined by $d/\lambda$, the theorem states that
\[
a\,(\rhof+r\rhol+\upsp-1)<n+1-r
\]
implies that the values at an algebraic point of the basin with nondegenerate orbit have transcendence degree at least $r$. Here $a=n+1$ always, and $a=a(\rhog)$ when the defect vanishes. The same inequality holds at every finite place, for the $q$-adic values along an orbit that tends to $0$ in $\C_q$.

Besides the root towers of Theorem~\ref{intro:thm:towers}, the applications include the H\'enon-type tower above, a mixed tower with root degree $2$ and size factor $2$, a coupled quadratic system, and towers over $p=z^k+z^d$ (Section~\ref{p8:sec:8}). Let $K_c$ be the M\"obius fiber with $K_c(z)(1+K_c(z^d))=U(z)+c$. For every $d\ge2$ and every real algebraic $\alpha\in(0,1)$, the values $\delta^aU(\alpha)$ and $\delta^a\partial_c^iK_c(\alpha)|_{c=0}$ $(a\le m,\ i\le k)$ are algebraically independent for all $m,k$ (Theorem~\ref{p8:thm:8.2}). At complex points where the orbit is degenerate, the transcendence degree drops by an explicit defect, and the hypothesis of nondegeneracy cannot be dropped (Section~\ref{p9:sec:9}). At a finite place the nondegeneracy holds at every point for several families. For instance $G(q),\delta G(q),\dots$ are $q$-adic numbers to which the theorem applies, while the complex series diverge there (Section~\ref{p10:sec:10}).

\subsection{Organization and notation}

Section~\ref{sec:results} fixes the setting and the hypotheses and states the general theorem at the complex place and at finite places. It also deduces Theorems~\ref{intro:thm:scalar} and~\ref{intro:thm:towers}. Section~\ref{p2:sec:interface} proves the interface theorem. Section~\ref{p3:sec:3} proves the zero estimate. Section~\ref{p4:sec:4} constructs the auxiliary polynomials and computes the Siegel exponent. Section~\ref{p6:sec:6} constructs the level data of a tower and proves the general theorem and its corollaries. Sections~\ref{p7:sec:7} and~\ref{p7:sec:7.5} prove the criterion for the independence of functions and apply it to the families. Section~\ref{p8:sec:8} gives the applications and their tables. Section~\ref{sec:heights} proves Theorem~\ref{intro:thm:heights} and its corollaries. Section~\ref{p9:sec:9} treats complex points with degenerate orbit. Section~\ref{p10:sec:10} proves the theorem at finite places. Section~\ref{p11:sec:open} lists open problems.

\emph{Logical dependence.} Theorem~\ref{intro:thm:heights} uses only Theorem~\ref{p3:thm:one} and Proposition~\ref{p7:prop:5.5}. Theorems~\ref{intro:thm:scalar}, \ref{intro:thm:towers}, \ref{intro:thm:general} and~\ref{intro:thm:places} are proved in Sections~\ref{sec:results}--\ref{p6:sec:6} and~\ref{p10:sec:10}. Sections~\ref{sec:results}--\ref{p6:sec:6} do not use Sections~\ref{p7:sec:7}--\ref{p9:sec:9} or~\ref{p10:sec:10}, except in remarks and examples. Condition (Ind) is a hypothesis of every value theorem. Sections~\ref{p7:sec:7} and~\ref{p7:sec:7.5} prove it for the families of Section~\ref{p8:sec:8} over $z^d$. Section~\ref{p8:sec:8} proves it for the two towers over $p=z^k+z^d$ (Proposition~\ref{p8:prop:6.3} and Remark~\ref{p8:rem:6.5}). These sections are otherwise independent of the proof of the Main Theorem. Section~\ref{p10:sec:10} repeats the proofs of Sections~\ref{p2:sec:interface} and~\ref{p6:sec:6} at a finite place. It takes every place-independent statement of that proof from Sections~\ref{sec:results}--\ref{p6:sec:6}, and its applications take (Ind) from Sections~\ref{p7:sec:7} and~\ref{p7:sec:7.5}, and from Remark~\ref{p8:rem:6.5} for $z^k+z^d$.

Logarithms of degrees are taken to base $k$, the local degree of $p$ at $0$. For $p=z^d$ this is base $d$. Transcendence degrees are over $\Q$. We write $\delta=z\,d/dz$. The notation of Section~\ref{sec:results} is used throughout the paper.
\section{Setting, hypotheses and statements}\label{sec:results}\label{p1:sec:1}

This section fixes the setting and the notation. It contains the transformation $p$ and the orbit of the point (Lemma~\ref{p1:lem:1.1}), the tower as a correspondence over $p$ and the variety of the correspondence (Lemma~\ref{p1:lem:1.2}), resolutions and the size factor (Proposition~\ref{p1:prop:1.3}), the nondegeneracy conditions, the Siegel property, the growth data and the unit exponents. The section ends with the statements of the general theorem at the complex place and at a finite place, and with the deduction of the two theorems of the introduction.

\emph{Generality.} The setting is written for a number field $K_0$ of coefficients and a rational map $p$ with a superattracting fixed point at $0$. Sections~\ref{p2:sec:interface} to~\ref{p6:sec:6} and Section~\ref{p10:sec:10} are proved in this generality. For $K_0=\Q$ and a polynomial $p$ every statement below reduces to its classical form, and the reader interested only in that case may read $K_0=\Q$, $\Ozero=\Z$ and $B=1$ throughout. The independence results of Sections~\ref{p7:sec:7} and~\ref{p7:sec:7.5}, the applications of Sections~\ref{p8:sec:8} and~\ref{p9:sec:9}, and the applications at finite places in Section~\ref{p10:sec:10} are stated over $\Q$ or over a transformation named in each statement.

\subsection{Conventions}\label{p1:sec:1.1}

Throughout, $n\ge1$. We write $Y=(Y_1,\dots,Y_n)$ and $W=(W_1,\dots,W_n)$, and $(z,W,Y)$ are the coordinates of $\mathbb A^{2n+1}$.

$K_0\subset\C$ is a number field, $\delta_0:=[K_0:\Q]$, and $\Ozero$ is its ring of integers. $\Qbar\subset\C$ is the algebraic closure of $\Q$.

$h$ is the absolute logarithmic Weil height. For a polynomial, $\nrm{\cdot}_1$ is the sum of the absolute values of its coefficients and $M(\cdot)$ is its Mahler measure.

The places of $K_0$ are normalized as follows. For an embedding $\tau\colon K_0\to\C$ we use the absolute value $|\tau(\cdot)|$. For a finite place $v$ we use $\nrm{\cdot}_v:=|\cdot|_v^{[K_{0,v}:\Q_v]}$, where $|\cdot|_v$ extends the usual absolute value of $\Q_v$. The product formula reads
\[
\sum_\tau\log|\tau(x)|+\sum_v\log\nrm{x}_v=0\qquad(x\in K_0^\times),
\]
the first sum running over all $\delta_0$ embeddings \cite{Neukirch,BombieriGubler}.

Constants $C,c,C_0,\dots$ never depend on the level $j$ or on a degree $\ell$.

Logarithms of degrees are taken to base $k$, the local degree of $p$ at $0$ (Section~\ref{p1:sec:1.2}). For $p=z^d$ this is base $d$.

\subsection{The transformation}\label{p1:sec:1.2}

Let $p=A/B$ with $A,B\in\Ozero[z]$ coprime in $K_0[z]$, $B(0)\neq0$, and
\[
\ord_0A=k\ge2,\qquad d:=\max(\deg A,\deg B)\ge k.
\]
So $0$ is a superattracting fixed point of $p$ of local degree $k$, and $p$ has degree $d$ as a map of $\PP^1$. The map $p$ is a polynomial exactly when $B$ is constant. Put
\[
N_j:=k^j,\qquad \lamp:=\log_kd\ge1.
\]
The case $\lamp=1$ means $d=k$, that is $A=a\,z^k$ and $\deg B\le k$, so $p=a\,z^k/B(z)$. For a polynomial $p$ this is $p=c\,z^k$ with $c\in K_0^\times$. Among rational maps it also contains, for example, $z^k/(1+z^k)$.

The map $\sigma\colon\C((z))\to\C((z))$, $g\mapsto g\circ p$, is an injective field homomorphism, because $p\in z^k\C[[z]]^\times$. It multiplies $\ord_0$ by $k$ and maps $\C(z)$ onto $\C(p(z))$.

The homogeneous forms $\widetilde A(u,v):=v^dA(u/v)$ and $\widetilde B(u,v):=v^dB(u/v)$ lie in $\Ozero[u,v]$. They are homogeneous of degree $d$ and have no common zero in $\PP^1(\C)$.

\subsection{The tower as a correspondence}\label{p1:sec:1.3}

\begin{definition}[(C) Correspondence over $p$]\label{p1:def:C}
The series $f_1,\dots,f_n\in K_0[[z]]$ have positive radius of convergence for the given embedding $K_0\subset\C$, and there are $R_1,\dots,R_n\in\Ozero[z][W,Y]$ with
\[
R_i\bigl(z;f(z),f(p(z))\bigr)=0\quad(1\le i\le n),\qquad \cJ\bigl(z;f(z),f(p(z))\bigr)\neq0\ \text{as a power series},
\]
where $\cJ:=\det(\partial R_i/\partial Y_m)_{1\le i,m\le n}$.
\end{definition}

We call $\gamma(z):=(z,f(z),f(p(z)))$ the \emph{germ}, and put $\Gamma(z):=(z,f_1(z),\dots,f_n(z))\in K_0[[z]]^{n+1}$.

The following shapes are contained in (C).
\begin{itemize}
\item \emph{Rational transports} $f_i(z)=P_i(z;f(p(z)))/Q_i(z;f(p(z)))$, with $R_i=W_iQ_i(z;Y)-P_i(z;Y)$. They are \emph{polynomial transports} if $Q_i=1$.
\item \emph{Triangular root towers} $f_i(z)=a_i(z;f_{<i}(p(z)))+b_i(z;f_{<i}(p(z)))\,f_i(p(z))^{e_i}$, with polynomials $a_i,b_i$, $b_i\neq0$ and $e_i\ge1$. These are polynomial transports.
\item \emph{Forward towers} $F(p(z))=\Psi(z;F(z))$ with $\Psi$ rational in the fiber variables, and $R_i=Y_i\Psi_{i,\mathrm{den}}(z;W)-\Psi_{i,\mathrm{num}}(z;W)$.
\item Mixtures of these.
\end{itemize}

\begin{definition}[(Ind)]\label{p1:def:T0}
The series $z,f_1,\dots,f_n$ are algebraically independent over $\C$.
\end{definition}

\begin{definition}[($\Omega$) Domain]\label{p1:def:Omega}
$\Omega\subset\C$ is open, $0\in\Omega$, $p$ is holomorphic on $\Omega$, $p(\Omega)\subset\Omega$, and $p^l(z)\to0$ for every $z\in\Omega$. The $f_i$ extend to meromorphic functions on $\Omega$ that agree with the series near $0$.
\end{definition}

\emph{The point.} $\alpha\in\Omega$ is algebraic, with $x_l:=p^l(\alpha)\neq0$ for all $l\ge0$. We put $K:=K_0(\alpha)$, with ring of integers $\OO_K$. We write $P_l:=f(x_l)$ when it is defined, $y_l:=(x_l,P_l,P_{l+1})$, and $y_\infty:=(0,f(0),f(0))=\lim y_l$.

\begin{lemma}[The orbit]\label{p1:lem:1.1}
\textup{(a)} There are $g_1,g_2>0$ and $j_0$ with $g_1N_j\le\log(1/|x_j|)\le g_2N_j$ for $j\ge j_0$.

\textup{(b)} There are $u_l,v_l\in\OO_K$, $v_l\neq0$, with $x_l=u_l/v_l$, such that every conjugate of $u_l$ and of $v_l$ has absolute value at most $\exp(C d^l)$. Hence $h(x_l)\le Cd^l$. If $p$ is a polynomial and $K_0=\Q$, one can take $v_l=a_1^{d^l}$ with a fixed integer $a_1\ge1$.
\end{lemma}

\begin{proof}
(a) Near $0$ we have $p(z)=c\,z^k(1+O(z))$ with $c\neq0$. So there are $r_0>0$ and $E$ with $|\log(1/|p(z)|)-k\log(1/|z|)|\le E$ for $0<|z|\le r_0$. Put $w_l:=\log(1/|x_l|)$. Since $x_l\to0$, there is $l_0$ with $|x_l|\le r_0$ for $l\ge l_0$ and $w_{l_0}\ge2E/(k-1)+1$. Then $w_{l+1}=kw_l+e_l$ with $|e_l|\le E$ for $l\ge l_0$. Hence
\[
\frac{w_{l_0+i}}{k^i}=w_{l_0}+\sum_{m<i}e_{l_0+m}k^{-m-1}
\]
lies between $w_{l_0}-E/(k-1)>0$ and $w_{l_0}+E/(k-1)$.

(b) Let $a_0\ge1$ be an integer with $a_0\alpha\in\OO_K$. Put $(u_0,v_0):=(a_0\alpha,a_0)$ and $(u_{l+1},v_{l+1}):=(\widetilde A(u_l,v_l),\widetilde B(u_l,v_l))$. These lie in $\OO_K$. By induction $v_l\neq0$ and $u_l/v_l=x_l$. Indeed $v_{l+1}=v_l^dB(x_l)$, and $B(x_l)\neq0$ because $p$ is holomorphic at $x_l\in\Omega$ and $A,B$ are coprime. Moreover $u_{l+1}/v_{l+1}=A(x_l)/B(x_l)$. For an embedding $\tau$ of $K$, the quantity $m_l(\tau):=\log\max(1,|\tau u_l|,|\tau v_l|)$ satisfies
\[
m_{l+1}(\tau)\le d\,m_l(\tau)+\log\max(\nrm{\tau A}_1,\nrm{\tau B}_1),
\]
so $m_l(\tau)\le Cd^l$. Since $u_l,v_l$ are integers, $h(x_l)\le[K:\Q]^{-1}\sum_\tau m_l(\tau)\le Cd^l$.

In the polynomial case over $\Q$, with $B=q_p\in\Z$, we get $v_l=q_p^{e_l}a_0^{d^l}$ with $e_0=0$ and $e_{l+1}=de_l+1\le2d^l$. Replacing $(u_l,v_l)$ by $(u_lw,v_lw)$ with the integer $w=q_p^{2d^l-e_l}a_0^{d^l}$ gives $v_l=a_1^{d^l}$, where $a_1=q_p^2a_0^2$.
\end{proof}

\subsection{The variety of the correspondence and the root degree}\label{p1:sec:1.4}

\begin{lemma}[The variety $\Gbar$]\label{p1:lem:1.2}
Assume \textup{(C)} and \textup{(Ind)}. Let $I\subset\C[z,W,Y]$ be the ideal of the polynomials $G$ with $G(\gamma(z))=0$, and let $\Gbar:=Z(I)\subset\mathbb A^{2n+1}$.

\textup{(a)} The series $z,f_1(p(z)),\dots,f_n(p(z))$ are algebraically independent over $\C$. So are $p(z),f_1(p(z)),\dots,f_n(p(z))$.

\textup{(b)} $\Gbar$ is an irreducible variety of dimension $n+1$, defined over $K_0$. It is contained in $\cZ:=\{R_1=\dots=R_n=0\}$, and it is an irreducible component of $\cZ$. The projections of $\Gbar$ to $(z,W)$ and to $(z,Y)$ are dominant. The \emph{root degree}
\[
\troot:=[\C(\Gbar):\C(z,W)]=[K_0(\Gbar):K_0(z,W)]
\]
is finite. We put $\rhof:=\log_k\troot$.

\textup{(c)} If $\Psi\in\C[z,W,Y]$ does not vanish identically on $\Gbar$, then $\Psi(\gamma(z))$ is a nonzero power series.

\textup{(d)} $\cJ_W:=\det(\partial R_i/\partial W_m)$ does not vanish identically on $\Gbar$. So $\cJ_W(\gamma(z))\neq0$.
\end{lemma}

\begin{proof}
(a) The map $\sigma$ is an injective homomorphism over $\C$. So $p(z),f_i(p(z))$ are algebraically independent by (Ind). The series $z$ is algebraic over $\C(p(z))$. So $\C(z,f\circ p)$ has transcendence degree $n+1$, and $z,f\circ p$ are independent.

(b), (c) The ideal $I$ is the kernel of the evaluation homomorphism $\C[z,W,Y]\to\C((z))$, $G\mapsto G(\gamma)$. Its image is a domain. So $I$ is prime, $\Gbar$ is irreducible and $I(\Gbar)=I$, which is (c). Each $R_i$ lies in $I$, so $\Gbar\subset\cZ$. The function field $\C(\Gbar)$ is $\C(\gamma)=\C(z,f,f\circ p)$. It contains $\C(z,f)$, which has transcendence degree $n+1$ by (Ind).

The $f_i\circ p$ are algebraic over $F:=\C(z,f)$. Indeed, every $F$-derivation $\partial$ of $F(f\circ p)$ into itself satisfies
\[
0=\partial\bigl(R_i(\gamma)\bigr)=\sum_m\frac{\partial R_i}{\partial Y_m}(\gamma)\,\partial(f_m\circ p),
\]
and the matrix has determinant $\cJ(\gamma)\neq0$. So $\partial=0$. In characteristic $0$ a finitely generated extension without nonzero derivations over $F$ is algebraic. Hence $\dim\Gbar=n+1$ and $\troot=[\C(\gamma):\C(z,f)]$ is finite. The two projections are dominant by (Ind) and (a).

$\Gbar$ is defined over $K_0$. For each bound on the degree, the condition $G(\gamma)=0$ is a system of linear equations in the coefficients of $G$, with coefficients in $K_0$, because the Taylor coefficients of $\gamma$ lie in $K_0$. So $I$ is generated by $I\cap K_0[z,W,Y]$. Since $I$ is prime in $\C[z,W,Y]$, the variety $\Gbar$ is geometrically irreducible, and the degree of the extension of function fields is the same over $K_0$ and over $\C$.

$\Gbar$ is a component of $\cZ$. At a point of the germ with $\cJ\neq0$ the differentials of the $R_i$ are independent. So $\cZ$ is a manifold of dimension $n+1$ there, and it contains $\Gbar$, which has dimension $n+1$.

(d) On the open set $\{\cJ\neq0\}$ of $\cZ$ the tangent space of $\Gbar$ at a point $y$ is $\ker dR(y)$. The projection $\Gbar\to\mathbb A^{n+1}$ to $(z,Y)$ is a dominant map between varieties of dimension $n+1$ in characteristic $0$. So its differential is bijective on a nonempty open set $V$ of $\Gbar$. At $y\in V\cap\{\cJ\neq0\}$ we have $\ker dR(y)\cap\{dz=0,\,dY=0\}=0$, that is, $(\partial R/\partial W)(y)$ is injective.
\end{proof}

\subsection{Resolutions, the size factor and the forward degree}\label{p1:sec:1.5}

\begin{definition}[Resolution]\label{p1:def:res}
A \emph{resolution} of the correspondence consists of the following data.
\begin{itemize}
\item A partition of $\{1,\dots,n\}$ into ordered blocks $\beta_1,\dots,\beta_q$.
\item For each block $b$ a polynomial $c_b\in\Ozero[z][W][Y_{\beta_{<b}}]$ that does not vanish identically on $\Gbar$.
\item For each $i\in\beta_b$ a polynomial
\[
E_i(X)=c_bX^{e_i}+\sum_{\kappa=1}^{e_i}c_{i,\kappa}X^{e_i-\kappa},\qquad c_{i,\kappa}\in\Ozero[z][W][Y_{\beta_{<b}}],
\]
with $E_i(z;W,Y_{\beta_{<b}};Y_i)=0$ on $\Gbar$.
\item Nonnegative integer $q\times q$ matrices $A=(a_{b,r})$ and $L=(l_{b,r})$, with $L$ strictly lower triangular, such that $c_b$ has total degree at most $a_{b,r}$ in the variables $W_{\beta_r}$ (for every $r$) and at most $l_{b,r}$ in the variables $Y_{\beta_r}$ (for $r<b$), and $c_{i,\kappa}c_b^{\kappa-1}$ has total degree at most $\kappa a_{b,r}$ in $W_{\beta_r}$ and at most $\kappa l_{b,r}$ in $Y_{\beta_r}$.
\item An integer $g_z$ such that $c_b$ has degree at most $g_z$ in $z$ and $c_{i,\kappa}c_b^{\kappa-1}$ has degree at most $\kappa g_z$ in $z$.
\end{itemize}
\end{definition}

For a resolution put
\begin{gather*}
M:=(I-L)^{-1}A,\qquad \lambda:=\max(1,\text{spectral radius of }M),\\
\rhol:=\log_k\lambda,\qquad \varpi_j:=(j+1)^q\lambda^j.
\end{gather*}
The number $\lambda$ is the \emph{size factor} of the resolution. The matrix $(I-L)^{-1}=\sum_{i<q}L^i$ has nonnegative integer entries.

\begin{proposition}[Existence; the forward degree]\label{p1:prop:1.3}
Assume \textup{(C)} and \textup{(Ind)}.

\textup{(a)} A resolution exists.

\textup{(b)} The set of size factors of all resolutions has a least element. It is called the \emph{forward degree} $\tfwd$ of the correspondence.
\end{proposition}

\begin{proof}
(a) Take one block $\beta_1=\{1,\dots,n\}$ and $L=0$. Each $Y_i$ is algebraic over $K_0(z,W)$ on $\Gbar$ by Lemma~\ref{p1:lem:1.2}(b). Let $E_i^\circ\in\Ozero[z,W][X]$ be a nonzero polynomial with $E_i^\circ(Y_i)=0$ on $\Gbar$ and leading coefficient $l_i\neq0$. The coefficient $l_i$ does not vanish on $\Gbar$, because the projection to $(z,W)$ is dominant. Put $c_1:=\prod_il_i$ and $E_i:=(c_1/l_i)E_i^\circ$. Take $g_z$ and the single entry $a_{1,1}$ of $A$ larger than all the degrees of $c_1$ and of the $c_{i,\kappa}c_1^{\kappa-1}$.

(b) For a resolution, $M$ is a nonnegative integer matrix of size $q\le n$. Its spectral radius is an eigenvalue by the Perron--Frobenius theorem. Hence it is an algebraic integer of degree at most $n$, all of whose conjugates are eigenvalues of $M$ and so have absolute value at most the spectral radius. For every bound $X$ there are finitely many algebraic integers of degree at most $n$ all of whose conjugates have absolute value at most $X$. So the set of size factors below any bound is finite.
\end{proof}

The forward degree is attached to $\Gbar$ together with its coordinates $(z,W,Y)$. It is not claimed to be invariant under changes of the fiber coordinates. The resolutions of the special shapes (triangular root towers, forward towers, rational transports and mixed towers) are given in Section~\ref{p5:sec:5.8}.

\subsection{Nondegeneracy}\label{p1:sec:1.6}

\begin{definition}[(ND) Nondegenerate orbit at $\alpha$]\label{p1:def:ND}
With respect to a resolution: for every $l\ge0$,
\begin{enumerate}
\item[(i)] every $f_i$ is holomorphic at $x_l$, and $y_l\in\Gbar$.
\item[(ii)] $\cJ(y_l)\neq0$.
\item[(iii)] $c_b(y_l)\neq0$ for every block $b$.
\end{enumerate}
\end{definition}

The second part of (i) is automatic when $x_l$ lies in the connected component of $\Omega$ that contains $0$, by the identity theorem. It is also automatic whenever $\cZ\cap\{\cJ\prod_bc_b\neq0\}$ is irreducible, as for root towers, forward towers and polynomial transports, where $\cZ$ is a graph.

\begin{definition}[(ND$_0$) Nondegenerate limit point]\label{p1:def:ND0}
$\cJ(y_\infty)\neq0$, and $c_b(y_\infty)\neq0$ for every block $b$.
\end{definition}

Condition (ND) cannot be dropped (Proposition~\ref{p9:prop:9.4.1}). For the defect that replaces (ND) at complex points see Section~\ref{p9:sec:9.3}.

\subsection{The Siegel property}\label{p1:sec:1.7}

\begin{definition}[(AUX$_a$), $1\le a\le n+1$]\label{p1:def:AUX}
There are $c_0,C_L,C_9>0$ and $\ell_0$ such that for every $\ell\ge\ell_0$ there is $Q^{(\ell)}\in\Z[z,Y]\smallsetminus\{0\}$ of total degree at most $\ell$ with $\log\nrm{Q^{(\ell)}}_1\le C_9\ell^a$ and, for every $j\ge j_0$ with $C_9\ell^a\le N_j$,
\[
\exp(-C_L\ell^{n+1}N_j)\le\bigl|Q^{(\ell)}(x_j,f(x_j))\bigr|\le\exp(-c_0\ell^{n+1}N_j).
\]
\end{definition}

The exponent $n+1$ of $\ell$ in the two-sided bound is the exponent of the \emph{gain}. The exponent $a$ is the exponent of the \emph{range}. Property (AUX$_{n+1}$) holds under (C) and (Ind) alone (Theorem~\ref{p4:thm:4.3}). Property (AUX$_a$) with $a=a(\rhog)<n+1$ holds when the defect defined below vanishes (Theorem~\ref{p4:thm:4.6}).

\subsection{Growth, arithmetic radii and the defect}\label{p1:sec:1.8}

For $\rhog\ge0$ put
\[
a(\rhog):=\frac{1+(n+1)\rhog}{1+\rhog}\in[1,n+1),\qquad \theta_g:=\frac{\rhog}{1+\rhog}\in[0,1).
\]
Then $a(\rhog)=1-\theta_g+(n+1)\theta_g$.

\begin{definition}[The datum $\fU$]\label{p1:def:U}
Let $f\in K_0[[z]]^{n}$ be a tower with (Ind). A datum $\fU$ consists of the following.
\begin{itemize}
\item[(U1)] \emph{Arithmetic radii.} A finite set $S_f$ of finite places of $K_0$, numbers $R_v>0$ for $v\in S_f$, and $\Gamma_1\ge0$, such that for all $i,m$
\[
\bigl\|[z^m]f_i\bigr\|_v\le R_v^{-m}\exp\bigl(\Gamma_1(m+1)^{\theta_g}\bigr)\quad(v\in S_f),
\]
and $[z^m]f_i$ is $v$-integral for every finite $v\notin S_f$.
\item[(U2)] \emph{Analytic radii.} For every embedding $\tau\colon K_0\to\C$, a bounded simply connected domain $\Omega_\tau\subset\C$ containing $0$, with $\Omega_{\bar\tau}$ the complex conjugate of $\Omega_\tau$. Let $\Psi_\tau\colon\Omega_\tau\to\DD$ be the conformal map with $\Psi_\tau(0)=0$, $\psi_\tau:=\Psi_\tau^{-1}$, $R_\tau:=|\psi_\tau'(0)|$ the conformal radius, and $G_\tau:=-\log|\Psi_\tau|$ the Green function with pole $0$. Put $C_\Omega:=\max(1,\sup_\tau\sup_{\Omega_\tau}|z|)$. The conjugate series $f_i^\tau$, with coefficients $\tau([z^m]f_i)$, converge near $0$ and continue to holomorphic functions on $\Omega_\tau$, and there are $\Gamma_2,\sigma_0>0$ with
\[
\log^+|f_i^\tau(z)|\le\Gamma_2\,G_\tau(z)^{-\rhog}\qquad\text{for } z\in\Omega_\tau,\ G_\tau(z)\le\sigma_0.
\]
The number $\rhog$ is the \emph{growth exponent}.
\item[(U3)] \emph{The orbit lies in the domain of the given place.} For the given embedding $\tau=\mathrm{id}$: $x_j\in\Omega_{\mathrm{id}}$ for $j\ge j_0$.
\end{itemize}
The \emph{defect} of the datum is
\[
\kappa:=\frac1{\delta_0}\Bigl(-\sum_\tau\log R_\tau-\sum_{v\in S_f}\log R_v\Bigr),\qquad \kappa^+:=\max(\kappa,0).
\]
\end{definition}

For $K_0=\Q$ the defect is $\kappa=-\log R_\infty-\sum_q\log R_q$, with $R_q$ the $q$-adic radius in the usual normalization. For polynomial transports over $c\,z^k$ a datum with defect $0$ exists automatically (Theorem~\ref{p12:thm:A}).

\subsection{Unit exponents}\label{p1:sec:1.9}

\begin{definition}[Unit exponents]\label{p1:def:unit}
For a resolution with size factor $\lambda$ put
\[
\upsp:=\begin{cases}\max(\lamp-\rhol,0)&\text{if (ND$_0$) holds,}\\ \max(\lamp-\rhol,1)&\text{otherwise,}\end{cases}
\qquad\text{used for } r\ge2,
\]
and $\upspone:=\max(\lamp-\rhol,0)$ in both cases, used for $r=1$.
\end{definition}

\subsection{The general theorem}\label{p1:sec:statements}

The following theorem is the main result of the paper. It is proved in Section~\ref{p6:sec:6}.

\begin{theorem}[Main Theorem]\label{intro:thm:general}\label{p6:thm:main}
Let $K_0$ be a number field and $p\in K_0(z)$ a rational map with a superattracting fixed point at $0$, of local degree $k\ge2$ and degree $d$ (Section~\ref{p1:sec:1.2}). Assume \textup{(C)}, \textup{(Ind)}, \textup{($\Omega$)}, a resolution with size factor $\lambda$, and \textup{(ND)} at the algebraic point $\alpha\in\Omega$, with $x_l=p^l(\alpha)\neq0$ for all $l$. Let $1\le a\le n+1$ be such that \textup{(AUX$_a$)} holds, and let $1\le r\le n$.

\textup{(a)} If
\begin{equation}\label{p6:eq:6.1}
a\,(\rhof+r\rhol+\upsp-1)<n+1-r,
\end{equation}
then $\trdeg_\Q\Q(f_1(\alpha),\dots,f_n(\alpha))\ge r$.

\textup{(b)} If $a\,(\rhof+\rhol+\upspone-1)<n$, then at least one $f_i(\alpha)$ is transcendental.

\textup{(c)} \textup{(AUX$_{n+1}$)} always holds. So \textup{(a)} and \textup{(b)} hold with $a=n+1$ and no hypothesis on auxiliary polynomials.

\textup{(d)} If the tower has a datum $\fU$ with defect $\kappa\le0$ and growth exponent $\rhog$, then \textup{(AUX$_a$)} holds with $a=a(\rhog)=(1+(n+1)\rhog)/(1+\rhog)$. So \textup{(a)} and \textup{(b)} hold with this $a$. This is the case for $p=c\,z^k$ under the hypotheses of Theorem~\ref{p4:thm:4.9}.
\end{theorem}

Here $\rhof=\log_k\troot$, $\rhol=\log_k\lambda$, $\lamp=\log_kd$, and $\upsp$, $\upspone$ are the unit exponents of Definition~\ref{p1:def:unit}. The inequality in (a) for $r$ implies the same inequality for every smaller $r$, and it implies the hypothesis of (b). Indeed the left side of the hypothesis of (b) does not decrease with $r$, its right side decreases, and $\upspone\le\upsp$. So part (a) for $r=1$ is implied by part (b). This is why the exponent $\upsp$ is used only for $r\ge2$, and why Theorem~\ref{intro:thm:places} below states (a) for $r\ge2$. The number $\rhof$ may be replaced by any upper bound, and $\lambda$ by the size factor of any resolution. The best choice is $\lambda=\tfwd$.

Over $p=z^d$ the theorem takes the form of Corollary~\ref{p6:thm:M}. For triangular root towers it becomes the inequality $\Phi(n,r,\rho)<0$ of Corollary~\ref{p6:cor:6.3}, whose consequences are Theorem~\ref{intro:thm:towers} and Corollary~\ref{p6:cor:6.4}. For forward towers it is Corollary~\ref{p6:cor:6.5}.

The same inequality holds at every finite place. Let $q$ be a prime and $\C_q$ the completion of an algebraic closure of $\Q_q$, and fix an embedding $K_0\subset\Qbar\subset\C_q$. At a finite place the series have no meromorphic continuation. Their values along the orbit are therefore a choice of points $P_l\in\C_q^{n}$ that equal the sums of the series for large $l$ and satisfy $(x_l,P_l,P_{l+1})\in\Gbar(\C_q)$ for all $l$. This is condition (V)$_q$ of Definition~\ref{p10:def:V}. Condition (ND)$_q$ of Definition~\ref{p10:def:NDq} is the nonvanishing of $\cJ$ and of the $c_b$ at these points, and (AUX$_a$)$_q$ of Definition~\ref{p10:def:AUXq} is the Siegel property with the $q$-adic absolute value. The following theorem is proved in Section~\ref{p10:sec:10}.

\begin{theorem}[Main Theorem at $q$]\label{intro:thm:places}\label{p10:thm:10.2}
Let $K_0\subset\C_q$ be a number field and $p=A/B\in K_0(z)$ as in Section~\ref{p1:sec:1.2}, of local degree $k\ge2$ at $0$ and degree $d$. Assume \textup{(C)}, \textup{(Ind)} and a resolution with size factor $\lambda$. Let $\alpha\in\Qbar\subset\C_q$ be such that $p^l(\alpha)$ is defined, $p^l(\alpha)\to0$ in $\C_q$ and $p^l(\alpha)\neq0$ for all $l$, with values \textup{(V)$_q$}, \textup{(ND)$_q$} and \textup{(AUX$_a$)$_q$}. Let $1\le r\le n$.

\textup{(a)} Let $r\ge2$. If
\begin{equation}\label{p10:eq:10.2}
a\,(\rhof+r\rhol+\upsp-1)<n+1-r,
\end{equation}
then $\trdeg_\Q\Q(f_1(\alpha),\dots,f_n(\alpha))\ge r$, the values being $P_0\in\C_q^{n}$.

\textup{(b)} Let $r=1$. If $a\,(\rhof+\rhol+\upspone-1)<n$, then at least one $f_i(\alpha)\in\C_q$ is transcendental over $\Q$.

\textup{(c)} \textup{(a)} and \textup{(b)} hold with $a=n+1$ and no hypothesis \textup{(AUX)}.

\textup{(d)} If $p=c\,z^k$ with $c\in K_0^\times$, and the series satisfy \textup{(U1)}, \textup{(U2)} as in Theorem~\ref{p4:thm:4.9} with growth exponent $\rhog$, then \textup{(a)} and \textup{(b)} hold with $a=a(\rhog)=(1+(n+1)\rhog)/(1+\rhog)$.
\end{theorem}

The inequality in (a) is the inequality of Theorem~\ref{intro:thm:general}, with the same $\rhof$, $\rhol$, $\lamp$ and $\upsp$, and (c), (d) give the same exponents $a$. So the $q$-adic inequality equals the complex one. Condition (ND$_0$) is a condition on numbers of $K_0$, and it enters at $q$ exactly as at the complex place. For the towers of the functions $W$, of the jets of $G$ and of the M\"obius fiber with its jets, condition (ND)$_q$ holds at every algebraic $\alpha$ with $0<|\alpha|_q<1$ (Lemmas~\ref{p10:lem:10.26} and~\ref{p10:lem:10.29}). The applications at finite places are Theorems~\ref{p10:thm:10.24} to~\ref{p10:thm:10.30}.

\subsection{Proof of the theorems of the introduction}\label{p1:sec:proofs}

Both theorems are instances of Theorem~\ref{intro:thm:general} over $p=z^d$, where the basin of $0$ is the unit disc $\DD$. In both, the functions form a polynomial transport $f=\varphi(z;f(z^d))$ over $z^d$, with $\varphi$ polynomial in $z$ and $Y$ and with coefficients in $K_0$. By Proposition~\ref{p12:prop:A.1} they extend holomorphically to $\DD$, so ($\Omega$) holds with $\Omega=\DD$. By Theorem~\ref{p12:thm:A}, applied with $c=1$, the weight $\omega=(1,\dots,1)$ and $\tau_\varphi$ the total degree in $Y$ of the transport, they have a datum with defect $0$ and growth exponent $\log_d\tau_\varphi$, and (AUX$_a$) holds with $a=a(\log_d\tau_\varphi)$. Since $\DD$ is connected, the second part of (ND)(i) is automatic.

\begin{proof}[Proof of Theorem~\ref{intro:thm:scalar}]
Here $n=1$, $f_1=G$ and $R_1=q_\varphi\,(W_1-\varphi(z,Y_1))$, with a nonzero integer $q_\varphi$ such that $q_\varphi\varphi$ has coefficients in $\Ozero$. Condition (Ind) says that $G$ is transcendental over $\C(z)$. Then $z$ and $G(z^d)$ are algebraically independent over $\C$, as in Lemma~\ref{p1:lem:1.2}(a). Since $\partial\varphi/\partial Y$ is a nonzero polynomial, $\cJ(\gamma)=-q_\varphi(\partial\varphi/\partial Y)(z,G(z^d))$ is a nonzero series, and (C) holds. On $\Gbar$ the coordinate $Y_1$ satisfies $\varphi(z,Y_1)-W_1=0$, an equation of degree $t$ over $K_0(z,W_1)$. So $\troot\le t$ and $\rhof\le\rho:=\log_dt$.

A resolution is given by one block $\beta_1=\{1\}$ and $E_1(X):=q_\varphi(\varphi(z,X)-W_1)$. Its leading coefficient $c_1=q_\varphi\varphi_t(z)$ is free of $W$. The coefficients $c_{1,\kappa}$ are free of $W$ for $\kappa<t$, and $c_{1,t}c_1^{t-1}$ has degree $1\le t$ in $W_1$. Take $g_z:=t\deg_z(q_\varphi\varphi)$. So $A=(1)$ and $L=0$ satisfy the conditions of Definition~\ref{p1:def:res}, and the size factor is $\lambda=1$, so $\rhol=0$. Condition (ND) at $\alpha$ is $\cJ(y_l)=-q_\varphi(\partial\varphi/\partial Y)(x_l,G(x_{l+1}))\neq0$ and $c_1(y_l)=q_\varphi\varphi_t(x_l)\neq0$ for all $l\ge0$, which is the hypothesis. With $\lamp=1$ and $\rhol=0$ we get $\upspone=1$.

The total degree of the transport in $Y$ is $t\ge2$, so $a=a(\rho)=(1+2\rho)/(1+\rho)$. The hypothesis of Theorem~\ref{intro:thm:general}(b) reads $a(\rho)\rhof<1$. It is implied by $a(\rho)\rho<1$, that is $(1+2\rho)\rho<1+\rho$, that is $2\rho^2<1$. This is $\log_dt<1/\sqrt2$, that is $d>t^{\sqrt2}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:thm:towers}]
The tower is a triangular root tower over $z^d$, of shape (S1) of Section~\ref{p5:sec:5.8}. There $\lambda=1$, $\troot\le e_1\cdots e_n=t$, and (ND) is the stated condition on $\alpha$. The transport has total degree at most $t$ in $Y$, so Theorem~\ref{p12:thm:A} gives a datum with defect $0$ and growth exponent $\rhog\le\rho=\log_dt$. If $\rhog=\rho$, Corollary~\ref{p6:cor:6.3}(iii) gives the conclusion under $\Phi(n,r,\rho)<0$. If $\rhog<\rho$, Corollary~\ref{p6:cor:6.3}(ii) requires $a(\rhog)\rho<n+1-r$, which is implied by $a(\rho)\rho<n+1-r$, that is by $\Phi(n,r,\rho)<0$. The statement on full independence is the case $r=n$, since $\Phi(n,n,\rho)=(n+1)\rho^2-1$ (Corollary~\ref{p6:cor:6.4}).
\end{proof}
\section{The interface theorem}\label{p2:sec:interface}

This section proves a transcendence statement at a single level.
It contains no tower, no transformation and no level index.
In Section~\ref{p5:sec:levels} the tower supplies, at every large level, the data listed below.
The inequality of this section, evaluated on these data, fails for large level when the inequality \eqref{p6:eq:6.1} of the Main Theorem holds with $r=s+1$. This is how the Main Theorem is proved.

\subsection*{What the level datum abstracts}
Suppose that the values of the tower at a point of the orbit generate a field of transcendence degree $s\ge1$.
Let $\theta\in\C^s$ be a transcendence basis chosen among these values.
Near $\theta$ the values at a fixed point of the orbit become holomorphic functions $\Pw=(\Pw_1,\dots,\Pw_n)$ of $s$ variables $T$, the \emph{branch}, defined on a polydisc $\Delta$ of center $\theta$ and radius $R$.
The branch and the field $K$ generate a field $\Lw$ of germs whose degree over $\Q(T)$ is at most a constant times $B$.
The coordinates of the branch are quotients of elements of a ring $\Aw$ that is integral over $\Z[T]$.
These are conditions (D1) and (D2) below.
The base point $x$ is an algebraic number of controlled height (D3).
For every degree $\ell\le D$ an auxiliary polynomial $Q^{(\ell)}$ takes at $(x,P)$ a value of size $\exp(-\ell^{n+1}N)$, up to constants in the exponent (D4).
This is the gain, and $N$ is its scale.
After multiplication by a denominator, the function $\varphi^{(\ell)}=Q^{(\ell)}(x,\Pw)$ becomes an element of $\Aw$ of degree at most a constant times $\ell\varpi$ in $T$, whose logarithmic size per unit of degree is the \emph{unit} $U$ (D5).
Values of the branch at algebraic points of $\Delta$ have heights of the same order (D6).
Condition (D7) relates the scales $N$, $U$ and the radius $R$.
The Interface Theorem says that the gain cannot exceed what this arithmetic allows: $D^{n+1}N\le C_*(D\varpi)^{s+1}BU$.

\subsection*{How the proof goes}
Suppose that the inequality fails.
The auxiliary function $\varphi^{(D)}$ is then very small at $\theta$.
Jensen's formula on the polydisc, in the form of Lelong, converts this smallness into a lower bound for the mass of the zero divisor of $\varphi^{(D)}$ near $\theta$, weighted by its closeness to $\theta$.
The norm of $\varphi^{(D)}$ to $\Q(T)$ bounds the arithmetic weight of the same divisor from above, by an arithmetic B\'ezout inequality.
So some irreducible component, a cycle of dimension $s-1$, is close to $\theta$ relative to its weight.
This cycle is cut by the auxiliary function $\varphi^{(\ell)}$ whose degree $\ell$ is chosen according to how close the cycle comes to $\theta$.
Then $\varphi^{(\ell)}$ does not vanish identically on the cycle, and it is small on the part of the cycle near $\theta$.
Jensen's formula on the cycle and the same B\'ezout inequality give a component of dimension one less, again close to $\theta$ relative to its weight.
This is the chain of cuts.
After $s$ cuts one reaches finitely many points with algebraic coordinates near $\theta$.
At these points the branch gives algebraic points $y$ near $P$, conjugate over $K$, at which $Q^{(D)}(x,\cdot)$ vanishes.
A last auxiliary polynomial, again chosen by closeness, does not vanish at these points and is small there.
The Liouville inequality then gives the contradiction.
Each cut costs a factor of order $D\varpi$, and the passage from the points to the values of the branch costs one more factor $\varpi$.
This is the final count $(D\varpi)^{s+1}BU$.

Subsection~\ref{p2:sec:2.1} states the theorem and proves its companion for $s=0$.
Subsections~\ref{p2:sec:2.2}--\ref{p2:sec:2.5} prove the analytic and arithmetic tools: bounds for the auxiliary functions, the norm to $\Q(T)$, the Lelong--Jensen formula with a boundary measure dominated by coordinate projections, the mean of an integer polynomial, and the arithmetic B\'ezout inequality.
Subsection~\ref{p2:sec:2.6} introduces the cycles that the cuts produce, and Subsection~\ref{p2:sec:2.7} runs the chain.
Only standard facts are cited, each where it is used.

\subsection{Statement}\label{p2:sec:2.1}

\begin{definition}[Fixed data]\label{p2:def:fixed}
The \emph{fixed data} $\Kw$ consist of integers $n\ge2$ and $1\le s\le n-1$, a number field $K\subset\C$ with ring of integers $\OO_K$, a point $\theta\in\C^s$ whose coordinates are algebraically independent over $\Q$, the variables $T=(T_1,\dots,T_s)$, and positive constants $\ell_0$ (an integer), $c_0$, $C_L$, $C_f$, $C_\mu$, $C_3\ge1$, $C_3'$, $C_0'$, $C_h$.
\end{definition}

On $\C^s$, $|\cdot|$ is the sup norm and $\|\cdot\|$ the Euclidean norm.

\begin{definition}[Level datum]\label{p2:def:D}
A \emph{level datum} consists of real numbers $N,B,\varpi,U\ge1$, a radius $0<R\le1$, an integer $D\ge\ell_0$, and the following objects.
\begin{itemize}
\item[(D1)] \emph{Field and ring.}
$\Delta$ is the closed polydisc of center $\theta$ and radius $R$, and $\Delta^\circ$ is its interior.
$\Lw$ is a field of germs at $\theta$ of meromorphic functions, containing $\Q(T)$ and $K$, with $\mu:=[\Lw:\Q(T)]\le C_\mu B$.
$\Aw\subset\Lw$ is a subring, integral over $\Z[T]$, containing $\Z[T]$ and $\OO_K$, all of whose elements are holomorphic on a neighborhood of $\Delta$.
$\Lw$ is the field of fractions of $\Aw$, so the elements of $\Lw$ are meromorphic on a neighborhood of $\Delta$.
($\Aw$ is then a finitely generated $\Z[T]$-module. It lies in the integral closure of $\Z[T]$ in $\Lw$, which is a finite $\Z[T]$-module because $\Z[T]$ is a normal noetherian domain and $\Lw/\Q(T)$ is finite separable.)
\item[(D2)] \emph{Branch.}
$\Pw=(\Pw_1,\dots,\Pw_n)$ is holomorphic on a neighborhood of $\Delta$, $P:=\Pw(\theta)$, $|P_i|\le C_f$ and $\sup_\Delta|\Pw_i-P_i|\le1$.
Moreover $\Pw_i=\mathfrak n_i/\mathfrak d_i$ with $\mathfrak n_i,\mathfrak d_i\in\Aw$ and $\mathfrak d_i$ without zero on $\Delta$.
\item[(D3)] \emph{Base point.}
$x\in K$, $0<|x|\le1$, and $h(x)\le C_h\varpi U$.
\item[(D4)] \emph{Auxiliary polynomials.}
For $\ell_0\le\ell\le D$ there is $Q^{(\ell)}\in\Z[z,Y]\setminus\{0\}$ of total degree at most $\ell$ with $\log\|Q^{(\ell)}\|_1\le\ell N/2$ and
\[
\exp(-C_L\ell^{n+1}N)\le|Q^{(\ell)}(x,P)|\le\exp(-c_0\ell^{n+1}N).
\]
\item[(D5)] \emph{Sizes.}
Put $\varphi^{(\ell)}:=Q^{(\ell)}(x,\Pw)$ and $\bar M_\ell:=\lceil C_3\ell\varpi\rceil$.
There is $\mathfrak c^{(\ell)}\in\Aw$ without zero on $\Delta$ such that $g^{(\ell)}:=\mathfrak c^{(\ell)}\varphi^{(\ell)}\in\Aw$, $\log|\mathfrak c^{(\ell)}|\le\bar M_\ell U$ on $\Delta$, and
\[
\log|\chi(g^{(\ell)})|\le\bar M_\ell\,(U+\log^+|\chi(T)|)
\]
for every ring homomorphism $\chi\colon\Aw\to\C$.
\item[(D6)] \emph{Heights.}
For every point $q\in\Delta$ with algebraic coordinates, $h(\Pw_i(q))\le C_3'\varpi\,(U+\sum_l h(q_l))$.
\item[(D7)] \emph{Scales.}
$N\ge\log(C_f+2)$, $N\le\varpi U$, $\log(4/R)\le C_0'U$ and $\log(4/R)\le C_0'N$.
\end{itemize}
\end{definition}

\begin{theorem}[Interface Theorem]\label{p2:thm:interface}
There is a constant $C_*$ depending only on $\Kw$ such that every level datum satisfies
\begin{equation}\label{p2:eq:2.1}
D^{n+1}N\le C_*\,(D\varpi)^{s+1}BU.
\end{equation}
\end{theorem}

The proof occupies the rest of this section and ends in Subsection~\ref{p2:sec:2.7}.
When the values are all algebraic there is no branch, and the argument reduces to the Liouville inequality.

\begin{proposition}[Companion for $s=0$]\label{p2:prop:companion}
Let $K$ and $x$ be as in \textup{(D3)}, with a number $U^\circ\ge1$ in place of $U$.
Let $P\in\Qbar^{\,n}$ with $[K(P):\Q]\le C_\mu B$ and $h(P_i)\le C_3'\varpi U^\circ$.
Let $Q\in\Z[z,Y]\setminus\{0\}$ have total degree at most $D$, $\log\|Q\|_1\le DN/2$ and $0<|Q(x,P)|\le\exp(-c_0D^{n+1}N)$.
Suppose $N\le\varpi U^\circ$.
Then $c_0D^{n+1}N\le C\,BD\varpi U^\circ$ with $C=C_\mu(1+C_h+(n+1)C_3')$.
\end{proposition}

\begin{proof}
The number $\beta:=Q(x,P)$ is nonzero and lies in $K(P)$.
At every place $v$ one has $|\beta|_v\le\|Q\|_1^{\epsilon_v}\max(1,|x|_v)^D\prod_i\max(1,|P_i|_v)^D$, with $\epsilon_v=1$ at the archimedean places and $\epsilon_v=0$ at the others.
Hence $h(\beta)\le\log\|Q\|_1+D\,h(x)+D\sum_ih(P_i)\le D\varpi U^\circ(1+C_h+(n+1)C_3')$, where $N\le\varpi U^\circ$ was used for the first term.
The Liouville inequality gives $-\log|\beta|\le[\Q(\beta):\Q]\,h(1/\beta)=[\Q(\beta):\Q]\,h(\beta)$ \cite[Section~1.5]{BombieriGubler}.
So $\log|\beta|\ge-[K(P):\Q]\,h(\beta)$.
Together with $\log|\beta|\le-c_0D^{n+1}N$ this is the claim.
\end{proof}

\begin{remark}\label{p2:rem:scales}
The scale $N$ occurs only through the gain (D4), the sup norms of Lemma~\ref{p2:lem:2.1} and the three relations of (D7).
Everything arithmetic is measured by $\varpi U$: denominators, conjugates, $h(x)$ and the heights of the branch.
\end{remark}

\subsection{Analytic consequences of the datum}\label{p2:sec:2.2}

The first lemma records the size of the auxiliary functions on $\Delta$ and how fast they can change.
Its parts (c) and (d) say that $\varphi^{(\ell)}$ and $Q^{(\ell)}(x,\cdot)$ cannot vanish too close to $\theta$ and to $P$.
This is what decides the choice of $\ell$ in each cut.

\begin{lemma}\label{p2:lem:2.1}
Let $\ell_0\le\ell\le D$.
\begin{itemize}
\item[(a)] $\sup_\Delta|\varphi^{(\ell)}|\le\exp(2\ell N)$, and $|Q^{(\ell)}(x,Y)|\le\exp(2\ell N)$ for $|Y-P|\le2$.
\item[(b)] For $|T-\theta|\le R/2$: $|\varphi^{(\ell)}(T)-\varphi^{(\ell)}(\theta)|\le|T-\theta|\exp(2\ell N+\log(4/R))$.
\item[(c)] Put $C_L':=C_L+C_0'+4$. If $|T-\theta|\le\exp(-C_L'\ell^{n+1}N)$, then $\varphi^{(\ell)}(T)\ne0$.
\item[(d)] For $|Y-P|\le1$: $|Q^{(\ell)}(x,Y)-Q^{(\ell)}(x,P)|\le|Y-P|\exp(2\ell N+2)$.
Put $C_L'':=C_L+5$. If $|Y-P|\le\exp(-C_L''\ell^{n+1}N)$, then $Q^{(\ell)}(x,Y)\ne0$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) We have $|x|\le1$ and $|Y_i|\le C_f+2$.
So $|Q^{(\ell)}(x,Y)|\le\|Q^{(\ell)}\|_1(C_f+2)^\ell\le\exp(\ell N/2+\ell N)$ by (D4) and (D7).
On $\Delta$ one has $|\Pw-P|\le1$ by (D2), which gives the bound for $\varphi^{(\ell)}$.

(b) Restrict $\varphi^{(\ell)}$ to the complex line through $\theta$ and $T$.
On the disc of radius $R$ of that line it is bounded by $\exp(2\ell N)$.
So its derivative on the disc of radius $R/2$ is at most $2\exp(2\ell N)/R$.

(c) By $\log(4/R)\le C_0'N$ we have $\exp(-C_L'\ell^{n+1}N)\le R/2$.
By (b) the difference $|\varphi^{(\ell)}(T)-\varphi^{(\ell)}(\theta)|$ is at most $\exp(-C_L'\ell^{n+1}N+2\ell N+C_0'N)$.
This is less than $\exp(-C_L\ell^{n+1}N)$, which is at most $|\varphi^{(\ell)}(\theta)|$ by (D4).

(d) Argue as in (b) on the complex line through $P$ and $Y$ inside the polydisc $|Y-P|\le2$.
The derivative on $|Y-P|\le1$ is at most $\exp(2\ell N)$.
Then $-C_L''\ell^{n+1}N+2\ell N+2<-C_L\ell^{n+1}N$, and (D4) gives the second statement.
\end{proof}

\subsection{The norm to \texorpdfstring{$\Q(T)$}{Q(T)}}\label{p2:sec:2.3}

The first cut needs a polynomial in $T$ with integer coefficients that controls $\varphi^{(\ell)}$ from below on average.
It is the norm of $g^{(\ell)}$ from $\Lw$ to $\Q(T)$.

\begin{lemma}[Norm]\label{p2:lem:2.2}
Let $\ell_0\le\ell\le D$, $g=g^{(\ell)}$ and $\bar M=\bar M_\ell$.
The characteristic polynomial of $g$ over $\Q(T)$ is $X^\mu+\sum_{\kappa=1}^{\mu}c_\kappa(T)X^{\mu-\kappa}$ with $c_\kappa\in\Z[T]$ of total degree at most $\kappa\bar M$.
The norm $S^{(\ell)}:=N_{\Lw/\Q(T)}(g)=\pm c_\mu$ lies in $\Z[T]\setminus\{0\}$ and has total degree at most $\mu\bar M$.
Moreover $S^{(\ell)}=\hat C\varphi^{(\ell)}$ on $\Delta$, with $\hat C$ holomorphic and $\log\sup_\Delta|\hat C|\le C\mu\bar MU$.
\end{lemma}

\begin{proof}
The element $g$ is integral over the integrally closed ring $\Z[T]$, so the $c_\kappa$ lie in $\Z[T]$.
Let $\bar\Omega$ be an algebraic closure of $\Q(T)$, let $\epsilon_1,\dots,\epsilon_\mu$ be the embeddings of $\Lw$ in $\bar\Omega$ over $\Q(T)$, and let $\OO$ be the integral closure of $\Z[T]$ in $\bar\Omega$.
For $t_0\in\C^s$ the homomorphism $\Z[T]\to\C$, $T\mapsto t_0$, extends to a ring homomorphism $\mathrm{sp}\colon\OO\to\C$.
This uses the following fact: every ring homomorphism $\chi$ from a ring $A$ into an algebraically closed field $\Omega$ extends to every ring $B\supseteq A$ that is integral over $A$.
Indeed, by lying-over there is a prime $\mathfrak P$ of $B$ over $\ker\chi$ \cite[Tag~00GQ]{Stacks}.
The field of fractions of $B/\mathfrak P$ is algebraic over that of $A/\ker\chi$, which $\chi$ embeds in $\Omega$.
Since $\Omega$ is algebraically closed, this embedding extends to $B/\mathfrak P$.
The maps $\chi_m:=\mathrm{sp}\circ\epsilon_m$, restricted to $\Aw$, are ring homomorphisms $\Aw\to\C$ with $\chi_m(T)=t_0$.
Moreover $c_\kappa(t_0)=\pm e_\kappa(\chi_1(g),\dots,\chi_\mu(g))$, where $e_\kappa$ is the elementary symmetric function.
By (D5), $|c_\kappa(t_0)|\le2^\mu\exp(\kappa\bar M(U+\log^+|t_0|))$.
A polynomial bounded by $C\max(1,|t_0|)^m$ on $\C^s$ has total degree at most $m$.
So $\deg c_\kappa\le\kappa\bar M$.

$S^{(\ell)}\ne0$ because $g\ne0$: indeed $\varphi^{(\ell)}(\theta)\ne0$ by (D4), and $\mathfrak c^{(\ell)}$ has no zero.
By the Cayley--Hamilton identity, $S^{(\ell)}=\mp g\,(g^{\mu-1}+c_1g^{\mu-2}+\dots+c_{\mu-1})$.
So $\hat C=\mp\mathfrak c^{(\ell)}(g^{\mu-1}+\dots+c_{\mu-1})$.
The evaluation at a point of $\Delta$ is a ring homomorphism $\chi$ with $|\chi(T)|\le|\theta|+1$.
So on $\Delta$ we have $|g|\le\exp(\bar M(U+C))$, $|c_\kappa|\le2^\mu\exp(\kappa\bar M(U+C))$ and $|\mathfrak c^{(\ell)}|\le\exp(\bar MU)$.
Hence $\log|\hat C|\le\mu\bar M(U+C)+\mu\log2+\log\mu\le C'\mu\bar MU$.
\end{proof}

\subsection{Analytic tools}\label{p2:sec:2.4}

The cuts are controlled by a Jensen formula on analytic cycles in $\Delta^\circ$.
To keep every form smooth, the logarithm of the distance to $\theta$ is truncated by a convex function.
The boundary term of the formula is then a measure on a spherical shell, and it is dominated by the pull-backs of uniform measures under the coordinate projections.
This domination lets the boundary term be estimated by norms of $g^{(\ell)}$ to subfields $\Q(T_I)$.

\subsubsection*{Conventions}
We write $d^c=(i/2\pi)(\bar\partial-\partial)$, so that $dd^c=(i/\pi)\partial\bar\partial$.
For a holomorphic function $F$ on a manifold, $dd^c\log|F|=[\operatorname{div}F]$ (the Poincar\'e--Lelong formula \cite{Chirka}), and $(dd^c\log\|x\|)^s=\delta_0$ on $\C^s$.
Positivity of forms is in the sense of Lelong.
A product of positive $(1,1)$-forms is positive.
So $0\le\alpha_m\le\beta_m$ for $1\le m\le k$ implies $\alpha_1\wedge\dots\wedge\alpha_k\le\beta_1\wedge\dots\wedge\beta_k$, by telescoping.
\emph{In this subsection and in Subsections~\ref{p2:sec:2.5}--\ref{p2:sec:2.7} the letter $k$ denotes the dimension of a cycle, $0\le k\le s$.}
It has no relation to the local degree of the transformation $p$.

\subsubsection*{Exhaustion and truncation}
Put $r_0:=R/4$, $x:=T-\theta$, and $\tau:=\log(\|x\|/r_0)$ on $\C^s\setminus\{\theta\}$.
For $q\in\C^s$ put $\lambda_q:=\log(1/|q-\theta|)$.
Since $|x|\le\|x\|$ and $r_0\le1$, we have $\lambda_q\ge-\tau(q)$.
Fix once and for all a smooth convex nondecreasing function $\vartheta\colon\R\to\R$ with $\vartheta(t)=t$ for $t\ge0$, $\vartheta$ constant equal to $c_\vartheta\in(-1,0)$ for $t\le-1$, $0\le\vartheta'\le1$ and $0\le\vartheta''\le2$.
Put $u:=\vartheta(\tau)-\tau$.
Then $u\ge0$, and $u=0$ for $\tau\ge0$.
On the \emph{shell} $\Shell:=\{-1\le\tau\le0\}=\{r_0/e\le\|x\|\le r_0\}$ one has $0\le u\le1$.
For $\tau\le-1$ one has $u=c_\vartheta-\tau\le-\tau$.
The closed ball $\bar B:=\{\tau\le0\}$ lies in $\{|T-\theta|\le R/4\}\subset\Delta^\circ$.

\begin{lemma}[Pointwise]\label{p2:lem:2.3}
On $\C^s\setminus\{\theta\}$ put $\Omega_0:=(i/2\pi)\sum_idx_i\wedge d\bar{x}_i/\|x\|^2$.
\begin{itemize}
\item[(a)] $dd^c\tau+2\,d\tau\wedge d^c\tau=\Omega_0$, and both terms on the left are positive.
So $dd^c\tau\le\Omega_0$ and $d\tau\wedge d^c\tau\le\Omega_0/2$.
\item[(b)] For $k\ge1$: $(dd^c\vartheta(\tau))^k=\vartheta'(\tau)^k(dd^c\tau)^k+\hat\nu_k$, where
$\hat\nu_k:=k\,\vartheta'(\tau)^{k-1}\vartheta''(\tau)\,d\tau\wedge d^c\tau\wedge(dd^c\tau)^{k-1}\ge0$ is supported in $\Shell$.
\item[(c)] $\Omega_0^k=k!\,\|x\|^{-2k}\sum_{|I|=k}\pi_I^*\beta_I$.
Here $\pi_I\colon\C^s\to\C^I$ is the coordinate projection $x\mapsto x_I$, and $\beta_I=\prod_{i\in I}(i/2\pi)dx_i\wedge d\bar{x}_i=\pi^{-k}\cdot(\text{Lebesgue measure of }\C^I)$.
\item[(d)] On $\Shell$: $\hat\nu_k\le k\,\Omega_0^k\le k\,e^{2k}\sum_{|I|=k}\pi_I^*\mathfrak u_I$ and $(dd^c\tau)^k\le e^{2k}\sum_I\pi_I^*\mathfrak u_I$.
Here $\mathfrak u_I:=k!\,\pi^{-k}r_0^{-2k}\,1_{\|x_I\|\le r_0}\cdot\Leb$ is the uniform probability measure on the ball of radius $r_0$ in $\C^I$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Put $L:=\log\|x\|^2$, so that $\tau=L/2-\log r_0$.
Then $dd^c\tau=(i/2\pi)\partial\bar\partial L$ and $d\tau\wedge d^c\tau=(i/\pi)\partial\tau\wedge\bar\partial\tau=(i/4\pi)\partial L\wedge\bar\partial L$.
Moreover
\[
i\partial\bar\partial L=\frac{i\partial\bar\partial\|x\|^2}{\|x\|^2}-\frac{i\partial\|x\|^2\wedge\bar\partial\|x\|^2}{\|x\|^4}=\frac{i\sum_idx_i\wedge d\bar{x}_i}{\|x\|^2}-i\partial L\wedge\bar\partial L.
\]
This is the identity.
The function $\tau$ is plurisubharmonic, and $i\partial\tau\wedge\bar\partial\tau\ge0$.

(b) $dd^c\vartheta(\tau)=\vartheta'dd^c\tau+\vartheta''d\tau\wedge d^c\tau$, and $(d\tau\wedge d^c\tau)^2=0$.

(c) The forms $\omega_i=(i/2\pi)dx_i\wedge d\bar{x}_i/\|x\|^2$ satisfy $\omega_i^2=0$.

(d) By (a), $d\tau\wedge d^c\tau\wedge(dd^c\tau)^{k-1}\le\Omega_0^k/2$.
Also $\vartheta'\le1$ and $\vartheta''\le2$.
On $\Shell$ one has $\|x\|^{-2k}\le e^{2k}r_0^{-2k}$ and $\|x_I\|\le r_0$.
The unit ball of $\C^k$ has volume $\pi^k/k!$.
\end{proof}

\begin{definition}[Analytic chains]\label{p2:def:chain}
A \emph{$k$-chain} in $\Delta^\circ$ is a locally finite family $(X_a,\nu_a)_a$ of connected normal complex spaces $X_a$ of dimension $k$ with finite holomorphic maps $\nu_a\colon X_a\to\Delta^\circ$.
Its current is $[\Gamma]:=\sum_a\nu_{a*}[X_a]$, that is $\langle[\Gamma],\omega\rangle=\sum_a\int_{X_a^{\mathrm{reg}}}\nu_a^*\omega$.
We put $\supp\Gamma:=\bigcup_a\nu_a(X_a)$.
For $k=0$ the $X_a$ are points.
\end{definition}

Each $\nu_{a*}[X_a]$ is a positive integer multiple of the integration current of the irreducible analytic set $\nu_a(X_a)$.
It is therefore closed and positive, by Lelong's theorem \cite{Chirka}.

\begin{lemma}[Lelong--Jensen formula, smooth form]\label{p2:lem:2.4}
Let $1\le k\le s-1$, let $(X_a,\nu_a)$ be a $k$-chain in $\Delta^\circ$ with $\theta\notin\supp\Gamma$, and let $F$ be holomorphic on $\Delta^\circ$ with $F\circ\nu_a\not\equiv0$ for every $a$.
Write $\operatorname{div}(F\circ\nu_a)=\sum_Em_EE$, where $E$ runs over the irreducible components of the zero set of $F\circ\nu_a$ in $X_a$ and $m_E$ is the order of $F\circ\nu_a$ along $E$.
Put $V:=\log|F|$ and $\Theta_k:=\sum_{a+b=k-1}(dd^c\vartheta(\tau))^a\wedge(dd^c\tau)^b$.
Then
\begin{equation}\label{p2:eq:2.2}
\sum_a\sum_{E\subset X_a}m_E\int_E\nu_a^*(u\,\Theta_k)=\int_\Gamma V\,\hat\nu_k-\int_\Gamma V\,(1-\vartheta'(\tau)^k)\,(dd^c\tau)^k,
\end{equation}
and, in the case $F=1$,
\begin{equation}\label{p2:eq:2.3}
\int_\Gamma(1-\vartheta'(\tau)^k)\,(dd^c\tau)^k=\int_\Gamma\hat\nu_k=:\nu_k(\Gamma).
\end{equation}
All integrals over $\Gamma$ are sums over $a$ of integrals over $X_a^{\mathrm{reg}}$ of $\nu_a^*(\cdot)$.
On $X_a^{\mathrm{reg}}$ the function $V\circ\nu_a$ is locally integrable against smooth forms.
\end{lemma}

\begin{proof}
The form $\Theta_k$ is smooth, real and $d$-closed on $\C^s\setminus\{\theta\}$, since each factor is $dd^c$ of a function.
Hence it is also $d^c$-closed.
By telescoping, $dd^cu\wedge\Theta_k=(dd^c\vartheta(\tau))^k-(dd^c\tau)^k$.
The set $\supp\Gamma$ is closed in $\Delta^\circ$ and misses a ball about $\theta$.
Multiply $u$ by a cut-off function that vanishes near $\theta$ and equals $1$ off that ball.
Then $u\Theta_k$ is a smooth form with compact support in $\Delta^\circ$, because $u=0$ off $\bar B$.
Near $\supp\Gamma$ we have $dd^c(u\Theta_k)=dd^cu\wedge\Theta_k$.

For $\varepsilon>0$ the function $V_\varepsilon:=\frac12\log(|F|^2+\varepsilon^2)$ is smooth and plurisubharmonic.
So $dd^c(V_\varepsilon[\Gamma])=dd^cV_\varepsilon\wedge[\Gamma]\ge0$.
By the definition of the derivative of a current, $\langle dd^c(V_\varepsilon[\Gamma]),u\Theta_k\rangle=\langle V_\varepsilon[\Gamma],dd^cu\wedge\Theta_k\rangle$.
As $\varepsilon\to0$, $V_\varepsilon$ decreases to $V$.
The function $V$ is locally integrable on each analytic set $\nu_a(X_a)$ for the area measure, since $F\not\equiv0$ on it (Lelong \cite{Chirka}).
So $V_\varepsilon[\Gamma]\to V[\Gamma]$ weakly.
The right side tends to the right side of \eqref{p2:eq:2.2}, by Lemma~\ref{p2:lem:2.3}(b).
Also $dd^c(V_\varepsilon[\Gamma])\to dd^c(V[\Gamma])$ weakly.
It remains to show
\begin{equation}\label{p2:eq:2.4}
dd^c(V[\Gamma])=\sum_a\sum_Em_E\,\nu_{a*}[E].
\end{equation}
The left side is a weak limit of positive closed currents.
So it is positive and closed, hence normal.
The right side is positive and closed.
Both have bidimension $(k-1,k-1)$.
Both are supported in the analytic set $A:=\bigcup_a\nu_a(Z(F\circ\nu_a))$, which has pure dimension $k-1$.
Let $A'\subset A$ be the image of those points of the sets $Z(F\circ\nu_a)$ that are singular on $X_a$ or singular on $Z(F\circ\nu_a)_{\mathrm{red}}$.
Since $X_a$ is normal, $A'$ is analytic of dimension at most $k-2$.
Take a test form $\omega$ supported in a small ball about a point of $A\setminus A'$.
Then $\nu_a^{-1}(\supp\omega)$ is a finite union of compact sets in coordinate charts of $X_a^{\mathrm{reg}}$ in which $F\circ\nu_a=\sigma^{m_E}\cdot(\text{unit})$, with $\sigma$ a coordinate.
There the Poincar\'e--Lelong formula on a manifold gives
$\langle dd^c(V[\Gamma]),\omega\rangle=\sum_a\int_{X_a^{\mathrm{reg}}}\log|F\circ\nu_a|\,dd^c(\nu_a^*\omega)=\sum m_E\int_E\nu_a^*\omega$.
So the two sides of \eqref{p2:eq:2.4} agree off $A'$.
Their difference is a normal current of bidimension $(k-1,k-1)$, that is, of real dimension $2k-2$, supported in an analytic set of complex dimension at most $k-2$.
Such a set has vanishing $(2k-2)$-dimensional Hausdorff measure.
By the support theorem \cite[4.1.20]{Federer69}, a normal current of dimension $m$ whose support has vanishing $m$-dimensional Hausdorff measure is zero.
So the difference is zero.

For \eqref{p2:eq:2.3}, take $F=1$ and $V=0$ in the same computation, with $dd^c(1\cdot[\Gamma])=0$.
This gives $\int_\Gamma[(dd^c\vartheta(\tau))^k-(dd^c\tau)^k]=0$.
Then apply Lemma~\ref{p2:lem:2.3}(b).
\end{proof}

When $k=s$ the chain is $\Delta^\circ$ itself, $\theta$ lies on it, and the formula takes the classical form with the value at the center.

\begin{lemma}[The case $k=s$]\label{p2:lem:2.4prime}
Let $F$ be holomorphic on $\Delta^\circ$ with $F(\theta)\ne0$ and $\operatorname{div}F=\sum_Em_EE$ in $\Delta^\circ$.
Then
\[
\sum_Em_E\int_Eu\,\Theta_s=\int\log|F|\,\hat\nu_s-\log|F(\theta)|.
\]
Moreover $\hat\nu_s=(dd^c\vartheta(\tau))^s$ is a smooth probability measure on $\Shell$, invariant under the unitary group about $\theta$.
\end{lemma}

\begin{proof}
For $\varepsilon>0$ put $\tau_\varepsilon:=\frac12\log((\|x\|^2+\varepsilon^2)/r_0^2)$, which is smooth and plurisubharmonic on $\C^s$.
Put $u_\varepsilon:=\vartheta(\tau_\varepsilon)-\tau_\varepsilon$, which is smooth and supported in $\bar B$, and let $\Theta_{s,\varepsilon}$ be the corresponding form.
Argue as in Lemma~\ref{p2:lem:2.4}, now with the manifold $\Delta^\circ$ itself and the Poincar\'e--Lelong formula on it.
With $V:=\log|F|$ this gives $\sum m_E\int_Eu_\varepsilon\Theta_{s,\varepsilon}=\int V\,[(dd^c\vartheta(\tau_\varepsilon))^s-(dd^c\tau_\varepsilon)^s]$.
Let $\varepsilon\to0$.
On compact sets not containing $\theta$ all forms converge in $C^\infty$.
Near $\theta$ we have $\vartheta(\tau_\varepsilon)=c_\vartheta=\vartheta(\tau)$.
The form $(dd^c\tau_\varepsilon)^s$ is the image under $x\mapsto\varepsilon x$ of the Fubini--Study volume form $(dd^c\frac12\log(1+\|x\|^2))^s$, a positive form of total mass $1$ on $\C^s$.
So it tends to $\delta_\theta$, and it tends to $0$ uniformly in $C^0$ on compact sets not containing $\theta$.
The function $V$ is continuous near $\theta$ and locally integrable.
This gives the formula.
Finally $(dd^c\vartheta(\tau))^s=\hat\nu_s$, because $(dd^c\tau)^s=0$ off $\theta$ and $\vartheta'=0$ near $\theta$.
The mass of $\hat\nu_s$ is $\int s\,\vartheta'^{\,s-1}\vartheta''(\tau)\,d\tau=1$, because $d^c\tau\wedge(dd^c\tau)^{s-1}$ induces the invariant probability measure on every sphere about $\theta$.
\end{proof}

\begin{lemma}[Domination of the boundary measure by coordinate projections]\label{p2:lem:2.5}
In the situation of Lemma~\ref{p2:lem:2.4}, for every measurable $h\ge0$ on $\Shell$,
\[
\int_\Gamma h\,\hat\nu_k\le k\,e^{2k}\sum_{|I|=k}\int_{\C^I}\Bigl(\sum_a\sum_{\substack{y\in X_a:\ \nu_a(y)\in\Shell,\\ \pi_I(\nu_a(y))=\theta_I+z}}h(\nu_a(y))\Bigr)\,d\mathfrak u_I(z).
\]
If $\pi_I\circ\nu_a$ has rank less than $k$ everywhere on $X_a$, the chain member $a$ contributes nothing to the $I$-th term.
The same holds with $h\,(dd^c\tau)^k$ restricted to $\Shell$ on the left and the factor $e^{2k}$.
It also holds with $h\,\Omega_0^k$ restricted to $\Shell$ and the factor $k!\,e^{2k}$.
(This last factor is a safe over-bound: by Lemma~\ref{p2:lem:2.3}(c) and the definition of $\mathfrak u_I$ the factor $e^{2k}$ suffices.)
\end{lemma}

\begin{proof}
By Lemma~\ref{p2:lem:2.3}(c),(d), pulled back to $X_a^{\mathrm{reg}}$, we have $\nu_a^*\hat\nu_k\le k\,e^{2k}\sum_I(\pi_I\circ\nu_a)^*\mathfrak u_I$ as positive forms of top degree on $\Shell$.
Likewise $\nu_a^*\Omega_0^k\le k!\,e^{2k}\sum_I(\pi_I\circ\nu_a)^*\mathfrak u_I$.
Let $G$ be a holomorphic map between complex manifolds of the same dimension $k$ and $\varrho$ a nonnegative density.
Then $\int h\,G^*(\varrho\beta)=\int\varrho(z)\bigl(\sum_{y\in G^{-1}(z)}h(y)\bigr)\beta(z)$.
This is the area formula \cite[3.2.3]{Federer69}.
The Jacobian determinant of $G$ as a real map is $|\det G'|^2\ge0$.
Moreover $G^*\beta=0$ where the rank of $G$ is less than $k$.
The image of the singular set of $X_a$, of dimension at most $k-2$, has measure zero.
\end{proof}

The last tool bounds from below the mean of $\log|P|$ for an integer polynomial $P$ over these measures.
It is what makes an integer norm useful on average over the shell.

\begin{lemma}[Mean of an integer polynomial]\label{p2:lem:2.6}
Let $P\in\Z[T_1,\dots,T_k]\setminus\{0\}$ have total degree $\delta$.
Let $c\in\C^k$, and let $m$ be a probability measure on $\{z\in\C^k:|z_i|\le1\text{ for all }i\}$ invariant under $z\mapsto(e^{i\psi_1}z_1,\dots,e^{i\psi_k}z_k)$.
Then
\[
\int\log|P(c+z)|\,dm(z)\ge\delta\int\log\min_i|z_i|\,dm(z).
\]
For $m=\mathfrak u_I$ and $0<r_0\le1$: $\int\log|P(c+z)|\,d\mathfrak u_I\ge-\delta(\log(1/r_0)+C_k')$, where $C_k':=k\int_{\|z\|\le1}\log(1/|z_1|)\,k!\,\pi^{-k}\,d\Leb<\infty$.
For $m=\hat\nu_s$, in the coordinates $x$: $\int\log|P(c+x)|\,\hat\nu_s\ge-\delta(\log(e/r_0)+C_s'')$.
\end{lemma}

\begin{proof}
It suffices to treat the Haar measure of a polycircle $|z_i|=\rho_i$ with $0<\rho_i\le1$.
Put $Q(\zeta):=P(c+\rho\zeta)$, where $\rho\zeta=(\rho_i\zeta_i)$ and $\zeta$ runs over the unit torus.
Let $P_\delta\ne0$ be the homogeneous part of $P$ of degree $\delta$.
For fixed $\zeta$, $\lambda\mapsto Q(\lambda\zeta)$ is a polynomial of degree at most $\delta$ in $\lambda$, whose coefficient of $\lambda^\delta$ is $P_\delta(\rho\zeta)$.
By Jensen's formula \cite{Ransford}, the mean of $\log|Q(\lambda\zeta)|$ over $|\lambda|=1$ is at least $\log|P_\delta(\rho\zeta)|$ whenever $P_\delta(\rho\zeta)\ne0$.
Average over $\zeta$.
Haar measure is invariant under $\zeta\mapsto\lambda\zeta$.
So the mean of $\log|Q|$ over the torus is at least the logarithmic Mahler measure of $P_\delta(\rho_1z_1,\dots,\rho_kz_k)$.
The Mahler measure of a nonzero polynomial is at least the absolute value of the coefficient of its lexicographically leading monomial, by Jensen's formula in one variable at a time.
That coefficient is $a_\nu\rho^\nu$ with $a_\nu\in\Z\setminus\{0\}$ and $|\nu|=\delta$.
So its logarithm is at least $\delta\log\min_i\rho_i$.
For $\mathfrak u_I$, scale by $r_0$.
For $\hat\nu_s$, use $\|x\|\ge r_0/e$ on $\Shell$ and the integrability of $\log(\|x\|/|x_i|)$ on the sphere.
\end{proof}

\subsection{Fields with coordinates: weight, norms, arithmetic B\'ezout}\label{p2:sec:2.5}

Each cut produces a cycle whose function field is a finitely generated field of lower transcendence degree, still carrying the images of the coordinates $T_l$.
The arithmetic size of such a cycle is measured by a weight built from the degrees over the subfields $\Q(T_I)$ and from the relations among the coordinates.
The arithmetic B\'ezout inequality of this subsection says that cutting by $g^{(\ell)}$ multiplies the weight by at most a constant times $\bar M_\ell$.

\begin{definition}[Coordinatized fields and their weight]\label{p2:def:weight}
A \emph{coordinatized field} of dimension $k$ ($0\le k\le s$) is a finitely generated field $\kappa$ of transcendence degree $k$ over $\Q$ together with a ring homomorphism $\varrho\colon\Aw\to\kappa$.
We write again $T_l$, $\bar g^{(\ell)}$, and so on, for the images under $\varrho$.
For $I\subset\{1,\dots,s\}$ the \emph{rank} of $I$ is the transcendence degree of $\Q(T_I)\subset\kappa$.
We assume that the full set has rank $k$, so that $\kappa$ is finite over $\Q(T_1,\dots,T_s)$.
A \emph{basis} is a $k$-subset of rank $k$.
For a basis $I$ put $d_I:=[\kappa:\Q(T_I)]$.
For a $(k+1)$-subset $J$ of rank $k$, the ideal of relations of $T_J$ in $\Q[T_J]$ is a prime of height one.
It is generated by an irreducible primitive polynomial $A_J\in\Z[T_J]$, unique up to sign.
Put $f_J:=[\kappa:\Q(T_J)]$.
The \emph{weight} of $\kappa$ is
\[
\tw(\kappa):=\sum_{I\text{ basis}}d_I\,U+\sum_{J:\ |J|=k+1,\ \text{rank }k}f_J\,(\deg A_J\cdot U+\log M(A_J)).
\]
\end{definition}

\begin{example}\label{p2:ex:weight}
For $\kappa=\Lw$ ($k=s$, $\varrho$ the inclusion) there is one basis and no $J$, and $\tw(\Lw)=\mu U$.
For $k=0$ and $\kappa$ a number field, the only basis is $\emptyset$ with $d_\emptyset=[\kappa:\Q]$.
Then $J=\{l\}$, $A_J$ is the minimal polynomial of $T_l$ over $\Z$, $f_J\deg A_J=[\kappa:\Q]$ and $\log M(A_J)=\deg A_J\cdot h(T_l)$.
So $\tw(\kappa)=[\kappa:\Q]\,((s+1)U+\sum_lh(T_l))$.
\end{example}

If $I$ is a basis and $l\notin I$, then $J=I\cup\{l\}$ has rank $k$ and $d_I=f_J\deg_{T_l}A_J$.
We write $A_{I,l}:=A_J$ and $f_{I,l}:=f_J$, and $\lc_{I,l}\in\Z[T_I]$ for the leading coefficient of $A_J$ in $T_l$.
So $d_IU\le\tw(\kappa)$ always, and $\sum_Id_I\le\tw(\kappa)/U$.

By Lemma~\ref{p2:lem:2.2}, $\bar g=\bar g^{(\ell)}$ satisfies in $\kappa$ the monic equation
\begin{equation}\label{p2:eq:2.5}
\bar g^\mu+\sum_{\kappa'=1}^{\mu}c_{\kappa'}(T)\,\bar g^{\mu-\kappa'}=0,\qquad c_{\kappa'}\in\Z[T],\quad\deg c_{\kappa'}\le\kappa'\bar M_\ell.
\end{equation}

The following facts on extensions of discrete valuations are standard.

\begin{lemma}[Valuations]\label{p2:lem:2.7}
Let $F_0$ be a field of characteristic $0$ with a discrete valuation $v_0$ with value group $\Z$, and let $\kappa/F_0$ be finite.
For each extension $v'$ of $v_0$ to $\kappa$, normalized with value group $\Z$, let $f(v')$ be its residue degree.
\begin{itemize}
\item[(a)] $v_0(N_{\kappa/F_0}(h))=\sum_{v'}f(v')\,v'(h)$ for $h\in\kappa^\times$.
\item[(b)] Let $\xi\in\kappa$ have minimal polynomial $A(X)=\sum_ma_mX^m\in F_0[X]$ of degree $\delta$, and put $f':=[\kappa:F_0(\xi)]$.
Then $\sum_{v'}f(v')\max(0,-v'(\xi))=f'\,(v_0(a_\delta)-\min_mv_0(a_m))$.
\end{itemize}
\end{lemma}

\begin{proof}
Let $\bar v$ be the extension of $v_0$ to an algebraic closure of the completion of $F_0$.
Each of the $[\kappa:F_0]$ embeddings $\epsilon$ of $\kappa$ over $F_0$ induces $\bar v\circ\epsilon=v'/e(v')$ for one $v'$.
Exactly $e(v')f(v')$ embeddings induce $v'$.
So $\sum_\epsilon\bar v(\epsilon h)=\sum_{v'}f(v')v'(h)$, and the left side is $v_0(N(h))$.
For (b), $\sum_\epsilon\max(0,-\bar v(\epsilon\xi))=f'\sum_{\xi_m}\max(0,-\bar v(\xi_m))$, the sum over the roots $\xi_m$ of $A$.
By Gauss's lemma, that is the multiplicativity of the Gauss valuation, $\min_mv_0(a_m)=v_0(a_\delta)+\sum_m\min(0,\bar v(\xi_m))$.
\end{proof}

The next lemma replaces the norm of Lemma~\ref{p2:lem:2.2} on a cycle of lower dimension.
On a coordinatized field the coordinates outside a basis $I$ are only algebraic over $\Q(T_I)$.
Their leading coefficients must be cleared, and this is the role of the factors $\lc_{I,l}$.

\begin{lemma}[Norm to $\Q(T_I)$]\label{p2:lem:2.8}
Let $\kappa$ be a coordinatized field of dimension $k$, $I$ a basis, $\ell_0\le\ell\le D$, $\bar M=\bar M_\ell$, and $\bar g=\bar g^{(\ell)}\ne0$.
Put
\[
S^{(I)}:=\prod_{l\notin I}\lc_{I,l}^{\bar Mf_{I,l}}\cdot N_{\kappa/\Q(T_I)}(\bar g).
\]
\begin{itemize}
\item[(a)] $S^{(I)}\in\Z[T_I]\setminus\{0\}$.
\item[(b)] For every $t_0\in\C^I$,
\[
\log|S^{(I)}(t_0)|\le\mathfrak B_I(t_0):=\bar M\Bigl[d_I(U+\log^+|t_0|)+\sum_{l\notin I}f_{I,l}\,(\log\|A_{I,l}\|_1+\deg A_{I,l}\cdot\log^+|t_0|)\Bigr].
\]
\item[(c)] $\deg S^{(I)}\cdot U+\log\|S^{(I)}\|_1\le C_4\bar M\tw(\kappa)$, and $\mathfrak B_I(t_0)\le C_4\bar M\tw(\kappa)$ for $|t_0|\le|\theta|+1$.
\item[(d)] Let $t_0\in\C^I$ have algebraically independent coordinates, and let $\epsilon^{(1)},\dots,\epsilon^{(m)}$ be distinct field embeddings $\kappa\to\C$ with $\epsilon(T_I)=t_0$.
Then
\[
\sum_{\mu'\le m}\log|\epsilon^{(\mu')}(\bar g)|\ge\log|S^{(I)}(t_0)|-\mathfrak B_I(t_0).
\]
\item[(e)] Let $v_0$ be a discrete valuation of $\Q(T_I)$ that is nonnegative on $\Z[T_I]$: either $v_P$ for an irreducible $P\in\Z[T_I]$, or the Gauss valuation of a prime number.
Then $v_0(S^{(I)})\ge\sum_{v'|v_0,\ v'(T_l)\ge0\ \forall l}f(v')\,v'(\bar g)$, and each term of the sum is nonnegative.
\end{itemize}
For $k=s$ ($\kappa=\Lw$ and $I$ everything) there are no factors $\lc$, $S^{(I)}=S^{(\ell)}$ and $\mathfrak B=\bar M\mu(U+\log^+|t_0|)$.
\end{lemma}

\begin{proof}
(e) Let $v'$ extend $v_0$.
Put $p(v'):=\max(0,\max_{l\notin I}(-v'(T_l)))$.
By \eqref{p2:eq:2.5} and $v'\ge0$ on $\Z[T_I]$ we have
\[
v'(c_{\kappa'}(T))\ge-\kappa'\bar Mp(v').
\]
Hence $v'(\bar g)\ge-\bar Mp(v')\ge-\bar M\sum_{l\notin I}\max(0,-v'(T_l))$.
Otherwise the term $\bar g^\mu$ of \eqref{p2:eq:2.5} would have strictly smaller valuation than all the others.
The polynomial $A_{I,l}$ is primitive and irreducible.
So, as a polynomial in $T_l$ over $\Z[T_I]$, the minimum of $v_0$ over its coefficients is $0$.
Lemma~\ref{p2:lem:2.7}(b) then gives $\sum_{v'}f(v')\max(0,-v'(T_l))=f_{I,l}\,v_0(\lc_{I,l})$.
With Lemma~\ref{p2:lem:2.7}(a),
\[
v_0(S^{(I)})=\sum_{v'|v_0}f(v')\Bigl[v'(\bar g)+\bar M\sum_{l\notin I}\max(0,-v'(T_l))\Bigr].
\]
Every bracket is nonnegative.
Where all $v'(T_l)\ge0$ the bracket is $v'(\bar g)$, which is therefore nonnegative.

(a) By (e), $v_P(S^{(I)})\ge0$ for every irreducible $P$, and the Gauss valuation of every prime number is nonnegative on $S^{(I)}$.
The ring $\Z[T_I]$ is factorial.
So $S^{(I)}\in\Z[T_I]$, and $S^{(I)}\ne0$ since $\bar g\ne0$.

(b) Let $\bar\Omega$ be an algebraic closure of $\Q(T_I)$, and let $\epsilon_1,\dots,\epsilon_{d_I}$ be the embeddings of $\kappa$ in $\bar\Omega$ over $\Q(T_I)$.
Put $\lc_I:=\prod_l\lc_{I,l}$, and let $\OO$ be the integral closure of $\Z[T_I,1/\lc_I]$ in $\bar\Omega$.
The ring $\varrho(\Aw)$ is integral over $\Z[T_1,\dots,T_s]$, and $\lc_{I,l}T_l$ is integral over $\Z[T_I]$.
So $\epsilon_m(\varrho(\Aw))\subset\OO$.
For $t_0$ with $\lc_I(t_0)\ne0$, extend $T_I\mapsto t_0$ to a ring homomorphism $\mathrm{sp}\colon\OO\to\C$, by the lying-over fact recalled in the proof of Lemma~\ref{p2:lem:2.2} \cite[Tag~00GQ]{Stacks}.
Then $\chi_m:=\mathrm{sp}\circ\epsilon_m\circ\varrho$ are ring homomorphisms $\Aw\to\C$.
Since $\prod_m(X-\epsilon_m(T_l))=(A_{I,l}(T_I,X)/\lc_{I,l})^{f_{I,l}}$, the numbers $\chi_m(T_l)$ are the roots of $A_{I,l}(t_0,\cdot)$, each counted $f_{I,l}$ times its multiplicity.
The norm $N(\bar g)=\prod_m\epsilon_m(\bar g)$ lies in the integrally closed ring $\Z[T_I,1/\lc_I]$, and its value at $t_0$ is $\prod_m\chi_m(g)$.
By (D5), $\log|\chi_m(g)|\le b_m:=\bar M(U+\log^+|t_0|+\sum_{l\notin I}\log^+|\chi_m(T_l)|)$, and $b_m\ge0$.
Moreover
\begin{align*}
\sum_m\log^+|\chi_m(T_l)|&=f_{I,l}\bigl(\log M(A_{I,l}(t_0,\cdot))-\log|\lc_{I,l}(t_0)|\bigr)\\
&\le f_{I,l}\bigl(\log\|A_{I,l}\|_1+\deg A_{I,l}\cdot\log^+|t_0|-\log|\lc_{I,l}(t_0)|\bigr).
\end{align*}
The powers of $\lc_{I,l}(t_0)$ cancel exactly:
\begin{equation}\label{p2:eq:2.6}
\begin{gathered}
\log|S^{(I)}(t_0)|=\sum_l\bar Mf_{I,l}\log|\lc_{I,l}(t_0)|+\sum_m\log|\chi_m(g)|,\\
\sum_l\bar Mf_{I,l}\log|\lc_{I,l}(t_0)|+\sum_mb_m\le\mathfrak B_I(t_0).
\end{gathered}
\end{equation}
This is (b) off $\{\lc_I=0\}$, hence everywhere by continuity.

(c) By (b), $\deg S^{(I)}\le\bar M(d_I+\sum_lf_{I,l}\deg A_{I,l})$.
Also $\log\|S^{(I)}\|_1\le k\log(\deg S^{(I)}+1)+(\text{the maximum over the unit torus})\le k\deg S^{(I)}+\bar M[d_IU+\sum_lf_{I,l}\log\|A_{I,l}\|_1]$.
We use Mahler's inequality $\|A\|_1\le2^{\,d_1+\dots+d_v}M(A)$ for a polynomial $A$ in $v$ variables with degree $d_i$ in the $i$-th variable \cite[inequality~(4)]{Mahler62}.
For $A=A_{I,l}$, a polynomial in the $k+1$ variables $(T_I,X)$, it gives $\log\|A\|_1\le C_k(\deg A+1)+\log M(A)$ with $C_k:=(k+1)\log2$, a constant depending only on $k$.
We also use $d_I\le f_{I,l}\deg A_{I,l}$ and $U\ge1$.
This gives the bound $C_4\bar M\tw(\kappa)$ for a suitable constant $C_4$.
The same holds for $\mathfrak B_I(t_0)$ when $|t_0|\le|\theta|+1$.

(d) We have $\lc_I(t_0)\ne0$.
The map $T_I\mapsto t_0$ is a field embedding of $\Q(T_I)$.
Fix an extension $\mathrm{sp}_0\colon\bar\Omega\to\C$ and put $\mathrm{sp}:=\mathrm{sp}_0|_\OO$.
Every embedding of $\kappa$ above $T_I\mapsto t_0$ is $\mathrm{sp}_0\circ\epsilon_m$ for exactly one $m$.
So the $\epsilon^{(\mu')}$ are $\chi$-maps for distinct indices $m_{\mu'}$, that is $\epsilon^{(\mu')}\circ\varrho=\chi_{m_{\mu'}}$.
In \eqref{p2:eq:2.6} keep the true values for the indices $m_{\mu'}$, bound the other terms by $b_m$, and add the nonnegative numbers $b_{m_{\mu'}}$.
\end{proof}

The other sheets enter only through the bounds $b_m\ge0$.
A small value of $g$ on another sheet makes (d) weaker, never false.

\begin{lemma}[Arithmetic B\'ezout by coordinate projections]\label{p2:lem:2.9}
Let $\kappa$, $\ell$, $\bar M$ and $\bar g\ne0$ be as in Lemma~\ref{p2:lem:2.8}, and let $1\le k\le s$.
Let $\Vw$ be a set of discrete valuations $v$ of $\kappa$, normalized, with $v(T_l)\ge0$ for all $l$ and $v(\bar g)>0$, whose residue field $\kappa_v$ has transcendence degree $k-1$ over $\Q$ and in which some $(k-1)$-subset $I'$ of the $T_l$ is algebraically independent.
Each $\kappa_v$ is then a coordinatized field of dimension $k-1$, finite over $\Q(T_1,\dots,T_s)$, with $\varrho_v:=\text{residue}\circ\varrho$.
(The ring $\Aw$ is integral over $\Z[T]$, so $\varrho(\Aw)$ lies in the valuation ring.)
Then
\[
\sum_{v\in\Vw}v(\bar g)\,\tw(\kappa_v)\le C_5\bar M\tw(\kappa).
\]
\end{lemma}

\begin{proof}
First, $\kappa_v$ is finite over the image of $\Q(T)$, hence finitely generated.
Indeed, $I'$ is independent in $\kappa$, since a relation in $\kappa$ would hold in $\kappa_v$.
So $I'\subset I$ for a basis $I$ of $\kappa$.
The restriction $v_0$ of $v$ to $\Q(T_I)$ is nonnegative on $\Q[T_I]$.
The polynomials of positive valuation form a prime $\mathfrak p$ with $\Q[T_{I'}]\cap\mathfrak p=0$, so $\mathfrak p$ has height at most $1$.
Moreover $\mathfrak p\ne0$, since otherwise $\Q(T_I)\subset\kappa_v$ would have transcendence degree $k$.
So $\mathfrak p=(P)$.
The valuation ring of $v_0$ dominates the discrete valuation ring $\Q[T_I]_{(P)}$ and therefore equals it.
Its residue field $\Frac(\Q[T_I]/(P))$ is finite over $\Q(T_{I'})$.
The field $\kappa_v$ is finite over this residue field, of degree at most $d_I$.
So the full set has rank $k-1$ in $\kappa_v$.

For a basis $I'$ of $\kappa_v$ and $J'=I'\cup\{l\}$ one has $d_{I'}(\kappa_v)U\le f_{J'}(\kappa_v)\deg A^v_{J'}\cdot U$.
So it suffices to bound, for each $k$-subset $J'$ of $\{1,\dots,s\}$, the sum
\[
\Sigma_{J'}:=\sum_{v\in\Vw:\ J'\text{ has rank }k-1\text{ in }\kappa_v}v(\bar g)\,f_{J'}(v)\,(\deg A^v_{J'}\cdot U+\log M(A^v_{J'})),
\]
where $A^v_{J'}$ and $f_{J'}(v)$ are formed in $\kappa_v$.
The rank of $J'$ in $\kappa$ is at least its rank in $\kappa_v$.
There are two cases.

\emph{Case (a): $J'=I$ is a basis of $\kappa$.}
For $v$ in the sum, the polynomials in $T_I$ of positive valuation form the prime ideal $(A^v_I)$ of height one.
So $v$ restricted to $\Q(T_I)$ dominates, hence is equivalent to, $v_P$ with $P=A^v_I$.
Moreover $f(v|v_P)=[\kappa_v:\Frac(\Q[T_I]/(P))]=f_I(v)$.
By Lemma~\ref{p2:lem:2.8}(e), $\sum_{v|v_P}f(v|v_P)\,v(\bar g)\le v_P(S^{(I)})$.
Degrees add and Mahler measures multiply over the factorization of $S^{(I)}$ in $\Z[T_I]$.
Also $M\ge1$ on $\Z[T_I]\setminus\{0\}$ and $M\le\|\cdot\|_1$ \cite[Section~1.6]{BombieriGubler}, \cite[inequality~(5)]{Mahler62}.
So $\Sigma_I\le\sum_Pv_P(S^{(I)})(\deg P\cdot U+\log M(P))\le\deg S^{(I)}\cdot U+\log\|S^{(I)}\|_1\le C_4\bar M\tw(\kappa)$.

\emph{Case (b): $J'$ has rank $k-1$ in $\kappa$.}
Let $A'\in\Z[T_{J'}]$ be the irreducible relation of $T_{J'}$ in $\kappa$, and put $E:=\Q(T_{J'})\subset\kappa$.
The relation holds in $\kappa_v$, so $A^v_{J'}=\pm A'$.
Every $v$ in the sum is trivial on $E$, and $f_{J'}(v)=[\kappa_v:E]$.
The field $\kappa$ is a function field in one variable over $E$.
For every discrete valuation $v'$ of $\kappa$ trivial on $E$, \eqref{p2:eq:2.5} gives $v'(\bar g)\ge-\bar M\max_m\max(0,-v'(T_m))$.
We use the product formula $\sum_{v'}[\kappa_{v'}:E]\,v'(\bar g)=0$ and the degree of the pole divisor of a transcendental element.
They give
\begin{align*}
\sum_{v\text{ in the sum}}v(\bar g)\,[\kappa_v:E]&\le\bar M\sum_m\sum_{v'}[\kappa_{v'}:E]\max(0,-v'(T_m))\\
&=\bar M\sum_{m:\ T_m\text{ transcendental over }E}[\kappa:E(T_m)].
\end{align*}
(An element $T_m$ algebraic over $E$ has no pole.)
For such $m$ the set $J'\cup\{m\}$ has rank $k$.
Moreover $A_{J'\cup\{m\}}=\pm A'$, because the relation ideal of $T_{J'\cup\{m\}}$ is a prime of height one containing the irreducible $A'$.
Also $[\kappa:E(T_m)]=f_{J'\cup\{m\}}$.
So $\Sigma_{J'}\le\bar M\sum_mf_{J'\cup\{m\}}(\deg A_{J'\cup\{m\}}\cdot U+\log M(A_{J'\cup\{m\}}))\le\bar M\tw(\kappa)$.

There are at most $2^s$ sets $J'$.
\end{proof}

\subsection{Marked cycles}\label{p2:sec:2.6}

A cut produces an analytic cycle in $\Delta^\circ$ together with an algebraic description of its function field.
The two must stay linked: the evaluation maps at the points of the cycle over a generic value of the coordinates must be distinct field embeddings.
This separation property is what lets the norms of Lemma~\ref{p2:lem:2.8} bound sums of values over the points of a fiber.
A level datum is fixed throughout this subsection, and $k$ denotes the dimension of a cycle.

\begin{definition}[Marked cycles]\label{p2:def:marked}
A \emph{marked $k$-cycle} ($0\le k\le s$) is a datum $\Mw=(\kappa,\varrho;(X_a,\nu_a,\iota_a)_a)$.
Here $(\kappa,\varrho)$ is a coordinatized field of dimension $k$, $(X_a,\nu_a)$ is a $k$-chain in $\Delta^\circ$, and $\iota_a\colon\kappa\to\Mer(X_a)$ are field embeddings with $\iota_a(\varrho(h))=h\circ\nu_a$ for $h\in\Aw$.
The following separation condition is required.
\begin{itemize}
\item[(Sep)] For every basis $I$ of $\kappa$ there is a Lebesgue-null set $N_I\subset\C^I$ with the following property.
For $t_0\notin N_I$ the coordinates of $t_0$ are algebraically independent over $\Q$, and the evaluation maps $\ev_y\colon\kappa\to\C$ at the points $y$ of the disjoint union $\bigsqcup_aX_a$ with $T_I(\nu_a(y))=t_0$ are pairwise distinct.
For $k=0$ the $X_a$ are points, the $\iota_a$ are embeddings $\kappa\to\C$, and they are required to be pairwise distinct.
\end{itemize}
$\Gamma$ denotes the chain of $\Mw$.
\end{definition}

Evaluation is defined.
Let $t_0$ have algebraically independent coordinates and let $h\in\kappa^\times$.
Then $h$ is algebraic over $\Q(T_I)$.
The leading and the constant coefficients of its minimal equation over $\Z[T_I]$ do not vanish at $y$.
So $\iota_a(h)$ and $\iota_a(h)^{-1}$ are integral over the local ring of $X_a$ at $y$, hence holomorphic at $y$, because $X_a$ is normal.
So $\ev_y$ is a field embedding with $\ev_y(T_I)=t_0$ and $\ev_y(\varrho(h))=h(\nu_a(y))$ for $h\in\Aw$.

\begin{example}[The initial marked cycle]\label{p2:ex:initial}
The initial marked cycle $\Mw_0$ has $\kappa=\Lw$, $\varrho$ the inclusion, one member $X=\Delta^\circ$, $\nu=\mathrm{id}$, and $\iota$ the inclusion $\Lw\subset\Mer(\Delta^\circ)$.
The last makes sense by (D1): $\Lw$ is the field of fractions of $\Aw$, whose elements are holomorphic near $\Delta$.
The only basis is $I=\{1,\dots,s\}$.
There is one point over each $t_0$, and (Sep) holds.
\end{example}

\begin{lemma}[Rank, fibers, masses]\label{p2:lem:2.10}
Let $\Mw$ be a marked $k$-cycle with $1\le k\le s$.
\begin{itemize}
\item[(a)] A $k$-subset $I$ is a basis of $\kappa$ if and only if $\pi_I\circ\nu_a$ has generic rank $k$ on $X_a$, for one $a$, equivalently for all $a$.
\item[(b)] For a basis $I$ and $t_0\notin N_I$, the number of points of $\bigsqcup X_a$ over $t_0$ is at most $d_I$.
\item[(c)] If $k<s$, then $\nu_k(\Gamma)\le C_6\sum_{I\text{ basis}}d_I\le C_6\tw(\kappa)/U$ and $\int_{\Gamma\cap\Shell}\Omega_0^k\le C_6\tw(\kappa)/U$, with $C_6:=s!\,s\,e^{2s}$.
For $k=0$ the number of points is at most $[\kappa:\Q]\le\tw(\kappa)/U$.
\item[(d)] $\theta\notin\supp\Gamma$ when $k<s$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) If the rank is $k$, the functions $T_I\circ\nu_a$ have an open image, so they satisfy no polynomial relation, and $I$ is a basis.
Conversely let $I$ be a basis.
Every $T_l$ is algebraic over $\Q(T_I)$, with equation $A_{I,l}(T_I,T_l)=0$.
Suppose that $\pi_I\circ\nu_a$ had rank less than $k$ everywhere.
Then every point of $\nu_a(X_a)$ would lie on a positive-dimensional fiber of $\pi_I$ restricted to $\nu_a(X_a)$.
But the fiber of $\pi_I$ over $t_0$ on $\{A_{I,l}=0\ \forall l\}$ is finite unless $\lc_{I,l}(t_0)=0$ for some $l$.
So $\prod_l\lc_{I,l}(T_I)$ would vanish on $\nu_a(X_a)$, hence in $\kappa$, because $\iota_a$ is injective.
This is a relation among $T_I$, a contradiction.

(b) This follows from (Sep) and the count of the embeddings of $\kappa$ above $T_I\mapsto t_0$.

(d) The point $\theta$ has algebraically independent coordinates.
For $k<s$ some $k+1$ coordinates are dependent in $\kappa$, so some nonzero polynomial with integer coefficients vanishes on $\supp\Gamma$.

(c) Apply Lemma~\ref{p2:lem:2.5} with $h=1$, then (a), (b) and \eqref{p2:eq:2.3}.
For $k=0$ use (Sep).
\end{proof}

\begin{lemma}[Fiber sums are bounded below by the norm]\label{p2:lem:2.11}
Let $\Mw$ be a marked $k$-cycle with $1\le k\le s$, let $I$ be a basis, and let $\ell_0\le\ell\le D$ with $\bar g^{(\ell)}\ne0$ in $\kappa$.
Put $V:=\log|\varphi^{(\ell)}|$.
For $t_0\notin N_I$ and any set $Y$ of points of $\bigsqcup X_a$ over $t_0$,
\[
\sum_{y\in Y}V(\nu(y))\ge\log|S^{(I)}(t_0)|-\mathfrak B_I(t_0)-d_I\bar M_\ell U.
\]
\end{lemma}

\begin{proof}
The maps $\ev_y$, $y\in Y$, are distinct embeddings above $T_I\mapsto t_0$, and $\ev_y(\bar g)=g^{(\ell)}(\nu(y))$.
Apply Lemma~\ref{p2:lem:2.8}(d), or Lemma~\ref{p2:lem:2.8}(b) when $Y$ is empty.
Then use $V=\log|g^{(\ell)}|-\log|\mathfrak c^{(\ell)}|\ge\log|g^{(\ell)}|-\bar M_\ell U$, by (D5), and $|Y|\le d_I$.
\end{proof}

The next lemma is the cut itself.
It shows that the components of the zero divisor of $\varphi^{(\ell)}$ on a marked cycle are again marked cycles, one dimension lower, and that the multiplicities are the valuations of $\bar g$.

\begin{lemma}[Cutting a marked cycle]\label{p2:lem:2.12}
Let $\Mw$ be a marked $k$-cycle with $1\le k\le s$, and let $\ell$ be such that $\bar g=\bar g^{(\ell)}\ne0$ in $\kappa$.
Put $F:=\varphi^{(\ell)}$.
Then $F\circ\nu_a\not\equiv0$ for all $a$.
For each $a$ and each irreducible component $E$ of the zero set of $F\circ\nu_a$, let $\tilde E\to E$ be the normalization and $\nu_E\colon\tilde E\to\Delta^\circ$ the composite with $\nu_a$.
Let $v_{a,E}$ be the normalized discrete valuation of $\kappa$ proportional to $\ord_E\circ\iota_a$, with $\ord_E\circ\iota_a=e_{a,E}v_{a,E}$.
\begin{itemize}
\item[(a)] The valuation $v=v_{a,E}$ satisfies $v(T_l)\ge0$ and $v(\bar g)>0$.
Its residue field $\kappa_v$ has transcendence degree $k-1$ over $\Q$, and some $k-1$ of the $T_l$ are algebraically independent in $\kappa_v$.
Restriction to $E$ gives a field embedding $\bar\iota_{a,E}\colon\kappa_v\to\Mer(\tilde E)$ compatible with $\varrho_v$.
\item[(b)] $e_{a,E}=1$.
So the order of $F\circ\nu_a$ along $E$ is $v_{a,E}(\bar g)$.
\item[(c)] Let $\Vw$ be the set of the valuations $v_{a,E}$.
For $v\in\Vw$,
\[
\Mw_v:=(\kappa_v,\varrho_v;(\tilde E,\nu_E,\bar\iota_{a,E})_{(a,E):\,v_{a,E}=v})
\]
is a marked $(k-1)$-cycle.
\item[(d)] In \eqref{p2:eq:2.2}, and in Lemma~\ref{p2:lem:2.4prime} when $k=s$, the left side equals $\sum_{v\in\Vw}v(\bar g)\int_{\Gamma_v}u\,\Theta_k$, where $\Gamma_v$ is the chain of $\Mw_v$.
\end{itemize}
\end{lemma}

\begin{proof}
We have $\iota_a(\bar g)=g^{(\ell)}\circ\nu_a=(\mathfrak c^{(\ell)}F)\circ\nu_a$, with $\mathfrak c^{(\ell)}$ zero-free, and $\iota_a$ is injective.
This gives $F\circ\nu_a\not\equiv0$.
The space $X_a$ is normal.
So its local ring at a generic point of $E$ is a discrete valuation ring, and $\ord_E$ is a discrete valuation of $\Mer(X_a)$.
It is nontrivial on $\kappa$ because $\ord_E(\iota_a\bar g)>0$.

(a) Elements of $\Aw$ are holomorphic, so $v\ge0$ on $\varrho(\Aw)$.
The map $\nu_a$ restricted to $E$ is finite, so its image has dimension $k-1$.
Hence some $k-1$ coordinates $T_{I'}$ have generic rank $k-1$ on $E$.
They are algebraically independent on $E$, so no nonzero polynomial in $T_{I'}$ has positive valuation.
Thus $T_{I'}$ is independent in $\kappa_v$ and $\trdegw\kappa_v\ge k-1$.
Also $\trdegw\kappa_v<\trdegw\kappa$ for a nontrivial valuation.
Now let $h\in\kappa$ with $v(h)\ge0$ and residue $\bar h$.
The residue $\bar h$ is algebraic over $\Q(T_{I'})\subset\kappa_v$.
So $P(T_{I'},h)$ has positive valuation for some irreducible $P\ne0$ whose coefficients $P_m(T_{I'})$ are units.
The order of $\iota_a(h)$ along $E$ is $e_{a,E}v(h)\ge0$, so $E$ is not contained in the polar set of $\iota_a(h)$.
Off its polar set, $\iota_a(h)$ restricted to $E$ satisfies $P(T_{I'},\cdot)=0$, with coefficients not all vanishing identically on $E$.
So the restriction is meromorphic on $\tilde E$.
Indeed, a function that is holomorphic off a nowhere dense analytic subset of a normal space, and integral over the holomorphic functions after multiplication by a holomorphic function, extends meromorphically \cite[Chapter~7, \S4]{GrauertRemmert84}.
The restriction depends only on $\bar h$.
This defines $\bar\iota_{a,E}$, a ring homomorphism from a field, and $\bar\iota_{a,E}(\varrho_v(h))=h\circ\nu_E$ for $h\in\Aw$.

(b), (c) Fix $v\in\Vw$ and a basis $I'$ of $\kappa_v$, with $k-1$ elements (empty if $k=1$).
Fix $l$ such that $I:=I'\cup\{l\}$ is a basis of $\kappa$.
It exists because $I'$ is independent in $\kappa$ and $\kappa$ has rank $k$.
Fix a uniformiser $\Pi\in\kappa$ of $v$, and finitely many field generators $h_1,\dots,h_m$ of $\kappa$ over $\Q$, the $T_l$ among them.

\emph{Expansion.}
The completion $\hat\kappa$ of $\kappa$ at $v$ contains $\Q(T_{I'})$ with the trivial valuation.
The field $\kappa_v$ is finite over $\Q(T_{I'})$, by the first paragraph of the proof of Lemma~\ref{p2:lem:2.9}.
So by Hensel's lemma \cite{Neukirch,Serre79} the algebraic closure $\Kw_v$ of $\Q(T_{I'})$ in $\hat\kappa$ maps isomorphically onto $\kappa_v$, and $\hat\kappa=\Kw_v((\Pi))$.
Indeed, in characteristic $0$ the finite extension $\kappa_v$ of $\Q(T_{I'})$ is generated by one element $\bar c$, with minimal polynomial $P_c$ over $\Q(T_{I'})$.
The coefficients of $P_c$ have valuation $0$ or are $0$, and $\bar c$ is a simple root of the reduction of $P_c$, which is $P_c$ itself.
By Hensel's lemma $P_c$ has a root $c\in\hat\kappa$ with residue $\bar c$.
A nonzero element of $\hat\kappa$ that is algebraic over $\Q(T_{I'})$ has valuation $0$, because the valuation is trivial on $\Q(T_{I'})$.
So the residue map is injective on $\Kw_v$.
Its image contains $\Q(T_{I'})(\bar c)=\kappa_v$, since $c\in\Kw_v$.
Hence $\Kw_v$ maps isomorphically onto $\kappa_v$.
So $\Kw_v$ is a field of representatives of the complete discrete valuation ring of $\hat\kappa$, and $\hat\kappa=\Kw_v((\Pi))$ \cite{Serre79}.
So every $h\in\kappa$ has a unique expansion $h=\sum_{m\ge m_0}c_m(h)\Pi^m$ with $c_m(h)\in\kappa_v$.
The coefficients $c_m(h)$ depend only on $(\kappa,v,I',\Pi)$.

\emph{Good points.}
For a pair $(a,E)$ with $v_{a,E}=v$, call $y\in E$ \emph{good} if the following hold.
The point $y$ is a regular point of $X_a$ and of $E$.
It lies on no other component of the zero set of $F\circ\nu_a$.
It lies on no component other than $E$ of the support of the divisor of zeros or of poles of $\iota_a(\Pi)$ or of any $\iota_a(h_\mu)$, $\mu=1,\dots,m$.
The map $T_{I'}|_E$ has rank $k-1$ at $y$.
The point $t_0':=T_{I'}(\nu_a(y))$ has algebraically independent coordinates.
The points of $E$ that are not good have images under $T_{I'}\circ\nu_a$ in a null set $N'\subset\C^{I'}$.
Indeed, they lie in analytic subsets of $E$ of dimension at most $k-2$, or in the critical points of $T_{I'}|_{E^{\mathrm{reg}}}$ (Sard's theorem), or over a null set of $t_0'$.
The analytic subsets in question are the singular loci, the intersections of $E$ with the other components, and the intersections of $E$ with the components other than $E$ of the finitely many divisors named.
Each of these components is an analytic set of pure dimension $k-1$ not containing $E$.
The pairs $(a,E)$ are countably many.
Over $t_0'\notin N'$ the points of $\tilde E$ correspond bijectively to points of $E$, and all of them are good.

Let $y$ be a good point and $\sigma_0$ a local equation of $E$ in $X_a$.
Then $\iota_a(\Pi)=\sigma_0^e\cdot(\text{holomorphic unit})$ near $y$, with $e=e_{a,E}$, since no other component of its divisor passes through $y$.
So $\sigma:=\sigma_0\cdot\text{unit}^{1/e}$ is a local equation of $E$ with $\iota_a(\Pi)=\sigma^e$.
Put $y':=T_{I'}-t_0'$.
Then $(y',\sigma)$ is a coordinate system of $X_a$ at $y$.
Let $M$ be the field of germs at $0$ of meromorphic functions of $y'$.
Every meromorphic germ at $y$ on $X_a$ has a Laurent expansion in $\sigma$ with coefficients in $M$: write it as $a/b$ with $b=\sigma^mb_1$, $b_1\not\equiv0$ on $E$.
This is a field embedding $\Lambda_y\colon\Mer(X_a)_y\to M((\sigma))$ with $\ord_\sigma\circ\Lambda_y=\ord_E$.
The map $\Lambda_y\circ\iota_a$ is continuous for $v$ and $\ord_\sigma$, so it extends to $\hat\kappa$.
It sends $\Pi$ to $\sigma^e$.
It sends $\Kw_v$ into the elements of $M((\sigma))$ algebraic over $\Q(T_{I'})\subset M$.
Such an element lies in $M$.
Indeed, the valuation $\ord_\sigma$ is trivial on $M$, hence on every algebraic extension of $M$ inside $M((\sigma))$.
An element $w$ with constant term $w_0$ has $\ord_\sigma(w-w_0)>0$, so $w=w_0$.
So on $\Kw_v\cong\kappa_v$ the map is reduction modulo $\sigma$, that is, the germ at $y$ of $\bar\iota_{a,E}$.
For $t_0'\notin N'$ these germs are holomorphic.
Write $\beta_y\colon\kappa_v\to\OO_{\C^{k-1},0}$ for the resulting embedding into germs in $y'$.
Its value at $y'=0$ is $\ev_y$ on $\kappa_v$.
Hence
\begin{equation}\label{p2:eq:2.7}
\Lambda_y(\iota_ah)=\sum_m\beta_y(c_m(h))(y')\,\sigma^{em}\qquad\text{for all }h\in\kappa.
\end{equation}

\emph{Proof that $e=1$.}
Suppose $e>1$, and let $\zeta^e=1$ with $\zeta\ne1$.
By \eqref{p2:eq:2.7} the germs $\iota_a(h_\mu)$ are invariant under $\sigma\mapsto\zeta\sigma$.
The map $T_I\circ\nu_a$ has generic rank $k$ near $y$, by Lemma~\ref{p2:lem:2.10}(a) and because $X_a$ is irreducible.
So there are points $(y',\sigma)$ with $\sigma\ne0$, arbitrarily near $y$, at which $T_I\circ\nu_a$ is a local biholomorphism with $T_I$-value $t_0\notin N_I$, and at which all the germs $\iota_a(h_\mu)$ are holomorphic.
The distinct points $(y',\sigma)$ and $(y',\zeta\sigma)$ of $X_a$ then have the same $T_I$-value, since the $T_l$ are among the $h_\mu$.
They also have the same values of $h_1,\dots,h_m$, hence the same evaluation embedding.
This contradicts (Sep) for $\Mw$.
So $e=1$, which is (b).

\emph{(Sep) for $\Mw_v$.}
Let $t_0'\notin N'$.
Let $y_1\in E_1\subset X_{a_1}$ and $y_2\in E_2\subset X_{a_2}$ be points over $t_0'$, necessarily good, with $\ev_{y_1}=\ev_{y_2}$ on $\kappa_v$.
Write $\kappa_v=\Q(T_{I'})(c)$ with $c$ separable over $\Q(T_{I'})$.
Enlarge $N'$ by the null set where the discriminant of the minimal polynomial of $c$, or its leading coefficient, vanishes.
Then the roots of that polynomial near $t_0'$ are distinct holomorphic germs, each fixed by its value at $t_0'$.
Hence $\beta_{y_1}(c)=\beta_{y_2}(c)$ and $\beta_{y_1}=\beta_{y_2}$.
By \eqref{p2:eq:2.7} with $e=1$, the following holds for each $\mu$.
The germ of $\iota_{a_1}(h_\mu)$ at $y_1$ in the coordinates $(y',\sigma_1)$ and the germ of $\iota_{a_2}(h_\mu)$ at $y_2$ in the coordinates $(y',\sigma_2)$ are the same meromorphic germ $G_\mu$ at $0\in\C^k$.
(A meromorphic germ is determined by its Laurent expansion.)
As before, choose $(y',\sigma)$ arbitrarily near $0$ with $\sigma\ne0$, $T_I$-value $t_0\notin N_I$, and all $G_\mu$ holomorphic.
Let $p_1$ be the point of $X_{a_1}$ with coordinates $(y',\sigma)$ in the first chart, and $p_2$ the point of $X_{a_2}$ with the same coordinates in the second chart.
They lie over the same $t_0$ and have the same evaluation embedding.
By (Sep) for $\Mw$, $a_1=a_2$ and $p_1=p_2$.
Letting $(y',\sigma)\to0$ gives $y_1=y_2$.
A good point lies on one component only, so $E_1=E_2$, and the points of $\tilde E$ over it coincide.
The chain $(\tilde E,\nu_E)$ is locally finite, $\tilde E$ is normal and connected, and $\nu_E$ is finite.
For $k=1$ the same argument with $I'=\emptyset$ shows that the embeddings $\ev_y$, for the points $y\in E$, are pairwise distinct.
This proves (c).

(d) By (b), $\sum_{a,E}m_E\,\nu_{a*}[E]=\sum_{a,E}v_{a,E}(\bar g)\,\nu_{E*}[\tilde E]$.
Group the terms by $v$.
\end{proof}

The closeness of a marked cycle to $\theta$ is the mass of $-\tau$ on the part of the cycle well inside the ball $\bar B$.

\begin{definition}[Closeness]\label{p2:def:closeness}
For a marked $k$-cycle $\Mw$ with $k<s$ (so that $\theta\notin\supp\Gamma$) put
\[
\clm(\Mw):=\int_{\Gamma\cap\{\tau\le-1\}}(-\tau)\,(dd^c\tau)^k\quad(k\ge1),\qquad\clm(\Mw):=\sum_{\textup{points }q,\ \tau(q)\le-1}(-\tau(q))\quad(k=0).
\]
\end{definition}

\begin{lemma}[Comparison]\label{p2:lem:2.13}
Let $\Mw'$ be a marked $k'$-cycle with chain $\Gamma'$, where $k'=k-1\le s-1$.
Then
\begin{equation}\label{p2:eq:2.8}
\int_{\Gamma'}u\,\Theta_k\le\clm(\Mw')+C_8\,\tw(\kappa')/U.
\end{equation}
\end{lemma}

\begin{proof}
If $k'=0$, then $\Theta_1=1$ and $\sum_qu(\tau(q))\le\sum_{\tau(q)\le-1}(-\tau(q))+\#\{q\in\Shell\}$.
The number of points is at most $\tw(\kappa')/U$, by Lemma~\ref{p2:lem:2.10}(c).
Let $k'\ge1$.
By Lemma~\ref{p2:lem:2.3}(b),
\[
\Theta_k=\Bigl(\sum_{a<k}\vartheta'^{\,a}\Bigr)(dd^c\tau)^{k'}+\Bigl(\sum_{a<k}a\,\vartheta'^{\,a-1}\Bigr)\vartheta''\,d\tau\wedge d^c\tau\wedge(dd^c\tau)^{k'-1}.
\]
On $\{\tau\le-1\}$ we have $\vartheta'=\vartheta''=0$, $\Theta_k=(dd^c\tau)^{k'}$ and $u\le-\tau$.
On $\Shell$ we have $u\le1$ and $\Theta_k\le(k+k^2)\Omega_0^{k'}$, by Lemma~\ref{p2:lem:2.3}(a).
Moreover $\int_{\Gamma'\cap\Shell}\Omega_0^{k'}\le C_6\tw(\kappa')/U$, by Lemma~\ref{p2:lem:2.10}(c).
On $\{\tau>0\}$ we have $u=0$.
\end{proof}

\subsection{Proof of the interface theorem}\label{p2:sec:2.7}

Suppose that $D^{n+1}N>C_*(D\varpi)^{s+1}BU$.
The constant $C_*$ is fixed at the end.
It is larger than finitely many thresholds, each depending only on $\Kw$.
Since $D\varpi\ge1$, $N\le\varpi U$ and $\bar M_D\le2C_3D\varpi$, we have
\begin{equation}\label{p2:eq:2.9}
\bar M_D^{\,i}BU\le(2C_3)^{s+1}D^{n+1}N/C_*\quad(1\le i\le s+1),\qquad\bar M_D^{\,i}B\le(2C_3)^{s+1}D^{n}/C_*\quad(0\le i\le s).
\end{equation}
For the second inequality,
\[
\bar M_D^{\,i}BDN\le\bar M_D^{\,i}BD\varpi U\le(2C_3)^i(D\varpi)^{i+1}BU<(2C_3)^{s+1}D^{n+1}N/C_*.
\]

\subsubsection*{Step 1 (first cut)}
Let $\Vw_1$ be the set of valuations of Lemma~\ref{p2:lem:2.12} for the initial marked cycle $\Mw_0$ and $\ell=D$.
Here $g^{(D)}\ne0$ in $\Lw$, and we put $m_w:=w(g^{(D)})$.
We claim
\[
\sum_{w\in\Vw_1}m_w\clm(\Mw_w)\ge c_0D^{n+1}N-C_7B\bar M_DU,\qquad\sum_{w\in\Vw_1}m_w\tw(\kappa_w)\le C_7B\bar M_DU.
\]
The second inequality is Lemma~\ref{p2:lem:2.9} for $\kappa=\Lw$, with $\tw(\Lw)=\mu U\le C_\mu BU$.
Its hypotheses on the valuations are Lemma~\ref{p2:lem:2.12}(a).
For the first, put $\varphi:=\varphi^{(D)}$, so that $\varphi(\theta)\ne0$.
Lemmas~\ref{p2:lem:2.4prime} and \ref{p2:lem:2.12}(d) give
\[
\sum_wm_w\int_{\Gamma_w}u\,\Theta_s=\int\log|\varphi|\,\hat\nu_s-\log|\varphi(\theta)|,
\]
and $-\log|\varphi(\theta)|\ge c_0D^{n+1}N$ by (D4).
On $\Shell\subset\Delta$ we have $\log|\varphi|=\log|S^{(D)}|-\log|\hat C|\ge\log|S^{(D)}|-C\mu\bar M_DU$, by Lemma~\ref{p2:lem:2.2}.
By Lemma~\ref{p2:lem:2.6} and $\log(4/R)\le C_0'U$,
\[
\int\log|S^{(D)}(T)|\,\hat\nu_s\ge-\deg S^{(D)}\,(\log(e/r_0)+C_s'')\ge-C\mu\bar M_DU.
\]
So $\sum_wm_w\int_{\Gamma_w}u\,\Theta_s\ge c_0D^{n+1}N-CB\bar M_DU$.
By Lemma~\ref{p2:lem:2.13} and the second inequality, $\sum_wm_w\int_{\Gamma_w}u\,\Theta_s\le\sum_wm_w\clm(\Mw_w)+C_8C_7B\bar M_D$.
Enlarging $C_7$ gives the first inequality.

By \eqref{p2:eq:2.9} with $i=1$ and $C_*$ large, $C_7B\bar M_DU\le c_0D^{n+1}N/2$.
Hence there is $w_1\in\Vw_1$ with
\[
\clm(\Mw^{(1)})\ge\Xi_1\,\tw(\kappa^{(1)}),\qquad\Mw^{(1)}:=\Mw_{w_1},\qquad\Xi_1:=\frac{c_0D^{n+1}N}{2C_7B\bar M_DU}.
\]
Otherwise $\sum_wm_w\clm(\Mw_w)<\Xi_1\sum_wm_w\tw(\kappa_w)\le c_0D^{n+1}N/2$.
The marked cycle $\Mw^{(1)}$ has dimension $s-1$, and its support consists of zeros of $\varphi^{(D)}$.

\subsubsection*{Step 2 (a later cut)}
Let $1\le k\le s-1$, and let $\Mw$ be a marked $k$-cycle with $\clm(\Mw)>0$ whose support consists of zeros of $\varphi^{(D)}$.
Put $\rho_*:=\max\{\lambda_q:q\in\supp\Gamma,\ \tau(q)\le0\}$, and assume $\rho_*\ge C_L'\ell_0^{n+1}N$.
The maximum exists and is finite.
Indeed, $\supp\Gamma\cap\bar B$ is compact and does not contain $\theta$, by Lemma~\ref{p2:lem:2.10}(d), and it is nonempty because $\clm(\Mw)>0$.
Let $\ell$ be the largest integer in $[\ell_0,D]$ with $C_L'\ell^{n+1}N\le\rho_*$.
Put $F:=\varphi^{(\ell)}$ and $\bar g:=\bar g^{(\ell)}$, and let $\Vw$ be the set of valuations of Lemma~\ref{p2:lem:2.12}.
We claim that $\bar g\ne0$ in $\kappa$, that $\ell<D$, and that, with $c_1:=\min(1,c_0/(2^{n+1}C_L'))$,
\[
\sum_{v\in\Vw}v(\bar g)\clm(\Mw_v)\ge c_1\clm(\Mw)-C_9'\bar M_D\tw(\kappa),\qquad\sum_{v\in\Vw}v(\bar g)\tw(\kappa_v)\le C_9'\bar M_D\tw(\kappa).
\]
We also claim that the supports of the $\Mw_v$ consist of zeros of $\varphi^{(D)}$.

\emph{(2a) Nonvanishing, and the bound on all sheets.}
Let $q_*\in\supp\Gamma$ with $\lambda_{q_*}=\rho_*$, on $\nu_{a_*}(X_{a_*})$.
It is a zero of $\varphi^{(D)}$.
So $\rho_*<C_L'D^{n+1}N$ by Lemma~\ref{p2:lem:2.1}(c).
Hence $\ell<D$ and $\rho_*<C_L'(\ell+1)^{n+1}N\le2^{n+1}C_L'\ell^{n+1}N$.
By Lemma~\ref{p2:lem:2.1}(c), $F(q_*)\ne0$.
So $\iota_{a_*}(\bar g)\ne0$ and $\bar g\ne0$ in $\kappa$.
Hence $F\circ\nu_a\not\equiv0$ for every $a$, by Lemma~\ref{p2:lem:2.12}.
Let $q\in\supp\Gamma$ with $\tau(q)\le0$.
Then $|q-\theta|\le R/4$ and $\lambda_q\le\rho_*$, so $c_0\ell^{n+1}N\ge c_1\lambda_q$.
By (D4) and Lemma~\ref{p2:lem:2.1}(b), $|F(q)|\le\exp(-c_0\ell^{n+1}N)+|q-\theta|\exp(2\ell N+\log(4/R))$.
Therefore
\[
\log|F(q)|\le-c_1\lambda_q+E_2,\qquad E_2:=2DN+\log(4/R)+3\le(C_0'+5)DN,\qquad\lambda_q\ge-\tau(q)\ge0.
\]

\emph{(2b) The formula.}
We have $\theta\notin\supp\Gamma$.
Lemmas~\ref{p2:lem:2.4} and \ref{p2:lem:2.12}(d) with $V:=\log|F|$ give
\[
\sum_vv(\bar g)\int_{\Gamma_v}u\,\Theta_k=\int_\Gamma V\,\hat\nu_k-\int_\Gamma V\,(1-\vartheta'(\tau)^k)\,(dd^c\tau)^k.
\]

\emph{(2c) Interior.}
The measure $(1-\vartheta'^{\,k})(dd^c\tau)^k$ is positive on $\Gamma\cap\bar B$.
It equals $(dd^c\tau)^k$ on $\{\tau\le-1\}$, and it has total mass $\nu_k(\Gamma)$ by \eqref{p2:eq:2.3}.
On its support $-V\ge c_1(-\tau)-E_2$, with $-\tau\ge0$.
By Lemma~\ref{p2:lem:2.10}(c) and $N\le\varpi U$,
\begin{align*}
-\int_\Gamma V\,(1-\vartheta'^{\,k})\,(dd^c\tau)^k&\ge c_1\clm(\Mw)-E_2\,\nu_k(\Gamma)\ge c_1\clm(\Mw)-(C_0'+5)DN\,C_6\tw(\kappa)/U\\
&\ge c_1\clm(\Mw)-C\,D\varpi\,\tw(\kappa).
\end{align*}

\emph{(2d) Boundary.}
On $\Delta$ we have $V\le\mathsf A:=2DN$, by Lemma~\ref{p2:lem:2.1}(a).
Apply Lemma~\ref{p2:lem:2.5} to $h:=\mathsf A-V\ge0$, together with Lemma~\ref{p2:lem:2.10}(a):
\[
\int_\Gamma V\,\hat\nu_k\ge\int_\Gamma(V-\mathsf A)\,\hat\nu_k\ge k\,e^{2k}\sum_{I\text{ basis}}\int\Bigl(\sum_{y\in Y_I(z)}(V(\nu(y))-\mathsf A)\Bigr)\,d\mathfrak u_I(z).
\]
Here $Y_I(z)$ is the set of points $y$ of $\bigsqcup X_a$ with $\nu(y)\in\Shell$ over $t_0=\theta_I+z$.
The sets $I$ that are not bases contribute nothing.
For almost every $z$ (those with $t_0\notin N_I$), Lemma~\ref{p2:lem:2.11} and $|Y_I(z)|\le d_I$ give
\[
\sum_{Y_I(z)}(V-\mathsf A)\ge\log|S^{(I)}(\theta_I+z)|-\mathfrak B_I(t_0)-d_I(\bar M_\ell U+\mathsf A).
\]
By Lemmas~\ref{p2:lem:2.6} and \ref{p2:lem:2.8}(a),(c), and $\log(4/R)\le C_0'U$,
\[
\int\log|S^{(I)}(\theta_I+z)|\,d\mathfrak u_I(z)\ge-\deg S^{(I)}\,(\log(4/R)+C_k')\ge-C\bar M_\ell\,(\tw(\kappa)/U)\,C_0'U.
\]
Moreover $\mathfrak B_I\le C_4\bar M_\ell\tw(\kappa)$, $d_IU\le\tw(\kappa)$ and $d_I\mathsf A\le2DN\tw(\kappa)/U\le2D\varpi\tw(\kappa)$.
So $\int_\Gamma V\,\hat\nu_k\ge-C\bar M_D\tw(\kappa)$.

\emph{(2e) Conclusion.}
Lemma~\ref{p2:lem:2.13} for each $\Mw_v$ and Lemma~\ref{p2:lem:2.9} give
\[
\sum_vv(\bar g)\int_{\Gamma_v}u\,\Theta_k\le\sum_vv(\bar g)\clm(\Mw_v)+C_8C_5\bar M_\ell\tw(\kappa)/U.
\]
The hypotheses of Lemma~\ref{p2:lem:2.9} on the valuations are Lemma~\ref{p2:lem:2.12}(a).
With (2b)--(2d) and $D\varpi\le\bar M_D$, this is the first inequality of the claim.
The second is Lemma~\ref{p2:lem:2.9}.
The support of $\Mw_v$ lies in $\supp\Gamma$.

\subsubsection*{Step 3 (the chain)}
Suppose that, for some $2\le i\le s$, $\Mw^{(i-1)}$ is a marked cycle of dimension $k=s-i+1\ge1$ supported on zeros of $\varphi^{(D)}$, with
\[
\clm(\Mw^{(i-1)})\ge\Xi_{i-1}\,\tw(\kappa^{(i-1)})>0,\qquad\Xi_{i-1}\ge c\,D^{n+1}N/(B\bar M_D^{\,i-1}U).
\]
On $\supp\Gamma\cap\{\tau\le-1\}$ one has $-\tau(q)\le\lambda_q\le\rho_*$, and $(dd^c\tau)^k=(1-\vartheta'^{\,k})(dd^c\tau)^k$ there.
So $\clm\le\rho_*\nu_k(\Gamma)\le\rho_*C_6\tw/U$.
Hence $\rho_*\ge\Xi_{i-1}U/C_6\ge cD^{n+1}N/(C_6B\bar M_D^{\,i-1})\ge C_L'\ell_0^{n+1}N$, by the second part of \eqref{p2:eq:2.9} (exponent $i-1\le s$) and $C_*$ large.
So Step~2 applies.
Moreover $\Xi_{i-1}\ge2C_9'\bar M_D/c_1$, by the first part of \eqref{p2:eq:2.9} (exponent $i\le s$) and $C_*$ large.
So $\sum_vv(\bar g)\clm(\Mw_v)\ge(c_1/2)\clm(\Mw^{(i-1)})\ge(c_1/2)\Xi_{i-1}\tw(\kappa^{(i-1)})$, and $\sum_vv(\bar g)\tw(\kappa_v)\le C_9'\bar M_D\tw(\kappa^{(i-1)})$.
Hence there is $v$ with
\[
\clm(\Mw^{(i)})\ge\Xi_i\,\tw(\kappa^{(i)}),\qquad\Mw^{(i)}:=\Mw_v,\qquad\Xi_i:=c_1\Xi_{i-1}/(2C_9'\bar M_D),
\]
and $\tw(\kappa^{(i)})>0$.
By induction from Step~1 we obtain, after $s$ cuts, a marked $0$-cycle $\Mw^{(s)}=(\kappa_s,\varrho_s;\text{points }q_a\in\Delta^\circ,\text{ embeddings }\sigma_a\colon\kappa_s\to\C)$.
Here $\kappa_s$ is a number field, $\varrho_s\colon\Aw\to\kappa_s$ is a ring homomorphism, $\sigma_a\circ\varrho_s$ is the evaluation at $q_a$, and the $q_a$ are zeros of $\varphi^{(D)}$.
Moreover
\begin{equation}\label{p2:eq:2.10}
\begin{gathered}
\sum_{a:\ \tau(q_a)\le-1}(-\tau(q_a))\ge\Xi_s\tw(\kappa_s),\qquad\Xi_s\ge c_{11}\frac{D^{n+1}N}{B(D\varpi)^sU},\\
\tw(\kappa_s)=[\kappa_s:\Q]\Bigl((s+1)U+\sum_lh(\varrho_s(T_l))\Bigr).
\end{gathered}
\end{equation}

\subsubsection*{Step 4 (the algebraic point)}
The $\sigma_a$ are pairwise distinct, by (Sep) for $k=0$.
On $\OO_K\subset\Aw$ the evaluation at $q_a$ is the identity.
So $\varrho_s$ embeds $K$ in $\kappa_s$, and every $\sigma_a$ is the identity on $K$.
Put $y:=(\varrho_s(\mathfrak n_i)/\varrho_s(\mathfrak d_i))_{1\le i\le n}\in\kappa_s^{\,n}$.
This is defined, since $\sigma_a\varrho_s(\mathfrak d_i)=\mathfrak d_i(q_a)\ne0$.
Then $\sigma_a(y)=\Pw(q_a)$.
The coordinates $q_{a,l}=\sigma_a(\varrho_s(T_l))$ are algebraic, with $h(q_{a,l})=h(\varrho_s(T_l))$, and $h(y_i)=h(\Pw_i(q_a))$.
Let $O$ be the set of images of $y$ under the $K$-embeddings of $K(y)$ in $\C$, and put $\gamma_O:=[\kappa_s:K(y)]$.
Then $[\kappa_s:\Q]=[K:\Q]\,\gamma_O\,|O|$, and each point of $O$ equals $\sigma_a(y)$ for at most $\gamma_O$ indices $a$.

\subsubsection*{Step 5 (closeness carries over without loss)}
Let $q$ satisfy $\tau(q)\le-1$.
Then $|q-\theta|\le\|q-\theta\|=(R/4)e^{\tau(q)}$.
On the complex line through $\theta$ and $q$, the function $\Pw_i-P_i$ is bounded by $1$ on the disc of radius $R$, by (D2).
The Schwarz lemma gives $|\Pw(q)-P|\le|q-\theta|/R\le e^{\tau(q)}/4$.
So $|\sigma_a(y)-P|<1$ and $\log(1/|\sigma_a(y)-P|)\ge-\tau(q_a)$.
With \eqref{p2:eq:2.10},
\[
\gamma_O\sum_{y'\in O,\ |y'-P|\le1}\log(1/|y'-P|)\ge\Xi_s\tw(\kappa_s).
\]

\subsubsection*{Step 6 (the weight, where the factor $\varpi$ enters once more)}
Put $C_3'':=\max(1,C_3')$.
By (D6), $h(y):=\sum_ih(y_i)\le(n+1)C_3''\varpi(U+\sum_lh(\varrho_s(T_l)))$.
Since $(n+1)C_3''\ge1$, also $\varpi U\le(n+1)C_3''\varpi(s+1)U$.
So $\varpi U+h(y)\le2(n+1)C_3''\varpi((s+1)U+\sum_lh(\varrho_s(T_l)))$, and $\tw(\kappa_s)\ge\gamma_O|O|(\varpi U+h(y))/(2(n+1)C_3''\varpi)$.
With $\lambda':=\log(1/|y'-P|)$ this gives
\begin{equation}\label{p2:eq:2.11}
\sum_{y'\in O,\ |y'-P|\le1}\lambda'\ge\Xi'\,|O|\,(\varpi U+h(y)),\qquad\Xi':=\frac{\Xi_s}{2(n+1)C_3''\varpi}\ge c_{12}\frac{D^{n+1}N}{B(D\varpi)^s\varpi U}.
\end{equation}
Every $y'\in O$ is a zero of $Q^{(D)}(x,\cdot)\in K[Y]$.
Indeed, $\sigma_a(y)$ is one, as $\varphi^{(D)}(q_a)=0$, and $O$ is one orbit over $K$.

\subsubsection*{Step 7 (the last polynomial)}
Put $\rho_O:=\max_{y'\in O}\lambda'$.
By \eqref{p2:eq:2.11}, \eqref{p2:eq:2.9} and $C_*$ large,
\[
\rho_O\ge\Xi'\varpi U\ge c_{12}D^{n+1}N/(B(D\varpi)^s)\ge C_L''\ell_0^{n+1}N.
\]
Also $\rho_O<C_L''D^{n+1}N$, by Lemma~\ref{p2:lem:2.1}(d), since the nearest point of $O$ is a zero of $Q^{(D)}(x,\cdot)$.
Let $\ell''$ be the largest integer in $[\ell_0,D]$ with $C_L''\ell''^{n+1}N\le\rho_O$, and put $E'':=Q^{(\ell'')}(x,\cdot)\in K[Y]$.
By Lemma~\ref{p2:lem:2.1}(d), $E''$ does not vanish at the nearest point of $O$.
The points of $O$ are conjugate over $K$ and $E''$ has coefficients in $K$.
So $E''$ vanishes at no point of $O$.
For $y'$ with $|y'-P|\le1$ we have $\lambda'\le\rho_O<2^{n+1}C_L''\ell''^{n+1}N$.
So, by (D4) and Lemma~\ref{p2:lem:2.1}(d), $\log|E''(y')|\le-c_1''\lambda'+2DN+3$, with $c_1'':=\min(1,c_0/(2^{n+1}C_L''))$.
For every $y'$ we have $|E''(y')|\le\|Q^{(\ell'')}\|_1\prod_i\max(1,|y'_i|)^{\ell''}$, because $|x|\le1$.
So $\log|E''(y')|\le DN+D\sum_i\log^+|y'_i|$.
Also $\sum_{y'\in O}\sum_i\log^+|y'_i|\le[K(y):\Q]\,h(y)=[K:\Q]\,|O|\,h(y)$.
So, by $N\le\varpi U$ and \eqref{p2:eq:2.11},
\[
\log\Bigl|\prod_{y'\in O}E''(y')\Bigr|\le-c_1''\Xi'\,|O|\,(\varpi U+h(y))+C\,D\,|O|\,(\varpi U+h(y)).
\]

\subsubsection*{Step 8 (Liouville)}
The number $\beta:=\prod_{y'\in O}E''(y')=N_{K(y)/K}(E''(y))$ lies in $K^\times$.
By (D3) and $N\le\varpi U$,
\begin{align*}
h(\beta)&\le|O|\,(\log\|Q^{(\ell'')}\|_1+\ell''h(x)+\ell''h(y))\le C\,D\,|O|\,(N+C_h\varpi U+h(y))\\
&\le C'\,D\,|O|\,(\varpi U+h(y)).
\end{align*}
So $\log|\beta|\ge-[K:\Q]\,h(\beta)\ge-[K:\Q]\,C'D\,|O|\,(\varpi U+h(y))$, by the Liouville inequality \cite[Section~1.5]{BombieriGubler}.
Hence $c_1''\Xi'\le C''D$.
By \eqref{p2:eq:2.11} this says $D^{n+1}N\le C'''(D\varpi)^{s+1}BU$, with $C'''$ depending only on $\Kw$ and not on $C_*$.
Take $C_*\ge C'''$, and larger than the thresholds used in Steps~1, 3 and~7.
This contradicts the supposition, and the Interface Theorem is proved.
\qed
\section{The zero estimate}\label{p3:sec:3}

This section proves that the algebraic independence (Ind) of $z,f_1,\dots,f_n$ alone bounds the order of vanishing at $0$ of every polynomial in $z$ and $f$. The bound is $C_Z\ell^{n+1}$ for polynomials of total degree at most $\ell$, and the exponent $n+1$ is the dimension count. The main theorem needs this bound twice. In the construction of auxiliary polynomials (Section~\ref{p4:sec:4}) the order $m$ of $Q^{(\ell)}(z,f(z))$ at $0$ fixes the size of $|Q^{(\ell)}(x_j,f(x_j))|$, and the upper bound $m\le C_Z\ell^{n+1}$ is the lower half of the two-sided estimate in (AUX$_a$). Through the constant $C_L=2g_2C_Z$ it then enters every lower bound for values used in the proof of the main theorem.

Throughout the section $K_0$ is a number field and $p=A/B$ is a rational map with $\ord_0 p=k\ge 2$, as in Section~\ref{p1:sec:1.2}. We assume (C) and (Ind) and nothing else. The letter $\lambda$ denotes in this section a generic linear change of coordinates, not the size factor of a resolution.

\subsection{Statement}\label{p3:sec:3.1}

\begin{theorem}[zero estimate]\label{p3:thm:3.1}
Assume \textup{(C)} and \textup{(Ind)}. There is a constant $C_Z$, depending only on the correspondence, such that
\[
\ord_0 P(z,f(z))\le C_Z\,\ell^{n+1}
\]
for every nonzero $P\in\C[z,Y]$ of total degree at most $\ell$.
\end{theorem}

The exponent $n+1$ cannot be lowered. The polynomials of total degree at most $\ell$ form a space of dimension $\binom{\ell+n+1}{n+1}\ge \ell^{n+1}/(n+1)!$, so some nonzero one has order at least $\binom{\ell+n+1}{n+1}-1$.

Theorem~\ref{p3:thm:3.1} shows that the zero estimate is a consequence of algebraic independence for every correspondence over $p$. This covers rational transports, root towers, forward towers with any leading coefficients, and mixtures of these. The proof uses neither a transference lemma nor a multiplicity estimate from the literature. The constant is given by an explicit recursion in invariants of the correspondence and is of tower-exponential size (Section~\ref{p3:sec:3.7}). For transports over $z^d$ Section~\ref{p3:sec:3.9} gives explicit constants, for $G(z)=z+G(z^d)^t$ the least constant valid for every degree, attained in degree $1$. The true order of the constant in general is an open problem (Section~\ref{p11:sec:open}).

For comparison, the zero estimates of Nishioka and T\"opfer for forward systems $f_i(Tz)=A_i/A_0$ require a condition between the degree of the system and the order of $T$ at its fixed point \cite{Nishioka90acta,Topfer98}. For one function satisfying $P(z,f(z),f(Tz))=0$, T\"opfer's bound $c_1M(N+m)$ for polynomials of degree at most $N$ in $z$ and $M$ in $f$ also requires a condition between $\ord T$ and the degrees of $P$ \cite{Topfer96}. Zorin obtains the exponent $n+1$ under a hypothesis on $T$-stable varieties, and unconditionally for linear systems \cite{ZorOrd}. Correspondences that are not forward rational maps are not covered by these results.

\subsection{Conventions and standard facts}\label{p3:sec:3.2}

Let $x=(x_1,\dots,x_{n+1})$ be the coordinates of $\mathbb A^{n+1}$, which contains the point $\Gamma=(z,f_1,\dots,f_n)$. So $x_1$ is the coordinate of $z$ and $x_{i+1}$ is the coordinate of $f_i$. When the coordinate of $z$ is used separately we write a point as $(\xi_z,\xi_1,\dots,\xi_n)$, with $\xi_z$ in the place of $x_1$ and $\xi_i$ in the place of $x_{i+1}$. A variety is an irreducible Zariski closed subset of $\mathbb A^{n+1}$ defined over $\Qbar$. Closed sets and ideals are over $\Qbar$ unless said otherwise. We write $I(S)$ for the ideal of $S$ and $I(S)_{\le E}$ for its part of total degree at most $E$. The symbol $\ord$ is the order at $z=0$. Let $\zK:=\bigcup_N\C((z^{1/N}))$ be the field of Puiseux series. It is algebraically closed, and $\ord$ extends to it with $\ord z=1$. Let $\OO$ be its valuation ring. For $\alpha\in\OO^{n+1}$ put
\[
\zclos(\alpha):=\min_i \ord(\alpha_i-\Gamma_i)\in[0,\infty].
\]
This quantity is unchanged by an invertible $\C$-linear change of coordinates. Put $p_0:=\Gamma(0)\in K_0^{n+1}$.

\emph{The substitution.} Choose an $N$-th root of $p(z)=c z^k(1+\cdots)$ in $\zK$ for every $N$, compatibly in $N$. Then $z^{1/N}\mapsto p(z)^{1/N}$ defines an injective field homomorphism $\zK\to\zK$ over $\C$. We write $\alpha\circ p$ for the image of $\alpha\in\zK^{n+1}$. The homomorphism multiplies $\ord$ by $k$, and $(\alpha\circ p)_i-(\Gamma\circ p)_i=(\alpha_i-\Gamma_i)\circ p$.

\emph{Reduction to $\Qbar$.} For each $\ell$ and $M$ the set $\{P:\deg P\le\ell,\ \ord P(\Gamma)\ge M\}$ is the solution space of a system of linear equations with coefficients in $K_0$. It is nonzero over $\C$ if and only if it is nonzero over $\Qbar$. So Theorem~\ref{p3:thm:3.1} need only be proved for $P\in\Qbar[x]$.

\emph{Standard facts.} Let $\zk$ be an algebraically closed field of characteristic $0$, and let $X\subset\mathbb A^{n+1}$ be an affine variety over $\zk$ of dimension $j$ and degree $N=\deg X$.
\begin{itemize}
\item[(F1)] \emph{Generic linear projections.} There is a nonempty Zariski open set $\mathcal U_X\subset GL_{n+1}$, defined over the field of definition of $X$, with the following properties for $\lambda=(\lambda_1,\dots,\lambda_{n+1})\in\mathcal U_X(\zk)$. The map $(\lambda_1,\dots,\lambda_j)\colon X\to\mathbb A^j$ is finite and surjective. The projective closure of $X$ has no point at infinity on $\lambda_1=\dots=\lambda_j=0$. We have $[\zk(X):\zk(\lambda_1,\dots,\lambda_j)]=N$. The function $\lambda_{j+1}$ generates $\zk(X)$ over $\zk(\lambda_1,\dots,\lambda_j)$. For $j=0$ we have $N=1$. These are Noether normalization in generic linear coordinates, the definition of the degree, and the primitive element theorem \cite[Tag~00OY]{Stacks}.
\item[(F2)] \emph{Krull.} If $H\notin I(X)$, every irreducible component of $X\cap Z(H)$ has dimension $j-1$. A finite morphism is closed and preserves dimension. These are Krull's principal ideal theorem \cite[Tag~00KV]{Stacks}, the invariance of dimension under integral extensions \cite[Tag~00OK]{Stacks} and lying-over \cite[Tag~00GQ]{Stacks}.
\item[(F3)] \emph{Hilbert function bound.} For all $E\ge 0$,
\[
\dim_{\zk}\zk[x]_{\le E}/I(X)_{\le E}\le N\binom{E+j}{j}
\]
\cite[Th\'eor\`eme, p.~306]{Chardin89}. Chardin's theorem is stated for a homogeneous equidimensional geometrically reduced ideal of dimension $D$; apply it with $D=j$ to the homogeneous prime ideal of the projective closure of $X$, whose degree is $N$ and whose Hilbert function in degree $E$ is the left side. An earlier bound of the same shape, with the factor $4^{j}E^{j}$ in place of $\binom{E+j}{j}$ for $E\ge1$, is due to Nesterenko \cite[Theorem~1]{Nesterenko84}.
\end{itemize}
Two consequences of (F3) follow from the inequality $\binom{E+n+1}{n+1}\big/\binom{E+j}{j}\ge (j!/(n+1)!)(E+1)^{n+1-j}$.
\begin{itemize}
\item[(F3a)] Let $a(X)$ be the least degree of a nonzero element of $I(X)$. Then $a(X)\le ((n+1)!\,N)^{1/(n+1-j)}$. Indeed, for $E=a(X)-1$ we have $\binom{E+n+1}{n+1}\le N\binom{E+j}{j}$, so $a(X)^{n+1-j}\le (n+1)!\,N$.
\item[(F3b)] If $I(X)$ has no nonzero element of degree less than $a$, then $N\ge a^{n+1-j}/(n+1)!$. Take $E=a-1$.
\end{itemize}

\emph{One coordinate system for everything.} Fix $\lambda=(\lambda_1,\dots,\lambda_{n+1})\in GL_{n+1}(\C)$ whose $(n+1)^2$ entries are algebraically independent over $\Q$. Then $\lambda$ lies in every nonempty Zariski open subset of $GL_{n+1}$ defined over $\Qbar$. Hence $\lambda\in\mathcal U_X$ for every variety $X$. Let $\zk:=\zk_\lambda$ be the algebraic closure in $\C$ of $\Q(\text{entries of }\lambda)$. A variety over $\Qbar$ remains irreducible over $\zk$, with the same dimension and degree. We apply (F1)--(F3) over $\zk$ with this $\lambda$. Polynomials in the coordinates $y_i:=\lambda_i(x)$, $y_{\le j}:=(y_1,\dots,y_j)$, are taken with coefficients in $\zk$. Since $\Gamma'(0)$ is a nonzero vector of $K_0^{n+1}$, we have $\lambda_1(\Gamma'(0))\ne 0$. Hence
\begin{equation}\label{p3:eq:3.1}
\ord\bigl(\lambda_1(\Gamma(z))-\lambda_1(p_0)\bigr)=1,\qquad \lambda_1(b)\ne\lambda_1(p_0)\ \text{ for every } b\in\Qbar^{n+1},\ b\ne p_0.
\end{equation}
By (Ind) the functions $\lambda_1(\Gamma),\dots,\lambda_{n+1}(\Gamma)$ are algebraically independent over $\C$.

\emph{Order functions of closed sets.} For a closed set $S\ne\mathbb A^{n+1}$ put
\[
\theta(S):=\min\{\ord H(\Gamma):0\ne H\in I(S)\},\qquad c(S):=\sup\{\zclos(\alpha):\alpha\in S(\zK)\cap\OO^{n+1}\}.
\]
We call $\zclos(\alpha)$ the closeness of $\alpha$ and $c(S)$ the closeness of $S$. The minimum $\theta(S)$ is finite by (Ind). Let $0\ne G\in I(S)$ and $\alpha\in S(\zK)\cap\OO^{n+1}$. Then $G(\Gamma)-G(\alpha)$ lies in the ideal of $\OO$ generated by the $\Gamma_i-\alpha_i$, so $\ord G(\Gamma)=\ord(G(\Gamma)-G(\alpha))\ge\zclos(\alpha)$. Hence $c(S)\le\theta(S)<\infty$, and $\ord G(\Gamma)\ge c(S)$ for every $G\in I(S)$. If $S\subset S'$, then $c(S)\le c(S')$. For a point $b\in\Qbar^{n+1}$ we have $c(\{b\})\le\ord(b_1-z)\le 1$.

\subsection{Contact of a variety with \texorpdfstring{$\Gamma$}{Gamma}}\label{p3:sec:3.3}

Let $X$ be a variety of dimension $j$, $0\le j\le n$, and put $N=\deg X$. Let $g_X\in\zk[y_1,\dots,y_{j+1}]$ be the minimal polynomial of $\lambda_{j+1}|_X$ over $\zk[y_{\le j}]$. By (F1) it is irreducible and monic of degree $N$ in $y_{j+1}$, since $\zk[X]$ is integral over the normal ring $\zk[y_{\le j}]$. Define the \emph{contact}
\[
I(X):=\ord g_X\bigl(\lambda_1(\Gamma),\dots,\lambda_{j+1}(\Gamma)\bigr).
\]
It is finite because $j+1\le n+1$. For a point $b$ we have $g=y_1-\lambda_1(b)$, so by \eqref{p3:eq:3.1}
\begin{equation}\label{p3:eq:3.2}
I(\{p_0\})=1,\qquad I(\{b\})=0\ \text{ for } b\ne p_0.
\end{equation}
For a hypersurface $X=Z(P)$ with $P$ irreducible we have $j+1=n+1$. Then $g_X$ is $P$ written in the coordinates $y$, up to a constant, $I(X)=\ord P(\Gamma)$ and $\deg X=\deg P$.

\emph{The fiber.} Let $j\ge 1$ and $y^*:=(\lambda_1(\Gamma),\dots,\lambda_j(\Gamma))\in\C[[z]]^j$. More generally, let $y^*$ be any point of $\OO^j$ whose coordinates are algebraically independent over $\zk$. The discriminant of $g_X$ in $y_{j+1}$ is a nonzero polynomial in $y_{\le j}$, so it does not vanish at $y^*$. Hence $g_X(y^*,T)$ has $N$ distinct roots $\eta_1,\dots,\eta_N\in\zK$. They lie in $\OO$ because $g_X$ is monic. Since $\lambda_{j+1}$ is primitive, there is $0\ne\Delta\in\zk[y_{\le j}]$ with $\zk[X][1/\Delta]=\zk[y_{\le j}][1/\Delta][T]/(g_X)$, and $\Delta(y^*)\ne 0$. So the $\zK$-points of $X$ lying over $y^*$ are exactly $N$ points $\alpha_1,\dots,\alpha_N$ with $\lambda_{j+1}(\alpha_i)=\eta_i$. Their coordinates lie in $\OO$, since each coordinate function is integral over $\zk[y_{\le j}]$. For $y^*=(\lambda_1(\Gamma),\dots,\lambda_j(\Gamma))$ this set of points is denoted $\zFib(X)$.

Let $F$ be a polynomial function on $X$ and $\chi_F(y_{\le j};T)\in\zk[y_{\le j}][T]$ its characteristic polynomial over $\zk(y_{\le j})$. Then $\chi_F(y^*;T)=\prod_i(T-F(\alpha_i))$. To see this, write $\Delta F=h(y_{\le j},\lambda_{j+1})$ on $X$ with $h\in\zk[y_{\le j}][T]$, after enlarging $\Delta$. Then $\Delta^N\chi_F(y_{\le j};T)$ is the product of $\Delta T-h(y_{\le j},\eta)$ over the roots $\eta$ of $g_X$. This is an identity in $\zk[y_{\le j}][T]$. Specialize $y_{\le j}\mapsto y^*$ and divide by $\Delta(y^*)^N$.

\begin{lemma}\label{p3:lem:3.2}
\begin{enumerate}
\item[(a)] $I(X)=\sum_{\alpha\in\zFib(X)}\zclos(\alpha)$, and every $\zclos(\alpha)$ is finite.
\item[(b)] $\theta(X)\ge\max_{\alpha\in\zFib(X)}\zclos(\alpha)$.
\item[(c)] For $H\in\Qbar[x]$ and $\alpha\in\OO^{n+1}$, $\ord H(\alpha)\ge\min(\ord H(\Gamma),\zclos(\alpha))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(c) The difference $H(\alpha)-H(\Gamma)$ lies in the ideal of $\OO$ generated by the $\alpha_i-\Gamma_i$.

(b) This was shown in Section~\ref{p3:sec:3.2}, since $\zFib(X)\subset X(\zK)\cap\OO^{n+1}$.

(a) We have $g_X(y^*,\lambda_{j+1}(\Gamma))=\prod_i(\lambda_{j+1}(\Gamma)-\eta_i)=\prod_i\lambda_{j+1}(\Gamma-\alpha_i)$. The vector $\Gamma-\alpha_i\in\OO^{n+1}$ is nonzero, because $\Gamma$ is not a point of $X$ by (Ind). Let $c_i:=\zclos(\alpha_i)$, and let $v_i\in\C^{n+1}$, $v_i\ne0$, be the coefficient vector of $\Gamma-\alpha_i$ at $z^{c_i}$. The points $\alpha_i$ are determined by $X$ and $\lambda_1,\dots,\lambda_j$, and $\Gamma$ has coefficients in $K_0$. So the coordinates of $v_i$ are algebraic over $\Q(\text{entries of }\lambda_1,\dots,\lambda_j)$. The entries of $\lambda_{j+1}$ are algebraically independent over that field. Hence $\lambda_{j+1}(v_i)\ne 0$ and $\ord\lambda_{j+1}(\Gamma-\alpha_i)=c_i$.
\end{proof}

\subsection{Cutting by a hypersurface}\label{p3:sec:3.4}

The induction of Section~\ref{p3:sec:3.7} cuts a variety by a hypersurface and compares the contact of the pieces with the contact of the variety. The comparison goes through the norm of $H$ from $\zk(X)$ to $\zk(y_{\le j})$.

\begin{lemma}[norm]\label{p3:lem:3.3}
Let $X$ be a variety of dimension $j\ge1$, $N=\deg X$, $H\in\Qbar[x]\setminus I(X)$, and $N_H:=\zNorm_{\zk(X)/\zk(y_{\le j})}(H|_X)$. Then:
\begin{enumerate}
\item[(a)] $N_H\in\zk[y_{\le j}]$, $N_H\ne0$, and $\deg N_H\le N\deg H$.
\item[(b)] $N_H(y^*)=\prod_{\alpha\in\zFib(X)}H(\alpha)$.
\item[(c)] The zero set of $N_H$ in $\mathbb A^j$ is the image of $X\cap Z(H)$ under $y_{\le j}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $H|_X$ is a nonzero element of $\zk[X]$, integral over the normal ring $\zk[y_{\le j}]$. So the coefficients of its characteristic polynomial lie in $\zk[y_{\le j}]$, and $N_H\ne0$. For the degree we work over $\C$. The closure of $X$ has no point at infinity on $y_{\le j}=0$. Hence there is a constant $c$ with $|x|\le c(1+|y_{\le j}(x)|)$ for all $x\in X(\C)$. Otherwise a sequence $x_m\in X$ with $|x_m|/(1+|y_{\le j}(x_m)|)\to\infty$ would give a limit point at infinity with $y_{\le j}=0$. For $y$ in the dense set where the fiber has $N$ points $x^{(1)},\dots,x^{(N)}$ we have $N_H(y)=\prod_iH(x^{(i)})$, so $|N_H(y)|\le c'(1+|y|)^{N\deg H}$. A polynomial with this growth on a dense set has degree at most $N\deg H$.

(b) By the last paragraph before Lemma~\ref{p3:lem:3.2}, with $F=H$ and $T=0$, we have $\chi_H(y^*;0)=(-1)^N\prod_{\alpha\in\zFib(X)}H(\alpha)$. The norm is $N_H=(-1)^N\chi_H(y_{\le j};0)$, the sign $(-1)^N$ coming from the constant term of the characteristic polynomial. This gives (b).

(c) By the Cayley--Hamilton theorem $N_H\in H\cdot\zk[X]$, so $N_H$ vanishes on the image of $X\cap Z(H)$. Conversely, let $y^0\in\C^j$ be such that $H\ne0$ at every point of $X$ over $y^0$. The fiber over $y^0$ is finite. By the bound $|x|\le c(1+|y|)$, the points of $X$ over a neighborhood of $y^0$ stay in a compact set and accumulate only on the fiber over $y^0$. So $|H|\ge\varepsilon$ on all fibers over a neighborhood of $y^0$, and $|N_H|\ge\varepsilon^N$ on a dense subset of it. Hence $N_H(y^0)\ne0$.
\end{proof}

\begin{lemma}[cut]\label{p3:lem:K}
Let $X$ be a variety of dimension $j\ge1$, $H\in\Qbar[x]\setminus I(X)$, and $q:=\ord H(\Gamma)$. Let $X_1,\dots,X_m$ be the irreducible components of $X\cap Z(H)$. They have dimension $j-1$ and are varieties over $\Qbar$. There are integers $\mu_i\ge1$ with
\begin{align}
&\textstyle\sum_i\mu_i\deg X_i\le\deg X\cdot\deg H, \tag{K1}\\
&\textstyle\sum_i\mu_iI(X_i)\ge\sum_{\alpha\in\zFib(X)}\min(q,\zclos(\alpha)). \tag{K2}
\end{align}
\end{lemma}

\begin{proof}
By Lemma~\ref{p3:lem:3.3}(c) and (F2), the zero set of $N_H$ is the union of the irreducible hypersurfaces $y_{\le j}(X_i)\subset\mathbb A^j$. The polynomial $g_{X_i}\in\zk[y_1,\dots,y_j]$ is irreducible and vanishes on $y_{\le j}(X_i)$, so it is the equation of that hypersurface. Its degree is $\deg X_i$. Indeed, it is monic of that degree in $y_j$, and of total degree at most $\deg X_i$ by the growth argument of Lemma~\ref{p3:lem:3.3}(a) applied to $X_i$ and $H=\lambda_j$.

Distinct components have distinct images. Fix $i\ne i'$. We show that the set of $\lambda'\in GL_{n+1}$ for which $y'_{\le j}(X_i)\ne y'_{\le j}(X_{i'})$ contains a nonempty open set defined over $\Qbar$, so that it contains $\lambda$. Choose $a\in X_i\setminus X_{i'}$ with coordinates in $\Qbar$. The pairs $(\lambda',x)$ with $x\in X_{i'}$ and $\lambda'_1(x-a)=\dots=\lambda'_j(x-a)=0$ form a set of dimension $\dim GL_{n+1}-j+(j-1)$. So its projection to $GL_{n+1}$ is not dense. For $\lambda'$ outside the closure of this projection, $y'_{\le j}(a)\notin y'_{\le j}(X_{i'})$. Hence
\[
N_H=c\prod_ig_{X_i}^{\mu_i},\qquad c\in\zk^\times,\ \mu_i\ge1.
\]
Comparing degrees with Lemma~\ref{p3:lem:3.3}(a) gives (K1). Evaluate at $y^*=(\lambda_1(\Gamma),\dots,\lambda_j(\Gamma))$ and use Lemma~\ref{p3:lem:3.3}(b), the definition of $I(X_i)$ and Lemma~\ref{p3:lem:3.2}(c):
\[
\sum_i\mu_iI(X_i)=\ord N_H(y^*)=\sum_\alpha\ord H(\alpha)\ge\sum_\alpha\min(q,\zclos(\alpha)).
\]
If $X\cap Z(H)$ is empty, then $N_H$ is a constant and both sides are $0$. For $j=1$ the $X_i$ are points and $g_{X_i}=y_1-\lambda_1(X_i)$.
\end{proof}

\begin{lemma}[components of a zero set]\label{p3:lem:3.4}
Let $\mathfrak L$ be a set of polynomials of degree at most $E$ and $V:=Z(\mathfrak L)$. The degrees of the irreducible components of $V$ of codimension $c$ have sum at most $E^c$.
\end{lemma}

\begin{proof}
We build a tree of varieties. The root is $\mathbb A^{n+1}$, of degree $1$. For the root, (K1) is the statement that the irreducible factors of $H$ have degree sum at most $\deg H$. A node $Z\subset V$ is a leaf. For any other node $Z$ choose $H\in\mathfrak L$ not vanishing on $Z$. The children of $Z$ are the components of $Z\cap Z(H)$. A node at depth $c$ has codimension $c$ by (F2), and by (K1) the degrees at depth $c$ have sum at most $E^c$. Let $C$ be a component of $V$. Follow a chain of nodes containing $C$ from the root. This is possible: if a node $Z$ that is not a leaf contains $C$, then $C\subset Z\cap Z(H)$, so some child contains $C$. The chain ends at a leaf $Z\supset C$. Since $Z\subset V$ is irreducible, $Z=C$, and $Z$ lies at depth $\operatorname{codim}C$. Distinct components give distinct leaves.
\end{proof}

\subsection{Generic close points}\label{p3:sec:3.5}

The transfer step of Section~\ref{p3:sec:3.7} needs a point of a variety that is close to $\Gamma$ and generic over $\Qbar$. The next lemma produces one without losing closeness.

\begin{lemma}[generic close points]\label{p3:lem:3.5}
Let $C$ be a variety of dimension $s\ge1$ and $\alpha_0\in C(\zK)\cap\OO^{n+1}$. There is $\alpha\in C(\zK)\cap\OO^{n+1}$ with $\zclos(\alpha)\ge\zclos(\alpha_0)$ and $\operatorname{trdeg}_{\Qbar}\Qbar(\alpha)=s$. That is, $\alpha$ is a $\Qbar$-generic point of $C$.
\end{lemma}

\begin{proof}
Let $N_C:=\deg C$ and let $y_{\le s}=(\lambda_1,\dots,\lambda_s)\colon C\to\mathbb A^s$ be the finite projection of (F1), of degree $N_C$. Put $u_0:=y_{\le s}(\alpha_0)\in\OO^s$ and $c_0:=\zclos(\alpha_0)$. The number $c_0$ is finite because $\Gamma\notin C(\zK)$. Put $M:=N_Cc_0$. The coefficients of the Puiseux series $u_{0,i}$ and the entries of $\lambda$ generate a countable field. Let $k_1$ be its algebraic closure in $\C$, and choose $\eta_1,\dots,\eta_s\in\C$ algebraically independent over $k_1$. Put $u:=u_0+z^M\eta\in\OO^s$.

The $\eta_i$ are algebraically independent over $\zF_{N'}:=k_1((z^{1/N'}))$ for every $N'$. Indeed, a relation $\sum c_\nu(z)\eta^\nu=0$ gives relations with coefficients in $k_1$ at each power of $z$. Since $\zF_{N'}(u)=\zF_{N'}(\eta)$, the coordinates $u_1,\dots,u_s$ are algebraically independent over $\zk$. By the paragraph on the fiber in Section~\ref{p3:sec:3.3}, the points of $C(\zK)$ over $u$ are $N_C$ distinct points $\alpha'_1,\dots,\alpha'_{N_C}\in\OO^{n+1}$. For every linear form $\lambda'$ with rational coefficients, the characteristic polynomial $\chi_{\lambda'}(y_{\le s};T)\in\zk[y_{\le s}][T]$ of $\lambda'|_C$ satisfies $\chi_{\lambda'}(u;T)=\prod_i(T-\lambda'(\alpha'_i))$. By the Cayley--Hamilton theorem $\chi_{\lambda'}(u_0;\lambda'(\alpha_0))=0$. Hence
\[
\prod_i\bigl(\lambda'(\alpha_0)-\lambda'(\alpha'_i)\bigr)=\chi_{\lambda'}(u;\lambda'(\alpha_0))-\chi_{\lambda'}(u_0;\lambda'(\alpha_0))
\]
has order at least $M$. So some index $i=i(\lambda')$ has $\ord\lambda'(\alpha_0-\alpha'_i)\ge M/N_C=c_0$.

Take $nN_C+1$ rational linear forms, any $n+1$ of them linearly independent. Some index $i$ is chosen by $n+1$ of them. Inverting a rational matrix, we get $\ord(\alpha_0-\alpha'_i)\ge c_0$ in every coordinate. So $\zclos(\alpha'_i)\ge c_0$. Moreover $\operatorname{trdeg}_{\Qbar}\Qbar(\alpha'_i)\ge\operatorname{trdeg}_{\zk}\zk(\alpha'_i)\ge\operatorname{trdeg}_{\zk}\zk(u)=s$, because $u=y_{\le s}(\alpha'_i)$ has coordinates in $\zk(\alpha'_i)$. The transcendence degree is at most $s$ because $\alpha'_i\in C(\zK)$.
\end{proof}

\subsection{The two projections of \texorpdfstring{$\zGbar$}{the closure of the germ}}\label{p3:sec:3.6}

The correspondence enters the proof only through the variety $\zGbar\subset\mathbb A^{2n+1}$ of Lemma~\ref{p1:lem:1.2}, with coordinates $(z,W,Y)$. It has two projections to $\mathbb A^{n+1}$. One sends the germ $\gamma$ to $\Gamma$, the other sends it to $\Gamma\circ p$. Let $\zGbar^\circ:=\zGbar\setminus\{B(z)=0\}$. It is a nonempty open subset of $\zGbar$, and $\zGbar^\circ=\zGbar$ when $p$ is a polynomial. Put
\[
a:=(z,W)\colon\zGbar\to\mathbb A^{n+1},\quad a(\gamma)=\Gamma;\qquad b:=(p(z),Y)\colon\zGbar^\circ\to\mathbb A^{n+1},\quad b(\gamma)=\Gamma\circ p.
\]
Both maps are dominant by Lemma~\ref{p1:lem:1.2}, hence generically finite. Let $\zF:=\Qbar(\zGbar)$, let $\xi=(\xi_z,\xi_1,\dots,\xi_n)$ be the coordinates of the target of $b$, and put $D_b:=[\zF:b^*\Qbar(\xi)]$.

\begin{lemma}[integral multiples and the characteristic polynomial]\label{p3:lem:3.6}
There are $c\in\Qbar[\xi]\setminus\{0\}$ and an integer $\kappa_1\ge1$ with the following property. For every $H\in\Qbar[x]$ of degree at most $E$ the function
\[
F_H:=c(p(z),Y)^E\cdot H(z,W)\quad\text{on }\zGbar^\circ
\]
is integral over $b^*\Qbar[\xi]$, and $H\mapsto F_H$ is linear. The characteristic polynomial of $F_H\in\zF$ over $b^*\Qbar(\xi)$ is $V^{D_b}+\sum_{l\ge1}(-1)^l(G_l\circ b)V^{D_b-l}$ with $G_l\in\Qbar[\xi]$ and $\deg G_l\le\kappa_1El\le t'E$, where $t':=2\kappa_1D_b$ is a safe over-bound. Finally
\begin{equation}\label{p3:eq:3.3}
\sum_{l=0}^{D_b}(-1)^lG_l(b(y))\,F_H(y)^{D_b-l}=0
\end{equation}
at every point $y$ of $\zGbar^\circ$, with coordinates in any field.
\end{lemma}

\begin{proof}
On $\zGbar^\circ$ we have $A(z)-\xi_zB(z)=0$ with $\xi_z=p(z)$. As a polynomial in $z$ over $\Qbar[\xi_z]$ it has degree $d$ and leading coefficient $c_z(\xi_z):=a_d-\xi_zb_d\ne0$. Here $a_d,b_d$ are the coefficients of $z^d$ in $A,B$, and they are not both zero. So $(c_z\circ b)\,z$ is integral over $b^*\Qbar[\xi]$. Each $W_i\in\zF$ is algebraic over $b^*\Qbar(\xi)$, so there is $c_i\in\Qbar[\xi]\setminus\{0\}$ with $(c_i\circ b)W_i$ integral over $b^*\Qbar[\xi]$. Put $c:=c_z\prod_ic_i$. Then $F_H$ is a polynomial with coefficients in $\Qbar$ in $(c\circ b)z$, $c\circ b$ and the $(c\circ b)W_i$, so it is integral. The coefficients of its characteristic polynomial lie in $b^*\Qbar(\xi)$ and are integral over the normal ring $b^*\Qbar[\xi]$. Hence $G_l\in\Qbar[\xi]$. The identity \eqref{p3:eq:3.3} is the Cayley--Hamilton identity in $\zF$. Both sides are regular functions on $\zGbar^\circ$, so it holds at every point.

For the degree, the root bound for monic equations over $\Qbar[\xi]$ gives $C$ and an integer $\kappa_1$ with $|(c\circ b)z|,|c\circ b|,|(c\circ b)W_i|\le C(1+|b(y)|)^{\kappa_1}$ for $y\in\zGbar^\circ(\C)$. Each monomial of $F_H$ is a product of $E$ such factors. So $|F_H(y)|\le C_H(1+|b(y)|)^{\kappa_1E}$, with $C_H$ depending on $H$. Over a nonempty Zariski open set of $\xi\in\C^{n+1}$ the map $b$ is finite étale of degree $D_b$. There the fiber of $b$ consists of $D_b$ points $y_1,\dots,y_{D_b}$, and $G_l(\xi)=e_l(F_H(y_1),\dots,F_H(y_{D_b}))$. So $|G_l(\xi)|\le C'(1+|\xi|)^{\kappa_1El}$ on a dense set, and $\deg G_l\le\kappa_1El\le t'E$.
\end{proof}

\begin{lemma}[the branches over $\Gamma\circ p$]\label{p3:lem:3.7}
The coordinates of $\Gamma\circ p\in\OO^{n+1}$ are algebraically independent over $\C$ by Lemma~\textup{\ref{p1:lem:1.2}(a)}, so $\xi\mapsto\Gamma\circ p$ is an embedding $\iota\colon\Qbar(\xi)\to\zK$. It has exactly $D_b$ extensions $\varepsilon_1,\dots,\varepsilon_{D_b}\colon\zF\to\zK$ along $b^*$. One of them, $\varepsilon_1$, is the evaluation at the germ, $G\mapsto G(\gamma(z))$. Let $F\in\zF$ be integral over $b^*\Qbar[\xi]$, and let $G_l$ be the coefficients of its characteristic polynomial as above. Then $\varepsilon_\beta(F)\in\OO$ for all $\beta$, and
\[
G_l(\Gamma\circ p)=e_l\bigl(\varepsilon_1(F),\dots,\varepsilon_{D_b}(F)\bigr).
\]
\end{lemma}

\begin{proof}
The field $\zK$ is algebraically closed of characteristic $0$. So a finite extension of degree $D_b$ has $D_b$ embeddings over $\iota$, and the image under $\iota$ of the characteristic polynomial of $F$ is $\prod_\beta(V-\varepsilon_\beta(F))$. Evaluation at the germ is a field embedding of $\zF$, because the germ is Zariski dense in $\zGbar$ (Lemma~\ref{p1:lem:1.2}(c)). It restricts to $\iota$ on $b^*\Qbar(\xi)$ since $b(\gamma)=\Gamma\circ p$. Finally $\varepsilon_\beta(F)$ is integral over $\iota(\Qbar[\xi])\subset\OO$, and $\OO$ is integrally closed.
\end{proof}

The next lemma lifts a point close to $\Gamma\circ p$ through $b$ to a point of $\zGbar$ close to the germ. Its image under $a$ is then close to $\Gamma$, with a fixed loss of closeness. This is where the factor $k$ of the zero estimate comes from: closeness to $\Gamma$ becomes $k$ times larger closeness to $\Gamma\circ p$.

\begin{lemma}[lifting through $b$, and back through $a$]\label{p3:lem:3.8}
Put $M_W:=\ord_0\zJW(\gamma)$, $M_{\zJ}:=\ord_0\zJ(\gamma)$ and $M_c:=\ord_0c(\Gamma\circ p)$. These are finite by \textup{(C)}, Lemma~\textup{\ref{p1:lem:1.2}(c), (d)} and Lemma~\textup{\ref{p1:lem:1.2}(a)}. Let $G_0\in\Qbar[z,W,Y]$ vanish on every irreducible component of $\zZ$ other than $\zGbar$ and not on $\zGbar$ \textup{(}Lemma~\textup{\ref{p1:lem:1.2}(b))}, and put $M_G:=\ord_0G_0(\gamma)$. Let $M_{\mathrm{tot}}:=(k-1)+M_W$. Let $P=(P_z,P_1,\dots,P_n)\in\OO^{n+1}$ with
\[
e:=\min\bigl(\ord(P_z-p(z)),\ \min_i\ord(P_i-f_i(p(z)))\bigr)>2M_{\mathrm{tot}}+M_G+M_c+M_{\zJ}.
\]
Then there is $y'=(z',W',Y')\in\OO^{2n+1}$ with the following properties.
\begin{enumerate}
\item[(i)] $y'\in\zGbar^\circ(\zK)$, $b(y')=P$, and $\ord(y'-\gamma)\ge e-M_{\mathrm{tot}}$ in every coordinate. Hence $\zclos(a(y'))\ge e-M_{\mathrm{tot}}$.
\item[(ii)] $c(P)\ne0$ and $\zJ(y')\ne0$.
\item[(iii)] The coordinates of $y'$ are algebraic over $\Qbar(a(y'))$.
\end{enumerate}
\end{lemma}

\begin{proof}
All series involved lie in a complete discrete valuation ring $\C[[z^{1/N'}]]$.

\emph{First coordinate.} Put $g(x):=A(x)-P_zB(x)$. Then $g(z)=B(z)(p(z)-P_z)$ has order at least $e$. Its derivative $g'(z)=B(z)p'(z)+(p(z)-P_z)B'(z)$ has order exactly $k-1<e/2$. Hensel's lemma gives $z'$ with $g(z')=0$ and $\ord(z'-z)\ge e-(k-1)=:e_1$. Since $B(z')\equiv B(0)\ne0$ modulo positive order, $p(z')=P_z$.

\emph{The $W$-coordinates.} Put $Y':=(P_1,\dots,P_n)$. The point $(z';f(z),Y')$ differs from $\gamma$ by order at least $e_1$. So $R(z';f(z),Y')$ has order at least $e_1$, and $\det(\partial R/\partial W)$ at this point has order exactly $M_W$, as $e_1>M_W$. Since $e_1>2M_W$, Hensel's lemma in $n$ variables, that is Newton's iteration started at $W=f(z)$, gives $W'$ with $R(z';W',Y')=0$ and $\ord(W'-f(z))\ge e_1-M_W=e-M_{\mathrm{tot}}$. So $y':=(z',W',Y')\in\zZ(\zK)$, $\ord(y'-\gamma)\ge e-M_{\mathrm{tot}}$, and $b(y')=(p(z'),Y')=P$.

\emph{The point $y'$ lies on $\zGbar$.} We have $G_0(y')\equiv G_0(\gamma)$ modulo order $e-M_{\mathrm{tot}}>M_G$, so $G_0(y')\ne0$. The point $y'$ lies on some component of $\zZ$, and $G_0$ vanishes on all of them except $\zGbar$.

(ii) We have $\ord(c(P)-c(\Gamma\circ p))\ge e>M_c$ and $\ord(\zJ(y')-\zJ(\gamma))\ge e-M_{\mathrm{tot}}>M_{\zJ}$.

(iii) Put $F':=\Qbar(a(y'))$. Every $F'$-derivation $\partial$ of $F'(Y')$ satisfies $0=\partial(R_i(y'))=\sum_m(\partial R_i/\partial Y_m)(y')\,\partial Y'_m$. The matrix has determinant $\zJ(y')\ne0$. So $\partial=0$, and $Y'$ is algebraic over $F'$.
\end{proof}

\subsection{The main proposition}\label{p3:sec:3.7}

The zero estimate follows from a bound for the contact $I(X)$ of every variety $X$ in terms of its degree. The bound is proved by induction on $\dim X$. If the contact were too large, the ideal of $X$ would contain every polynomial of moderate degree that is small along $\Gamma$ (a gap principle). The varieties cut out by the low-degree part of $I(X)$ would then be mapped among themselves by the substitution $z\mapsto p(z)$, with closeness to $\Gamma$ increasing by at least one at each step. This is impossible for a finite list. Put
\begin{gather*}
\kappa_0:=\max\bigl(k(2D_b)^{D_b},\ 2M_{\mathrm{tot}}+M_G+M_c+M_{\zJ}+3\bigr),\qquad t'=2\kappa_1D_b,\\
A_0:=1,\quad A_{i+1}:=t'^{\,(n+1)!A_i^{n+1}+1}A_i,\quad \zA:=A_n,\\
C_0:=1,\quad C_j:=\kappa_0\,C_{j-1}\,\zA^{(n+1)/(n-j+2)}\,((n+1)!)^{(n+1)/((n+1-j)(n-j+2))}\quad(1\le j\le n).
\end{gather*}

\begin{proposition}\label{p3:prop:3.9}
For $0\le j\le n$ and every variety $X$ of dimension $j$,
\[
I(X)\le C_j(\deg X)^{(n+1)/(n+1-j)}.
\]
\end{proposition}

\begin{proof}
The case $j=0$ is \eqref{p3:eq:3.2}. Let $1\le j\le n$ and assume the statement in dimension $j-1$. Let $X$ have dimension $j$, put $N:=\deg X$ and $a:=a(X)$, so that $1\le a\le((n+1)!N)^{1/(n+1-j)}$ by (F3a), and put
\[
\zB:=\kappa_0\,C_{j-1}\,(N\zA a)^{(n+1)/(n-j+2)}.
\]
Since $(Na)^{(n+1)/(n-j+2)}\le((n+1)!)^{(n+1)/((n+1-j)(n-j+2))}N^{(n+1)/(n+1-j)}$, it suffices to show $I(X)\le\zB$. Suppose $I(X)>\zB$, and put $\delta:=\max_{\alpha\in\zFib(X)}\zclos(\alpha)$.

\emph{Step 1 ($\delta$ is large).} By Lemma~\ref{p3:lem:3.2}(a), $\delta\ge I(X)/N>\kappa_0$. By Lemma~\ref{p3:lem:3.2}(b), $\ord H(\Gamma)\ge\delta$ for every $H\in I(X)$. Also $c(X)\ge\delta$, because $\zFib(X)\subset X(\zK)\cap\OO^{n+1}$.

\emph{Step 2 (gap).} We claim: if $H\in\Qbar[x]$, $\deg H\le\zA a$ and $\ord H(\Gamma)\ge\delta/\kappa_0$, then $H\in I(X)$. Suppose not, and apply Lemma~\ref{p3:lem:K}. For every $\alpha\in\zFib(X)$ we have $\zclos(\alpha)\le\delta\le\kappa_0\ord H(\Gamma)$, so $\min(\ord H(\Gamma),\zclos(\alpha))\ge\zclos(\alpha)/\kappa_0$. By (K2) and Lemma~\ref{p3:lem:3.2}(a), $\sum_i\mu_iI(X_i)\ge I(X)/\kappa_0$. Put $\varkappa:=(n+1)/(n-j+2)\ge1$. By the induction hypothesis, the superadditivity of $x\mapsto x^\varkappa$ and (K1),
\[
\sum_i\mu_iI(X_i)\le C_{j-1}\sum_i\mu_i(\deg X_i)^\varkappa\le C_{j-1}\Bigl(\sum_i\mu_i\deg X_i\Bigr)^\varkappa\le C_{j-1}(N\zA a)^\varkappa=\zB/\kappa_0.
\]
So $I(X)\le\zB$, a contradiction.

\emph{Step 3 (hulls and selection).} For $a\le E\le\zA a$ let $V_E:=Z(I(X)_{\le E})$. Then $X\subset V_E\ne\mathbb A^{n+1}$, and $V_{E'}\subset V_E$ for $E'\ge E$. Call an irreducible component $C$ of $V_E$ \emph{selected} if $c(C)\ge\delta$.
\begin{itemize}
\item A component containing $X$ is selected, by Step 1.
\item A selected $C$ is not a point, since $c\le1<\delta$ for points. So $1\le\dim C\le n$. Moreover $I(C)$ has no nonzero element $G$ of degree less than $a$. Such a $G$ would have $\ord G(\Gamma)\ge c(C)\ge\delta$ and degree at most $\zA a$, so $G\in I(X)$ by Step 2, against the definition of $a$. By (F3b), $\deg C\ge a^{\operatorname{codim}C}/(n+1)!$. By Lemma~\ref{p3:lem:3.4}, the number of selected components of a given codimension is at most $(n+1)!(E/a)^{n+1}$.
\item Let $s_E$ be the largest dimension of a selected component, and $\zL_E$ the list of selected components of dimension $s_E$. Let $E\le E'\le\zA a$ and let $C'$ be selected at $E'$. Then $C'\subset V_E$ lies in a component $C$ of $V_E$, and $c(C)\ge c(C')\ge\delta$. Hence $s_{E'}\le s_E$, and if $s_{E'}=s_E$ then $\zL_{E'}\subset\zL_E$.
\end{itemize}

\emph{Step 4 (stabilization).} Put $L_i:=(n+1)!A_i^{n+1}+1$, so that $A_{i+1}=t'^{L_i}A_i$. For $0\le i\le n-1$ consider the block of degrees $E=aA_it'^l$, $0\le l\le L_i$. All of them are at most $a\zA$. Since $1\le s_E\le n$ and $s_E$ does not increase with $E$, it cannot drop inside each of the $n$ blocks. Fix a block on which $s_E$ is constant. On it the lists $\zL_E$ are nonempty, nested and decreasing in $l$. The first has at most $(n+1)!A_i^{n+1}=L_i-1$ members. So two consecutive lists coincide. Hence there is $E$ with $a\le E$ and $t'E\le\zA a$ such that
\[
s_{t'E}=s_E=:s,\qquad \zL_{t'E}=\zL_E=:\zL\ne\emptyset.
\]

\emph{Step 5 (the transfer of one component).} We claim: for every $C\in\zL$ there is $\tau(C)\in\zL$ with $c(\tau(C))\ge c(C)+1$.

In this step $c(P)$ denotes the value at $P$ of the polynomial $c$ of Lemma~\ref{p3:lem:3.6}, while $c(C)$, $c(Z)$ denote closeness of closed sets. Let $\zW:=I(X)_{\le E}$, a finite-dimensional $\Qbar$-vector space. For $H\in\zW$ let $F_H$ be as in Lemma~\ref{p3:lem:3.6}. Then $\varepsilon_1(F_H)=c(\Gamma\circ p)^EH(\Gamma)$ has order at least $\delta$ by Step 1.

(i) \emph{Low and high branches.} For $1\le\beta\le D_b$ let $m_\beta:=\min_{H\in\zW}\ord\varepsilon_\beta(F_H)\in[0,\infty]$. It is nonnegative by Lemma~\ref{p3:lem:3.7}, and it is attained because $H\mapsto\varepsilon_\beta(F_H)$ is linear on a finite-dimensional space. We have $m_1\ge\delta$. Put $\delta_i:=\delta/(2D_b)^i$. The $D_b$ disjoint intervals $[\delta_{i+1},\delta_i)$, $0\le i<D_b$, contain at most $D_b-1$ of the numbers $m_\beta$, $\beta\ge2$. Fix $i$ such that $[\delta_{i+1},\delta_i)$ contains none of them. Let $\mathcal A_{\mathrm{hi}}:=\{\beta:m_\beta\ge\delta_i\}$, which contains $1$, and $\zKK:=|\mathcal A_{\mathrm{hi}}|$. The other branches are low, that is $m_\beta<\delta_{i+1}$. Then $\mu:=\sum_{\beta\text{ low}}m_\beta<D_b\delta_{i+1}=\delta_i/2$. For each low $\beta$ the set $\{H\in\zW:\ord\varepsilon_\beta(F_H)>m_\beta\}$ is a proper subspace, the kernel of the coefficient at $z^{m_\beta}$. Let $\zW^\circ$ be the complement of the union of these subspaces. Then $\zW^\circ$ spans $\zW$.

(ii) \emph{The symmetric functions.} Fix $H\in\zW^\circ$, put $F:=F_H$, and let $G_l$ be as in Lemma~\ref{p3:lem:3.6}. Let $l>D_b-\zKK$. By Lemma~\ref{p3:lem:3.7}, every term of $e_l(\varepsilon_1(F),\dots,\varepsilon_{D_b}(F))$ contains a high factor, and all factors lie in $\OO$. So $\ord G_l(\Gamma\circ p)\ge\delta_i$, hence
\[
\ord G_l(\Gamma)=\ord G_l(\Gamma\circ p)/k\ge\delta/(k(2D_b)^{D_b-1})\ge\delta/\kappa_0.
\]
Also $\deg G_l\le t'E\le\zA a$. By Step 2, $G_l\in I(X)_{\le t'E}$ for $l>D_b-\zKK$. For $l=D_b-\zKK$ we have $\ord G_l(\Gamma\circ p)=\mu$ exactly. Indeed, the product over the low branches has order $\mu<\delta_i/2$ by the choice of $H$, and every other term has order at least $\delta_i$.

(iii) \emph{A generic close point and its lift.} Let $C\in\zL=\zL_{t'E}$. It is a component of $V_{t'E}$ of dimension $s\ge1$ with $c(C)\ge\delta$. By the definition of $c$ and Lemma~\ref{p3:lem:3.5} there is a $\Qbar$-generic point $\alpha$ of $C$ in $\OO^{n+1}$ with $\zclos(\alpha)\ge c(C)-1/2$. Put $P:=\alpha\circ p$. Then $P\in C(\zK)\cap\OO^{n+1}$, because $C$ is defined over $\Qbar$ and $g\mapsto g\circ p$ is a homomorphism over $\C$. Also $\operatorname{trdeg}_{\Qbar}\Qbar(P)=s$. By (ii), $G_l(P)=0$ for $l>D_b-\zKK$, since these $G_l$ vanish on $V_{t'E}\supset C$. Finally
\[
e:=\min\bigl(\ord(P_z-p(z)),\ \min_i\ord(P_i-f_i(p(z)))\bigr)=k\,\zclos(\alpha)\ge2c(C)-1\ge2\delta-1>2\kappa_0-1,
\]
which exceeds the bound required in Lemma~\ref{p3:lem:3.8}. Let $y'$ be the point given by Lemma~\ref{p3:lem:3.8}.

(iv) \emph{Vanishing at the lift.} Put $v:=F(y')=c(P)^EH(a(y'))$. The function $F$ is a polynomial over $\Qbar$ in $(z,1/B(z),W,Y)$. The points $y'$ and $\gamma$ lie in $\OO^{2n+1}$, and $B(z')$, $B(z)$ are units of $\OO$. So $\ord v\ge\min(\ord F(\gamma),\ord(y'-\gamma))\ge\min(\delta,e-M_{\mathrm{tot}})\ge\delta$. By \eqref{p3:eq:3.3} at $y'$, with $b(y')=P$ and $G_l(P)=0$ for $l>D_b-\zKK$,
\[
v^{\zKK}R_*(v)=0,\qquad R_*(V):=\sum_{l=0}^{D_b-\zKK}(-1)^lG_l(P)\,V^{D_b-\zKK-l}.
\]
We have $G_l(P)\in\OO$ and $\ord(G_l(P)-G_l(\Gamma\circ p))\ge e>\mu$. So the constant term of $R_*$ has order exactly $\mu<\delta\le\ord v$, while every other term of $R_*(v)$ has order at least $\ord v$. Hence $R_*(v)\ne0$ and $v=0$. If $\zKK=D_b$, then $R_*=1$. This holds for every $H\in\zW^\circ$ with the same $y'$. Since $F_H(y')$ is linear in $H$ and $\zW^\circ$ spans $\zW$, we get $F_H(y')=0$ for all $H\in\zW$. As $c(P)\ne0$, $H(a(y'))=0$ for every $H\in I(X)_{\le E}$, that is $a(y')\in V_E(\zK)$.

(v) \emph{The image component.} By Lemma~\ref{p3:lem:3.8}(iii), $\operatorname{trdeg}_{\Qbar}\Qbar(a(y'))=\operatorname{trdeg}_{\Qbar}\Qbar(y')\ge\operatorname{trdeg}_{\Qbar}\Qbar(P)=s$. Let $Z$ be the smallest closed set over $\Qbar$ with $a(y')\in Z(\zK)$. It is a variety of dimension at least $s$, and $Z\subset V_E$. Moreover
\[
c(Z)\ge\zclos(a(y'))\ge e-M_{\mathrm{tot}}\ge2c(C)-1-M_{\mathrm{tot}}\ge c(C)+1\ge\delta,
\]
as $c(C)\ge\delta>M_{\mathrm{tot}}+2$. The variety $Z$ lies in a component $\hat C$ of $V_E$ with $c(\hat C)\ge c(Z)\ge\delta$. So $\hat C$ is selected, and $\dim\hat C\le s$. Hence $\hat C=Z$, $\dim Z=s$ and $Z\in\zL_E=\zL$. Put $\tau(C):=Z$.

\emph{Step 6 (contradiction).} Iterating Step 5 gives $c(\tau^m(C))\ge c(C)+m$ for all $m$. But $\zL$ is finite and $c$ is finite on each member. So $I(X)\le\zB$.
\end{proof}

\subsection{Proof of Theorem~\ref{p3:thm:3.1}, and remarks}\label{p3:sec:3.8}

\begin{proof}[Proof of Theorem~\textup{\ref{p3:thm:3.1}}]
Let $0\ne P\in\Qbar[x]$ have total degree at most $\ell$. This suffices by the reduction to $\Qbar$ in Section~\ref{p3:sec:3.2}. Factor $P=c\prod_iP_i^{e_i}$ with $P_i$ irreducible. By Section~\ref{p3:sec:3.3} and Proposition~\ref{p3:prop:3.9} with $j=n$,
\[
\ord P(\Gamma)=\sum_ie_iI(Z(P_i))\le C_n\sum_ie_i(\deg P_i)^{n+1}\le C_n\ell^{n+1}.
\]
So $C_Z:=C_n$. Since $A_{i+1}=t'^{\,(n+1)!A_i^{n+1}+1}A_i$, the number $\zA=A_n$ is a tower of exponentials of height $n$ in $t'$, and $C_n=\kappa_0^{\,n}\,\zA^{\,\epsilon_{n+1}}\,((n+1)!)^{\epsilon_{n+1}'}$ for exponents $\epsilon_{n+1},\epsilon_{n+1}'$ depending only on $n$. This is the size referred to in Section~\ref{p3:sec:3.1}. The invariants $\kappa_0$ and $t'$ are not computed here. If $P$ has degree at most $D$ in each variable, then $\ell\le(n+1)D$ and $\ord P(\Gamma)\le(n+1)^{n+1}C_nD^{n+1}$.
\end{proof}

\emph{Where each hypothesis enters.} The independence (Ind) gives the finiteness of all orders, the fact that $\Gamma\notin X(\zK)$, the relation \eqref{p3:eq:3.1}, and the dominance of $a$ and $b$. The correspondence enters through Lemmas~\ref{p3:lem:3.6}--\ref{p3:lem:3.8} only. The factor $k$ acts once, in $e=k\,\zclos(\alpha)$ in Step 5(iii). The degree $d$ of $p$ enters only through $D_b$, hence only through the constants. Nothing is assumed about the other $D_b-1$ branches over $\Gamma\circ p$. They include the far preimages under $p$ and the other sheets of $\zGbar$ over $(z,Y)$. The dichotomy of Step 5(i) absorbs them. For a rational map $p$ the only changes against the polynomial case are the factor $c_z$ in Lemma~\ref{p3:lem:3.6} and the form of Hensel's lemma for the first coordinate in Lemma~\ref{p3:lem:3.8}.

\subsection{Explicit constants over \texorpdfstring{$z^d$}{z\^{}d}}\label{p3:sec:3.9}

For transports over $p=z^d$ the constant of Theorem~\ref{p3:thm:3.1} can be computed. Two features of this case make it possible. The fibers of $z\mapsto z^d$ are the orbits of the group of $d$-th roots of unity, so a polynomial evaluated at $\Gamma$ splits into $d$ pieces evaluated at $\Gamma(z^d)$. And the transport is a single-valued map, so no branch of $\zGbar$ other than the germ has to be controlled. For one function the bound is linear in the degree in $z$ (Theorem~\ref{p3:thm:one}). This form is used in Section~\ref{sec:heights}. For several functions an induction on the dimension gives a constant that is polynomial in $d$ and $t$ when $(n-2)\rho<1$ (Theorem~\ref{p3:thm:explicit}).

Throughout this subsection $p=z^d$ with $d\ge2$. Let $\sigma$ be the automorphism of $\zK$ over $\C$ with $\sigma(z^{1/N})=z^{d/N}$. It extends $g\mapsto g(z^d)$ and satisfies $\ord\sigma(g)=d\ord g$. A \emph{rational transport regular at $0$} is a vector $f=(f_1,\dots,f_n)\in\C[[z]]^n$ with
\begin{equation}\label{p3:eq:transport}
f_i(z)=\frac{\varphi_i(z;f(z^d))}{\psi(z;f(z^d))}\quad(1\le i\le n),\qquad \psi\bigl(0;f(0)\bigr)\ne0,
\end{equation}
where $\varphi_i,\psi\in\C[z][Y_1,\dots,Y_n]$. It is a \emph{polynomial transport} if $\psi=1$. Here the common denominator $\psi$ is the product of the denominators of the rational transports of Section~\ref{p1:sec:1.3}.

\subsubsection*{One function}

\begin{theorem}\label{p3:thm:one}
Let $n=1$. Let $\varphi,\psi\in\C[z,Y]$ be coprime, of degree at most $t\ge1$ in $Y$ and at most $s$ in $z$. Let $f\in\C[[z]]$ be transcendental over $\C(z)$, with $\psi(0,f(0))\ne0$ and $f(z)=\varphi(z,f(z^d))/\psi(z,f(z^d))$.
\begin{enumerate}
\item[(a)] Let $P\in\C[z,W]$ be irreducible, of total degree $\ell$ and of degree $b\ge1$ in $W$. Then
\[
\ord P(z,f(z))\le(1+dt)\ell b+sb^2+\ell-b.
\]
Hence $\ord P(z,f(z))\le(dt+s+1)\ell^2$ for every nonzero $P$ of total degree at most $\ell$.
\item[(b)] If $P\ne0$ has degree at most $a$ in $z$ and at most $b$ in $W$, then $\ord P(z,f(z))\le(1+dt)ab+sb^2+a$.
\item[(c)] Let $t\ge2$ and let $G\in\Z[[z]]$ be the solution of $G(z)=z+G(z^d)^t$ with $G(0)=0$. Then $\ord P(z,G(z))\le dt\,\ell^2$ for every nonzero $P$ of total degree at most $\ell$. Equality holds for $P=W-z$. So $dt$ is the least constant $C$ with $\ord P(z,G)\le C\ell^2$ for all $\ell\ge1$ and all $P$.
\end{enumerate}
\end{theorem}

The function $G$ of (c) is transcendental over $\C(z)$ by Proposition~\ref{p7:prop:5.5}, and it is the case $\varphi=z+Y^t$, $\psi=1$, $s=1$ of (a) and (b). Part (b) for $G$ reads $\ord P(z,G)\le(1+dt)ab+b^2+a$. For $G$ and $d>t$, a bound of the shape of (b) with an effective but unspecified constant follows from T\"opfer's zero estimate \cite{Topfer96}. Theorem~\ref{p3:thm:one} gives explicit constants with no condition relating $d$ and $t$, and it covers rational transports.

The proof follows the roots of $P$ in $\zK$ through the transport. A root that is close to $f$ is mapped to a root that is closer, by the factor $d$. So close roots cannot form a cycle, and a resultant measures how close they can be.

\begin{proof}
Write $P=p_b(z)\prod_{i=1}^b(W-A_i)$ with $A_i\in\zK$, and put $\nu:=\ord p_b$. Since $P$ has total degree $\ell$, we have $\deg p_b\le\ell-b$, so $\nu\le\ell-b$. In the setting of (b) we have $\nu\le a$. Put $\kappa_i:=\ord(f-A_i)$. It is finite, because $A_i$ is algebraic over $\C(z)$ and $f$ is not. Then
\[
\ord P(z,f)=\nu+\sum_i\kappa_i.
\]
Call $A_i$ \emph{good} if $\kappa_i>0$. A good root has $\ord A_i\ge0$, because $\ord f\ge0$.

\emph{The transported polynomial.} Let $g(W,Y):=W\psi(z,Y)-\varphi(z,Y)$, a polynomial of formal degree $t$ in $Y$. Put
\[
Q(z,W):=\Res_Y\bigl(P(z^d,Y),g(W,Y)\bigr),
\]
the resultant for the formal degrees $b$ and $t$. The roots of $P(z^d,Y)$ are the $\sigma(A_k)$, since $P(z^d,\sigma(A_k))=\sigma(P(z,A_k))=0$. Hence
\[
Q=\pm\,p_b(z^d)^t\prod_{k=1}^b\bigl(W\psi(z,\sigma A_k)-\varphi(z,\sigma A_k)\bigr).
\]
The polynomials $\varphi$ and $\psi$ are coprime in $\C[z,Y]$, hence in $\C(z)[Y]$ by Gauss's lemma. So they have no common root in $\zK$, and no factor of the product is zero. Thus $Q\ne0$, and $Q$ has degree at most $b$ in $W$. In the Sylvester determinant every term is a product of $t$ coefficients $p_j(z^d)$ of $z$-degree at most $d\ell$ and of $b$ coefficients of $g$ of $z$-degree at most $s$. So every coefficient of $Q$ as a polynomial in $W$ has $z$-degree at most $dt\ell+bs$. If $\deg_zP\le a$, the bound is $dta+bs$.

\emph{The resultant.} Put $R:=\Res_W(P,Q)\in\C[z]$, for the formal degrees $b$ and $b$. Every term of the Sylvester determinant is a product of $b$ coefficients of $P$ and $b$ coefficients of $Q$. So
\[
\deg R\le b\ell+b(dt\ell+bs)=(1+dt)\ell b+sb^2,
\]
and $\deg R\le ab+b(dta+bs)$ if $\deg_zP\le a$. Since $P$ has exact degree $b$ in $W$,
\[
R=p_b(z)^b\prod_iQ(z,A_i)=\pm\,p_b(z)^b\,p_b(z^d)^{tb}\prod_{i,k}h_{ik},\qquad h_{ik}:=A_i\psi(z,\sigma A_k)-\varphi(z,\sigma A_k).
\]

\emph{Orders.} The coefficients of $\varphi$ and $\psi$ lie in $\C[z]$, and their degrees in $Y$ are at most $t$. So $\ord h_{ik}\ge\min(0,\ord A_i)+td\min(0,\ord A_k)$ for all $i,k$. Put $S_-:=\sum_k\min(0,\ord A_k)$. Let $r$ be the number of roots of negative order. The elementary symmetric function $e_r(A_1,\dots,A_b)$ has order exactly $S_-$, because the product of the $r$ roots of negative order has smaller order than every other product of $r$ roots. Since $e_r=\pm p_{b-r}/p_b$ and $\ord p_{b-r}\ge0$, we get $\nu+S_-\ge0$.

Let $A_i$ be good. Then $\ord(\sigma A_i-\sigma f)=d\kappa_i>0$. Since $\psi(z,\sigma f)=\psi(z,f(z^d))$ has the nonzero constant term $\psi(0,f(0))$, the series $\psi(z,\sigma A_i)$ has order $0$. Put $\tau(X):=\varphi(z,\sigma X)/\psi(z,\sigma X)$, so that $\tau(f)=f$ and $h_{ii}=\psi(z,\sigma A_i)\,(A_i-\tau(A_i))$. We have
\[
A_i-\tau(A_i)=(A_i-f)+\bigl(\tau(f)-\tau(A_i)\bigr).
\]
The polynomial $\varphi(z,u)\psi(z,v)-\varphi(z,v)\psi(z,u)$ vanishes at $u=v$, so it is $(u-v)E(z,u,v)$ with $E$ a polynomial. Hence $\tau(f)-\tau(A_i)$ is $\sigma(f-A_i)$ times an element of order at least $0$, and its order is at least $d\kappa_i>\kappa_i$. So $\ord h_{ii}=\kappa_i$, while the lower bound above gave $0$ for this pair. Adding up,
\[
\ord R\ge b(1+td)(\nu+S_-)+\sum_{\text{good }i}\kappa_i\ge\sum_{\text{good }i}\kappa_i.
\]

\emph{Case $R\ne0$.} Then $\sum_{\text{good}}\kappa_i\le\ord R\le\deg R$. The other $\kappa_i$ are at most $0$. So $\ord P(z,f)\le\nu+\deg R$, which gives the bounds of (a) and (b).

\emph{Case $R=0$.} Then $Q(z,A_i)=0$ for some $i$. The polynomial $P$ is irreducible of positive degree in $W$, so it is irreducible in $\C(z)[W]$ and divides $Q$ there. The roots of $Q$ are the $\tau(A_k)$ with $\psi(z,\sigma A_k)\ne0$. Let $S$ be the set of distinct roots of $P$, and $S'\subset S$ the set of those $A$ with $\psi(z,\sigma A)\ne0$. Then $S\subset\tau(S')$, so $|S|\le|S'|\le|S|$. Hence $S'=S$ and $\tau$ permutes $S$. For a good $A\in S$ the computation above gives $\ord(f-\tau(A))=\ord(\tau(f)-\tau(A))\ge d\ord(f-A)$. So $\tau(A)$ is good and closer to $f$. This is impossible around a cycle of $\tau$. So $P$ has no good root, and $\ord P(z,f)\le\nu$.

\emph{End of the proof of (a) and (b).} The function $b\mapsto(1+dt)\ell b+sb^2+\ell-b$ increases on $[1,\ell]$, and its value at $b=\ell$ is $(dt+s+1)\ell^2$. An irreducible $P$ of degree $0$ in $W$ is $c(z-z_0)$, of order at most $1$. A general $P$ is $c\prod_iP_i^{e_i}$ with $P_i$ irreducible. The order is additive, and $\sum_ie_i\ell_i^2\le(\sum_ie_i\ell_i)^2$. For (b), the function $(a,b)\mapsto(1+dt)ab+sb^2+a$ is superadditive, and a factor of degree $0$ in $W$ has order at most its degree $a_i$.

\emph{Proof of (c).} Here $\psi=1$ and $g=W-z-Y^t$. Only the degree of $Q$ changes. Put $N(u,V):=\prod_{\omega^t=1}P(u,\omega U)$ with $U^t=V$. It is invariant under $U\mapsto\omega U$, so it is a polynomial in $u$ and $V$. Each factor has total degree at most $\ell$ in $(u,U)$, so the monomials $u^IV^m$ of $N$ satisfy $I+tm\le t\ell$. The roots of $Y^t=W-z$ are the $\omega U$, so $Q=\pm N(z^d,W-z)$. A monomial $u^IV^m$ becomes $z^{dI}(W-z)^m$, of total degree $dI+m\le dt(\ell-m)+m\le dt\ell$. So $Q=\sum_\mu q_\mu(z)W^\mu$ with $\deg q_\mu\le dt\ell-\mu$. Give the coefficient of $W^j$ in $P$ or in $Q$ the weight $j$. The resultant of two polynomials of formal degree $b$ is isobaric of weight $b^2$. Indeed, replacing $W$ by $cW$ multiplies the coefficient of weight $j$ by $c^j$, divides every root by $c$, and multiplies the resultant by $c^{b^2}$ by the product formula above. So every term of $R$ is a product $\prod_{r\le b}p_{j_r}\prod_{r\le b}q_{\mu_r}$ with $\sum j_r+\sum\mu_r=b^2$, of degree at most $\sum(\ell-j_r)+\sum(dt\ell-\mu_r)=(1+dt)\ell b-b^2$. The rest of the proof is unchanged and gives
\[
\ord P(z,G)\le(\ell-b)+(1+dt)\ell b-b^2
\]
for irreducible $P$ with $b\ge1$. The right side has derivative $(1+dt)\ell-2b-1\ge(dt-1)\ell-1>0$ in $b$ on $[1,\ell]$, and its value at $b=\ell$ is $dt\ell^2$. The cases $b=0$ and reducible $P$ follow as before. Finally $G-z=G(z^d)^t$ has order $dt$.
\end{proof}

\subsubsection*{Several functions}

For $n\ge2$ we keep the induction of Proposition~\ref{p3:prop:3.9}, but we carry a bound that is linear in the degree. Its form is $I(X)\le B_j\deg(X)\,a(X)^j$ for varieties of dimension $j$. A cut of $X$ by a hypersurface $H$ then costs a factor linear in $\deg H$. The constant at the level of hypersurfaces is finite by Proposition~\ref{p3:prop:3.9}, and the induction bounds it by a power of itself less than $1$. The induction uses three lemmas. The first two are special to transports over $z^d$, and they take the place of Lemmas~\ref{p3:lem:3.6}--\ref{p3:lem:3.8}.

Let $f$ be a rational transport regular at $0$ as in \eqref{p3:eq:transport}. Let $t\ge1$ bound the total degrees of the $\varphi_i$ and of $\psi$ in $(z,Y)$. Put $t_1:=t$ if $\psi=1$ and $t_1:=t+1$ otherwise, and $\rho_1:=\log_dt_1$. Write $\Gamma=(z,f(z))$ and $\Gamma_1:=(z,f(z^d))$.

\begin{lemma}[splitting]\label{p3:lem:split}
Let $F\ne0$ be a polynomial of degree $E$, and put $\widetilde F(x):=\psi(x)^EF\bigl(x_1,\varphi_1(x)/\psi(x),\dots,\varphi_n(x)/\psi(x)\bigr)$, where $\varphi_i(x)$ and $\psi(x)$ are evaluated at $(z;Y)=(x_1;x_2,\dots,x_{n+1})$. Write
\[
\widetilde F(x)=\sum_{i=0}^{d-1}x_1^i\,F_i(x_1^d,x_2,\dots,x_{n+1}).
\]
Then $\deg F_i\le t_1E$ for all $i$, and
\[
\ord F(\Gamma)=\min_{F_i\ne0}\bigl(i+d\ord F_i(\Gamma)\bigr),
\]
where the numbers $i+d\ord F_i(\Gamma)$ are distinct for distinct $i$.
\end{lemma}

We call the $F_i$ the \emph{children} of $F$.

\begin{proof}
Write $F=\sum_kx_1^kF_k(x_2,\dots,x_{n+1})$ with $\deg F_k\le E-k$. The term $x_1^k\psi^E F_k(\varphi/\psi)=x_1^k\psi^k\cdot\psi^{E-k}F_k(\varphi/\psi)$ is a polynomial of degree at most $k+tk+t(E-k)\le t_1E$. If $\psi=1$ the degree is at most $tE$. So $\deg\widetilde F\le t_1E$, and the same holds for each $F_i$. Evaluate at $\Gamma_1$. By \eqref{p3:eq:transport}, $\widetilde F(\Gamma_1)=\psi(\Gamma_1)^EF(\Gamma)$, and $\psi(\Gamma_1)=\psi(z;f(z^d))$ is a unit of $\C[[z]]$. On the other side
\[
\widetilde F(\Gamma_1)=\sum_iz^iF_i\bigl(z^d,f(z^d)\bigr)=\sum_iz^i\,\bigl(F_i(\Gamma)\bigr)(z^d).
\]
The $i$-th term has order $i+d\ord F_i(\Gamma)$. These orders are distinct modulo $d$, so the order of the sum is their minimum. By (Ind), $F(\Gamma)\ne0$, so some $F_i$ is nonzero.
\end{proof}

\begin{lemma}[exit]\label{p3:lem:exit}
Let $X$ be a variety, $\delta:=\theta(X)$, $0\ne G\in I(X)$ and $q:=\ord G(\Gamma)$. There are an integer $\mu\ge1$ with $d^{\mu-1}\le q/\delta$ and a polynomial $H\notin I(X)$ with $\deg H\le t_1^\mu\deg G$ and $\ord H(\Gamma)\ge(\delta-d+1)/d$.
\end{lemma}

\begin{proof}
Put $F_0:=G$. Suppose $F_l\in I(X)$ is nonzero, of degree at most $t_1^l\deg G$. Every child $H$ of $F_l$ satisfies $i+d\ord H(\Gamma)\ge\ord F_l(\Gamma)\ge\delta$ by Lemma~\ref{p3:lem:split}, so $\ord H(\Gamma)\ge(\delta-d+1)/d$. If some child is not in $I(X)$, take it as $H$ and put $\mu:=l+1$. Otherwise let $F_{l+1}$ be the nonzero child at which the minimum of Lemma~\ref{p3:lem:split} is attained. Then $F_{l+1}\in I(X)$, $\deg F_{l+1}\le t_1^{l+1}\deg G$ and $\ord F_{l+1}(\Gamma)\le\ord F_l(\Gamma)/d$. So $\delta\le\ord F_l(\Gamma)\le q/d^l$ as long as the chain continues. Hence the chain stops at some $l$ with $d^l\le q/\delta$, and $\mu=l+1$ satisfies $d^{\mu-1}\le q/\delta$.
\end{proof}

For a variety $X$ of dimension $j\ge1$ put $c_1(X):=\max_{\alpha\in\zFib(X)}\zclos(\alpha)$. By Lemma~\ref{p3:lem:3.2}, $I(X)\le\deg(X)\,c_1(X)$ and $c_1(X)\le\theta(X)$.

\begin{lemma}[codimension]\label{p3:lem:W}
Let $X$ be a variety of dimension $j\ge1$, $a:=a(X)$, $c_1:=c_1(X)$, and let $\Lambda\ge1$. Then one of the following holds.
\begin{enumerate}
\item[(A)] There is $H\notin I(X)$ with $\deg H\le a$ and $\ord H(\Gamma)\ge c_1/\Lambda$. Then the components $X_i$ of $X\cap Z(H)$ and their multiplicities $\mu_i$ satisfy $\sum_i\mu_iI(X_i)\ge I(X)/\Lambda$.
\item[(B)] $c_1>\Lambda\binom{a+n}{n+1}/2\ge\Lambda a^{n+1}/(2(n+1)!)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose (A) fails, and put $s:=\lceil c_1/\Lambda\rceil$. Then every polynomial of degree at most $a$ and order at least $s$ along $\Gamma$ lies in $I(X)$. Over $\Qbar$, these polynomials form a subspace of codimension at most $s$ in $\Qbar[x]_{\le a}$, cut out by $s$ linear conditions. The subspace $I(X)_{\le a}$ has codimension at least $M:=\binom{a+n}{n+1}$, because no nonzero polynomial of degree less than $a$ lies in $I(X)$. Its codimension is also at least $2$, because $1$ and a coordinate that is not constant on $X$ are independent modulo $I(X)$. So $\max(M,2)\le s<c_1/\Lambda+1$, and $c_1>\Lambda(\max(M,2)-1)\ge\Lambda M/2$. Finally $M\ge a^{n+1}/(n+1)!$.

In case (A), $\zclos(\alpha)\le c_1\le\Lambda\ord H(\Gamma)$ for every $\alpha\in\zFib(X)$, so $\min(\ord H(\Gamma),\zclos(\alpha))\ge\zclos(\alpha)/\Lambda$. Now (K2) and Lemma~\ref{p3:lem:3.2}(a) give the inequality.
\end{proof}

The exponent $n+1$ is the exponent of Theorem~\ref{p3:thm:3.1}, and the optimal exponent of Zorin's estimates \cite{ZorOrd}. The point of the next theorem is the explicit constant.

\begin{theorem}\label{p3:thm:explicit}
Let $n\ge2$, let $f\in K_0[[z]]^n$ be a rational transport regular at $0$ over $z^d$ with $\varphi_i,\psi\in K_0[z,Y]$ of total degree at most $t\ge1$, and assume \textup{(C)} for $R_i=\psi(z;Y)W_i-\varphi_i(z;Y)$ and \textup{(Ind)}. Define $t_1$ and $\rho_1$ as above. If $(n-2)\rho_1<1$, then
\[
\ord P(z,f(z))\le K\ell^{n+1},\qquad K\le\Bigl[(2dt_1)^{n+\rho_1}\bigl(2(n+1)!\bigr)^{(n-1)\rho_1}\Bigr]^{1/(1-(n-2)\rho_1)},
\]
for every nonzero $P$ of total degree at most $\ell$. For $n=2$ there is no condition on $\rho_1$, and $K\le4\cdot24^{\rho_1}d^2t_1^{3+\rho_1}$.
\end{theorem}

For a polynomial transport $t_1=t$, and for $n=2$ the constant is $4\cdot24^\rho d^2t^{3+\rho}$ with $\rho=\log_dt$. By Lemma~\ref{p12:lem:C}, condition (C) holds for polynomial transports with (Ind). So Theorem~\ref{p3:thm:explicit} applies to the root towers of Theorem~\ref{intro:thm:towers} whose right-hand sides have total degree at most $t$ in $(z,Y)$, for $n=2$, and for $n=3$ when $t<d$.

\begin{proof}
Let $K$ be the supremum of $\ord P(\Gamma)/(\deg P)^{n+1}$ over irreducible $P$. It is finite by Proposition~\ref{p3:prop:3.9} with $j=n$, since $I(Z(P))=\ord P(\Gamma)$ and $\deg Z(P)=\deg P$. Put $K':=\max(1,K)$ and
\[
\Lambda:=(2dt_1)^{1/(1+\rho_1)}\bigl(2(n+1)!\,K'\bigr)^{\rho_1/(1+\rho_1)}.
\]
Since $d^{\rho_1}=t_1$ and $K'\ge1$, we have $\Lambda^{1+\rho_1}\ge2dt_1\cdot2^{\rho_1}=(2d)^{1+\rho_1}$, so $\Lambda\ge2d$.

\emph{Claim.} For $0\le j\le n-1$ and every variety $X$ of dimension $j$,
\[
I(X)\le\Lambda^j\deg(X)\,a(X)^j.
\]
For $j=0$ this is \eqref{p3:eq:3.2}. Let $1\le j\le n-1$, assume the claim in dimension $j-1$, and let $X$ have dimension $j$, $N:=\deg X$ and $a:=a(X)$. Let $G\in I(X)$ have degree $a$. It is irreducible, since $I(X)$ is prime and $a$ is minimal. So $q:=\ord G(\Gamma)\le K'a^{n+1}$.

Let $H\notin I(X)$, and let $X_i$, $\mu_i$ be as in Lemma~\ref{p3:lem:K}. Each $X_i$ has dimension $j-1$ and satisfies $a(X_i)\le a$, because $G$ is a nonzero element of $I(X_i)$. By the claim in dimension $j-1$ and (K1),
\begin{equation}\label{p3:eq:cutcost}
\sum_i\mu_iI(X_i)\le\Lambda^{j-1}a^{j-1}\sum_i\mu_i\deg X_i\le\Lambda^{j-1}a^{j-1}N\deg H.
\end{equation}
Apply Lemma~\ref{p3:lem:W} with this $\Lambda$. In case (A), $\deg H\le a$ and \eqref{p3:eq:cutcost} give $I(X)\le\Lambda\cdot\Lambda^{j-1}Na^j$.

In case (B), put $\delta:=\theta(X)$. Then $\delta\ge c_1(X)>\Lambda a^{n+1}/(2(n+1)!)$. If $\delta<2d-2$, then $I(X)\le Nc_1(X)\le N\delta<2dN\le\Lambda^jNa^j$. Otherwise Lemma~\ref{p3:lem:exit} gives $\mu$ and $H$. Since $\delta\ge2d-2$, we have $\ord H(\Gamma)\ge(\delta-d+1)/d\ge\delta/(2d)\ge\zclos(\alpha)/(2d)$ for every $\alpha\in\zFib(X)$. So (K2) and Lemma~\ref{p3:lem:3.2}(a) give $\sum_i\mu_iI(X_i)\ge I(X)/(2d)$. With \eqref{p3:eq:cutcost} and $\deg H\le t_1^\mu a$,
\[
I(X)\le2d\,t_1^\mu\Lambda^{j-1}Na^j.
\]
Here $t_1^{\mu-1}=(d^{\mu-1})^{\rho_1}\le(q/\delta)^{\rho_1}<(2(n+1)!\,K'/\Lambda)^{\rho_1}$. By the choice of $\Lambda$, $2dt_1(2(n+1)!\,K'/\Lambda)^{\rho_1}=\Lambda$. So $I(X)\le\Lambda^jNa^j$, which proves the claim.

\emph{The hypersurfaces.} Let $P$ be irreducible of degree $a$, $X:=Z(P)$ and $I:=\ord P(\Gamma)=I(X)$. Every nonzero element of $I(X)=(P)$ has order at least $I$, so $\theta(X)=I$. If $I<2d-2$, then $I\le2dt_1\Lambda^{n-1}a^{n+1}$. Otherwise let $P_i$ be the child of $P$ at which the minimum of Lemma~\ref{p3:lem:split} is attained. It has degree at most $t_1a$ and order at most $I/d<I$, so it is not in $(P)$. Its order is at least $(I-d+1)/d\ge I/(2d)\ge\zclos(\alpha)/(2d)$ for $\alpha\in\zFib(X)$, by Lemma~\ref{p3:lem:3.2}(b). By (K2), (K1) and the claim in dimension $n-1$,
\[
I\le2d\,\Lambda^{n-1}a^{n-1}\cdot a\cdot t_1a=2dt_1\Lambda^{n-1}a^{n+1}.
\]
Hence $K'\le2dt_1\Lambda^{n-1}$, that is
\[
K'\le(2dt_1)^{1+(n-1)/(1+\rho_1)}\bigl(2(n+1)!\bigr)^{(n-1)\rho_1/(1+\rho_1)}K'^{\,(n-1)\rho_1/(1+\rho_1)}.
\]
The exponent $(n-1)\rho_1/(1+\rho_1)$ is less than $1$ exactly when $(n-2)\rho_1<1$. Since $K'$ is finite, we may divide and raise both sides to the power $(1+\rho_1)/(1-(n-2)\rho_1)$. This gives the bound for $K$. For $n=2$ it reads $K\le(2dt_1)^{2+\rho_1}12^{\rho_1}=4\cdot24^{\rho_1}d^2t_1^{3+\rho_1}$, using $d^{\rho_1}=t_1$. A reducible $P=c\prod_iP_i^{e_i}$ has $\ord P(\Gamma)=\sum_ie_i\ord P_i(\Gamma)\le K\sum_ie_i(\deg P_i)^{n+1}\le K\ell^{n+1}$.
\end{proof}

The jets $(z,G,\delta G)$ of the function $G$ of Theorem~\ref{p3:thm:one}(c) form a polynomial transport of total degree $t$, since $\delta G(z)=z+dt\,G(z^d)^{t-1}\,(\delta G)(z^d)$. They satisfy (Ind) by Proposition~\ref{p7:prop:5.5}. We have $G=z+z^{dt}+t\,z^{d^2t+dt-d}+\cdots$, so the linear form $dtW_1-W_2-(dt-1)z$ has order $d^2t+dt-d$ along $\Gamma$. Hence the best constant for these jets lies between $d^2t+dt-d$ and $4\cdot24^\rho d^2t^{3+\rho}$. Its value is not known.
\section{Auxiliary polynomials}\label{p4:sec:4}

The main theorem is proved from a sequence of auxiliary polynomials $Q^{(\ell)}\in\Z[z,Y]$ that are small but nonzero at the points $(x_j,f(x_j))$. This is the Siegel property (AUX$_a$) of Section~\ref{p1:sec:1.7}. Its range exponent $a$ is the factor $a$ on the left of the inequality of the main theorem, so every lowering of $a$ widens the range of that theorem. This section constructs the polynomials and computes the exponent.

We prove four things. First, (AUX$_{n+1}$) holds for every correspondence with (Ind), with no growth hypothesis (Theorem~\ref{p4:thm:4.3}). Second, (AUX$_a$) holds with $a=a(\rhog)=(1+(n+1)\rhog)/(1+\rhog)$ when the defect $\kappa$ of Section~\ref{p1:sec:1.8} is at most $0$ (Theorem~\ref{p4:thm:4.6}), and the defect of an independent tower is never negative (Proposition~\ref{p4:prop:4.7}). Third, for $p=c z^k$ the defect vanishes (Theorem~\ref{p4:thm:4.9}), and the growth hypothesis is automatic for polynomial transports (Theorem~\ref{p12:thm:A}). Fourth, for polynomials $p$ over $\Q$ the defect of $p$ vanishes only for $p=cz^k$ (Section~\ref{p4:sec:4.6}). Example~\ref{p12:ex:C.2} shows that this last statement fails for rational maps. All statements of the section are proved for a number field $K_0$ and a rational map $p$ as in Section~\ref{p1:sec:1.2}, except those of Section~\ref{p4:sec:4.6}, which are for polynomials over $\Q$ only.

\subsection{Taylor coefficients at every place}\label{p4:sec:4.1}

A Siegel lemma needs bounds for the Taylor coefficients of the $f_i$ at every place of $K_0$. The next lemma obtains them from the correspondence alone. The tail of $f$ after a suitable truncation is the fixed point of a map that contracts both $z$-adically and in a weighted norm at each place.

\begin{lemma}[coefficients at all places]\label{p4:lem:4.1}
Assume \textup{(C)} and \textup{(Ind)}. For every embedding $\tau\colon K_0\to\C$ there are $\varrho_\tau\in(0,1]$ and $B_\tau\ge1$ with $|\tau([z^m]f_i)|\le B_\tau\varrho_\tau^{-m}$ for all $i,m$. For every finite place $v$ there are $\varrho_v\in(0,1]$ and $B_v\ge1$ with $\|[z^m]f_i\|_v\le B_v\varrho_v^{-m}$, and $\varrho_v=B_v=1$ for all but finitely many $v$. Consequently:
\begin{enumerate}
\item[(a)] there are integers $g,q\ge1$ with $g\,q^m[z^m]f_i\in\OO_0$ for all $i,m$.
\item[(b)] every conjugate series $f_i^\tau$ has positive radius of convergence, and there are $R_0\in(0,1)$ and $C_f\ge1$ such that every $f_i^\tau$ is holomorphic and bounded by $C_f$ on $|z|\le R_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\zr\subset K_0(z)$ be the ring of rational functions regular at $0$. Then $\zr\subset K_0[[z]]$. Write $p=z^k\pi$ with $\pi\in\zr$ and $\pi(0)\ne0$. Let $M_W:=\ord_0\zJW(\gamma)$, which is finite by Lemma~\ref{p1:lem:1.2}(d), and fix $M>M_W$. Let $\zT$ be the truncation of $f$ at order $M$, and put $u:=(f-\zT)/z^M\in K_0[[z]]^{n}$. Put $J(z):=(\partial R/\partial W)(z;\zT,\zT\circ p)$, a matrix over $\zr$. Then $\det J\equiv\zJW(\gamma)$ modulo $z^M$, so $\det J=z^{M_W}\varepsilon(z)$ with $\varepsilon\in\zr$ and $\varepsilon(0)\ne0$. Apply Taylor's formula to the polynomial $R$ at $(z;\zT,\zT\circ p)$ with increments $h_W=z^Mu$ and $h_Y=p^M(u\circ p)=z^{kM}\pi^M(u\circ p)$. Since $R(z;f,f\circ p)=0$,
\[
0=R_0+J z^Mu+J_Yz^{kM}\pi^M(u\circ p)+\sum_{|\nu|\ge2}R_\nu(z)h^\nu,\qquad R_0:=R(z;\zT,\zT\circ p),
\]
where $J_Y$ and the $R_\nu$ have entries in $\zr$. Multiply by the adjugate of $J$ and divide by $z^{M+M_W}\varepsilon$. Every term with $|\nu|\ge2$ is divisible by $z^{2M}$, and $2M-M-M_W\ge1$, $kM-M-M_W\ge1$. So $\zadj(J)R_0$ is divisible by $z^{M+M_W}$, and
\begin{equation}\label{p4:eq:4.1}
u=\Phi(u):=A_0+z\,\Phi_1(u,u\circ p),
\end{equation}
where $A_0:=-\zadj(J)R_0/(z^{M+M_W}\varepsilon)\in\zr^{n}$ and $\Phi_1$ is a polynomial in the coordinates of $u$ and $u\circ p$ with coefficients in $\zr$. Let $m_\Phi$ be its number of monomials and $\delta_\Phi$ its degree. For any field $F\supset K_0$ the map $\Phi$ is a contraction for the $z$-adic topology of $F[[z]]^{n}$. Indeed, $u\equiv u'$ mod $z^i$ implies $\Phi(u)\equiv\Phi(u')$ mod $z^{i+1}$, as $u\circ p\equiv u'\circ p$ mod $z^{ki}$. So $u$ is the only formal fixed point of $\Phi$, and $u=\lim\Phi^i(0)$. For an embedding $\tau$, the conjugate $\tau(u)$ is the only formal fixed point of the conjugate map $\tau(\Phi)$, built from $\tau(A_0)$, $\tau(\Phi_1)$ and $\tau(p)$.

\emph{Almost all finite places.} Finitely many elements of $\zr$ occur: $A_0$, the coefficients of $\Phi_1$, and $\pi$. For all but finitely many $v$ they lie in $\OO_v[[z]]$, since their numerators have $v$-integral coefficients and their denominators have $v$-integral coefficients and $v$-unit constant term. For all but finitely many $v$ the coefficients of $\zT$ are also $v$-integral. For such $v$ the map $\Phi$ sends $\OO_v[[z]]^{n}$ into itself. This set is $z$-adically closed. So $u\in\OO_v[[z]]^{n}$ and $f\in\OO_v[[z]]^{n}$.

\emph{Any place.} Let $|\cdot|$ be the absolute value of a completion. For an embedding $\tau$ this is $\C$ with the data conjugated by $\tau$. For a finite $v$ it is the completion of an algebraic closure of $K_{0,v}$. For $\rho>0$ let $|g|_\rho:=\sum_m|g_m|\rho^m$ in the archimedean case and $|g|_\rho:=\sup_m|g_m|\rho^m$ in the ultrametric case. Let $\zBan_\rho$ be the Banach algebra of the series with $|g|_\rho<\infty$. Then $|gh|_\rho\le|g|_\rho|h|_\rho$, and $|g|_\rho$ does not decrease with $\rho$. Every element of $\zr$ lies in $\zBan_\rho$ for small $\rho$. Choose $\rho_0>0$ such that the elements of $\zr$ that occur lie in $\zBan_{\rho_0}$ with norms at most $C_\Phi$, and $|p|_\rho\le\rho$ for $\rho\le\rho_0$. This is possible because $|p|_\rho\le\rho^k|\pi|_{\rho_0}$ and $k\ge2$. For $g\in\zBan_\rho$ and $\rho\le\rho_0$ we have $g\circ p=\sum_mg_mp^m$, so $|g\circ p|_\rho\le|g|_\rho$. Let $B_0:=1+|A_0|_{\rho_0}$. For vectors take the maximum of the norms of the coordinates.

Let $\rho\le\rho_0$ with $4\rho\,m_\Phi C_\Phi\delta_\Phi(1+2B_0)^{\delta_\Phi}\le1$. Then $\Phi$ maps the ball $\{|u|_\rho\le2B_0\}$ into itself, since $|z\Phi_1(u,u\circ p)|_\rho\le\rho\,m_\Phi C_\Phi(1+2B_0)^{\delta_\Phi}\le B_0$. Moreover $|\Phi(u)-\Phi(u')|_\rho\le\frac12|u-u'|_\rho$ on this ball. Indeed, a difference of monomials of degree at most $\delta_\Phi$ in arguments of norm at most $2B_0$ is at most $\delta_\Phi(2B_0)^{\delta_\Phi-1}$ times the largest difference of arguments, and $|u\circ p-u'\circ p|_\rho\le|u-u'|_\rho$. The ball is complete, so $\Phi$ has a fixed point $u^*$ in it. It is a formal fixed point, hence $u^*=u$, respectively $u^*=\tau(u)$. So the $m$-th coefficient of $u$ is at most $2B_0\rho^{-m}$ in this absolute value. The same holds for $f=\zT+z^Mu$ with other constants.

(a) For each of the finitely many exceptional finite $v$ there are integers $a_v,b_v\ge0$ with $v([z^m]f_i)\ge-b_v-a_vm$. Take $g,q\in\Z_{>0}$ divisible by the corresponding powers of the residue characteristics.

(b) Put $R_0:=\frac12\min_\tau\varrho_\tau$ and apply Cauchy's estimate.
\end{proof}

For $K_0=\Q$ this is the statement that $E^{m+1}[z^m]f_i\in\Z$ with $E=gq$. So geometric denominators are not a hypothesis for any shape of tower.

\subsection{(AUX\texorpdfstring{$_{n+1}$}{n+1}) for every correspondence}\label{p4:sec:4.2}

The construction of Theorem~\ref{p4:thm:4.3} is the classical one of Mahler's method: choose the coefficients of $Q$ by Siegel's lemma so that $Q(z,f(z))$ vanishes to high order at $0$. The zero estimate of Theorem~\ref{p3:thm:3.1} bounds this order from above. This gives both halves of the two-sided bound in (AUX$_{n+1}$).

\emph{Siegel's lemma} \cite[Lemma~2.9.1]{BombieriGubler}, \cite{BV83}. A system of $M_e$ linear equations in $U>M_e$ unknowns with integer coefficients of absolute value at most $A_s$ has a nonzero integer solution with all coordinates at most $(UA_s)^{M_e/(U-M_e)}$ in absolute value.

\begin{theorem}[(AUX$_{n+1}$)]\label{p4:thm:4.3}
Assume \textup{(C)} and \textup{(Ind)}. Let $\alpha$ be an algebraic point such that $x_l=p^l(\alpha)$ is defined and nonzero for all $l$, $x_l\to0$, and the $f_i$ are given by their series at the orbit points $x_j$ for $j$ large. Then \textup{(AUX$_{n+1}$)} holds with $c_0=g_1/(6\delta_0\,(n+1)!)$ and $C_L=2g_2C_Z$. Here $g_1,g_2$ are the constants of Lemma~\textup{\ref{p1:lem:1.1}(a)} and $C_Z$ is the constant of Theorem~\textup{\ref{p3:thm:3.1}}. No growth hypothesis is used.
\end{theorem}

\begin{proof}
Let $R_0,C_f$ be as in Lemma~\ref{p4:lem:4.1}(b), let $g,q$ be as in Lemma~\ref{p4:lem:4.1}(a), and let $\omega_1,\dots,\omega_{\delta_0}$ be a $\Z$-basis of $\OO_0$. Let $U:=\binom{\ell+n+1}{n+1}$ be the number of monomials $\mu=z^{\nu_z}\prod_{i=1}^nf_i^{\nu_i}$ with $|\nu|\le\ell$, and put $M:=\lfloor U/(2\delta_0)\rfloor$. For such $\mu$ we have $g^\ell q^m[z^m]\mu\in\OO_0$, since $[z^m]\mu$ is a sum of products of at most $\ell$ coefficients $[z^{m_l}]f_{i_l}$ with $\sum m_l\le m$. Also $|\tau([z^m]\mu)|\le C_f^\ell R_0^{-m}$ for every $\tau$, by Cauchy's estimate for $\mu^\tau$ on $|z|=R_0$.

For $Q=\sum_\mu q_\mu\mu$ with $q_\mu\in\Z$ write $Q(z,f)=\sum_ic_i(Q)z^i$ with $c_i(Q)=\sum_\mu q_\mu[z^i]\mu\in K_0$. The trace form is nondegenerate. So $c_m(Q)=0$ if and only if $\sum_\mu q_\mu\zTr_{K_0/\Q}(\omega_eg^\ell q^m[z^m]\mu)=0$ for $e=1,\dots,\delta_0$. For $m<M$ these are $\delta_0M\le U/2$ linear equations with integer coefficients of absolute value at most $\delta_0\max_{e,\tau}|\tau\omega_e|\,g^\ell q^mC_f^\ell R_0^{-m}\le\exp(C(\ell+M))$. Siegel's lemma gives $Q=Q^{(\ell)}\in\Z[z,Y]\setminus\{0\}$ with $\log\max|q_\mu|\le\log U+C(\ell+M)$. So $\log\|Q\|_1\le C_9'\ell^{n+1}$.

Put $\zR(z):=Q(z,f(z))=\sum_{i\ge m}c_iz^i$ with $c_m\ne0$. Here $\zR\ne0$ by (Ind), $m\ge M\ge\ell^{n+1}/(3\delta_0\,(n+1)!)$ for $\ell\ge\ell_0$, and $m\le C_Z\ell^{n+1}$ by Theorem~\ref{p3:thm:3.1}. For every $\tau$ and $i$ we have $|\tau(c_i)|\le\|Q\|_1C_f^\ell R_0^{-i}$. The algebraic integer $g^\ell q^mc_m\ne0$ has norm of absolute value at least $1$. Hence
\[
|c_m|\ge(g^\ell q^m)^{-\delta_0}\bigl(\|Q\|_1C_f^\ell R_0^{-m}\bigr)^{-(\delta_0-1)}\ge\exp(-C_{10}\ell^{n+1}),\qquad |c_m|\le\exp(C_{10}\ell^{n+1}).
\]
For $|x|\le R_0/2$ we have $|\zR(x)-c_mx^m|\le2\|Q\|_1C_f^\ell(|x|/R_0)^{m+1}$. Let $C_9''$ be so large that $\log(1/|x|)\ge C_9''\ell^{n+1}$ implies the three conditions $|x|\le R_0/2$, $2\|Q\|_1C_f^\ell R_0^{-m-1}|x|\le|c_m|/2$ and $2(C_{10}\ell^{n+1}+1)\le\log(1/|x|)$. Each requirement is of the form $\log(1/|x|)\ge C\ell^{n+1}$. Then $\frac12|c_m||x|^m\le|\zR(x)|\le\frac32|c_m||x|^m$ and, since $m\ge1$,
\[
-2m\log(1/|x|)\le\log|\zR(x)|\le-(m/2)\log(1/|x|).
\]
Take $x=x_j$. By Lemma~\ref{p1:lem:1.1}(a), $\log(1/|x_j|)\ge g_1N_j\ge C_9''\ell^{n+1}$ when $N_j\ge(C_9''/g_1)\ell^{n+1}$. Then
\[
-2C_Zg_2\,\ell^{n+1}N_j\le\log|Q(x_j,f(x_j))|\le-\frac{g_1}{6\delta_0\,(n+1)!}\,\ell^{n+1}N_j.
\]
This is (AUX$_{n+1}$) with $C_9:=\max(C_9',C_9''/g_1)$.
\end{proof}

The range $C_9\ell^{n+1}\le N_j$ is forced twice in this proof. It is forced by the height of $Q$, and by the term $m\log(1/R_0)$ in the comparison of the leading Taylor term with the tail. Both come from $R_0<1$ and from the denominators $q^m$. The defect of Section~\ref{p4:sec:4.4} measures exactly these two losses.

\subsection{A Siegel lemma with successive distances, in blocks}\label{p4:sec:4.3}

To lower the range exponent below $n+1$ one must not count each vanishing condition at its full size. The conditions $c_m(Q)=0$ become nearly dependent on the earlier ones once the Taylor coefficients are measured in the coordinate of a conformal map. The next lemma prices each condition by its distance to the span of the earlier ones. For $K_0=\Q$ it is the Siegel lemma with successive distances, with one row per condition. The block form, with $\delta_0$ rows per condition, is what the number-field case needs.

\begin{lemma}\label{p4:lem:4.4}
Let $\delta:=\delta_0$ and $C_\delta:=\delta^{\delta/2}|\zdisc K_0|^{1/2}$. Let $\mathbf c_0,\dots,\mathbf c_{M-1}\in K_0^U$ with $\delta M<U$. Let $\za_m$ be fractional ideals of $K_0$ with $\za_m c_{m,\mu}\subset\OO_0$ for every coordinate $c_{m,\mu}$ of $\mathbf c_m$. Let $b_{m,\tau}$ be positive reals, indexed by $m$ and the embeddings $\tau$ of $K_0$, with $b_{m,\bar\tau}=b_{m,\tau}$ and
\[
\zdist\bigl(\tau(\mathbf c_m),\ \zspan_\C\{\tau'(\mathbf c_i):i<m,\ \text{all }\tau'\}\bigr)\le b_{m,\tau},
\]
the distance being Hermitian in $\C^U$. Put $\beta_m:=N(\za_m)\prod_\tau b_{m,\tau}$ and $\beta_m^+:=\max(1,\beta_m)$. Then there is $x\in\Z^U\setminus\{0\}$ with $\langle\mathbf c_m,x\rangle=0$ for all $m<M$ and
\[
\|x\|_2\le\sqrt U\Bigl(\prod_{m<M}C_\delta\beta_m^+\Bigr)^{1/(U-\delta M)}.
\]
\end{lemma}

\begin{proof}
For $\lambda\in\za_m$ put $L_m(\lambda):=(\zTr_{K_0/\Q}(\lambda c_{m,\mu}))_\mu=\sum_\tau\tau(\lambda)\tau(\mathbf c_m)\in\Z^U$. For $x\in\Z^U$ we have $\langle\mathbf c_m,x\rangle=0$ if and only if $\langle L_m(\lambda),x\rangle=\zTr(\lambda\langle\mathbf c_m,x\rangle)=0$ for all $\lambda\in\za_m$. Let $V_m$ be the real span of the $L_i(\lambda)$ with $i\le m$ and $\lambda\in\za_i$, and put $V_{-1}:=0$. For a $\Z$-basis $(\lambda_e)$ of $\za_i$ the matrix $(\tau(\lambda_e))$ is invertible. Hence $V_m\otimes\C=\zspan_\C\{\tau(\mathbf c_i):i\le m,\ \text{all }\tau\}$. The space $V_m$ is rational, so $\Lambda_m:=V_m\cap\Z^U$ is a lattice of rank $\dim V_m$, and $\Lambda_{m-1}=\Lambda_m\cap V_{m-1}$. Let $P$ be the orthogonal projection onto $V_{m-1}^\perp$, and put $r_m:=\dim V_m-\dim V_{m-1}\le\delta$.

\emph{Claim: $\det\Lambda_m\le\det\Lambda_{m-1}\cdot C_\delta\beta_m^+$.} By the standard formula for a lattice and its intersection with a subspace, $\det\Lambda_m=\det\Lambda_{m-1}\cdot\det(P\Lambda_m)$, where $P\Lambda_m$ is a lattice of rank $r_m$ \cite{Cassels59,BV83}. If $r_m=0$ there is nothing to prove. The subgroup $\zM:=\{PL_m(\lambda):\lambda\in\za_m\}$ of $P\Lambda_m$ spans $PV_m$. So it is a sublattice of full rank, and $\det(P\Lambda_m)\le\det\zM$. Put $w_\tau:=P(\tau(\mathbf c_m))\in\C^U$, with $P$ extended $\C$-linearly. The extension is the Hermitian projection onto the complement of $V_{m-1}\otimes\C$. So $\|w_\tau\|\le b_{m,\tau}$, $w_{\bar\tau}=\overline{w_\tau}$, and $PL_m(\lambda)=\sum_\tau\tau(\lambda)w_\tau$.

The real-linear map $\zLL\colon K_0\otimes\R\cong\R^\delta\to PV_m$, $\lambda\mapsto\sum_\tau\tau(\lambda)w_\tau$, has image of dimension $r_m$ and maps the lattice $\za_m$ onto the lattice $\zM$ of rank $r_m$. So its kernel $\zN$, of dimension $\delta-r_m$, is spanned by $\zN\cap\za_m$, a lattice of rank $r':=\delta-r_m$. The quadratic form $q(\lambda):=\|\zLL(\lambda)\|^2$ satisfies
\[
q(\lambda)\le\Bigl(\sum_\tau|\tau\lambda|\,\|w_\tau\|\Bigr)^2\le q_0(\lambda):=\delta\sum_\tau b_{m,\tau}^2|\tau(\lambda)|^2,
\]
and $q_0$ is a positive definite form on $\R^\delta$. The form $q$ induces a positive definite form $\bar q$ on $\R^\delta/\zN$ with $\det\zM=\det(\za_m/(\zN\cap\za_m);\bar q)$. The quotient form $\bar q_0(\bar\lambda):=\min_{\nu\in\zN}q_0(\lambda+\nu)$ is positive definite and $\bar q\le\bar q_0$. Hence
\[
\det\zM\le\det(\za_m/(\zN\cap\za_m);\bar q_0)=\det(\za_m;q_0)/\det(\zN\cap\za_m;q_0).
\]
Here $\det(\za_m;q_0)=\delta^{\delta/2}|\zdisc K_0|^{1/2}N(\za_m)\prod_\tau b_{m,\tau}=C_\delta\beta_m$. Indeed, the Gram matrix of a $\Z$-basis $(\lambda_e)$ is $\delta\,\Omega^*\operatorname{diag}(b_{m,\tau}^2)\Omega$ with $\Omega=(\tau(\lambda_e))_{\tau,e}$, and $|\det\Omega|^2=N(\za_m)^2|\zdisc K_0|$. Every nonzero $\lambda\in\za_m$ has $|N(\lambda)|\ge N(\za_m)$. So by the inequality of the arithmetic and geometric means, $q_0(\lambda)\ge\delta^2(\prod_\tau b_{m,\tau}^2|\tau\lambda|^2)^{1/\delta}\ge\delta^2\beta_m^{2/\delta}$. By Minkowski's first theorem, a lattice of rank $r'$ and determinant $\Delta'$ has a nonzero vector of length at most $\sqrt{r'}\Delta'^{1/r'}$ \cite[Chapter~III, \S2]{Cassels59}. So $\det(\zN\cap\za_m;q_0)\ge(\delta\beta_m^{1/\delta}/\sqrt{r'})^{r'}\ge\beta_m^{r'/\delta}$. For $r'=0$ the determinant is $1$. Hence $\det\zM\le C_\delta\beta_m^{1-r'/\delta}=C_\delta\beta_m^{r_m/\delta}\le C_\delta\beta_m^+$. This proves the claim.

So $\det(V\cap\Z^U)\le\prod_{m<M}C_\delta\beta_m^+$ for $V:=V_{M-1}$. The lattice $\Lambda:=\{x\in\Z^U:x\perp V\}$ has rank $r:=U-\dim V\ge U-\delta M\ge1$. A primitive sublattice of $\Z^U$ and its orthogonal lattice have equal determinants \cite{Cassels59,BV83}, so $\det\Lambda=\det(V\cap\Z^U)$. By Minkowski's first theorem $\Lambda$ contains a nonzero $x$ with $\|x\|_2\le\sqrt r(\det\Lambda)^{1/r}\le\sqrt U(\prod C_\delta\beta_m^+)^{1/(U-\delta M)}$, the product being at least $1$.
\end{proof}

\subsection{The defect theorem}\label{p4:sec:4.4}

We use the notation of Section~\ref{p1:sec:1.8}: the datum $\zU$ given by (U1), (U2), (U3), the growth exponent $\rhog$, $\theta_g=\rhog/(1+\rhog)$, $a=a(\rhog)$, and the defect $\kappa$. The idea is to measure the $m$-th vanishing condition in the coordinate $w=\Psi_\tau(z)$ of the conformal map at each embedding, and in the arithmetic radius at each finite place of $S_f$. The losses $R_\tau^{-m}$ and $R_v^{-m}$ then combine, by the product formula, into the single factor $e^{\delta_0\kappa m}$. When $\kappa\le0$ only the growth terms remain, and they are of size $\ell^a$.

Under (U3), $G_{\mathrm{id}}(z)+\log|z|$ is harmonic and bounded near $0$. So by Lemma~\ref{p1:lem:1.1}(a), after enlarging $j_0$ and changing $g_1,g_2$,
\begin{equation}\label{p4:eq:1.1prime}
x_j\in\Omega_{\mathrm{id}},\qquad g_1N_j\le G_{\mathrm{id}}(x_j)\le g_2N_j\qquad(j\ge j_0).
\end{equation}

\emph{Monomials.} For $\mu=z^{\nu_z}\prod_{i=1}^nf_i^{\nu_i}$ with $|\nu|\le\ell$, and $m\ge0$, put $E(m):=\ell^{1-\theta_g}(m+\ell)^{\theta_g}$. For $m\le C\ell^{n+1}$ we have $E(m)\le C'\ell^a$.

(M1) \emph{At $v\in S_f$:} $\|[z^m]\mu\|_v\le B_v(m):=\max(1,R_v)^\ell R_v^{-m}\exp(\Gamma_1E(m))$. At a finite $v\notin S_f$ the coefficient $[z^m]\mu$ is $v$-integral.

\emph{Proof of} (M1). The coefficient $[z^m]\mu$ is a sum of products $\prod_l[z^{m_l}]f_{i_l}$ over $\ell'\le\ell$ factors with $\sum m_l=m-\nu_z$. By the ultrametric inequality and (U1) it is at most $R_v^{-(m-\nu_z)}\exp(\Gamma_1\max\sum_l(m_l+1)^{\theta_g})$. By concavity of $x\mapsto x^{\theta_g}$, $\sum_{l\le\ell'}(m_l+1)^{\theta_g}\le\ell'^{1-\theta_g}(m-\nu_z+\ell')^{\theta_g}\le E(m)$.

(M2) \emph{At $\tau$:} by the maximum principle on $\{G_\tau\ge\sigma\}=\psi_\tau(\{|w|\le e^{-\sigma}\})$, (U2) gives $\log^+|f_i^\tau|\le\Gamma_2\sigma^{-\rhog}$ on $\{G_\tau\ge\sigma\}$ for every $\sigma\le\sigma_0$. The function $h_\mu^\tau:=\mu^\tau\circ\psi_\tau$ is holomorphic on $\DD$. Put $\sigma_m:=\sigma_0(\ell/(m+\ell))^{1/(1+\rhog)}\le\sigma_0$ and $\Gamma_3:=\Gamma_2\sigma_0^{-\rhog}+\sigma_0$. Then
\[
|[w^i]h_\mu^\tau|\le C_\Omega^\ell\exp(\ell\Gamma_2\sigma^{-\rhog}+i\sigma)\ \text{ for every }0<\sigma\le\sigma_0,\qquad |[w^m]h_\mu^\tau|\le C_\Omega^\ell\exp(\Gamma_3E(m)),
\]
the second bound being the first at $\sigma=\sigma_m$, $i=m$.

\emph{Proof of} (M2). Apply Cauchy's estimate on $|w|=e^{-\sigma}$. Then use $\ell\sigma_m^{-\rhog}=\sigma_0^{-\rhog}E(m)$ and $m\sigma_m\le\sigma_0E(m)$.

\begin{theorem}[defect at most $0$ gives the exponent $a(\rhog)$]\label{p4:thm:4.6}
Let $f\in K_0[[z]]^{n}$ satisfy \textup{(Ind)} and the zero estimate $\ord_0P(z,f)\le C_Z\ell^{n+1}$ \textup{(}Theorem~\textup{\ref{p3:thm:3.1}} under \textup{(C))}. Assume the datum $\zU$ with $\kappa\le0$. Then \textup{(AUX$_a$)} holds with
\[
a=a(\rhog)=\frac{1+(n+1)\rhog}{1+\rhog},\qquad c_0=\frac{g_1}{6\delta_0\,(n+1)!},\qquad C_L=2C_Zg_2,
\]
where $g_1,g_2$ are the constants of \eqref{p4:eq:1.1prime}.
\end{theorem}

\begin{proof}
Let $U:=\binom{\ell+n+1}{n+1}$ and $M:=\lfloor U/(2\delta_0)\rfloor$. For $Q=\sum_\mu q_\mu\mu$ write $\zR:=Q(z,f)=\sum_ic_i(Q)z^i$ and $\mathbf c_i:=([z^i]\mu)_\mu\in K_0^U$, so that $c_i(Q)=\langle\mathbf c_i,Q\rangle$.

\emph{Step 1 (ideals).} For $v\in S_f$ with prime ideal $\zp_v$ let $e_v(m)$ be the least integer with $N(\zp_v)^{e_v(m)}\ge B_v(m)$. It may be negative. Put $\za_m:=\prod_{v\in S_f}\zp_v^{e_v(m)}$. By (M1), $\za_m[z^m]\mu\subset\OO_0$ for every $\mu$, and $N(\za_m)\le\prod_{v\in S_f}N(\zp_v)B_v(m)$.

\emph{Step 2 (the triangular change of coordinate).} For each $\tau$ the function $H^\tau:=\zR^\tau\circ\psi_\tau=\sum_\mu q_\mu h_\mu^\tau$ is holomorphic on $\DD$. Write $H^\tau=\sum_id_i^\tau(Q)w^i$ and $\mathbf d_i^\tau:=([w^i]h_\mu^\tau)_\mu\in\C^U$. Near $0$, $H^\tau(w)=\sum_i\tau(c_i(Q))\psi_\tau(w)^i$, and $\psi_\tau(w)^i=\psi_\tau'(0)^iw^i+\cdots$. So
\[
\mathbf d_m^\tau=\psi_\tau'(0)^m\tau(\mathbf c_m)+\sum_{i<m}\gamma^\tau_{m,i}\tau(\mathbf c_i),\qquad\gamma^\tau_{m,i}=[w^m]\psi_\tau^i\in\C.
\]
Hence $\tau(\mathbf c_m)-\psi_\tau'(0)^{-m}\mathbf d_m^\tau\in\zspan_\C\{\tau(\mathbf c_i):i<m\}$, and by (M2)
\begin{align*}
\zdist\bigl(\tau(\mathbf c_m),\zspan_\C\{\tau'(\mathbf c_i):i<m,\ \text{all }\tau'\}\bigr)&\le R_\tau^{-m}\|\mathbf d_m^\tau\|_2\\
&\le b_{m,\tau}:=R_\tau^{-m}\sqrt U\,C_\Omega^\ell\exp(\Gamma_3E(m)).
\end{align*}
We have $b_{m,\bar\tau}=b_{m,\tau}$ because $\Omega_{\bar\tau}$ is the conjugate of $\Omega_\tau$. With Step 1 and the definition of $\kappa$,
\begin{equation}\label{p4:eq:4.2}
\log\beta_m=\log N(\za_m)+\sum_\tau\log b_{m,\tau}\le\delta_0\kappa m+C_4(\ell+E(m))+(\delta_0/2)\log U,
\end{equation}
with $C_4$ depending only on the datum. Here $\sum_v\log B_v(m)=\sum_v(\ell\log\max(1,R_v)-m\log R_v+\Gamma_1E(m))$.

\emph{Step 3 (Siegel).} Since $\kappa\le0$, $\log\beta_m^+\le C_4(\ell+E(m))+(\delta_0/2)\log U$. By Lemma~\ref{p4:lem:4.4} there is $Q=Q^{(\ell)}\in\Z^U\setminus\{0\}$ with $c_m(Q)=0$ for $m<M$ and
\[
\log\|Q\|_2\le\tfrac12\log U+\frac{M}{U-\delta_0M}\Bigl(\log C_\delta+C_4(\ell+E(M))+(\delta_0/2)\log U\Bigr).
\]
Since $\delta_0M\le U/2$, $U\le C\ell^{n+1}$ and $E(M)\le C\ell^a$, we get $\log\|Q\|_1\le C_5\ell^a$.

\emph{Step 4 (order and leading coefficient).} We have $\zR\ne0$ by (Ind). The order $m:=\ord_0\zR$ satisfies $\ell^{n+1}/(3\delta_0\,(n+1)!)\le M\le m\le C_Z\ell^{n+1}$ for $\ell\ge\ell_0$. Put $c_m:=c_m(Q)\in K_0^\times$. Then $\|c_m\|_v\le B_v(m)$ for $v\in S_f$, since $Q$ has integer coefficients and by (M1), and $\|c_m\|_v\le1$ for the other finite $v$. For every $\tau$, $d_m^\tau=\psi_\tau'(0)^m\tau(c_m)$, because $\tau(c_i)=0$ for $i<m$. By (M2), $|d_m^\tau|\le\|Q\|_1C_\Omega^\ell\exp(\Gamma_3E(m))$. So $|\tau(c_m)|\le R_\tau^{-m}\|Q\|_1C_\Omega^\ell\exp(\Gamma_3E(m))$. By the product formula, with $d_m:=d_m^{\mathrm{id}}$,
\begin{equation}\label{p4:eq:4.3}
\begin{split}
|d_m|=R_{\mathrm{id}}^m|c_m|&\ge R_{\mathrm{id}}^m\prod_{\tau\ne\mathrm{id}}|\tau(c_m)|^{-1}\prod_{v\in S_f}B_v(m)^{-1}\\
&\ge e^{-\delta_0\kappa m}\exp\bigl(-C_4(\ell+E(m))-(\delta_0-1)\log\|Q\|_1\bigr)\ge\exp(-C_6'\ell^a).
\end{split}
\end{equation}

\emph{Step 5 (two-sided bound).} Work at $\tau=\mathrm{id}$ and write $H:=H^{\mathrm{id}}$, $d_i:=d_i^{\mathrm{id}}$, $G:=G_{\mathrm{id}}$. Let $\sigma:=\sigma_m$. By (M2), for $i\ge m$,
\[
|d_i|\le\|Q\|_1C_\Omega^\ell\exp(\ell\Gamma_2\sigma^{-\rhog}+i\sigma)\le e^{\Lambda_0}e^{(i-m)\sigma},\qquad\Lambda_0:=\log\|Q\|_1+\ell\log C_\Omega+\Gamma_3E(m).
\]
Put $\Lambda:=\Lambda_0+\sigma_0+\log4+C_6'\ell^a\le C_6\ell^a$. For $|w|\le e^{-\Lambda}$ we have $e^\sigma|w|\le\frac12$, so
\[
\sum_{i>m}|d_i||w|^i\le2e^{\Lambda_0+\sigma}|w|^{m+1}\le\tfrac12|d_m||w|^m.
\]
Hence $\frac12|d_m||w|^m\le|H(w)|\le\frac32|d_m||w|^m$. With $\exp(-C_6'\ell^a)\le|d_m|\le e^{\Lambda_0}$ this gives, for $\log(1/|w|)\ge2\Lambda$,
\[
-2m\log(1/|w|)\le\log|H(w)|\le-(m/2)\log(1/|w|).
\]
At $w=\Psi_{\mathrm{id}}(x_j)$ we have $H(\Psi_{\mathrm{id}}(x_j))=Q(x_j,f(x_j))$ and $\log(1/|w|)=G(x_j)\in[g_1N_j,g_2N_j]$ by \eqref{p4:eq:1.1prime}. So for $C_9:=\max(C_5,2C_6/g_1)$ and every $j\ge j_0$ with $C_9\ell^a\le N_j$,
\[
\exp(-2C_Zg_2\,\ell^{n+1}N_j)\le|Q^{(\ell)}(x_j,f(x_j))|\le\exp\Bigl(-\frac{g_1}{6\delta_0\,(n+1)!}\,\ell^{n+1}N_j\Bigr).\qedhere
\]
\end{proof}

The same construction shows that a negative defect is impossible for an independent tower.

\begin{proposition}[the defect is never negative]\label{p4:prop:4.7}
Assume \textup{(Ind)}, \textup{(U1)} and \textup{(U2)}. Then $\kappa\ge0$.
\end{proposition}

\begin{proof}
Suppose $\kappa<0$. Steps 1--3 of the proof of Theorem~\ref{p4:thm:4.6} use neither the zero estimate nor the orbit. They give, for every $\ell$, a polynomial $Q\in\Z[z,Y]\setminus\{0\}$ of degree at most $\ell$ with $\log\|Q\|_1\le C_5\ell^a$, $a=a(\rhog)$, and $m:=\ord_0Q(z,f)\ge M\ge\ell^{n+1}/(3\delta_0\,(n+1)!)$. The order $m$ is finite by (Ind). By the first two inequalities of \eqref{p4:eq:4.3} and by (M2) at $i=m$,
\[
e^{-\delta_0\kappa m}\exp\bigl(-C_4(\ell+E(m))-(\delta_0-1)\log\|Q\|_1\bigr)\le|d_m|\le\|Q\|_1C_\Omega^\ell\exp(\Gamma_3E(m)).
\]
So $\delta_0|\kappa|m\le\delta_0C_5\ell^a+C(\ell+\ell^{1-\theta_g}(2m)^{\theta_g})$, using $m\ge\ell$ for large $\ell$. Since $\theta_g<1$, this gives $m\le C'\ell^a$, against $m\ge\ell^{n+1}/(3\delta_0\,(n+1)!)$ and $a<n+1$.
\end{proof}

Proposition~\ref{p4:prop:4.7} is a statement of P\'olya--Carlson type: functions with these integrality and analyticity properties and $\kappa<0$ are algebraically dependent on $z$.

When the defect is positive, the same construction still gives (AUX$_{n+1}$), with constants proportional to $\kappa$.

\begin{theorem}[$\kappa>0$: (AUX$_{n+1}$) with constants proportional to $\kappa$]\label{p4:thm:4.8}
Assume \textup{(Ind)}, the zero estimate, and the datum $\zU$ with $\kappa>0$, and fix $0<\vartheta<1$. For $\ell\ge\ell_0$ there is $Q^{(\ell)}\in\Z[z,Y]\setminus\{0\}$ of degree at most $\ell$, vanishing at $0$ along $(z,f)$ to order $m\ge\lfloor\vartheta U/\delta_0\rfloor$, with
\[
\log\|Q^{(\ell)}\|_1\le\frac{\kappa\vartheta^2U}{2\delta_0(1-\vartheta)}+C\ell^{a(\rhog)},
\]
and
\[
-2m\,G_{\mathrm{id}}(x_j)\le\log|Q^{(\ell)}(x_j,f(x_j))|\le-(m/2)\,G_{\mathrm{id}}(x_j)
\]
for every $j\ge j_0$ with $G_{\mathrm{id}}(x_j)\ge2\bigl(\delta_0\kappa m+\delta_0\log\|Q^{(\ell)}\|_1+C\ell^{a(\rhog)}\bigr)$.
\end{theorem}

\begin{proof}
Follow the proof of Theorem~\ref{p4:thm:4.6} with $M:=\lfloor\vartheta U/\delta_0\rfloor$, keeping $\kappa$. In Step 3, $\sum_{m<M}\delta_0\kappa m/(U-\delta_0M)\le\delta_0\kappa M^2/(2(U-\delta_0M))\le\kappa\vartheta^2U/(2\delta_0(1-\vartheta))$. In Step 4, $|d_m|\ge e^{-\delta_0\kappa m}\exp(-C_4(\ell+E(m))-(\delta_0-1)\log\|Q\|_1)$. In Step 5, $\Lambda$ is replaced by $\Lambda+\delta_0\kappa m$.
\end{proof}

Since $U\asymp\ell^{n+1}$ and $m\asymp\ell^{n+1}$, Theorem~\ref{p4:thm:4.8} is (AUX$_{n+1}$) with $C_9=O(\kappa)+o(1)$. The two terms proportional to $\kappa$ are exactly the two losses named after Theorem~\ref{p4:thm:4.3}. Lowering $\vartheta$ lowers the height but not the range term $\kappa m$.

\emph{The exponent given by the method, as a function of the datum.} The method gives $a=a(\rhog)$ if $\kappa=0$ (Theorem~\ref{p4:thm:4.6}), and only $a=n+1$ if $\kappa>0$ (Theorems~\ref{p4:thm:4.3} and~\ref{p4:thm:4.8}). The case $\kappa<0$ does not occur (Proposition~\ref{p4:prop:4.7}). Whether auxiliary polynomials with an exponent $a<n+1$ exist for $\kappa>0$ is not decided (Section~\ref{p11:sec:open}). What is proved is the exponent of this construction, not a lower bound for all constructions.

\subsection{The case \texorpdfstring{$p=cz^k$}{p = cz\^{}k}}\label{p4:sec:4.5}

For $p=cz^k$ the natural domains are discs, their conformal radii and the arithmetic radii are powers of the absolute values of $c$, and the product formula makes the defect vanish.

\begin{theorem}\label{p4:thm:4.9}
Let $p=cz^k$ with $c\in K_0^\times$ and $k\ge2$. For each embedding $\tau$ let $\Omega_\tau:=\{|z|<|\tau(c)|^{-1/(k-1)}\}$, the basin of $0$ of $\tau(p)$. Let $S_f$ be a finite set of finite places containing every $v$ with $\|c\|_v\ne1$, and put $R_v:=\|c\|_v^{-1/(k-1)}$. Assume \textup{(Ind)}, the zero estimate, \textup{(U1)} with these $R_v$, and \textup{(U2)} on the $\Omega_\tau$. That is, $\log^+|f_i^\tau(z)|\le\Gamma_2(\log(1/|b_\tau z|))^{-\rhog}$ for $|b_\tau z|$ close to $1$, where $b_\tau^{k-1}=\tau(c)$. Let $\alpha$ be algebraic with $0<|\alpha|<|c|^{-1/(k-1)}$. Then $\kappa=0$ and \textup{(AUX$_a$)} holds with $a=a(\rhog)$.
\end{theorem}

\begin{proof}
We have $\Psi_\tau(z)=b_\tau z$, $R_\tau=|\tau(c)|^{-1/(k-1)}$ and $G_\tau(z)=\log(1/|b_\tau z|)$, and $\Omega_{\bar\tau}$ is the conjugate of $\Omega_\tau$. Since $x_j=c^{(k^j-1)/(k-1)}\alpha^{k^j}$, we get $G_{\mathrm{id}}(x_j)=k^jG_{\mathrm{id}}(\alpha)>0$. This gives (U3) and \eqref{p4:eq:1.1prime}. The defect is
\[
\kappa=\bigl(\delta_0(k-1)\bigr)^{-1}\Bigl(\sum_\tau\log|\tau(c)|+\sum_{v\in S_f}\log\|c\|_v\Bigr)=0
\]
by the product formula. Now apply Theorem~\ref{p4:thm:4.6}.
\end{proof}

\begin{remark}\label{p4:rem:4.9}
(1) For $K_0=\Q$, $c=\pm1$ and $S_f=\emptyset$ this is the classical situation: $f\in\Z[[z]]$ is holomorphic on the unit disc and $\log^+\max_{|z|=e^{-s}}|f_i|\le\Gamma s^{-\rhog}$.

(2) The conjugation $z=w/b$ with $b^{k-1}=c$ turns $p$ into $w^k$. But $g_i(w)=f_i(w/b)$ has coefficients in $K_0(b)$, in general not in $K_0$. Theorem~\ref{p4:thm:4.6} needs no conjugation. An example over $\Q$ is $p=2z^3$ and $f=z+z^2+f(2z^3)=\sum_j(p^j+(p^j)^2)\in\Z[[z]]$, where $p^j$ is the $j$-th iterate. Here $[z^m]f$ is divisible by $2^{\lceil(m-2)/2\rceil}$. So (U1) holds with $S_f=\{2\}$ and $R_2=2^{1/2}$, and (U2) holds on $|z|<2^{-1/2}$ for every $\rhog>0$ (Proposition~\ref{p12:prop:A.2}).

(3) The growth exponent $\rhog$ is not tied to $\rhof$. For linear towers with logarithmic growth every $\rhog>0$ is allowed, and $a(\rhog)\to1$.

(4) Integrality cannot be dropped from the hypotheses of Theorem~\ref{p4:thm:4.6}, even for $p=z^k$. The series $f=\sum_jz^{k^j}/(2-z^{k^j})$ is bounded on $|z|\le1-\varepsilon$ and has $R_\infty=1$ and $R_2=1/2$. So $\kappa=\log2>0$, and the hypothesis $\kappa\le0$ fails. This is an example where the hypothesis fails, not a counterexample to the conclusion.
\end{remark}

\subsection{Automatic holomorphy and growth for polynomial transports}\label{p12:sec:A}

The datum $\zU$ asks for holomorphy of each conjugate tower on a domain $\Omega_\tau$, a growth bound with exponent $\rhog$ there, and coefficient bounds at the finite places. This subsection proves that all three are automatic for polynomial transports. Over $p=cz^k$ the exponent $a(\rhog)$ then holds with no hypothesis beyond the shape of the equations (Theorem~\ref{p12:thm:A}). The statement fails as soon as the transport has poles in $z$ (Example~\ref{p12:ex:caveat}).

\emph{Setting.} Let $p$ be as in Section~\ref{p1:sec:1.2}: a rational map with a superattracting fixed point $0$ of local degree $k\ge2$. A \emph{polynomial transport} is a vector $f=(f_1,\dots,f_n)\in\C[[z]]^{n}$, convergent near $0$, with
\[
f(z)=\varphi(z;f(p(z))),\qquad\varphi=(\varphi_1,\dots,\varphi_n),\quad\varphi_i\in\C[z][Y_1,\dots,Y_n].
\]
No triangularity is assumed. Root towers, the H\'enon tower, the mixed and the coupled examples are of this kind. Forward towers and rational fibers are not. Let $t_\varphi\ge1$ be a bound for the total degree in $Y$ of every $\varphi_i$. More generally, a \emph{weighted degree bound} is a pair $(\omega,\tau_\varphi)$ with $\omega\in\R_{>0}^{n}$ and $\tau_\varphi\ge1$ such that $\sum_j\nu_j\omega_j\le\tau_\varphi\omega_i$ for every monomial $Y^\nu$ of $\varphi_i$. The weight $\omega=(1,\dots,1)$ gives $\tau_\varphi=t_\varphi$.

\begin{proposition}[continuation]\label{p12:prop:A.1}
Let $\mathcal A:=\{z\in\C:p^m(z)\in\C\text{ for all }m,\text{ and }p^m(z)\to0\}$. It is an open set containing $0$, with $p(\mathcal A)\subset\mathcal A$. A polynomial transport extends to a holomorphic map on $\mathcal A$, and $f=\varphi(z;f\circ p)$ holds on $\mathcal A$. If $\varphi$ depends polynomially on a parameter $c$ and $f=f_c$ is holomorphic in $(z,c)$ near $(0,c_0)$, then $f_c(z)$ is holomorphic on $\mathcal A\times\{|c-c_0|<\varepsilon\}$.
\end{proposition}

\begin{proof}
Let $D_0=\{|z|<r_0\}$ be a disc on which $f$ is holomorphic and with $p(D_0)\subset D_0$. Such a disc exists since $|p(z)|\le C|z|^k$. Then $\mathcal A=\bigcup_m\mathcal A_m$ with $\mathcal A_m:=\{z:p^i(z)\in\C\text{ for }i\le m,\ p^m(z)\in D_0\}$, an increasing union of open sets. Put $\varphi^{(0)}(z;Y):=Y$ and $\varphi^{(m+1)}(z;Y):=\varphi(z;\varphi^{(m)}(p(z);Y))$. This is a polynomial in $Y$ with coefficients polynomial in $z,p(z),\dots,p^m(z)$. Put $f^{[m]}(z):=\varphi^{(m)}(z;f(p^m(z)))$ on $\mathcal A_m$. On $D_0$ we have $f^{[m]}=f$ by the functional equation. On $\mathcal A_m$,
\[
f^{[m+1]}(z)=\varphi^{(m)}\bigl(z;\varphi(p^m(z);f(p^{m+1}(z)))\bigr)=\varphi^{(m)}(z;f(p^m(z)))=f^{[m]}(z),
\]
because $p^m(z)\in D_0$. So the $f^{[m]}$ define one holomorphic map on $\mathcal A$, and $f^{[m+1]}(z)=\varphi(z;f^{[m]}(p(z)))$ gives the equation. With a parameter the same formulas are holomorphic in $(z,c)$.
\end{proof}

The growth bound comes from Schwarz's lemma for the Green function: the map $p$ at least multiplies the Green function by $k$, and each application of the functional equation multiplies $\log^+|f|$ by at most $\tau_\varphi$.

\begin{proposition}[growth]\label{p12:prop:A.2}
Let $\Omega\subset\mathcal A$ be a simply connected domain with $0\in\Omega$, $\Omega\ne\C$, $p(\Omega)\subset\Omega$, on which the coefficients of $\varphi$, which are polynomials in $z$, are bounded. This holds for instance if $\Omega$ is bounded. Let $\Psi\colon\Omega\to\DD$ be the conformal map with $\Psi(0)=0$, and put $G_\Omega:=-\log|\Psi|$. Then:
\begin{enumerate}
\item[(a)] $G_\Omega(p(z))\ge k\,G_\Omega(z)$ for $z\in\Omega$.
\item[(b)] For every weighted degree bound $(\omega,\tau_\varphi)$ with $\tau_\varphi>1$, and $\rhog:=\log_k\tau_\varphi$, there are $\Gamma,\sigma_0>0$ with
\[
\log^+|f_i(z)|\le\Gamma\,G_\Omega(z)^{-\rhog}\quad\text{for all $i$ and all $z\in\Omega$ with }G_\Omega(z)\le\sigma_0.
\]
\end{enumerate}
Thus \textup{(b)} holds with $\rhog=\log_kt_\varphi$ when $t_\varphi\ge2$. If $\tau_\varphi=1$, for instance for a transport affine in $Y$, then $\log^+|f_i(z)|\le\Gamma(1+\log(1/G_\Omega(z)))$, so the bound holds with every $\rhog>0$.
\end{proposition}

\begin{proof}
(a) The map $g:=\Psi\circ p\circ\Psi^{-1}$ sends $\DD$ into $\DD$ and vanishes to order $k$ at $0$, because $\Psi$ is conformal at $0$ and $p(z)=cz^k+\cdots$. So $g(w)/w^k$ is holomorphic on $\DD$. By the maximum principle on $|w|=r\to1$ it is bounded by $1$, so $|g(w)|\le|w|^k$. With $w=\Psi(z)$ this reads $|\Psi(p(z))|\le|\Psi(z)|^k$.

(b) Let $C_\varphi$ bound the coefficients of all $\varphi_i$ on $\Omega$, and let $N_\varphi$ be the number of monomials. Put $m_i(z):=\log^+|f_i(z)|$ and $\zm(z):=\max_im_i(z)/\omega_i$. For $z\in\Omega$ we have $|f_i(z)|\le N_\varphi C_\varphi\max_\nu\prod_j\max(1,|f_j(p(z))|)^{\nu_j}$. So $m_i(z)\le\log(N_\varphi C_\varphi)+\max_\nu\sum_j\nu_j\omega_j\zm(p(z))\le C_1'+\tau_\varphi\omega_i\zm(p(z))$, and
\[
\zm(z)\le\tau_\varphi\,\zm(p(z))+C_1,\qquad C_1:=\max(0,\log(N_\varphi C_\varphi))/\min_i\omega_i.
\]
Fix $\sigma_0>0$. The set $\{G_\Omega\ge\sigma_0\}=\Psi^{-1}(\{|w|\le e^{-\sigma_0}\})$ is compact in $\Omega$. Let $M_0$ be the maximum of $\zm$ on it. Let $\sigma:=G_\Omega(z)<\sigma_0$, and let $j\ge1$ be least with $k^j\sigma\ge\sigma_0$. By (a), $G_\Omega(p^j(z))\ge k^j\sigma\ge\sigma_0$, so $\zm(p^j(z))\le M_0$. Applying the recursion at $z,p(z),\dots,p^{j-1}(z)$ gives
\[
\zm(z)\le\tau_\varphi^jM_0+C_1\frac{\tau_\varphi^j-1}{\tau_\varphi-1}\le\tau_\varphi^j\Bigl(M_0+\frac{C_1}{\tau_\varphi-1}\Bigr).
\]
Since $k^{j-1}\sigma<\sigma_0$, we have $\tau_\varphi^j=(k^j)^{\rhog}<(k\sigma_0/\sigma)^{\rhog}$. This gives (b) with $\Gamma:=\max_i\omega_i\,(M_0+C_1/(\tau_\varphi-1))(k\sigma_0)^{\rhog}$. If $\tau_\varphi=1$, then $\zm(z)\le M_0+jC_1$ and $j\le1+\log_k(\sigma_0/\sigma)$.
\end{proof}

For $p=z^k$ and $\Omega=\DD$ this is $\log^+\max_{|z|=e^{-s}}|f_i|\le\Gamma s^{-\rhog}$. For a number field, Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2} apply to each conjugate transport $f^\tau=\tau(\varphi)(z;f^\tau\circ\tau(p))$ on a domain $\Omega_\tau$ invariant under $\tau(p)$.

Lemma~\ref{p4:lem:4.1}, Theorem~\ref{p3:thm:3.1} and Theorems~\ref{p4:thm:4.6} and~\ref{p4:thm:4.9} assume (C). For a polynomial transport, (C) follows from (Ind).

\begin{lemma}\label{p12:lem:C}
Let $\varphi_i\in K_0[z][Y]$ and let $f\in K_0[[z]]^{n}$ be a polynomial transport over $p$ satisfying \textup{(Ind)}. Then $f$ satisfies \textup{(C)}, with $R_i=q\,(W_i-\varphi_i(z;Y))$ and $q\in\OO_0\smallsetminus\{0\}$ clearing the denominators of the coefficients of $\varphi$.
\end{lemma}

\begin{proof}
The series $f_i$ lie in $K_0[[z]]$ and converge near $0$, and $R_i\in\OO_0[z][W,Y]$ with $R_i(z;f,f\circ p)=0$. We have $\cJ=(-q)^{n}J_\varphi$ with $J_\varphi:=\det(\partial\varphi_i/\partial Y_m)\in K_0[z,Y]$. By (Ind) the series $f_1,\dots,f_n$ are algebraically independent over $\C(z)$. Let $H\in\C(z)[X_1,\dots,X_n]$ with $H(\varphi_1,\dots,\varphi_n)=0$ in $\C(z)[Y]$. Substituting $Y=f\circ p$ gives $H(f_1,\dots,f_n)=0$, so $H=0$. Hence the $n$ polynomials $\varphi_i(z;\cdot)\in\C(z)[Y_1,\dots,Y_n]$ are algebraically independent over $\C(z)$. By the Jacobian criterion in characteristic $0$, $J_\varphi\neq0$. The series $p(z),f_1\circ p,\dots,f_n\circ p$ are algebraically independent over $\C$, because $g\mapsto g\circ p$ is an injective homomorphism over $\C$ and (Ind) holds. Since $z$ is algebraic over $\C(p(z))$, the field $\C(z,f\circ p)$ has transcendence degree $n+1$. So $z,f_1\circ p,\dots,f_n\circ p$ are algebraically independent over $\C$. Hence $J_\varphi(z;f\circ p)\neq0$, and $\cJ(z;f,f\circ p)\neq0$.
\end{proof}

At the finite places the same recursion, run on Gauss norms of discs, gives the coefficient bounds of (U1).

\begin{proposition}[coefficients at finite places]\label{p12:prop:A.3}
Let $\varphi_i\in K_0[z][Y]$ and let $f\in K_0[[z]]^{n}$ be a polynomial transport over $p$.
\begin{enumerate}
\item[(a)] Let $v$ be a finite place at which the coefficients of $\varphi$ and the values $f_i(0)$ are $v$-integral and $p\in\OO_v[[z]]$. The last condition holds for instance if $p$ is a polynomial with $v$-integral coefficients, or if $p=A/B$ with $A,B$ $v$-integral and $B(0)$ a $v$-unit. Then $f\in\OO_v[[z]]^{n}$. Hence, if $\varphi_i\in\OO_0[z][Y]$, $f(0)\in\OO_0^{n}$ and $p\in\OO_0[[z]]$, then $f\in\OO_0[[z]]^{n}$.
\item[(b)] Assume \textup{(Ind)}. Let $p=cz^k$ with $c\in K_0^\times$, let $v$ be any finite place, $R_v:=\|c\|_v^{-1/(k-1)}$, and let $(\omega,\tau_\varphi)$ be a weighted degree bound with $\tau_\varphi>1$, $\rhog=\log_k\tau_\varphi$, $\theta_g=\rhog/(1+\rhog)$. Then there is $\Gamma_1$ with $\|[z^m]f_i\|_v\le R_v^{-m}\exp(\Gamma_1(m+1)^{\theta_g})$ for all $i,m$. For $\tau_\varphi=1$ the same holds with every $\theta_g>0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The map $p$ has no constant term and $\ord_0p=k\ge2$. So $[z^m](f_j\circ p)=\sum_{i\le m/k}[z^i]f_j\,[z^m]p^i$ is a $v$-integral combination of the $[z^i]f_j$ with $i\le m/k<m$, for $m\ge1$. Hence $[z^m]f_i=[z^m]\varphi_i(z;f\circ p)$ is a polynomial with $v$-integral coefficients in the $[z^i]f_j$ with $i<m$. Induction on $m$ concludes.

(b) Work in the completion $\C_v$ of an algebraic closure of $K_{0,v}$, with $|\cdot|=\|\cdot\|_v$ extended. For $r>0$ and $g=\sum g_mz^m$ let $|g|_r:=\sup_m|g_m|r^m$. By Lemma~\ref{p12:lem:C}, $f$ satisfies (C). So by Lemma~\ref{p4:lem:4.1}, $|f|_{r_0}<\infty$ for some $r_0>0$. Suppose $|f|_{r'}<\infty$ and $|c|r^k\le r'$. Then $|f_j\circ p|_r\le|f_j|_{r'}$, since $|p^i|_r=(|c|r^k)^i$. Also $|f_i|_r\le C_v(r)\max(1,|f|_{r'})^{t_\varphi}$, where $C_v(r)$ is the Gauss norm of the coefficients of $\varphi$ on radius $r$. Since $|c|r^k\le r(r/R_v)^{k-1}$, starting from $r_0$ this reaches every $r<R_v$. So $|f|_r<\infty$ for all $r<R_v$.

Put $\zm(s):=\max_i\log^+|f_i|_{R_ve^{-s}}/\omega_i$ for $s>0$. As $|c|(R_ve^{-s})^k=R_ve^{-ks}$, the estimate above with weights gives $\zm(s)\le\tau_\varphi\zm(ks)+C_1$, with $C_1$ coming from the Gauss norms of the coefficients of $\varphi$ on radius $R_v$. As in the proof of Proposition~\ref{p12:prop:A.2}, $\zm(s)\le\Gamma's^{-\rhog}$ for $0<s\le s_0$. Hence
\[
|[z^m]f_i|\le|f_i|_{R_ve^{-s}}(R_ve^{-s})^{-m}\le R_v^{-m}\exp(ms+\Gamma''s^{-\rhog}).
\]
Take $s=(m+1)^{-1/(1+\rhog)}s_0$. Then $ms\le s_0(m+1)^{\theta_g}$ and $s^{-\rhog}=s_0^{-\rhog}(m+1)^{\theta_g}$, which gives the bound.
\end{proof}

\begin{theorem}[automatic Siegel exponent over $cz^k$]\label{p12:thm:A}
Let $p=cz^k$ with $c\in K_0^\times$ and $k\ge2$. Let $f\in K_0[[z]]^{n}$ be a polynomial transport over $p$ with $\varphi_i\in K_0[z][Y]$, satisfying \textup{(Ind)}, with a weighted degree bound $(\omega,\tau_\varphi)$. Put $\rhog:=\log_k\tau_\varphi$ if $\tau_\varphi>1$, and let $\rhog>0$ be arbitrary if $\tau_\varphi=1$. Let $\alpha$ be algebraic with $0<|\alpha|<|c|^{-1/(k-1)}$. Consider the datum $\zU$ with $\Omega_\tau=\{|z|<|\tau(c)|^{-1/(k-1)}\}$, with $S_f$ the set of finite places at which $c$ is not a unit or a coefficient of $\varphi$ or a value $f_i(0)$ is not integral, and with $R_v=\|c\|_v^{-1/(k-1)}$. It satisfies \textup{(U1)}, \textup{(U2)}, \textup{(U3)} with growth exponent $\rhog$, it has defect $\kappa=0$, and \textup{(AUX$_a$)} holds with
\[
a=a(\rhog)=\frac{1+(n+1)\rhog}{1+\rhog}.
\]
For a triangular root tower over $cz^k$ we have $\rhog\le\log_kt_\varphi$. When $t_\varphi=e_1\cdots e_n$, as for the towers of Section~\textup{\ref{p8:sec:8.1}}, the main theorem reads $\Phi(n,r,\rho)<0$ \textup{(}Corollary~\textup{\ref{p6:cor:6.3})}, with no hypothesis on growth, integrality or convergence beyond the shape of the equations.
\end{theorem}

\begin{proof}
The map $\tau(p)=\tau(c)z^k$ sends $\Omega_\tau$ into itself. The disc $\Omega_\tau$ is bounded and contained in the basin of $0$ of $\tau(p)$, and $\Omega_{\bar\tau}$ is the conjugate of $\Omega_\tau$. Condition (U2) follows from Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2} applied to $f^\tau$. Condition (U1) follows from Proposition~\ref{p12:prop:A.3}(b) for $v\in S_f$, and from Proposition~\ref{p12:prop:A.3}(a) for $v\notin S_f$, where $R_v=1$. Condition (U3) holds since $\alpha\in\Omega_{\mathrm{id}}$. By Lemma~\ref{p12:lem:C}, $f$ satisfies (C). The equality $\kappa=0$ and (AUX$_a$) are Theorem~\ref{p4:thm:4.9}.
\end{proof}

\begin{example}[the towers over $z^d$ of Section~\ref{p8:sec:8.1}]\label{p12:ex:A}
Let $U=\sum_{j\ge0}z^{d^j}$, so that $U=z+U(z^d)$, and let $W_c=U+c+(\sigma W_c)^t$ as in Section~\ref{p7:sec:7.5}, with $\sigma g=g(z^d)$. The Picard iterates $w_0=0$, $w_{j+1}=U+c+(\sigma w_j)^t$ have nonnegative coefficients in $(z,c)$ and increase to $W_c$. Let $0\le x\le1/4$ and $0\le c\le1/8$, and suppose $w_j(x,c)\le2x+2c$ on this range. Then $w_j(x^d,c)\le2x^2+2c\le3/8$. So $(\sigma w_j)^t\le(2x^2+2c)^2\le8x^4+8c^2\le x/8+c$. With $U(x)\le(19/15)x$ this gives $w_{j+1}\le2x+2c$. So $W_c$ converges for $|z|\le1/4$, $|c|\le1/8$. By Proposition~\ref{p12:prop:A.1} it is holomorphic on $\DD\times\{|c|<1/8\}$, and so are its $c$-derivatives $V_i$ and all $X_{a,i}$. These form polynomial transports of total degree $t$, by \eqref{p7:eq:W1.2}. So by Proposition~\ref{p12:prop:A.2} they have growth exponent $\log_dt$. The same holds for $G$ and its jets, for $F$ (degree $2$), for the mixed example (degree $4$) and for the coupled system (degree $2$) of Section~\ref{p7:sec:7.5}.
\end{example}

Without polynomiality in $z$ the statement fails, and integrality alone does not give growth.

\begin{example}[transports with poles]\label{p12:ex:caveat}
Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2} are false when $\varphi$ has poles in $z$, or is rational in $Y$. Let $d\ge2$ and
\[
V(z)=1+\frac{z}{1-2z}\,V(z^d),\qquad V\in\Z_{\ge0}[[z]].
\]
This is a transport over $z^d$, affine in $Y$. Its coefficient $z/(1-2z)\in\Z[[z]]$ has a pole in the basin $\DD$. On $[0,1/2)$ we have $V\ge1$ and $V(x)\ge x/(1-2x)\to\infty$ as $x\to1/2$. So the radius of convergence of $V$ is $1/2$. By the equation, $V$ has poles at $1/2$ and at all $d^l$-th roots of $1/2$. These accumulate on the unit circle, and they are dense on it, since all angles $2\pi j/d^l$ occur. So a connected domain containing $0$ on which $V$ is holomorphic lies in $\DD$. Hence $V$ is not holomorphic on the basin. Every simply connected domain $\Omega\ni0$ on which $V$ is holomorphic lies in $\DD$. It is not equal to $\DD$, because $V$ has a pole at $1/2$. By Schwarz's lemma for the inclusion it has conformal radius $R_\infty<1$.

At every prime $q$ the radius $R_q$ of (U1) is at most $1$. Suppose $R_q>1$. Then the coefficients of $V$ tend to $0$ $q$-adically, so the reduction $\bar V$ modulo $q$ is a polynomial over $\mathbb F_q$ with $(1-2z)(\bar V-1)=z\bar V(z^d)$. If $D:=\deg\bar V\ge1$, the two sides have degrees at most $D+1$ and exactly $1+dD$. If $D=0$, the constant term gives $\bar V=1$, and then $0=z$. Both are impossible.

Hence every datum for $V$ has defect $\kappa\ge-\log R_\infty>0$. Theorem~\ref{p4:thm:4.6} does not apply, and the exponent proved for towers containing $V$ is $a=n+1$. Integrality alone, $V\in\Z[[z]]$, does not give growth. For fibers rational in $Y$, for instance the M\"obius fiber $K=U/(1+\sigma K)$, the functions are meromorphic on the basin and may have poles. No growth statement is claimed for them, and Theorem~\ref{p8:thm:8.2} uses $a=n+1$ there.
\end{example}

\emph{A general polynomial $p$.} For a polynomial $p$ the immediate basin $A_0$ of $0$ is simply connected and invariant. So Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2} give holomorphy and growth exponent $\log_kt_\varphi$ on $A_0$ for every polynomial transport. But for $p\ne cz^k$ over $\Q$ and a datum with $\Omega$ inside the filled Julia set $K_p$ and $R_q\le r_q(p)$ at every prime, the defect is positive (Corollary~\ref{p4:cor:4.12}). For such data this growth does not lower the Siegel exponent of the method. Data outside this scope are not covered. For rational maps $p$ the growth can lower the exponent, as Example~\ref{p12:ex:C.2} shows.

\subsection{The defect of a polynomial (polynomials over \texorpdfstring{$\Q$}{Q} only)}\label{p4:sec:4.6}

The statements of this subsection are for \emph{polynomial} maps $p\in\Q[z]$. They use the filled Julia set and its capacity, and they are not claimed for rational maps or for other number fields. They show that for a nonmonomial polynomial $p\in\Q[z]$, every datum with $\Omega\subset K_p$ and arithmetic radii $R_q\le r_q(p)$ at every prime $q$ has positive defect (Corollary~\ref{p4:cor:4.12}). Data outside this scope are not covered.

\begin{proposition}\label{p4:prop:4.10}
Let $p\in\C[z]$ have degree $d\ge2$ and leading coefficient $c_d$, let $K_p$ be its filled Julia set, and let $\Omega\subset K_p$ be a simply connected domain with $0\in\Omega$, of conformal radius $R_\infty(\Omega)$ at $0$.
\begin{enumerate}
\item[(a)] $R_\infty(\Omega)\le|c_d|^{-1/(d-1)}$. If $p(0)=0=p'(0)$ and equality holds, then $p=c_dz^d$.
\item[(b)] If $p=c_kz^k+\cdots$ with $k\ge2$ and $c_k\ne0$, then also $R_\infty(\Omega)\le|c_k|^{-1/(k-1)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
We quote four classical facts. The area theorem: $\zarea(\Omega)=\pi\sum_mm|\psi_m|^2\ge\pi R_\infty(\Omega)^2$ for the inverse conformal map $\psi=\sum\psi_mw^m$ \cite{Duren83}. P\'olya's inequality: $\zarea(K)\le\pi\capa(K)^2$ \cite[Theorem~5.3.5]{Ransford}. The capacity of the filled Julia set: $\capa(K_p)=|c_d|^{-1/(d-1)}$, by \cite[Theorem~5.2.5]{Ransford} applied to $K_p=p^{-1}(K_p)$. Bounded Fatou components of a polynomial are simply connected \cite{Milnor}.

(a) We have $R_\infty(\Omega)^2\le\zarea(\Omega)/\pi\le\zarea(K_p)/\pi\le|c_d|^{-2/(d-1)}$. In case of equality $\psi$ is linear, $\Omega=\zDisc:=\{|z|<r_*\}$ with $r_*:=|c_d|^{-1/(d-1)}$, and $\zarea(K_p\setminus\zDisc)=0$. The iterates are bounded on $\zDisc$. So $\zDisc$ lies in the Fatou set, hence in the component $A_0$ containing the fixed point $0$, the immediate basin. Moreover $A_0\subset\operatorname{int}K_p$, and $\operatorname{int}K_p\setminus\bar{\zDisc}$ is open of area $0$, hence empty. Thus $A_0\subset\operatorname{int}(\bar{\zDisc})=\zDisc$ and $A_0=\zDisc$. The map $p$ sends $A_0$ properly onto itself, so $|p|=r_*$ on $|z|=r_*$. Then $p(z)\bar p(r_*^2/z)=r_*^2$ identically. Let $k=\ord_0p$. The coefficient of $z^{d-k}$ on the left is $c_d\bar c_kr_*^{2k}\ne0$, which forces $d=k$.

(b) The set $\Omega$ is open, connected and contains $0$, and the iterates are bounded on it. So $\Omega\subset A_0$, and $R_\infty(\Omega)\le R_\infty(A_0)$ by Schwarz's lemma for $\Psi_{A_0}\circ\psi_\Omega$. Let $\Psi\colon A_0\to\DD$ be the conformal map and $\psi:=\Psi^{-1}$. Then $\Psi\circ p\circ\psi$ maps $\DD$ into $\DD$ and equals $\Psi'(0)c_k\psi'(0)^kw^k+\cdots$. So by Schwarz's lemma $|c_k|R_\infty(A_0)^{k-1}\le1$.
\end{proof}

\begin{proposition}[the defect of $p$]\label{p4:prop:4.11}
Let $p=\sum_{i=k}^dc_iz^i\in\Q[z]$ with $k\ge2$ and $c_kc_d\ne0$. For a prime $q$ put $r_q(p):=\min\{|c_i|_q^{-1/(i-1)}:c_i\ne0\}$. It is the radius of the largest $q$-adic disc $D(0,r^-)$ on which $|p(z)|_q<|z|_q$ for $z\ne0$. Put $r_\infty(p):=\sup R_\infty(\Omega)$ over simply connected domains $\Omega\subset K_p$ with $0\in\Omega$. Then
\[
\kappa(p):=-\log r_\infty(p)-\sum_q\log r_q(p)\ge0,
\]
with equality if and only if $p=c_kz^k$.
\end{proposition}

\begin{proof}
We have $r_q(p)\le|c_d|_q^{-1/(d-1)}$, and $r_\infty(p)\le|c_d|_\infty^{-1/(d-1)}$ by Proposition~\ref{p4:prop:4.10}. Also $\prod_v|c_d|_v=1$. This gives $\kappa(p)\ge0$. Equality forces $r_\infty(p)=|c_d|^{-1/(d-1)}$. The supremum is attained at $\Omega=A_0$, by the proof of Proposition~\ref{p4:prop:4.10}(b). So $p=c_dz^d$ by Proposition~\ref{p4:prop:4.10}(a). Conversely, for $p=cz^k$ all the inequalities are equalities.
\end{proof}

\begin{corollary}[domains inside $K_p$ and radii at most those of $p$]\label{p4:cor:4.12}
Let $p\in\Q[z]$ be as in Proposition~\textup{\ref{p4:prop:4.11}}, and let a datum $\zU$ with $K_0=\Q$ have $\Omega\subset K_p$ and $R_q\le r_q(p)$ for every prime $q$, where $R_q:=1$ for $q\notin S_f$. Then $\kappa\ge\kappa(p)$. So $\kappa>0$ unless $p=cz^k$. For $p\in\Z[z]$ and a tower in $\Z[[z]]$ with $S_f=\emptyset$ and $\Omega\subset K_p$, we have $\kappa\ge\log|c_d|/(d-1)\ge0$, and $\kappa=0$ only if $p=\pm z^k$.
\end{corollary}

\begin{proof}
We have $\kappa=-\log R_\infty(\Omega)-\sum_q\log R_q\ge-\log r_\infty(p)-\sum_q\log r_q(p)=\kappa(p)$. For $p\in\Z[z]$ and $S_f=\emptyset$, $\kappa=-\log R_\infty(\Omega)\ge\log|c_d|/(d-1)$ by Proposition~\ref{p4:prop:4.10}(a). If $\kappa=0$, then $|c_d|=1$ and equality holds in Proposition~\ref{p4:prop:4.10}(a), so $p=c_dz^d$.
\end{proof}

So for a nonmonomial polynomial $p\in\Q[z]$ and a datum with $\Omega\subset K_p$ and $R_q\le r_q(p)$ at every prime $q$, Theorem~\ref{p4:thm:4.6} does not apply, and the exponent proved is $a=n+1$. Two examples with $f=\sum_jp^j(z)\in\Z[[z]]$ and $S_f=\emptyset$: $p=z^2+z^3$ has $\kappa=-\log R_\infty(A_0)>0$, and $p=2z^2+z^3$ has $\kappa\ge\log2$ by Proposition~\ref{p4:prop:4.10}(b). The statement that $\kappa>0$ for $p\ne cz^k$ is proved only in the scope of Corollary~\ref{p4:cor:4.12}, that is for $\Omega\subset K_p$ and $R_q\le r_q(p)$. A datum with a domain not contained in $K_p$, or with larger arithmetic radii, is not covered.

For rational maps the conclusion of Corollary~\ref{p4:cor:4.12} has no analog. The rational maps with $\lambda_p=1$ are $p=az^k/B(z)$ with $\deg B\le k$. These are exactly the maps $p(z)=1/P(1/z)$ with $P$ a polynomial of degree $k$. Indeed, $1/p(1/z)=z^kB(1/z)/a$ is a polynomial of degree $k$, because $B(0)\ne0$. For such $p$ the point $0$ is the image of the superattracting fixed point $\infty$ of $P$ under $w\mapsto1/w$. For them the unit exponent is that of $z^k$, namely $\upsp=\max(1-\rhol,0)$ under (ND$_0$) and $\upsp=1$ otherwise, although $p\ne cz^k$ unless $P$ is a monomial.

\begin{example}[a nonmonomial rational map with defect $0$]\label{p12:ex:C.2}
Let $P\in\Z[w]$ be monic of degree $k\ge2$, with connected filled Julia set $K_P$ and with $0$ in the interior of $K_P$. For instance $P=w^2-1$ has these properties, since its critical point $0$ is periodic: $0\mapsto-1\mapsto0$. For this $P$,
\[
p(z)=1/P(1/z)=\frac{z^2}{1-z^2}.
\]
Let $\Omega:=\{0\}\cup\{z\ne0:1/z\notin K_P\}$. Then $\Omega$ is bounded, because $K_P$ contains a disc about $0$. It is simply connected, because $K_P$ is connected. It contains $0$, $p(\Omega)\subset\Omega$, and $p^m\to0$ on $\Omega$, because $1/p(z)=P(1/z)$ and $P^m\to\infty$ on $\C\setminus K_P$. Let $B_P\colon\C\setminus K_P\to\C\setminus\bar\DD$ be the B\"ottcher map of $P$ at $\infty$, with $B_P(w)=w+O(1)$ and $B_P\circ P=B_P^k$. It is a conformal isomorphism when $K_P$ is connected, by B\"ottcher's theorem \cite[\S9]{Milnor}. Then $\Psi(z):=1/B_P(1/z)$ is the conformal map of $\Omega$ onto $\DD$ with $\Psi(0)=0$ and $\Psi'(0)=1$. So the conformal radius of $\Omega$ at $0$ is $1$. Moreover $p\in z^k\Z[[z]]$, since $p=z^k/(z^kP(1/z))$ and $z^kP(1/z)\in\Z[z]$ has constant term $1$.

Hence, for every polynomial transport $f$ over $p$ with $\varphi_i\in\Z[z][Y]$ and $f(0)\in\Z^{n}$, we have $f\in\Z[[z]]^{n}$ by Proposition~\ref{p12:prop:A.3}(a). The transport $f$ is holomorphic on $\Omega$ with growth exponent $\rhog=\log_kt_\varphi$, by Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2}. The datum with $S_f=\emptyset$ and domain $\Omega$ has $\kappa=-\log1=0$. So if (Ind) holds, then (C) holds by Lemma~\ref{p12:lem:C}, and Theorem~\ref{p4:thm:4.6} gives (AUX$_a$) with $a=a(\rhog)$ at every algebraic $\alpha\in\Omega\setminus\{0\}$ whose orbit avoids $0$. Since $\lambda_p=1$, the main theorem for a triangular root tower over $p$ with $t_\varphi=e_1\cdots e_n$ reads
\[
\Phi(n,r,\rho)<0\ \Longrightarrow\ \operatorname{trdeg}\ge r,\qquad\rho=\log_k(e_1\cdots e_n),
\]
the same inequality as over $z^k$, under (Ind) and (ND). Here (Ind) is a hypothesis, because no independence result of this paper covers this $p$. The example also shows that the statement ``$\kappa>0$ unless $p=cz^k$'' does not hold for rational maps.
\end{example}
\section{Level data and the proof of the Main Theorem}\label{p5:sec:levels}\label{p6:sec:6}

This section verifies the level datum of Definition~\ref{p2:def:D} for a correspondence over $p$, and then counts exponents.
At every large level $j$ the values of the tower at the point $x_j$ of the orbit provide a branch, a level field, a ring of integral elements and auxiliary polynomials.
Subsections~\ref{p5:sec:5.1}--\ref{p5:sec:5.7} construct these objects and check (D1)--(D7).
The Interface Theorem~\ref{p2:thm:interface} and its companion, Proposition~\ref{p2:prop:companion}, then give an inequality between powers of $N_j=k^j$.
For large $j$ this inequality fails when \eqref{p6:eq:6.1} holds with $r=s+1$.
This proves the Main Theorem, Theorem~\ref{p6:thm:main}, in Subsection~\ref{p6:sec:6.1}.
Its specializations to $p=z^d$, to root towers and to forward towers follow.

Two scales occur, and they are kept apart throughout.
The \emph{analytic} scale $N_j=k^j$ governs the contraction of the orbit, the gain of the auxiliary polynomials and the radius of the branches.
The \emph{arithmetic} scale $d^j$ governs the denominators and the conjugates of $x_j$.
The unit $U$ of the level datum records how the two interact.

\subsubsection*{Standing assumptions}
Throughout this section we assume (C), (Ind), ($\Omega$), a resolution with size factor $\lambda$ (Subsection~\ref{p1:sec:1.5}), (ND) at the algebraic point $\alpha$, and (AUX$_a$) for some $a\le n+1$.
Let $0\le s\le n-1$ and suppose that
\[
\trdeg_\Q\Q(f_1(\alpha),\dots,f_n(\alpha))=s.
\]
Put $t:=t_{\mathrm{root}}$ and $B_j:=t^j=N_j^{\rhof}$.
Put $C_f:=2+\sup_{l,i}|f_i(x_l)|+\sup_l|x_l|$.
It is finite by (ND)(i) and because $x_l\to0$.
The result of Subsections~\ref{p5:sec:5.1}--\ref{p5:sec:5.7} is Lemma~\ref{p5:lem:5.8}.
For every large $j$ the tower gives a level datum when $s\ge1$, and the data of the companion when $s=0$.

\subsection{Orbit bounds}\label{p5:sec:5.1}

The nondegeneracy conditions hold at every point of the orbit.
The first lemma makes them quantitative.

\begin{lemma}\label{p5:lem:5.1}
Let $\Psi\in\C[z,W,Y]$ be such that $\Psi(\gamma(z))$ is not the zero series.
Then $\Psi(y_l)\ne0$ for large $l$.
If $\Psi(y_l)\ne0$ for all $l$, then $|\Psi(y_l)|\ge\exp(-c_3k^l)$ for all $l$.
If moreover $\Psi(y_\infty)\ne0$, then $\inf_l|\Psi(y_l)|>0$.
\end{lemma}

\begin{proof}
The function $\psi(z):=\Psi(\gamma(z))$ is holomorphic on a disc $|z|\le r_\psi$ on which the $f_i$ are given by their series and which $p$ maps into itself.
For $l\ge l_1$ the point $x_l$ lies in this disc, and $\Psi(y_l)=\psi(x_l)$.
There $|\psi(x)|\ge c|x|^{\ord\psi}$ for small $x\ne0$.
Moreover $\log(1/|x_l|)\le g_2k^l$, by Lemma~\ref{p1:lem:1.1}(a).
If $\psi(0)\ne0$, the values converge to $\psi(0)=\Psi(y_\infty)$.
\end{proof}

By (C) and Lemma~\ref{p1:lem:1.2}(c), Lemma~\ref{p5:lem:5.1} applies to $\Jw$ and to every $c_b$.
Put $\delta_l:=\min(1,|\Jw(y_l)|,\min_b|c_b(y_l)|)$.
By (ND),
\begin{equation}\label{p5:eq:5.1}
\delta_l\ge\exp(-c_3k^l)\quad\text{for all }l,\qquad\text{and under (ND$_0$):}\quad\delta_l\ge\delta_*>0\quad\text{for all }l.
\end{equation}
The exponent is $k^l$, the analytic scale.
These are values of holomorphic functions at $x_l$, and no arithmetic of $x_l$ enters.

\subsection{Level 0}\label{p5:sec:5.2}

Let $s\ge1$.
Choose among the $f_i(\alpha)$ a transcendence basis $\theta=(\theta_1,\dots,\theta_s)$ of $\Q(f_1(\alpha),\dots,f_n(\alpha))$ over $\Q$.
Its coordinates are algebraically independent over $\Q$.
For each $i$ let $F_i\in\Z[T_1,\dots,T_s,Y]$ be irreducible of positive $Y$-degree $h_i$ with $F_i(\theta,f_i(\alpha))=0$.
Write $F_i=\sum_{\kappa\le h_i}a_{i,\kappa}(T)Y^{h_i-\kappa}$ and $\ell_i:=a_{i,0}$.
The leading coefficient $\ell_i$ and the $Y$-discriminant of $F_i$ are nonzero polynomials in $T$, hence nonzero at $\theta$.
So there is a closed polydisc $\Delta_*$ of center $\theta$ and radius $r_*\le1$ on which the $\ell_i$ and the discriminants have no zero.
On it the root $Y^{(0)}_i$ of $F_i(T,\cdot)$ with $Y^{(0)}_i(\theta)=f_i(\alpha)$ is a holomorphic function.
After shrinking $r_*$, its first derivatives are bounded by $C_1$.
Put $\Pw_0:=(Y^{(0)}_1,\dots,Y^{(0)}_n)$, so that $\Pw_0(\theta)=P_0$.
By the Schwarz lemma on complex lines through $\theta$,
\[
|\Pw_0(T)-P_0|\le s\,C_1\,|T-\theta|\quad\text{on }\Delta_*.
\]
At an algebraic point $q$ of the polydisc what is used is $\ell_i(q)\ne0$, so that $F_i(q,\cdot)$ has degree $h_i$.
Irreducibility of $F_i$ alone would not give this when $s\ge2$.

\subsubsection*{Integral elements at level 0}
Put $\mathfrak d^{(0)}:=\prod_i\ell_i(T)$, the same for every block, and $\mathfrak n^{(0)}_i:=\mathfrak d^{(0)}Y^{(0)}_i$.
With $e:=\mathfrak d^{(0)}/\ell_i$, the element $\mathfrak n^{(0)}_i$ is a root of the monic polynomial $X^{h_i}+\sum_{\kappa\ge1}a_{i,\kappa}\ell_i^{\kappa-1}e^\kappa X^{h_i-\kappa}\in\Z[T][X]$.
So $\mathfrak d^{(0)}$ and $\mathfrak n^{(0)}_i$ are integral over $\Z[T]$, and $\mathfrak d^{(0)}$ has no zero on $\Delta_*$.
For every ring homomorphism $\chi$ of a ring containing them into $\C$, the bound for the roots of a monic polynomial gives
\begin{equation}\label{p5:eq:5.2}
\log\max(1,|\chi(\mathfrak d^{(0)})|,|\chi(\mathfrak n^{(0)}_i)|)\le C\,(1+\log^+|\chi(T)|).
\end{equation}

\subsection{Implicit functions}\label{p5:sec:5.3}

The branch at level $l+1$ is obtained from the branch at level $l$ by solving the equations of the correspondence for $Y$.
The radius on which this is possible must be explicit in terms of the Jacobian $\Jw$.

\begin{lemma}[Quantitative implicit function theorem]\label{p5:lem:5.2}
Let $\rho_B>0$.
There are $c_I\in(0,1]$ and $C_I\ge1$, depending only on the polynomials $R=(R_1,\dots,R_n)$ and on $\rho_B$, with the following property.
Let $(v^0,Y^0)\in\C^{n+1}\times\C^{n}$ satisfy $|v^0|,|Y^0|\le\rho_B$, $R(v^0;Y^0)=0$ and $\delta:=\min(1,|\Jw(v^0;Y^0)|)>0$.
Then there is a holomorphic map $\Psi$ on the ball $|v-v^0|\le c_I\delta^2$ with
\[
\Psi(v^0)=Y^0,\qquad R(v;\Psi(v))=0,\qquad|\Psi(v)-Y^0|\le(C_I/\delta)\,|v-v^0|.
\]
Every zero $(v,Y)$ of $R$ with $|v-v^0|\le c_I\delta^2$ and $|Y-Y^0|\le C_Ic_I\delta$ is of the form $Y=\Psi(v)$.
Here $v=(z,W)$, and $|\cdot|$ denotes sup norms.
\end{lemma}

\begin{proof}
Let $J_0:=(\partial R/\partial Y)(v^0;Y^0)$.
The entries of its adjugate are bounded by a constant on the set $|v|,|Y|\le\rho_B$.
So $\|J_0^{-1}\|\le C_A/\delta$, in the operator norm for the sup norms.
Let $M_2\ge1$ be such that on $|v|,|Y|\le\rho_B+2$
\begin{gather*}
|R(v;Y)-R(v';Y)|\le M_2|v-v'|,\\
\|(\partial R/\partial Y)(v;Y)-(\partial R/\partial Y)(v';Y')\|\le M_2(|v-v'|+|Y-Y'|).
\end{gather*}
Assume $C_AM_2\ge1$.
Put
\[
c_I:=1/(8C_A^2M_2^2),\quad C_I:=2C_AM_2,\quad a:=c_I\delta^2,\quad b:=C_Ic_I\delta=\delta/(4C_AM_2),
\]
so that $a\le b\le1$.
For $|v-v^0|\le a$ let $T_v(Y):=Y-J_0^{-1}R(v;Y)$ on the closed ball $\mathsf B:=\{|Y-Y^0|\le b\}$.
Its derivative is $J_0^{-1}(J_0-(\partial R/\partial Y)(v;Y))$, of norm at most $(C_A/\delta)M_2(a+b)\le1/2$.
Moreover $|T_v(Y^0)-Y^0|=|J_0^{-1}(R(v;Y^0)-R(v^0;Y^0))|\le(C_AM_2/\delta)|v-v^0|\le(C_AM_2/\delta)a=b/2$.
So $T_v$ maps $\mathsf B$ into itself and is a contraction with factor $1/2$.
It has exactly one fixed point $\Psi(v)$ in $\mathsf B$.
The fixed points of $T_v$ are the zeros of $R(v;\cdot)$, since $J_0$ is invertible.
The map $\Psi$ is the uniform limit of the iterates $T_v^i(Y^0)$, which are holomorphic in $v$.
So $\Psi$ is holomorphic.
Finally $|\Psi(v)-Y^0|\le2|T_v(Y^0)-Y^0|\le(C_I/\delta)|v-v^0|$.
\end{proof}

Lemma~\ref{p5:lem:5.2} is applied with $\rho_B:=C_f$ at $v^0=(x_l,P_l)$, $Y^0=P_{l+1}$ and $\delta=\delta_l$.
Here $R(y_l)=0$, because $y_l\in\Gbar\subset\Zw$ by (ND)(i).
The resulting map is called $\Psi_l$.

\subsection{Branches}\label{p5:sec:5.4}

Iterating Lemma~\ref{p5:lem:5.2} along the orbit gives the branches.
The radius shrinks by the factors $\delta_l$ of \eqref{p5:eq:5.1}.
It is therefore governed by the analytic scale, and under (ND$_0$) it shrinks only exponentially in $j$.

\begin{lemma}[Branches]\label{p5:lem:5.3}
Let $s\ge1$.
There is a constant $C_0$ with the following property.
For every $j$ put
\[
R_j:=\exp(-C_0k^j)\ \text{in general},\qquad R_j:=\exp(-C_0(j+1))\ \text{under (ND$_0$)},
\]
and let $\Delta_j$ be the closed polydisc of center $\theta$ and radius $R_j$.
Then there are holomorphic maps $\Pw_0,\dots,\Pw_j$ on a neighborhood of $\Delta_j$, with $\Pw_0$ as in Subsection~\ref{p5:sec:5.2}, such that:
\begin{itemize}
\item[(B1)] $\Pw_l(\theta)=P_l$;
\item[(B2)] $|\Pw_l-P_l|\le1$ on $\Delta_j$;
\item[(B3)] at $Y_l(T):=(x_l;\Pw_l(T),\Pw_{l+1}(T))$, for $l<j$ and $T\in\Delta_j$, one has $|\Jw|\ge\delta_l/2$ and $|c_b|\ge\delta_l/2$ for every block $b$;
\item[(B4)] $Y_l(T)\in\Gbar$ for all $T\in\Delta_j$ and $l<j$.
\end{itemize}
\end{lemma}

\begin{proof}
Let $\mathrm{Lip}$ be a common Lipschitz constant of $\Jw$ and the $c_b$ on the ball of radius $C_f+2$.
Put $\Lambda_l:=\max(2,C_I/\delta_l)$, $\eta_l:=\min(c_I\delta_l^2,\delta_l/(2\,\mathrm{Lip}),1)$, $\Pi_l:=\prod_{i<l}\Lambda_i$, and
\[
R_j^\circ:=\min\Bigl(\frac{r_*}{2},\ \frac{1}{4sC_1}\min_{0\le l<j}\frac{\eta_l}{(1+\Lambda_l)\Pi_l},\ \frac{1}{4sC_1\Pi_j}\Bigr).
\]
On the polydisc of radius $2R_j^\circ$ we have $\varepsilon_0:=\sup|\Pw_0-P_0|\le2sC_1R_j^\circ$, by Subsection~\ref{p5:sec:5.2}.
Suppose $\Pw_0,\dots,\Pw_l$ are constructed ($l<j$) with $\varepsilon_i:=\sup|\Pw_i-P_i|\le\Pi_i\varepsilon_0$ for $i\le l$.
Then $\varepsilon_l\le\eta_l/(1+\Lambda_l)\le c_I\delta_l^2$.
So $\Pw_{l+1}(T):=\Psi_l(x_l,\Pw_l(T))$ is defined and holomorphic, with $\varepsilon_{l+1}\le\Lambda_l\varepsilon_l\le\Pi_{l+1}\varepsilon_0$, by Lemma~\ref{p5:lem:5.2}.
So the induction runs to $l=j$.
Property (B1) is clear.
For (B2), $\varepsilon_l\le\Pi_j\varepsilon_0\le1$.
For (B3), $\varepsilon_l+\varepsilon_{l+1}\le(1+\Lambda_l)\Pi_l\varepsilon_0\le\eta_l\le\delta_l/(2\,\mathrm{Lip})$.
So the values at $Y_l(T)$ differ from those at $y_l$ by at most $\delta_l/2$.
For (B4), let $\mathsf G$ be the graph of $\Psi_l$ over the open ball $|v-v^0|<c_I\delta_l^2$.
It is a connected manifold of dimension $n+1$ contained in $\Zw$.
The set $\Gbar\cap\mathsf G$ is a closed analytic subset of $\mathsf G$ containing $y_l$.
It has dimension $n+1$ at $y_l$, because $y_l\in\Gbar$ by (ND)(i) and $\Gbar$ is irreducible of dimension $n+1$.
An analytic subset of a connected manifold that has the same dimension as the manifold at one point is the whole manifold.
So $\mathsf G\subset\Gbar$.

It remains to estimate $R_j^\circ$.
By \eqref{p5:eq:5.1}, $\log\Lambda_l\le C+c_3k^l$.
Hence $\log\Pi_l\le Ck^l$, as $\sum_{i<l}k^i\le k^l$.
Also $\log(1/\eta_l)\le C+2c_3k^l$.
So $\log(1/R_j^\circ)\le C_0k^j$.
Under (ND$_0$) we have $\Lambda_l\le\max(2,C_I/\delta_*)$ and $\eta_l\ge\eta_*>0$, so $\log(1/R_j^\circ)\le C_0(j+1)$.
Shrinking the radius to the stated value $R_j\le R_j^\circ$ keeps all the properties.
\end{proof}

The radius is analytic: it is governed by $k^j$, or by $j$ under (ND$_0$), and not by $d^j$.

\subsection{The level field}\label{p5:sec:5.5}

The degree of the level field over $\Q(T)$ grows like the $j$-th power of the root degree, because each step adds at most $t$ conjugates.

\begin{lemma}[Fibers of $\Gbar$ over $(z,W)$]\label{p5:lem:5.4}
Let $\mathfrak F$ be a field containing $K_0$, and let $(z_0,w_0)\in\mathfrak F^{n+1}$.
The set of points $Y$, with coordinates in an algebraic closure of $\mathfrak F$, such that $(z_0,w_0,Y)\in\Gbar$ and $\Jw(z_0,w_0,Y)\ne0$ has at most $t$ elements.
For each of them $\mathfrak F(Y)$ has degree at most $t$ over $\mathfrak F$.
\end{lemma}

\begin{proof}
On the open set $\{\Jw\ne0\}$ of $\Zw$ the differentials of the $R_i$ are independent.
So $\Zw$ is smooth of dimension $n+1$ there, and its irreducible components are disjoint there.
Hence $\Gbar^{\Jw}:=\Gbar\cap\{\Jw\ne0\}$ is a smooth variety over $K_0$.
The projection $a=(z,W)\colon\Gbar^{\Jw}\to\mathbb A^{n+1}$ is \'etale, since the relative Jacobian is $\Jw$.
So it is quasi-finite, and it is dominant because \'etale morphisms are open.
Let $\nu\colon\tilde\Gamma\to\mathbb A^{n+1}$ be the normalization of $\mathbb A^{n+1}$ in the function field $K_0(\Gbar)$.
It is finite of degree $t$, by Lemma~\ref{p1:lem:1.2}(b).
By Zariski's main theorem, a dominant, quasi-finite, separated morphism from a normal variety to a variety factors as an open immersion into the normalization of the base in the function field of the source \cite[Corollaires~8.12.10 and~8.12.11]{EGAIV3}.
So $\Gbar^{\Jw}$ is an open subvariety of $\tilde\Gamma$ over $\mathbb A^{n+1}$.
A finite surjective morphism of degree $t$ onto a normal variety has at most $t$ geometric points in every fiber. Indeed, choose a regular function on the source that separates the points of the fiber. Its characteristic polynomial over the function field of the base has degree $t$, and its coefficients are regular on the base because the base is normal. The values of the function at the points of the fiber are roots of the specialized polynomial, so there are at most $t$ of them.
The set in question is the set of geometric points of the fiber of $a|_{\Gbar^{\Jw}}$ over the $\mathfrak F$-point $(z_0,w_0)$.
So it has at most $t$ elements.
It is defined over $\mathfrak F$, hence stable under the automorphisms of the algebraic closure over $\mathfrak F$.
So each of its points has at most $t$ conjugates, and in characteristic $0$ this gives $[\mathfrak F(Y):\mathfrak F]\le t$.
\end{proof}

\begin{corollary}\label{p5:cor:5.5}
For $s\ge1$ let $\Lw_j:=\Q(T)(K,\Pw_0,\dots,\Pw_j)$, a field of germs at $\theta$ of meromorphic functions.
Then $\mu_j:=[\Lw_j:\Q(T)]\le C_\mu B_j$ with $C_\mu:=[K:\Q]\prod_ih_i$.
For $s=0$: $[K(P_0,\dots,P_j):\Q]\le C_\mu B_j$ with $C_\mu:=[K(P_0):\Q]$.
\end{corollary}

\begin{proof}
We have $[\Q(T)(K,\Pw_0):\Q(T)]\le[K:\Q]\prod h_i$.
For $l<j$ apply Lemma~\ref{p5:lem:5.4} with $\mathfrak F=\Lw_l$, $(z_0,w_0)=(x_l,\Pw_l)$ and $Y=\Pw_{l+1}$.
The hypotheses hold by (B4) and (B3): the polynomial identities defining $\Gbar$ and the nonvanishing of $\Jw$ hold for the germs.
For $s=0$ apply it with $\mathfrak F=K(P_0,\dots,P_l)$ and $Y=P_{l+1}$, by (ND).
\end{proof}

\subsection{Integral elements and the size recursion}\label{p5:sec:5.6}

This subsection works on the arithmetic scale.
The coordinates of the branch are written as quotients of elements integral over $\Z[T]$, built level by level from the resolution.
Their sizes satisfy a linear recursion whose matrix is $M$ and whose inhomogeneous term comes from the orbit.
Let $u_l,v_l\in\OO_K$ be the numbers of Lemma~\ref{p1:lem:1.1}(b).
So $x_l=u_l/v_l$, and all conjugates of $u_l$ and $v_l$ are at most $\exp(Cd^l)$ in absolute value.

\begin{lemma}\label{p5:lem:5.6}
Let $s\ge1$ and $j\ge0$.
There are elements $\mathfrak d^{(l)}_b\ne0$ and $\mathfrak n^{(l)}_i$ of $\Lw_j$ ($0\le l\le j$, $b$ a block, $i\in\beta_b$), holomorphic near $\Delta_j$, with $Y^{(l)}_i=\mathfrak n^{(l)}_i/\mathfrak d^{(l)}_b$ for the coordinates $Y^{(l)}_i$ of $\Pw_l$, such that:
\begin{itemize}
\item[(a)] all of them are integral over $\Z[T]$, and $\mathfrak d^{(l)}_b$ has no zero on $\Delta_j$;
\item[(b)] put $\Aw_j:=\Z[T][\OO_K;\mathfrak d^{(l)}_b,\mathfrak n^{(l)}_i\ (l\le j)]$.
For every ring homomorphism $\chi\colon\Aw_j\to\C$ put $m^{(l)}_b:=\log\max(1,|\chi(\mathfrak d^{(l)}_b)|,\max_{i\in\beta_b}|\chi(\mathfrak n^{(l)}_i)|)$.
Then the vectors $m^{(l)}=(m^{(l)}_b)_b$ satisfy
\begin{equation}\label{p5:eq:5.3}
m^{(l)}\le M\,m^{(l-1)}+C\,d^l\,(I-L)^{-1}\onev\quad(1\le l\le j),\qquad m^{(0)}\le C\,(1+\log^+|\chi(T)|)\,\onev.
\end{equation}
\end{itemize}
The ring $\Aw_j$ is integral over $\Z[T]$ and contains $\Z[T]$ and $\OO_K$.
Its elements are holomorphic near $\Delta_j$, and its field of fractions is $\Lw_j$.
For $s=0$ the same holds with numbers in place of germs, $\Z$ in place of $\Z[T]$, and the embeddings of $K(P_0,\dots,P_j)$ in $\C$ as $\chi$.
\end{lemma}

\begin{proof}
At level $0$ put $\mathfrak d^{(0)}_b:=\mathfrak d^{(0)}$ for every $b$, and take $\mathfrak n^{(0)}_i$ as in Subsection~\ref{p5:sec:5.2}.
The bound is \eqref{p5:eq:5.2}.
Let $l\ge1$, and suppose that the levels below $l$ are done, as well as the blocks $r<b$ at level $l$.
Write $\mathfrak y:=(x_{l-1};\Pw_{l-1},\Pw_{l,\beta_{<b}})$ for the arguments of $c_b$ and of the $c_{i,\kappa}$.
Define
\[
H_b:=v_{l-1}^{g_z}\cdot\prod_r(\mathfrak d^{(l-1)}_r)^{a_{b,r}}\cdot\prod_{r<b}(\mathfrak d^{(l)}_r)^{l_{b,r}},\qquad\mathfrak d^{(l)}_b:=H_b\,c_b(\mathfrak y),\qquad\mathfrak n^{(l)}_i:=\mathfrak d^{(l)}_bY^{(l)}_i.
\]

\emph{Integrality.}
The polynomial $c_b$ has coefficients in $\OO_0\subset\OO_K$, degree at most $g_z$ in $z$, at most $a_{b,r}$ in $W_{\beta_r}$, and at most $l_{b,r}$ in $Y_{\beta_r}$.
So $H_bc_b(\mathfrak y)$ is a sum, with coefficients in $\OO_K$, of terms
\[
v_{l-1}^{g_z-\iota}u_{l-1}^{\iota}\cdot\prod_r\Bigl[(\mathfrak d^{(l-1)}_r)^{a_{b,r}-|\nu_r|}\prod_{i\in\beta_r}(\mathfrak n^{(l-1)}_i)^{\nu_i}\Bigr]\cdot\prod_{r<b}\Bigl[(\mathfrak d^{(l)}_r)^{l_{b,r}-|\mu_r|}\prod_{i\in\beta_r}(\mathfrak n^{(l)}_i)^{\mu_i}\Bigr],
\]
with $\iota\le g_z$, $|\nu_r|\le a_{b,r}$ and $|\mu_r|\le l_{b,r}$.
Every factor is integral over $\Z[T]$.
In the same way $H_b^\kappa\,(c_{i,\kappa}c_b^{\kappa-1})(\mathfrak y)$ is integral for $1\le\kappa\le e_i$, since its degrees are at most $\kappa g_z$, $\kappa a_{b,r}$ and $\kappa l_{b,r}$.
By (B4), $E_i$ vanishes at $Y_{l-1}(T)$.
That is, $c_b(\mathfrak y)X^{e_i}+\sum_\kappa c_{i,\kappa}(\mathfrak y)X^{e_i-\kappa}=0$ at $X=Y^{(l)}_i$.
Multiplying by $H_b^{e_i}c_b(\mathfrak y)^{e_i-1}$ gives
\begin{equation}\label{p5:eq:5.4}
(\mathfrak n^{(l)}_i)^{e_i}+\sum_{\kappa=1}^{e_i}\bigl[H_b^\kappa\,(c_{i,\kappa}c_b^{\kappa-1})(\mathfrak y)\bigr]\,(\mathfrak n^{(l)}_i)^{e_i-\kappa}=0,
\end{equation}
a monic equation with integral coefficients.

\emph{Zeros.}
$H_b$ has no zero on $\Delta_j$, by induction and because $v_{l-1}\ne0$ is a constant.
$c_b(\mathfrak y)$ has no zero, by (B3), since $c_b$ does not involve $Y_{\beta_{\ge b}}$.

\emph{Sizes.}
The restriction of $\chi$ to $\OO_K$ is an embedding $\tau$ of $K$, since its kernel is a prime ideal meeting $\Z$ in $0$.
By Lemma~\ref{p1:lem:1.1}(b), $|\tau(u_{l-1})|,|\tau(v_{l-1})|\le\exp(Cd^{l-1})$.
The coefficients of $c_b$ have conjugates bounded by a constant.
So the first factor of each term above has $\log|\chi(\cdot)|\le Cg_zd^{l-1}$.
Each remaining factor is bounded by the numbers $m$.
Hence
\[
\log|\chi(\mathfrak d^{(l)}_b)|\le C+C\,d^l+\sum_ra_{b,r}m^{(l-1)}_r+\sum_{r<b}l_{b,r}m^{(l)}_r=:\mathfrak b.
\]
After enlarging $C$, the coefficient of $(\mathfrak n^{(l)}_i)^{e_i-\kappa}$ in \eqref{p5:eq:5.4} has $\log|\chi(\cdot)|\le\kappa\mathfrak b$.
A root $X$ of a monic polynomial $X^e+\sum b_\kappa X^{e-\kappa}$ with $|b_\kappa|\le\beta^\kappa$ satisfies $|X|\le2\beta$.
So $m^{(l)}_b\le\mathfrak b+\log2$.
That is, $m^{(l)}\le A\,m^{(l-1)}+L\,m^{(l)}+C\,d^l\onev$.
The matrix $(I-L)^{-1}=\sum_iL^i$ has nonnegative entries, and this gives \eqref{p5:eq:5.3}.
The field of fractions of $\Aw_j$ contains $T$, $K$ and all $Y^{(l)}_i$, and it is contained in $\Lw_j$.
For $s=0$ the proof is the same, with (ND) in place of (B3) and (B4).
\end{proof}

The inhomogeneous term $Cd^l$ comes from the denominators and the conjugates of $x_{l-1}$.
This is the place where the degree $d$ of $p$ enters.

\begin{lemma}[Sizes]\label{p5:lem:5.7}
There is $C_2$ such that for every $\chi$ and every block $b$
\begin{equation}\label{p5:eq:5.5}
m^{(j)}_b\le C_2\,\varpi_j\,(U^\circ_j+\log^+|\chi(T)|),\qquad U^\circ_j:=\max(1,(d/\lambda)^j)=N_j^{\max(\lamp-\rhol,0)}.
\end{equation}
\end{lemma}

\begin{proof}
Iterating \eqref{p5:eq:5.3} gives $m^{(j)}\le M^jm^{(0)}+C\sum_{l=1}^{j}d^lM^{j-l}(I-L)^{-1}\onev$.
The matrix $M$ is nonnegative of size $q\times q$ and of spectral radius at most $\lambda$, with $\lambda\ge1$.
So $\|M^i\|\le C(i+1)^{q-1}\lambda^i$, by the Jordan form.
Moreover $\sum_{l\le j}d^l\lambda^{j-l}\le(j+1)\max(d,\lambda)^j=(j+1)\lambda^jU^\circ_j$.
So $m^{(j)}_b\le C(j+1)^{q-1}\lambda^j(1+\log^+|\chi(T)|)+C(j+1)^q\lambda^jU^\circ_j$.
\end{proof}

So a level-$j$ element has degree of order $\lambda^j$ in the level-$0$ data and height of order $\max(\lambda,d)^j$.
The height per unit of degree is $U^\circ_j$.

\subsection{The unit and the level datum}\label{p5:sec:5.7}

The unit must dominate three quantities: the height per unit of degree, the analytic scale divided by $\varpi$, and the logarithm of the inverse radius.
Put
\[
U_j:=(j+1)\,U^\circ_j\ \text{under (ND$_0$)},\qquad U_j:=\max(N_j,U^\circ_j)\ \text{otherwise}.
\]
So $U_j\le(j+1)N_j^{\upsp}$.
Fix $\sigma_*>a$ and put $D_j:=\lfloor N_j^{1/\sigma_*}\rfloor$, so that $D_j^a=o(N_j)$.

\begin{lemma}[The tower gives a level datum]\label{p5:lem:5.8}
Let $s\ge1$, so that $n\ge2$.
There are fixed data $\Kw$ in the sense of Definition~\ref{p2:def:fixed}, with the number field $K=K_0(\alpha)$ and the point $\theta$, such that for every large $j$ the following is a level datum:
\begin{gather*}
N=N_j,\ B=B_j,\ \varpi=\varpi_j,\ U=U_j,\ R=R_j,\ D=D_j;\quad\Lw=\Lw_j,\ \Aw=\Aw_j;\\
\Pw=\Pw_j,\ P=P_j,\ \mathfrak n_i=\mathfrak n^{(j)}_i,\ \mathfrak d_i=\mathfrak d^{(j)}_b\ (i\in\beta_b);\quad x=x_j;
\end{gather*}
the polynomials $Q^{(\ell)}$ of (AUX$_a$), and $\mathfrak c^{(\ell)}:=v_j^\ell\prod_b(\mathfrak d^{(j)}_b)^\ell$.
For $s=0$, with $U^\circ=U^\circ_j$, $x=x_j$, $P=P_j$ and $Q=Q^{(D_j)}$, the hypotheses of Proposition~\ref{p2:prop:companion} hold for every large $j$, with $h(f_i(x_j))\le2C_2\varpi_jU^\circ_j$.
\end{lemma}

\begin{proof}
(D1) is Corollary~\ref{p5:cor:5.5} and Lemma~\ref{p5:lem:5.6}.
(D2) follows from (B1), (B2), $|P_j|\le C_f$ and Lemma~\ref{p5:lem:5.6}(a).

(D3): $|x_j|\le1$ for large $j$.
Moreover $h(x_j)\le Cd^j\le C\lambda^jU^\circ_j\le C\varpi_jU_j$, by Lemma~\ref{p1:lem:1.1}(b) and $d^j\le\max(\lambda,d)^j$.

(D4) follows from (AUX$_a$).
For $\ell_0\le\ell\le D_j$ we have $C_9\ell^a\le C_9D_j^a\le N_j$ for large $j$.
Also $\log\|Q^{(\ell)}\|_1\le C_9\ell^a\le\ell N_j/2$, because $\ell^{a-1}\le D_j^{a-1}=o(N_j)$.

(D5): expand $Q^{(\ell)}=\sum Q_{\iota,\nu}z^\iota Y^\nu$.
Then
\[
g^{(\ell)}=\sum_{\iota,\nu}Q_{\iota,\nu}\,v_j^{\ell-\iota}u_j^\iota\prod_b\Bigl[(\mathfrak d^{(j)}_b)^{\ell-\sum_{i\in\beta_b}\nu_i}\prod_{i\in\beta_b}(\mathfrak n^{(j)}_i)^{\nu_i}\Bigr]\in\Aw_j.
\]
By \eqref{p5:eq:5.5} and Lemma~\ref{p1:lem:1.1}(b), for every $\chi$,
\[
\log|\chi(g^{(\ell)})|\le\ell N_j/2+C\ell d^j+\ell nC_2\varpi_j(U^\circ_j+\log^+|\chi(T)|)\le C_3\,\ell\,\varpi_j\,(U_j+\log^+|\chi(T)|),
\]
because $N_j\le d^j\le\varpi_jU^\circ_j$.
The evaluation at a point of $\Delta_j$ is such a $\chi$ with $|\chi(T)|\le|\theta|+1$.
The same estimate without $Q$, after enlarging $C_3$, gives the bound for $\mathfrak c^{(\ell)}$ on $\Delta_j$.
The element $\mathfrak c^{(\ell)}$ has no zero on $\Delta_j$, by Lemma~\ref{p5:lem:5.6}(a).

(D6): let $\mathfrak h$ be one of the $\mathfrak n^{(j)}_i$, $\mathfrak d^{(j)}_b$, and put $m:=C_2\varpi_j$.
By \eqref{p5:eq:5.5}, $\log|\chi(\mathfrak h)|\le m(U^\circ_j+\log^+|\chi(T)|)$ for every $\chi$.
As in the proof of Lemma~\ref{p2:lem:2.2}, the characteristic polynomial of $\mathfrak h$ over $\Q(T)$ is monic with coefficients $c_\kappa\in\Z[T]$ of degree at most $\kappa m$.
Let $q\in\Delta_j$ be algebraic.
Then $\mathfrak h(q)$ is algebraic.
Let $\tau$ be an embedding of $\Q(q,\mathfrak h(q))$ in $\C$, extended to an automorphism of $\C$.
Then $\tau\circ(\text{evaluation at }q)$ is a ring homomorphism $\chi$ with $\chi(T)=\tau(q)$.
So $|\tau(\mathfrak h(q))|\le\exp(m(U^\circ_j+\log^+|\tau(q)|))$.
At a finite place $v$, $\mathfrak h(q)$ is a root of a monic polynomial with coefficients $c_\kappa(q)$, and $|c_\kappa(q)|_v\le\max(1,|q|_v)^{\kappa m}$.
So $|\mathfrak h(q)|_v\le\max(1,|q|_v)^m$.
Summing over the places gives $h(\mathfrak h(q))\le m(U^\circ_j+\sum_lh(q_l))$.
The height of the quotient $\Pw_i(q)=\mathfrak n^{(j)}_i(q)/\mathfrak d^{(j)}_b(q)$ is at most the sum of the two heights.

(D7): $N_j\ge\log(C_f+2)$ for large $j$.
Also $N_j\le d^j\le\varpi_jU^\circ_j\le\varpi_jU_j$.
Under (ND$_0$), $\log(4/R_j)\le C(j+1)\le CU_j$ and $\log(4/R_j)\le CN_j$.
Otherwise $\log(4/R_j)\le Ck^j=CN_j\le CU_j$.

For $s=0$, Corollary~\ref{p5:cor:5.5} gives the degree.
By Lemmas~\ref{p5:lem:5.6} and \ref{p5:lem:5.7} for $s=0$, $f_i(x_j)=\mathfrak n^{(j)}_i/\mathfrak d^{(j)}_b$ with algebraic integers all of whose conjugates are at most $\exp(C_2\varpi_jU^\circ_j)$.
So $h(f_i(x_j))\le2C_2\varpi_jU^\circ_j$.
Moreover $h(x_j)\le Cd^j\le C\varpi_jU^\circ_j$ and $N_j\le\varpi_jU^\circ_j$.
The polynomial $Q^{(D_j)}$ is as in (D4), and $Q^{(D_j)}(x_j,P_j)\ne0$ by (AUX$_a$).
No branch, no radius and no (ND$_0$) are used.
\end{proof}

\begin{remark}\label{p5:rem:unit}
The three requirements on the unit are visible in this proof.
The first is $U\ge U^\circ$, for the sizes in (D5) and (D6).
The second is $N\le\varpi U$.
It holds already with $U^\circ$, because $N_j\le d^j$: the analytic scale never exceeds the arithmetic one.
The third is $\log(4/R)\le CU$, for the radius.
The first two are met by $U^\circ$.
The third costs a factor $(j+1)$ under (ND$_0$), and it forces $U\ge N$ otherwise.
This is the origin of the unit exponent $\upsp$.
\end{remark}

\subsection{Special shapes}\label{p5:sec:5.8}

For each shape of Subsection~\ref{p1:sec:1.3} we give a resolution, its size factor, the root degree $t_{\mathrm{root}}$, and the meaning of (ND) and (ND$_0$).
In every case the level datum is Lemma~\ref{p5:lem:5.8}.

\begin{itemize}
\item[(S1)] \emph{Triangular root towers.}
Here $f_i(z)=a_i(z;f_{<i}(p(z)))+b_i(z;f_{<i}(p(z)))\,f_i(p(z))^{e_i}$ with $a_i,b_i\in\OO_0[z][Y_{<i}]$, $b_i\ne0$ and $e_i\ge1$.
Then $R_i=W_i-a_i(z;Y_{<i})-b_i(z;Y_{<i})Y_i^{e_i}$ and $\Jw=\prod_i(-e_ib_iY_i^{e_i-1})$.
Take the blocks $\beta_b=\{i\}$ in the order $i=1,\dots,n$, and $E_i(X)=b_i(z;Y_{<i})X^{e_i}-(W_i-a_i(z;Y_{<i}))$.
The coefficient $c_b=b_i$ does not involve $W$, and $c_{i,e_i}c_b^{e_i-1}$ has degree $1\le e_i\cdot1$ in $W_i$.
So $A$ is the identity matrix, $M=(I-L)^{-1}$ is unipotent, and $\lambda=1$.
Thus $\rhol=0$ and $\varpi_j=(j+1)^q$.
Moreover $t_{\mathrm{root}}\le e_1\cdots e_n$, since given $(z,W)$ on $\Gbar$ the powers $Y_i^{e_i}$ are determined successively.
Condition (ND) says that $f$ is holomorphic at the points $x_l$, and that for all $l\ge0$ and all $i$ one has $b_i(x_l;f_{<i}(x_{l+1}))\ne0$, and $f_i(x_{l+1})\ne0$ whenever $e_i\ge2$.
Condition (ND$_0$) says that $b_i(0;f_{<i}(0))\ne0$, and $f_i(0)\ne0$ whenever $e_i\ge2$.

\item[(S2)] \emph{Forward towers.}
Here $F(p(z))=\Psi(z;F(z))$ with $\Psi_i=N_i/D_i$, where $N_i,D_i\in\OO_0[z][W]$ have total degree at most $t_\Psi$ in $W$ and $t_\Psi\ge2$.
The tower is $f=F$.
Then $R_i=Y_iD_i(z;W)-N_i(z;W)$ and $\Jw=\prod_iD_i(z;W)$.
The variety $\Gbar$ is the graph of $\Psi$ over $(z,W)$, so $t_{\mathrm{root}}=1$ and $\rhof=0$.
Take one block, $c_1=\prod_iD_i$, $E_i=c_1X-N_i\prod_{i'\ne i}D_{i'}$ and $A=(nt_\Psi)$.
So $\lambda\le nt_\Psi$.
If all $D_i=1$ (a polynomial forward tower), then $c_1=1$ and $\lambda=t_\Psi$.
In general, any common denominator $D$ with $D\Psi_i$ polynomial of $W$-degree at most $t$ gives $\lambda\le t$.
Condition (ND) says that $D_i(x_l;F(x_l))\ne0$ for all $l$ and $i$, and that $F$ is holomorphic at the points $x_l$.
Condition (ND$_0$) says that $D_i(0;F(0))\ne0$.
For polynomial forward towers (ND) reduces to holomorphy on the orbit, and (ND$_0$) holds.

\item[(S3)] \emph{Rational transports.}
Here $f(z)=\varphi(z;f(p(z)))$ with $\varphi_i=P_i/Q_i$, and $R_i=W_iQ_i(z;Y)-P_i(z;Y)$.
The root degree $t_{\mathrm{root}}$ is the number of solutions $Y$ of $\varphi(z;Y)=W$ for generic $(z,W)$ on $\Gbar$.
A resolution exists by Proposition~\ref{p1:prop:1.3}, and its size factor is found by elimination.
Classes with $\lambda=1$ include (S1), and the transports whose equations $E_i$ have leading coefficients free of $W$ and coefficients of degree at most $\kappa$ in $W$ as above.

\item[(S4)] \emph{Mixed towers.}
These are the correspondences that are neither (S1) nor (S2).
Examples are the H\'enon tower of Theorem~\ref{p8:thm:8.4} ($t_{\mathrm{root}}=1$, $\lambda=2$), the mixed example of Theorem~\ref{p8:thm:8.5} ($t_{\mathrm{root}}=2$, $\lambda=2$) and the coupled system of Theorem~\ref{p8:thm:8.6} ($t_{\mathrm{root}}=4$, $\lambda=1$).
Their resolutions are given where they are used.
\end{itemize}

\subsection{Proof of the Main Theorem}\label{p6:sec:6.1}

We now prove the Main Theorem, Theorem~\ref{p6:thm:main}.
Its hypotheses are the standing assumptions of this section, and the notation is that of Subsections~\ref{p1:sec:1.1}--\ref{p1:sec:1.9}.
The proof counts exponents.
At level $j$ the gain is $D_j^{n+1}N_j$, and the arithmetic side of \eqref{p2:eq:2.1} is a power of $N_j$ times a power of $j+1$.
Up to powers of $j+1$, one has $B=N^{\rhof}$, $\varpi=N^{\rhol}$ and $U\le N^{\upsp}$.

\begin{proof}[Proof of Theorem~\ref{p6:thm:main}]
Part (c) is Theorem~\ref{p4:thm:4.3}.
Part (d) is Theorems~\ref{p4:thm:4.6} and \ref{p4:thm:4.9}.
The zero estimate they need is Theorem~\ref{p3:thm:3.1}.
Let $s:=\trdeg_\Q\Q(f_1(\alpha),\dots,f_n(\alpha))$, so that $0\le s\le n$.

\emph{The case $1\le s\le n-1$ is excluded by \eqref{p6:eq:6.1} for $r=s+1$.}
Put $e_s:=\rhof+(s+1)\rhol+\upsp-1$, so that $a\,e_s<n-s$.
Fix $\sigma_*>a$ with $\sigma_*e_s<n-s$.
If $e_s\le0$, any $\sigma_*>a$ serves.
By Lemma~\ref{p5:lem:5.8} and the Interface Theorem~\ref{p2:thm:interface}, for all large $j$,
\[
D_j^{n+1}N_j\le C_*\,(D_j\varpi_j)^{s+1}B_jU_j.
\]
We have $D_j\ge N_j^{1/\sigma_*}/2$, $B_j=N_j^{\rhof}$, $\varpi_j=(j+1)^qN_j^{\rhol}$ and $U_j\le(j+1)N_j^{\upsp}$.
So the quotient of the right side by the left side is at most $C(j+1)^cN_j^{e_s-(n-s)/\sigma_*}$, which tends to $0$.
This is a contradiction.

\emph{The case $s=0$ is excluded by the hypothesis of \textup{(b)}.}
Take $\sigma_*>a$ with $\sigma_*(\rhof+\rhol+\upsilon_{p,1}-1)<n$, and $D=D_j$.
By Lemma~\ref{p5:lem:5.8} for $s=0$ and Proposition~\ref{p2:prop:companion}, $c_0D^{n+1}N_j\le C\,B_jD\varpi_jU^\circ_j$.
On the other hand $B_j\varpi_jU^\circ_j/(D^{n}N_j)\le C(j+1)^qN_j^{\rhof+\rhol+\upsilon_{p,1}-1-n/\sigma_*}$, which tends to $0$.
This is a contradiction.

\emph{Assembly.}
Part (b) is the case $s=0$.
For (a), let \eqref{p6:eq:6.1} hold for $r$.
Then $s\ne0$, because the hypothesis of (b) follows from \eqref{p6:eq:6.1}.
For $1\le s\le r-1$, inequality \eqref{p6:eq:6.1} holds for $s+1\le r$, so that value of $s$ is excluded.
Hence $s\ge r$.
\end{proof}

Table~\ref{p6:tab:exponents} lists where each exponent comes from.

\begin{table}[ht]
\centering
\caption{Exponent bookkeeping.}\label{p6:tab:exponents}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{p{5.4cm}p{4.6cm}p{3.6cm}}
\hline
quantity & value & scale\\
\hline
gain $-\log|\varphi^{(D)}(\theta)|$ & $D^{n+1}N$, $N=k^j$ & analytic\\
range of $D$ & $D^a=o(N)$ & analytic ((AUX$_a$))\\
degree of the level field & $B=t_{\mathrm{root}}^j$ & geometry of $\Gbar$\\
degree of a level-$j$ function in the level-$0$ data & $D\varpi$, $\varpi\asymp\lambda^j$ & resolution\\
height of a level-$j$ element per unit of degree & $U^\circ=\max(1,(d/\lambda)^j)$ & arithmetic (Lemma~\ref{p5:lem:5.7})\\
$h(x_j)$, denominators of $x_j$ & $d^j\le\varpi U^\circ$ & arithmetic\\
radius of the branches & $\exp(-C(j+1))$ under (ND$_0$); $\exp(-Ck^j)$ otherwise & analytic (Lemma~\ref{p5:lem:5.3})\\
unit $U$ & $(j+1)U^\circ$ under (ND$_0$); $\max(N,U^\circ)$ otherwise & \\
final inequality & $D^{n+1}N\le C(D\varpi)^{s+1}BU$; for $s=0$: $D^{n+1}N\le CBD\varpi U^\circ$ & Interface Theorem\\
\hline
\end{tabular}
\end{table}

With $D=N^{1/\sigma}$ and $\sigma\downarrow a$ the final inequality fails for large $j$ when $(s+1)(1/a+\rhol)+\rhof+\upsp<(n+1)/a+1$.
This is \eqref{p6:eq:6.1} with $r=s+1$.
The contraction of order $k$ enters in three places.
The first is \eqref{p5:eq:5.1}, and through it the radius.
The second is the gain $N=k^j$, and the third is the factor $k$ in the zero estimate.
The degree $d$ enters in two places.
The first is Lemma~\ref{p1:lem:1.1}(b), and through it the term $Cd^l$ of \eqref{p5:eq:5.3} and $h(x_j)$.
The second is the constants of the zero estimate, Theorem~\ref{p3:thm:3.1}.

\subsection{The transformation \texorpdfstring{$z^d$}{z to the power d}}\label{p6:sec:6.2}

For $p=z^d$ the degree and the local degree coincide, so $\lamp=1$ and logarithms are to base $d$.

\begin{corollary}[The transformation $z^d$]\label{p6:thm:M}
Let $p=z^d$ with $d\ge2$, so that $k=d$ and $\lamp=1$, and let $K_0$ be a number field.
Assume \textup{(C)}, \textup{(Ind)}, \textup{($\Omega$)}, for instance with $\Omega$ the unit disc when the $f_i$ are holomorphic there, a resolution with size factor $\lambda$, and \textup{(ND)} at the algebraic point $\alpha$ with $0<|\alpha|<1$.
Put $\rhof=\log_dt_{\mathrm{root}}$, $\rhol=\log_d\lambda$, and
\[
\upsilon:=\max(1-\rhol,0)\ \text{if (ND$_0$) holds},\qquad\upsilon:=1\ \text{otherwise}.
\]
For $1\le r\le n$: if $a\,(\rhof+r\rhol+\upsilon-1)<n+1-r$, then $\trdeg_\Q\Q(f_1(\alpha),\dots,f_n(\alpha))\ge r$.
For $r=1$ the same holds with $\max(1-\rhol,0)$ in place of $\upsilon$ in both cases.
Here $a=n+1$ always.
Moreover $a=a(\rhog)$ when $K_0=\Q$, $f_i\in\Z[[z]]$, the $f_i$ are holomorphic on the unit disc, and $\log^+\max_{|z|=e^{-\sigma}}|f_i|\le\Gamma\sigma^{-\rhog}$ for small $\sigma>0$.
(This follows from Theorem~\ref{p4:thm:4.9} with $c=1$ and $S_f=\emptyset$.
For a number field $K_0$ the conjugate series must satisfy the same growth bound, and the coefficients must be integers of $K_0$.)
\end{corollary}

\begin{proof}
Apply the Main Theorem, Theorem~\ref{p6:thm:main}, with $\lamp=1$.
Then $\upsp=\max(1-\rhol,0)$ under (ND$_0$), and $\upsp=\max(1-\rhol,1)=1$ otherwise.
\end{proof}

\subsection{Triangular root towers}\label{p6:sec:6.3}

For root towers the size factor is $1$, and the inequality involves only the root degree and the excess of $d$ over $k$.

\begin{corollary}[Root towers]\label{p6:cor:6.3}
Let $f$ be a triangular root tower \textup{(S1)} over $p$, with \textup{(Ind)}, \textup{($\Omega$)} and \textup{(ND)} in the form given in \textup{(S1)}.
Put $t:=e_1\cdots e_n$ and $\rho:=\log_kt$.
For $1\le r\le n$,
\[
a\,(\rho+\lamp-1)<n+1-r\quad\Longrightarrow\quad\trdeg_\Q\Q(f_1(\alpha),\dots,f_n(\alpha))\ge r,
\]
with $a=n+1$ always, and $a=a(\rhog)$ under the hypotheses of Theorem~\ref{p6:thm:main}\textup{(d)}.
This gives the following sufficient conditions.
\begin{itemize}
\item[(i)] over a general $p$ ($a=n+1$), $r<(n+1)(2-\lamp-\rho)$ suffices;
\item[(ii)] over $p=c\,z^k$ with defect $0$ and growth exponent $\rhog$, $a(\rhog)\,\rho<n+1-r$ suffices;
\item[(iii)] over $p=c\,z^k$ with defect $0$ and $\rhog=\rho$, the condition is
\[
\Phi(n,r,\rho):=(n+1)\rho^2-(n-r)\rho-(n+1-r)<0.
\]
\end{itemize}
\end{corollary}

\begin{proof}
For (S1) we have $\lambda=1$, $\rhol=0$ and $\rhof\le\rho$.
Moreover $\upsp=\max(\lamp,0)=\lamp$ under (ND$_0$), and $\upsp=\max(\lamp,1)=\lamp$ otherwise.
So \eqref{p6:eq:6.1} is $a(\rhof+\lamp-1)<n+1-r$, which is implied by the stated inequality.
For (iii), take $a=(1+(n+1)\rho)/(1+\rho)$ and $\lamp=1$.
Then $a\rho<n+1-r$ reads $(1+(n+1)\rho)\rho<(n+1-r)(1+\rho)$, that is $\Phi(n,r,\rho)<0$.
\end{proof}

\begin{remark}\label{p6:rem:rootremark}
The same inequality $a\rhof<n+1-r$ holds for every correspondence over $c\,z^k$ with a resolution of size factor $1$.
The hypothesis $\lambda=1$ is part of that statement.
It is not automatic for rational transports.
If $\rhog<\rho$, the hypothesis of (ii) is weaker than that of (iii): $a(\rhog)\rhof<n+1-r$ is implied by $\Phi(n,r,\rho)<0$.
The two coincide when $\rhog=\rho$ and $t_{\mathrm{root}}=e_1\cdots e_n$.
\end{remark}

The condition $\Phi(n,r,\rho)<0$ determines the proportion of independent values as $n$ grows.

\begin{corollary}[Asymptotic proportion]\label{p6:cor:6.4}
In the situation of Corollary~\ref{p6:cor:6.3}\textup{(iii)}, let $r_{\max}(n,\rho)$ be the largest $r\in\{0,\dots,n\}$ with $\Phi(n,r,\rho)<0$, and $r_{\max}=0$ if there is none.
Put
\[
x(n,\rho):=\frac{(n+1)(1+\rho-\rho^2)-\rho}{1+\rho}.
\]
Then $r_{\max}(n,\rho)=\max(0,\lceil x(n,\rho)\rceil-1)$.
Consequently
\[
1-\frac{\rho^2}{1+\rho}-\frac{1+2\rho}{(1+\rho)(n+1)}\le\frac{r_{\max}(n,\rho)}{n+1}<1-\frac{\rho^2}{1+\rho}\qquad\text{whenever }x(n,\rho)>0.
\]
So $r_{\max}(n,\rho)/n\to\max(0,1-\rho^2/(1+\rho))$ as $n\to\infty$, for all $\rho$.
Here $1-\rho^2/(1+\rho)=(1+\rho-\rho^2)/(1+\rho)$ is positive exactly for $\rho<(1+\sqrt5)/2$.
For $\rho\ge(1+\sqrt5)/2$ one has $x(n,\rho)<0$ and $r_{\max}=0$ for all $n$.
Full independence of the values, $r=n$, holds exactly when $(n+1)\rho^2<1$, that is when $k>t^{\sqrt{n+1}}$.
\end{corollary}

\begin{proof}
We have $\Phi(n,r,\rho)=(n+1)(\rho^2-\rho-1)+(r+1)\rho+r$.
So $\Phi<0$ if and only if $r(1+\rho)<(n+1)(1+\rho-\rho^2)-\rho$, that is $r<x(n,\rho)$.
The largest integer strictly below $x$ is $\lceil x\rceil-1$.
Moreover $x\le n+1$, because $1+\rho-\rho^2\le1+\rho$, so $\lceil x\rceil-1\le n$.
So $r_{\max}=\lceil x\rceil-1$ if $x>0$, and $r_{\max}=0$ otherwise.
The bounds follow from $x-1\le\lceil x\rceil-1<x$ and $x/(n+1)=1-\rho^2/(1+\rho)-\rho/((1+\rho)(n+1))$.
Finally $\Phi(n,n,\rho)=(n+1)\rho^2-1$.
\end{proof}

With $a=n+1$ in place of $a(\rho)$, that is over a general $p$ or without growth information, the corresponding proportion is $2-\lamp-\rho$.

\subsection{Forward towers}\label{p6:sec:6.4}

For forward towers the root degree is $1$, and the size factor is paid $r$ times.

\begin{corollary}[Forward towers]\label{p6:cor:6.5}
Let $F$ be a forward tower \textup{(S2)} over $p$ with \textup{(Ind)}, \textup{($\Omega$)}, a common denominator of $W$-degree at most $t$ with $D\Psi_i$ of $W$-degree at most $t$ \textup{($t\ge2$)}, and \textup{(ND)} in the form of \textup{(S2)}.
Put $\rho:=\log_kt$.
For $1\le r\le n$,
\[
a\,(r\rho+\upsp-1)<n+1-r\quad\Longrightarrow\quad\trdeg_\Q\Q(F_1(\alpha),\dots,F_n(\alpha))\ge r,
\]
where $\upsp=\max(\lamp-\rho,0)$ under \textup{(ND$_0$)} and $\upsp=\max(\lamp-\rho,1)$ otherwise, with $a=n+1$ always and $a=a(\rhog)$ under the hypotheses of Theorem~\ref{p6:thm:main}\textup{(d)}.
For polynomial forward towers \textup{(ND$_0$)} holds, and the condition with $a=n+1$ reads
\[
(n+1)\,(r\rho+\max(\lamp-\rho,0)-1)<n+1-r.
\]
\end{corollary}

\begin{proof}
For (S2) we have $t_{\mathrm{root}}=1$ and $\rhof=0$, and the one-block resolution with $c_1=D$ has size factor $\lambda\le t$.
For $r\ge1$ the left side of \eqref{p6:eq:6.1} is nondecreasing in $\rhol$, since $r\rhol+\max(\lamp-\rhol,c)$ has slope $r-1$ or $r$.
The displayed inequality is \eqref{p6:eq:6.1} with $\rho$ in place of $\rhol\le\rho$.
So it implies \eqref{p6:eq:6.1}.
\end{proof}

\subsection{What the inequality says in the three regimes}\label{p6:sec:6.5}

\begin{itemize}
\item $\rhol=0$ (size factor $1$, the root direction): the condition is $a(\rhof+\lamp-1)<n+1-r$.
The cost is the root degree and the excess of the degree of $p$ over its local degree.
\item $\rhof=0$ (graph over $(z,W)$, the forward direction): the condition is $a(r\rhol+\upsp-1)<n+1-r$.
The size factor is paid $r$ times.
\item Mixed: both costs add.
The unit exponent $\upsp$ is the only place where (ND$_0$) matters.
It matters only for $r\ge2$, and only when $\lamp-\rhol<1$.
\end{itemize}
\section{Independence of the functions: the criterion}\label{p7:sec:7}

The Main Theorem (Theorem~\ref{p6:thm:main}) makes, besides the analytic
hypothesis ($\Omega$) and a resolution with size factor, four assumptions on
the tower: the correspondence (C), the independence (Ind), the nondegeneracy
(ND) of the orbit, and the Siegel property (AUX$_a$). The correspondence (C) fixes
the shape of the functional equations. Hypothesis (ND) concerns the point
$\alpha$. It asks that the $f_i$ be holomorphic along the orbit of $\alpha$ and
that finitely many explicit polynomials do not vanish there, and it is checked
family by family in the applications.
The Siegel property (AUX$_{n+1}$) holds under (C) and (Ind) alone
(Theorem~\ref{p4:thm:4.3}). The better range exponent $a(\rho_g)$ needs in
addition the growth datum of Section~\ref{p1:sec:1.8}, and this datum is
automatic for polynomial transports over $c\,z^k$ (Theorem~\ref{p12:thm:A}).
Hypothesis (Ind) is of another kind. It asks that $z, f_1, \dots, f_n$ be
algebraically independent over $\C$. It is a statement about the functions
alone, and it is not a finite check. The other hypotheses fix the shape of
the equations, concern the point, or are the Siegel property, which follows
from (C) and (Ind) with $a=n+1$ and from the growth datum for $a<n+1$. So (Ind) is the
one substantial hypothesis of the Main Theorem. As
always in Mahler's method, the passage from functions to values is general,
and the algebraic independence of the functions has to be proved for each
family. This section gives a criterion for it. Section~\ref{p7:sec:7.5}
applies the criterion to the families of the applications
(Theorem~\ref{p8:thm:8.1} and the theorems after it).

The criterion is written for the transformation $z\mapsto z^d$. It works in a
difference field: functions are Puiseux series, the operator is the
substitution $z\mapsto z^d$ or its inverse, and the coefficients of a fiber
equation $\tau f=\psi(f)$ lie in a field $\Lambda$ that is closed under the
operator in a strong sense. Such a field is called a base. The criterion
says three things.
\begin{enumerate}
\item A solution of a fiber equation is algebraic over a base only if it
lies in the base. If it does not, adjoining it (and its images under the
inverse operator) gives a base again, unless the fiber carries one of an
explicit list of structures. In degree one the only structure is a
multiplicative one. In degree $t\ge2$ the structures are recognized by a
ramification function with one of nine signatures: cyclic, dihedral,
polyhedral and Lattès structures. Power and multiplicative fibers are decided
completely. These statements are Propositions~\ref{p7:prop:2.1}
and~\ref{p7:prop:2.8} and Theorems~\ref{p7:thm:2.5} and~\ref{p7:thm:2.10}.
\item For a tower of fibers, the functions are independent if and only if no
step $i$ has $f_i$ in the $\tau$-closure $\Lambda_{i-1}$ of the earlier steps.
For towers in which no earlier step is of type (M) or geometrically special,
$\Lambda_{i-1}=\bigcup_k\tau^{-k}E_{i-1}$ with $E_{i-1}$ generated over the base by
$f_1,\dots,f_{i-1}$, and independence holds unless at some step the fiber
equation has a solution in this field. This is Theorem~\ref{p7:thm:B}.
\item The jets of a solution, that is its derivatives in $z$ and in
parameters, are algebraically independent unless the fiber carries a
$\tau$-invariant affine connection or a first-order equation has a solution.
In the direction of $\delta=z\,d/dz$ a first-order solution need not give a
relation. In this resonant case the first three jets are still independent,
and all of them are independent when the fiber has no invariant projective
structure. These statements are Theorems~\ref{p7:thm:4.3}
and~\ref{p7:thm:4.7}, with Proposition~\ref{p7:prop:4.5}.
\end{enumerate}
Section~\ref{p7:sec:7.0} summarizes these results and states
Theorem~\ref{p7:thm:B}. The rest of the section proves them: the framework in Section~\ref{p7:sec:7.1}, one fiber
in Sections~\ref{p7:sec:7.2} and~\ref{p7:sec:7.2a}, towers in
Section~\ref{p7:sec:7.3}, and jets in Sections~\ref{p7:sec:7.4}
and~\ref{p7:sec:7.4a}.

\emph{Notation of this section and the next.} Lemmas, propositions and
theorems of the criterion are cited by their numbers in this section. In
these two sections the letter $\tau$ denotes $\sigma$ or $\sigma^{-1}$ and
never an embedding of a number field. In
Sections~\ref{p7:sec:7.2}--\ref{p7:sec:7.4a} the letter $K$ denotes an
algebraic closure $\bar\Lambda$ of a field $\Lambda$, not the field
$K_0(\alpha)$, and from Section~\ref{p7:sec:7.4} on the letter $\kappa$
denotes $d$ or $1/d$, not the defect.

\subsection{Statements of the criterion}\label{p7:sec:7.0}

Let $d\ge2$, let $\sigma$ be the substitution $g(z)\mapsto g(z^d)$, and let
$\delta=z\,d/dz$. All functions lie in the Puiseux field
\[
\mathfrak P=\bigcup_{n\ge1}\C((z^{1/n})),
\]
on which $\sigma$ is an automorphism. \emph{The letter $\tau$ denotes $\sigma$
or $\sigma^{-1}$.} A backward equation $f=\varphi(\sigma f)$ is the forward
equation $\tau f=\psi(f)$ for $\tau=\sigma^{-1}$ and $\psi=\varphi^\tau$, where
$\varphi^\tau$ is $\varphi$ with $\tau$ applied to the coefficients. A forward
equation $\sigma f=\psi(f)$ is the case $\tau=\sigma$. So every fiber below is
written $\tau f=\psi(f)$. Put
\[
\mathcal Z=\bigcup_{n\ge1}\C(z^{1/n}).
\]

\begin{definition}\label{p7:def:base}
A field $\Lambda\subset\mathfrak P$ is a \emph{base} if
$\mathcal Z\subset\Lambda$, $\tau\Lambda=\Lambda$, and $\Lambda$ is
\emph{$\tau$-closed}: every finite extension $\Lambda'\subset\mathfrak P$ of
$\Lambda$ with $\tau\Lambda'\subset\Lambda'$ equals $\Lambda$.
\end{definition}

Every $\tau$-stable field $\Lambda$ with $\tau\Lambda=\Lambda$ has a
$\tau$-closure (Lemma~\ref{p7:lem:1.4}). The field $\mathcal Z$ is a base
(Proposition~\ref{p7:prop:1.5}), and so is
$\Lambda_U=\mathcal Z(\delta^aU:a\ge0)$ (Section~\ref{p7:sec:7.5}).

The criterion consists of the results on one fiber and on pairs listed
below, of Theorem~\ref{p7:thm:B} on towers, and of the results on jets listed
below. The two lists are a summary. Each item names the statement of
Sections~\ref{p7:sec:7.1}--\ref{p7:sec:7.4a} where it is stated and proved.
Theorem~\ref{p7:thm:B} is stated here and proved in Section~\ref{p7:sec:7.3}. The notions ``geometrically special'' and ``admissible function'',
the signatures and the condition $(\star)$ are defined at the beginning of
Section~\ref{p7:sec:7.2a}. The map $\nu=\tau^{-1}\circ\psi$ and the
ramification index $e(p)$ of $\psi$ at $p$ are defined in
Definition~\ref{p7:def:1.6}.

\paragraph{One fiber, and pairs}
Let $\Lambda$ be a base and let $f\in\mathfrak P$ satisfy $\tau f=\psi(f)$
with $\psi\in\Lambda(Y)$ of degree $t\ge1$.
\begin{enumerate}
\item\label{p7:thm:A.1} The function $f$ is algebraic over $\Lambda$ if and
only if $f\in\Lambda$ (Proposition~\ref{p7:prop:2.1}). No special shape of
$\psi$ is needed. The only algebraic solutions are the $\Lambda$-rational
ones.
\item\label{p7:thm:A.2} Let $f\notin\Lambda$. Write
$\Lambda\langle f\rangle=\bigcup_k\Lambda(\tau^{-k}f)$. This is the
$\tau$-field generated by $f$, made inversive. It equals $\Lambda(f)$ if
$t=1$.
\begin{itemize}
\item \emph{The case $t=1$.} The field $\Lambda(f)$ is a base unless the
fiber is of \emph{type} (M): there is a two-point set
$P\subset\PP^1(\Lambda)$ with $\psi(P)=\tau(P)$. Equivalently, $y=m(f)$
satisfies $\tau y=b\,y^{\pm1}$ for some $m\in\PGL_2(\Lambda)$ and
$b\in\Lambda^\times$ (Lemma~\ref{p7:lem:2.4},
Theorem~\ref{p7:thm:2.5}). In type (M), whether $\Lambda(f)$ is a base is
decided by Theorem~\ref{p7:thm:2.10}(b) (item~\ref{p7:thm:A.4} below).
\item \emph{The case $t\ge2$.} The field $\Lambda\langle f\rangle$ is a base
\emph{unless} $\psi$ has a $\Lambda$-rational admissible function $n$
\emph{and} the corresponding Galois cover has a $\tau$-stable
$\Lambda$-form not contained in $\Lambda\langle f\rangle$
(Proposition~\ref{p7:prop:2.8}(a), (d)). An admissible function is a
function $n\colon\PP^1(\bar\Lambda)\to\Z_{\ge1}$ with finite support that
satisfies
\[
(\star)\qquad n(\nu(p))=n(p)\cdot\gcd\bigl(n(\nu(p)),e(p)\bigr)
\]
and has one of the nine signatures $(N,N)$, $(2,2,N)$, $(2,3,3)$,
$(2,3,4)$, $(2,3,5)$ (cover of genus $0$: cyclic, dihedral, tetrahedral,
octahedral, icosahedral) and $(2,2,2,2)$, $(3,3,3)$, $(2,4,4)$, $(2,3,6)$
(cover of genus $1$: Lattès). Conversely, every admissible function gives a
finite $\tau$-stable Galois extension of $\bar\Lambda(f)$
(Proposition~\ref{p7:prop:2.8}(c)).

\emph{The first condition is a finite check.} The support $B$ consists of
points $\nu^k(v)$ of the finite forward orbits of critical values $v$, and
$|B|\le2t$ (Proposition~\ref{p7:prop:2.8}(b)). One tests $(\star)$ for the
finitely many functions $n$ with values in the signatures, with $N\le2t$ or
with the power and monomial normal forms of
Proposition~\ref{p7:prop:2.8}(e).

\emph{The second condition.} For the cyclic type,
$\psi=c\,Y^a h(Y)^N$ in a $\Lambda$-coordinate, it reads: there is
$c_0\in\Lambda^\times$ with $c\,\tau(c_0)\,c_0^{-a}\in(\Lambda^\times)^N$, and
$w=(c_0y)^{1/N}\notin\Lambda\langle f\rangle$. The last condition is
automatic if $\gcd(N,t)=1$ (Proposition~\ref{p7:prop:2.8}(f)). This is a
condition on $\Lambda$, not a finite procedure in general. The cyclic class
contains the power maps and is strictly larger (Example~\ref{p7:ex:2.9}:
$\psi=Y(A+Y)^2$, $w=\sqrt f$, and $\Lambda\langle f\rangle$ is not a base).
Monomial dihedral structures (all $(2,2,N)$ with $N>2t$, among them the
twisted Chebyshev maps) and isotrivial Lattès structures do not occur for
$f\notin\Lambda$ (Proposition~\ref{p7:prop:2.8}(g), (h)). \emph{Dihedral
structures with $N\le2t$, polyhedral structures and nonisotrivial Lattès
structures are not excluded.} No instance is known. For them only the form
condition of Proposition~\ref{p7:prop:2.8}(d)(ii) is proved, and no finite
procedure is known (Section~\ref{p11:sec:open}).
\end{itemize}
\item\label{p7:thm:A.3} Let $\mathcal C$ be the class of \emph{Möbius
fibers} ($t=1$) and \emph{unicritical fibers} $\psi=a+bY^t$ ($t\ge2$,
$a,b\in\Lambda$, $b\neq0$). For such a fiber and $f\notin\Lambda$, the field
$\Lambda\langle f\rangle$ is a base unless $f$ is of type (M)
(item~\ref{p7:thm:A.2}) or of \emph{type} (P), the \emph{power fiber}: $t\ge2$
and $a=0$ (Theorem~\ref{p7:thm:2.5}). A \emph{Chebyshev fiber}
($t=2$, $b\,(\tau^{-1}a)^2=-2a$) is the only other unicritical fiber that can
carry an admissible function, and its solutions in $\mathfrak P$ all lie in
$\Lambda$ (Lemma~\ref{p7:lem:1.7}(a)). Affine fibers, which have one
invariant point, are not exceptional here.
\item\label{p7:thm:A.4} \emph{Power and multiplicative fibers}
(Theorem~\ref{p7:thm:2.10}). Let $\tau y=b\,y^{\varepsilon t}$ with
$b\in\Lambda^\times$, $\varepsilon=\pm1$, $t\ge1$ and $y\notin\Lambda$. This
covers the types (M) and (P), with $y=m(f)$ and $y=f$ respectively, and also
the fiber $b/Y^t$. Every finite $\tau$-stable extension of
$\Lambda\langle y\rangle$ in $\mathfrak P$ is a radical one,
$\Lambda\langle y\rangle((c\,y)^{1/N})$ with $c\in\Lambda^\times$, \emph{of
order $N$ prime to $t$}, and it has degree $N$. \emph{The field
$\Lambda\langle y\rangle$ is not a base if and only if
$b\,\tau(c)\,c^{-\varepsilon t}$ is an $\ell$-th power in $\Lambda$ for some
$c\in\Lambda^\times$ and some prime $\ell\nmid t$.} Over $\Lambda=\mathcal Z$
this is the periodicity of one explicit divisor function
(Proposition~\ref{p7:prop:2.11}). The equations $f=(1-z)(\sigma f)^t$
($t\ge2$) and $f=(1-z)\,\sigma f$ generate bases. The equations
$f=(1-z)^3(\sigma f)^2$ and $f=(1-z)^2\,\sigma f$ do not
(Examples~\ref{p7:ex:2.12}).
\item\label{p7:thm:A.5} Suppose that $\psi$ is not a power map $c\,Y^{\pm t}$
in a coordinate over $\bar\Lambda$ and has no admissible function of genus
$1$. Then $\Lambda\langle f\rangle^{\mathrm{cl}}$ is a finite extension of
$\Lambda\langle f\rangle$ of degree at most $\max(4t,60)$
(Proposition~\ref{p7:prop:2.8}(e)).
\item\label{p7:thm:A.6} \emph{Pairs in the class $\mathcal C$}
(Theorem~\ref{p7:thm:2.7}). Let $f,g\notin\Lambda$ be fibers of
$\mathcal C$ over $\Lambda$, with maps $\psi$ and $\chi$. Call $f$
\emph{generic} if it is not of type (M) or (P). If $f$ is generic, then $f$
and $g$ are algebraically dependent over $\Lambda$ if and only if one of the
following holds.
\begin{itemize}
\item (Möbius) $g=\rho(f)$ for some $\rho\in\PGL_2(\Lambda)$ with
$\rho^\tau\circ\psi=\chi\circ\rho$. This gauge equivalence is a linear system
for a $2\times2$ matrix over $\Lambda$.
\item (Unicritical, same degree $t$) $\tau^kg=c\,f$ for some $k\in\Z$ and
$c\in\Lambda^\times$. In coefficients: $\tau(c)\,a=\tau^k(a')$ and
$\tau(c)\,b=\tau^k(b')\,c^t$.
\end{itemize}
A Möbius fiber and a unicritical fiber are always independent. So are two
unicritical fibers of different degrees, and a generic fiber and a fiber of
type (M) or (P). Two fibers of type (M), or two of type (P), are dependent if
and only if a multiplicative relation $m'(g)^N=c\,m(f)^n$, respectively
$(\tau^kg)^N=c\,f^n$, holds. A family of generic unicritical fibers over
$\Lambda$ is independent if and only if it is pairwise independent.
\item\label{p7:thm:A.7} \emph{Pairs of rational fibers of degree $\ge2$}
(Theorem~\ref{p7:thm:2.13}). \emph{Let $\Lambda\langle f\rangle$ and
$\Lambda\langle g\rangle$ be bases.} Then $f$ and $g$ are dependent if and
only if $\Lambda\langle f\rangle=\Lambda\langle g\rangle$. If $\psi$ is not
geometrically special, this holds if and only if, after a shift of $g$,
$\Lambda(\tau^Jg)\subset\Lambda(f)\subset\Lambda(g)$ for some $J$, that is,
$f$ is a right factor of the twisted iterate $\chi^{(J)}$. When the twisted
iterates of $\chi$ have only the trivial decompositions, it holds if and only
if $f=\mu(\tau^kg)$ with $\mu\in\PGL_2(\Lambda)$. Without that last
hypothesis dependence does not force a Möbius relation: take
$f=z+(\sigma f)^4$ and $g=f^2$ (Example~\ref{p7:ex:2.14}). No bound on the
iterate $J$ is known (Section~\ref{p11:sec:open}).
\end{enumerate}

\begin{theorem}[towers]\label{p7:thm:B}\label{p7:thm:3.1}
Let $\Lambda_0$ be a base and let $f_1,\dots,f_n\in\mathfrak P$ satisfy
$\tau f_i=\psi_i(f_i)$, with $\psi_i\in E_{i-1}(Y)$ rational of any degree,
where $E_i=\Lambda_0(f_1,\dots,f_i)$. Let $\Lambda_i$ be the $\tau$-closure
of $\Lambda_{i-1}\langle f_i\rangle$.
\begin{enumerate}
\item[(a)] The functions $f_1,\dots,f_n$ are algebraically independent over
$\Lambda_0$ if and only if $f_i\notin\Lambda_{i-1}$ for every $i$.
\item[(b)] If $f_i\notin\Lambda_{i-1}$, then
$\Lambda_i=\Lambda_{i-1}\langle f_i\rangle$, unless $\psi_i$ is of type (M)
(degree $1$) or geometrically special over $\Lambda_{i-1}$ with a form as in
Proposition~\ref{p7:prop:2.8}\textup{(a)}, \textup{(d)} (degree $\ge2$). In that case
$\Lambda_i$ is the union of the fields $M'\cdot\Lambda_{i-1}\langle
f_i\rangle$. It is a finite extension of $\Lambda_{i-1}\langle f_i\rangle$,
except possibly for the power type and genus $1$. For the types (M) and (P)
it is the union of the radical extensions by $(c\,y)^{1/N}$ with
$\gcd(N,t)=1$ and $c$ as in Theorem~\ref{p7:thm:2.10}(a), and possibly there
is none.
\item[(c)] \emph{Only for towers in which
$\Lambda_j=\Lambda_{j-1}\langle f_j\rangle$ for every $j<i$} (in particular
when no earlier step is of type (M) or geometrically special):
$\Lambda_{i-1}=\bigcup_k\tau^{-k}E_{i-1}$. For a Möbius $\psi_i$,
$f_i\in\Lambda_{i-1}$ if and only if $f_i\in E_{i-1}$, that is, $f_i$ is a
rational function of $f_1,\dots,f_{i-1}$. If all earlier fibers are Möbius,
then $\Lambda_{i-1}=E_{i-1}$.
\end{enumerate}
So for such a tower \emph{independence holds unless, at some step $i$, the
equation $\tau y=\psi_i(y)$ of the fiber itself has the solution $y=f_i$ in
$\bigcup_k\tau^{-k}E_{i-1}$}.
\end{theorem}

The tools that make this check finite are
Lemmas~\ref{p7:lem:3.3} and~\ref{p7:lem:3.4} and
Propositions~\ref{p7:prop:3.6} and~\ref{p7:prop:3.7} (valuation test, degree
bound over a fiber of degree $\ge2$, affine towers, decoupled affine fibers).
Each is for the fiber type named in its statement: unicritical steps for
Lemma~\ref{p7:lem:3.3}, Möbius steps over a fiber of degree $\ge2$ for
Lemma~\ref{p7:lem:3.4}, affine steps for
Definition~\ref{p7:def:3.5} and Propositions~\ref{p7:prop:3.6}
and~\ref{p7:prop:3.7}. For pairs of general rational fibers the check is
finite only for a given iterate $J$ (Theorem~\ref{p7:thm:2.13}). For a block (nontriangular) rational transport
$\tau w=\Psi(w)$, $w\in\mathfrak P^m$, the criterion is
Theorem~\ref{p7:thm:3.8}: $w$ is dependent over a base $\Lambda$ if and only
if $w$ lies on a proper subvariety $V\subset\mathbb A^m$ defined over
$\Lambda$, \emph{geometrically irreducible}, with $\Psi(V)$ dense in
$V^\tau$. This covers the three shapes of correspondences (C) of
Section~\ref{p1:sec:1.3}: rational transport and root tower with
$\tau=\sigma^{-1}$, forward tower with $\tau=\sigma$. For an implicit
correspondence in which neither direction is rational, the same statement
holds only over $\bar\Lambda$, and this cannot be improved
(Remark~\ref{p7:rem:3.9}).

The applications of Theorem~\ref{p7:thm:B} are in Section~\ref{p7:sec:7.5}.

\paragraph{Jets}
Let $\Lambda$ be a $\tau$-field with $\tau\Lambda=\Lambda$ and
$\mathcal Z\subset\Lambda\subset\mathfrak P$. Let $f\in\mathfrak P$ be
transcendental over $\Lambda$ with $\tau f=\psi(f)$, where $\psi\in\Lambda(Y)$
is any rational function of degree $\ge1$. Let $(X_j)_{j\in\N^2}$ be a jet
solution (Definition~\ref{p7:def:4.1}). In a family,
$X_{(a,i)}=\delta^a\partial_c^if$. Let $\lambda_l=\kappa$ for $l=(1,0)$ and
$\lambda_l=1$ for $l=(0,1)$, where $\kappa=d$ for $\tau=\sigma^{-1}$ and
$\kappa=1/d$ for $\tau=\sigma$. Let $\psi_l\in\Lambda(Y)$ be the first-order
jet of $\psi$ in direction $l$.
\begin{enumerate}
\item\label{p7:thm:C.1} (General fiber, Theorem~\ref{p7:thm:4.3}.) Assume
the following two conditions.
\begin{itemize}
\item[(Conn)] There is no $\tau$-invariant affine connection on the fiber:
there is no $r\in\Lambda(Y)$ with
$(r^\tau\circ\psi)\cdot\psi'=r+\psi''/\psi'$.
\item[(FO$_l$)] For $l=(1,0)$ and $l=(0,1)$: there is no $s\in\Lambda(Y)$
with $s^\tau\circ\psi=\lambda_l\cdot(\psi'\cdot s+\psi_l)$.
\end{itemize}
Then all $X_j$ are algebraically independent over $\Lambda$. For index sets
$I\subset\N\times\{0\}$, respectively $I\subset\{0\}\times\N$, only (Conn)
and (FO$_{(1,0)}$), respectively (FO$_{(0,1)}$), are needed. (Conn) implies
that the fiber has no invariant tensor of any nonzero weight.
\item\label{p7:thm:C.2} (First order, Propositions~\ref{p7:prop:4.4}
and~\ref{p7:prop:4.5}.) \emph{(Conn) holds for every unicritical fiber with
$a\neq0$ and for every Möbius fiber without a finite $\nu$-invariant set.} It
fails for affine, multiplicative and power fibers. For these two kinds of
fibers (FO$_l$) is a finite system. For $\psi=a+bY^t$ it fails if and only if
the single element $\ell=(a_l/a-b_l/b)/t$ of $\Lambda$ satisfies
$\tau(\ell)\,a=\lambda_l\,a_l$, where $a_l$, $b_l$ are the first-order jets of
$a$, $b$. For a Möbius fiber whose jet lift lies in
$\PGL_2(\mathcal J_I\otimes\Lambda)$ (jets of families of Möbius fibers) it
is a linear $\tau$-system for the three coefficients of a quadratic
polynomial $s$. If (Conn) holds and (FO$_l$) fails with solution $s$, then
$y=X_l-s(f)$ satisfies $\tau y=\lambda_l\psi'(f)\,y$, and $y$ is $0$ or
transcendental over $\Lambda(f)$. Moreover $y=0$ under the nonresonance
condition
\[
(\mathrm{NR}_l)\qquad \lambda_l\cdot\lc(\psi'(f))\neq1,
\]
where $\lc$ is the leading coefficient in $\mathfrak P$. Then the relation is
$X_l=\ell\,f$ (unicritical) or $X_l=s_0+s_1f+s_2f^2$ (Möbius).
\item\label{p7:thm:C.3} (The $\delta$-direction, with resonance,
Theorem~\ref{p7:thm:4.7}, Corollary~\ref{p7:cor:4.9},
Theorem~\ref{p7:thm:4.10}.) Let $\delta\Lambda\subset\Lambda$, let
$X_{(k,0)}=\delta^kf$ (Taylor lift), and assume (Conn). Then exactly one of
the following holds.
\begin{itemize}
\item (FO$_\delta$) has no solution. Then $f,\delta f,\delta^2f,\dots$ are
independent (item~\ref{p7:thm:C.1}).
\item (FO$_\delta$) has the solution $s$ and $\delta f=s(f)$. Then the
$\delta$-jets lie in $\Lambda(f)$, and the transcendence degree is $1$. This
is always the case if $\kappa\cdot\lc(\psi'(f))\neq1$.
\item (FO$_\delta$) has the solution $s$ and $\delta f\neq s(f)$ (resonance).
Then \emph{$f$, $\delta f$, $\delta^2f$ are independent}, and \emph{all
$\delta$-jets are independent when the fiber has no $\tau$-invariant
projective structure}, that is, under the condition
\[
(\mathrm{Proj})\qquad\text{there is no }q\in\Lambda(Y)\text{ with }
(q^\tau\circ\psi)\cdot\psi'^2=q+S_\psi,
\]
where $S_\psi$ is the Schwarzian derivative of $\psi$.
\end{itemize}
\emph{Unicritical fibers with $a\neq0$ have no $\tau$-invariant projective
structure.} So in the resonant case all their $\delta$-jets are independent.
\emph{The inverse Böttcher function} $g$ of $P=a'+b'Y^d$, that is
$g(z^d)=P(g)$, with $a'\neq0$ and outside the Chebyshev case
($d=2$, $a'b'=-2$), is resonant with $s=0$. So $z,g,\delta g,\delta^2g,\dots$
are algebraically independent over $\C$. If a $\tau$-invariant projective
structure exists in the resonant case, the transcendence degree is exactly
$3$. This is a conditional statement (Remark~\ref{p7:rem:4.8}), and no fiber
realizing it is known.

\emph{Finite procedures.} For unicritical fibers with $a\neq0$ and for
Möbius fibers without a finite $\nu$-invariant set, (Conn) holds, and
(FO$_l$) is one identity in $\Lambda$ or a $3\times3$ linear system
(Proposition~\ref{p7:prop:4.4}). For the unicritical ones (Proj) never has a
solution. Whether $\delta f=s(f)$ is one identity between elements of
$\mathfrak P$. For a general rational $\psi$, the conditions (Conn), (FO$_l$)
and (Proj) are $\tau$-linear equations for an unknown in $\Lambda(Y)$. A pole
bound making them finite is not given.
\item\label{p7:thm:C.4} (Special fibers, Propositions~\ref{p7:prop:4.6}
and~\ref{p7:prop:4.11}.) Affine, multiplicative and power fibers carry an
invariant connection, so (Conn) fails. Their jets form an affine tower over
$\Lambda$. For multiplicative and power fibers one uses the logarithmic jets.
Independence is decided by polynomial solutions of bounded degree of affine
equations over $\Lambda$ (Propositions~\ref{p7:prop:3.6}, \ref{p7:prop:3.7}
and~\ref{p7:prop:4.6}). The converse of the affine tower lemma holds in the
form of Proposition~\ref{p7:prop:4.11}: $y$ is algebraic if and only if $y-s$
is algebraic over $\Lambda$, and without nonresonance $y-s$ can be
transcendental. Relations can then occur at any order. Examples are given,
with $U=\sum_{k\ge0}z^{d^k}$ (Section~\ref{p7:sec:7.5}), by the family
$U_c=U+c$, for which $\partial_cU_c=1$, and, for $d=2$, by the solution $Y$
of $Y=U+2\sigma Y$, for which $Y=2\delta U-U$ (so $Y$ is a combination of the
$\delta$-jets of $U$).
\end{enumerate}

Three questions lie outside these results on jets: mixed jets
$\delta^a\partial_c^i$ when one direction is resonant with $\delta f\neq
s(f)$, resonance in the parameter direction, and whether the case of
transcendence degree $3$ occurs. They are listed in
Section~\ref{p11:sec:open}.

\subsection{Framework}\label{p7:sec:7.1}

This subsection fixes the difference fields of the criterion. It proves that
$\mathcal Z$ is a base, introduces the map $\nu$ attached to a fiber, and
disposes of two degenerate fibers whose solutions are never transcendental.

\begin{definition}\label{p7:def:1.1}
The field $\mathfrak P=\bigcup_n\C((z^{1/n}))$ is algebraically closed. The
rule $\sigma(z^{1/n})=z^{d/n}$ defines an automorphism $\sigma$ of
$\mathfrak P$. For $g\neq0$ in $\mathfrak P$, $\ord g\in\Q$ is the least
exponent of $g$ and $\lc(g)$ its coefficient. Then $\ord(\tau
g)=d^{\pm1}\ord g$ and $\lc(\tau g)=\lc(g)$.
\end{definition}

Two elementary facts on orders and leading coefficients are used throughout.

\begin{lemma}\label{p7:lem:C}
Let $g\in\mathfrak P$, $\lambda\in\C^\times$ and $N\ge1$ with
$g=\lambda\,\tau^Ng$. Then $g\in\C$, and $g=0$ unless $\lambda=1$.
\end{lemma}

\begin{proof}
Let $g\neq0$. The identity $\ord g=d^{\pm N}\ord g$ gives $\ord g=0$, and
$\lc(g)=\lambda\lc(g)$ gives $\lambda=1$. Then $g-\lc(g)$ satisfies the same
identity. It has nonzero order unless it is $0$. So $g=\lc(g)\in\C$.
\end{proof}

\begin{lemma}\label{p7:lem:Hlc}
If $A,y\in\mathfrak P^\times$ and $\tau y=A\,y$, then $\lc(A)=1$.
\end{lemma}

\begin{proof}
Compare leading coefficients: $\lc(y)=\lc(\tau y)=\lc(A)\lc(y)$.
\end{proof}

\begin{definition}\label{p7:def:1.2}
A \emph{$\tau$-field} is a subfield $E\subset\mathfrak P$ with $\tau
E\subset E$. It is \emph{inversive} if $\tau E=E$. For a $\tau$-field $E$,
$E^{\mathrm{inv}}=\bigcup_k\tau^{-k}E$.
\end{definition}

\begin{lemma}\label{p7:lem:1.2}
\begin{enumerate}
\item[(a)] Let $E$ be inversive and let $E'\supset E$ be a finite extension
with $\tau E'\subset E'$. Then $\tau E'=E'$.
\item[(b)] The algebraic closure $\bar E$ of an inversive field $E$ in
$\mathfrak P$ is inversive.
\item[(c)] For a $\tau$-field $E$, $E^{\mathrm{inv}}$ is the least inversive
field containing $E$.
\item[(d)] The finite $\tau$-stable extensions of an inversive field are the
same for $\tau=\sigma$ and for $\tau=\sigma^{-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\tau E'$ contains $\tau E=E$ and has the same degree over $\tau E=E$ as
$E'$ has over $E$. So $\tau E'=E'$. (b) $\tau$ is an automorphism of
$\mathfrak P$, so $\tau\bar E$ is the algebraic closure of $\tau E=E$. (c) The
union is a field because $\tau^{-k}E\subset\tau^{-k-1}E$, it is inversive,
and every inversive field containing $E$ contains each $\tau^{-k}E$. (d) By
(a), a finite extension stable under $\sigma$ satisfies $\sigma E'=E'$, so it
is stable under $\sigma^{-1}$, and conversely.
\end{proof}

\begin{definition}\label{p7:def:1.3}
An inversive $\tau$-field $\Lambda$ is \emph{$\tau$-closed} if it has no
finite extension $\Lambda'\neq\Lambda$ in $\mathfrak P$ with
$\tau\Lambda'\subset\Lambda'$. A \emph{base} is a $\tau$-closed inversive
field containing $\mathcal Z$ (Definition~\ref{p7:def:base}).
\end{definition}

\begin{lemma}[$\tau$-closure]\label{p7:lem:1.4}
Let $\Lambda$ be inversive. The union $\Lambda^{\mathrm{cl}}$ of all finite
extensions $\Lambda'\subset\mathfrak P$ of $\Lambda$ with
$\tau\Lambda'\subset\Lambda'$ is an inversive $\tau$-closed field, algebraic
over $\Lambda$. The union of an increasing chain of $\tau$-closed fields is
$\tau$-closed.
\end{lemma}

\begin{proof}
The compositum of two finite $\tau$-stable extensions is one. So
$\Lambda^{\mathrm{cl}}$ is a field, and it is inversive by
Lemma~\ref{p7:lem:1.2}(a). Let $M=\Lambda^{\mathrm{cl}}(\theta)$ be finite
over $\Lambda^{\mathrm{cl}}$ with $\tau M\subset M$. Since
$\tau\theta\in\bigcup\Lambda'(\theta)$, one can choose a finite $\tau$-stable
$\Lambda_1\subset\Lambda^{\mathrm{cl}}$ that contains the coefficients of the
minimal polynomial of $\theta$ over $\Lambda^{\mathrm{cl}}$ and satisfies
$\tau\theta\in\Lambda_1(\theta)$. Then $\Lambda_1(\theta)$ is finite over
$\Lambda$ and $\tau$-stable. So $\theta\in\Lambda^{\mathrm{cl}}$. The second
statement is proved in the same way.
\end{proof}

\begin{proposition}\label{p7:prop:1.5}
The field $\mathcal Z=\bigcup_n\C(z^{1/n})$ is a base.
\end{proposition}

\begin{proof}
Clearly $\tau\mathcal Z=\mathcal Z$. Let $L'=\mathcal Z(\theta)$ be a finite
extension of degree $N$ with $\sigma L'=L'$ (Lemma~\ref{p7:lem:1.2}). Put
$F_n=\C(s_n)$ with $s_n=z^{1/n}$. Choose $n$ such that the minimal polynomial
of $\theta$ over $\mathcal Z$ has coefficients in $F_n$, and a multiple $m$
of $n$ with $\sigma\theta\in K_m:=F_m(\theta)$. Then $[K_m:F_m]=N$ for all
multiples $m$ of $n$. Let $B_m\subset\C^\times$ be the set of branch points
of $K_m/F_m$ in the coordinate $s_m$, other than $0$ and $\infty$. Since
$K_m=K_nF_m$, and $F_m/F_n$ (with $s_n=s_m^{m/n}$) is unramified over
$\C^\times$,
\[
B_m=\{b: b^{m/n}\in B_n\}.
\]
The isomorphism $\sigma\colon K_n\to\sigma K_n=\C(s_n^d)(\sigma\theta)$
carries $s_n$ to $w=s_n^d$. So $\sigma K_n/\C(w)$ has branch set $B_n$ in the
coordinate $w$. The element $\sigma\theta$ has degree $N$ over $\mathcal Z$,
because $\sigma$ is an automorphism of $L'$ preserving $\mathcal Z$. Hence
it has degree $N$ over $F_m$. So $\sigma K_n\cdot F_m\subset K_m$ are both of
degree $N$ over $F_m$, and they are equal. Since $w=s_m^{dm/n}$, this gives
\[
B_m=\{b: b^{dm/n}\in B_n\}.
\]
Let $\beta\in B_n$. Every $b$ with $b^{dm/n}=\beta$ lies in $B_m$. So every
$d$-th root $b^{m/n}$ of $\beta$ lies in $B_n$. Then $B_n$ contains all
$d^k$-th roots of $\beta$ for all $k$, an infinite set. So $B_n=\emptyset$.
Thus $K_n/\C(s_n)$ is unramified outside $\{0,\infty\}$, so
$K_n=\C(s_n^{1/N'})$ for some $N'$, and $\theta\in\mathcal Z$.
\end{proof}

\begin{definition}[fibers and the map $\nu$]\label{p7:def:1.6}
Let $\Lambda$ be inversive, $K=\bar\Lambda$ (so $\tau K=K$), and
$\psi\in\Lambda(Y)$ of degree $t\ge1$. For $r\in K(Y)$, $r^\tau$ is $r$ with
$\tau$ applied to the coefficients. Put
\[
\nu=\tau^{-1}\circ\psi\colon\PP^1(K)\to\PP^1(K),\qquad e(p)=e_\psi(p)
\ \text{(the ramification index of $\psi$ at $p$)}.
\]
Every point has $t$ preimages under $\nu$ counted with $e$, and
$\ord_p(r^\tau\circ\psi)=e(p)\cdot\ord_{\nu(p)}(r)$ for $r\in K(Y)$. If
$f\in\mathfrak P$ is transcendental over $\Lambda$ with $\tau f=\psi(f)$, the
endomorphism $\tau$ of $K(f)=K(Y)$ is $r\mapsto r^\tau\circ\psi$. A finite
set $P$ is \emph{$\nu$-invariant} if $\nu(P)=P$, that is, if
$\psi(P)=\tau(P)$. $\Crit\psi$ is the set of $p$ with $e(p)>1$.

\emph{Types of a Möbius fiber.} Let $\psi\in\PGL_2(\Lambda)$, so that $\nu$
is a bijection. The fiber is of type (G0) if it has no finite invariant set.
It is \emph{affine} if it has exactly one invariant point in total. It is of
type (M) if it has a two-point invariant set.

\emph{Unicritical fibers.} Let $\psi=a+bY^t$ with $t\ge2$. Then
$\Crit\psi=\{0,\infty\}$, $\nu(\infty)=\infty$, $\nu(0)=c_1:=\tau^{-1}(a)$,
$\nu^{-1}(\infty)=\{\infty\}$, $\nu^{-1}(c_1)=\{0\}$, and every other point
has $t$ distinct preimages. The fiber is a \emph{power fiber} if $a=0$, and a
\emph{Chebyshev fiber} if $t=2$ and $b\,c_1^2=-2a$ with $a\neq0$. In backward
form $f=\alpha+\beta(\sigma f)^t$ (so $\tau=\sigma^{-1}$, $\alpha=\sigma a$,
$\beta=\sigma b$) one has $c_1=\alpha$, and the two conditions read
$\alpha=0$ and $\beta\,\sigma(\alpha)^2=-2\alpha$. The sequence
$c_{k+1}=\nu(c_k)$ is the Picard iteration $c_{k+1}=\alpha+\beta\,\sigma(c_k)^t$
started at $c_0=0$.
\end{definition}

\begin{lemma}[Chebyshev and constant fibers have no transcendental
solutions]\label{p7:lem:1.7}
Let $\Lambda\supset\mathcal Z$ be inversive.
\begin{enumerate}
\item[(a)] If $\psi=a+bY^2$ is a Chebyshev fiber, $f\in\mathfrak P$ and $\tau
f=\psi(f)$, then $f\in\Lambda$.
\item[(b)] If $\tau=\sigma^{-1}$, $a',b'\in\C$ with $a'b'\neq0$, $t\ge2$,
$g\in\mathfrak P$ and $\tau g=a'+b'g^t$, then $g\in\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $g=f/c_1$ satisfies $\tau g=(a+bc_1^2g^2)/\tau(c_1)=1-2g^2$.
Choose $w\in\mathfrak P$ with $w+w^{-1}=-2g$. Then
$\tau w+(\tau w)^{-1}=-2+4g^2=w^2+w^{-2}$, so $\tau w=w^2$ or $\tau
w=w^{-2}$. Write $w=\gamma z^q(1+u)$ with $\ord u>0$ or $u=0$. If $\tau
w=w^2$, then $\gamma=\gamma^2$ and $q\,d^{\pm1}=2q$, and $1+\tau u=(1+u)^2$
forces $u=0$ by comparing orders. So $w=z^q\in\mathcal Z$. If $\tau
w=w^{-2}$, then $q\,d^{\pm1}=-2q$ gives $q=0$, and again $u=0$, so $w\in\C$.
Hence $g\in\mathcal Z$ and $f=c_1g\in\Lambda$.

(b) Let $q=\ord g$. If $q<0$, then $q/d=tq$, which is impossible. If $q>0$,
then $\ord(\tau g)>0=\ord(a'+b'g^t)$, which is impossible. Let $q=0$. Write
$g=g_0+u$ with $g_0=a'+b'g_0^t$. If $u\neq0$, then $\tau
u=b'((g_0+u)^t-g_0^t)$ has order at least $\ord u$, while
$\ord(\tau u)=\ord(u)/d<\ord u$. This is impossible. So $g=g_0\in\C$.
\end{proof}

For $\tau=\sigma$ and $t=d$, part (b) is false. The inverse Böttcher function
of $a'+b'Y^d$ is a nonconstant solution with a pole at $0$
(Theorem~\ref{p7:thm:4.10}).

\subsection{One fiber over a base}\label{p7:sec:7.2}

This subsection proves the results on one fiber in the class $\mathcal C$
and on pairs of such fibers, listed in Section~\ref{p7:sec:7.0}. The first
statement, Proposition~\ref{p7:prop:2.1}, is immediate from the definition of
a base. The rest rests on one
construction. A proper finite $\tau$-stable extension of
$\Lambda\langle f\rangle$ descends to a function field of one variable over
$\bar\Lambda$ with an endomorphism lifting $\tau$, and the ramification of
this cover is constrained by Abhyankar's lemma. For Möbius and unicritical
fibers the constraint leaves only the types (M) and (P).

\begin{proposition}\label{p7:prop:2.1}
Let $\Lambda$ be a base, $\psi\in\Lambda(Y)$ nonconstant, and
$f\in\mathfrak P$ with $\tau f=\psi(f)$. Then $f$ is algebraic over $\Lambda$
if and only if $f\in\Lambda$.
\end{proposition}

\begin{proof}
If $f$ is algebraic, then $\Lambda(f)$ is a finite extension of $\Lambda$, and
$\tau\Lambda(f)=\Lambda(\psi(f))\subset\Lambda(f)$. So $\Lambda(f)=\Lambda$.
\end{proof}

Over a field that is not $\tau$-closed the same statement holds with
$\Lambda^{\mathrm{cl}}$ in place of $\Lambda$. For the field $\C(z)$, which
is not inversive for $\tau=\sigma^{-1}$, this is $\C(z^{1/n})$ in an informal
sense: the equation $f=z(\sigma f)^t$ has the solutions
$\gamma z^{-1/(dt-1)}$ with $\gamma^{t-1}=1$.

\begin{definition}[the square of a finite extension]\label{p7:def:2.2}\label{p7:sec:2.2}
Let $\Lambda$ be a base and $f\notin\Lambda$, so that $f$ is transcendental
over $\Lambda$, with $\tau f=\psi(f)$ and $t=\deg\psi$. Put $f_k=\tau^{-k}f$
and $E_k=\Lambda(f_k)$. Since $f_k=\psi^{\tau^{-k-1}}(f_{k+1})$, one has
$E_k\subset E_{k+1}$ with degree $t$, and $\tau E_{k+1}=E_k$. The field
$\Lambda\langle f\rangle:=\bigcup_kE_k$ is inversive.
\end{definition}

\begin{lemma}[descent]\label{p7:lem:2.2}
Let $M\neq\Lambda\langle f\rangle$ be a finite extension of
$\Lambda\langle f\rangle$ in $\mathfrak P$ with $\tau M\subset M$, and let
$N=[M:\Lambda\langle f\rangle]$. Then there is a field $M'\supset
E_0=\Lambda(f)$ with $\tau M'\subset M'$, $[M':E_0]=N\ge2$ and
$[M'E_1:E_1]=N$, in which $\Lambda$ is algebraically closed, and
$M=(M')^{\mathrm{inv}}$.
\end{lemma}

\begin{proof}
Write $M=\Lambda\langle f\rangle(\theta)$. Let $k_0$ be such that the minimal
polynomial of $\theta$ has coefficients in $E_{k_0}$, and put
$M_k=E_k(\theta)$ for $k\ge k_0$. Then $[M_k:E_k]=N$ and $M=\bigcup M_k$. The
map $\tau^{-1}$ is an automorphism of $M$ (Lemma~\ref{p7:lem:1.2}) preserving
$\Lambda\langle f\rangle$. So $\tau^{-1}\theta$ has degree $N$ over
$\Lambda\langle f\rangle$. Choose $j\ge k_0$ with $\tau^{-1}\theta\in M_j$.
Then $E_j(\tau^{-1}\theta)=M_j$, and
$\tau^{-1}M_j=E_{j+1}(\tau^{-1}\theta)=E_{j+1}M_j=M_{j+1}$. So $\tau
M_j\subset M_j$. The field $M':=\tau^j(M_j)$ contains $\tau^jE_j=E_0$, is
$\tau$-stable, and has degree $N$ over $E_0$. Moreover
$M'E_1=\tau^j(M_jE_{j+1})=\tau^j(M_{j+1})$ has degree $N$ over $E_1$. The
algebraic closure of $\Lambda$ in $M'$ is finite over $\Lambda$, because $M'$
is finitely generated, and it is $\tau$-stable. Hence it equals $\Lambda$.
\end{proof}

\emph{The function field $\mathfrak X$.} Let $K=\bar\Lambda$. The field
$\Lambda$ is algebraically closed in $M'$ and in $M'E_1=\tau^{-1}M'$. So
$\mathfrak X:=K\otimes_\Lambda M'$ is a function field of one variable over
$K$, of degree $N$ over $K(f)=K(Y)$. The map $\tau$ extends to a field
embedding $\tilde\tau\colon\mathfrak X\to\mathfrak X$ which is $\tau$ on $K$
and restricts to $r\mapsto r^\tau\circ\psi$ on $K(Y)$. For the degrees,
$[\mathfrak X:\tilde\tau\mathfrak X]\cdot N=[\mathfrak X:\tilde\tau
K(Y)]=N\cdot t$, so $[\mathfrak X:\tilde\tau\mathfrak X]=t$. Moreover
$\mathfrak X=\tilde\tau\mathfrak X\cdot K(Y)$, and $\tilde\tau\mathfrak X$
and $K(Y)$ are linearly disjoint over $\tilde\tau K(Y)=K(\psi(Y))$. Indeed,
after applying $\tilde\tau^{-1}$ and extending the constants, this is the
equality $[M'E_1:E_1]=N$.

For a place $x$ of $\mathfrak X$, let $\pi(x)\in\PP^1(K)$ be the place of
$K(Y)$ below it and $e_\pi(x)$ its ramification index. Let $x^\sharp$ be the
place of $\mathfrak X$ defined by the normalized valuation
$v_x\circ\tilde\tau$. Then $\pi(x^\sharp)=\nu(\pi(x))$.

\begin{lemma}[Abhyankar's lemma]\label{p7:lem:Ab}
Let $x$ be a place of $\mathfrak X$, $p=\pi(x)$ and $y=x^\sharp$. Then
$e_\pi(x)=e_\pi(y)/\gcd(e_\pi(y),e(p))$. For every place $y$ and every $p$
with $\nu(p)=\pi(y)$ there is a place $x$ with $x^\sharp=y$ and $\pi(x)=p$.
\end{lemma}

\begin{proof}
The field $K$ is algebraically closed of characteristic $0$. The completion
of $\mathfrak X$ at $x$ is the compositum of the completions $K((u))$,
$u^{e_\pi(y)}=w$, and $K((v))$, $v^{e(p)}=w$, of $\tilde\tau\mathfrak X$ and
$K(Y)$ over that of $K(\psi(Y))$. The first statement is Abhyankar's lemma
\cite[Theorem~3.9.1]{Stichtenoth09} for this compositum. The existence statement follows
from the linear disjointness of $\tilde\tau\mathfrak X$ and $K(Y)$ over
$K(\psi(Y))$.
\end{proof}

Let $B\subset\PP^1(K)$ be the branch set of $\pi$, that is, the set of $q$
above which some $e_\pi(x)>1$. It is finite and stable under
$\Gal(K/\Lambda)$, because $M'$ is defined over $\Lambda$. Moreover $|B|\ge2$
because $N\ge2$: by the Riemann--Hurwitz formula a cover of $\PP^1$ branched
over at most one point is trivial.

\begin{proposition}[general rational fiber]\label{p7:prop:2.3}
In the situation above, put $\CV:=\nu(\Crit\psi)$.
\begin{enumerate}
\item[(i)] If $q\in B$ and $q\notin\CV$, then $\nu^{-1}(q)\subset B$.
\item[(ii)] If $p\in B$ and $p\notin\Crit\psi$, then $\nu(p)\in B$.
\item[(iii)] If $t\ge2$, then $|B|\le2t$. If $t=1$, then $B$ is
$\nu$-invariant.
\end{enumerate}
Hence, if no finite Galois-stable set $B\subset\PP^1(K)$ with $2\le|B|\le
\max(2,2t)$ satisfies (i) and (ii), then $\Lambda\langle f\rangle$ is a base.
For $t=1$ the bound $|B|\le2$ comes from Lemma~\ref{p7:lem:2.4}(a), which uses
$f\notin\Lambda$.
\end{proposition}

\begin{proof}
(i) Take $y$ above $q$ with $e_\pi(y)>1$, and $p\in\nu^{-1}(q)$. Then
$e(p)=1$. By Lemma~\ref{p7:lem:Ab} there is $x$ above $p$ with $x^\sharp=y$
and $e_\pi(x)=e_\pi(y)>1$. (ii) Take $x$ above $p$ with $e_\pi(x)>1$, and
$y=x^\sharp$. Since $e(p)=1$, Lemma~\ref{p7:lem:Ab} gives
$e_\pi(y)=e_\pi(x)>1$, and $\pi(y)=\nu(p)$. (iii) For $q\notin\CV$ the set
$\nu^{-1}(q)$ has $t$ points. By (i), $|B|\ge t\cdot|B\setminus\CV|$. So
$(t-1)|B|\le t\cdot|B\cap\CV|\le t\cdot(2t-2)$. For $t=1$ one has
$\CV=\emptyset$, and (i), (ii) say that $\nu(B)=B$. For the last statement:
$\Lambda\langle f\rangle$ is inversive and contains $\mathcal Z$, and a
proper finite $\tau$-stable extension would give a set $B$ as above by
Lemma~\ref{p7:lem:2.2}.
\end{proof}

\begin{lemma}[Möbius fibers]\label{p7:lem:2.4}
Let $\Lambda$ be a base, $\psi\in\PGL_2(\Lambda)$, $f\notin\Lambda$ and $\tau
f=\psi(f)$.
\begin{enumerate}
\item[(a)] Every finite $\nu$-invariant set lies in $\PP^1(\Lambda)$, and the
union of all of them has at most two points.
\item[(b)] If $P=\{p_1,p_2\}$ is invariant and $m\in\PGL_2(\Lambda)$ maps
$p_1,p_2$ to $0,\infty$, then $y=m(f)$ satisfies $\tau y=A\,y^\varepsilon$
with $A\in\Lambda^\times$ and $\varepsilon=\pm1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $P$ be a finite invariant set. Then $\Lambda(P)$ is finite over
$\Lambda$, and $\tau(P)=\psi(P)\subset\PP^1(\Lambda(P))$. So $\tau\Lambda(P)
\subset\Lambda(P)$, and $P\subset\PP^1(\Lambda)$ because $\Lambda$ is a base.
Suppose that three points $p_1,p_2,p_3$ lie in finite invariant sets. Then a
power $\nu^k$ fixes them: $\Psi_k(p_i)=\tau^k(p_i)$ with
$\Psi_k=\psi^{\tau^{k-1}}\circ\dots\circ\psi$. Take $m\in\PGL_2(\Lambda)$ with
$m(p_i)=0,1,\infty$. The Möbius map $m^{\tau^k}\circ\Psi_k\circ m^{-1}$ fixes
$0,1,\infty$, so it is the identity, and $g=m(f)$ satisfies $\tau^kg=g$. By
Lemma~\ref{p7:lem:C}, $g\in\C$, so $f\in\Lambda$. This is excluded. (b) The
map $m^\tau\circ\psi\circ m^{-1}$ preserves $\{0,\infty\}$.
\end{proof}

\begin{thmwfoura}[the class $\mathcal C$]\label{p7:thm:2.5}
Let $\Lambda$ be a base, $f\notin\Lambda$ and $\tau f=\psi(f)$, with $\psi$
Möbius or unicritical.
\begin{enumerate}
\item[(a)] $\Lambda\langle f\rangle$ is a base unless $f$ is of type (M)
(Möbius, with a two-point invariant set) or of type (P) (unicritical with
$a=0$).
\item[(b)] In case (M) let $y=m(f)$ with $\tau y=A\,y^\varepsilon$. In case
(P) let $y=f$, so that $\tau y=b\,y^t$, and put $\varepsilon:=t$ and $A:=b$.
Then every finite $\tau$-stable extension of $\Lambda\langle f\rangle$ in
$\mathfrak P$ is contained in $\Lambda\langle f\rangle(w)$ for some
$w\in\mathfrak P$ with $w^N=c\,y$, $N\ge1$ and $c\in\Lambda^\times$. For such
$w$, $\tau w=e\,w^\varepsilon$ with $e\in\Lambda$ and
$e^N=\tau(c)\,A\,c^{-\varepsilon}$. So $\Lambda\langle f\rangle^{\mathrm{cl}}$
is the union of these fields.
\end{enumerate}
\end{thmwfoura}

\begin{proof}
Suppose that $\Lambda\langle f\rangle$ is not a base, and take $M'$,
$\mathfrak X$ and $B$ as above.

\emph{Möbius.} By Proposition~\ref{p7:prop:2.3}, $B$ is invariant and
$|B|\ge2$. By Lemma~\ref{p7:lem:2.4}, $|B|=2$ and $f$ is of type (M).

\emph{Unicritical.} Here $\CV=\{c_1,\infty\}$. Let
$B_f=B\setminus\{\infty\}$. It is nonempty because $|B|\ge2$. Let $q\in
B_f$ with $q\neq c_1$. By Proposition~\ref{p7:prop:2.3}(i),
$\nu^{-1}(q)\subset B_f$, and it consists of $t$ distinct finite points. So
$|B_f|\ge t\cdot(|B_f|-[c_1\in B_f])$. Hence $c_1\in B_f$ and $|B_f|\le
t/(t-1)$.

Let $|B_f|=1$, so that $B_f=\{c_1\}$. If $c_1\neq0$, then
$c_1\notin\Crit\psi$, and by Proposition~\ref{p7:prop:2.3}(ii),
$\nu(c_1)\in B_f$. So $\nu(c_1)=c_1=\nu(0)$, hence $\psi(c_1)=\psi(0)$ and
$c_1=0$. In both cases $c_1=0$, so $a=0$: type (P).

Let $|B_f|=2$. Then $t=2$ and $B_f=\{c_1,c'\}$, and
$\nu^{-1}(c')=B_f$. So $\psi(c')=\psi(c_1)$, hence $c'=-c_1\neq0$, and
$\nu(c_1)=c'=-c_1$. This reads $a+bc_1^2=-\tau(c_1)=-a$. So the fiber is a
Chebyshev fiber, and then $f\in\Lambda$ by Lemma~\ref{p7:lem:1.7}(a). This
is excluded, and (a) is proved.

(b) In both cases $B=\{0,\infty\}$ in the coordinate $y$. The cyclic cover is
the only cover of degree $N$ branched over two points. So
$\mathfrak X=K(y)(y^{1/N})$. Let $w_0\in\mathfrak X$ with $w_0^N=y$. The
group $\Gal(K/\Lambda)$ acts on $\mathfrak X=K\otimes M'$ through $K$, with
invariants $M'$. For $g$ in this group, $g(w_0)=\zeta_g\,w_0$ with
$\zeta_g^N=1$, and $g\mapsto\zeta_g$ is a homomorphism to
$\mu_N\subset\Lambda$. By Kummer theory \cite[Proposition~3.7.3]{Stichtenoth09} there is
$c_0\in K^\times$ with $g(c_0)=\zeta_g^{-1}c_0$ for all $g$. Then
$w=c_0w_0\in M'$, $w^N=c\,y$ with $c=c_0^N\in\Lambda^\times$, and
$M'=\Lambda(w)$, which has degree $N$ over $\Lambda(y)$. Further,
$(\tau w)^N=\tau(c)\,A\,y^\varepsilon=\tau(c)\,A\,c^{-\varepsilon}\cdot
w^{\varepsilon N}$. So $e=\tau w/w^\varepsilon\in M'$ is algebraic over
$\Lambda$, and $e\in\Lambda$. By Lemma~\ref{p7:lem:2.2}, every finite
$\tau$-stable extension $M$ of $\Lambda\langle f\rangle$ is
$(M')^{\mathrm{inv}}\subset\Lambda\langle f\rangle(w)$.
\end{proof}

\begin{remark}\label{p7:rem:2.5}
(1) \emph{Affine fibers are not exceptional} for $\tau$-closedness: a cover of
$\PP^1$ is not branched over one point only. (2) For a unicritical fiber the
condition ``the critical point has a finite $\nu$-orbit inside a branch set''
reduces to the two cases $a=0$ and Chebyshev. There is no further exceptional
unicritical fiber, in any degree. (3) For a general rational fiber of degree
$t\ge2$ the branch sets $B$ are classified by signature in
Proposition~\ref{p7:prop:2.8}, which refines
Proposition~\ref{p7:prop:2.3}. (4) Part (b) of Theorem~\ref{p7:thm:2.5} gives
the shape of the extensions in types (M) and (P) but not their existence.
Existence is settled by Theorem~\ref{p7:thm:2.10}: the extensions are radical
of order prime to $t$, and one exists if and only if
$b\,\tau(c)\,c^{\mp t}$ is an $\ell$-th power in $\Lambda$ for some $c$ and
some prime $\ell\nmid t$.
\end{remark}

We turn to pairs of fibers.

\begin{definition}[pairs]\label{p7:def:2.6}\label{p7:sec:2.6}
Let $\Lambda$ be a base, $f,g\notin\Lambda$, $\tau f=\psi(f)$ and $\tau
g=\chi(g)$ with $\psi,\chi\in\Lambda(Y)$.
\end{definition}

\begin{lemma}\label{p7:lem:2.6}
If $\Lambda\langle f\rangle$ is a base, then $f$ and $g$ are algebraically
dependent over $\Lambda$ if and only if $\tau^kg=\rho(f)$ for some $k\ge0$ and
some nonconstant $\rho\in\Lambda(Y)$. In that case
$\rho^\tau\circ\psi=\chi^{\tau^k}\circ\rho$ and $\deg\psi=\deg\chi$.
\end{lemma}

\begin{proof}
If $f$ and $g$ are dependent, then $g$ is algebraic over
$\Lambda\langle f\rangle$. Hence $g\in\Lambda\langle f\rangle$ by
Proposition~\ref{p7:prop:2.1}. So $g=\rho_0(f_k)$ for some $k$ and
$\tau^kg=\rho_0^{\tau^k}(f)$. Apply $\tau$: $\rho^\tau(\psi(f))=
\chi^{\tau^k}(\rho(f))$, and $f$ is transcendental. For the degrees,
$\deg\rho\cdot\deg\psi=\deg\chi\cdot\deg\rho$.
\end{proof}

\begin{thmwfoura}\label{p7:thm:2.7}
Let $\psi,\chi$ be in the class $\mathcal C$ and $f,g\notin\Lambda$.
\begin{enumerate}
\item[(a)] \emph{$f$ Möbius of type (G0) or affine, $g$ Möbius.} Then $f$ and
$g$ are dependent if and only if $g=\rho(f)$ with $\rho\in\PGL_2(\Lambda)$
and $\rho^\tau\circ\psi=\chi\circ\rho$.
\item[(b)] \emph{$f$, $g$ unicritical, with $a\neq0$ and $a'\neq0$.} Then $f$
and $g$ are dependent if and only if they have the same degree $t$ and
$\tau^kg=c\,f$ for some $k\in\Z$ and $c\in\Lambda^\times$.
\item[(c)] A Möbius fiber and a unicritical fiber are independent. So are a
generic unicritical fiber and a power fiber, and a Möbius fiber of type (G0)
or affine and a fiber of type (M).
\item[(d)] \emph{$f$, $g$ of type (M)}, with multiplicative coordinates
$y=m(f)$ and $y'=m'(g)$: they are dependent if and only if $y'^N=c\,y^n$ for
some $N\ge1$, $n\neq0$ and $c\in\Lambda^\times$. \emph{$f$, $g$ power fibers:}
they are independent if their degrees differ. If the degrees agree, they are
dependent if and only if $(\tau^kg)^N=c\,f^n$
for some $k\in\Z$, $N\ge1$, $n\neq0$ and $c\in\Lambda^\times$.
\item[(e)] Let $f_1,\dots,f_n\notin\Lambda$ be unicritical fibers over
$\Lambda$ with $a_i\neq0$. They are algebraically independent over $\Lambda$
if and only if no two of them are related as in (b).
\end{enumerate}
\end{thmwfoura}

\begin{proof}
(a) By Theorem~\ref{p7:thm:2.5}, $\Lambda(f)$ is a base. By
Lemma~\ref{p7:lem:2.6}, with $k=0$ since $\Lambda\langle f\rangle=\Lambda(f)$,
$g=\rho(f)$ and $\rho^\tau=\chi\circ\rho\circ\psi^{-1}$. The set $\Crit\rho$
satisfies $\tau(\Crit\rho)=\Crit(\rho^\tau)=\psi(\Crit\rho)$, so it is
$\nu$-invariant. If $\deg\rho\ge2$, it has at least two points, and $f$ is of
type (M) by Lemma~\ref{p7:lem:2.4}. So $\deg\rho=1$.

(c) Suppose that the two fibers are dependent. \emph{Möbius against
unicritical.} If one of the two is generic, apply Lemma~\ref{p7:lem:2.6} with
that one as $f$: the degrees $1$ and $t\ge2$ differ. Let $f$ be a power fiber
and $g$ of type (M). The field $\Lambda\langle f\rangle^{\mathrm{cl}}$ is a
base (Lemma~\ref{p7:lem:1.4}), so $g\in\Lambda\langle f\rangle^{\mathrm{cl}}$
by Proposition~\ref{p7:prop:2.1}. Hence $g\in\Lambda(\tau^{-k}w)$ for some $k$
and some $w$ as in Theorem~\ref{p7:thm:2.5}(b), since $\tau^{-k}f$ and $w$
are rational in $\tau^{-k}w$. So $\tau^kg=\rho(w)$ with $\tau w=e\,w^t$, and
$\rho^\tau\circ(eY^t)=\chi^{\tau^k}\circ\rho$. The two sides have degrees
$t\deg\rho$ and $\deg\rho$, a contradiction. \emph{A generic unicritical $f$
and a power fiber $g$.} If the degrees differ, Lemma~\ref{p7:lem:2.6}
applies. Let the degrees agree. Then $\tau^kg=\rho(f)$ and
$\rho^\tau\circ\psi=(b''Y^t)\circ\rho$. The set
$T:=\rho^{-1}(\{0,\infty\})$ satisfies $\nu^{-1}(T)=T$, and $|T|\ge2$. A
finite set with $\nu^{-1}(T)=T$ consists of points with a single preimage.
So $T\subset\{c_1,\infty\}$. Then $0\in\nu^{-1}(c_1)\subset T$ gives
$c_1=0$, a contradiction. \emph{A Möbius $f$ of type (G0) or affine, and $g$
of type (M).} By (a), $g=\rho(f)$ with $\rho$ Möbius, and $\rho^{-1}$ carries
the two-point invariant set of $g$ to one of $f$.

(d) \emph{Type (M).} Let $f$ and $g$ be dependent. Then $g\in
\Lambda(f)^{\mathrm{cl}}$, so $g=\rho(w)$ with $w^N=c\,y$ and $\tau
w=e\,w^\varepsilon$ (Theorem~\ref{p7:thm:2.5}(b)). As in (a), $\Crit\rho$ is
invariant for the fiber of $w$. Hence $\Crit\rho\subset\{0,\infty\}$
(Lemma~\ref{p7:lem:2.4} applied to $w$). So $\rho=m_2\circ(w^n)$ with $n\neq0$.
With $m_3\in\PGL_2(\Lambda)$ moving $\rho(0)$, $\rho(\infty)$ to $0,\infty$,
one gets $m_3(g)=c'w^n$ with $c'\in\Lambda^\times$. The two-point invariant
set of $g$ is $\{\rho(0),\rho(\infty)\}$ (Lemma~\ref{p7:lem:2.4}). So $m_3(g)$
is $y'$ up to a constant factor and inversion, and $y'^N=c''y^{\pm n}$.
\emph{Power fibers.} Let $t$ and $t'$ be the degrees of $f$ and $g$. Here
$\tau^kg=\rho(w)$ and $\rho^\tau\circ(eY^t)=(b''Y^{t'})\circ\rho$. The degrees
of the two sides are $t\deg\rho$ and $t'\deg\rho$, so $t=t'$. So power fibers
of different degrees are independent. The set $\rho^{-1}(\{0,\infty\})$ is totally invariant
under $Y\mapsto eY^t$, hence contained in $\{0,\infty\}$. So $\rho=c'Y^n$.
Conversely, the relations are algebraic relations.

(b) The ``if'' part is clear. Let $f$ and $g$ be dependent. By
Theorem~\ref{p7:thm:2.5}, $\Lambda\langle f\rangle$ and
$\Lambda\langle g\rangle$ are bases. By Lemma~\ref{p7:lem:2.6} the degrees
agree, and there are $k\in\Z$ and $\rho\in\Lambda(Y)$ with $\tau^kg=\rho(f)$.
Among all such pairs $(k,\rho)$ choose one with $n=\deg\rho$ minimal. Replace
$g$ by $\tau^kg$. This is again a unicritical fiber over $\Lambda$ with
nonzero constant term, with map $\chi=a'+b'Y^t$. Now $g=\rho(f)$ and
$\rho^\tau\circ\psi=\chi\circ\rho$.

\emph{Step 1: $\rho$ is a polynomial.} Let $S=\rho^{-1}(\infty)$. Then
$S=(\chi\circ\rho)^{-1}(\infty)=\psi^{-1}(\tau S)$. Since $|\tau S|=|S|$,
every point of $\tau S$ has one $\psi$-preimage. So $\tau S\subset\{a,\infty\}$
and $S\subset\{0,\infty\}$. If $0\in S$, then $a=\psi(0)\in\tau
S\subset\{0,\infty\}$, which is excluded. So $S=\{\infty\}$.

\emph{Step 2: ramification.} For $p\in K$,
$e_\rho(p)\,e_\chi(\rho(p))=e_\psi(p)\,e_{\rho^\tau}(\psi(p))$. Let $R$ be the
set of roots of $\rho$. For $p\in R$ with $p\neq0$ this gives
$e_{\rho^\tau}(\psi(p))=t\,e_\rho(p)$, and $\rho^\tau(\psi(p))=\chi(0)=a'$.

\emph{Step 3: $\rho(0)=0$.} Suppose that $0\notin R$. Then
\[
n=\sum_{p\in R}e_\rho(p)=\sum_{q\in\psi(R)}\ \sum_{p\in R,\ \psi(p)=q}
\frac{e_{\rho^\tau}(q)}{t}\le\sum_{q\in\psi(R)}e_{\rho^\tau}(q)\le n.
\]
The last inequality holds because $\psi(R)$ lies in the fiber of $\rho^\tau$
over $a'$. So $\rho^\tau-a'=\gamma\prod_q(Y-q)^{e(q)}$ with all $e(q)$
divisible by $t$. Hence $\rho^\tau=a'+b'(\rho_1^\tau)^t$ and
$\rho=\chi^{\tau^{-1}}\circ\rho_1$ with a polynomial $\rho_1=\gamma_1m_1$,
$m_1$ monic. Since $m_1^t\in\Lambda[Y]$ is monic, $m_1\in\Lambda[Y]$: its
Galois conjugates are monic $t$-th roots of the same polynomial. From
$\chi^{\tau^{-1}}(\tau^{-1}g)=g=\chi^{\tau^{-1}}(\rho_1(f))$ one gets
$\tau^{-1}g=\zeta\rho_1(f)$ with $\zeta^t=1$. Then $\gamma_1\in\Lambda\langle
f\rangle$ is algebraic over $\Lambda$, so $\gamma_1\in\Lambda$. Indeed
$\Lambda$ is algebraically closed in each rational function field
$\Lambda(\tau^{-k}f)$, hence in their union. So
$\tau^{-1}g=(\zeta\rho_1)(f)$ with $\deg\rho_1=n/t<n$, against minimality.

\emph{Step 4: the shape.} So $0\in R$. Put $\mu:=e_\rho(0)$. Step 2 at $p=0$
reads $\mu t=t\,e_{\rho^\tau}(a)$, so $\mu=e_{\rho^\tau}(a)$, and
$\rho^\tau(a)=a'$. As in Step 3,
\[
n-\mu=\sum_{p\in R\setminus0}e_\rho(p)\le\sum_{q\in\psi(R\setminus0)}
e_{\rho^\tau}(q)\le n-\mu,
\]
with equality. Let $h=\prod_q(Y-q)^{e(q)/t}$ over $q\neq a$, let $m=\deg h$,
and let $s$ be the number of distinct roots of $h$. Then
\[
\rho=\gamma\,Y^\mu\,h(\psi(Y)),\qquad
\rho^\tau=a'+\gamma'\,(Y-a)^\mu\,h(Y)^t,\qquad n=\mu+tm.
\]
If $t\mid\mu$, then $\rho$ is a polynomial in $Y^t$, so $\rho=\rho_3\circ\psi$
and $\tau^{-1}g=\rho_3^{\tau^{-1}}(f)$, of smaller degree. This is excluded.
So $t\nmid\mu$.

\emph{Step 5: counting.} The polynomial $P:=\rho^\tau=\tau(\gamma)\,Y^\mu\,
h^\tau(\tau a+\tau b\,Y^t)$ satisfies $P(\zeta Y)=\zeta^\mu P(Y)$ for
$\zeta^t=1$. In the fiber $P=a'$ the ramification is $(\mu-1)+(tm-s)$. The
fibers over the values $\zeta^{i\mu}a'$ are images of this one under
$Y\mapsto\zeta^iY$. There are $t_1=t/\gcd(t,\mu)\ge2$ of them, because
$a'\neq0$. The total finite ramification of $P$ is $n-1$. So
$t_1(tm-s+\mu-1)\le tm+\mu-1$, hence
\[
(t_1-1)(tm+\mu-1)\le t_1s\le t_1m.
\]
If $m=0$, then $\mu=1$, $n=1$ and $\rho=\gamma Y$. So $g=\gamma f$, which is
the claim. If $m\ge1$, then $tm+\mu-1\le2m$. This forces $t=2$, $\mu=1$,
$t_1=2$ and $s=m$. Then all finite critical values of $P=\rho^\tau$ are $a'$
and $-a'$, and both are attained. So the critical values of $\rho$ are $\pm
e$ with $e=\tau^{-1}a'$. Compare the finite critical values of the two sides
of $\rho^\tau\circ\psi=\chi\circ\rho$. On the left they are
$\{a',-a'\}\cup\{\rho^\tau(a)\}=\{a',-a'\}$. On the right they are
$\{a'\}\cup\{\chi(\pm e)\}=\{a',a'+b'e^2\}$. So $a'+b'e^2=-a'$. Then $\chi$
is a Chebyshev fiber, and $g\in\Lambda$ by Lemma~\ref{p7:lem:1.7}(a). This
is a contradiction.

(e) Induction on $n$. Let $f_1,\dots,f_{n-1}$ be independent and $f_n$
algebraic over $\Lambda(f_1,\dots,f_{n-1})$. The field
$M:=\Lambda\langle f_1\rangle\cdots\langle f_{n-2}\rangle$ is a base, by
Theorem~\ref{p7:thm:2.5} applied repeatedly: each $f_i$ is transcendental
over the previous field and has $a_i\neq0$. Moreover $f_{n-1}\notin M$, and
$f_{n-1}$, $f_n$ are dependent over $M$. If $f_n\in M$, then
$f_1,\dots,f_{n-2},f_n$ are dependent, and the induction hypothesis applies.
Otherwise (b) over $M$ gives $\tau^kf_n=c\,f_{n-1}$ with $c\in M^\times$ and
$\tau(c)\,a_{n-1}=\tau^k(a_n)$. So $\tau c\in\Lambda$, hence $c\in\Lambda$,
and $f_{n-1}$, $f_n$ are related over $\Lambda$.
\end{proof}

\subsection{General rational fibers: signatures, radical extensions,
pairs}\label{p7:sec:7.2a}

For a fiber of degree $t\ge2$ outside the class $\mathcal C$, the branch set
of Proposition~\ref{p7:prop:2.3} carries more structure than its size. The
covers that occur are Galois, of genus $0$ or $1$, and their ramification
function satisfies the compatibility condition $(\star)$ below with the
fiber. This subsection classifies these functions by signature, decides the
power and multiplicative fibers completely, and treats pairs of fibers of
degree at least $2$.

Throughout this subsection $\Lambda$ is a base, $K=\bar\Lambda$,
$f\in\mathfrak P\setminus\Lambda$, $\tau f=\psi(f)$ with
$\psi\in\Lambda(Y)$, and $t=\deg\psi$. The objects $f_k$, $E_k$,
$\Lambda\langle f\rangle$, $\nu$, $e(p)$, $\mathfrak X$, $\tilde\tau$ and
Lemma~\ref{p7:lem:Ab} are as in Section~\ref{p7:sec:7.2}. Three groups of
standard facts are used. The first consists of the Riemann--Hurwitz formula
\cite[Theorem~3.4.13]{Stichtenoth09} and its consequence that $\PP^1$ has
no unramified covers, Abhyankar's lemma \cite[Theorem~3.9.1]{Stichtenoth09}
and Kummer theory \cite[Proposition~3.7.3]{Stichtenoth09}. The second is
Klein's classification of the finite subgroups of $\PGL_2$, with the
signatures of their quotients \cite{Beardon83}. The third consists
of the automorphisms of elliptic curves \cite[Section~III.10]{SilvermanAEC},
their isogenies \cite[Chapter~III]{SilvermanAEC}, and the formal logarithm
of an elliptic curve in characteristic $0$
\cite[Section~IV.5]{SilvermanAEC}.

\begin{definition}\label{p7:def:admissible}
Let $t\ge2$. A function $n\colon\PP^1(K)\to\Z_{\ge1}$ with finite support
$B=\{q:n(q)>1\}$ satisfies $(\star)$ if
\begin{equation}\label{p7:eq:star}
n(\nu(p))=n(p)\cdot\gcd\bigl(n(\nu(p)),e(p)\bigr)\qquad\text{for every }
p\in\PP^1(K).\tag{$\star$}
\end{equation}
Its \emph{signature} is the multiset of the values $n(q)>1$. An
\emph{admissible function} for $\psi$ is such an $n$ satisfying
\eqref{p7:eq:star} whose signature is one of the nine
\[
(N,N)\ (N\ge2),\quad (2,2,N)\ (N\ge2),\quad (2,3,3),\quad (2,3,4),\quad
(2,3,5)\qquad\text{(genus $0$)},
\]
\[
(2,2,2,2),\quad (3,3,3),\quad (2,4,4),\quad (2,3,6)\qquad\text{(genus $1$)}.
\]
It is \emph{$\Lambda$-rational} if it is invariant under $\Gal(K/\Lambda)$.
The fiber $\psi$ is \emph{geometrically special} over $\Lambda$ if it has a
$\Lambda$-rational admissible function. The signature $(N,N)$ is called
\emph{cyclic}, $(2,2,N)$ \emph{dihedral}, $(2,3,3)$, $(2,3,4)$ and $(2,3,5)$
\emph{polyhedral}, and the four of genus $1$ \emph{Lattès}. The \emph{lift}
$\tilde\Psi$ of an admissible function of genus $0$ is defined in
Proposition~\ref{p7:prop:2.8}(e).
\end{definition}

\begin{proposition}[signature classification]\label{p7:prop:2.8}
Let $\Lambda$ be a base, $f\in\mathfrak P\setminus\Lambda$, $\tau
f=\psi(f)$, and $t=\deg\psi\ge2$.
\begin{enumerate}
\item[(a)] \emph{Necessity.} If $\Lambda\langle f\rangle$ is not a base,
there is a field $M'$ with $E_0=\Lambda(f)\subset M'\subset\mathfrak P$ such
that $M'/E_0$ is finite Galois of degree $\ge2$, $\tau M'\subset M'$,
$[M'E_1:E_1]=[M':E_0]$, $\Lambda$ is algebraically closed in $M'$, and
$M'\not\subset\Lambda\langle f\rangle$. Every finite $\tau$-stable extension
of $\Lambda\langle f\rangle$ in $\mathfrak P$ is contained in
$M'\cdot\Lambda\langle f\rangle$ for such an $M'$. For every such $M'$, with
$G=\Gal(M'/E_0)$ and $\mathfrak X=K\otimes_\Lambda M'$, the following hold.
The genus of $\mathfrak X$ is $0$ or $1$. All places of $\mathfrak X$ above
$q\in\PP^1(K)$ have the same ramification index $n(q)$, and $n$ is a
$\Lambda$-rational admissible function. If the genus is $0$, then $G$ is
cyclic of order $N$, dihedral of order $2N$, $A_4$, $S_4$ or $A_5$ for the
signatures $(N,N)$, $(2,2,N)$, $(2,3,3)$, $(2,3,4)$, $(2,3,5)$. If the genus
is $1$, then $n(\nu(p))=n(p)\,e(p)$ for all $p$.
\item[(b)] \emph{Support.} Let $n$ have finite support $B$ and satisfy
\eqref{p7:eq:star}. Then $n(p)\mid n(\nu(p))\mid n(p)\,e(p)$,
$\nu(B)\subset B$, $\nu^{-1}(q)\subset B$ for every $q\in B$ that is not a
critical value, and $|B|\le2t$. Every $q\in B$ is of the form $\nu^k(v)$ with
$k\ge0$ and $v\in\CV=\nu(\Crit\psi)$ a critical value whose forward
$\nu$-orbit is finite. So ``$\psi$ is geometrically special'' is a finite
condition on the critical values with finite orbit. The values of $n$ are at
most $6$, or $N\le2t$ for the signatures $(N,N)$ and $(2,2,N)$ unless (e)
applies.
\item[(c)] \emph{Converse over $K$.} Let $n$ be an admissible function. Then
$K(f)$ has a finite Galois extension $M_K\subset\mathfrak P$, $M_K\neq
K(f)$, with $\tau M_K\subset M_K$ and ramification $n$ over $K(f)=K(Y)$. For a
signature of genus $0$, $M_K$ is the only Galois extension of $K(f)$ in
$\mathfrak P$ with ramification $n$. For genus $1$ one may take the cyclic
one, of degree $m=\max n$, and it is the only cyclic extension of degree $m$
with ramification $n$.
\item[(d)] \emph{The criterion.} $\Lambda\langle f\rangle$ is a base unless
\begin{enumerate}
\item[(i)] $\psi$ has a $\Lambda$-rational admissible function $n$,
\emph{and}
\item[(ii)] there is a field $M'$ with $\Lambda(f)\subset
M'\subset\mathfrak P$, Galois over $\Lambda(f)$, with ramification $n$ over
$K$, in which $\Lambda$ is algebraically closed, with $\tau M'\subset M'$ and
$M'\not\subset\Lambda\langle f\rangle$.
\end{enumerate}
If (i) and (ii) hold, then $\Lambda\langle f\rangle$ is not a base, and
$\Lambda\langle f\rangle^{\mathrm{cl}}$ is the union of the fields
$M'\cdot\Lambda\langle f\rangle$. For a signature of genus $0$,
$K\cdot M'=M_K$, and (ii) says that $M_K$ has a $\tau$-stable
$\Lambda$-form not contained in $\Lambda\langle f\rangle$.
\item[(e)] \emph{Large $N$.} Let $n$ be admissible of genus $0$, let
$M_K=K(w)$ be as in (c), let $\pi\in K(w)$ with $Y=\pi(w)$ be the quotient map
by $G$, and put $\tilde\Psi:=\tau w\in K(w)$. Since $\tau M_K\subset M_K$,
one has $\tau(R(w))=R^\tau(\tilde\Psi(w))$ for $R\in K(w)$,
$\pi^\tau\circ\tilde\Psi=\psi\circ\pi$, and $\deg\tilde\Psi=[M_K:\tau
M_K]=t$. If the signature is $(N,N)$ with $N>t$, then $\psi=c\,Y^{\pm t}$ in a
coordinate over $K$ in which $B=\{0,\infty\}$. If the signature is $(2,2,N)$
with $N>2t$, then $\tilde\Psi=b\,w^{\pm t}$ in a coordinate $w$ in which $G$
is generated by $w\mapsto\zeta w$ and $w\mapsto c/w$ (a \emph{monomial
dihedral} structure). Unless $\psi=c\,Y^{\pm t}$ in a coordinate over $K$ or
$\psi$ has an admissible function of genus $1$, the field
$\Lambda\langle f\rangle^{\mathrm{cl}}$ is a finite extension of
$\Lambda\langle f\rangle$ of degree at most $\max(4t,60)$.
\item[(f)] \emph{Cyclic type.} Let $n$ be a $\Lambda$-rational admissible
function of signature $(N,N)$ with $B=\{q,q'\}$. Then
$B\subset\PP^1(\Lambda)$. Let $m\in\PGL_2(\Lambda)$ with $m(q)=0$,
$m(q')=\infty$, and $y=m(f)$. Then $\tau y=\tilde\psi(y)$ with
$\tilde\psi=m^\tau\circ\psi\circ m^{-1}=c\,Y^a\,h(Y)^N$, where
$c\in\Lambda^\times$, $h\in\Lambda(Y)$, $a\in\Z$ and $\gcd(a,N)=1$. The
fields $M'$ of (d)(ii) for this $n$ are the fields $\Lambda(w)$ with
$w\in\mathfrak P$, $w^N=c_0\,y$ and $c_0\in\Lambda^\times$ such that
\begin{equation}\label{p7:eq:2.8f}
c\,\tau(c_0)\,c_0^{-a}=e^N\quad\text{for some }e\in\Lambda,
\end{equation}
and $w\notin\Lambda\langle f\rangle$. Then $\tau w=\zeta\,e\,w^a\,
h(w^N/c_0)$ with $\zeta^N=1$. If $\gcd(N,t)=1$, the condition
$w\notin\Lambda\langle f\rangle$ holds automatically.
\item[(g)] \emph{Monomial dihedral structures have only $\Lambda$-rational
solutions.} Suppose that there are a coordinate $w$ on $\PP^1$ over $K$, the
group $G$ generated by $w\mapsto\zeta w$ ($\zeta$ a primitive $N$-th root of
unity, $N\ge1$) and $w\mapsto c/w$ ($c\in K^\times$), the quotient map
$\pi\in K(w)$ by $G$, and $\tilde\Psi=b\,w^{\varepsilon t}$ ($b\in K^\times$,
$\varepsilon=\pm1$) with $\pi^\tau\circ\tilde\Psi=\psi\circ\pi$. Then every
solution $g\in\mathfrak P$ of $\tau g=\psi(g)$ lies in $\Lambda$. In
particular, by (c) and (e), the fiber of $f\notin\Lambda$ has no admissible
function of signature $(2,2,N)$ with $N>2t$.
\item[(h)] \emph{Isotrivial Lattès structures have only $\Lambda$-rational
solutions.} Suppose that there are an elliptic curve $E$ \emph{defined over
$\C$}, a finite group $G$ of automorphisms of the curve $E$ over $K$
containing an element $\neq1$ with a fixed point, the quotient
$\pi\colon E\to\PP^1$ by $G$, and a morphism $\tilde\Psi\colon E\to E$ over
$K$ with $\pi^\tau\circ\tilde\Psi=\psi\circ\pi$. Then every solution
$g\in\mathfrak P$ of $\tau g=\psi(g)$ lies in $\Lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{Galois reduction.} Let $M\neq\Lambda\langle f\rangle$ be a finite
extension of $\Lambda\langle f\rangle$ in $\mathfrak P$ with $\tau M\subset
M$, and let $\hat M\subset\mathfrak P$ be its Galois closure over
$\Lambda\langle f\rangle$. The map $\tau$ is an automorphism of $\mathfrak P$
with $\tau\Lambda\langle f\rangle=\Lambda\langle f\rangle$ and $\tau M=M$
(Lemma~\ref{p7:lem:1.2}). If $g$ is an embedding of $M$ into $\mathfrak P$
over $\Lambda\langle f\rangle$, so is $\tau\circ g\circ\tau^{-1}$. So $\tau$
permutes the conjugates of $M$, $\tau\hat M=\hat M$, and $\hat M$ is a finite
$\tau$-stable extension. Replace $M$ by $\hat M$. Then
$M=\Lambda\langle f\rangle(\theta)$ is Galois of degree $N$. In the proof of
Lemma~\ref{p7:lem:2.2}, with $M_k=E_k(\theta)$ for $k\ge k_0$ and $j\ge k_0$
such that $\tau^{-1}\theta\in M_j$, one has $\tau^{-1}M_{j'}=M_{j'+1}$ and
$\tau M_{j'}\subset M_{j'}$ for every $j'\ge j$. Indeed, the choice of $j$ is
used only through $\tau^{-1}\theta\in M_{j'}$. Take $j'\ge j$ so large that
all conjugates of $\theta$ over $\Lambda\langle f\rangle$ lie in $M_{j'}$.
The minimal polynomial of $\theta$ over $E_{j'}$ is that over
$\Lambda\langle f\rangle$, since both have degree $N$. So $M_{j'}/E_{j'}$ is
Galois, and $M':=\tau^{j'}M_{j'}$ is Galois over $\tau^{j'}E_{j'}=E_0$. It
has the properties of Lemma~\ref{p7:lem:2.2}: $\tau M'\subset M'$,
$[M':E_0]=[M'E_1:E_1]=N$, and $\Lambda$ is algebraically closed in $M'$.
Moreover $\tau^{-k}M'=\tau^{j'}(M_{j'+k})=M'\cdot E_k$. So
$M'\cdot\Lambda\langle f\rangle=\bigcup_k\tau^{-k}M'=M$ contains the
given extension $M$, and $M'\not\subset\Lambda\langle f\rangle$.

\emph{The cover.} Since $\Lambda$ is algebraically closed in $M'$, the ring
$\mathfrak X=K\otimes_\Lambda M'$ is a field, Galois over $K(Y)$ with group
$G$. So the places above one point have the same index $n(q)$. The group
$\Gal(K/\Lambda)$ acts on $\mathfrak X$ through $K$, compatibly with its
action on $\PP^1(K)$. So $n$ is $\Lambda$-rational. Its support $B$ has
$|B|\ge2$ (Section~\ref{p7:sec:7.2}).

\emph{Genus.} The map $\tilde\tau\colon\mathfrak X\to\mathfrak X$ is an
embedding with $[\mathfrak X:\tilde\tau\mathfrak X]=t$
(Section~\ref{p7:sec:7.2}). It is an isomorphism of $\mathfrak X$ onto
$\tilde\tau\mathfrak X$ carrying the constant field $K$ onto $K$. So
$\tilde\tau\mathfrak X$ has the genus $g$ of $\mathfrak X$. The
Riemann--Hurwitz formula for $\mathfrak X/\tilde\tau\mathfrak X$ gives
$2g-2=t\,(2g-2)+R$ with $R\ge0$. So $(t-1)(2g-2)\le0$ and $g\le1$. If $g=1$,
then $R=0$, and $\mathfrak X/\tilde\tau\mathfrak X$ is unramified.

\emph{The condition $(\star)$.} For a place $x$ of $\mathfrak X$ above $p$,
the place $y=x^\sharp$ lies above $\nu(p)$, and Lemma~\ref{p7:lem:Ab} reads
$n(p)=n(\nu(p))/\gcd(n(\nu(p)),e(p))$.

\emph{Signature.} The Riemann--Hurwitz formula for the Galois extension
$\mathfrak X/K(Y)$ gives
\[
2g-2=|G|\cdot\Bigl(\sum_q\bigl(1-1/n(q)\bigr)-2\Bigr).
\]
Let $g=0$. Then $\sum(1-1/n)=2-2/|G|<2$, so $|B|\le3$. For $|B|=2$ one has
$|G|/n_1+|G|/n_2=2$ with integers $|G|/n_i\ge1$. So $n_1=n_2=|G|$, and $G$
equals an inertia group, which is cyclic. For $|B|=3$ one has
$1/n_1+1/n_2+1/n_3>1$. This gives the triples $(2,2,N)$, $(2,3,3)$,
$(2,3,4)$, $(2,3,5)$, with $|G|=2N$, $12$, $24$, $60$. Then $G$ is a finite
subgroup of $\Aut(\PP^1)$ with these orbit data, hence dihedral, $A_4$,
$S_4$ or $A_5$. Let $g=1$. Then $\sum(1-1/n)=2$ with terms in $[1/2,1)$.
This gives the four signatures $(2,2,2,2)$, $(3,3,3)$, $(2,4,4)$, $(2,3,6)$.
Signatures with $\sum(1-1/n)>2$ would give $g\ge2$. Finally, let $x$ be a
place above $p$ and $y=x^\sharp$ above $\nu(p)$. The ramification index of
$x$ over the place of $K(\psi(Y))=\tilde\tau K(Y)$ below it is
$n(p)\,e(p)=e(x|y)\,n(\nu(p))$, where $e(x|y)$ is the index of $x$ in
$\mathfrak X/\tilde\tau\mathfrak X$. For $g=1$, $e(x|y)=1$.

(b) The divisibilities $n(p)\mid n(\nu(p))\mid n(p)\,e(p)$ are read off
\eqref{p7:eq:star}, and they give $\nu(B)\subset B$. Let $q\in B$ with
$q\notin\CV$. Each $p\in\nu^{-1}(q)$ has $e(p)=1$, so $n(p)=n(q)>1$. Hence
$\nu^{-1}(q)\subset B$, and it consists of $t$ distinct points. So $|B|\ge
t\cdot|B\setminus\CV|$, and $(t-1)|B|\le t\cdot|B\cap\CV|\le t(2t-2)$,
because $\psi$ has at most $2t-2$ critical points. Let
$\mathrm{PC}=\bigcup_{k\ge0}\nu^k(\CV)$. Then $\nu(\mathrm{PC})\subset
\mathrm{PC}$. If $q\in B\setminus\mathrm{PC}$, the $t$ points of
$\nu^{-1}(q)$ lie in $B$ and not in $\mathrm{PC}$. By induction
$\nu^{-k}(q)$ consists of $t^k$ distinct points of $B$ for all $k$, which is
impossible. So $B\subset\mathrm{PC}$, and the forward orbit of each point of
$B$ stays in the finite set $B$.

(c) \emph{Step 1: existence and uniqueness of the cover.} Fix an algebraic
closure of $K(Y)$. Let the genus be $0$. The quotient of $\PP^1$ by a cyclic,
dihedral or polyhedral group has the given signature. Its two or three branch
points can be placed at the points of $B$, with the prescribed indices, by a
Möbius map. So there is a Galois extension $\mathfrak X\supset K(Y)$ of genus
$0$ with ramification $n$. Let $C\supset K(Y)$ be finite Galois with
ramification exactly $n$. By Abhyankar's lemma $C\mathfrak X/\mathfrak X$ is
unramified, so $C\subset\mathfrak X$, since $\PP^1$ has no unramified covers.
The Riemann--Hurwitz formula for $C$ gives $2g_C-2=-2\,[C:K(Y)]/[\mathfrak
X:K(Y)]\ge-2$. So $[C:K(Y)]=[\mathfrak X:K(Y)]$ and $C=\mathfrak X$. Let the
genus be $1$. A cyclic extension of degree $m=\max n$ is $K(Y)(\theta)$ with
$\theta^m=R$. It has ramification $n$ if and only if $\ord_qR\bmod m$ has
additive order $n(q)$ in $\Z/m$ at every $q$ (and $\sum_q\ord_qR=0$). The
possible exponent vectors are $(1,1,1,1)$ modulo $2$, $(1,1,1)$ and
$(2,2,2)$ modulo $3$, $(2,1,1)$ and $(2,3,3)$ modulo $4$, and $(3,2,1)$ and
$(3,4,5)$ modulo $6$. In each case
the two vectors differ by a unit of $\Z/m$ and give the same field. The
function $R$ is determined by the vector up to $m$-th powers. So the cyclic
extension exists and is unique, and it has genus $1$. In both cases call the
extension $\mathfrak X$ and its group $G$.

\emph{Step 2: the lift.} Let $\iota\colon K(Y)\to K(\psi(Y))$,
$r\mapsto r^\tau\circ\psi$. It is an isomorphism, $\tau$ on $K$, carrying the
place $Y=q$ to the place $\psi(Y)=\tau(q)$. Extend $\iota$ to an isomorphism
of $\mathfrak X$ onto an extension $\mathfrak X_1$ of $K(\psi(Y))$. Then
$\mathfrak X_1$ is Galois over $K(\psi(Y))$ with ramification index $n(q)$
above $\psi(Y)=\tau(q)$. Let $C=\mathfrak X_1\cdot K(Y)$. Then $C/K(Y)$ is
Galois, with group a subgroup of $G$. Above a point $p$, $C$ is the
compositum of $\mathfrak X_1$, of index $n(\tau^{-1}\psi(p))=n(\nu(p))$ over
the place $\psi(Y)=\psi(p)$, and of $K(Y)$, of index $e(p)$. By Abhyankar's
lemma its index over $K(Y)$ is $n(\nu(p))/\gcd(n(\nu(p)),e(p))=n(p)$, by
\eqref{p7:eq:star}. So $C$ has ramification exactly $n$. For genus $0$,
$C=\mathfrak X$ by Step 1. For genus $1$, $\Gal(C/K(Y))$ is a subgroup of
$\Z/m$ containing an inertia group of order $m$. So it is $\Z/m$, and
$C=\mathfrak X$ by Step 1. Hence $\mathfrak X_1\subset\mathfrak X$: $\iota$
extends to an embedding $\tilde\tau\colon\mathfrak X\to\mathfrak X$ with
$[\mathfrak X:\tilde\tau\mathfrak X]=t$.

\emph{Step 3: inside $\mathfrak P$.} The function $f$ is transcendental over
$K$. Let $M_K$ be the image of an embedding of $\mathfrak X$ in $\mathfrak P$
over $K(Y)=K(f)$. It is Galois over $K(f)$, different from $K(f)$, with
ramification $n$. On $K(f)$, $\tau$ is $\iota$. So $\tau M_K$ is an
extension of $K(\psi(f))$ obtained from $M_K$ by transport along $\iota$, and
$\tau M_K\cdot K(f)$ is Galois over $K(f)$ with ramification $n$ (Step 2),
cyclic of degree $m$ in genus $1$. By the uniqueness in Step 1, $\tau
M_K\cdot K(f)=M_K$.

(d) If $\Lambda\langle f\rangle$ is not a base, (a) gives (i) and (ii).
Conversely, let $M'$ be as in (ii). Then $M'\cdot\Lambda\langle f\rangle$ is
finite over $\Lambda\langle f\rangle$, $\tau$-stable and different from
$\Lambda\langle f\rangle$. Since $\Lambda\langle f\rangle$ is inversive and
contains $\mathcal Z$, it is not a base. Each $M'\cdot\Lambda\langle
f\rangle$ lies in $\Lambda\langle f\rangle^{\mathrm{cl}}$, and by (a) every
finite $\tau$-stable extension lies in one of them. For genus $0$,
$K\cdot M'=M_K$ by the uniqueness in (c).

(e) Let $g\in G$, a Möbius map in $w$ with $\pi\circ g=\pi$. Then
$\pi^\tau\circ\tilde\Psi\circ g=\psi\circ\pi\circ g=\pi^\tau\circ\tilde\Psi$.
The solutions $T\in K(w)$ of $\pi^\tau(T)=\pi^\tau(\tilde\Psi)$ are the maps
$\gamma\circ\tilde\Psi$ with $\gamma\in G^\tau$, the group of $\pi^\tau$. So
$\tilde\Psi\circ g=\theta(g)\circ\tilde\Psi$ with a homomorphism $\theta\colon
G\to G^\tau$. Let $g\colon w\mapsto\zeta w$, with $\zeta$ a primitive $N$-th
root of unity, in a coordinate in which $G$ consists of the rotations
$w\mapsto\zeta^iw$ (cyclic case) or is generated by them and $w\mapsto c/w$
(dihedral case). In the cyclic case $\pi=w^N$ after a Möbius change of $Y$
over $K$ with $B=\{0,\infty\}$. The group $G^\tau$ has the same form with
$\tau(c)$. If $\theta(g)$ is a rotation $w\mapsto\zeta'w$, possibly the
identity, then $\tilde\Psi(\zeta w)=\zeta'\tilde\Psi(w)$, so
$\tilde\Psi=w^kH(w^N)$ with a rational $H$. Then either $\tilde\Psi$ is a
monomial $b\,w^{\pm t}$, or $\tilde\Psi$ has a zero or a pole $w_0\notin
\{0,\infty\}$. In the second case it also has the $N$ zeros or poles
$\zeta^iw_0$, so $t\ge N$.

\emph{Cyclic case, $N>t$.} Then $\theta(g)$ is a rotation and
$\tilde\Psi=b\,w^{\pm t}$. The identity
$\pi^\tau\circ\tilde\Psi=\psi\circ\pi$ reads $\psi(w^N)=b^N\,w^{\pm tN}$. So
$\psi=b^N\,Y^{\pm t}$.

\emph{Dihedral case, $N>2t\ge4$.} Suppose that $\theta(g)$ is a reflection.
Then $\theta(g^2)=1$, so $\tilde\Psi(\zeta^2w)=\tilde\Psi(w)$, and
$\tilde\Psi$ is a rational function of $w^{N'}$, where $N'\ge N/2$ is the
order of $\zeta^2$. So $t\ge N/2$, which is excluded. Hence $\theta(g)$ is a
rotation and, as $N>t$, $\tilde\Psi=b\,w^{\pm t}$.

\emph{The last statement.} By (a), every finite $\tau$-stable extension of
$\Lambda\langle f\rangle$ lies in some $M'\cdot\Lambda\langle f\rangle$, of
degree at most $|G|$ over $\Lambda\langle f\rangle$. Under the hypothesis the
admissible function of $M'$ has genus $0$. If it is cyclic, then $N\le t$,
since otherwise $\psi$ is a power map, and $|G|\le t$. If it is dihedral,
then $N\le2t$, since otherwise its lift is monomial and $f\in\Lambda$ by (g),
and $|G|\le4t$. Otherwise $|G|\le60$. The finite $\tau$-stable extensions
form a directed family of fields of degree at most $\max(4t,60)$ over
$\Lambda\langle f\rangle$. So their union has degree at most $\max(4t,60)$.

(f) By (b), $\nu(B)\subset B$. The set $B$ is Galois-stable. For
$g\in\Gal(K/\Lambda)$ one has $\nu(g\cdot p)=(\tau^{-1}g\tau)\cdot\nu(p)$,
because $\psi$ has coefficients in $\Lambda$. So $\nu(B)$ is Galois-stable.
If $\nu(B)=B$, then $\tau(B)=\psi(B)\subset\PP^1(\Lambda(B))$. So
$\Lambda(B)$ is a finite $\tau$-stable extension of $\Lambda$, and
$B\subset\PP^1(\Lambda)$. If $\nu(B)$ is one point, this point is
$\Lambda$-rational and belongs to $B$, so both points of $B$ are
$\Lambda$-rational. In the coordinate $y$ the function $n\circ m^{-1}$ is
admissible for $\tilde\psi$, with support $\{0,\infty\}$, and
$\tilde\psi(\{0,\infty\})\subset\{0,\infty\}$. By \eqref{p7:eq:star}, a
point $p\in\{0,\infty\}$ has $\gcd(N,e(p))=1$, and a point
$p\notin\{0,\infty\}$ with $\tilde\psi(p)\in\{0,\infty\}$ has $N\mid e(p)$.
So $a:=\ord_0\tilde\psi=\pm e(0)$ is prime to $N$, and
$\ord_p\tilde\psi\equiv0\bmod N$ for every $p\in K^\times$. Put
$h=\prod_{p\in K^\times}(Y-p)^{\ord_p\tilde\psi/N}$. The exponents are
Galois-invariant, so $h\in\Lambda(Y)$, and $\tilde\psi=c\,Y^a\,h^N$ with
$c\in\Lambda^\times$.

Let $M'$ be as in (d)(ii) for $n$. Then $K\cdot M'$ is Galois over $K(y)$
with ramification $N$ at $0$ and $\infty$. By (c) it is $\mathfrak
X=K(y)(w_0)$ with $w_0^N=y$. The group $\Gal(K/\Lambda)$ acts on $\mathfrak
X=K\otimes_\Lambda M'$ through $K$, with invariants $M'$. For $g$ in this
group, $g(w_0)=\zeta_g\,w_0$ with $\zeta_g^N=1$, and $g\mapsto\zeta_g$ is a
homomorphism to $\mu_N\subset\Lambda$. By Kummer theory there is $c_1\in
K^\times$ with $g(c_1)=\zeta_g^{-1}c_1$. Then $w=c_1w_0\in M'$, $w^N=c_0\,y$
with $c_0=c_1^N\in\Lambda^\times$, and $M'=\Lambda(w)$, of degree $N$ over
$\Lambda(y)$. Now
\[
(\tau w)^N=\tau(c_0)\,c\,y^a\,h(y)^N=\tau(c_0)\,c\,c_0^{-a}\,
\bigl(w^a\,h(y)\bigr)^N.
\]
So $e:=\tau w/(w^a\,h(y))\in M'$ has $e^N\in\Lambda$. It is algebraic over
$\Lambda$, so $e\in\Lambda$, and \eqref{p7:eq:2.8f} holds. Conversely, let
$c_0$ and $e$ satisfy \eqref{p7:eq:2.8f}, and choose $w\in\mathfrak P$ with
$w^N=c_0\,y$. Then $(\tau w)^N=(e\,w^a\,h(y))^N$, so $\tau w=\zeta\,e\,w^a\,
h(w^N/c_0)\in\Lambda(w)$. The field $\Lambda(w)$ is $\tau$-stable, Galois
over $\Lambda(y)$ with ramification $n$ over $K$, and $\Lambda$ is
algebraically closed in it. It is a field as in (d)(ii) if and only if
$w\notin\Lambda\langle f\rangle$. If $w\in\Lambda(f_k)$, then
$N=[\Lambda(y,w):\Lambda(y)]$ divides $[\Lambda(f_k):\Lambda(f)]=t^k$. This
is impossible for $N\ge2$ prime to $t$.

(g) Choose $u\in\PP^1(\mathfrak P)$ with $\pi(u)=g$. If $u\in\{0,\infty\}$,
then $g\in\PP^1(K)$ is algebraic over $\Lambda$, so $g\in\Lambda$
(Proposition~\ref{p7:prop:2.1}). Otherwise
$\pi^\tau(\tau u)=\tau g=\psi(\pi(u))=\pi^\tau(\tilde\Psi(u))$. So $\tau
u=\gamma(\tilde\Psi(u))$ with $\gamma\in G^\tau$, the group generated by
$w\mapsto\zeta w$ and $w\mapsto\tau(c)/w$. Hence $\tau u=b'\,u^{\varepsilon't}$
with $b'\in K^\times$ and $\varepsilon'=\pm1$. Since
$\pi^\tau\circ\tilde\Psi\circ(c/w)=\pi^\tau\circ\tilde\Psi$, there is
$\gamma'\in G^\tau$ with $\tilde\Psi(c/w)=\gamma'(\tilde\Psi(w))$. The left
side is $b\,c^{\varepsilon t}\,w^{-\varepsilon t}$. A rotation $\gamma'$
would give a multiple of $w^{\varepsilon t}$ on the right. So $\gamma'$ is a
reflection, and $b\,c^{\varepsilon t}\,w^{-\varepsilon
t}=\zeta'\,\tau(c)/(b\,w^{\varepsilon t})$. That is,
$b^2\,c^{\varepsilon t}=\zeta'\,\tau(c)$ with a root of unity $\zeta'$. Then
also $b'^2\,c^{\varepsilon't}=\zeta''\,\tau(c)$ with a root of unity
$\zeta''$. Indeed, if $\gamma$ is a rotation, then $b'=\zeta^ib$ and
$\varepsilon'=\varepsilon$. If $\gamma$ is a reflection, then
$b'=\zeta^i\,\tau(c)/b$ and $\varepsilon'=-\varepsilon$, and
$b'^2c^{-\varepsilon t}=\zeta^{2i}\tau(c)^2/(b^2c^{\varepsilon t})$. So
$r:=u^2/c$ satisfies
\[
\tau r=b'^2\,u^{2\varepsilon't}/\tau(c)=\zeta''\,r^{\varepsilon't}.
\]
Write $r=\gamma_0z^q(1+x)$ with $x=0$ or $\ord x>0$. Then
$1+\tau x=(1+x)^{\varepsilon't}$. For $x\neq0$ the right side minus $1$ has
order $\ord x$, while $\ord(\tau x)=d^{\pm1}\ord x$. So $x=0$, $r\in\mathcal
Z$, $u^2=c\,r\in K$, $u\in K$, $g=\pi(u)\in\PP^1(K)$, and $g\in\Lambda$ by
Proposition~\ref{p7:prop:2.1}. The last statement holds because an admissible
function of signature $(2,2,N)$ with $N>2t$ has a monomial lift by (c) and
(e).

(h) Every automorphism of the curve $E$ is $Q\mapsto\eta Q+c$, with $\eta$ a
root of unity (an automorphism fixing the origin) and $c\in E(K)$. It has a
fixed point if $\eta\neq1$, and none if $\eta=1$ and $c\neq0$. The linear
parts of the elements of $G$ form a cyclic group $\neq1$. Let $\gamma_0\in G$
have linear part a generator $\zeta$, and let $O_1\in E(K)$ be a fixed point
of $\gamma_0$. The translations in $G$ form a finite group $T_G$ of torsion
points. So $T_G\subset E(\C)$, because $E$ is defined over $\C$, and
\[
G=\{Q\mapsto\zeta^i(Q-O_1)+O_1+s: s\in T_G\}.
\]
The group $G^\tau$ is the same with $\tau O_1$. Write
$\tilde\Psi=\alpha+P$ with $\alpha$ an endomorphism of $E$ and $P\in E(K)$.
Since $E$ is constant, $\alpha$ is defined over $\C$, and $\alpha\neq0$. From
$\pi^\tau\circ\tilde\Psi\circ\gamma_0=\pi^\tau\circ\tilde\Psi$ there is
$\gamma'\in G^\tau$ with $\tilde\Psi\circ\gamma_0=\gamma'\circ\tilde\Psi$:
\[
\alpha\bigl(\zeta(Q-O_1)+O_1\bigr)+P=\zeta'\bigl(\alpha Q+P-\tau O_1\bigr)
+\tau O_1+s'\qquad\text{for all }Q.
\]
Comparing linear parts gives $\alpha\zeta=\zeta'\alpha$, so $\zeta'=\zeta$.
At $Q=O_1$ one gets $(1-\zeta)\,T_0=s'$ for $T_0:=\alpha O_1+P-\tau O_1$. So
$T_0$ is a torsion point, and $T_0\in E(\C)$. Choose $u\in E(\mathfrak P)$
with $\pi(u)=g$. As in (g), $\tau u=\gamma(\tilde\Psi(u))$ with $\gamma\in
G^\tau$:
\[
\tau u-\tau O_1=\zeta^i(\alpha u+P-\tau O_1)+s=\zeta^i\alpha(u-O_1)
+\zeta^iT_0+s.
\]
So $u':=u-O_1$ satisfies $\tau u'=\alpha'u'+P'$ with $\alpha'=\zeta^i\alpha
\neq0$ and $P'\in E(\C)$. Here $\tau$ acts on $E(\mathfrak P)$ through the
coordinates and commutes with the group law, since $E$ is constant. Now
$E(\mathfrak P)=E(\C)\oplus E_1(\mathfrak P)$, where $E_1$ is the kernel of
the reduction map, that is, the set of points whose local parameter at the
origin has positive order. The subgroup $E_1$ is stable under $\tau$ and
$\End(E)$. The formal logarithm is an isomorphism $L\colon E_1(\mathfrak
P)\to(\{x\in\mathfrak P:\ord x>0\},+)$ commuting with $\tau$, because its
coefficients are in $\C$. Moreover $L(\alpha'Q)=\alpha'_{\C}\,L(Q)$ with
$\alpha'_{\C}\in\C^\times$. Write $u'=u'_0+u'_1$. The $E_1$-components give
$\tau u'_1=\alpha'u'_1$. So $x=L(u'_1)$ satisfies $\tau x=\alpha'_{\C}\,x$,
and $\ord(\tau x)=d^{\pm1}\ord x$ forces $x=0$. So $u'\in E(\C)$, $u\in
E(K)$, $g=\pi(u)\in\PP^1(K)$, and $g\in\Lambda$ by
Proposition~\ref{p7:prop:2.1}.
\end{proof}

\begin{remark}[what is not excluded]\label{p7:rem:2.8}
Dihedral structures with $N\le2t$, polyhedral structures, and structures of
genus $1$ on a curve not isomorphic to a constant curve are \emph{not
excluded} by Proposition~\ref{p7:prop:2.8}(a)--(h). No instance with a
solution $f\notin\Lambda$ is known for any of them, and for them only parts
(a)--(d) are proved (Section~\ref{p11:sec:open}). The cyclic class is
strictly larger than the power maps (Example~\ref{p7:ex:2.9}). Part (g)
contains Lemma~\ref{p7:lem:1.7}(a), the case $t=2$.
\end{remark}

\begin{remark}[a numerical check]\label{p7:rem:2.8-check}
The following check is numerical and is not used in any proof. Take
$\psi=b\,(Y^3-3cY)$ with $c=e^2$, $b=\tau(e)/e^3$ and $e=1+z$, that is, the
backward form $f=(e/\sigma(e)^3)\cdot((\sigma f)^3-3\sigma(e)^2\cdot\sigma
f)$. Its formal solutions with $f(0)=2$, $-2$, $0$ are $2e$, $-2e$, $0$, for
$d=2,3$, in agreement with part (g) in degree $3$. No fiber with a
polyhedral, a nonmonomial dihedral or a genus-$1$ structure was computed.
\end{remark}

The next example shows that the cyclic class is strictly larger than the
power maps.

\begin{example}[a cyclic structure that is not a power map:
$\psi=Y(A+Y)^2$, $w=\sqrt f$]\label{p7:ex:2.9}
Let $\tau=\sigma^{-1}$ and $\Lambda=\mathcal Z$. Let $u\in\C[[z]]$ be the
solution of $u=\sigma u+z^{3d-1}(\sigma u)^3$ with $u(0)=1$, and put $w=z\,u$
and $f=w^2$. Then $w=z^{1-d}\,\sigma w+(\sigma w)^3$ and $f=\sigma f\cdot
(z^{1-d}+\sigma f)^2$. So $\tau w=A\,w+w^3$ and $\tau f=\psi(f)$ with
$\psi=Y(A+Y)^2$, $A=z^{(1-d)/d}$ and $t=3$.

(i) \emph{$w$ and $f$ are transcendental over $\mathcal Z$.} Suppose that
$u\in\C(z)$. A pole of $\sigma u$ of order $k$ at a point $s\neq0$ gives a
pole of order $3k$ of $u$ at $s$. Hence $\sigma u$ has poles of order $3k$ at
the $d$-th roots of $s$, and so infinitely many poles. So $u$ is a Laurent
polynomial, hence a polynomial, of degree $D=3dD+3d-1$, which is impossible.
So $u\notin\C(z)$, and $w\notin\mathcal Z$ (Remark~\ref{p7:rem:3.2}). Hence
$w$ and $f=w^2$ are transcendental over $\mathcal Z$
(Proposition~\ref{p7:prop:2.1} for the fiber $A\,Y+Y^3$).

(ii) \emph{$\Lambda\langle f\rangle$ is not a base.} The functions
$w_k:=\tau^{-k}w$ satisfy $w_k=\varphi_k(w_{k+1})$ with
$\varphi_k=z^{d^k(1-d)}\,Y+Y^3$, which is odd. So the automorphisms
$w_k\mapsto-w_k$ of $\Lambda(w_k)$ over $\Lambda$ are compatible. They
define an automorphism of $\bigcup_k\Lambda(w_k)$ that fixes every
$f_k=w_k^2$, hence fixes $\Lambda\langle f\rangle$, and moves $w$. So
$w\notin\Lambda\langle f\rangle$, and $\Lambda\langle f\rangle(w)$ is a
finite $\tau$-stable extension of degree $2$.

(iii) \emph{$\psi$ is not a power map.} One has $\psi'=(A+Y)(A+3Y)$. So
$\psi$ has the three critical points $-A$, $-A/3$, $\infty$, and it is not
$c\,Y^{\pm3}$ in any coordinate. Its admissible function is $n(0)=n(\infty)
=2$ and $n=1$ elsewhere. Indeed \eqref{p7:eq:star} holds at $0$ (where
$\nu(0)=0$ and $e=1$), at $\infty$ (where $\nu(\infty)=\infty$ and $e=3$), at
$-A$ (where $\nu(-A)=0$, $e=2$, and $2=1\cdot\gcd(2,2)$), and trivially
elsewhere. This is the cyclic type of Proposition~\ref{p7:prop:2.8}(f) with
$N=2$, $a=1$, $h=A+Y$ and $c=c_0=e=1$.
\end{example}

\begin{remark}[a numerical check]\label{p7:rem:2.9-check}
The following check is numerical and is not used in any proof. With exact
series modulo a prime, for $d=2,3$ and two truncations, the monomials of
degree at most $6$ in $(z,w)$ and in $(z,f)$ have rank $28$ of $28$. Those of
degree at most $3$ in $(z,f,w)$ have rank $16$ of $20$, which accounts for the
relation $f=w^2$ and its multiples.
\end{remark}

For power and multiplicative fibers the classification can be made complete.

\begin{thmwfoura}[power and multiplicative fibers]\label{p7:thm:2.10}
Let $\Lambda$ be a base, $y\in\mathfrak P\setminus\Lambda$, $\tau
y=b\,y^{\varepsilon t}$ with $b\in\Lambda^\times$, $\varepsilon=\pm1$ and
$t\ge1$. (For $t=1$ this is type (M) of Theorem~\ref{p7:thm:2.5} in the
coordinate $y=m(f)$, where $\Lambda\langle f\rangle=\Lambda(y)$. For $t\ge2$
and $\varepsilon=1$ it is type (P) with $y=f$. For $t\ge2$ and
$\varepsilon=-1$ it is the fiber $b/Y^t$.)
\begin{enumerate}
\item[(a)] Every finite $\tau$-stable extension of $\Lambda\langle y\rangle$
in $\mathfrak P$ is $\Lambda\langle y\rangle(w)$ with $w^N=c\,y$,
$c\in\Lambda^\times$, \emph{$\gcd(N,t)=1$}, $\tau w=e\,w^{\varepsilon t}$,
$e\in\Lambda$ and $e^N=\tau(c)\,b\,c^{-\varepsilon t}$. Its degree is $N$.
\item[(b)] \emph{$\Lambda\langle y\rangle$ is not a base if and only if there
are a prime $\ell\nmid t$ and $c\in\Lambda^\times$ with
$b\,\tau(c)\,c^{-\varepsilon t}\in(\Lambda^\times)^\ell$.} Equivalently,
$c\,y=w^\ell$ with $\tau w=e\,w^{\varepsilon t}$ and $e\in\Lambda$. Up to the
gauge $y\mapsto c\,y$, the coefficient $b$ is an $\ell$-th power.
\end{enumerate}
\end{thmwfoura}

\begin{proof}
\emph{Step 1: the radical form.} Let $M\neq\Lambda\langle y\rangle$ be a
finite $\tau$-stable extension. For $t=1$, by Theorem~\ref{p7:thm:2.5}(b),
$M\subset\Lambda\langle y\rangle(w)$ with $w^N=c\,y$, $c\in\Lambda^\times$,
$\tau w=e\,w^\varepsilon$, $e\in\Lambda$ and $e^N=\tau(c)\,b\,
c^{-\varepsilon}$. Let $t\ge2$. By Proposition~\ref{p7:prop:2.8}(a),
$M\subset M'\cdot\Lambda\langle y\rangle$ with $M'$ Galois and an admissible
function $n$ with support $B$. Here $\nu(\{0,\infty\})\subset\{0,\infty\}$
and $\CV\subset\{0,\infty\}$. A point $q\in B':=B\setminus\{0,\infty\}$ is
not a critical value. So its $t$ preimages are distinct, lie in $B$
(Proposition~\ref{p7:prop:2.8}(b)), and do not lie in $\{0,\infty\}$. Hence
$|B'|\ge t\cdot|B'|$, $B'=\emptyset$, $B=\{0,\infty\}$, and $n$ has signature
$(N,N)$. By Proposition~\ref{p7:prop:2.8}(f), with $m=\mathrm{id}$, $h=1$ and
$a=\varepsilon t$, one has $\gcd(N,t)=1$ and $M'=\Lambda(w)$ with $w^N=c\,y$,
$\tau w=e\,w^{\varepsilon t}$ (the root of unity is put into $e$) and
$e^N=\tau(c)\,b\,c^{-\varepsilon t}$. So in all cases $M\subset\Lambda\langle
y\rangle(w)$ with $\gcd(N,t)=1$.

\emph{Step 2: the degree.} Let $\gcd(N,t)=1$ and $w^N=c\,y$. Put
$y_k=\tau^{-k}y$. Then $y=b_k\,y_k^{(\varepsilon t)^k}$ with
$b_k\in\Lambda^\times$. Suppose that $w^j\in\Lambda(y_k)$ for some $k$ and
some $0<j<N$. Then $(w^j)^N=c^jb_k^j\,y_k^{j(\varepsilon t)^k}$ is an $N$-th
power in $\Lambda(y_k)$. So $N\mid jt^k$, hence $N\mid j$, which is
impossible. As $\mu_N\subset\Lambda$, it follows that
$[\Lambda\langle y\rangle(w):\Lambda\langle y\rangle]=N$ and that
$\Lambda\langle y\rangle(w)/\Lambda\langle y\rangle$ is cyclic.

\emph{Step 3.} The field $M$ of Step 1 is an intermediate field of the cyclic
extension $\Lambda\langle y\rangle(w)/\Lambda\langle y\rangle$. So
$M=\Lambda\langle y\rangle(w^{N/N_1})$ for a divisor $N_1$ of $N$. The
element $w_1=w^{N/N_1}$ satisfies $w_1^{N_1}=c\,y$ and $\tau
w_1=e_1\,w_1^{\varepsilon t}$ with $e_1=e^{N/N_1}$, $e_1^{N_1}=\tau(c)\,b\,
c^{-\varepsilon t}$, and $\gcd(N_1,t)=1$. This is (a).

(b) Suppose that $\Lambda\langle y\rangle$ is not a base. Take a proper
extension as in (a), with $N\ge2$, and a prime $\ell\mid N$. Then $\ell\nmid
t$ and $(e^{N/\ell})^\ell=\tau(c)\,b\,c^{-\varepsilon t}$. Conversely, let
$\ell$, $c$ and $e\in\Lambda$ satisfy $e^\ell=\tau(c)\,b\,c^{-\varepsilon
t}$. Choose $w\in\mathfrak P$ with $w^\ell=c\,y$. Then $(\tau
w)^\ell=\tau(c)\,b\,y^{\varepsilon t}=(e\,w^{\varepsilon t})^\ell$, so $\tau
w=\zeta\,e\,w^{\varepsilon t}$. Hence $\Lambda\langle y\rangle(w)$ is
$\tau$-stable, and it has degree $\ell$ by Step 2.
\end{proof}

So in types (M) and (P) the only new radicals have order prime to $t$, and
one exists exactly when the coefficient is, up to gauge, a perfect $\ell$-th
power. Radicals of order dividing a power of $t$ are never new. In
Example~\ref{p7:ex:2.12}(1), $\Lambda\langle f\rangle$ contains $\sigma f$,
which is a $t$-th root of $f/(1-z)$.

Over $\Lambda=\mathcal Z$ the condition of Theorem~\ref{p7:thm:2.10}(b) can be
written with divisors on $\C^\times$.

\begin{proposition}[the condition over $\mathcal Z$]\label{p7:prop:2.11}
For $c\in\mathcal Z^\times$, write $c=R(z^{1/n})$ with $R\in\C(s)$, and define
$m_c\colon\C\to\Z$ by $m_c(u)=\ord_{s=\exp(u/n)}R(s)$. Then $m_c$ does not
depend on $n$. It is periodic with period $2\pi i\,n$, and its support is a
finite union of classes modulo $2\pi i\,n\Z$. Every such function is $m_c$
for some $c$. Moreover $m_{cc'}=m_c+m_{c'}$, $m_{\sigma c}(u)=m_c(d\,u)$,
$m_{\sigma^{-1}c}(u)=m_c(u/d)$, and $c\in(\mathcal Z^\times)^\ell$ if and only
if $m_c\equiv0\bmod\ell$. Let $\Lambda=\mathcal Z$ and let $\ell\nmid t$ be a
prime. The condition of Theorem~\ref{p7:thm:2.10}(b) holds if and only if the
function
\[
S_b(u)=\begin{cases}\sum_{i\ge0}(\varepsilon t)^{-(i+1)}\,m_b(u/d^i)\bmod\ell
& (\tau=\sigma^{-1}),\\[2pt]
-\sum_{i\ge1}(\varepsilon t)^{i-1}\,m_b(u/d^i)\bmod\ell & (\tau=\sigma),
\end{cases}\qquad u\neq0,
\]
(the sums are finite) coincides on $\C\setminus\{0\}$ with a function
$m\colon\C\to\Z/\ell$ that is periodic modulo $2\pi i\,n$ for some $n$, has
support in finitely many classes, and satisfies
$(\varepsilon t-1)\,m(0)\equiv m_b(0)\bmod\ell$.
\end{proposition}

\begin{proof}
\emph{Independence of $n$.} One has $R(z^{1/n})=R_1(z^{1/(nk)})$ with
$R_1(s)=R(s^k)$, and $s\mapsto s^k$ is unramified on $\C^\times$. The zeros
and poles of $R$ in $\C^\times$ are finitely many points, and each is a class
of $u$ modulo $2\pi i\,n$. Conversely
$c=\prod_j(z^{1/n}-s_j)^{m_j}$ realizes a given function. Next,
$\sigma c=R(z^{d/n})=R(s^d)$ at $s=z^{1/n}$, of order $m_c(du)$ at
$s=\exp(u/n)$. Write $c=\gamma\,z^{k/n}\prod_j(z^{1/n}-s_j)^{m_j}$. Constants
and powers of $z$ are $\ell$-th powers in $\mathcal Z$. So $c$ is an $\ell$-th
power if and only if all $m_j$ are divisible by $\ell$. The condition of
Theorem~\ref{p7:thm:2.10}(b) is therefore $m_{\tau c}+m_b\equiv\varepsilon
t\,m_c\bmod\ell$ for some $c$. For $\tau=\sigma^{-1}$ this reads
$m_c(u/d)+m_b(u)\equiv\varepsilon t\,m_c(u)$, and for $\tau=\sigma$ it reads
$m_c(du)+m_b(u)\equiv\varepsilon t\,m_c(u)$. For $u\neq0$ the points $u/d^i$
are distinct and tend to $0$. So only finitely many of them lie in the
discrete supports of $m_c$ and $m_b$. For $\tau=\sigma^{-1}$, solve the
relation for $m_c(u)$, which is possible because $\varepsilon t$ is
invertible modulo $\ell$. For $\tau=\sigma$, apply the relation at $u/d$.
Iterating gives $m_c\equiv S_b$ on $\C\setminus\{0\}$. At $u=0$ the relation
reads $(\varepsilon t-1)\,m_c(0)\equiv m_b(0)$. Conversely, $S_b$ satisfies
the relation at every $u\neq0$ (shift the index of summation). So a function
$m$ as stated satisfies it everywhere. Lift $m$ to a $\Z$-valued periodic
function with support in finitely many classes to get $c$.
\end{proof}

\begin{example}[both ways]\label{p7:ex:2.12}
Let $\Lambda=\mathcal Z$.

(1) \emph{$f=(1-z)(\sigma f)^t$, $f(0)=1$, $t\ge2$: $\Lambda\langle
f\rangle$ is a base.} Here $f=\prod_k(1-z^{d^k})^{t^k}\notin\mathcal Z$. A
rational solution $R$ would have $(1-t)\ord_1R=1$, and order
$t^k\ord_1R\neq0$ at the primitive $d^k$-th roots of unity. Here
$\tau=\sigma^{-1}$, $b=1-z^{1/d}$, $\varepsilon=1$ and $m_b(u)=[u\in2\pi
i\,d\Z]$. For $u=2\pi i\,r$ with $r\in\Z\setminus\{0\}$, let $v=v_d(r)$ be
the exponent of $d$ in $r$. Then $S_b(u)=t^{-1}+\dots+t^{-v}$. A function $m$
periodic modulo $2\pi i\,n$ would have $m(2\pi i\,n)=m(2\pi i\,nd)$. But
$S_b(2\pi i\,nd)-S_b(2\pi i\,n)=t^{-(v_d(n)+1)}\not\equiv0\bmod\ell$. So for no
prime $\ell\nmid t$ is there a $c$.

(2) \emph{$f(z)=(1-z)\,f(z^d)$: $\mathcal Z(f)$ is a base.} This is type (M),
with $f=\prod_k(1-z^{d^k})\notin\mathcal Z$, $\tau=\sigma$,
$b=(1-z)^{-1}$ and $\varepsilon t=1$. At $u=0$ the condition reads $0\equiv
m_b(0)=-1\bmod\ell$, which is impossible for every $\ell$. (Also $S_b(2\pi
i\,r)=v_d(r)$, which is not periodic.)

(3) \emph{$f=(1-z)^3(\sigma f)^2$, $f(0)=1$: $\Lambda\langle f\rangle$ is not
a base.} Here $f=w^3$ with $w=(1-z)(\sigma w)^2=\prod_k(1-z^{d^k})^{2^k}$,
and $f\notin\mathcal Z$, since a rational solution would have order
$-3\cdot2^k$ at the primitive $d^k$-th roots of unity. With
$\tau=\sigma^{-1}$, $b=(1-z^{1/d})^3$, $\ell=3\nmid2$ and $c=1$, the field
$\Lambda\langle f\rangle(w)$ is a $\tau$-stable extension of degree $3$.
\emph{$f=(1-z)^2\,\sigma f$, $f(0)=1$: $\mathcal Z(f)$ is not a base.} Here
$f\notin\mathcal Z$, the fiber is of type (M), $\tau=\sigma^{-1}$,
$b=(1-z^{1/d})^2$, $\ell=2$ and $c=1$. The new square root is
$\prod_k(1-z^{d^k})$.

(4) In (1) the field $\Lambda\langle f\rangle$ contains $\sigma f$, a $t$-th
root of $f/(1-z)$. Radicals of order dividing a power of $t$ are never new,
in agreement with Theorem~\ref{p7:thm:2.10}.
\end{example}

\begin{remark}[a numerical check]\label{p7:rem:2.12-check}
The following check is numerical and is not used in any proof. In
Example~\ref{p7:ex:2.12}(3), the monomials of degree at most $6$ in $(z,f)$
have rank $28$ of $28$, and those of degree at most $3$ in $(z,f,w)$ have
rank $19$ of $20$, which accounts for the relation $f=w^3$.
\end{remark}

We turn to pairs of fibers of degree at least $2$ outside the class
$\mathcal C$.

\begin{definition}[twisted iterates]\label{p7:def:2.13}
For $\chi\in\Lambda(Y)$ and $j\ge0$ put
$\chi^{(j)}=\chi^{\tau^{j-1}}\circ\dots\circ\chi^\tau\circ\chi$, so that
$\tau^jg=\chi^{(j)}(g)$ when $\tau g=\chi(g)$.
\end{definition}

\begin{thmwfoura}[pairs]\label{p7:thm:2.13}
Let $\Lambda$ be a base, $f,g\in\mathfrak P\setminus\Lambda$, $\tau
f=\psi(f)$ and $\tau g=\chi(g)$ with $\deg\psi,\deg\chi\ge2$. \emph{Assume
that $\Lambda\langle f\rangle$ and $\Lambda\langle g\rangle$ are bases.} By
Proposition~\ref{p7:prop:2.8}(d) this holds when $\psi$ and $\chi$ are not
geometrically special.
\begin{enumerate}
\item[(a)] $f$ and $g$ are algebraically dependent over $\Lambda$ if and only
if $\Lambda\langle f\rangle=\Lambda\langle g\rangle$. Then
$\deg\psi=\deg\chi$.
\item[(b)] Let $f$ and $g$ be dependent. Replace $g$ by $\tau^{-m}g$ (and
$\chi$ by $\chi^{\tau^{-m}}$) with $m$ such that $f\in\Lambda(\tau^{-m}g)$.
Then $f=\beta(g)$ with $\beta\in\Lambda(Y)$. Put $H_j=\Lambda(f)\cdot
\Lambda(\tau^jg)$. This is a decreasing chain of fields between $\Lambda(f)$
and $\Lambda(g)$, stationary from some $J$ on. Then one of the following
holds.
\begin{enumerate}
\item[(b1)] $H_J=\Lambda(f)$. Then $\tau^Jg=\alpha(f)$ with
$\alpha\in\Lambda(Y)$, $\alpha\circ\beta=\chi^{(J)}$ and
$\beta^{\tau^J}\circ\alpha=\psi^{(J)}$.
\item[(b2)] $[H_J:\Lambda(f)]\ge2$. Then $\psi$ is geometrically special: the
Galois closure $\hat H$ of $H_J$ over $\Lambda(f)$ has the properties of $M'$
in Proposition~\ref{p7:prop:2.8}(a), except that it lies in
$\Lambda\langle f\rangle$, and its ramification function is a
$\Lambda$-rational admissible function for $\psi$.
\end{enumerate}
\item[(c)] Consequently, if $\psi$ is not geometrically special, then $f$
and $g$ are dependent if and only if, after a shift of $g$,
$\Lambda(\tau^Jg)\subset\Lambda(f)\subset\Lambda(g)$ for some $J\ge0$. That
is, $f=\beta(g)$ with $\beta$ a right compositional factor of the twisted
iterate $\chi^{(J)}$. Suppose in addition that, for all $j$, the only fields
between $\Lambda(\tau^jg)$ and $\Lambda(g)$ are the $\Lambda(\tau^ig)$ with
$0\le i\le j$, that is, the twisted iterates of $\chi$ have only the trivial
decompositions. Then $f$ and $g$ are dependent if and only if
$f=\mu(\tau^kg)$ for some $k\in\Z$ and $\mu\in\PGL_2(\Lambda)$. In that case
$\mu^\tau\circ\chi^{\tau^k}=\psi\circ\mu$.
\end{enumerate}
No bound on $J$ in terms of $t$ is known (Section~\ref{p11:sec:open}).
\end{thmwfoura}

\begin{proof}
(a) Let $f$ and $g$ be dependent. Then $g$ is algebraic over the base
$\Lambda\langle f\rangle$, and $\chi\in\Lambda(Y)$. So $g\in\Lambda\langle
f\rangle$ by Proposition~\ref{p7:prop:2.1}, and $\Lambda\langle g\rangle
\subset\Lambda\langle f\rangle$ because $\Lambda\langle f\rangle$ is
inversive. The other inclusion holds by symmetry. Conversely, if
$g\in\Lambda\langle f\rangle$, then $g$ is algebraic over $\Lambda(f)$. The
degrees agree by Lemma~\ref{p7:lem:2.6}.

(b) One has $f\in\Lambda\langle g\rangle=\bigcup_m\Lambda(\tau^{-m}g)$. Let
$E_k=\Lambda(\tau^{-k}f)$ and $G_k=\Lambda(\tau^{-k}g)$. Then
$H_j=E_0\cdot G_{-j}\supset H_{j+1}$, all between $E_0$ and $G_0$, and
$[G_0:E_0]$ is finite. Let $H=H_J=H_{J+1}$. Then $\tau H=E_{-1}\cdot
G_{-J-1}$, so $E_0\cdot\tau H=H_{J+1}=H$. Put $N:=[H:E_0]$. Then
$N=[\tau H\cdot E_0:E_0]\le[\tau H:E_{-1}]=N$. So $\tau H$ and $E_0$ are
linearly disjoint over $E_{-1}$, and $\tau H\subset H$. Let $N=1$. Then
$G_{-J}\subset E_0$, that is, $\tau^Jg=\alpha(f)$. The two identities follow
from $\tau^Jg=\alpha(\beta(g))$ and $\tau^Jf=\beta^{\tau^J}(\tau^Jg)=
\beta^{\tau^J}(\alpha(f))$, since $g$ and $f$ are transcendental. Let
$N\ge2$, and let $\hat H$ be the Galois closure of $H$ over $E_0$ in
$\mathfrak P$. Then $\tau\hat H$ is the Galois closure of $\tau H$ over
$E_{-1}$, and $\hat H\subset\tau\hat H\cdot E_0$, because the right side is
Galois over $E_0$ and contains $\tau H\cdot E_0=H$. Moreover $[\tau\hat
H\cdot E_0:E_0]\le[\tau\hat H:E_{-1}]=[\hat H:E_0]$. So $\hat H=\tau\hat
H\cdot E_0$ and $\tau\hat H\subset\hat H$. Applying $\tau^{-1}$ gives
$[\hat H\cdot E_1:E_1]=[\hat H:E_0]$. The algebraic closure of $\Lambda$ in
$\hat H$ is finite over $\Lambda$ and $\tau$-stable, so it is $\Lambda$.
These are the properties of $M'$ used in Section~\ref{p7:sec:7.2} and in the
proof of Proposition~\ref{p7:prop:2.8}(a) for the genus, for
\eqref{p7:eq:star} and for the signature. The property $M'\not\subset
\Lambda\langle f\rangle$ is not used there. So the ramification function of
$K\cdot\hat H$ over $K(f)$ is a $\Lambda$-rational admissible function for
$\psi$. Finally, $\hat H\cdot\Lambda\langle f\rangle$ is a finite
$\tau$-stable extension of the base $\Lambda\langle f\rangle$, so $\hat
H\subset\Lambda\langle f\rangle$.

(c) The first statement is (b), and the converse is trivial. In the second,
$\Lambda(f)=\Lambda(\tau^ig)$ for some $i$, so $f$ is a Möbius transform over
$\Lambda$ of $\tau^ig$. Apply $\tau$ to $f=\mu(\tau^kg)$ to get the last
identity.
\end{proof}

The hypothesis on decompositions in Theorem~\ref{p7:thm:2.13}(c) cannot be
dropped.

\begin{example}[dependence without a Möbius relation: $f=z+(\sigma f)^4$,
$g=f^2$]\label{p7:ex:2.14}
Let $\psi=\alpha\circ\beta$ with $\deg\alpha,\deg\beta\ge2$, let
$\chi=\beta^\tau\circ\alpha$, let $\tau f=\psi(f)$ with $f\notin\Lambda$, and
let $g=\beta(f)$. Then $\tau g=\beta^\tau(\alpha(\beta(f)))=\chi(g)$, and
$\Lambda(\tau f)\subsetneq\Lambda(g)\subsetneq\Lambda(f)$, since $\tau
f=\alpha(g)$. For $k\ge0$, $\Lambda(\tau^kg)\subsetneq\Lambda(\tau^kf)
\subset\Lambda(f)$. For $k<0$, $\Lambda(\tau^kg)\supsetneq\Lambda(\tau^{k+1}f)
\supset\Lambda(f)$. So $f$ is not a Möbius transform over $\Lambda$ of any
$\tau^kg$. In the same way $g$ is not one of any $\tau^kf$. Yet $f$ and $g$
are dependent.

An instance: $\tau=\sigma^{-1}$, $\Lambda=\mathcal Z$, and
$f=z+(\sigma f)^4\in z\C[[z]]$, which is transcendental over $\mathcal Z$ by
Section~\ref{p7:sec:7.5} with $t=4$. Here $\psi=z^{1/d}+Y^4$, $\beta=Y^2$,
$\alpha=z^{1/d}+Y^2$, $g=f^2$, and $\tau g=\chi(g)$ with
$\chi=(z^{1/d}+Y^2)^2$. The fiber $\psi$ is unicritical with $a\neq0$. So
$\Lambda\langle f\rangle$ is a base (Theorem~\ref{p7:thm:2.5}). Since
$f=\alpha^{\tau^{-1}}(\tau^{-1}g)\in\Lambda\langle g\rangle$, one has
$\Lambda\langle g\rangle=\Lambda\langle f\rangle$, which is a base. The fiber
$\psi$ is not geometrically special. Indeed, an admissible function has
$|B|\ge2$ and satisfies Proposition~\ref{p7:prop:2.3}(i), (ii) by
\eqref{p7:eq:star}, and the proof of Theorem~\ref{p7:thm:2.5} then gives
$a=0$ or the Chebyshev case with $t=2$. This is case (b1) with $J=1$:
$\chi^{(1)}=\beta^\tau\circ\alpha$ has the nontrivial right factor
$\alpha$. So outside the class $\mathcal C$ (Theorem~\ref{p7:thm:2.7}),
dependence of two fibers does not force $g=\mu(\tau^kf)$.
\end{example}

\begin{remark}[a numerical check]\label{p7:rem:2.14-check}
The following check is numerical and is not used in any proof. With exact
series for $d=2,3$, the functions $f$ and $g$ satisfy the stated equations,
and the monomials of degree at most $4$ in $(z,f,\sigma f)$, respectively
$(z,g,\sigma g)$, have rank $34$ of $35$, which accounts for the one relation
in each case.
\end{remark}

\subsection{Towers and blocks}\label{p7:sec:7.3}

This subsection proves Theorem~\ref{p7:thm:B} and gives the tools that make
its test finite in the cases of the applications. The proof of the theorem
is an induction over the tower, using Sections~\ref{p7:sec:7.2}
and~\ref{p7:sec:7.2a} at each step. The tools are a valuation test for
unicritical steps, a degree bound for Möbius steps over a fiber of degree at
least $2$, and two statements on affine equations.

\begin{proof}[Proof of Theorem~\ref{p7:thm:B}]
(a) The field $\Lambda_{i-1}$ is a base containing $E_{i-1}$ and algebraic
over it. This holds by induction, since $\Lambda\langle f\rangle$ is
algebraic over $\Lambda(f)$ and $\tau$-closures are algebraic
(Lemma~\ref{p7:lem:1.4}). The functions $f_1,\dots,f_n$ are independent over
$\Lambda_0$ if and only if each $f_i$ is transcendental over $E_{i-1}$. This
holds if and only if $f_i$ is transcendental over $\Lambda_{i-1}$, that is,
by Proposition~\ref{p7:prop:2.1}, if and only if $f_i\notin\Lambda_{i-1}$.
Here $\psi_i\in E_{i-1}(Y)\subset\Lambda_{i-1}(Y)$.

(b) Apply over the base $\Lambda_{i-1}$ Theorem~\ref{p7:thm:2.5} (degree $1$
and unicritical steps), Proposition~\ref{p7:prop:2.8}(a), (d), (e) (degree
$\ge2$) and Theorem~\ref{p7:thm:2.10} (types (M) and (P)).

(c) By the hypothesis $\Lambda_j=\Lambda_{j-1}\langle f_j\rangle$ for $j<i$,
one has $\Lambda_{i-1}=\Lambda_0\langle f_1\rangle\cdots\langle
f_{i-1}\rangle=\bigcup_k\tau^{-k}E_{i-1}$. Here $E_{i-1}$ is a $\tau$-field,
because $\tau f_j=\psi_j(f_j)\in E_j$ for rational $\psi_j$ of any degree. Let
$\psi_i\in\PGL_2(E_{i-1})$, and let $y\in\tau^{-k}E_{i-1}$ with $k\ge1$ solve
$\tau y=\psi_i(y)$. Then $\tau y\in\tau^{-(k-1)}E_{i-1}$ and
$y=\psi_i^{-1}(\tau y)\in\tau^{-(k-1)}E_{i-1}$. Descend to $k=0$. If all
earlier fibers are Möbius, then $\tau E_{i-1}=E_{i-1}$.
\end{proof}

\begin{remark}[independence over $\C$]\label{p7:rem:3.2}\label{p7:sec:3.2}
Let $f_1,\dots,f_n\in\mathfrak P$. Then $z,f_1,\dots,f_n$ are algebraically
independent over $\C$ if and only if $f_1,\dots,f_n$ are algebraically
independent over $\mathcal Z$, because $\mathcal Z$ is algebraic over
$\C(z)$. Let $L\subset\C((z))$ be a field and $g\in\C((z))\cap
L(z^{1/n})$. Then $g\in L$. Indeed, the automorphism $z^{1/n}\mapsto
e^{2\pi i/n}z^{1/n}$ of $\C((z^{1/n}))$ fixes $L$ and $g$, and it generates
$\Gal(L(z^{1/n})/L)$. So, for series in $\C((z))$, membership in
$\mathcal Z(f_1,\dots)$ is membership in $\C(z,f_1,\dots)$.
\end{remark}

\begin{lemma}[valuation test]\label{p7:lem:3.3}
Let $E$ be a $\tau$-field, $v$ a valuation of $E$ with $v\circ\tau=v$, and
$a,b\in E$ with $v(b)=0$, $v(a)<0$, $t\ge2$ and $t\nmid v(a)$. Then $\tau
y=a+b\,y^t$ has no solution in $E$.
\end{lemma}

\begin{proof}
If $v(y)\ge0$, then $v(a)=v(\tau y-by^t)\ge0$. If $v(y)<0$, then
$v(by^t)=t\,v(y)<v(y)=v(\tau y)$, so $v(a)=t\,v(y)$. Both contradict the
hypotheses.
\end{proof}

\begin{lemma}[degree bound over a fiber of degree $\ge2$]\label{p7:lem:3.4}
Let $E=\Lambda(g)$ with $g$ transcendental and $\tau g=\chi(g)$,
$\deg\chi=t_\chi\ge2$. Let $\psi=(A\,Y+B)/(C\,Y+E_0)$ with $A,B,C,E_0\in
\Lambda[g]$ of degree at most $D$. If $y=\rho(g)\in\Lambda(g)$ satisfies
$\tau y=\psi(y)$, then $(t_\chi-1)\deg\rho\le D$.
\end{lemma}

\begin{proof}
The function $\tau y=\rho^\tau(\chi(g))$ has degree $t_\chi\deg\rho$ in $g$.
For $\rho=N/Q$, the function $\psi(\rho(g))=(A\,N+B\,Q)/(C\,N+E_0\,Q)$ has
degree at most $\deg\rho+D$.
\end{proof}

So a Möbius fiber over a tower whose last
fiber has degree $\ge2$ is tested by a rational function of bounded degree
in that fiber. Over a Möbius last fiber one uses poles:
Propositions~\ref{p7:prop:3.6} and~\ref{p7:prop:3.7} and
Section~\ref{p7:sec:7.4}.

\begin{definition}[affine towers]\label{p7:def:3.5}
Let $\Lambda$ be a $\tau$-field. An \emph{affine tower} is a family
$x_1,\dots,x_m\in\mathfrak P$ with $\tau x_k=A_k\,x_k+B_k$, where
$A_k\in\Lambda^\times$ and $B_k\in\Lambda[x_1,\dots,x_{k-1}]$. Put
$E_k=\Lambda(x_1,\dots,x_k)$. The statement (S$_k$) is: there is no
$s\in\Lambda[x_1,\dots,x_{k-1}]$ with $\tau s=A_k\,s+B_k$.
\end{definition}

\begin{proposition}[affine tower lemma]\label{p7:prop:3.6}
\begin{enumerate}
\item[(a)] If (S$_1$), \dots, (S$_m$) hold, then $x_1,\dots,x_m$ are
algebraically independent over $\Lambda$. Moreover, every $s\in E_m$
satisfying an equation $\tau s=A\,s+B$ with $A\in\Lambda^\times$ and
$B\in\Lambda[x_1,\dots,x_m]$ is a polynomial, $s\in\Lambda[x_1,\dots,x_m]$,
with $\deg_{x_m}s\le\deg_{x_m}B+1$.
\item[(b)] Assume (S$_1$), \dots, (S$_m$), and let $y\in\mathfrak P$ satisfy
$\tau y=A\,y+B$ as in (a). If $y$ is algebraic over $E_m$, there is a
polynomial $s$ as in (a), and then $\tau(y-s)=A\,(y-s)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Induction on $m$. The case $m=0$ is empty.

\emph{Independence.} Suppose that $x_m$ is algebraic over $E_{m-1}$, with
minimal polynomial $R=Y^e+r_1Y^{e-1}+\cdots$. Then $R^\tau(A_mY+B_m)$
vanishes at $x_m$ and has degree $e$, so it equals $A_m^eR$. The
coefficients of $Y^{e-1}$ give $\tau(-r_1/e)=A_m(-r_1/e)+B_m$. By (a) for
$m-1$, $-r_1/e$ is a polynomial, against (S$_m$).

\emph{Polynomiality.} The map $\tau$ maps $\Lambda[x_1,\dots,x_m]$ to itself
and preserves coprimality and the degree in $x_m$. Write $s=P/Q$ in lowest
terms over $E_{m-1}[x_m]$, with $Q$ monic of degree $q$ in $x_m$. Then $\tau
P/\tau Q=(AP+BQ)/Q$ gives $\tau Q=A_m^q\,Q$. Suppose that $q\ge1$, and write
$Q=x_m^q+\delta_1x_m^{q-1}+\cdots$. The coefficients of $x_m^{q-1}$ give
$\tau(-\delta_1/q)=A_m(-\delta_1/q)+B_m$, against (S$_m$) and (a) for $m-1$.
So $s=\sum_{k\le p}s_kx_m^k$ with $s_k\in E_{m-1}$. The coefficient of
$x_m^p$ gives $\tau(s_p)\,A_m^p=A\,s_p+B_{(p)}$, where $B_{(p)}$ is the
coefficient of $x_m^p$ in $B$, a polynomial in $x_1,\dots,x_{m-1}$. By (a)
for $m-1$, $s_p$ is a polynomial. The coefficient of $x_m^{p-1}$ gives
\[
\tau(s_{p-1})\,A_m^{p-1}=A\,s_{p-1}+B_{(p-1)}-p\,A_m^{p-1}B_m\,\tau(s_p).
\]
This is again an affine equation with polynomial inhomogeneity. Continuing in
this way, all $s_k$ are polynomials. Suppose that $p\ge\deg_{x_m}B+2$. Then
$B_{(p)}=B_{(p-1)}=0$, and $u=-s_{p-1}/(p\,s_p)$ satisfies $\tau
u=A_mu+B_m$ (divide the second identity by the first). This contradicts
(S$_m$).

(b) The minimal polynomial argument applied to $y$ gives $s\in E_m$. Then
apply (a).
\end{proof}

\begin{proposition}[decoupled affine fibers]\label{p7:prop:3.7}
Let $\Lambda$ be a $\tau$-field and $L_1,\dots,L_m\in\mathfrak P$ with $\tau
L_k=\mu_kL_k+c_k$, $\mu_k\in\C^\times$ and $c_k\in\Lambda$. They are
algebraically dependent over $\Lambda$ if and only if there are
$\mu\in\C^\times$, a nonzero $(\gamma_k)\in\C^m$ with $\gamma_k=0$ for
$\mu_k\neq\mu$, and $h\in\Lambda$, with $\sum\gamma_kc_k=\tau h-\mu h$. Then
$\sum\gamma_kL_k-h\in\C$, and it is $0$ if $\mu\neq1$.
\end{proposition}

\begin{proof}
\emph{``If''.} The element $w=\sum\gamma_kL_k-h$ satisfies $\tau w=\mu w$.
Apply Lemma~\ref{p7:lem:C}.

\emph{``Only if''.} Take $m$ minimal. Then $L_1,\dots,L_{m-1}$ are
independent and, as in Proposition~\ref{p7:prop:3.6}, there is $s\in
E=\Lambda(L_1,\dots,L_{m-1})$ with $\tau s=\mu_ms+c_m$. On
$\Lambda[L_1,\dots,L_{m-1}]$ the map $\tau$ preserves the total degree, and
$\partial_k\circ\tau=\mu_k\cdot\tau\circ\partial_k$ with
$\partial_k=\partial/\partial L_k$.

\emph{Claim: if $D\in\Lambda[L_\bullet]$ is nonzero and $\tau D=u\,D$ with
$u\in\C^\times$, then $D\in\C$.} Let $q=\deg D$. The $q$-th derivatives of
$D$ lie in $\Lambda$ and satisfy $\tau x=u'x$ with $u'\in\C^\times$. So they
are constants (Lemma~\ref{p7:lem:C}). Suppose that $q\ge1$. For a suitable
$(q-1)$-th derivative one gets $\ell=\sum\gamma_kL_k+h$ with constants
$\gamma_k$ not all zero and $h\in\Lambda$. The identity $\tau\ell=u'\ell$
gives $\gamma_k(\mu_k-u')=0$ and $\sum\gamma_kc_k=u'h-\tau h$. By ``if'' this
is a relation among $L_1,\dots,L_{m-1}$, which is excluded. So $q=0$, and
$\tau D=uD$ gives $D\in\C$.

Now write $s=P/Q$ in lowest terms, with one coefficient of a monomial of top
degree of $Q$ equal to $1$. Then $\tau Q=uQ$ with $u\in\C^\times$, a product
of the $\mu_k$. So $Q\in\C$. If the polynomial $s$ has degree $q\ge2$, its
$(q-1)$-th derivatives satisfy homogeneous equations $\tau\ell=u'\ell$, and
the same argument gives a contradiction. So $s=\sum_{k<m}\gamma_kL_k+h$, and
$\tau s=\mu_ms+c_m$ reads $\gamma_k(\mu_k-\mu_m)=0$ and
$c_m-\sum\gamma_kc_k=\tau h-\mu_mh$.
\end{proof}

For a block of fibers that is not triangular the criterion takes a geometric
form.

\begin{thmwfoura}[block transports]\label{p7:thm:3.8}
Let $\Lambda$ be a base, $\Psi=(\Psi_1,\dots,\Psi_m)\in\Lambda(Y_1,\dots,
Y_m)^m$, and $w\in\mathfrak P^m$ with $\Psi$ defined at $w$ and $\tau
w=\Psi(w)$. Let $V\subset\mathbb A^m$ be the Zariski closure of $w$ over
$\Lambda$. Then $V$ is geometrically irreducible, and $\Psi(V)$ is dense in
$V^\tau$, the variety with $\tau$ applied to its equations. So
$w_1,\dots,w_m$ are algebraically dependent over $\Lambda$ if and only if $w$
lies on a proper geometrically irreducible subvariety $V\subset\mathbb A^m$
defined over $\Lambda$ with $\Psi(V)$ dense in $V^\tau$. For $m=2$ and a
polynomial automorphism $\Psi$, this holds if and only if $w\in\Lambda^2$, or
there is an absolutely irreducible $P\in\Lambda[Y_1,Y_2]$ with $P(w)=0$ and
$P^\tau\circ\Psi=\gamma P$ for some $\gamma\in\Lambda^\times$.
\end{thmwfoura}

\begin{proof}
Let $\Lambda_1$ be the algebraic closure of $\Lambda$ in $\Lambda(w)$. It is
finite over $\Lambda$. Moreover $\tau\Lambda_1\subset\Lambda(\tau
w)\subset\Lambda(w)$ is algebraic over $\Lambda$. So $\tau\Lambda_1\subset
\Lambda_1$, and $\Lambda_1=\Lambda$. A variety whose function field
$\Lambda(w)$ contains no algebraic extension of $\Lambda$ is geometrically
irreducible, in characteristic $0$. The point $\tau w$ is a generic point of
$V^\tau$ over $\tau\Lambda=\Lambda$, and it lies in $\Psi(V)$. For $m=2$, $V$
is a point, a curve or $\mathbb A^2$. For a curve with equation $P$, the
polynomial $P^\tau\circ\Psi$ is irreducible, because $\Psi$ is an
automorphism, and it vanishes on $V$.
\end{proof}

\begin{remark}[implicit correspondences]\label{p7:rem:3.9}
If $\tau w$ is only algebraic over $\Lambda(w)$, the closure $V$ of $w$ over
$\bar\Lambda$ is irreducible and carries the correspondence. But $V$ need not
be defined over $\Lambda$, and the algebraic closure of $\Lambda$ in
$\Lambda(w,\tau w,\tau^2w,\dots)$ can be an infinite extension. Two examples
over $\Lambda=\mathcal Z$ show this. The function $f=\sqrt{1-z}$ satisfies
the correspondence $f(z^d)^2=1-z^d$, with Jacobian $2f(z^d)\neq0$. It is
algebraic over $\mathcal Z$ and not in $\mathcal Z$, so even
Proposition~\ref{p7:prop:2.1} fails. For $(\tau w)^2=(1-z)\,w^2$ the field
$\Lambda(w,\tau w,\dots)$ contains $\sqrt{1-z^{d^{\mp k}}}$ for all $k$. So
for such correspondences the criterion is ``$w$ lies on a proper subvariety
over $\bar\Lambda$ carried into its $\tau$-transform by the
correspondence''. This is a restatement. The content of
Theorem~\ref{p7:thm:3.8} is the descent to $\Lambda$ and to one variety, and
it needs one direction of the correspondence to be rational.
\end{remark}

\subsection{Jets}\label{p7:sec:7.4}

The families of the applications contain derivatives of one function in $z$
and in a parameter. This subsection proves the general statement on jets
listed in Section~\ref{p7:sec:7.0}, Theorem~\ref{p7:thm:4.3}. The jets of a solution satisfy a triangular system of
affine equations over the fiber, with the derivative $\psi'$ as the
multiplier. Independence fails only if a polynomial in lower jets solves one
of these equations. An induction on the index set reduces every such
solution to an invariant affine connection or to a first-order solution.

\begin{definition}[jets]\label{p7:def:4.1}\label{p7:sec:4.1}
For a finite down-closed set $I\subset\N^2$ with $0=(0,0)\in I$, put
$\mathcal J_I=\C[\varepsilon,c]/(\varepsilon^ac^i:(a,i)\notin I)$. A jet with
coefficients in a $\Q$-algebra $R$ is
$g=\sum_{j\in I}g_j\,\varepsilon^{a_j}c^{i_j}/(a_j!\,i_j!)$, and $[g]_j=g_j$.
Products are given by $[gh]_j=\sum_{k+l=j}C(j;k,l)\,g_kh_l$ with
$C(j;k,l)=\binom{a_j}{a_k}\binom{i_j}{i_k}$. Let $\Theta$ be the automorphism
$\varepsilon\mapsto\kappa\varepsilon$ of $\mathcal J_I$, so that
$[\Theta g]_j=\kappa^{a_j}g_j=:\lambda_jg_j$, where $\kappa=d$ for
$\tau=\sigma^{-1}$ and $\kappa=1/d$ for $\tau=\sigma$. The basic indices are
$l=(1,0)$ and $l=(0,1)$.

Let $\Lambda\subset\mathfrak P$ be inversive and $\psi\in\Lambda(Y)$. A
\emph{jet lift} of $\psi$ is a compatible family
$\psi^\natural\in(\mathcal J_I\otimes\Lambda)(Y)$ with
$[\psi^\natural]_0=\psi$. For basic $l$ put $\psi_l:=[\psi^\natural]_l\in
\Lambda(Y)$, the coefficientwise first-order jet. A \emph{jet solution} is a
compatible family $F=\sum X_j\,\varepsilon^ac^i/(a!\,i!)\in\mathcal
J_I\otimes\mathfrak P$ with
\begin{equation}\label{p7:eq:4.1}
\tau F=\Theta\bigl(\psi^\natural(F)\bigr),\quad\text{that is,}\quad \tau
X_j=\lambda_j\cdot[\psi^\natural(F)]_j,\qquad X_0=f.
\end{equation}
\end{definition}

Let $f_c(z)$ be a family with $\tau f_c=\psi_c(f_c)$. Let $F$ be the jet of
$f_c(ze^\varepsilon)$ and $\psi^\natural$ the jet of $\psi_c$ at
$ze^\varepsilon$. They form a jet solution with
$X_{(a,i)}=\delta^a\partial_c^if_c|_{c=0}$. Indeed, the jet of $\tau h$ is
$\Theta^{-1}$ applied to $\tau$ of the jet of $h$:
$(\sigma^{-1}h)(ze^\varepsilon)=h(z^{1/d}e^{\varepsilon/d})$ and
$(\sigma h)(ze^\varepsilon)=h(z^de^{d\varepsilon})$. By Taylor's formula in
the nilpotent variables,
\begin{equation}\label{p7:eq:4.2}
[\psi^\natural(F)]_j=\psi'(X_0)\,X_j+A_j,\qquad A_j\in\Lambda(X_0)[X_k:0<k<j],
\qquad A_l=\psi_l(X_0)\ \text{for basic }l,
\end{equation}
\begin{equation}\label{p7:eq:4.3}
\frac{\partial[\psi^\natural(F)]_j}{\partial X_i}=C(j;i,j-i)\cdot
[(\psi^\natural)'(F)]_{j-i}\quad(i\le j),\qquad
[(\psi^\natural)'(F)]_l=\psi''(X_0)\,X_l+\psi_l'(X_0).
\end{equation}

\begin{lemma}[tensors from connections]\label{p7:lem:4.2}
Let $r\in\Lambda(Y)^\times$, $\lambda\in\C^\times$ and $n\neq0$ with
$r^\tau\circ\psi=\lambda\,(\psi')^n\,r$. Then $\rho=r'/(n\,r)$ satisfies
$(\rho^\tau\circ\psi)\cdot\psi'=\rho+\psi''/\psi'$. So (Conn) implies the
following.
\begin{itemize}
\item[(R$_0$)] If $r\in\Lambda(Y)^\times$ and $r^\tau\circ\psi=
\lambda(\psi')^nr$ with $\lambda\in\C^\times$ and $n\in\Z$, then $n=0$.
\end{itemize}
\end{lemma}

\begin{proof}
Take the logarithmic derivative in $Y$ of both sides.
\end{proof}

\begin{thmwfoura}\label{p7:thm:4.3}
Let $\Lambda$ be inversive with $\mathcal Z\subset\Lambda\subset\mathfrak P$,
let $f\in\mathfrak P$ be transcendental over $\Lambda$ with $\tau
f=\psi(f)$, and let $F$ be a jet solution for a jet lift $\psi^\natural$.
Assume the conditions (Conn), (FO$_{(1,0)}$) and (FO$_{(0,1)}$) of
Section~\ref{p7:sec:7.0}. Then for every finite $I$ the $X_j$, $j\in I$, are
algebraically independent over $\Lambda$. If $I\subset\N\times\{0\}$,
respectively $I\subset\{0\}\times\N$, the hypothesis (FO$_{(0,1)}$),
respectively (FO$_{(1,0)}$), is not needed. Indeed the proof below uses, for
an index set $I$, only the basic directions $l\le j$ with $j-l\in I$.
\end{thmwfoura}

\begin{proof}
It suffices to treat finite down-closed sets $I$. For such $I$ put
$E_I=\Lambda(X_j:j\in I)$. It is a $\tau$-field by \eqref{p7:eq:4.1}
and~\eqref{p7:eq:4.2}. Consider the following statements.
\begin{itemize}
\item[(Ind$_I$)] The $X_j$, $j\in I$, are algebraically independent over
$\Lambda$.
\item[(R$_I$)] If $r\in E_I^\times$, $\lambda\in\C^\times$, $n\in\Z$ and
$\tau r=\lambda\,\psi'(f)^n\,r$, then $n=0$, $\lambda=1$ and $r\in\C$.
\item[(S$_{I,j}$)] For $j\notin I$ with $I\cup\{j\}$ down-closed: there is no
$s\in E_I$ with $\tau s=\lambda_j(\psi'(f)\,s+A_j)$.
\item[(G$_{I,l}$)] For basic $l\in I$: there is no $g\in E_I$ with $\tau
g=\lambda_l\,(g+\kappa_0X_l+\eta_l)$, where $\kappa_0=\psi''(f)/\psi'(f)$
and $\eta_l=\psi_l'(f)/\psi'(f)$.
\end{itemize}
The proof is by induction on $|I|$. When (Ind$_I$) is known, $E_I$ is a
rational function field in the $X_j$.

\emph{From S to Ind.} Let (Ind$_{I_0}$) and (S$_{I_0,i}$) hold and
$I=I_0\cup\{i\}$. Then $X_i$ is transcendental over $E_{I_0}$, by the minimal
polynomial argument in the proof of Proposition~\ref{p7:prop:3.6} with
$A_m=\lambda_i\psi'(f)$ and $B_m=\lambda_iA_i\in E_{I_0}$.

\emph{Denominators (D).} Let $i\neq0$ be maximal in $I$, $I_0=I\setminus\{i\}$,
and assume (S$_{I_0,i}$). If $s\in E_I$ satisfies $\tau s=B\,s+A$ with
$B\in E_{I_0}^\times$ and $A\in E_{I_0}[X_i]$, then $s\in E_{I_0}[X_i]$. For
$s=\sum_{k\le p}s_kX_i^k$, $\tau s$ has degree $p$ in $X_i$ with leading
coefficient $\tau(s_p)(\lambda_i\psi')^p$. The proof is that of
Proposition~\ref{p7:prop:3.6}, since $\tau X_i=\lambda_i\psi'X_i+\lambda_iA_i$
with $A_i\in E_{I_0}$.

\emph{Leading terms (L).} In the situation of (D), suppose moreover that
$\tau r=\lambda\psi'^n\,r$ for $r=\sum_{k\le p}r_kX_i^k$ with $p\ge1$,
$r_p\neq0$ and $\tau r_p\cdot(\lambda_i\psi')^p=\lambda\psi'^n\,r_p$. Then
$u=-r_{p-1}/(p\,r_p)$ satisfies $\tau u=\lambda_i(\psi'u+A_i)$, against
(S$_{I_0,i}$). To see this, compare the coefficients of $X_i^{p-1}$ and
divide.

\emph{The case $|I|=1$.} (Ind) is a hypothesis. For (R): $n=0$ by (R$_0$)
(Lemma~\ref{p7:lem:4.2}, with $r\in\Lambda(f)=\Lambda(Y)$). Then $\tau
r=\lambda r$, and Lemma~\ref{p7:lem:C} applies. The statement
(S$_{\{0\},l}$) for basic $l$ is (FO$_l$). The statement (G) is empty.

\emph{The case $|I|\ge2$,} with all statements known for smaller sets.

(Ind$_I$): take $i$ maximal and $I_0=I\setminus\{i\}$, and apply ``From S to
Ind''.

(R$_I$): by (D) with $A=0$, $r$ is a polynomial in $X_i$ of degree $p$. Then
$\tau r_p=\lambda\lambda_i^{-p}\psi'^{n-p}r_p$, so $n=p$ and $r_p\in\C^\times$
by (R$_{I_0}$). If $p\ge1$, (L) gives a contradiction. So $p=0$, $r\in
E_{I_0}$, and (R$_{I_0}$) applies.

(G$_{I,l}$): \emph{Let $I=\{0,l\}$.} By (D), $g$ is a polynomial in $X_l$ of
degree $p$. If $p\ge2$, the identity $\tau g_p(\lambda_l\psi')^p=\lambda_lg_p$
contradicts (R$_{\{0\}}$). So $g=g_1X_l+g_0$, and the coefficients of $X_l$
give $\tau(g_1)\cdot\psi'=g_1+\kappa_0$ with $g_1\in\Lambda(f)$. This is
excluded by (Conn). \emph{Let $I\neq\{0,l\}$.} Take a maximal $i\neq l$. The
inhomogeneous term lies in $E_{I_0}$. If $\deg_{X_i}g=p\ge1$, the identity
$\tau g_p(\lambda_i\psi')^p=\lambda_lg_p$ contradicts (R$_{I_0}$). So $g\in
E_{I_0}$, against (G$_{I_0,l}$).

(S$_{I,j}$): let $s\in E_I$ with $\tau s=\lambda_j(\psi's+A_j)$.

\emph{Case 1: a maximal element $i$ of $I$ is not $<j$.} Then $A_j\in
E_{I_0}$, since it involves only $X_k$ with $k<j$. By (D), $s$ is a
polynomial in $X_i$ of degree $p$. If $p\ge1$, then $\tau
s_p=(\lambda_j/\lambda_i^p)\psi'^{1-p}s_p$, so $p=1$, $s_1\in\C^\times$ and
$\lambda_j=\lambda_i$ by (R$_{I_0}$). Then $a_i=a_j$, so $i$ and $j$ are
comparable. But $i<j$ is excluded, and $j<i$ would give $j\in I$. So $p=0$,
$s\in E_{I_0}$, against (S$_{I_0,j}$).

\emph{Case 2: $I=\{k:k<j\}$ with $|j|\ge2$.} Choose a basic $l\le j$ such
that $i=j-l$ is maximal in $I$, and put $I_0=I\setminus\{i\}$.

(2a) Let $i\neq l$. By \eqref{p7:eq:4.3}, $A_j$ has degree one in $X_i$, with
coefficient $c_l\,\psi'(f)\,(\kappa_0X_l+\eta_l)$, where $c_l=C(j;i,l)$. By
(D), $s$ is a polynomial in $X_i$. Degree $p\ge2$ is excluded by
(R$_{I_0}$). The coefficients of $X_i$ give $\tau(s_1)\lambda_i\psi'=
\lambda_j\psi's_1+\lambda_jc_l\psi'(\kappa_0X_l+\eta_l)$. So $g=s_1/c_l\in
E_{I_0}$ contradicts (G$_{I_0,l}$), because $\lambda_j/\lambda_i=\lambda_l$.

(2b) Let $i=l$, so that $j=2l$ and $I=\{0,l\}$. By \eqref{p7:eq:4.3}, with
$C(2l;l,l)=2$, $A_j$ has degree $2$ in $X_l$ with leading coefficient
$\psi'\kappa_0$. By (D) and (R$_{\{0\}}$), $s$ has degree at most $2$. The
coefficients of $X_l^2$ give $\tau(s_2)(\lambda_l\psi')^2=\lambda_{2l}\psi'
s_2+\lambda_{2l}\psi'\kappa_0$, that is, $\tau(s_2)\psi'=s_2+\kappa_0$ with
$s_2\in\Lambda(f)$. This is excluded by (Conn).
\end{proof}

The proof uses of the fiber only \eqref{p7:eq:4.2}, \eqref{p7:eq:4.3},
(Conn) and (FO$_l$). So it holds for every rational $\psi$. For the class
$\mathcal C$ the conditions (Conn) and (FO$_l$) can be decided.

\begin{proposition}[(Conn) and (FO) in the class $\mathcal C$]\label{p7:prop:4.4}
Let $\Lambda\supset\mathcal Z$ be inversive, $K=\bar\Lambda$, and
$f\in\mathfrak P$ transcendental over $\Lambda$ with $\tau f=\psi(f)$.
\begin{enumerate}
\item[(a)] If $\psi=a+bY^t$ with $t\ge2$ and $a\neq0$, then (Conn) holds.
\item[(b)] If $\psi$ is Möbius without finite $\nu$-invariant set in
$\PP^1(K)$, then (Conn) holds.
\item[(c)] Let $\psi=a+bY^t$ with $t\ge2$ and $a\neq0$, with jet lift
$\psi^\natural=\mathbf a+\mathbf bY^t$, and put $a_l=[\mathbf a]_l$,
$b_l=[\mathbf b]_l$. Every $s\in\Lambda(Y)$ with
$s^\tau\circ\psi=\lambda_l(\psi's+a_l+b_lY^t)$ is $s=\ell\,Y$ with
$\ell\in\Lambda$, $\tau(\ell)\,a=\lambda_la_l$ and
$\tau(\ell)\,b=\lambda_l(t\,b\,\ell+b_l)$. So (FO$_l$) fails if and only if
$\ell:=(a_l/a-b_l/b)/t$ satisfies $\tau(\ell)\,a=\lambda_l\,a_l$.
\item[(d)] Let $\psi$ be Möbius as in (b), with a jet lift
$\psi^\natural\in\PGL_2(\mathcal J_I\otimes\Lambda)$. Then $\psi_l=\xi\circ\psi$
for a quadratic vector field $\xi$, and $(\psi_l/\psi')\partial_Y$ is regular
on $\PP^1$. Every $s$ as in (FO$_l$) is a polynomial of degree at most $2$
in $Y$.
\end{enumerate}
\end{proposition}

\begin{proof}
Orders are taken at points of $\PP^1(K)$, and
$\ord_p(r^\tau\circ\psi)=e(p)\cdot\ord_{\nu(p)}(r)$.

(a) Let $r^\tau(\psi)\cdot\psi'=r+(t-1)/Y$, and let $\Pi$ be the set of
finite poles of $r$. For finite $p\neq0$, $\psi'(p)\neq0$, so $p\in\Pi$ if
and only if $\nu(p)\in\Pi$. At $p=0$ the left side has order
$t\,\ord_{c_1}(r)+t-1$. For $q\in\Pi$ with $q\neq c_1$, the $t$ points of
$\nu^{-1}(q)$ are finite, nonzero and lie in $\Pi':=\Pi\setminus\{0\}$. So
$|\Pi'|\ge t\cdot|\Pi\setminus\{c_1\}|$. Suppose that $c_1\notin\Pi$. Then
$|\Pi'|\ge t|\Pi|$, so $\Pi=\emptyset$. Then the left side is regular at $0$
and the right side has the pole $(t-1)/Y$, a contradiction. Suppose that
$c_1\in\Pi$ and $0\in\Pi$. Then $|\Pi'|\ge t|\Pi'|$, so $\Pi=\{0\}=\{c_1\}$
and $a=0$, a contradiction. Suppose that $c_1\in\Pi$ and $0\notin\Pi$. Then
$|\Pi|\ge t(|\Pi|-1)$. If $|\Pi|=1$, then $\Pi=\{c_1\}$ with $c_1\neq0$, so
$\nu(c_1)\in\Pi$, $\nu(c_1)=\nu(0)$, and $c_1=0$, a contradiction. If
$|\Pi|=2$, then $t=2$ and $\Pi=\{c_1,c'\}=\nu^{-1}(c')$. This is the
Chebyshev case, excluded by Lemma~\ref{p7:lem:1.7}(a) because
$f\notin\Lambda$.

(b) Let $\omega=r\,dY$, so that $\psi^*(\omega^\tau)=\omega+d\log\psi'$. For
$p\in\PP^1(K)$ put $\varrho(p)=\Res_p\omega+2\cdot[p=\infty]$. Residues are
invariant under the automorphism $\psi$. The form $d\log\psi'$ has residue
$-2$ at $p_\infty=\psi^{-1}(\infty)$ and $+2$ at $\infty$, if
$p_\infty\neq\infty$. If $\psi$ is affine, $\infty$ is invariant, and this is
excluded. So $\tau(\varrho(\nu(p)))=\varrho(p)$ for all $p$: check the cases
$p\notin\{p_\infty,\infty\}$, $p=p_\infty$ and $p=\infty$. Moreover
$\sum_p\varrho(p)=2$. So the support of $\varrho$ is a finite nonempty
$\nu$-invariant set, a contradiction.

(c) Let $\Pi$ be the set of finite poles of $s$. For finite $p\neq0$,
$p\in\Pi$ if and only if $\nu(p)\in\Pi$. At $p=0$: if $c_1\in\Pi$ with pole
order $k_1$, the left side has a pole of order $t\,k_1$ at $0$, so $\psi's$
has one, and $0\in\Pi$. As in (a): if $c_1\notin\Pi$, then $\Pi=\emptyset$.
If $c_1\in\Pi$, then $0\in\Pi$, $|\Pi'|\ge t|\Pi'|$, $\Pi=\{0\}=\{c_1\}$ and
$a=0$, which is excluded. So $s$ is a polynomial, of degree $D$. Compare
degrees in $Y$: $t\,D$ on the left, at most $\max(t-1+D,t)$ on the right. So
$D\ge2$ is impossible. Let $s=s_0+s_1Y$. The coefficient of $Y^{t-1}$ gives
$s_0=0$, since $t\ge2$. The coefficients of $1$ and $Y^t$ give the two
equations. Eliminating $\tau(\ell)$ gives $t\,\ell=a_l/a-b_l/b$.

(d) Put $\theta=s\,\partial_Y$. The equation reads
$\psi^*(\theta^\tau)=\lambda_l(\theta+(\psi_l/\psi')\partial_Y)$. Here
$(\psi_l/\psi')\partial_Y$ is a regular vector field on $\PP^1$: it is the
pull-back of the infinitesimal Möbius map $\mathbf M_l\mathbf M^{-1}$. So the
set of poles of $\theta$ on $\PP^1$ is $\nu$-invariant, hence empty. So $s$
is a polynomial of degree at most $2$.
\end{proof}

\begin{proposition}[converse]\label{p7:prop:4.5}
In the situation of Theorem~\ref{p7:thm:4.3} assume (Conn), and let
$s\in\Lambda(Y)$ solve the equation of (FO$_l$). Then $y:=X_l-s(f)$
satisfies $\tau y=\lambda_l\psi'(f)\,y$, and $y$ is $0$ or transcendental
over $\Lambda(f)$. If $\lambda_l\cdot\lc(\psi'(f))\neq1$, then $y=0$, that
is, $X_l=s(f)$. For a unicritical fiber with the Taylor jet lift ($a_l=\delta
a$, $b_l=\delta b$), $\tau=\sigma^{-1}$ and $l=(1,0)$, one has $y=0$ without
any condition: $\delta f=\ell\,f$.
\end{proposition}

\begin{proof}
The equation for $y$ follows by subtraction. Suppose that $y\neq0$ is
algebraic over $\Lambda(f)$, with minimal polynomial $R=Y^e+\dots+r_0$. Then
$R^\tau(\lambda_l\psi'Y)=(\lambda_l\psi')^eR$, and $\tau r_0=(\lambda_l
\psi')^er_0$, against (R$_0$). The second statement is Lemma~\ref{p7:lem:Hlc}.
For the last statement, Proposition~\ref{p7:prop:4.4}(c) gives
$\tau(\ell)=d\,a_l/a$ with $a_l=\delta a$. This element has no terms of
negative exponent and a rational constant term. So the same holds for
$\ell$, and $h:=z^{\ell_0}\exp(\sum_{q>0}\ell_qz^q/q)\in\mathfrak P$ satisfies
$\delta h=\ell h$. For $g=f/h$ one has $\tau g=a'+b'g^t$ with $a'=a/\tau h$
and $b'=b\,h^t/\tau h$. Moreover $\delta a'/a'=\delta a/a-\tau(\ell)/d=0$ and
$\delta b'/b'=\delta b/b+t\ell-\tau(\ell)/d=0$. So $a',b'\in\C$, $g\in\C$ by
Lemma~\ref{p7:lem:1.7}(b), and $\delta f=\ell f$.
\end{proof}

\begin{proposition}[special fibers]\label{p7:prop:4.6}
Let $\Lambda\supset\mathcal Z$ be inversive and $f\in\mathfrak P$
transcendental over $\Lambda$.
\begin{enumerate}
\item[(a)] \emph{Affine fiber} $\psi=AY+B$, with jet lift $\mathbf AY+\mathbf
B$. Then (Conn) fails, with $r=0$. The jets satisfy
\[
\tau X_j=\lambda_j\Bigl(A\,X_j+\sum_{0<k\le j}C(j;k,j-k)\,A_kX_{j-k}+B_j
\Bigr).
\]
With any linear order extending the componentwise order they form an affine
tower over $\Lambda$, and Proposition~\ref{p7:prop:3.6} applies. They are
independent if no (S$_j$) has a polynomial solution. A polynomial solution
$s$ of (S$_j$) gives $X_j=s+y$ with $\tau y=\lambda_jA\,y$, and $y=0$ if
$\lambda_j\cdot\lc(A)\neq1$.
\item[(b)] \emph{Multiplicative or power fiber} $\tau f=b\,f^t$ ($t\ge1$),
with jet lift $\mathbf bY^t$. Then (Conn) fails, with $r=1/Y$. Let
$\mathbf L=\log(F/f)$, a jet without constant term, and $L_j=[\mathbf L]_j$.
Then $\Lambda(X_j:j\in I)=\Lambda(f,L_j:j\in I\setminus\{0\})$, and
\[
\tau L_j=\lambda_j\bigl(t\,L_j+[\log(\mathbf b/b)]_j\bigr).
\]
These are decoupled affine fibers over $\Lambda$. The function $f$ is
transcendental over $\Lambda(L_j:j\neq0)$. So the jets $X_j$ ($j\in I$) are
independent over $\Lambda$ if and only if the $L_j$ ($j\in I\setminus\{0\}$)
are. This is decided by Proposition~\ref{p7:prop:3.7}: a relation exists if
and only if for some $a\ge0$ a nontrivial $\C$-combination $\sum_i\gamma_i
\lambda_{(a,i)}[\log(\mathbf b/b)]_{(a,i)}$ equals $\tau h-t\kappa^ah$ with
$h\in\Lambda$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) This is \eqref{p7:eq:4.1} with $\psi^\natural$ linear.

(b) Write $F=f\exp(\mathbf L)$. Then $\tau F=\Theta(\mathbf b)\,\Theta(F)^t=
\Theta(\mathbf b)\,f^t\exp(t\Theta\mathbf L)$ and $\tau f=bf^t$. Take
logarithms. The $X_j$ are polynomials in $f$ and the $L_k$ with
$X_j=f\cdot(L_j+\cdots)$, and conversely. Let $M=\Lambda(L_j)$. It is an
inversive $\tau$-field on which $\tau$ acts by an affine substitution over
$\tau|_\Lambda$. Suppose that $f$ is algebraic over $M$ of degree $e$. Then
$\tau M(f)=M(f^t)$ has degree $e$ over $M$. So $M(f^t)=M(f)$, and $\tau$
commutes with the norm: $n:=\Norm_{M(f)/M}(f)$ satisfies $\tau n=b^en^t$.
Replace the $L_j$ by a maximal independent subfamily. The others are of the
form $\sum\gamma_kL_k+h$ by Proposition~\ref{p7:prop:3.7}, so $M$ is
unchanged. Then $M$ is a rational function field, and $\tau$ is a bijective
semilinear affine substitution of $\Lambda[L_\bullet]$. So $\tau$ permutes
the prime divisors $\pi$. Write $n=P/Q$ in lowest terms, each with one
top-degree coefficient equal to $1$. Let $t\ge2$. Then
$v_\pi(n)=v_{\tau\pi}(\tau n)=t\,v_{\tau\pi}(n)$, and $\tau$ permutes the
finite support of the divisor of $n$. Going round a cycle gives
$v_\pi(n)=t^kv_\pi(n)=0$, so $n\in\Lambda^\times$. Let $t=1$. Then $\tau
P=uP$ and $\tau Q=u'Q$ with $u,u'\in\C^\times$ (the top-degree
coefficients), so $P,Q\in\C$ by the claim in the proof of
Proposition~\ref{p7:prop:3.7}, and $n\in\Lambda^\times$. Now $g=f^e/n\in
\mathfrak P$ satisfies $\tau g=g^t$. Writing $g=\gamma z^q(1+u)$ and
comparing orders gives $u=0$. So $g\in\mathcal Z\subset\Lambda$ and
$f^e\in\Lambda$: $f$ is algebraic over $\Lambda$, a contradiction.
\end{proof}

In case (b) the invariant connection itself produces no algebraic relation
between $f$ and its first derivative: $X_l=L_l\,f$, with $L_l$ a new affine
fiber over $\Lambda$. What changes is the structure. The jets are an affine
tower over $\Lambda$ times $f$, and relations can occur at any order,
governed by a linear condition.

\subsection{Resonance in the $\delta$-direction}\label{p7:sec:7.4a}

Proposition~\ref{p7:prop:4.5} turns a first-order solution $s$ into the
relation $X_l=s(f)$ only under nonresonance. In the $\delta$-direction the
resonant case occurs for natural functions, the inverse Böttcher functions
among them. This subsection shows that resonance still leaves $f$, $\delta
f$, $\delta^2f$ independent. The idea is to remove $s$ by a change of
derivation, and to write the higher $\delta$-jets as a formal tower over the
field $\Lambda(f)$. In this tower the second-order quantity is a projective
connection, and all jets are independent unless the fiber carries an
invariant projective structure.

\emph{Setting.} Let $\Lambda\subset\mathfrak P$ be an inversive $\tau$-field
containing $\mathcal Z$ with \emph{$\delta\Lambda\subset\Lambda$}. Let
$\psi\in\Lambda(Y)$ with $\deg\psi\ge1$, and let $f\in\mathfrak P$ be
transcendental over $\Lambda$ with $\tau f=\psi(f)$. On $\mathfrak P$ one has
$\tau\delta=\kappa\cdot\delta\tau$, with $\kappa=d$ for $\tau=\sigma^{-1}$
and $\kappa=1/d$ for $\tau=\sigma$. Let $\delta\psi\in\Lambda(Y)$ be $\psi$
with $\delta$ applied to the coefficients. Then $\tau(\delta f)=\kappa\cdot
(\psi'(f)\,\delta f+(\delta\psi)(f))$. So the $\delta^kf$ form the jet
solution $X_{(k,0)}=\delta^kf$ of Definition~\ref{p7:def:4.1} for the Taylor
jet lift, with $\psi_l=\delta\psi$ and $\lambda_l=\kappa$ for $l=(1,0)$. Let
$F=\Lambda(f)\cong\Lambda(Y)$. On it $\tau$ is $\tilde\tau\colon r\mapsto
r^\tau\circ\psi$. Put $\kappa_0=\psi''/\psi'$ and $S_\psi=\kappa_0'-
\kappa_0^2/2$, the Schwarzian derivative of $\psi$. Consider the equations
\[
(\mathrm{FO}_\delta)\quad s\in\Lambda(Y),\ \ s^\tau\circ\psi=\kappa\cdot
(\psi'\,s+\delta\psi);\qquad
(\mathrm{Proj})\quad q\in\Lambda(Y),\ \ (q^\tau\circ\psi)\cdot\psi'^2=
q+S_\psi.
\]
(FO$_\delta$) is the equation of (FO$_{(1,0)}$) for the Taylor lift. A
solution $q$ of (Proj) is a \emph{$\tau$-invariant projective structure} on
the fiber.

\begin{thmwfoura}[resonance in the $\delta$-direction]\label{p7:thm:4.7}
Assume (Conn), and let $s$ solve (FO$_\delta$). Then $s$ is unique. Put
$y=\delta f-s(f)$.
\begin{enumerate}
\item[(a)] $\tau y=\kappa\psi'(f)\,y$, and $y=0$ or $y$ is transcendental
over $\Lambda(f)$. If $y=0$, all $\delta^kf$ lie in $\Lambda(f)$. If
$y\neq0$, then $\kappa\cdot\lc(\psi'(f))=1$ (resonance).
\item[(b)] Let $y\neq0$. Then \emph{$f$, $\delta f$, $\delta^2f$ are
algebraically independent over $\Lambda$}.
\item[(c)] Let $y\neq0$. If (Proj) has no solution, then \emph{$f$, $\delta
f$, $\delta^2f$, $\delta^3f,\dots$ are algebraically independent over
$\Lambda$}.
\end{enumerate}
\end{thmwfoura}

\begin{proof}
\emph{Uniqueness of $s$.} A difference $h$ of two solutions satisfies
$h^\tau\circ\psi=\kappa\psi'h$. So $h=0$ by (R$_0$)
(Lemma~\ref{p7:lem:4.2}). Part (a) is Proposition~\ref{p7:prop:4.5} and
Lemma~\ref{p7:lem:Hlc}. If $y=0$, then $\delta$ maps $\Lambda(f)$ into itself.

\emph{Step 1: the derivation $\tilde D$.} Let $\tilde D:=\delta+s\,\partial_Y$
on $\Lambda(Y)$, with $\delta$ acting on the coefficients. The maps
$r\mapsto\tilde\tau(\tilde Dr)$ and $r\mapsto\kappa\,\tilde D(\tilde\tau r)$
are both $\tilde\tau$-derivations of $\Lambda(Y)$, that is, additive maps
$\Delta$ with $\Delta(ab)=\tilde\tau(a)\Delta(b)+\Delta(a)\tilde\tau(b)$.
They agree on $\Lambda$, because $\tau\delta=\kappa\delta\tau$. They agree on
$Y$ by (FO$_\delta$): $\tilde\tau(s)=\kappa(\delta\psi+s\psi')=\kappa\tilde
D(\psi)$. So $\tilde\tau\tilde D=\kappa\tilde D\tilde\tau$. Differentiating
(FO$_\delta$) in $Y$ gives
\[
\tilde\tau(s')=\kappa\cdot(s'+\beta),\qquad \beta:=\kappa_0\,s+\delta\psi'/
\psi',\qquad\text{and}\qquad \tilde D(\psi')=\psi'\cdot\beta.
\]

\emph{Step 2: the formal tower.} Let $\mathcal R=\Lambda(Y)[Y_0,Y_0^{-1},Y_1,
Y_2,\dots]$. It carries four operators. The derivation $\partial$ is $0$
on $\Lambda$, with $\partial Y=1$ and $\partial Y_k=Y_{k+1}$. The derivation
$\hat D$ equals $\tilde D$ on $\Lambda(Y)$, with $\hat DY_0=s'Y_0$ and $\hat
DY_{k+1}=\partial\hat DY_k-s'Y_{k+1}$. The endomorphism $\hat\tau$ equals
$\tilde\tau$ on $\Lambda(Y)$, with $\hat\tau Y_0=\kappa\psi'Y_0$ and
$\hat\tau Y_{k+1}=\psi'^{-1}\cdot\partial(\hat\tau Y_k)$. Finally
$\hat\delta:=Y_0\partial+\hat D$. On $\mathcal R$ the following
identities hold:
\[
\text{(i) } [\hat D,\partial]=-s'\cdot\partial;\qquad \text{(ii) }
\hat\tau\partial=\psi'^{-1}\cdot\partial\hat\tau;\qquad \text{(iii) }
\hat\tau\hat D=\kappa\cdot\hat D\hat\tau.
\]
In each, both sides are derivations, respectively $\hat\tau$-derivations. So
it suffices to check them on generators. (i): on $\Lambda$ both sides vanish.
On $Y$: $\hat D(1)-\partial(s)=-s'$. On $Y_k$ it is the definition of $\hat
DY_{k+1}$. (ii): on $\Lambda$ both sides vanish. On $Y$:
$1=\psi'^{-1}\partial\psi$. On $Y_k$ it is the definition of $\hat\tau
Y_{k+1}$. (iii): on $\Lambda(Y)$ it is Step 1. On $Y_0$:
$\hat\tau(s'Y_0)=\kappa(s'+\beta)\cdot\kappa\psi'Y_0=\kappa\cdot\hat D(\kappa
\psi'Y_0)$. On $Y_{k+1}$ it follows by induction on $k$, using (ii), (i) and
$\hat D(\psi'^{-1})=-\beta\cdot\psi'^{-1}$:
\begin{align*}
\hat\tau\hat DY_{k+1}&=\psi'^{-1}\partial(\hat\tau\hat DY_k)-\kappa(s'+\beta)
\cdot\hat\tau Y_{k+1}=\kappa\psi'^{-1}\partial\hat D\hat\tau Y_k-\kappa(s'+
\beta)\cdot\hat\tau Y_{k+1},\\
\kappa\hat D\hat\tau Y_{k+1}&=\kappa\hat D(\psi'^{-1}\partial\hat\tau Y_k)=
\kappa\cdot\bigl(-\beta\cdot\hat\tau Y_{k+1}+\psi'^{-1}(\partial\hat D-
s'\partial)\hat\tau Y_k\bigr)\\
&=\kappa\psi'^{-1}\partial\hat D\hat\tau Y_k-\kappa(s'+\beta)\cdot\hat\tau
Y_{k+1}.
\end{align*}

\emph{Step 3: evaluation.} Let $y\neq0$. Then $\hat DY_k\in\Lambda(Y)[Y_0,
\dots,Y_k]$ for all $k$. Define the ring homomorphism
$\mathrm{ev}\colon\mathcal R\to\mathfrak P$ by $\mathrm{ev}=\mathrm{id}$ on
$\Lambda$, $Y\mapsto f$, $Y_0\mapsto y$, and recursively
$y_{k+1}:=\mathrm{ev}(Y_{k+1})=y^{-1}\cdot(\delta(y_k)-\mathrm{ev}(\hat DY_k))$
with $y_0=y$. Then the following hold.
\begin{itemize}
\item $\mathrm{ev}\circ\hat\delta=\delta\circ\mathrm{ev}$. Both sides are
derivations along $\mathrm{ev}$. They agree on $\Lambda$, on $Y$ (because
$y+s(f)=\delta f$), and on $Y_k$ (because $\hat\delta Y_k=Y_0Y_{k+1}+\hat
DY_k$, and by the definition of $y_{k+1}$).
\item $\mathrm{ev}\circ\hat\tau=\tau\circ\mathrm{ev}$. This is clear on
$\Lambda$ and $Y$, and on $Y_0$ it is (a). On $Y_{k+1}$ it follows by
induction, using $\tau\delta=\kappa\delta\tau$, (iii) and $\hat\delta-\hat
D=Y_0\partial$:
\begin{align*}
\tau(y_{k+1})&=(\kappa\psi'(f)y)^{-1}\cdot\bigl(\kappa\delta(\tau y_k)-
\mathrm{ev}(\hat\tau\hat DY_k)\bigr)=(\kappa\psi'(f)y)^{-1}\cdot\kappa\cdot
\mathrm{ev}\bigl((\hat\delta-\hat D)\hat\tau Y_k\bigr)\\
&=\mathrm{ev}(\psi'^{-1}\partial\hat\tau Y_k)=\mathrm{ev}(\hat\tau Y_{k+1}).
\end{align*}
\end{itemize}
Moreover $\hat\delta Y=Y_0+s$, and for $j\ge1$,
\[
\hat\delta^{j+1}Y=Y_0^j\,Y_j+(\text{a polynomial in }Y_0,\dots,Y_{j-1}
\text{ over }\Lambda(Y)).
\]
So
\[
\Lambda(f,\delta f,\dots,\delta^{j+1}f)=\Lambda(f,y_0,\dots,y_j)\qquad
\text{for all }j\ge0,
\]
with $y_1=\delta y/y-s'(f)$ and $y\,y_2=\delta y_1-s''(f)\,y$ (since $\hat
DY_1=s''Y_0$). The problem is thus the tower, free of $s$,
\[
\tau y_0=\kappa\psi'\cdot y_0,\qquad \tau y_1=\kappa\cdot(y_1+\kappa_0y_0),
\qquad \tau y_2=\kappa\psi'^{-1}\cdot(y_2+\kappa_0y_1+\kappa_0'y_0),\qquad
\dots,
\]
where $\psi'$, $\kappa_0$ and $\kappa_0'$ are evaluated at $f$.

\emph{Step 4: proof of (b).} By (a), $y_0$ is transcendental over $F$. The
element $v:=y_1/y_0$ satisfies $\tau v=\psi'^{-1}(v+\kappa_0)$. Suppose that
$v$ is algebraic over the $\tau$-field $F(y_0)$, with minimal polynomial $R$
of degree $e$. Then $\psi'^e\cdot R^\tau((T+\kappa_0)/\psi')$ is monic of
degree $e$ and vanishes at $v$, so it equals $R$. Comparing the coefficients
of $T^{e-1}$, the element $x:=-(\text{coefficient of }T^{e-1}\text{ in }R)/e
\in F(y_0)$ satisfies $\tau x=\psi'^{-1}(x+\kappa_0)$. Write
$x=y_0^{-a}\cdot P/Q$ with $P,Q\in F[y_0]$ coprime and prime to $y_0$, and $Q$
monic of degree $k$. The map $\tau$ sends $F[y_0]$ into itself
($y_0\mapsto\kappa\psi'y_0$) and preserves degrees, coprimality and the
property of being prime to $y_0$. So $\tau Q$ divides $Q$ up to a unit,
$\tau Q=(\kappa\psi')^k\cdot Q$, and the constant term $c_0\neq0$ of $Q$
satisfies $\tau c_0=(\kappa\psi')^k\cdot c_0$ with $c_0\in F^\times$. By
(R$_0$), $k=0$. So $x=\sum_ix_iy_0^i$ is a Laurent polynomial with $x_i\in F$.
For $i\neq0$ the coefficient of $y_0^i$ gives $\tau x_i=\kappa^{-i}
\psi'^{-i-1}\cdot x_i$. By (R$_0$), $x_i=0$ unless $i=-1$. For $i=-1$, $\tau
x_{-1}=\kappa\cdot x_{-1}$ gives $x_{-1}=0$ by Lemma~\ref{p7:lem:C}, since
$\kappa\neq1$. So $x=x_0\in F$, and the coefficient of $y_0^0$ reads
$\tau(x_0)\cdot\psi'=x_0+\kappa_0$. This is excluded by (Conn). (The
coefficients $x_i$ with $i\neq0$ have been shown to vanish as well, although
the coefficient of $y_0^0$ alone already contradicts (Conn).) Hence $f$,
$y_0$, $y_1$ are independent over $\Lambda$, and so are $f$, $\delta f$,
$\delta^2f$.

\emph{Step 5: the projective connection.} In $\mathcal R$ put
$\mathcal Q_0=(Y_0Y_2-Y_1^2/2)/Y_0^2$ and $\mathcal Q_k=\partial^k\mathcal
Q_0$. The formulas for $\hat\tau Y_0$, $\hat\tau Y_1$, $\hat\tau Y_2$ give
\[
\hat\tau(Y_0Y_2-Y_1^2/2)=\kappa^2\cdot(Y_0Y_2-Y_1^2/2+S_\psi\cdot Y_0^2),
\qquad\text{so}\qquad \hat\tau\mathcal Q_0=\psi'^{-2}\cdot(\mathcal
Q_0+S_\psi).
\]
By (ii), with $R_0=S_\psi$ and $R_k=\partial R_{k-1}-(k+1)\cdot\kappa_0\cdot
(\mathcal Q_{k-1}+R_{k-1})$,
\[
\hat\tau\mathcal Q_k=\psi'^{-(k+2)}\cdot(\mathcal Q_k+R_k),
\]
where $R_k\in\Lambda(Y)[\mathcal Q_0,\dots,\mathcal Q_{k-1}]$ has degree at
most $1$ and $\mathcal Q_{k-1}$-coefficient $-c_k\cdot\kappa_0$ with
$c_k=k(k+3)/2$ (indeed $c_k=c_{k-1}+k+1$ and $c_0=0$). Also $\mathcal
Q_k=Y_{k+2}/Y_0$ plus an element of $\Lambda(Y)[Y_0^{\pm1},Y_1,\dots,Y_{k+1}]$.
Let $Q_k=\mathrm{ev}(\mathcal Q_k)$. Then $Q_0,Q_1,\dots$ is an affine tower
over the $\tau$-field $F$ in the sense of Definition~\ref{p7:def:3.5}
(indexed from $0$), with $A_k=\psi'^{-(k+2)}$, and
$F(y_0,\dots,y_{k+2})=F(y_0,y_1,Q_0,\dots,Q_k)$. Definition~\ref{p7:def:3.5}
and Proposition~\ref{p7:prop:3.6} are used here over $F$, which is a
$\tau$-field but not inversive. Their proofs use only that $\tau$ is an
injective endomorphism. The statement (S$_0$) of this tower, that there is
no $x\in F$ with $\tau x=\psi'^{-2}(x+S_\psi)$, says that (Proj) has no
solution.

\emph{Step 6: proof of (c).} Assume that (Proj) has no solution, that is,
(S$_0$). Suppose that (S$_0$), \dots, (S$_{k-1}$) hold for some $k\ge1$, and
put $E_m=F(Q_0,\dots,Q_m)$ and $E_{-1}=F$. By
Proposition~\ref{p7:prop:3.6}(a), the $Q_i$ with $i<k$ are independent over
$F$. Moreover, for $m<k$, a solution in $E_m$ of an affine equation $\tau
x=A\cdot x+B$ with $A\in F^\times$ and $B\in F[Q_0,\dots,Q_m]$ is a
polynomial in $Q_0,\dots,Q_m$ with $\deg_{Q_m}x\le\deg_{Q_m}B+1$.
\begin{itemize}
\item[(R$'$)] \emph{If $r\in E_m^\times$ with $m<k$, $\mu\in\C^\times$,
$n\in\Z$ and $\tau r=\mu\psi'^n\cdot r$, then $n=0$ and $r\in\C$.} By
Proposition~\ref{p7:prop:3.6}(a) applied to $r$ and to $1/r$, both are
polynomials in the $Q_i$, so $r\in F^\times$. Then apply (R$_0$) and
Lemma~\ref{p7:lem:C}.
\item[(Conn$'$)] \emph{There is no $r\in E_m$ with $m<k$ and $\tau
r=\psi'^{-1}(r+\kappa_0)$.} By Proposition~\ref{p7:prop:3.6}(a),
$r=r_1Q_m+r_0$ with $r_i\in F[Q_0,\dots,Q_{m-1}]$. The coefficient of $Q_m$
gives $\tau r_1=\psi'^{m+1}\cdot r_1$, so $r_1=0$ by (R$'$). Descend to $F$,
where the statement is (Conn).
\item[(S$_k$)] Let $x\in F[Q_0,\dots,Q_{k-1}]$ with $\tau x=\psi'^{-(k+2)}
(x+R_k)$. By Proposition~\ref{p7:prop:3.6}(a), $\deg_{Q_{k-1}}x\le2$, so
$x=x_2Q_{k-1}^2+x_1Q_{k-1}+x_0$. The coefficient of $Q_{k-1}^2$ gives $\tau
x_2=\psi'^k\cdot x_2$, so $x_2=0$ by (R$'$). The coefficient of $Q_{k-1}$
gives $\tau(x_1)\cdot\psi'^{-(k+1)}=\psi'^{-(k+2)}\cdot(x_1-c_k\kappa_0)$. So
$r=-x_1/c_k\in E_{k-2}$ satisfies $\tau r=\psi'^{-1}(r+\kappa_0)$, against
(Conn$'$).
\end{itemize}
So (S$_k$) holds for all $k$, the $Q_k$ are independent over $F$, and (R$'$)
and (Conn$'$) hold on $E_\infty=\bigcup E_m$. The element $y_0$ is
transcendental over $E_\infty$: the constant term $r_0\neq0$ of a minimal
polynomial of degree $e$ would satisfy $\tau r_0=(\kappa\psi')^e\cdot r_0$,
against (R$'$). The element $v=y_1/y_0$ is transcendental over
$E_\infty(y_0)$, by the argument of Step 4 with $F$ replaced by $E_\infty$
and (R$_0$), (Conn) replaced by (R$'$), (Conn$'$). Indeed the denominator has
degree $0$ by (R$'$). For $i\neq0$, $\tau x_i=\kappa^{-i}\psi'^{-i-1}x_i$
gives $x_i=0$ by (R$'$) unless $i=-1$, and $x_{-1}=0$ by Lemma~\ref{p7:lem:C}.
So $x=x_0\in E_\infty$, against (Conn$'$). Hence $f,y_0,y_1,Q_0,Q_1,\dots$
are independent over $\Lambda$, and by Steps 3 and 5 so are $f,\delta
f,\delta^2f,\dots$.
\end{proof}

\begin{remark}[the case of an invariant projective structure: a conditional
statement]\label{p7:rem:4.8}
In the situation of Theorem~\ref{p7:thm:4.7} let $y\neq0$, and suppose that
$q$ solves (Proj). Then $\Lambda(f,\delta^kf:k\ge0)=\Lambda(f,\delta
f,\delta^2f)$ has transcendence degree exactly $3$ over $\Lambda$, and with
$y_1=\delta y/y-s'(f)$,
\[
\delta y_1-s''(f)\cdot y-y_1^2/2-q(f)\cdot y^2=0,
\]
a relation of order $3$ in $f$.

\emph{Proof.} The element $W:=y_0^2\cdot(Q_0-q(f))$ satisfies $\tau
W=\kappa^2W$. So $W=0$ by Lemma~\ref{p7:lem:C}, since $\kappa^2\neq1$. Hence
$Q_0=q(f)$, which is the displayed relation, because $y\,y_2=\delta
y_1-s''(f)\,y$. By (ii) on $\Lambda(Y)$, the derivatives $q^{(k)}=\partial^kq$
satisfy $\tilde\tau q^{(k)}=\psi'^{-(k+2)}\cdot(q^{(k)}+R_k(q,\dots,
q^{(k-1)}))$. This is the recursion of Step 5 with $\mathcal Q_i$ replaced
by $q^{(i)}$. By induction on $k$, $W_k:=Q_k-q^{(k)}(f)$ satisfies $\tau
W_k=\psi'^{-(k+2)}\cdot W_k$. Indeed $W_i=0$ for $i<k$ gives
$R_k(Q_0,\dots,Q_{k-1})=R_k(q,\dots,q^{(k-1)})(f)$. So $y_0^{k+2}\cdot W_k$ is
multiplied by $\kappa^{k+2}$ under $\tau$, and it vanishes by
Lemma~\ref{p7:lem:C}. So all $Q_k$ lie in $F$, all $y_k$ lie in
$F(y_0,y_1)$, and Theorem~\ref{p7:thm:4.7}(b) gives transcendence degree
$3$. \qed

So, under (Conn) and with a solution $s$ of (FO$_\delta$), the $\delta$-jets
are independent if and only if $y\neq0$ and (Proj) has no solution.
\emph{No fiber is known for which the hypotheses of this remark hold}, that
is, a solution of (Proj) together with (Conn), a solution of (FO$_\delta$)
and $y\neq0$. (Proj) is solvable for power fibers ($q=-1/(2Y^2)$), which
violate (Conn), and for Möbius fibers ($q=0$, since $S_\psi=0$). So the
candidates are Möbius fibers with (Conn), a quadratic solution $s$ of
(FO$_\delta$) and $\delta f\neq s(f)$. For these the relation would read
$\delta y_1-s''(f)\cdot y-y_1^2/2=0$: $f$, $\delta f$, $\delta^2f$
independent and $\delta^3f$ algebraic over them. An attempt to construct one
with $s$ a constant vector field forces an algebraic solution $f$. Whether
the case occurs is open (Section~\ref{p11:sec:open}). The remark is used
nowhere.
\end{remark}

\begin{corollary}[no invariant projective structure on unicritical
fibers]\label{p7:cor:4.9}
Let $\Lambda\supset\mathcal Z$ be inversive, $\psi=a+bY^t$ with $t\ge2$ and
$a\neq0$, and $f\in\mathfrak P$ transcendental over $\Lambda$ with $\tau
f=\psi(f)$. Then (Proj) has no solution. So, if $\delta\Lambda\subset
\Lambda$, (FO$_\delta$) has a solution $s$ and $\delta f\neq s(f)$, all
$\delta$-jets of $f$ are algebraically independent over $\Lambda$.
\end{corollary}

\begin{proof}
Here $\kappa_0=(t-1)/Y$ and $S_\psi=-(t^2-1)/(2Y^2)$. Let $q$ solve (Proj),
and let $\Pi$ be the set of finite poles of $q$. For finite $p\neq0$, the
order at $p$ of the left side is $\ord_{\nu(p)}(q)$, and $S_\psi$ is regular.
So $p\in\Pi$ if and only if $\nu(p)\in\Pi$. For $q_0\in\Pi$ with $q_0\neq
c_1$, the $t$ points of $\nu^{-1}(q_0)$ are finite, nonzero and distinct. So
$|\Pi\setminus\{0\}|\ge t\cdot|\Pi\setminus\{c_1\}|$. If $c_1\notin\Pi$, then
$\Pi=\emptyset$. Then the left side has order at least $2(t-1)>0$ at $0$, and
the right side has a pole of order $2$, a contradiction. If $c_1\in\Pi$ and
$0\in\Pi$, then $\Pi=\{0\}=\{c_1\}$ and $a=0$, a contradiction. Let
$c_1\in\Pi$ and $0\notin\Pi$. Then $|\Pi|\le t/(t-1)$. If $|\Pi|=1$, then
$\nu(c_1)=c_1=\nu(0)$, so $c_1=0$, a contradiction. If $|\Pi|=2$, then $t=2$
and $\Pi=\{c_1,c'\}=\nu^{-1}(c')$ with $c'=-c_1=\nu(c_1)$. This is the
Chebyshev fiber, for which $f\in\Lambda$ (Lemma~\ref{p7:lem:1.7}(a)), a
contradiction. For the last statement, (Conn) holds by
Proposition~\ref{p7:prop:4.4}(a), and Theorem~\ref{p7:thm:4.7}(c) applies.
\end{proof}

The main example of resonance is the inverse Böttcher function.

\begin{thmwfoura}[the inverse Böttcher function]\label{p7:thm:4.10}
Let $\tau=\sigma$, $\Lambda=\mathcal Z$, and $P=a'+b'Y^d$ with
$a',b'\in\C$ and $b'\neq0$. The fiber degree is $t=d$. Consider the
solutions $g\in\mathfrak P$ of $g(z^d)=P(g(z))$.
\begin{enumerate}
\item[(a)] If $a'=0$, the solutions are $0$ and $c\,z^m$ with $m\in\Q$ and
$b'c^{d-1}=1$. All lie in $\mathcal Z$. If $d=2$ and $a'b'=-2$ (the
Chebyshev fiber), every solution lies in $\mathcal Z$
(Lemma~\ref{p7:lem:1.7}(a)).
\item[(b)] Let $a'\neq0$. The solutions are the constants $g_0=P(g_0)$ and,
for every $m\in\Q_{>0}$ and every $c$ with $b'c^{d-1}=1$, exactly one series
with a pole, $g=c\,z^{-m}\,H(z^m)$. Here $H\in\C[[x]]$ is the solution of
$H(x^d)=H(x)^d+(a'/c)\,x^d$ with $H(0)=1$. For $m=1$ this is the inverse
Böttcher function of $P$ at $\infty$, in the variable $1/z$. Let $g$ be a
solution with $g\notin\mathcal Z$. Then (Conn) holds and (Proj) has no
solution. (FO$_\delta$) has the unique solution $s=0$, because $\delta P=0$.
Moreover $y=\delta g\neq0$, and the resonance $\kappa\cdot\lc(P'(g))=
d^{-1}\cdot d\,b'c^{d-1}=1$ holds. Hence \emph{$z,g,\delta g,\delta^2g,
\delta^3g,\dots$ are algebraically independent over $\C$}. The first-order
relation $\delta g=s(g)$ that Proposition~\ref{p7:prop:4.5} gives under
nonresonance is false here.
\item[(b$'$)] Let $a'\neq0$. A solution $g$ with a pole lies in $\mathcal Z$
only if $d=2$ and $a'b'=-2$. So for $a'\neq0$ and $(d,a'b')\neq(2,-2)$,
\emph{every nonconstant solution, the inverse Böttcher
function among them, has all its $\delta$-jets algebraically independent, together with
$z$, over $\C$}.
\item[(c)] In the family $P_c=a'+c+b'Y^d$ with $a'\neq0$, the $c$-direction
is not resonant: $\ell=1/(d\,a')$ has $\tau(\ell)\,a'=1/d\neq1=\lambda_l\,
a_l$. So the equation of (FO$_{(0,1)}$) has no solution
(Proposition~\ref{p7:prop:4.4}(c)).
\end{enumerate}
\end{thmwfoura}

\begin{proof}
Let $q=\ord g$ for a solution $g\neq0$. If $q<0$, the leading terms give
$c=b'c^d$. The case $q>0$ is impossible for $a'\neq0$. Let $q=0$ and
$a'\neq0$. Then $g=g_0+u$ with $P(g_0)=g_0\neq0$, so $P'(g_0)\neq0$. If
$u\neq0$, then $d\,\ord u=\ord(\sigma u)=\ord(P(g_0+u)-P(g_0))=\ord u$,
which is impossible. Let $q<0$, and write $g=c\,z^{-m}(1+u)$ with $\ord
u>0$. The equation reads $1+\sigma u=(1+u)^d+(a'/c)\,z^{dm}$. The series
$H(z^m)-1$ is a solution $u$. Two solutions $u_1\neq u_2$ would give
$\sigma(u_1-u_2)=(1+u_1)^d-(1+u_2)^d$, of order $\ord(u_1-u_2)$ on the right
and $d\,\ord(u_1-u_2)$ on the left. The series $H$ exists and is unique: the
coefficient of $x^k$ gives $d\,H_k=H_{k/d}-[k=d]\,a'/c-(\text{terms in }H_j,
j<k)$.

(a) For $a'=0$ and $g=c\,z^q(1+u)$, the equation $1+\sigma u=(1+u)^d$ forces
$u=0$.

(b) A solution $g\notin\mathcal Z$ is transcendental over the base
$\mathcal Z$ (Proposition~\ref{p7:prop:2.1}), and the fiber is unicritical
with $a=a'\neq0$. Apply Proposition~\ref{p7:prop:4.4}(a) and
Corollary~\ref{p7:cor:4.9}. The function $s=0$ solves (FO$_\delta$) because
$\delta P=0$. The solution $g$ has a pole, so $\delta g\neq0$. Then apply
Theorem~\ref{p7:thm:4.7}(c), and Remark~\ref{p7:rem:3.2} for independence
over $\C$ together with $z$.

(c) Apply Proposition~\ref{p7:prop:4.4}(c) with $a_l=1$, $b_l=0$ and $t=d$.

(b$'$) Let $g=c\,z^{-m}H(z^m)\in\mathcal Z$. The substitution $z\mapsto
z^{1/m}$ is an automorphism of $\mathfrak P$ preserving $\mathcal Z$. So
$H\in\C[[x]]\cap\mathcal Z=\C(x)$ (Remark~\ref{p7:rem:3.2}), and
$R(x):=c\,x^{-1}H(x)\in\C(x)$ satisfies $R(x^d)=P(R(x))$ with $R\sim c/x$ at
$0$. Let $D=\deg R\ge1$, let $e(x)$ be the ramification index of $R$ at $x$,
and let $s_d\colon x\mapsto x^d$.

(1) \emph{Poles.} Let $S=R^{-1}(\infty)$. Then $S=(P\circ R)^{-1}(\infty)=
s_d^{-1}(S)$, so $S\subset\{0,\infty\}$, and the ramification of $R$ over
$\infty$ is $D-|S|\ge D-2$.

(2) \emph{Symmetry.} For $\zeta^d=1$, $P(R(\zeta x))=R(x^d)=P(R(x))$. So
$R(\zeta x)^d=R(x)^d$, and $R(\zeta x)/R(x)$ is a constant in $\mu_d$. By the
behavior at $0$ it equals $\zeta^{-1}$: $R(\zeta x)=\zeta^{-1}R(x)$.

(3) \emph{The fiber over $a'$.} Let $A=R^{-1}(0)$. Then $A\subset\C^\times$,
because $0$ is a pole and $R(\infty)=0$ would give $0=P(0)=a'$. Moreover
$\sum_{w\in A}e(w)=D$. For $w\in A$, comparing the local degrees of $R\circ
s_d$ and $P\circ R$ at $w$ gives $e(w^d)=d\,e(w)$, and $R(w^d)=P(0)=a'$. Let
$Z_1=\{w^d:w\in A\}\subset R^{-1}(a')$. Each $u\in Z_1$ has at most $d$
preimages in $A$, all with $e(w)=e(u)/d$. So $D\ge\sum_{u\in Z_1}e(u)\ge
\sum_{w\in A}e(w)=D$. Hence $R^{-1}(a')=Z_1$, $e\ge d$ on $Z_1$, $|Z_1|\le
D/d$, and the ramification of $R$ over $a'$ is $D-|Z_1|\ge D(1-1/d)$.

(4) \emph{Counting.} By (2), the fibers over the $d$ distinct values
$\zeta^ia'$ are the sets $\zeta^{-i}Z_1$, with the same ramification. The
Riemann--Hurwitz formula for $R$ gives
$2D-2\ge d\cdot(D-|Z_1|)+(D-2)\ge(d-1)\cdot D+D-2$. So $(d-2)\cdot D\le0$, and
$d=2$, with equality throughout. So $e=2$ on $Z_1$, and the
finite critical values of $R$ are among $a'$ and $-a'$.

(5) Let $u\in Z_1$. Then $R(u)=a'\neq0$ is not a critical point of $P$, so
$e(u^2)=e(u)=2$, and $R(u^2)=P(a')$ is a finite critical value of $R$. So
$P(a')=\pm a'$. The equality $P(a')=a'$ gives $b'a'^2=0$, which is excluded.
So $a'+b'a'^2=-a'$, that is, $a'b'=-2$.

The last statement of (b$'$) is (b).
\end{proof}

\begin{remark}[a numerical check]\label{p7:rem:4.10-check}
The following check is numerical and is not used in any proof. Put
$h=z\,g/c$, so that $h(z^d)=(a'/c)\,z^d+h^d$ and $h(0)=1$. With exact series
modulo a prime, the $56$ monomials of degree at most $3$ in
$(z,h,\delta h,\delta^2h,\delta^3h)$ have rank $56$ for
$(d,a'/c)=(2,1)$, $(3,1)$, $(2,5)$, $(3,-7)$, $(4,1)$, at two truncations.
With $\delta^4h$ added, the rank is $84$ of $84$ at degree at most $3$. The
Chebyshev control ($d=2$, $a'/c=-2$, $h=1+z^2$) drops to rank $5$ of $21$ at
degree at most $2$. The identity $\hat\tau\mathcal Q_0=\psi'^{-2}(\mathcal
Q_0+S_\psi)$ of Step 5 of the proof of Theorem~\ref{p7:thm:4.7} was checked
on this example to $60$ coefficients, for $d=2,3$.
\end{remark}

The last statement of this section is the converse of
Proposition~\ref{p7:prop:3.6}(b) in the resonant case.

\begin{proposition}[converse of the affine tower lemma without
nonresonance]\label{p7:prop:4.11}
In the situation of Proposition~\ref{p7:prop:3.6}(b), that is, with
(S$_1$), \dots, (S$_m$) and $\tau y=A\,y+B$, $A\in\Lambda^\times$,
$B\in\Lambda[x_1,\dots,x_m]$, suppose that a polynomial
$s\in\Lambda[x_1,\dots,x_m]$ with $\tau s=A\,s+B$ exists, and put $h=y-s$, so
that $\tau h=A\,h$. Then $y$ is algebraic over $E_m$ if and only if $h$ is
algebraic over $\Lambda$, if and only if $h^e\in\Lambda$ for some $e\ge1$.
When $\Lambda$ is a base, this holds if and only if $h\in\Lambda$. Without
nonresonance, $h\neq0$ can be transcendental. Examples are $\Lambda=
\mathcal Z$, $m=0$, $\tau=\sigma$, $A=(1-z)^{-1}$, $B=0$, $s=0$ and
$y=h=\prod_k(1-z^{d^k})$ (Example~\ref{p7:ex:2.12}(2)), and
Theorem~\ref{p7:thm:4.10}(b).
\end{proposition}

\begin{proof}
Let $h\neq0$ be algebraic over $E_m$, with minimal polynomial of degree $e$
and constant term $r_0\neq0$. Then $\tau r_0=A^e\,r_0$. By
Proposition~\ref{p7:prop:3.6}(a), $r_0$ and $1/r_0$ are polynomials in
$x_1,\dots,x_m$, so $r_0\in\Lambda^\times$. Then $\tau(h^e/r_0)=h^e/r_0$, so
$h^e/r_0\in\C$ by Lemma~\ref{p7:lem:C}, and $h^e\in\Lambda$. Conversely, if
$h^e\in\Lambda$, then $y=s+h$ is algebraic over $E_m$. If $\Lambda$ is a base
and $h$ is algebraic over $\Lambda$, then $h\in\Lambda$ by
Proposition~\ref{p7:prop:2.1}, applied to the fiber $A\,Y$.
\end{proof}

\begin{remark}[what this section does not cover]\label{p7:rem:4.11-scope}
Three questions are left open (Section~\ref{p11:sec:open}). The first is
mixed jets $\delta^a\partial_c^if$ when the $\delta$-direction is resonant
($y\neq0$). There the statement (G$_{I,l}$) in the proof of
Theorem~\ref{p7:thm:4.3} is false for the resonant direction, since
$g=\delta y/y$ solves it, and that induction has not been redone. The second
is resonance in the parameter direction ($\lambda_l=1$,
$\lc(\psi'(f))=1$). There no derivation on $\Lambda$ plays the role of
$\delta$ in Step 1 of the proof of Theorem~\ref{p7:thm:4.7}. The third is
whether the case of Remark~\ref{p7:rem:4.8} occurs.
\end{remark}
\section{Independence of functions: the families}\label{p7:sec:7.5}

This section proves hypothesis (Ind) for the towers to which the main theorems are applied in the rest of the paper.
Over $p=z^d$ most of the proofs are applications of the criterion of Section~\ref{p7:sec:7.0}.
For each family one checks the finitely many conditions of the results listed in Section~\ref{p7:sec:7.0} and of Theorem~\ref{p7:thm:B}.
Three families are not triangular towers: the H\'enon-type tower, the mixed example and the coupled quadratic system.
For the first two the proof excludes transcendence degree~$0$ by growth along the real axis, and transcendence degree~$1$ by a count of pole orders at a place at infinity of a plane curve.
This method also works over a transformation $p$ other than $z^d$.
The coupled system is treated through its symmetries.

The families are the following.
\begin{enumerate}
\item The function $U=\sum_{k\ge0}z^{d^k}$ and its jets $\delta^aU$ (Proposition~\ref{p7:prop:5.1}). They generate the base $\Lambda_U$ over which most other families are built. They enter Theorems~\ref{p8:thm:8.1}, \ref{p8:thm:8.2}, \ref{p8:thm:8.3}, the inputs of Section~\ref{p9:sec:9.0} and Theorem~\ref{p10:thm:10.30}.
\item The function $W$ defined by $W=U+(\sigma W)^t$, with all mixed derivatives $\delta^a\partial_c^iW_c|_{c=0}$ (Propositions~\ref{p7:prop:5.2} and~\ref{p7:prop:5.3}, with the identity~\eqref{p7:eq:W1.2}). They enter Theorem~\ref{p8:thm:8.1}, Section~\ref{p9:sec:9.0}, Theorem~\ref{p10:thm:10.30} and Proposition~\ref{p12:prop:A.2}.
\item The jets of $G=z+G(z^d)^t$ (Proposition~\ref{p7:prop:5.5}). They enter Theorem~\ref{p8:thm:8.1}, Section~\ref{p9:sec:9.0} and Theorem~\ref{p10:thm:10.30}.
\item The M\"obius fiber $K$ given by $K(1+\sigma K)=U$, with all its jets in $z$ and in a parameter (Proposition~\ref{p7:prop:5.4}, proved in Section~\ref{p7:sec:7.5.4a}). It enters Theorems~\ref{p8:thm:8.2} and~\ref{p10:thm:10.27}.
\item The affine fiber $V=1+U\cdot\sigma V$ (Proposition~\ref{p7:prop:7.5.9}). It enters Theorem~\ref{p8:thm:8.3}.
\item The H\'enon-type tower $F(z)=z+F(z^d)^2+F(z^{d^2})$ (Proposition~\ref{p7:prop:5.6}, with two proofs). It enters Theorems~\ref{p8:thm:8.4} and~\ref{p10:thm:10.25}. Lemma~\ref{p7:lem:H} on pole orders is also used in Section~\ref{p8:sec:8.6}.
\item The mixed example~\eqref{p7:eq:H5.1}, with root degree~$2$ and forward degree~$2$ (Proposition~\ref{p7:prop:H5.2}). It enters Theorems~\ref{p8:thm:8.5} and~\ref{p10:thm:10.28}.
\item The coupled quadratic system~\eqref{p7:eq:N6.1}, which is triangular in no order of the coordinates (Proposition~\ref{p7:prop:7.5.8}). It enters Theorem~\ref{p8:thm:8.6}.
\item Independence over a general $p$ (Section~\ref{p7:sec:7.6}). This concerns Proposition~\ref{p8:prop:6.3}, Remark~\ref{p8:rem:6.5} and Theorems~\ref{p8:thm:8.7}, \ref{p8:thm:8.8}.
\end{enumerate}

\subsection*{Notation}
Throughout this section $d\ge2$, $\sigma$ is the substitution $g(z)\mapsto g(z^d)$, and $\delta=z\,d/dz$.
The Puiseux field $\Puis=\bigcup_n\C((z^{1/n}))$, the field $\Zalg=\bigcup_n\C(z^{1/n})$, bases, the operator $\tau\in\{\sigma,\sigma^{-1}\}$ and jet solutions are as in Section~\ref{p7:sec:7.0}.
Put
\[
U=\sum_{k\ge0}z^{d^k},\qquad U_a=\delta^aU,\qquad\text{so that}\qquad U_a=z+d^a\cdot\sigma U_a .
\]
Let $t\ge2$.
The series $W_c\in\Z_{\ge0}[[z,c]]$ is the unique solution without constant term of
\[
W_c=U+c+(\sigma W_c)^t ,
\]
where $\sigma$ acts on $z$ only.
It exists and is unique because the coefficient of $z^ic^j$ on the right involves only coefficients of lower index, since $W_c$ has no constant term and $t\ge2$.
Put $W=W_0$ and $V_i=\partial_c^iW_c|_{c=0}$.
The series $G\in z\Z_{\ge0}[[z]]$ is the solution of $G=z+(\sigma G)^t$.
The series $K_c$ is defined in Lemma~\ref{p7:lem:K1.1}, the series $F$ in Lemma~\ref{p7:lem:H4.1}, the pair $(A,B)$ of the mixed example in~\eqref{p7:eq:H5.1} and the pair $(A,B)$ of the coupled system in~\eqref{p7:eq:N6.1}.
Unless stated otherwise $\tau=\sigma^{-1}$.
Then $\tau U_a=z^{1/d}+d^aU_a$.

\subsection{The jets of \texorpdfstring{$U$}{U}}\label{p7:sec:5.1}

The functions $U_a$ are the simplest fibers of the section.
They are affine, with constant multipliers, and the decoupled case of the affine theory decides them completely.

\begin{proposition}\label{p7:prop:5.1}
Let $d\ge2$.
\begin{enumerate}
\item[(a)] For every $m\ge0$ the functions $z,U_0,\dots,U_m$ are algebraically independent over $\C$.
\item[(b)] Let $B\subset\N$ be finite and $a\notin B$. There is no $s\in\C(z)(U_b:b\in B)$ with $s=z+d^a\cdot\sigma s$. This statement is called $(S_B)$.
\item[(c)] The field $\Lambda_U:=\Zalg(U_a:a\ge0)$ is a base.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) With $\tau=\sigma^{-1}$ the $U_a$ satisfy $\tau U_a=d^aU_a+z^{1/d}$.
So they are decoupled affine fibers over the base $\Zalg$, with pairwise distinct multipliers $d^a$ and the inhomogeneous terms $c_a=z^{1/d}$.
By Proposition~\ref{p7:prop:3.7} they are algebraically dependent over $\Zalg$ if and only if, for some $a$, there is $h\in\Zalg$ with $\tau h-d^ah=z^{1/d}$.
Write $h=R(z^{1/n})$ with $R$ a rational function, and put $s=z^{1/(nd)}$.
The equation reads
\[
R(s)-d^aR(s^d)=s^n .
\]
A pole $p\notin\{0,\infty\}$ of $R$ gives poles of $R(s^d)$, hence of $R$, at all $d$-th roots of $p$.
Repeating this gives infinitely many poles.
So $R=\sum r_ks^k$ is a Laurent polynomial, and
\[
r_k=d^a\,r_{k/d}+[k=n],
\]
where $r_{k/d}:=0$ if $d\nmid k$.
Suppose that $r_k\ne0$ for some $k\ne0$, and let $k$ be such an index with least $|k|$.
Then $r_{k/d}=0$, so $k=n$.
But then $r_{dn}=d^ar_n\ne0$, $r_{d^2n}\ne0$, and so on.
This gives infinitely many nonzero terms.
If $r_k=0$ for all $k\ne0$, the identity at $k=n$ fails.
So no $h$ exists, and $U_0,\dots,U_m$ are algebraically independent over $\Zalg$.
Since $\Zalg$ is algebraic over $\C(z)$, the functions $z,U_0,\dots,U_m$ are algebraically independent over $\C$.

(b) Suppose such an $s$ exists.
Then $U_a-s=d^a\cdot\sigma(U_a-s)$.
By Lemma~\ref{p7:lem:C}, $U_a-s\in\C$.
So $U_a$ is algebraic over $\C(z)(U_b:b\in B)$, against~(a).

(c) Put $\Lambda_{(a)}:=\Zalg(U_0,\dots,U_a)$ and $\Lambda_{(-1)}:=\Zalg$.
Each step $\tau y=d^ay+z^{1/d}$ over $\Lambda_{(a-1)}$ is a M\"obius fiber with the invariant point $\infty$.
It is of affine type.
Indeed, a second invariant point would be a point $p\in\Lambda_{(a-1)}$ with $\tau p=d^ap+z^{1/d}$, by Lemma~\ref{p7:lem:2.4}(a).
Then $\tau(U_a-p)=d^a(U_a-p)$, so $U_a-p\in\C$ by Lemma~\ref{p7:lem:C}, against~(a).
By~(a) and Theorem~\ref{p7:thm:B}(a), $U_a$ does not lie in the $\tau$-closure of $\Lambda_{(a-1)}$.
By Theorem~\ref{p7:thm:B}(b), inductively in $a$, each $\Lambda_{(a)}=\Lambda_{(a-1)}(U_a)$ is a base.
The field $\Lambda_U$ is the union of the increasing chain of the $\Lambda_{(a)}$.
It is $\tau$-closed by Lemma~\ref{p7:lem:1.4}, and so it is a base.
\end{proof}

\subsection{The function \texorpdfstring{$W$}{W}}\label{p7:sec:5.2}

The first nonlinear fiber is $W$.
Over $\Lambda_U$ it is unicritical with nonzero constant term, and a valuation shows that it does not lie in the base.

\begin{proposition}\label{p7:prop:5.2}
Let $d,t\ge2$.
Then $W\notin\Lambda_U$.
For every $m\ge0$, $W$ is transcendental over $\C(z,U_0,\dots,U_m)$.
The fiber of $W$ over $\Lambda_U$ is generic, and $\Lambda_U\langle W\rangle$ is a base.
\end{proposition}

\begin{proof}
The equation $W=U+(\sigma W)^t$ reads $\tau W=\tau U+W^t$.
This is a unicritical fiber over $\Lambda_U$ with $a=\tau U=z^{1/d}+U\ne0$ and $b=1$.
Let $v$ be minus the total degree in the $U_a$ on $\Lambda_U=\Zalg(U_a:a\ge0)$.
The field $\Lambda_U$ is a rational function field over $\Zalg$ in the $U_a$ by Proposition~\ref{p7:prop:5.1}(a).
The operator $\tau$ acts on the $U_a$ by an invertible affine substitution, so $v\circ\tau=v$.
Moreover $v(a)=-1$, $v(b)=0$, and $t\nmid1$.
By Lemma~\ref{p7:lem:3.3}, $W\notin\Lambda_U$.
By Theorem~\ref{p7:thm:B}(a), with Proposition~\ref{p7:prop:2.1} over the base $\Lambda_U$, the function $W$ is transcendental over $\Lambda_U$, hence over $\C(z,U_0,\dots,U_m)$ for every $m$.
Since $a\ne0$, the fiber is not of type~(P).
By Theorem~\ref{p7:thm:2.5}, $\Lambda_U\langle W\rangle$ is a base.
\end{proof}

\subsection{The mixed derivatives of \texorpdfstring{$W$}{W}}\label{p7:sec:5.3}

The mixed derivatives of $W_c$ in $z$ and in the parameter $c$ are coded by jets.
The next paragraphs set up the identity that makes them a jet solution of the fiber of $W$.

\subsubsection{The jet identity}\label{p7:sec:7.5.3a}

\paragraph{Jets.}
For a finite down-closed $I\ne\emptyset$ in $\N^2$ let $\mathfrak a_I\subset\C[\varepsilon,c]$ be the span of the monomials $\varepsilon^ac^i$ with $(a,i)\notin I$.
It is an ideal, and $\Jet_I=\C[\varepsilon,c]/\mathfrak a_I$ is a local algebra of dimension $|I|$ with nilpotent maximal ideal.
A jet with coefficients in a commutative $\Q$-algebra $A$ is an element
\[
g=\sum_{(a,i)\in I}g_{a,i}\,\frac{\varepsilon^ac^i}{a!\,i!}\in\Jet_I\otimes A .
\]
Write $[g]_{a,i}=g_{a,i}$.
Let $S$ be the algebra automorphism $\varepsilon\mapsto d\varepsilon$, $c\mapsto c$ of $\Jet_I$.
So $[Sg]_{a,i}=d^ag_{a,i}$.
If $g_{0,0}=1$ and $\beta\in\Q$, then $g^\beta$ is the binomial series in the nilpotent element $g-1$.
It satisfies $g^\beta g^{\beta'}=g^{\beta+\beta'}$ and $(g^\beta)^p=g^{\beta p}$ for integers $p$.
For a derivation $D$ of $A$, applied coefficientwise, $D(g^\beta)=\beta\,g^{\beta-1}\,Dg$.

\paragraph{The transport.}
Put
\[
X=\sum_{(a,i)\in I}X_{a,i}\,\frac{\varepsilon^ac^i}{a!\,i!},\qquad u=\sum_aU_a\,\frac{\varepsilon^a}{a!},
\]
jets with coefficients in $\C[[z]]$, where $X_{a,i}=\delta^a\partial_c^iW_c|_{c=0}$.
By Taylor's formula $f(ze^\varepsilon)=\sum_a\delta^af\cdot\varepsilon^a/a!$, and since $\delta$ and $\partial_c$ commute, $X$ and $u$ are the images in $\Jet_I\otimes\C[[z]]$ of the series $W_c(ze^\varepsilon)$ and $U(ze^\varepsilon)$.
Substituting $z\mapsto ze^\varepsilon$ in $W_c=U+c+(\sigma W_c)^t$ gives $W_c(ze^\varepsilon)=U(ze^\varepsilon)+c+W_c(z^de^{d\varepsilon})^t$, that is,
\begin{equation}\label{p7:eq:W1.1}
X=u+c+(S\sigma X)^t\qquad\text{in }\Jet_I\otimes\C[[z]].
\end{equation}
Here $\sigma$ acts on the coefficients, and $c$ denotes the class of $c$, which is zero if $(0,1)\notin I$.
In coordinates, for $Y\in\Jet_I\otimes A$ put $\Phi_u(Y)=u+c+(SY)^t$.
Then
\begin{equation}\label{p7:eq:W1.2}
\begin{aligned}
[\Phi_u(Y)]_{0,0}&=u_0+Y_{0,0}^t,\\
[\Phi_u(Y)]_{a,i}&=r_{a,i}+d^a\,t\,Y_{0,0}^{t-1}\,Y_{a,i}+B_{a,i}\qquad\text{for }(a,i)\ne(0,0),
\end{aligned}
\end{equation}
with $r_{a,0}=u_a$, $r_{0,1}=1$ and $r_{a,i}=0$ otherwise.
Here $B_{a,i}$ is an integer polynomial in the $Y_{a',i'}$ with $(a',i')\le(a,i)$ componentwise and $(a',i')\ne(a,i)$.
Indeed, the coefficient of $\varepsilon^ac^i$ in a product of $t$ jets is a sum of products of $t$ coefficients whose indices add up to $(a,i)$.
In each such product either one index is $(a,i)$ and the others are $(0,0)$, or all indices are strictly smaller than $(a,i)$.

\begin{proposition}\label{p7:prop:5.3}
Let $d,t\ge2$.
The functions $z$, $\delta^aU$ and $\delta^a\partial_c^iW_c|_{c=0}$, for all $a,i\ge0$, are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
Apply $\tau$ to the coefficients of~\eqref{p7:eq:W1.1} and then $S^{-1}$.
Since $S$ fixes $c$, this gives
\[
\tau X=\Theta(\mathbf a+X^t),\qquad \kappa=d,\qquad \mathbf a=S^{-1}\tau u+c\in\Jet_I\otimes\Lambda_U,\qquad \mathbf b=1 .
\]
Here $\Theta=S$ is the automorphism $\varepsilon\mapsto\kappa\varepsilon$ of Section~\ref{p7:sec:7.4}.
The coefficients are $[\mathbf a]_0=\tau U$, $a_{(1,0)}=d^{-1}\tau U_1$, $a_{(0,1)}=1$ and $b_l=0$.
So $X$ is a jet solution, in the sense of~\eqref{p7:eq:4.1}, for the generic unicritical fiber of Proposition~\ref{p7:prop:5.2}.
Condition (Conn) holds by Proposition~\ref{p7:prop:4.4}(a).
For (FO$_l$) use Proposition~\ref{p7:prop:4.4}(c).
A solution would give $\ell\in\Lambda_U$ with $\tau(\ell)\cdot b=\lambda_l(t\cdot b\cdot\ell+b_l)$.
With $b=1$ and $b_l=0$ this is $\tau\ell=\lambda_lt\cdot\ell$, and $\lambda_lt\in\{dt,t\}$ is not $1$.
Hence $\ell=0$ by Lemma~\ref{p7:lem:C}.
Then $\tau(\ell)\cdot a=\lambda_la_l$ gives $a_l=0$.
But $a_{(1,0)}=\tau U_1/d\ne0$ and $a_{(0,1)}=1$.
So both conditions (FO$_{(1,0)}$) and (FO$_{(0,1)}$) hold.
The function $W$ is transcendental over $\Lambda_U$ by Proposition~\ref{p7:prop:5.2} and Proposition~\ref{p7:prop:2.1}.
Theorem~\ref{p7:thm:4.3} shows that the $X_{a,i}$ are algebraically independent over $\Lambda_U$.
Together with Proposition~\ref{p7:prop:5.1}(a) this gives the statement.
\end{proof}

The proof uses three facts about the fiber: its constant term $a$ is nonzero, $W$ is transcendental, and the first-order jets $a_l$ of the constant term are nonzero.

\subsection{The jets of \texorpdfstring{$G$}{G}}\label{p7:sec:5.5}

The function $G$ is the same kind of fiber as $W$, over the smaller base $\Zalg$.
Only jets in $z$ occur.

\begin{proposition}\label{p7:prop:5.5}
For all $d,t\ge2$ the functions $z,G,\delta G,\delta^2G,\dots$ are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
The equation $G=z+(\sigma G)^t$ reads $\tau G=z^{1/d}+G^t$.
This is a unicritical fiber over the base $\Zalg$ with $a=z^{1/d}\ne0$ and $b=1$.

First, $G\notin\Zalg$.
Otherwise, by the remark on independence over $\C$ in Section~\ref{p7:sec:7.3}, $G$ would be a rational function $R\in\C(z)$ with $R(z)=z+R(z^d)^t$.
Poles of $R$ outside $\{0,\infty\}$ propagate to all $d$-th roots, so $R$ is a Laurent polynomial.
Since $G\in\C[[z]]$, it is a polynomial.
Its degree $D\ge1$ would satisfy $D=dtD$, which is impossible.
So $G$ is transcendental over $\C(z)$, by Proposition~\ref{p7:prop:2.1} transcendental over $\Zalg$, and its fiber is generic because $a\ne0$.

Only jets in $\varepsilon$ occur.
The jet lift is $\mathbf a+Y^t$ with $\mathbf a=z^{1/d}e^{\varepsilon/d}$, so $a_{(1,0)}=z^{1/d}/d$ and $b=1$.
Condition (Conn) holds by Proposition~\ref{p7:prop:4.4}(a).
For (FO$_{(1,0)}$), Proposition~\ref{p7:prop:4.4}(c) says that it fails if and only if $\ell=a_l/(ta)=1/(dt)$ satisfies $\tau(\ell)\cdot a=\lambda_la_l$.
But $\tau(\ell)\cdot a=z^{1/d}/(dt)$, while $\lambda_la_l=z^{1/d}$.
So (FO$_{(1,0)}$) holds.
The index sets lie in $\N\times\{0\}$, so Theorem~\ref{p7:thm:4.3} needs only (Conn) and (FO$_{(1,0)}$).
It gives the algebraic independence of $G,\delta G,\delta^2G,\dots$ over $\Zalg$, and hence the statement.
\end{proof}

\begin{remark}\label{p7:rem:5.5}
A numerical rank computation for $(z,G,\delta G,\delta^2G)$, and for the same functions in the variant where the coefficient $b=1$ is replaced by $1+z$, found full rank.
This is a numerical check only, and it is not used in any proof.
\end{remark}

\subsection{The M\"obius fiber}\label{p7:sec:7.5.4a}\label{p7:sec:5.4}

The fiber $K$ has degree one.
For a M\"obius fiber the criterion asks for two inputs.
The first is that the fiber has no finite invariant set, the type (G0) of Section~\ref{p7:sec:7.1}.
The second is that the first-order equations (FO$_l$) have no solution.
For $K$ both reduce, through the $(z-1)$-adic valuation of $\C(z,U_0,\dots,U_m)$, to statements over the residue field, where $\sigma$ becomes an explicit automorphism.
In this subsection $\tau=\sigma$.
The letters $F$, $\Omega$ and $k_1$ are local to the subsection, and $K$ denotes the M\"obius fiber.

\paragraph{The equation.}
Consider
\begin{equation}\label{p7:eq:K0.1}
K_c\cdot(1+\sigma K_c)=U+c ,
\end{equation}
where $\sigma$ acts on $z$ only and $K_c\in(z,c)\cdot\Z[[z,c]]$.
Put $K=K_0$ and $K^{(i)}=\partial_c^iK_c|_{c=0}$.

\begin{lemma}\label{p7:lem:K1.1}
Equation~\eqref{p7:eq:K0.1} has exactly one solution in $\mathfrak n=(z,c)\cdot\Z[[z,c]]$.
For it, $K=K_0=z+\cdots$, so $K\ne0$.
\end{lemma}

\begin{proof}
For $f\in\mathfrak n$ put $\Theta(f)=(U+c)/(1+\sigma f)$.
It lies in $\mathfrak n$, by the geometric series and because $U+c\in\mathfrak n$.
If $f\equiv g\bmod\mathfrak n^r$, then $\sigma f\equiv\sigma g\bmod\mathfrak n^r$ and $\Theta(f)\equiv\Theta(g)\bmod\mathfrak n^{r+1}$.
So $\Theta$ has a unique fixed point.
\end{proof}

\paragraph{Jets.}
As in Section~\ref{p7:sec:7.5.3a}, for a finite down-closed $I\subset\N^2$ (componentwise order, $0=(0,0)\in I$) let $\Jet_I=\C[\varepsilon,c]/(\varepsilon^ac^i:(a,i)\notin I)$.
A jet with coefficients in $A$ is $g=\sum_{j\in I}g_j\,\varepsilon^ac^i/(a!\,i!)$ with $j=(a,i)$, and $[g]_j=g_j$.
The automorphism $S$ is $\varepsilon\mapsto d\varepsilon$, so $[Sg]_j=d^{a_j}g_j$.
Products are $[gh]_j=\sum_{k+l=j}C(j;k,l)\,g_kh_l$ with $C(j;k,l)=\binom{a_j}{a_k}\binom{i_j}{i_k}$.
Write $|j|=a_j+i_j$.
The basic indices are $l=(1,0)$ and $l=(0,1)$.

\paragraph{The transport.}
Let $X=\sum X_j\,\varepsilon^ac^i/(a!\,i!)$ and $u=\sum_aU_a\,\varepsilon^a/a!$ be the images of $K_c(ze^\varepsilon)$ and $U(ze^\varepsilon)$.
Substituting $z\mapsto ze^\varepsilon$ in~\eqref{p7:eq:K0.1} gives
\begin{equation}\label{p7:eq:K1.1}
X\cdot(1+S\sigma X)=u+c\qquad\text{in }\Jet_I\otimes\C[[z]].
\end{equation}
Put $r_{(a,0)}=U_a$, $r_{(0,1)}=1$ and $r_j=0$ otherwise.
In coordinates~\eqref{p7:eq:K1.1} reads
\begin{equation}\label{p7:eq:K1.2}
X_j\cdot(1+\sigma K)+{\sum}'\,C(j;k,l)\cdot X_k\cdot d^{a_l}\cdot\sigma X_l+d^{a_j}\cdot K\cdot\sigma X_j=r_j ,
\end{equation}
where $\sum'$ runs over $k+l=j$ with $k\ne0$ and $l\ne0$.
For $j=0$ this is $K(1+\sigma K)=U$.
Since $K\ne0$, $1+\sigma K=U/K$, and~\eqref{p7:eq:K1.2} becomes
\begin{equation}\label{p7:eq:K1.3}
\begin{gathered}
\sigma K=\frac UK-1,\qquad X_j=\alpha_j+\beta_j\cdot\sigma X_j,\qquad \beta_j=d^{a_j}\beta,\quad \beta=-\frac{K^2}U,\\
\alpha_j=\frac KU\Bigl(r_j-{\sum}'\,C(j;k,l)\,X_k\,d^{a_l}\,\sigma X_l\Bigr).
\end{gathered}
\end{equation}
For a basic $l$, $\alpha_l=\iota_l\cdot K/U$ with $\iota_{(1,0)}=U_1$ and $\iota_{(0,1)}=1$.

\paragraph{Fields.}
Fix $m$ and put $F=F_m=\C(z,U_0,\dots,U_m)\subset\C((z))$.
By Proposition~\ref{p7:prop:5.1}(a), $z,U_0,\dots,U_m$ are algebraically independent, so $F$ is a rational function field.
It satisfies $\sigma F\subset F$, with $\sigma U_a=(U_a-z)/d^a$.
Extend $\sigma$ to the algebraically closed field $\Puis$ by $z^{1/n}\mapsto z^{d/n}$.
Let $\Omega$ be the algebraic closure of $F$ in $\Puis$.
Then $\sigma\Omega\subset\Omega$.
Lemma~\ref{p7:lem:C} holds for $\tau=\sigma$: if $g\in\Puis$, $\lambda\in\C^\times$ and $g=\lambda\cdot\sigma g$, then $g\in\C$, and $g=0$ unless $\lambda=1$.

\subsubsection*{Absence of finite invariant sets}

\paragraph{The valuation.}
Let $v_1$ be the $(z-1)$-adic valuation of $F=\C(U_0,\dots,U_m)(z)$.
Let $O_1$ be its valuation ring and $k_1=\C(u_0,\dots,u_m)$ its residue field, where $u_a$ is the class of $U_a$.
The map $\sigma$ sends $\C[z,U_0,\dots,U_m]$ into itself, and $\sigma(z-1)=(z-1)\cdot\varepsilon$ with $\varepsilon\equiv d\bmod(z-1)$.
For $f\in\C[z,U]$ not divisible by $z-1$ the class of $\sigma f$ is $f(1,T(u))\ne0$, where
\[
T(u_0,u_1,\dots,u_m)=\Bigl(u_0-1,\ \frac{u_1-1}d,\ \dots,\ \frac{u_m-1}{d^m}\Bigr).
\]
So $v_1\circ\sigma=v_1$ and $\sigma O_1\subset O_1$, and $\sigma$ induces on $k_1$ the automorphism $T^*\colon f\mapsto f\circ T$.
With $\tilde u_a=u_a+1/(d^a-1)$ for $a\ge1$ one has $T^*u_0=u_0-1$ and $T^*\tilde u_a=d^{-a}\tilde u_a$.
Put $k_0=\C(\tilde u_1,\dots,\tilde u_m)$ and $\theta=T^*|_{k_0}$.
Then $k_1=k_0(u_0)$.

\begin{lemma}\label{p7:lem:K2.2}
If $g\in k_0$, $N$ is a nonzero integer and $g-\theta^Ng=c\in\C$, then $c=0$.
\end{lemma}

\begin{proof}
The field $k_0$ embeds in the iterated Laurent series field $\C((\tilde u_1))\cdots((\tilde u_m))$, compatibly with $\theta$, which multiplies each monomial by a scalar.
The coefficient of $\tilde u^0$ in $g-\theta^Ng$ is $0$.
\end{proof}

\begin{lemma}\label{p7:lem:K2.3}
If $h\in\C[u_0,\tilde u]$ is irreducible and $h\circ T^N=c\cdot h$ with $N\ge1$ and $c\in\C^\times$, then $h\in\C[\tilde u]$.
\end{lemma}

\begin{proof}
Write $h=\sum_{k\le p}h_k(\tilde u)\,u_0^k$ with $h_p\ne0$.
Then $h\circ T^N=\sum\theta^N(h_k)\cdot(u_0-N)^k$.
In degree $p$ this gives $\theta^Nh_p=c\cdot h_p$.
In degree $p-1$ it gives $\theta^Nh_{p-1}-pN\cdot\theta^Nh_p=c\cdot h_{p-1}$.
Take a monomial $\tilde u^\gamma$ of $h_p$.
The map $\theta^N$ multiplies it by a scalar $e_\gamma$, and $e_\gamma=c$.
The coefficients of $\tilde u^\gamma$ in the second identity give $e_\gamma h_{p-1,\gamma}-pN\,e_\gamma h_{p,\gamma}=c\,h_{p-1,\gamma}$.
So $pN\,c\,h_{p,\gamma}=0$, and $p=0$.
\end{proof}

The next lemma is the core of the argument.
It is purely algebraic: $F$ is treated as the abstract rational function field $\C(z,U_0,\dots,U_m)$, $v_1$ is defined on it algebraically, and no analytic behavior of $U$ at $z=1$ is used.

\begin{lemma}[reduced chain lemma]\label{p7:lem:K2.4}
There is no system $(n';l_t,\bar\sigma_t,r_t)_{t\in\Z/n'}$ with $n'\ge1$, where $l_t$ is a finite extension field of $k_1$, $\bar\sigma_t\colon l_{t+1}\to l_t$ is a field isomorphism extending $T^*$, and $r_t\in\PP^1(l_t)$, such that
\[
\bar\sigma_t(r_{t+1})=\frac{u_0}{r_t}-1\qquad\text{for all }t,
\]
with the conventions $u_0/0-1=\infty$ and $u_0/\infty-1=-1$.
\end{lemma}

\begin{proof}
\emph{Step 1: $l_t=k_t(u_0)$, where $k_t$ is the algebraic closure of $k_0$ in $l_t$.}
Call an irreducible $h\in\C[u]$ ramified in $l_t$ if the discrete valuation ring $\C[u]_{(h)}$ has an extension to $l_t$ with ramification index greater than $1$.
The set $D_t$ of these $h$, up to scalars, is finite.
Since $\bar\sigma_t$ is an isomorphism over $T^*$, $h\in D_{t+1}$ if and only if $h\circ T\in D_t$.
Going round the cycle, $h\mapsto h\circ T^{n'}$ permutes the finite set $D_0$.
So each $h\in D_0$ satisfies $h\circ T^N=c\cdot h$ for some $N\ge1$, and $h\in\C[\tilde u]$ by Lemma~\ref{p7:lem:K2.3}.
The same holds for every $D_t$.
The places of the function field $k_0(u_0)/k_0$ other than $\infty$ are the irreducible $h\in\C[u]$ of positive degree in $u_0$, with the same valuation rings.
So $l_t/k_0(u_0)$ is unramified at all finite places.
So is $l_t/k_t(u_0)$, since ramification indices multiply.
The field $l_t$ is a function field of one variable with exact constant field $k_t$, of some genus $g\ge0$.
Put $N_t=[l_t:k_t(u_0)]$.
The Riemann--Hurwitz formula in characteristic $0$ \cite[Theorem~3.4.13]{Stichtenoth09} gives $2g-2=-2N_t+\deg\mathrm{Diff}$, where $\mathrm{Diff}$ is supported above $\infty$ and $\deg\mathrm{Diff}=\sum_{Q\mid\infty}(e_Q-1)\deg Q\le N_t-1$.
So $-2\le-N_t-1$, and $N_t=1$.
Consequently $\bar\sigma_t$ maps $k_{t+1}$ isomorphically onto $k_t$, extending $\theta$, and maps $u_0$ to $u_0-1$.
It preserves degrees in $u_0$ and maps leading coefficients to leading coefficients.

\emph{Step 2: the degree chain.}
Let $b_t=\deg_{u_0}r_t\in\Z\cup\{\pm\infty\}$, with $\deg0=-\infty$ and $\deg\infty=+\infty$.
When $b_t$ is finite, let $c_t\in k_t^\times$ be the leading coefficient, so that $r_t=c_tu_0^{b_t}(1+O(1/u_0))$.
The relation is $r_t=u_0/(1+\bar\sigma_tr_{t+1})$.
Hence:
\begin{enumerate}
\item[(i)] if $b_{t+1}\ge2$ or $b_{t+1}=+\infty$, then $b_t=1-b_{t+1}<0$.
\item[(ii)] if $b_{t+1}=1$, then $b_t=0$ and $c_t=1/\bar\sigma(c_{t+1})$.
\item[(iii)] if $b_{t+1}<0$, then $b_t=1$ and $c_t=1$.
\item[(iv)] if $b_{t+1}=0$ and $c_{t+1}\ne-1$, then $b_t=1$ and $c_t=1/(1+\bar\sigma c_{t+1})$.
\item[(v)] if $b_{t+1}=0$ and $c_{t+1}=-1$, then $b_t\ge2$ or $b_t=+\infty$.
\end{enumerate}
Suppose that some $b_t\notin\{0,1\}$.
By~(i) some $b_j$ is negative.
Going backwards from $j$: $b_{j-1}=1$ and $c_{j-1}=1$ by~(iii), $b_{j-2}=0$ and $c_{j-2}=1$ by~(ii), $b_{j-3}=1$ and $c_{j-3}=1/2$ by~(iv), $b_{j-4}=0$ and $c_{j-4}=2$, and so on.
The degrees alternate between $1$ and $0$ with $c=1/q$ and $c=q$ for $q=1,2,3,\dots$, since rational constants are fixed by $\bar\sigma$.
Case~(v) never occurs, and no $b$ is negative again.
This contradicts periodicity.
So all $b_t$ lie in $\{0,1\}$.
By~(ii) and~(iv) they alternate, and $n'$ is even.
For $b_{t+2}=0$ one gets $c_t=1/\bar\sigma(c_{t+1})=1+\bar\sigma\bar\sigma(c_{t+2})$.
Going round the cycle, $c_t=n'/2+\Theta(c_t)$, where $\Theta$ is an automorphism of $k_t$ extending $\theta^{n'}$.
Take the trace to $k_0$.
The element $g=\mathrm{Tr}(c_t)$ satisfies $g-\theta^{n'}g=[k_t:k_0]\cdot n'/2\ne0$, against Lemma~\ref{p7:lem:K2.2}.
\end{proof}

\begin{proposition}[no invariant finite set]\label{p7:prop:K2.5}
Let $\mu(x)=U/x-1$ on $\PP^1(\Omega)$.
There is no finite nonempty $P\subset\PP^1(\Omega)$ with $\mu(P)=\sigma(P)$.
Likewise, for every automorphism $\bar\sigma$ of an algebraic closure $\bar k_1$ of $k_1$ extending $T^*$, there is no finite nonempty $\bar P\subset\PP^1(\bar k_1)$ with $\bar\mu(\bar P)=\bar\sigma(\bar P)$, where $\bar\mu(x)=u_0/x-1$.
\end{proposition}

This property is called (A$^*$) below.

\begin{proof}
Let $P$ be such a set.
The map $\pi=\sigma^{-1}\circ\mu$ is a bijection of $P$.
Take a cycle $p_0,p_1,\dots,p_n=p_0$ with $\sigma(p_{t+1})=\mu(p_t)$.
The field $L=F(P)$ is a finite extension of $F$ with $\sigma L=\sigma F(\mu(P))\subset L$.
The set of extensions of $v_1$ to $L$ is finite, and $w\mapsto w\circ\sigma$ maps it to itself because $v_1\circ\sigma=v_1$.
So there is $w_0$ with $w_0\circ\sigma^N=w_0$ for some $N\ge1$.
Put $w_t=w_0\circ\sigma^t$ and let $l_t$ be the residue field of $w_t$, a finite extension of $k_1$.
The map $\sigma$ sends the valuation ring of $w_{t+1}$ into that of $w_t$.
So it induces an embedding $\bar\sigma_t\colon l_{t+1}\to l_t$ extending $T^*$.
Then $[l_{t+1}:k_1]\le[l_t:k_1]$.
Since the sequence is periodic, with period $nN$, all these degrees are equal and the $\bar\sigma_t$ are isomorphisms.
Let $r_t\in\PP^1(l_t)$ be the reduction of $p_t$ at $w_t$.
Reduction commutes with $\sigma$, that is, $\mathrm{red}_t(\sigma p)=\bar\sigma_t(\mathrm{red}_{t+1}p)$.
It also commutes with $\mu$, whose matrix $\left(\begin{smallmatrix}-1&U\\1&0\end{smallmatrix}\right)$ has entries in $O_1$ and determinant $-U$, a unit.
So $\bar\sigma_t(r_{t+1})=u_0/r_t-1$, with period $nN$.
This contradicts Lemma~\ref{p7:lem:K2.4}.

For $\bar P$: the field $l=k_1(\bar P)$ is finite over $k_1$ with $\bar\sigma l\subset l$, hence $\bar\sigma l=l$.
A cycle of $\bar P$ gives a system as in Lemma~\ref{p7:lem:K2.4} with all $l_t=l$.
\end{proof}

\begin{corollary}\label{p7:cor:K2.6}
For every $d\ge2$ and $m\ge0$, $K$ is transcendental over $\C(z,U_0,\dots,U_m)$.
\end{corollary}

\begin{proof}
Otherwise $P=\{K\}\subset\PP^1(\Omega)$ satisfies $\mu(P)=\sigma(P)$ by~\eqref{p7:eq:K1.3}, against Proposition~\ref{p7:prop:K2.5}.
\end{proof}

\subsubsection*{Tensors and connections}

In the rest of this subsection a \emph{base datum} is one of $(F,\sigma,w=U,\Omega)$ or $(k_1,T^*,w=u_0,\bar k_1)$, the latter with a chosen extension $\bar\sigma$.
For a base datum put $\mu(x)=w/x-1$ and $b=-x^2/w=1/\mu'(x)$.
Let $\sigma_0$ be the endomorphism of the rational function field in $x$ that extends $\sigma$ and satisfies $\sigma_0(x)=\mu(x)$.
So $\sigma_0r=r^\sigma\circ\mu$, where $r^\sigma$ is $r$ with $\sigma$ applied to the coefficients.
By Proposition~\ref{p7:prop:K2.5} both base data have property (A$^*$).

\begin{lemma}\label{p7:lem:K3.1}
For a nonzero rational function $r$ in $x$, $n\in\Z$ and $p\in\PP^1(\Omega)$ put $o_n(r;p)=\ord_pr$ for finite $p$ and $o_n(r;\infty)=\ord_\infty r+2n$.
Then $\sum_po_n(r;p)=2n$, $o_n(r^\sigma;\sigma q)=o_n(r;q)$, and
\[
o_n(b^n\cdot\sigma_0r;p)=o_n(r^\sigma;\mu(p))\qquad\text{for every }p\in\PP^1(\Omega).
\]
\end{lemma}

Here $o_n$ is the order of the tensor $r\cdot(\partial/\partial x)^{\otimes n}$.
The identity says that $b^n\sigma_0r\cdot\partial^n$ is the pull-back of $r^\sigma\cdot\partial^n$ by $\mu$.

\begin{proof}
For $p\ne0,\infty$: $\mu(p)$ is finite, $\mu-\mu(p)$ is a local parameter at $p$, and $b$ is a unit at $p$.
For $p=0$: $\mu(0)=\infty$, $1/\mu=x/(w-x)$ is a local parameter, and $\ord_0b^n=2n$.
So the order is $\ord_\infty r^\sigma+2n$.
For $p=\infty$: $\mu(\infty)=-1$, $\mu+1=w/x$ is a local parameter, and $\ord_\infty b^n=-2n$.
So $o_n=(-2n+\ord_{-1}r^\sigma)+2n$.
\end{proof}

\begin{corollary}\label{p7:cor:K3.2}
If $r$ is rational in $x$ over the base field, $\lambda\in\C^\times$, $n\ne0$ and $r=\lambda\cdot b^n\cdot\sigma_0r$, then $r=0$.
\end{corollary}

\begin{proof}
If $r\ne0$, the set $P=\{p:o_n(r;p)\ne0\}$ is finite and nonempty, since the sum is $2n\ne0$.
By Lemma~\ref{p7:lem:K3.1}, $p\in P$ if and only if $\mu(p)\in\sigma(P)$.
So $\mu(P)=\sigma(P)$, against (A$^*$).
\end{proof}

\begin{lemma}[no invariant affine connection]\label{p7:lem:K3.3}
There is no $r$ rational in $x$ over the base field with $r=2/x+b^{-1}\cdot\sigma_0r$.
\end{lemma}

\begin{proof}
Since $b^{-1}=\mu'$, the equation says $r\,dx=2\,dx/x+\mu^*(r^\sigma dx)$.
Residues are invariant under the automorphism $\mu$ of $\PP^1$.
Put $\rho(r;p)=\Res_p(r\,dx)$ for finite $p$ and $\rho(r;\infty)=\Res_\infty(r\,dx)+2$.
For $p\ne0,\infty$: $\rho(r;p)=\rho(r^\sigma;\mu(p))$.
For $p=0$: $\rho(r;0)=2+\Res_\infty(r^\sigma dx)=\rho(r^\sigma;\infty)$.
For $p=\infty$: $\rho(r;\infty)=(-2+\Res_{-1}(r^\sigma dx))+2=\rho(r^\sigma;-1)$.
Also $\rho(r^\sigma;\sigma q)=\sigma(\rho(r;q))$, and $\sum_p\rho(r;p)=2$.
So the support $P$ of $\rho(r;\cdot)$ is finite and nonempty, and $\mu(P)=\sigma(P)$, against (A$^*$).
\end{proof}

\subsubsection*{First order}

\begin{lemma}\label{p7:lem:K4.1}
Let $l$ be basic and let $s$ be rational in $x$ over $F$ with $s=a_l+b_l\cdot\sigma_0s$, where $a_l=\iota_lx/U$ and $b_l=d^{l_1}b$, $l_1$ the first coordinate of $l$.
Then $s$ is a polynomial in $x$ of degree at most $2$.
\end{lemma}

\begin{proof}
One has $o_1(a_l;p)\ge0$ for all $p$, the value at $\infty$ being $-1+2$.
Let $P=\{p:o_1(s;p)<0\}$.
By Lemma~\ref{p7:lem:K3.1}, $o_1(s-a_l;p)=o_1(s^\sigma;\mu(p))$.
If $p\in P$, then $o_1(s-a_l;p)=o_1(s;p)<0$, so $\mu(p)\in\sigma(P)$.
If $\mu(p)\in\sigma(P)$, then $o_1(s-a_l;p)<0$, so $o_1(s;p)<0$.
Hence $\mu(P)=\sigma(P)$, and $P=\emptyset$ by (A$^*$).
So $s$ has no finite pole and $\ord_\infty s\ge-2$.
\end{proof}

Write $s=a+b\cdot x+c\cdot x^2$ with $a,b,c\in F$.
The equation $s=\iota\cdot x/U+\lambda\cdot b(x)\cdot\sigma_0s$, with $\iota=\iota_l$ and $\lambda=d^{l_1}$, is equivalent, by comparing coefficients and using $\sigma_0x=(U-x)/x$, to
\begin{equation}\label{p7:eq:K4.1}
a=-\lambda\cdot U\cdot\sigma c,\qquad b=\frac\iota U-\lambda\cdot\sigma b+2\lambda\cdot\sigma c,\qquad c=-\frac\lambda U\cdot(\sigma a-\sigma b+\sigma c).
\end{equation}
Here the letter $b$ denotes the coefficient of $x$, and $b(x)=-x^2/U$ is the function of the base datum.

\begin{lemma}\label{p7:lem:K4.2}
The system~\eqref{p7:eq:K4.1} has no solution $(a,b,c)\in F^3$ for $(\iota,\lambda)=(1,1)$, nor, if $m\ge1$, for $(\iota,\lambda)=(U_1,d)$.
\end{lemma}

\begin{proof}
Let $v=\min(v_1(a),v_1(b),v_1(c))$.
The elements $U$ and $\iota$ of $O_1$ are units, with classes $u_0$ and $\bar\iota\in\{1,u_1\}$, and $\bar\iota\in k_0^\times$.

\emph{Case $v<0$.}
Write $(a,b,c)=(z-1)^v(a',b',c')$.
Since $\sigma((z-1)^vy)=(z-1)^v\varepsilon^v\sigma y$, dividing~\eqref{p7:eq:K4.1} by $(z-1)^v$ and reducing gives a nonzero $(\bar a,\bar b,\bar c)\in k_1^3$.
It solves~\eqref{p7:eq:K4.1} over the reduced base datum with $\iota$ replaced by $0$ and $\lambda$ by $\lambda'=\lambda d^v$.
Equivalently $\bar s=\bar a+\bar bx+\bar cx^2\ne0$ satisfies $\bar s=\lambda'\cdot b\cdot\sigma_0\bar s$ over $(k_1,T^*,u_0)$.
This is impossible by Corollary~\ref{p7:cor:K3.2} with $n=1$.

\emph{Case $v\ge0$.}
Reducing, $(\bar a,\bar b,\bar c)\in k_1^3=k_0(u_0)^3$ solves~\eqref{p7:eq:K4.1} with $U,\iota,\sigma$ replaced by $u_0,\bar\iota,\bar\sigma=T^*$.
For a monic irreducible $q\in k_0[u_0]$ let $\bar\sigma q=q^\theta(u_0-1)$.
Then $\ord_{\bar\sigma q}(\bar\sigma f)=\ord_qf$.
The $\bar\sigma^Nq$ for $N\in\Z$ are pairwise distinct.
Indeed, if $\bar\sigma^Nq=q$ with $N\ne0$, the coefficients of $u_0^{e-1}$, $e=\deg q$, give $q_1-\theta^Nq_1=-Ne$, against Lemma~\ref{p7:lem:K2.2}.
Let $q_0=u_0$ and let $\Pi$ be the finite set of $q$ at which one of $\bar a,\bar b,\bar c$ has a pole.
The system~\eqref{p7:eq:K4.1} gives $\Pi\subset\bar\sigma\Pi\cup\{q_0\}$.
Solving~\eqref{p7:eq:K4.1} in the form
\[
\bar\sigma\bar c=-\frac{\bar a}{\lambda u_0},\qquad \bar\sigma\bar b=\frac{\bar\iota/u_0-\bar b}\lambda+2\bar\sigma\bar c,\qquad \bar\sigma\bar a=-\frac{u_0\bar c}\lambda+\bar\sigma\bar b-\bar\sigma\bar c
\]
gives $\bar\sigma\Pi\subset\Pi\cup\{q_0\}$.
Suppose $q\in\Pi$.
The $\bar\sigma^kq$ ($k\ge0$) are distinct and $\Pi$ is finite.
So there is a largest $k$ with $q,\dots,\bar\sigma^kq\in\Pi$.
Then $\bar\sigma^{k+1}q\in(\Pi\cup\{q_0\})\setminus\Pi$, so $\bar\sigma^{k+1}q=q_0$, and $q'=\bar\sigma^{-1}q_0=u_0+1\in\Pi$.
From $\Pi\subset\bar\sigma\Pi\cup\{q_0\}$ and $u_0+1+i\ne q_0$ it follows that $u_0+2,u_0+3,\dots\in\Pi$.
These are infinitely many.
So $\Pi=\emptyset$ and $\bar a,\bar b,\bar c\in k_0[u_0]$.
But then the second equation gives $\bar\iota/u_0=\bar b+\lambda\bar\sigma\bar b-2\lambda\bar\sigma\bar c\in k_0[u_0]$, which is false.
\end{proof}

\begin{proposition}\label{p7:prop:K4.3}
For basic $l$ with first coordinate $l_1\le m$ there is no $s\in\mathbb E_{\{0\}}=F(x_0)$ with $s=a_l+b_l\cdot\sigma_0s$.
\end{proposition}

Here $x_0$ is the variable $x$ of the base datum, which stands for $K=X_0$.

\begin{proof}
By Lemma~\ref{p7:lem:K4.1} such an $s$ is a polynomial $a+bx+cx^2$ with $a,b,c\in F$.
Its coefficients solve~\eqref{p7:eq:K4.1} with $(\iota,\lambda)=(1,1)$ for $l=(0,1)$ and $(\iota,\lambda)=(U_1,d)$ for $l=(1,0)$.
This is excluded by Lemma~\ref{p7:lem:K4.2}.
\end{proof}

\subsubsection*{The independence theorem for the M\"obius fiber}

\begin{proposition}\label{p7:prop:5.4}
Let $d\ge2$.
The functions $z$, $\delta^aU$ and $\delta^a\partial_c^iK_c|_{c=0}$, for all $a,i\ge0$, are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
Take $\tau=\sigma$.
The fiber is $\sigma K=U/K-1$ over $\Lambda_U$, and the jets satisfy~\eqref{p7:eq:K1.3}.
This is~\eqref{p7:eq:4.1} with $\kappa=1/d$.
A finite subset of $\PP^1(\overline{\Lambda_U})$ lies in $\PP^1(\Omega)$ for the field $\Omega$ attached to some $m$.
So by Proposition~\ref{p7:prop:K2.5} the fiber has no finite invariant set: it is of type (G0).
By Corollary~\ref{p7:cor:K2.6}, $K$ is transcendental over every $\C(z,U_0,\dots,U_m)$. The field $\Lambda_U$ is algebraic over the union of these fields, so $K$ is transcendental over $\Lambda_U$, in particular $K\notin\Lambda_U$.
By Theorem~\ref{p7:thm:2.5}, applied to a fiber of type (G0), $\Lambda_U(K)$ is a base.
Condition (Conn) holds by Proposition~\ref{p7:prop:4.4}(b).

For (FO$_l$), Proposition~\ref{p7:prop:4.4}(d) shows that a solution $s$ is a quadratic polynomial.
A descent from $\Lambda_U$ to $\C(z,U_0,\dots,U_m)$ reduces the question to Lemma~\ref{p7:lem:K4.2}.
Suppose a quadratic $s$ solves (FO$_l$) with coefficients in $\C(z^{1/n},U_0,\dots,U_m)$.
Then $s=(s^\sigma\circ\psi/\lambda_l-\psi_l)/\psi'$ has coefficients in $\C(z^{1/n'},U_0,\dots,U_m)$ with $n'=n/\gcd(n,d)$.
So one may assume $\gcd(n,d)=1$.
The automorphisms $g_\zeta\colon z^{1/n}\mapsto\zeta z^{1/n}$, for $\zeta^n=1$, fix the $U_a$ and satisfy $g_\zeta\circ\sigma=\sigma\circ g_{\zeta^d}$.
The map $\zeta\mapsto\zeta^d$ permutes $\mu_n$.
So the average of the $g_\zeta s$ is a solution with coefficients in $\C(z,U_0,\dots,U_m)$.
Lemma~\ref{p7:lem:K4.2} excludes this.

Theorem~\ref{p7:thm:4.3} now gives the algebraic independence over $\Lambda_U$ of all $\delta^a\partial_c^iK_c|_{c=0}$.
With Proposition~\ref{p7:prop:5.1}(a) this is the statement.
\end{proof}

The M\"obius fibers excluded by (G0) are decided by other results of Section~\ref{p7:sec:7.0}.
For affine fibers the jets form an affine tower over $\Lambda$, and for multiplicative fibers the logarithmic jets do (Proposition~\ref{p7:prop:4.6}).
Pairs are decided by Theorem~\ref{p7:thm:2.7}(a) and~(d).
The following examples show that for these fibers relations do occur.

\begin{example}\label{p7:ex:5.4}
(1) Let $d=2$ and $Y=U+2Y(z^2)$.
This fiber is affine, with constant multiplier $2=d$, over $\Zalg(U)$.
Proposition~\ref{p7:prop:3.7} gives the relation from $h=-U$: $Y-2U_1+U\in\C$.
For the fiber $Y=U+2\cdot\sigma Y$ with $d=3$ the multipliers $2$ and $3$ differ.
A numerical rank computation (rank $15$ of $15$) finds no relation in that case.
It is a numerical check only and is not used in any proof.

(2) The fiber $Y\cdot(U-z)=U\cdot\sigma Y$ is multiplicative, and its solution $Y=U$ lies in $\Lambda_U$.
\end{example}

\subsection{The affine fiber}\label{p7:sec:7.5.9}

The fiber $V=1+U\cdot\sigma V$ is affine over $\Lambda_U$, and its multiplier $U$ is not constant.
The decoupled case does not apply.
The proof follows the affine tower lemma, Proposition~\ref{p7:prop:3.6}, by hand.

\begin{proposition}\label{p7:prop:7.5.9}
Let $V\in\Z[[z]]$ be the solution of $V=1+U\cdot\sigma V$.
For every $d\ge2$ and $m\ge0$ the functions $z,U_0,\dots,U_m,V$ are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
By Proposition~\ref{p7:prop:5.1}, $z,U_0,\dots,U_m$ are algebraically independent.
Also, for $a\notin B$, no $s\in F_B:=\C(z)(U_b:b\in B)$ satisfies $s=z+d^a\sigma s$.

\emph{Claim: for every finite $B\ni0$ no $s\in F_B$ satisfies $s=1+U_0\cdot\sigma s$.}
The proof is by induction on $|B|$.

Let $B=\{0\}$.
Then $F_B=\C(z)(T)$ with $T=U_0$ and $\hat\sigma T=T-z$, where $\hat\sigma$ denotes $\sigma$ on $F_B$.
Write $s=N/D$ in lowest terms, with $D$ monic of degree $q$ in $T$.
The map $\hat\sigma$ preserves B\'ezout identities.
So $(N-D)/D=T\cdot\hat\sigma N/\hat\sigma D$ gives $D=\hat\sigma D/\gcd(T,\hat\sigma D)$, hence $D=\hat\sigma D$.
If $q\ge1$, write $D=T^q+\delta_1T^{q-1}+\cdots$.
The coefficients of $T^{q-1}$ give $x=z+\sigma x$ for $x=-\delta_1/q\in\C(z)$, against $(S_\emptyset)$.
So $s$ is a polynomial of degree $p$ in $T$, while $1+T\cdot\hat\sigma s$ has degree $p+1$.
This is a contradiction.

Let $|B|\ge2$.
Pick $b\in B\setminus\{0\}$ and put $B'=B\setminus\{b\}$.
Then $F_B=F_{B'}(T)$ with $T=U_b$ and $\hat\sigma T=(T-z)/d^b$.
As before $D=d^{bq}\hat\sigma D$, and $q\ge1$ gives $x=z+d^b\sigma x$ in $F_{B'}$, against $(S_{B'})$.
So $s=\sum_{i\le p}s_iT^i$.
If $p=0$, then $s\in F_{B'}$, against the induction hypothesis.
If $p\ge1$, the coefficients of $T^p$ give $s_p=d^{-bp}\cdot U_0\cdot\sigma s_p$, with $s_p\ne0$ a Laurent series.
Comparing orders gives $\ord s_p=1+d\cdot\ord s_p$.
This is impossible for $d\ge3$.
For $d=2$ it gives $\ord s_p=-1$, and the leading coefficients give $1=d^{-bp}$, which is false.
This proves the claim.

Suppose $V$ were algebraic over $\mathbb F_m=F_{\{0,\dots,m\}}$, with minimal polynomial $X^e+r_1X^{e-1}+\cdots$.
Apply $\sigma$ and use $\sigma V=(V-1)/U_0$, as in the proof of Proposition~\ref{p7:prop:3.6}.
This gives $s=-r_1/e\in\mathbb F_m$ with $s=1+U_0\sigma s$, against the claim.
So $z,U_0,\dots,U_m,V$ are algebraically independent.
\end{proof}

\subsection{The H\'enon tower}\label{p7:sec:7.5.6a}\label{p7:sec:5.6}

The H\'enon-type tower is a block transport: the pair $(F,\sigma F)$ is carried by a polynomial automorphism of the plane.
Theorem~\ref{p7:thm:3.8} reduces its independence to the absence of an invariant curve.
An invariant curve is excluded by the growth of pole orders at a place at infinity under the iterated automorphisms.
That count is Lemma~\ref{p7:lem:H}.
A second proof, given after the first, avoids the Puiseux field and bases altogether.
It is the proof that extends to the mixed example and to a general $p$.

Here $\sigma$ denotes $z\mapsto z^d$ on series and $\tau=\sigma$.
The tower is
\begin{gather*}
F(z)=z+F(z^d)^2+F(z^{d^2}),\quad F(0)=0;\qquad f_1=F,\quad f_2=F(z^d);\\
f_1=z+f_2(z^d)+f_1(z^d)^2,\quad f_2=f_1(z^d).
\end{gather*}
The inverse transport is polynomial: $f_1(z^d)=f_2(z)$ and $f_2(z^d)=f_1(z)-z-f_2(z)^2$.

\begin{lemma}\label{p7:lem:H4.1}
\begin{enumerate}
\item[(a)] The equation has a unique solution $F\in z\C[[z]]$, and $F\in z\Z_{\ge0}[[z]]$.
\item[(b)] $F$ converges on $|z|<1$.
\item[(c)] $\log^+\max_{|z|=e^{-s}}|F(z)|\le\Gamma\cdot s^{-\log_d2}$ for $0<s\le1$.
\end{enumerate}
So the growth exponent is $\rho_g=\log_d2$.
\end{lemma}

\begin{proof}
(a) The coefficient of $z^k$ on the right involves only coefficients of $F$ of index at most $k/d<k$.

(b) The iterates $F^{(0)}=0$, $F^{(m+1)}=z+(\sigma F^{(m)})^2+\sigma^2F^{(m)}$ increase coefficientwise to $F$.
On $[0,1/2]$ one has $F^{(m)}(x)\le2x$ by induction, because $x+4x^{2d}+2x^{d^2}\le x+6x^4\le2x$ there.
So $F\le1$ on $[0,1/2]$.
Put $M_0=1$ and $M_{k+1}=1+M_k+M_k^2$.
By induction on $k$ and $m$, $F^{(m)}(x)\le M_k$ for $0\le x\le2^{-1/d^k}$, since $x^d$ and $x^{d^2}$ then lie in $[0,2^{-1/d^{k-1}}]$.
So $F$ converges on $|z|<1$.

(c) $F$ has nonnegative coefficients.
So the maximum on a circle is attained at the positive real point, and $F$ is increasing on $(0,1)$.
There $F(x)\le1+F(x^d)^2+F(x^d)\le3\max(1,F(x^d))^2$.
For $x=e^{-s}$ let $m$ be least with $x^{d^m}\le1/2$.
Then $d^m\le d\log2/s$, and $\log\max(1,F(x))\le2^m\log3\le\log3\cdot(d\log2/s)^{\log_d2}$.
\end{proof}

The next lemma counts pole orders.
It is stated for pairs of integers, and the situation it describes follows the statement.

\begin{lemma}[pole orders under a H\'enon-type map]\label{p7:lem:H}
Let $k\ge1$, $m=2k$ and $D_0\ge1$.
Let $(A_l,B_l)_{l\ge0}$ be pairs of integers with $\max(A_0,B_0)>0$ and $A_0,B_0\le D_0$.
Assume that for every $l$ there are a real number $A'_l$ and an integer $e_l\in\{1,\dots,k\}$ with
\begin{gather*}
(A_{l+1},B_{l+1})=\Bigl(\frac{A'_l}{e_l},\ \frac{k\cdot A_l}{e_l}\Bigr),\\
A'_l=\max(B_l,m\cdot A_l)\ \text{if }B_l\ne m\cdot A_l,\qquad A'_l\le m\cdot A_l\ \text{if }B_l=m\cdot A_l .
\end{gather*}
Then there is $l_0\le\log_2D_0+2$ such that $A_l\ge2^{l-l_0}$ for all $l\ge l_0$.
\end{lemma}

The rule describes the following situation.
Let $v$ be a discrete valuation of a field $\mathbb F$, trivial on a subfield $\Bbbk$.
Let $u_1,u_2\in\mathbb F$ with $(A,B)=(-v(u_1),-v(u_2))$, let $c\in\Bbbk$ and $\epsilon,\epsilon'\in\{1,-1\}$, and put $h(u)=(c+\epsilon\cdot u_2+\epsilon'\cdot u_1^m,\ u_1^k)$.
When $\max(A,B)>0$, minus the valuations of the two coordinates of $h(u)$ are $(A',kA)$ with $A'$ as stated.
Indeed $\max(B,mA)>0$ is then the largest pole order, $c$ has pole order $0$, and cancellation is possible only when $B=mA$.
Division by $e$ corresponds to passing to a subfield over which $v$ has ramification index $e$.

\begin{proof}
Call a pair $(A,B)$ of type~(1) if $A>0$ and $mA>B$, of type~(2) if $B>0$ and $B>mA$, and of type~(3) if $B=mA>0$.
A pair with $\max(A,B)>0$ has exactly one type.
Indeed, if $mA>B$ and $A\le0$ then $B<0$, and if $B>mA$ and $B\le0$ then $A<0$.

Type~(1): $(A_{l+1},B_{l+1})=(mA/e,kA/e)$.
This is again of type~(1), since $m\cdot mA>kA$.
Moreover $A_{l+1}=mA/e\ge2A$ because $e\le k=m/2$.

Type~(2): $(A_{l+1},B_{l+1})=(B/e,kA/e)$ with $B/e>0$ and $m\cdot B>kA$.
The last inequality is clear if $A\le0$, and if $A>0$ then $mB>m^2A>kA$.
So the new pair is of type~(1), and $A_{l+1}$ is a positive integer.

Type~(3): $B_{l+1}=kA/e>0$ and $A_{l+1}=A'/e\le mA/e$.
If $A'>A/2$, the new pair has type~(1), since $m\cdot A'>kA$ and $A'>0$, and $A_{l+1}$ is a positive integer.
If $A'<A/2$, it has type~(2), since $kA>mA'$.
If $A'=A/2$, it has type~(3), and $A_{l+1}=A/(2e)\le A/2$.

So the types along the sequence are as follows: type~(3) for the first $m_0\ge0$ steps, then possibly one step of type~(2), then type~(1) forever.
During the steps of type~(3), $A$ is a positive integer, $A_0=B_0/m\le D_0/2$, and $A$ is at least halved at each step.
So $m_0\le\log_2D_0$.
Hence $\max(A_l,B_l)>0$ for every $l$.
At the first index $l_0\le m_0+1$ of type~(1), $A_{l_0}\ge1$, and from then on $A$ at least doubles.
\end{proof}

\begin{proposition}\label{p7:prop:5.6}\label{p7:prop:H4.2}
For every $d\ge2$ the functions $z$, $F(z)$, $F(z^d)$ are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
Take $\tau=\sigma$ and $w=(F,\sigma F)$.
Then $\sigma w=\Psi(w)$ with $\Psi(Y_1,Y_2)=(Y_2,\ Y_1-z-Y_2^2)$, a polynomial automorphism over the base $\Zalg$.
By Theorem~\ref{p7:thm:3.8}, $z,F,\sigma F$ are dependent if and only if one of two cases occurs.
Either (i) $F\in\Zalg$, or (ii) $w$ lies on an absolutely irreducible curve $\mathcal C\colon P=0$ over $\Zalg$ with $\Psi(\mathcal C)=\mathcal C^\sigma$.

(i) By the remark on independence over $\C$ in Section~\ref{p7:sec:7.3}, $F\in\C(z)$.
Suppose $F$ had a pole $p\notin\{0,\infty\}$.
Take one of largest order $k$, and $s$ with $s^d=p$.
Then $(\sigma F)^2$ has a pole of order $2k$ at $s$, while $F$ and $\sigma^2F$ have poles of order at most $k$ there.
This contradicts $F=z+(\sigma F)^2+\sigma^2F$.
So $F$ is a Laurent polynomial, hence a polynomial with nonnegative coefficients by Lemma~\ref{p7:lem:H4.1}(a), of some degree $D\ge1$.
The right side of $F=z+(\sigma F)^2+\sigma^2F$ has degree $\max(2d,d^2)\cdot D>D$ with a positive leading coefficient.
This is a contradiction.

(ii) The map $\Psi_j=\Psi^{\sigma^{j-1}}\circ\cdots\circ\Psi$ carries $\mathcal C$ isomorphically onto $\mathcal C^{\sigma^j}$, a curve of the same degree $D_0$.
Take a place $v$ at infinity of $\mathcal C$.
Let $(A_j,B_j)$ be the pole orders at $v$ of the coordinates $(Y_2,Y_1)$ of $\mathcal C^{\sigma^j}$ pulled back by $\Psi_j$.
Then $A_j,B_j\le D_0$.
The step $(Y_2,Y_1)\mapsto(Y_1-z^{d^j}-Y_2^2,\ Y_2)$ is the rule of Lemma~\ref{p7:lem:H} with $m=2$, $k=1$, $e=1$, $\epsilon=1$ and $\epsilon'=-1$. Here $k$ is the letter of that lemma.
That lemma gives $A_j\ge2^{j-l_0}$, which contradicts $A_j\le D_0$ for large $j$.
\end{proof}

The second proof uses neither the Puiseux field nor bases.
Galois descent along $z\mapsto\zeta z$ replaces the descent to a base, and curves over $\C(z)$ replace curves over $\Zalg$.
It is the argument that Section~\ref{p7:sec:7.6} carries over to a general $p$.

\begin{proof}[Second proof of Proposition~\ref{p7:prop:5.6}]
In this proof $K_0:=\C(z)$ and $\bar K$ is an algebraic closure of $K_0$.
Put $w:=(F,\sigma F)\in\C[[z]]^2$ and $\varphi_c(Y_1,Y_2):=(c+Y_2+Y_1^2,\ Y_1)$.
Then $w=\varphi_z(\sigma w)$, and more generally $\sigma^{l-1}w=\varphi_{z^{d^{l-1}}}(\sigma^lw)$.

\emph{Step 1: transcendence degree $0$ is impossible.}
On $(0,1)$, $F$ is positive and increasing with $F(x)\ge x+F(x^d)^2$.
If $F$ were bounded with supremum $b$, letting $x\to1$ would give $b\ge1+b^2$, which is impossible.
So $F(x_0)\ge2$ for some $x_0<1$, and $F(x_0^{1/d^k})\ge2^{2^k}$.
Hence $\log F(x)\ge c\cdot(1-x)^{-\log_d2}$ along a sequence $x\to1$.
A function algebraic over $\C(z)$ and analytic on $(0,1)$ is $O((1-x)^{-\kappa})$ as $x\to1$, for some $\kappa$, by the bound for the roots of a polynomial.
So $F$ is transcendental over $K_0$.

\emph{Step 2: the ideals of the points $\sigma^lw$.}
Suppose $\trdeg_{K_0}K_0(F,\sigma F)=1$.
The ideal $\mathfrak p$ of $w$ in $K_0[V_1,V_2]$ is prime of height one, so $\mathfrak p=(P)$ with $P$ irreducible of total degree $D_0\ge1$.
For $l\ge0$ let $\mathfrak q_l$ be the ideal of $\sigma^lw$ in $K_0[Y]$.
The group of $d^l$-th roots of unity acts on $\C((z))$ by $z\mapsto\zeta z$, with fixed field $\C((z^{d^l}))$, which contains the coordinates of $\sigma^lw$.
It acts on $K_0$ with fixed field $\C(z^{d^l})$.
The ideal $\mathfrak q_l$ is stable, so it is generated by its elements with coefficients in $\C(z^{d^l})$, by Galois descent \cite[Lemma~2.3.8]{GilleSzamuely06}.
Moreover $\sigma^l\colon K_0\to\C(z^{d^l})$ is an isomorphism carrying $w$ to $\sigma^lw$.
So $\mathfrak q_l=(P^{\sigma^l})$, where $P^{\sigma^l}$ is $P$ with $\sigma^l$ applied to the coefficients.
It has total degree $D_0$ and is irreducible over $K_0$.
Let $\mathcal C_l\subset\mathbb A^2(\bar K)$ be its zero set, a reduced curve of degree $D_0$.

\emph{Step 3: the maps.}
The polynomial $P^{\sigma^{l-1}}\circ\varphi_{z^{d^{l-1}}}$ vanishes at $\sigma^lw$, so it lies in $(P^{\sigma^l})$.
So the polynomial automorphism $h_l:=\varphi_{z^{d^{l-1}}}$ of $\mathbb A^2$ maps $\mathcal C_l$ into $\mathcal C_{l-1}$.
Being an automorphism, it maps every irreducible component of $\mathcal C_l$ isomorphically onto an irreducible component of $\mathcal C_{l-1}$.

\emph{Step 4: a place at infinity.}
Fix $j\ge1$ and an irreducible component $\mathcal C'_j$ of $\mathcal C_j$.
Let $\mathcal C'_l:=h_{l+1}\circ\cdots\circ h_j(\mathcal C'_j)\subset\mathcal C_l$ for $0\le l\le j$.
Through the isomorphisms $h_l$ all these curves have the same function field $\mathbb F$ over $\bar K$.
An affine curve has a place at which one of its two coordinate functions has a pole.
Let $v$ be such a place of $\mathcal C'_j$, normalized with value group $\Z$.
Let $(A_i,B_i)$ be the pole orders at $v$ of the coordinate functions $(Y_1,Y_2)$ of $\mathcal C'_{j-i}$, for $0\le i\le j$.
The pole order at a place of a nonconstant coordinate function of a plane curve is at most the degree of that function, which is at most the degree of the curve.
So $A_i,B_i\le D_0$ for all $i$.
The coordinates of $\mathcal C'_{j-i-1}$ are $h_{j-i}$ of the coordinates of $\mathcal C'_{j-i}$.
This is the rule of Lemma~\ref{p7:lem:H} with $k=1$, $m=2$, $e=1$, $c=z^{d^{j-i-1}}\in\bar K$ and $\epsilon=\epsilon'=1$.

\emph{Step 5.}
By Lemma~\ref{p7:lem:H}, $A_j\ge2^{j-l_0}$ with $l_0\le\log_2D_0+2$.
For $j>l_0+\log_2D_0$ this contradicts $A_j\le D_0$.
So the transcendence degree is not $1$.
By Step~1 it is $2$.
\end{proof}

\subsection{The mixed example}\label{p7:sec:7.5.7}

The mixed example has root degree $2$ and forward degree $2$.
The second proof of the previous subsection applies to it with one change: the maps between the curves have degree at most $2$, and the ramification index enters Lemma~\ref{p7:lem:H} as the divisor $e\in\{1,2\}$.
The tower is
\begin{equation}\label{p7:eq:H5.1}
A(z)=z-1+B(z^d)+A(z^d)^4,\qquad B(z)=A(z^d)^2,\qquad A(0)=B(0)=1 .
\end{equation}
Put $f_1=A$ and $f_2=B$.
The transport is $\varphi=(z-1+Y_2+Y_1^4,\ Y_1^2)$.
Its inverse is $Y_1=\pm W_2^{1/2}$, the root part, of degree $2$, and $Y_2=W_1-z+1-W_2^2$, the forward part, of degree $2$.

\begin{lemma}\label{p7:lem:H5.1}
\begin{enumerate}
\item[(a)] The system~\eqref{p7:eq:H5.1} has a unique solution in $\C[[z]]^2$ with $A(0)=B(0)=1$, and $A-1,B-1\in z\Z_{\ge0}[[z]]$.
\item[(b)] $A$ and $B$ converge on $|z|<1$. On $(0,1)$ they are increasing, $A\ge1+x$ and $B\ge1$.
\item[(c)] $\log^+\max_{|z|=e^{-s}}|A(z)|,|B(z)|\le\Gamma\cdot s^{-\log_d4}$.
\end{enumerate}
So the growth exponent is $\rho_g=\log_d4$.
\end{lemma}

\begin{proof}
(a) Write $A=1+a$ and $B=1+b$.
Then $b=2\sigma a+(\sigma a)^2$ and $a=z+\sigma b+2b+b^2$.
The coefficient $b_k$ involves the $a_i$ with $i\le k/d<k$.
The coefficient $a_k$ involves $b_k$, the $b_i$ with $i<k$ (since $b(0)=0$) and $b_{k/d}$.
So the coefficients are determined in the order $b_1,a_1,b_2,a_2,\dots$, and they are nonnegative integers.

(b) The map $\mathcal T(A):=z-1+\sigma((\sigma A)^2)+(\sigma A)^4$ is monotone for the coefficientwise order on series with nonnegative coefficients, and $1\le\mathcal T(1)=1+z$.
So the iterates $A^{(m)}=\mathcal T^m(1)$ increase coefficientwise to $A$.
Let $0\le x\le1/10$.
If $A^{(m)}\le1+2x$ there, then
\[
A^{(m+1)}(x)\le x-1+(1+2x^4)^2+(1+2x^2)^4\le1+x+0.01x+0.83x\le1+2x .
\]
So $A\le1.2$ on $[0,1/10]$.
Put $M_0=1.2$ and $M_{k+1}=2M_k^4$.
By induction $A^{(m)}(x)\le M_k$ for $0\le x\le10^{-1/d^k}$.
Indeed $A^{(m+1)}(x)\le(\sigma^2A^{(m)})^2+(\sigma A^{(m)})^4\le2M_{k-1}^4$, since $x-1\le0$.
So $A$ converges on $|z|<1$, and so does $B=(\sigma A)^2$.
Coefficientwise $A-1\ge z$.

(c) On $(0,1)$ one has $A(x)\le B(x^d)+B(x)^2\le2B(x)^2=2A(x^d)^4$.
Let $m$ be least with $x^{d^m}\le1/10$.
Then $\log A(x)\le4^m\cdot(\log2+\log1.2)$ and $d^m\le d\log10/s$.
Finally $B\le A^2$.
\end{proof}

\begin{proposition}\label{p7:prop:H5.2}
For every $d\ge2$ the functions $z,A,B$ are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
Put $w:=(A,B)$, $\varphi_c(Y_1,Y_2):=(c-1+Y_2+Y_1^4,\ Y_1^2)$ and $K_0=\C(z)$.
Then $w=\varphi_z(\sigma w)$.

\emph{Step 1.}
On $(0,1)$, $A(x)=x-1+B(x^d)+A(x^d)^4\ge x+A(x^d)^4$, since $B\ge1$.
Also $A(x_0)>1$ for $x_0>0$.
So $A(x_0^{1/d^k})\ge A(x_0)^{4^k}$, which grows faster than every power of $1/(1-x)$.
So $A$ is transcendental over $K_0$.

\emph{Step 2.}
Suppose $\trdeg_{K_0}K_0(A,B)=1$, and let $\mathfrak p=(P)$ be the ideal of $w$, with $P$ irreducible of degree $D_0\ge1$.
As in Step~2 of the second proof of Proposition~\ref{p7:prop:5.6}, the ideal of $\sigma^lw$ is $(P^{\sigma^l})$.
Let $\mathcal C_l\subset\mathbb A^2(\bar K)$ be its zero set, of degree $D_0$.
The map $h_l:=\varphi_{z^{d^{l-1}}}$ sends $\mathcal C_l$ into $\mathcal C_{l-1}$.

\emph{Step 3.}
The fibers of $h_l$ have at most $2$ points, since $Y_1^2$ and then $Y_2$ are determined.
So $h_l$ is nonconstant on every irreducible component $\mathcal C'$ of $\mathcal C_l$.
The closure of $h_l(\mathcal C')$ is an irreducible component $\mathcal C''$ of $\mathcal C_{l-1}$, and $\bar K(\mathcal C')$ has degree at most $2$ over $h_l^*\bar K(\mathcal C'')$.
A place $v$ of $\mathcal C'$ lies over a place $u$ of $\mathcal C''$ with ramification index $e\in\{1,2\}$, and $v(h_l^*g)=e\cdot u(g)$.

\emph{Step 4.}
Fix $j$, a component $\mathcal C'_j$ of $\mathcal C_j$ and a place $v_j$ at infinity of it.
Let $\mathcal C'_{j-i}$ be the successive images and $v_{j-i}$ the places below, normalized.
Let $(A_i,B_i)$ be the pole orders at $v_{j-i}$ of the coordinates $(Y_1,Y_2)$ of $\mathcal C'_{j-i}$.
As before $A_i,B_i\le D_0$.
The coordinates of $\mathcal C'_{j-i-1}$, pulled back, are $(c-1+Y_2+Y_1^4,\ Y_1^2)$.
This is the rule of Lemma~\ref{p7:lem:H} with $k=2$, $m=4$, $e_i\in\{1,2\}$ and constant $c-1$.
Each $v_{j-i}$ is again a place at infinity, because $\max(A_i,B_i)>0$ for all $i$ by the proof of Lemma~\ref{p7:lem:H}.

\emph{Step 5.}
Lemma~\ref{p7:lem:H} gives $A_j\ge2^{j-l_0}$ with $l_0\le\log_2D_0+2$, against $A_j\le D_0$ for large $j$.
\end{proof}

\subsection{The coupled quadratic system}\label{p7:sec:7.5.8}

The last family over $z^d$ is a quadratic system in which both components involve both variables.
It is not triangular in any order of the coordinates, so Theorem~\ref{p7:thm:B} does not apply to it.
The proof of independence uses instead the symmetries of the system: the sign change $Y\mapsto-Y$, which the transport ignores, and the translation along $(1,1)$ induced by $z\mapsto\omega z$.
A first example shows that such a system can be degenerate.

\begin{example}\label{p7:ex:7.5.8}
Let $A=z+B(z^d)^2$ and $B=z+A(z^d)\cdot B(z^d)$ in $z\C[[z]]$.
Then $g=A-B$ satisfies $g=-\sigma B\cdot\sigma g$.
If $g\ne0$, then $\ord g=d+d\cdot\ord g$, so $\ord g=-d/(d-1)<0$, which is impossible.
So $A=B$, both equal $G=z+G(z^d)^2$, and (Ind) fails.
A numerical computation confirms $A=B$ for $d=2,3$ at two truncations.
It is not used in any proof.
\end{example}

The system considered is
\begin{equation}\label{p7:eq:N6.1}
A(z)=z+A(z^d)^2+B(z^d)^2,\qquad B(z)=z+A(z^d)\cdot B(z^d),\qquad A,B\in z\Z[[z]],
\end{equation}
with $\varphi=(z+Y_A^2+Y_B^2,\ z+Y_AY_B)$.
Write $A_1=\sigma A$, $B_1=\sigma B$ and $w=(A,B)$.

\begin{lemma}\label{p7:lem:7.5.8}
\begin{enumerate}
\item[(a)] (Coefficients, convergence, growth.) The recursion determines $A,B\in z\Z_{\ge0}[[z]]$ uniquely. The series converge on $|z|<1$, their coefficients are integers, and the growth exponent is $\rho_g=\log_d2$.
\item[(b)] (Fiber degree and resolution.) The root degree is $t_{\mathrm{root}}=4$. A resolution is given by one block, $c_1=1$ and $E_A=E_B=X^4-u\cdot X^2+v^2$, where $u=W_A-z$ and $v=W_B-z$. The matrix $(a_{b,r})$ of Definition~\ref{p1:def:res} is $(1)$, and the size factor is $\lambda=1$.
\item[(c)] (Nondegeneracy at real algebraic $\alpha\in(0,1)$.) $\mathcal J=\pm2(Y_A^2-Y_B^2)$, and $\mathcal J(y_l)\ne0$ for every $l$. So (ND) holds at every real algebraic $\alpha\in(0,1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The recursion determines $A,B\in z\Z_{\ge0}[[z]]$ uniquely.
The sum $S=A+B=2z+A_1^2+B_1^2+A_1B_1$ is dominated coefficientwise by the solution $T$ of $T=2z+\sigma T^2$.
This follows by induction on the coefficient index, since $A_1^2+B_1^2+A_1B_1\le(A_1+B_1)^2$ coefficientwise.
The Picard iterates $T^{(0)}=0$, $T^{(k+1)}=2z+(\sigma T^{(k)})^2$ increase coefficientwise to $T$.
By induction $T^{(k)}(x)\le4x$ on $[0,1/2]$, because $2x+16x^{2d}\le4x$ there.
Then $T^{(k)}\le M_{m+1}:=2+M_m^2$ on $[0,2^{-1/d^{m+1}}]$.
So $T$, $A$ and $B$ converge on $|z|<1$, and $T(x)\le2+T(x^d)^2$ on $(0,1)$.
For $x=e^{-s}$ let $m$ be least with $x^{d^m}\le1/2$.
Then $d^m\le d\log2/s$ and $\log\max(1,T(x))\le2^m\log6\le\log6\cdot(d\log2/s)^{\log_d2}$.
So the growth exponent is $\rho_g=\log_d2$, and the coefficients are integers.

(b) With $u=W_A-z$ and $v=W_B-z$ the fiber equations are $Y_A^2+Y_B^2=u$ and $Y_AY_B=v$.
So $Y_A^2$ and $Y_B^2$ are the roots of $X^2-uX+v^2$.
The generic fiber is $\{(Y_A,Y_B),(Y_B,Y_A),(-Y_A,-Y_B),(-Y_B,-Y_A)\}$, and $t_{\mathrm{root}}=4$.
For the resolution, the coefficients of $E_A=E_B=X^4-uX^2+v^2$ have $W$-degrees $1\le2$ and $2\le4$, so the matrix $(a_{b,r})$ of the resolution is $(1)$ and $\lambda=1$.
The map $\varphi$ is finite in the homogeneous sense: $Y_A^3=Y_A(Y_A^2+Y_B^2)-Y_B(Y_AY_B)$, and symmetrically for $Y_B$.

(c) One has $\mathcal J=\pm\det\left(\begin{smallmatrix}2Y_A&2Y_B\\Y_B&Y_A\end{smallmatrix}\right)=\pm2(Y_A^2-Y_B^2)$.
On $(0,1)$, $B>0$ and $A-B=A_1^2-A_1B_1+B_1^2>0$.
So $\mathcal J(y_l)=\pm2(A(x_{l+1})^2-B(x_{l+1})^2)\ne0$ for every $l$.
So (ND)(ii) holds, (ND)(i) holds, and (ND)(iii) is vacuous since $c_1=1$.
\end{proof}

\begin{remark}\label{p7:rem:7.5.8}
A Gr\"obner basis computation confirms $t_{\mathrm{root}}=4$.
A numerical evaluation for $d=2$ of $|\mathcal J(y_l)|=2\,|A(x_{l+1})^2-B(x_{l+1})^2|$ gives, at $\alpha=1/2$, about $4.0\cdot10^{-3}$, $3.8\cdot10^{-6}$, $3.6\cdot10^{-12}$ for $l=0,1,2$, and at $\alpha=1/3$ about $6.8\cdot10^{-5}$, $1.1\cdot10^{-9}$, $3.3\cdot10^{-19}$.
These are numerical checks only and are not used in any proof.
Two identities are useful in the applications: $A-2B+z=(A_1-B_1)^2$ and $A+2B-3z=(A_1+B_1)^2$.
\end{remark}

\begin{proposition}\label{p7:prop:7.5.8}
For every $d\ge2$ the functions $z,A,B$ of~\eqref{p7:eq:N6.1} are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
\emph{Transcendence degree $0$ is impossible.}
$A$ is increasing on $(0,1)$ and $A(x)\ge x+A(x^d)^2$.
If $A$ were bounded with supremum $a_*$, then $a_*\ge1+a_*^2$, which is impossible.
So $A(x_0)\ge2$ for some $x_0<1$, $A(x_0^{1/d^k})\ge2^{2^k}$, and $\log A(x)\ge c\cdot(1-x)^{-\log_d2}$ along this sequence.
A function algebraic over $\C(z)$ and analytic on $(0,1)$ is $O((1-x)^{-K})$ as $x\to1$, by the bound for the roots of a polynomial.
So $A$ is transcendental.

\emph{Transcendence degree $1$ is impossible.}
Suppose $\trdeg_{\C(z)}\C(z)(A,B)=1$.
Put $K_0=\C(z)$ and $V=(V_A,V_B)$.
The ideal $\mathfrak p=\{P\in K_0[V]:P(w)=0\}$ is prime of height $1$, so $\mathfrak p=(P)$ with $P$ irreducible of total degree $D\ge1$.

\emph{Step 1: $P^\sigma$ is irreducible over $K_0$ and divides $P\circ\varphi$.}
Let $\mathfrak q\subset K_0[Y]$ be the ideal of $\sigma w=(A_1,B_1)$.
The group $\mu_d$ acts on $\C((z))$ by $z\mapsto\zeta z$, with fixed field $\C((z^d))$, which contains $A_1$ and $B_1$.
It acts on $K_0$ with fixed field $\C(z^d)$.
The ideal $\mathfrak q$ is stable under this action, so it is generated by $\mathfrak q\cap\C(z^d)[Y]$, by Galois descent \cite[Lemma~2.3.8]{GilleSzamuely06}.
The map $\sigma\colon K_0\to\C(z^d)$ is an isomorphism carrying $w$ to $\sigma w$, so $\mathfrak q\cap\C(z^d)[Y]=(P^\sigma)$.
Hence $\mathfrak q=(P^\sigma)$, and $P^\sigma$ is irreducible in $K_0[Y]$.
Since $P(\varphi(\sigma w))=P(w)=0$, $P^\sigma$ divides $P\circ\varphi$.
The top forms $\varphi^{\mathrm{top}}=(Y_A^2+Y_B^2,\ Y_AY_B)$ have no common zero.
So $P\circ\varphi$ has degree $2D$, with top form $P^{\mathrm{top}}\circ\varphi^{\mathrm{top}}$.

\emph{Step 2: $P(-V)=(-1)^D\cdot P(V)$.}
Since $\varphi(-Y)=\varphi(Y)$, $P^\sigma(-Y)$ also divides $P\circ\varphi$.
Suppose $P^\sigma(-Y)$ is not associate to $P^\sigma(Y)$.
Then $P\circ\varphi=c\cdot P^\sigma(Y)\cdot P^\sigma(-Y)$ with $c\in K_0^\times$, and on top forms $P^{\mathrm{top}}\circ\varphi^{\mathrm{top}}=\pm c\cdot(P^{\sigma,\mathrm{top}})^2$.
Let $S\subset\PP^1(\bar K_0)$ be the zero set of the binary form $P^{\mathrm{top}}$.
It is nonempty since $D\ge1$.
Let $q$ be the map $[Y_A:Y_B]\mapsto[Y_A^2+Y_B^2:Y_AY_B]$, that is $q(\xi)=\xi+1/\xi$, of degree $2$ with critical values $\pm2$.
The zero set of the left side is $q^{-1}(S)$, with $2|S|-|S\cap\{\pm2\}|$ points.
The zero set of the right side is $\bar\sigma(S)$ for an extension $\bar\sigma$ of $\sigma$ to $\bar K_0$, with $|S|$ points.
So $S\subset\{2,-2\}\subset\PP^1(\C)$ and $\bar\sigma(S)=S$, and $q^{-1}(S)\subset\{1,-1\}$ is disjoint from $S$.
This is a contradiction.
So $P^\sigma(-Y)=u\cdot P^\sigma(Y)$, with $u=(-1)^D$ by the top forms, and $P(-V)=(-1)^D\cdot P(V)$.

\emph{Step 3: translation invariance.}
Let $\omega\ne1$ with $\omega^d=1$, and let $\iota$ be the automorphism $z\mapsto\omega z$ of $\C((z))$.
By~\eqref{p7:eq:N6.1}, $\iota(A)=A+(\omega-1)z$ and $\iota(B)=B+(\omega-1)z$.
So $\iota(w)=w+\beta\cdot a$ with $a=(1,1)$ and $\beta=(\omega-1)z$.
Applying $\iota$ to $P(w)=0$ shows that $P^\iota(V+\beta\cdot a)$ lies in $\mathfrak p$.
It is irreducible of degree $D$, so $P^\iota(V+\beta\cdot a)=c_2\cdot P(V)$ with $c_2\in K_0^\times$.
Replace $V$ by $-V$ and use Step~2 for $P$ and for $P^\iota$.
This gives $P^\iota(V-\beta\cdot a)=c_2\cdot P(V)$.
So $P^\iota(V+2\beta\cdot a)=P^\iota(V)$, that is, $P(V+h\cdot a)=P(V)$ with $h=\iota^{-1}(2\beta)\ne0$.
Then $P(V+kh\cdot a)=P(V)$ for all integers $k$, so $P(V+\tau\cdot a)=P(V)$ identically in a variable $\tau$.

\emph{Step 4: contradiction.}
So $P=p(V_A-V_B)$ for a polynomial $p$ in one variable, and $A-B$ is algebraic over $K_0$.
Now $A-B=\sigma(Q(w))$ with $Q=V_A^2-V_AV_B+V_B^2$.
So $Q(w)$ is algebraic over $K_0$, because $\sigma^{-1}\colon\C((z^d))\to\C((z))$ is an isomorphism mapping $\C(z^d)$ onto $\C(z)$.
So there is $0\ne m\in K_0[X]$ with $m(Q(V))\in\mathfrak p=(P)$.
Take $v_0\in\bar K_0^2$ with $P(v_0)=0$.
By Step~3, $P(v_0+\tau\cdot a)=0$ for all $\tau\in\bar K_0$, so $m(Q(v_0+\tau\cdot a))=0$ for all $\tau$.
So the polynomial $Q(v_0+\tau\cdot a)=Q(a)\cdot\tau^2+\cdots$ takes finitely many values, and it is constant.
But $Q(a)=Q(1,1)=1$.
This is a contradiction.
\end{proof}

\subsection{Independence over a general \texorpdfstring{$p$}{p}}\label{p7:sec:7.6}

For a transformation $p\ne z^d$ the framework of Section~\ref{p7:sec:7.0} is not available.
The map $z\mapsto p(z)$ does not extend to an automorphism of a field of Puiseux series algebraic over $\C(z)$.
So there are no bases, no $\tau$-closure and no Galois descent.
In this paper (Ind) over a general $p$ is a hypothesis of the main theorem.
It is proved for two nonlinear towers over $p=z^k+z^d$: the mixed tower (Proposition~\ref{p8:prop:6.3} in Section~\ref{p8:sec:8.6}) and the H\'enon tower over $p$ (Remark~\ref{p8:rem:6.5}).
The method is that of Sections~\ref{p7:sec:7.5.6a} and~\ref{p7:sec:7.5.7}.
Growth along the real axis excludes transcendence degree~$0$.
Lemma~\ref{p7:lem:H} on pole orders excludes transcendence degree~$1$, with the Galois descent replaced by a divisibility of ideals.
No independence theorem for root towers or M\"obius fibers over a general $p$ is proved here.
\section{Applications}\label{p8:sec:8}\label{sec:applications}

This section turns the Main Theorem into explicit value theorems for the families whose functions were shown to be algebraically independent in Section~\ref{p7:sec:7.5}. Each application is obtained from four ingredients.
\begin{enumerate}
\item An independence statement. The hypothesis (Ind) for the family is proved in Section~\ref{p7:sec:7.5} over $z^d$ (paragraphs~\ref{p7:sec:5.1}, \ref{p7:sec:5.3}, \ref{p7:sec:5.4}, \ref{p7:sec:5.5}, \ref{p7:sec:5.6} and Sections~\ref{p7:sec:7.5.7}, \ref{p7:sec:7.5.8}, \ref{p7:sec:7.5.9}), and in Section~\ref{p8:sec:8.6} below over $p=z^k+z^d$.
\item A resolution of the correspondence. It gives the root degree $t_{\mathrm{root}}$, so $\rhof=\log_k t_{\mathrm{root}}$, and the size factor $\lambda$, so $\rhol=\log_k\lambda$.
\item Nondegeneracy on the orbit. Condition (ND) is verified at the given point $\alpha$, and (ND$_0$) at the limit point. This fixes the unit exponent $\upsp$.
\item The exponent $a$ of the Siegel property (AUX$_a$). Over $z^d$, for polynomial transports with integer coefficients, holomorphy on the unit disc and the growth exponent come from Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2}, and Theorem~\ref{p4:thm:4.9} gives $a=a(\rhog)$. In every other case $a=n+1$ by Theorem~\ref{p4:thm:4.3}.
\end{enumerate}
The conclusion is then read off from the inequality~\eqref{p6:eq:6.1} of the Main Theorem~\ref{p6:thm:main}, in the form of Corollary~\ref{p6:thm:M} over $z^d$ and of Corollaries~\ref{p6:cor:6.3} and~\ref{p6:cor:6.5} for the special shapes. The zero estimate is Theorem~\ref{p3:thm:3.1}. It is not a hypothesis of any statement below.

For each family the text gives the equations, the data of the Main Theorem, the inequality, the exact threshold and a table. Three remarks compare the results with the literature. Over $z^d$ the scalar case $G=z+G(z^d)^t$ needs $d>t^{\sqrt2}$, against $d>t^2$ in the theorems of Nishioka and Becker (Remark~\ref{p8:rem:scalar}). The H\'enon tower satisfies a system of the shape treated by Greuel (Remark~\ref{p8:rem:henon}). For the B\"ottcher coordinate over a general polynomial the result obtained here is weaker than Zorin's theorem for linear systems (Section~\ref{p8:sec:8.7}).

\subsection{How the thresholds and the tables are computed}\label{p8:sec:8.0}

All tables of this section were computed in exact arithmetic. The inequalities are of two kinds.

(1) Polynomial inequalities $P(x)<0$ with $P\in\Z[x]$, at $x=\log_d t$ for integers $d,t\ge2$. An example is $\Phi(n,r,\rho)<0$ at $\rho=\log_d t$. If $t$ and $d$ are multiplicatively dependent, then $x$ is rational and $P(x)$ is evaluated in exact rational arithmetic. Otherwise $x$ is transcendental by the Gelfond--Schneider theorem \cite{Baker75}. Then $P(x)\neq0$, and the sign is taken from a $60$-digit evaluation, with $|P(x)|>10^{-25}$ checked. So a tie $P(x)=0$ occurs only at rational $x$, and it is detected exactly. At a tie the inequality fails.

(2) Inequalities with $a=n+1$ over a general $p$. With integers $k$, $d$, $t=t_{\mathrm{root}}$ and $\lambda$, the inequality $(n+1)(\rhof+r\rhol+\upsp-1)<n+1-r$ is the integer inequality
\begin{equation}\label{p8:eq:8.0}
\bigl(t\lambda^r\max(d,\lambda k^c)\bigr)^{n+1}<k^{2n+2-r}\lambda^{n+1},
\end{equation}
where $c=0$ under (ND$_0$) or for $r=1$, and $c=1$ otherwise. It is compared exactly.

In the ranges tabulated, the ties found are the following. Over $z^d$: $\Phi(n,r,1)=0$ for $n=2r$ (that is, $d=t$); $\Phi(3,3,1/2)=\Phi(9,8,1/2)=0$ ($d=t^2$); $\Phi(8,8,1/3)=\Phi(20,19,1/3)=0$ ($d=t^3$); the coupled system and the H\'enon tower with $a=3$ at $d=8$ ($x=1/3$). Over $p$: $(k,d)=(8,16)$ (mixed tower, $r=1$) and $(64,128)$ (H\'enon tower over $p$, $r=2$), which lie just outside the columns of Table~\ref{p8:tab:8.3}; $(k,d,\lambda)=(16,17,2)$ at $n=3$ and $(27,30,3)$ at $n=5$ ($r=2$ without (ND$_0$)). The further exact ties over $p$ outside the tables are listed after Table~\ref{p8:tab:8.3}.

\subsection{Root towers over \texorpdfstring{$z^d$}{z\^{}d}: \texorpdfstring{$U$}{U}, \texorpdfstring{$W$}{W}, the parameter derivatives \texorpdfstring{$V_i$}{V\_i}, the mixed jets, the jets of \texorpdfstring{$G$}{G}}\label{p8:sec:8.1}

Let $d,t\ge2$, $\rho=\log_d t$, $\sigma\colon z\mapsto z^d$ and $\dlog=z\,d/dz$. The functions $U$, $U_a$, $W_c$, $W$, $V_i$, $X_{a,i}=\dlog^a\partial_c^iW_c|_{c=0}$ and $G$ are those of Section~\ref{p7:sec:7.5}.

\paragraph{Data}
(i) \emph{Integrality.} All these series lie in $\Z[[z]]$, since $X_{a,i}=\dlog^a(i!\,[c^i]W_c)$.

(ii) \emph{Shape.} By $U_a=z+d^a\sigma U_a$ and by~\eqref{p7:eq:W1.2}, for every finite down-closed $I\subset\N^2$ and every $m\ge\max\{a:(a,i)\in I\}$ the family
\[
\TTw(m,I)=(U_0,\dots,U_m;\ X_j\ (j\in I)),
\]
ordered by any linear extension of the componentwise order with the $U_a$ first, is a triangular root tower of shape (S1) of Section~\ref{p5:sec:5.8}. Its data $(a,b,e)$ are $(z,d^a,1)$ for $U_a$, $(z+Y_{U_0},1,t)$ for $X_{0,0}=W$, and $e=1$, $b=d^a\,t\,Y_{0,0}^{t-1}$ for every other $X_{a,i}$. All are integer polynomials, $e_1\cdots e_n=t$ and $\lambda=1$. The jets $G,\delta G,\dots,\delta^{k-1}G$ (with $D=\dlog$) form a triangular root tower with $e=t$ for $G$, and with $e=1$, $b=d^i\,t\,Y_G^{t-1}$ for $\delta^iG$. This follows by applying $D^i$ to $G=z+(\sigma G)^t$.

(iii) \emph{Holomorphy and growth.} The transports are polynomial of total degree $t$ in $Y$. By Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2} all these functions are holomorphic on the unit disc ($W_c$ jointly in $(z,c)$ for $|z|<1$ and $|c|$ small), and they satisfy $\log^+\max_{|z|=e^{-s}}|f|\le\Gamma s^{-\rho}$ for small $s>0$. So Theorem~\ref{p4:thm:4.9} applies with $c=1$, $S_f=\emptyset$ and $\rhog=\rho$, and gives
\[
a=a(\rho)=\frac{1+(n+1)\rho}{1+\rho}.
\]

(iv) \emph{Nondegeneracy.} For $\TTw(m,I)$ with $I\neq\emptyset$, condition (ND) at $\alpha$ is $W(\alpha^{d^l})\neq0$ for all $l\ge1$. For the jets of $G$ it is $G(\alpha^{d^l})\neq0$ for all $l\ge1$. For $\TTw(m,\emptyset)$ it is empty. These conditions hold for real $\alpha\in(0,1)$, because the coefficients are positive. They also hold in the cases (N1)--(N4) and (N1), (N2$'$), (N3$'$), (N4$'$) of Section~\ref{p9:sec:9.3}.

(v) \emph{Independence.} (Ind) holds by paragraphs~\ref{p7:sec:5.1}, \ref{p7:sec:5.3} and~\ref{p7:sec:5.5}.

\begin{theorem}\label{p8:thm:8.1}
Let $d,t\ge2$, $\rho=\log_d t$, and let $\alpha$ be algebraic with $0<|\alpha|<1$.
\begin{enumerate}
\item[(a)] Let $I\neq\emptyset$ be finite and down-closed, $m\ge\max a$ on $I$, $n=m+1+|I|$, and assume $W(\alpha^{d^l})\neq0$ for all $l\ge1$. For $1\le r\le n$: if $\Phi(n,r,\rho)<0$, then the transcendence degree over $\Q$ of the $n$ values $U_a(\alpha)$ $(a\le m)$, $X_j(\alpha)$ $(j\in I)$ is at least $r$. This applies to the tower $(U,W,V_1,\dots,V_k)$, with $n=k+2$; to the rectangle $\dlog^aU$, $\dlog^aW$, $\dlog^aV_i$ $(a\le m,\ 1\le i\le k)$, with $n=(m+1)(k+2)$; and to the column $\dlog^aU$, $\dlog^aW$ $(a\le m)$, with $n=2m+2$.
\item[(b)] Let $k\ge1$ and assume $G(\alpha^{d^l})\neq0$ for all $l\ge1$. For $1\le r\le k$: if $\Phi(k,r,\rho)<0$, then $\trdeg_\Q\Q(G(\alpha),\delta G(\alpha),\dots,\delta^{k-1}G(\alpha))\ge r$.
\item[(c)] For every $m\ge0$ the $m+1$ values $\dlog^aU(\alpha)$, $a\le m$, are algebraically independent. No condition on $\alpha$ is needed.
\item[(d)] In (a) and (b) the largest admissible $r$ is
\[
\rmax(n,\rho)=\max\Bigl(0,\Bigl\lceil\frac{(n+1)(1+\rho-\rho^2)-\rho}{1+\rho}\Bigr\rceil-1\Bigr)
\]
(Corollary~\ref{p6:cor:6.4}). All $n$ values are algebraically independent if $d>t^{\sqrt{n+1}}$. Moreover $\rmax(n,\rho)/n\to\max(0,1-\rho^2/(1+\rho))$.
\end{enumerate}
\end{theorem}

\begin{proof}
Apply Corollary~\ref{p6:cor:6.3}(iii) with the data above. Part (c) is the case $t=1$, $\rho=0$, where $\Phi(n,n,0)=-1$.
\end{proof}

At complex points where (ND) fails, the statements hold with a defect. This is the subject of Section~\ref{p9:sec:9}. For the statements at a finite place see Theorem~\ref{p10:thm:10.30}.

\begin{remark}[The scalar case]\label{p8:rem:scalar}
For $G=z+G(z^d)^t$ alone ($n=1$, $r=1$) the condition is $\Phi(1,1,\rho)=2\rho^2-1<0$, that is, $d>t^{\sqrt2}$. In this range $\EII(d,t)=\emptyset$ by Theorem~\ref{p9:thm:A4}, so the hypothesis $G(\alpha^{d^l})\ne0$ of Theorem~\ref{p8:thm:8.1}(b) holds at every algebraic $\alpha$ with $0<|\alpha|<1$, and the comparison is with the published statements for every such $\alpha$. For $t=2,\dots,6$ the least such $d$ is $3,5,8,10,13$. For this equation Nishioka's condition \cite[(1.4), p.~387]{Nishioka82} with $L=1$ reads $d^2t^2<d^3$, and Becker's condition (2) \cite[p.~112]{Becker93}, with $d(T)=1$, $h(T)=d$, $d_w(P)=t$ and $h_w(P)=1$, reads $d\cdot d\cdot t^2<d^3$. Both say $d>t^2$. For $t=2,\dots,6$ the least such $d$ is $5,10,17,26,37$.
\end{remark}

\begin{table}[ht]
\centering
\caption{$\rmax(n,\log_d t)$ for root towers over $z^d$ with growth exponent equal to the fiber exponent. Columns $n=2,\dots,11$.}\label{p8:tab:8.1}
\begin{tabular}{l|cccccccccc}
\hline
$(d,t)$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\
\hline
$(2,2)$, $(3,3)$, $(4,4)$ & 0 & 1 & 1 & 2 & 2 & 3 & 3 & 4 & 4 & 5\\
$(3,2)$ & 1 & 2 & 3 & 4 & 4 & 5 & 6 & 7 & 7 & 8\\
$(4,2)$ & 2 & 2 & 3 & 4 & 5 & 6 & 7 & 7 & 8 & 9\\
$(5,2)$ & 2 & 3 & 4 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
$(8,2)$ & 2 & 3 & 4 & 5 & 6 & 7 & 7 & 8 & 9 & 10\\
$(9,2)$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 9 & 10\\
$(16,2)$ & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11\\
$(4,3)$ & 1 & 2 & 2 & 3 & 4 & 4 & 5 & 6 & 6 & 7\\
$(5,3)$ & 1 & 2 & 3 & 3 & 4 & 5 & 6 & 6 & 7 & 8\\
$(9,3)$ & 2 & 2 & 3 & 4 & 5 & 6 & 7 & 7 & 8 & 9\\
$(27,3)$ & 2 & 3 & 4 & 5 & 6 & 7 & 7 & 8 & 9 & 10\\
$(5,4)$ & 1 & 1 & 2 & 3 & 3 & 4 & 4 & 5 & 6 & 6\\
$(7,4)$ & 1 & 2 & 3 & 3 & 4 & 5 & 5 & 6 & 7 & 8\\
$(9,4)$ & 1 & 2 & 3 & 4 & 4 & 5 & 6 & 7 & 7 & 8\\
$(16,4)$ & 2 & 2 & 3 & 4 & 5 & 6 & 7 & 7 & 8 & 9\\
$(64,4)$ & 2 & 3 & 4 & 5 & 6 & 7 & 7 & 8 & 9 & 10\\
$(2,3)$, $(2,4)$ & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
\hline
\end{tabular}
\end{table}

For the tower $(U,W,V_1,\dots,V_k)$ read $n=k+2$. For the jets $G,\dots,\delta^{k-1}G$ read $n=k$. For the column family read $n=2m+2$. The exact ties in Table~\ref{p8:tab:8.1} are: $n=2r$ for $d=t$; $(n,r)=(3,3)$ and $(9,8)$ for $d=t^2$ (rows $(4,2)$, $(9,3)$, $(16,4)$); $(n,r)=(8,8)$ for $d=t^3$ (rows $(8,2)$, $(27,3)$, $(64,4)$). At $d=t$ one has $\rmax=\lceil n/2\rceil-1$. For the jets of $G$ at $d=t=2$ this gives $\trdeg\ge\lfloor(k-1)/2\rfloor$.

\begin{table}[ht]
\centering
\caption{The mixed rectangle: $\rmax/N$, with $N=(m+1)(k+2)$ values.}\label{p8:tab:8.2}
\begin{tabular}{l|cccccc}
\hline
$(d,t)$ & \shortstack{$(m,k)=(1,1)$\\ $n=6$} & \shortstack{$(1,2)$\\ $n=8$} & \shortstack{$(1,3)$\\ $n=10$} & \shortstack{$(2,1)$\\ $n=9$} & \shortstack{$(2,2)$\\ $n=12$} & \shortstack{$(3,3)$\\ $n=20$}\\
\hline
$(2,2)$, $(3,3)$ & 2/6 & 3/8 & 4/10 & 4/9 & 5/12 & 9/20\\
$(2,3)$ & 0/6 & 0/8 & 0/10 & 0/9 & 0/12 & 0/20\\
$(3,2)$ & 4/6 & 6/8 & 7/10 & 7/9 & 9/12 & 15/20\\
$(4,2)$ & 5/6 & 7/8 & 8/10 & 7/9 & 10/12 & 17/20\\
$(5,2)$ & 5/6 & 7/8 & 9/10 & 8/9 & 11/12 & 17/20\\
$(8,2)$ & 6/6 & 7/8 & 9/10 & 8/9 & 11/12 & 18/20\\
$(4,3)$ & 4/6 & 5/8 & 6/10 & 6/9 & 8/12 & 13/20\\
$(5,3)$ & 4/6 & 6/8 & 7/10 & 6/9 & 8/12 & 14/20\\
$(9,3)$ & 5/6 & 7/8 & 8/10 & 7/9 & 10/12 & 17/20\\
$(7,4)$ & 4/6 & 5/8 & 7/10 & 6/9 & 8/12 & 14/20\\
\hline
\end{tabular}
\end{table}

\paragraph{The case $\rho\ge1$ for the column family}
Consider the tower $\dlog^aU$, $\dlog^aW$ $(a\le m)$, with $n=2m+2$. If $\rho\ge1$, then $\rmax(2m+2,\rho)\le m$. So Theorem~\ref{p8:thm:8.1}(a) never gives more than the $m+1$ independent values of part~(c). Indeed, the quantity $x(n,\rho)$ of Corollary~\ref{p6:cor:6.4} is decreasing in $\rho$, and $x(2m+2,1)=m+1$. It is not true that for $d=2$, $t\ge3$ no $r\ge1$ is admissible at any $m$. For $(d,t)=(2,3)$ one has $\rmax(n,\rho)=0$ for $n\le56$, and $\rmax=1$ from $n=57$ on. In the column family $\rmax=0$ for $m\le27$, and $\rmax=1$ at $m=28$ ($n=58$). For $\rho\ge(1+\sqrt5)/2$, for instance for $d=2$ and $t\ge4$, no $r\ge1$ is admissible at any $n$.

\paragraph{Full independence}
The least $d$ with $d>t^{\sqrt{n+1}}$, for $n=1,\dots,5$, is as follows. For $t=2$: $3,4,5,5,6$, with a tie at $n=3$, $d=4$. For $t=3$: $5,7,10,12,15$, with a tie at $n=3$, $d=9$. For $t=4$: $8,12,17,23,30$, with a tie at $n=3$, $d=16$. For the pair $(U,W)$ ($n=2$) the values $U(\alpha)$, $W(\alpha)$ are algebraically independent for $d>t^{\sqrt3}$ at every algebraic $\alpha$ in the punctured disc. There is then no exceptional point, by Theorem~\ref{p9:thm:A4}.

\subsection{Fibers of degree one: the M\"obius fiber with all jets, the affine fiber}\label{p8:sec:8.2}

Fibers of degree one in the top variable give a resolution with size factor $1$ and root degree $1$. The Main Theorem then gives full independence for every $d$, with $a=n+1$ and no growth hypothesis.

\paragraph{Triangular rational fibers}
Let $f_iQ_i(z;f_{\le i}\circ p)=P_i(z;f_{\le i}\circ p)$ with $P_i,Q_i\in\OO_0[z][Y_1,\dots,Y_i]$. Put $e_i:=\max(\deg_{Y_i}P_i,\deg_{Y_i}Q_i)\ge1$, and assume that the coefficient $c_i$ of $Y_i^{e_i}$ in $W_iQ_i-P_i$ does not vanish on the germ. Then $R_i=W_iQ_i-P_i$. Take the blocks $\{i\}$ in the order $i=1,\dots,n$, and
\[
E_i(X)=(W_iQ_i-P_i)(z;Y_{<i},X)=c_iX^{e_i}+\sum_\kappa c_{i,\kappa}X^{e_i-\kappa}.
\]
The coefficient $c_i$ has degree at most $1$ in $W_i$, and $c_{i,\kappa}c_i^{\kappa-1}$ has degree at most $\kappa$. No other $W$ occurs. The degrees in the earlier $Y_r$ are bounded by integers $l_{i,r}$. So $A$ is the identity, $L$ is strictly lower triangular and $M$ is unipotent. Hence $\lambda=1$, and $t_{\mathrm{root}}\le e_1\cdots e_n$. Condition (ND) says that $f$ is holomorphic on the orbit, and that $\mathcal J=\prod_i\partial R_i/\partial Y_i\neq0$ and $c_i\neq0$ at the points $y_l$. By the Main Theorem over $z^d$ (with $\upsilon=1$), $a\log_d(e_1\cdots e_n)<n+1-r$ implies $\trdeg\ge r$. If all $e_i=1$, then all $n$ values are algebraically independent, for every $d\ge2$ and with $a=n+1$. No growth hypothesis is needed.

\begin{theorem}[The M\"obius fiber]\label{p8:thm:8.2}
Let $d\ge2$, let $K_c(1+\sigma K_c)=U+c$, and put $X_{a,i}=\dlog^a\partial_c^iK_c|_{c=0}$, $K=X_{0,0}$, $K^{(i)}=X_{0,i}$. Let $\alpha$ be algebraic with $0<|\alpha|<1$, such that $U(\alpha^{d^l})\neq0$ and $K$ is holomorphic at $\alpha^{d^l}$ for all $l\ge0$. This holds for real $\alpha\in(0,1)$. Then for all $m,k\ge0$ the $(m+1)(k+2)$ numbers $\dlog^aU(\alpha)$, $\dlog^aK^{(i)}(\alpha)$ $(a\le m,\ i\le k)$ are algebraically independent over $\Q$.
\end{theorem}

\begin{proof}
Here $n=(m+1)(k+2)$. The coordinates are $U_0,\dots,U_m$, followed by the $X_j$, $j\in\{0,\dots,m\}\times\{0,\dots,k\}$, in an order that extends the componentwise order. From~\eqref{p7:eq:K1.1}, $X=(u+c)(1+SY)^{-1}$, where $Y$ is the jet at level one. Expanding, $X_j=P_j/Q_j$ with $Q_j=(1+Y_0)^{|j|+1}$ and $P_j\in\Z[z][Y_{U_a},Y_k\ (k\le j)]$. The variable $Y_j$ occurs in $P_j$ only in the term $-d^{a_j}(z+Y_{U_0})(1+Y_0)^{|j|-1}Y_j$ (for $j\neq0$), and not in $Q_j$. Moreover $P_0=z+Y_{U_0}$ and $Q_0=1+Y_0$. So this is a triangular rational tower with all $e_i=1$. Hence $t_{\mathrm{root}}=1$ and $\lambda=1$.

(Ind) holds by paragraph~\ref{p7:sec:5.4}. The $X_j$ lie in $\Z[[z]]$ and have positive radius of convergence (Lemma~\ref{p4:lem:4.1}). For (\(\Omega\)) take the unit disc. The $X_j$ are meromorphic there by the transport, and holomorphic at the orbit points by (ND).

(ND): the leading coefficients are $-d^a$ for $U_a$, then $W_0$ for $K$ (with value $K(x_l)$), and $d^{a_j}(z+Y_{U_0})(1+Y_0)^{|j|-1}$ (with value $d^{a_j}U(x_l)(1+K(x_{l+1}))^{|j|-1}$). Up to sign, $\mathcal J$ is their product. Assume that $K$ is holomorphic at all $x_l$ and that $U(x_l)\neq0$. Then $K(x_l)(1+K(x_{l+1}))=U(x_l)\neq0$ makes all of them nonzero. Every $X_j$ is holomorphic at every $x_l$, by downward induction on $l$ from the disc of convergence, using $X_j=P_j/Q_j$.

For real $\alpha\in(0,1)$ one has $U>0$, and $K$ is analytic and positive on $(0,1)$. Indeed, if this holds on $(0,r)$, then $1+K(x^d)>1$ on $(0,r^{1/d})$, and $K=U/(1+\sigma K)$ is analytic and positive there.

The inequality reads $(n+1)\cdot(0+0+1-1)=0<n+1-r$ for every $r\le n$.
\end{proof}

The next statement allows poles of the fiber function on the orbit. The point is to move the poles away by a M\"obius change of the fiber coordinate.

\begin{proposition}[M\"obius fibers over $U$, with poles on the orbit]\label{p8:prop:8.2a}
Let $d\ge2$, $U=\sum_iz^{d^i}$, and $\Mwv=\begin{pmatrix}A&B\\C&E\end{pmatrix}\in M_2(\Z[z,T])$ with $\Delta=AE-BC\neq0$. Let $Y\in\Q[[z]]$ have positive radius of convergence and satisfy $Y\cdot(C\cdot Y(z^d)+E)=A\cdot Y(z^d)+B$, with the entries evaluated at $(z,U(z))$. Let $\alpha$ be algebraic with $0<|\alpha|<1$, put $x_l=\alpha^{d^l}$, and assume:
\begin{enumerate}
\item[(H1)] $z$, $U$, $Y$ are algebraically independent;
\item[(H2)] $Y$ is holomorphic at $\alpha$;
\item[(H3)] $\Delta(x_l,U(x_l))\neq0$ for all $l\ge0$.
\end{enumerate}
Then $U(\alpha)$ and $Y(\alpha)$ are algebraically independent over $\Q$.
\end{proposition}

\begin{proof}
\emph{Domain.} $Y$ is meromorphic on the unit disc. It is holomorphic near $0$, and $Y(z)$ is a M\"obius function of $Y(z^d)$ with coefficients holomorphic on the disc. Its denominator $C\cdot Y(z^d)+E$ is not identically zero. Otherwise $A\cdot Y(z^d)+B=0$ too, and then $\Delta(z,U(z))=0$, against the independence of $z$ and $U$. So (\(\Omega\)) holds with the unit disc.

\emph{Tower.} Take $n=2$, $f_1=U$, $f_2=Y$, $R_1=W_1-z-Y_1$ and $R_2=W_2(C\cdot Y_2+E)-(A\cdot Y_2+B)$, with the entries at $(z,z+Y_1)=(z,W_1)$ on $\mathcal Z$. This is a triangular rational fiber with $e_1=e_2=1$. So $t_{\mathrm{root}}=1$ and $\lambda=1$. Up to sign $\mathcal J=A-C\cdot W_2$, and $c_2=C\cdot W_2-A$, $c_1=1$ (entries at $(z,W_1)$). (Ind) is (H1).

\emph{Poles.} $Y$ may have poles at some $x_l$ with $l\ge1$. The set
\[
\Sw:=\{Y(0)\}\cup\{Y(x_l):l\ge0,\ Y(x_l)\text{ finite}\}
\]
consists of the terms and the limit of a convergent sequence, since $x_l\to0$ and $Y$ is continuous at $0$. So $\Sw$ is bounded. Fix an integer $c$ with $|c|>\sup_{w\in\Sw}|w|$. Then $c\notin\Sw$. Put $Y':=1/(Y-c)$. Then $Y'\in\Q[[z]]$ has positive radius, because $Y(0)\neq c$. It is holomorphic at every $x_l$: a pole of $Y$ becomes a zero, and $Y(x_l)\neq c$. By (H2), $\Q(U(\alpha),Y'(\alpha))=\Q(U(\alpha),Y(\alpha))$. The series $z$, $U$, $Y'$ are independent. Let $S=\begin{pmatrix}0&1\\1&-c\end{pmatrix}$, so that $[Y':1]=S\cdot[Y:1]$ and $\det S=-1$, and put $\Mwv':=S\cdot\Mwv\cdot\operatorname{adj}(S)\in M_2(\Z[z,T])$. Then $\det\Mwv'=\Delta$, and $[Y':1]=\Mwv'\cdot[Y'(z^d):1]$ as meromorphic functions. This is the M\"obius equation for $Y'$. So we may assume that $Y$ is holomorphic at every $x_l$.

\emph{(ND).} Consider $y_l=(x_l;U(x_l),Y(x_l);U(x_{l+1}),Y(x_{l+1}))$. Put $e:=C\cdot Y(x_{l+1})+E$, with all entries at $(x_l,U(x_l))$. Then
\[
e\cdot(A-C\cdot Y(x_l))=A\cdot e-C\cdot(A\cdot Y(x_{l+1})+B)=\Delta\neq0
\]
by (H3). So $e\neq0$. The point $y_l$ lies on the graph of the transport over $\{C\cdot Y_2+E\neq0\}$. This graph is irreducible of dimension $3$ and contains the germ, so it is contained in $\overline\Gamma$. Moreover $\mathcal J(y_l)\neq0$ and $c_2(y_l)\neq0$.

\emph{Inequality.} Here $a=3$ (Theorem~\ref{p4:thm:4.3}), $\rhof=\rhol=0$ and $\upsilon=1$. Corollary~\ref{p6:thm:M} for $r=2$ reads $3\cdot0<1$.
\end{proof}

For $K$ one takes $\Mwv=\begin{pmatrix}0&T\\1&1\end{pmatrix}$, with $\Delta=-U$. The statement at a finite place is Proposition~\ref{p10:prop:10.31}.

\begin{theorem}[The affine fiber]\label{p8:thm:8.3}
Let $V=1+U\cdot\sigma V$. For every $d\ge2$, every $m\ge0$ and every algebraic $\alpha$ with $0<|\alpha|<1$ and $U(\alpha^{d^l})\neq0$ for all $l\ge0$ (for instance $\alpha$ real in $(0,1)$), the $m+2$ numbers $U(\alpha),\dlog U(\alpha),\dots,\dlog^mU(\alpha),V(\alpha)$ are algebraically independent over $\Q$.
\end{theorem}

\begin{proof}
This is a triangular root tower with all $e_i=1$, and $b_V=Y_{U_0}+z$, with value $U(x_l)$. (Ind) holds by Section~\ref{p7:sec:7.5.9}. Here $a=n+1$, and the inequality is $0<n+1-r$.
\end{proof}

\begin{example}[Independent values with dependent jets]\label{p8:ex:8.2}
Let $d=2$ and $Y=U+2Y(z^2)$. Then $Y=2\dlog U-U$. So $\partial_cY_c=-1$ for the family $Y_c=U+c+2Y_c(z^2)$, and $\dlog Y=2\dlog^2U-\dlog U$. The fiber is affine with an invariant point (Proposition~\ref{p7:prop:3.7}). Hypotheses of the type (H1)--(H3) hold. The values $U(\alpha)$, $Y(\alpha)$ are algebraically independent, but their jets are not.
\end{example}

\subsection{The H\'enon tower over \texorpdfstring{$z^d$}{z\^{}d}}\label{p8:sec:8.3}

Consider
\[
F(z)=z+F(z^d)^2+F(z^{d^2}),\qquad F(0)=0,
\]
with $f_1=F$ and $f_2=\sigma F$. Then $f_1=z+\sigma f_2+(\sigma f_1)^2$ and $f_2=\sigma f_1$. This is a polynomial automorphism of degree $2$ in the fiber. Its size factor is $2$, so the unit exponent and the size factor both enter the inequality.

\paragraph{Data}
The series $F$ lies in $z\Z_{\ge0}[[z]]$ and converges on $|z|<1$, with growth exponent $x:=\log_d2$ (Lemma~\ref{p7:lem:H4.1}, or Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2}). For (C) take $R_1=W_1-z-Y_2-Y_1^2$ and $R_2=W_2-Y_1$. Then $\mathcal J=-1$. (Ind) holds by paragraph~\ref{p7:sec:5.6}. One has $Y_1=W_2$ and $Y_2=W_1-z-W_2^2$, so $t_{\mathrm{root}}=1$ and $\rhof=0$. Resolution: one block, $c_1=1$, $E_1=X-W_2$, $E_2=X-(W_1-z-W_2^2)$, and $A=(2)$. So $\lambda=2$ and $\rhol=x$. No resolution has $\lambda<2$. Indeed $t_{\mathrm{fwd}}=2$: on every curve the level-$j$ point has degree $\asymp2^j$ in the level-$0$ point, by Lemma~\ref{p7:lem:H}. Conditions (ND) and (ND$_0$) hold at every $\alpha$, since $\mathcal J=-1$, $c_1=1$ and $F$ is holomorphic on the disc. By Theorem~\ref{p4:thm:4.9}, $a=(1+3x)/(1+x)$. Since $\lambda=2\le d$, the unit exponent is $\upsilon=1-x$, and Corollary~\ref{p6:thm:M} reads
\[
a\,(r-1)\,x<3-r.
\]

\begin{theorem}\label{p8:thm:8.4}
Let $d\ge2$ and let $\alpha$ be algebraic with $0<|\alpha|<1$.
\begin{enumerate}
\item[(a)] For every $d\ge2$, at least one of $F(\alpha)$, $F(\alpha^d)$ is transcendental.
\item[(b)] For every $d\ge4$, $F(\alpha)$ and $F(\alpha^d)$ are algebraically independent over $\Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $r=1$ the inequality is $0<2$. For $r=2$ it is $(1+3x)x<1+x$, that is, $3x^2<1$. The value of $x=\log_d2$ is $1$, $0.6309\ldots$ and $1/2$ for $d=2,3,4$. There is no tie, since $3x^2=1$ has no rational root.
\end{proof}

The transport and its inverse are polynomial over $\Q(\alpha)$. So part (b) says that for $d\ge4$ any two consecutive values $F(\alpha^{d^l})$, $F(\alpha^{d^{l+1}})$ are algebraically independent.

\begin{table}[ht]
\centering
\caption{The H\'enon tower over $z^d$: the largest $r$ proved.}\label{p8:tab:henon}
\begin{tabular}{p{6.2cm}|cccc}
\hline
$d$ & 2 & 3 & 4--8 & $\ge9$\\
\hline
largest $r$ proved, Theorem~\ref{p8:thm:8.4} ($a=a(\rhog)$) & 1 & 1 & 2 & 2\\
with $a=3$ (no growth information): $3(r-1)x<3-r$ & 1 & 1 & 1 ($d=8$ is the tie $x=1/3$) & 2\\
\hline
\end{tabular}
\end{table}

\begin{remark}[Comparison]\label{p8:rem:henon}
With $f_1=F$ and $f_2=\sigma F$ the pair satisfies the forward polynomial system $\sigma f_1=f_2$, $\sigma f_2=f_1-z-f_2^2$. This system is of the shape treated by Greuel \cite[Theorem~1]{Greuel}: each equation is polynomial in $z$, $f_1$, $f_2$ and one shifted function, with leading coefficient $1$. The same holds for the pair $U,W$, with $\sigma U=U-z$ and $(\sigma W)^t=W-U$. Theorem~\ref{p8:thm:8.4} does not use Greuel's theorem. Independence for $d=2,3$ is not reached here (Section~\ref{p11:sec:open}).
\end{remark}

\subsection{The mixed example with root degree \texorpdfstring{$2$}{2} and forward degree \texorpdfstring{$2$}{2} over \texorpdfstring{$z^d$}{z\^{}d}}\label{p8:sec:8.4}

Consider
\[
A(z)=z-1+B(z^d)+A(z^d)^4,\qquad B(z)=A(z^d)^2,\qquad A(0)=B(0)=1.
\]
This tower is neither a root tower nor a forward tower. Both the root degree and the size factor are $2$.

\paragraph{Data}
The series, the growth exponent $\log_d4=2x$ with $x:=\log_d2$, and (Ind) are in Section~\ref{p7:sec:7.5.7}. For (C) take $R_1=W_1-z+1-Y_2-Y_1^4$ and $R_2=W_2-Y_1^2$. Then $\mathcal J=-2Y_1$, which equals $-2A(z^d)\neq0$ on the germ. Since $Y_1=\pm W_2^{1/2}$, one has $t_{\mathrm{root}}=2$ and $\rhof=x$. Resolution: one block, $c_1=1$, $E_1=X^2-W_2$, $E_2=X-(W_1-z+1-W_2^2)$. The $W$-degrees satisfy $1\le2\cdot2$ and $2\le1\cdot2$. So the matrix $(a_{b,r})$ is $(2)$, $\lambda=2$ and $\rhol=x$. Condition (ND) at $\alpha$ is $A(\alpha^{d^{l+1}})\neq0$ for all $l\ge0$. It holds for real $\alpha\in(0,1)$, where $A\ge1$. (ND$_0$) holds, since $\mathcal J(y_\infty)=-2$. Here $a=(1+6x)/(1+2x)$ and $\upsilon=1-x$. Corollary~\ref{p6:thm:M} reads
\[
a\,r\,x<3-r.
\]

\begin{theorem}\label{p8:thm:8.5}
Let $d\ge2$ and let $\alpha$ be algebraic with $0<|\alpha|<1$ and $A(\alpha^{d^l})\neq0$ for all $l\ge1$ (for instance $\alpha$ real in $(0,1)$).
\begin{enumerate}
\item[(a)] If $d\ge3$, at least one of $A(\alpha)$, $A(\alpha^d)$ is transcendental.
\item[(b)] If $d\ge12$, then $A(\alpha)$ and $A(\alpha^d)$ are algebraically independent over $\Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
One has $\Q(A(\alpha),B(\alpha))=\Q(A(\alpha),A(\alpha^d)^2)$. For $r=1$ the inequality is $6x^2-3x-2<0$. It is true for $d\ge3$ and false for $d=2$, where $x=1$ and the value is $1$. For $r=2$ it is $12x^2<1$. It is true for $d\ge12$ and false for $d\le11$. There is no tie.
\end{proof}

\begin{table}[ht]
\centering
\caption{The mixed example over $z^d$.}\label{p8:tab:mixed}
\begin{tabular}{l|ccc}
\hline
$d$ & 2 & 3--11 & $\ge12$\\
\hline
largest $r$ proved & 0 & 1 & 2\\
\hline
\end{tabular}
\end{table}

\subsection{The coupled quadratic system over \texorpdfstring{$z^d$}{z\^{}d}}\label{p8:sec:8.5}

Consider
\[
A(z)=z+A(z^d)^2+B(z^d)^2,\qquad B(z)=z+A(z^d)B(z^d),\qquad A,B\in z\Z_{\ge0}[[z]].
\]
Here the root degree is $4$ and the size factor is $1$.

\paragraph{Data}
Section~\ref{p7:sec:7.5.8} gives the integrality, the growth exponent $x=\log_d2$, $t_{\mathrm{root}}=4$, the resolution $E_A=E_B=X^4-uX^2+v^2$ with $u=W_A-z$ and $v=W_B-z$, $\lambda=1$, (ND) at real $\alpha\in(0,1)$, and (Ind). So $\rhof=2x$, $\rhol=0$, $\upsilon=1$ and $a=(1+3x)/(1+x)$. Corollary~\ref{p6:thm:M} reads
\[
a\cdot2x<3-r.
\]

\begin{theorem}\label{p8:thm:8.6}
Let $\alpha$ be real algebraic with $0<\alpha<1$. If $d\ge4$, at least one of $A(\alpha)$, $B(\alpha)$ is transcendental. If $d\ge9$, then $A(\alpha)$ and $B(\alpha)$ are algebraically independent over $\Q$.
\end{theorem}

\begin{proof}
For $r=1$ the inequality is $3x^2<1$, which holds for $d\ge4$. For $r=2$ it is $6x^2+x-1<0$, that is, $x<1/3$. This holds for $d\ge9$. At $d=8$ there is the tie $x=1/3$.
\end{proof}

\begin{table}[ht]
\centering
\caption{The coupled quadratic system over $z^d$.}\label{p8:tab:coupled}
\begin{tabular}{l|ccc}
\hline
$d$ & 2, 3 & 4--8 & $\ge9$\\
\hline
largest $r$ proved & 0 & 1 & 2\\
\hline
\end{tabular}
\end{table}

\subsection{Nonlinear towers over a general \texorpdfstring{$p$}{p}: the mixed tower and the H\'enon tower over \texorpdfstring{$p=z^k+z^d$}{p = z\^{}k + z\^{}d}}\label{p8:sec:8.6}

The two towers of this subsection illustrate the Main Theorem over a transformation $p\neq cz^k$. They are nonlinear. The first has root degree $2$ and forward degree $2$. The second is a polynomial automorphism of degree $2$. Every hypothesis is proved, including (Ind). Here $a=n+1=3$ by Theorem~\ref{p4:thm:4.3}. The defect of $p$ is positive (Corollary~\ref{p4:cor:4.12}). In this subsection $\sigma g=g\circ p$.

Let $d>k\ge2$ and $p=z^k+z^d$. Then $p\neq cz^k$. Consider
\begin{equation}\label{p8:eq:P6.1}
A(z)=z-1+B(p(z))+A(p(z))^4,\qquad B(z)=A(p(z))^2,\qquad A(0)=B(0)=1,
\end{equation}
with $f_1=A$, $f_2=B$ and $n=2$. This is the tower of Section~\ref{p8:sec:8.4} with $z^d$ replaced by $p$. It is not a triangular root tower, because the first equation contains $(A\circ p)^4$ and $B\circ p$. It is not a forward tower, because its root degree is $2$.

\subsubsection{The polynomial}

\begin{lemma}\label{p8:lem:6.1}
\begin{enumerate}
\item[(a)] $p$ is increasing on $[0,\infty)$. There is a unique $z_*\in(1/2,1)$ with $p(z_*)=z_*$. One has $p(x)<x$ on $(0,z_*)$, and $\mu_*:=p'(z_*)>k$.
\item[(b)] $\Omega:=\{|z|<z_*\}$ satisfies $p(\Omega)\subset\Omega$, and $p^l(z)\to0$ on $\Omega$. For $0<|\alpha|<z_*$ one has $p^l(\alpha)\neq0$ for all $l$.
\item[(c)] For $x_0\in(0,z_*)$ let $q_m\in(0,z_*)$ be the point with $p^m(q_m)=x_0$. Then $q_m$ increases to $z_*$, and $z_*-q_m\ge\mu_*^{-m}(z_*-x_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $p(x)/x=x^{k-1}+x^{d-1}$ is increasing on $(0,\infty)$. It is at most $1/2+1/4$ at $x=1/2$ (since $k\ge2$, $d\ge3$), and it equals $2$ at $x=1$. Moreover $p'(z_*)=kz_*^{k-1}+dz_*^{d-1}=k+(d-k)z_*^{d-1}$.

(b) One has $|p(z)|\le p(|z|)<|z|$. The decreasing sequence $p^l(|z|)$ tends to a fixed point of $p$ in $[0,z_*)$, which is $0$. If $p(w)=0$ with $w\neq0$, then $w^{d-k}=-1$, so $|w|=1>z_*$.

(c) $p$ is an increasing bijection of $[0,z_*]$, and $p'$ is increasing. So $z_*-q_{m-1}=p(z_*)-p(q_m)\le\mu_*(z_*-q_m)$.
\end{proof}

\subsubsection{Series and convergence}

\begin{lemma}\label{p8:lem:6.2}
\begin{enumerate}
\item[(a)] The system~\eqref{p8:eq:P6.1} has a unique solution in $\C[[z]]^2$ with $A(0)=B(0)=1$. Moreover $A-1,B-1\in z\Z_{\ge0}[[z]]$.
\item[(b)] $A$ and $B$ converge on $\Omega$. On $(0,z_*)$ they are increasing, $B\ge1$, and $A(x)\ge x+A(p(x))^4>1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $A=1+a$ and $B=1+b$. Then $b=2(a\circ p)+(a\circ p)^2$ and $a=z+b\circ p+2b+b^2$. The coefficient $b_m$ involves the $a_i$ with $i\le m/k<m$. The coefficient $a_m$ involves $b_m$ and the $b_i$ with $i<m$. So the coefficients are determined in the order $b_1,a_1,b_2,a_2,\dots$, and they are nonnegative integers, since $p$ has nonnegative integer coefficients.

(b) The map $\mathcal T(A):=z-1+(A\circ p\circ p)^2+(A\circ p)^4$ is monotone for the coefficientwise order on series with nonnegative coefficients. One has $\mathcal T(1)=1+z\ge1$, and the iterates $A^{(i)}:=\mathcal T^i(1)$ increase coefficientwise to $A$. On $[0,1/40]$ one has $p(x)\le2x^2$ and $p(p(x))\le8x^4$. Assume $A^{(i)}(y)\le1+2y$ on $[0,1/40]$. Then for $x$ in this interval
\[
A^{(i+1)}(x)\le x-1+(1+16x^4)^2+(1+4x^2)^4\le1+x+0.001x+0.41x\le1+2x.
\]
Here $(1+16x^4)^2\le1+33x^4$ and $33x^3\le0.001$, and $(1+4x^2)^4\le\exp(16x^2)\le1+16.4x^2$ and $16.4x\le0.41$. So $A^{(i)}\le1.05$ on $[0,1/40]$ for all $i$. Let $x_0=1/40$ and let $q_m$ be as in Lemma~\ref{p8:lem:6.1}(c). Put $M_0:=1.05$ and $M_{m+1}:=2M_m^4$. By induction on $m$, $A^{(i)}\le M_m$ on $[0,q_m]$ for all $i$. Indeed, for $x\in[0,q_m]$ the points $p(x)$ and $p(p(x))$ lie in $[0,q_{m-1}]$, and $A^{(i+1)}(x)\le x-1+M_{m-1}^2+M_{m-1}^4\le2M_{m-1}^4$. As $q_m\to z_*$ and the coefficients are nonnegative, $A$ converges on $|z|<z_*$. So does $B=(A\circ p)^2$. On $(0,z_*)$ one has $B\circ p\ge1$, so $A(x)\ge x+A(p(x))^4$ and $A\ge1+x$.
\end{proof}

\subsubsection{Independence}

Over $z^d$ the independence of such towers follows from the criterion of Section~\ref{p7:sec:7.5}, which uses Galois descent. Over $p$ there is no group. The proof below replaces descent by a divisibility of ideals, and growth along the real axis excludes algebraic functions.

\begin{proposition}[(Ind)]\label{p8:prop:6.3}
For all $d>k\ge2$ the series $z$, $A$, $B$ are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
Let $K_0:=\C(z)$ and let $\overline K_0$ be an algebraic closure. Put $w:=(A,B)$ and $\varphi_c(Y_1,Y_2):=(c-1+Y_2+Y_1^4,\ Y_1^2)$. Then $w=\varphi_z(\sigma w)$ and $\sigma^{l-1}w=\varphi_{p^{l-1}(z)}(\sigma^lw)$, where $\sigma g=g\circ p$.

\emph{Step 1 ($A$ is transcendental over $K_0$).} Fix $x_0\in(0,z_*)$ and $q_m$ as in Lemma~\ref{p8:lem:6.1}(c). By Lemma~\ref{p8:lem:6.2}(b), $A(q_m)\ge A(q_{m-1})^4$. So $\log A(q_m)\ge4^m\log A(x_0)$ with $\log A(x_0)>0$, while $z_*-q_m\ge c\,\mu_*^{-m}$. Along $q_m\to z_*$ this gives $\log A(x)\ge c'(z_*-x)^{-\log4/\log\mu_*}$. A function algebraic over $\C(z)$ and analytic on $(0,z_*)$ is $O((z_*-x)^{-\kappa})$ as $x\to z_*$, by its Puiseux expansion at $z_*$. So $A$ is transcendental, and $\trdeg_{K_0}K_0(A,B)\ge1$.

\emph{Step 2 (the ideals of the points $\sigma^lw$).} Suppose that $\trdeg_{K_0}K_0(A,B)=1$. The ideal of $w$ in $K_0[Y_1,Y_2]$ is $(P)$, with $P$ irreducible of total degree $D_0\ge1$. For $l\ge0$ let $\mathfrak q_l$ be the ideal of $\sigma^lw$ in $K_0[Y]$. The map $\sigma^l$ is an isomorphism of $K_0$ onto $\C(p^l(z))$ that carries $w$ to $\sigma^lw$. So $\trdeg_{\C(p^l(z))}\C(p^l(z))(\sigma^lw)=1$. Since $K_0$ is algebraic over $\C(p^l(z))$, it follows that $\trdeg_{K_0}K_0(\sigma^lw)=1$ and $\mathfrak q_l=(P_l)$ with $P_l$ irreducible. The polynomial $P^{\sigma^l}$ ($\sigma^l$ applied to the coefficients) has total degree $D_0$ and vanishes at $\sigma^lw$. So $P_l$ divides it, and $1\le\deg P_l\le D_0$. Over $z^d$, Galois descent gives $P_l=P^{\sigma^l}$. Over $p$ there is no group, and the divisibility is enough. Let $\mathcal C_l\subset\mathbb A^2(\overline K_0)$ be the zero set of $P_l$. It is a reduced curve of degree at most $D_0$.

\emph{Step 3 (the maps).} Put $h_l:=\varphi_{p^{l-1}(z)}$. The polynomial $P_{l-1}\circ h_l$ vanishes at $\sigma^lw$, so it lies in $(P_l)$. Hence $h_l$ maps $\mathcal C_l$ into $\mathcal C_{l-1}$. The fibers of $h_l$ have at most $2$ points, since $Y_1^2$ and then $Y_2$ are determined. So $h_l$ is nonconstant on every irreducible component $\mathcal C'$ of $\mathcal C_l$. The closure of $h_l(\mathcal C')$ is an irreducible component $\mathcal C''$ of $\mathcal C_{l-1}$, and $\overline K_0(\mathcal C')$ has degree at most $2$ over $h_l^*\overline K_0(\mathcal C'')$. A place $v$ of $\mathcal C'$ lies over a place $u$ of $\mathcal C''$ with ramification index $e\in\{1,2\}$, and $v(h_l^*g)=e\cdot u(g)$.

\emph{Step 4 (a place at infinity).} Fix $j$, a component $\mathcal C'_j$ of $\mathcal C_j$, and a place $v_j$ of it at which one of the coordinate functions has a pole. Let $\mathcal C'_{j-i}$ be the successive images and $v_{j-i}$ the places below, normalized. Let $(A_i,B_i)$ be the pole orders at $v_{j-i}$ of the coordinates $(Y_1,Y_2)$ of $\mathcal C'_{j-i}$. The pole order of a coordinate function at a place of a plane curve is at most the degree of the curve. So $A_i,B_i\le D_0$. The coordinates of $\mathcal C'_{j-i-1}$, pulled back, are $(c-1+Y_2+Y_1^4,\ Y_1^2)$ with $c=p^{j-i-1}(z)\in\overline K_0$, a constant of the function field. This is the rule of Lemma~\ref{p7:lem:H} with $k=2$, $m=4$ and $e_i\in\{1,2\}$, where $k$ and $m$ are the letters of that lemma.

\emph{Step 5.} Lemma~\ref{p7:lem:H}, a statement about integer sequences, gives $A_j\ge2^{j-l_0}$ with $l_0\le\log_2D_0+2$. This contradicts $A_j\le D_0$ for large $j$. So the transcendence degree is not $1$. By Step~1 it is $2$.
\end{proof}

\begin{remark}\label{p8:rem:6.4}
As a numerical check, the $35$ monomials of degree at most $4$ in $(z,A,B)$ were found to be linearly independent for $p=z^2+z^3$, $z^3+z^4$ and $z^2+z^5$, at truncations $300$ and $600$. This check is not used in any proof.
\end{remark}

\begin{remark}[The H\'enon tower over $p$]\label{p8:rem:6.5}
Let $F(z)=z+F(p(z))^2+F(p(p(z)))$, $F(0)=0$, $p=z^k+z^d$, and put $f_1=F$, $f_2=F\circ p$. This is a forward tower with constant leading coefficient: the inverse transport $(Y_2,\ Y_1-z-Y_2^2)$ is read forward. So it has the shape (S2).

\emph{Convergence.} The iterates $F^{(i+1)}=z+(F^{(i)}\circ p)^2+F^{(i)}\circ p\circ p$, with $F^{(0)}=0$, increase coefficientwise. On $[0,1/4]$, $F^{(i)}(x)\le2x$ implies $F^{(i+1)}(x)\le x+16x^4+16x^4\le2x$. Let $M_0=1$, $M_{m+1}=1+M_m+M_m^2$, and let $q_m$ be as in Lemma~\ref{p8:lem:6.1}(c) for $x_0=1/4$. Then $F^{(i)}\le M_m$ on $[0,q_m]$. So $F$ converges on $\Omega$.

\emph{Independence.} On $(0,z_*)$, $F$ is increasing and $F(x)\ge x+F(p(x))^2$. If $F$ were bounded with supremum $b$, letting $x\to z_*$ would give $b\ge z_*+b^2$. This is impossible, as $b-b^2\le1/4<z_*$. So $F(x_0)\ge2$ for some $x_0$, and $F(q_m)\ge2^{2^m}$. This excludes transcendence degree $0$ as in Step~1 of the proof of Proposition~\ref{p8:prop:6.3}. Transcendence degree $1$ is excluded by Steps 2--5 of that proof, with $\varphi_c=(c+Y_2+Y_1^2,\ Y_1)$, an automorphism ($e=1$), and with Lemma~\ref{p7:lem:H} for $k=1$, $m=2$.

\emph{Data.} $\mathcal J=-1$, $t_{\mathrm{root}}=1$, one block, $c_1=1$, $\lambda=2$. Conditions (ND) and (ND$_0$) hold at every $\alpha\in\Omega\setminus\{0\}$, and $a=3$.

\emph{Result.} The inequality~\eqref{p6:eq:6.1} reads $3((r-1)x+\lamp-1)<3-r$. So at least one of $F(\alpha)$, $F(p(\alpha))$ is transcendental if $d^3<k^5$ (for $d=k+1$: every $k\ge2$). They are algebraically independent if $8d^3<k^4$ (for $d=k+1$: $k\ge11$). This is the forward inequality of Corollary~\ref{p6:cor:6.5}.
\end{remark}

\subsubsection{The value theorems over \texorpdfstring{$p$}{p}}

\paragraph{Data of the Main Theorem for the mixed tower over $p$}
For (C) take $R_1=W_1-z+1-Y_2-Y_1^4$ and $R_2=W_2-Y_1^2$. Then $\mathcal J=-2Y_1$, which equals $-2A(p(z))\neq0$ on the germ. (Ind) is Proposition~\ref{p8:prop:6.3}. For (\(\Omega\)) take the disc $|z|<z_*$. One has $\overline\Gamma=\mathcal Z$, the graph of a polynomial map of $(z,Y)$. So $t_{\mathrm{root}}=2$ and $\rhof=x:=\log_k2$. Resolution: one block, $c_1=1$, $E_1=X^2-W_2$, $E_2=X-(W_1-z+1-W_2^2)$, and the matrix $(a_{b,r})$ is $(2)$. So $\lambda=2$ and $\rhol=x$. Condition (ND) at $\alpha\in\Omega$ is $A(p^{l+1}(\alpha))\neq0$ for all $l\ge0$. It holds for real $\alpha\in(0,z_*)$. (ND$_0$) holds, since $\mathcal J(y_\infty)=-2$. Here $a=3$. Since $d\ge3>\lambda$, the unit exponent is $\upsp=\lamp-x=\log_k(d/2)$.

\begin{theorem}\label{p8:thm:8.7}
Let $d>k\ge2$, $p=z^k+z^d$, $z_*$ the positive fixed point of $p$, and $A$, $B$ as in~\eqref{p8:eq:P6.1}. Let $\alpha$ be algebraic with $0<|\alpha|<z_*$ and $A(p^l(\alpha))\neq0$ for all $l\ge1$ (for instance $\alpha$ real in $(0,z_*)$).
\begin{enumerate}
\item[(a)] If $8d^3<k^5$, at least one of $A(\alpha)$, $A(p(\alpha))$ is transcendental.
\item[(b)] If $64d^3<k^4$, then $A(\alpha)$ and $A(p(\alpha))$ are algebraically independent over $\Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
One has $\Q(A(\alpha),B(\alpha))=\Q(A(\alpha),A(p(\alpha))^2)$. Apply the Main Theorem with $n=2$, $a=3$, $\rhof=\rhol=x$ and $\upsp=\lamp-x$. The inequality is $3(rx+\lamp-1)<3-r$. For $r=1$ it is $x+\lamp<5/3$, that is, $(2d)^3<k^5$. For $r=2$ it is $2x+\lamp<4/3$, that is, $(4d)^3<k^4$.
\end{proof}

\begin{theorem}[The H\'enon tower over $p$]\label{p8:thm:8.8}
Let $d>k\ge2$, $p=z^k+z^d$, $F(z)=z+F(p(z))^2+F(p(p(z)))$ with $F(0)=0$, and let $\alpha$ be algebraic with $0<|\alpha|<z_*$. If $d^3<k^5$, at least one of $F(\alpha)$, $F(p(\alpha))$ is transcendental (for $d=k+1$: every $k\ge2$). If $8d^3<k^4$, they are algebraically independent (for $d=k+1$: $k\ge11$).
\end{theorem}

\begin{proof}
Convergence and (Ind) are in Remark~\ref{p8:rem:6.5}. One has $\mathcal J=-1$, $t_{\mathrm{root}}=1$, one block, $c_1=1$ and $\lambda=2$. Conditions (ND) and (ND$_0$) hold at every $\alpha\in\Omega\setminus\{0\}$. Here $a=3$ and $\upsp=\lamp-x$. The inequality is $3((r-1)x+\lamp-1)<3-r$.
\end{proof}

\begin{table}[ht]
\centering
\caption{The largest $r$ proved for $(A(\alpha),A(p(\alpha)))$, $p=z^k+z^d$. Ties count as failures.}\label{p8:tab:8.3}
\begin{tabular}{l|cccc}
\hline
$k$ & $d=k+1$ & $d=k+2$ & $d=k+3$ & $d=2k-1$\\
\hline
2, 3 & 0 & 0 & 0 & 0\\
4 & 1 & 0 & 0 & 0\\
5 & 1 & 1 & 0 & 0\\
6 & 1 & 1 & 1 & 0\\
8, 11, 16, 32, 66 & 1 & 1 & 1 & 1\\
67 & 2 & 1 & 1 & 1\\
128 & 2 & 2 & 2 & 1\\
\hline
\end{tabular}
\end{table}

With $d=k+1$ one gets $r=1$ from $k=4$ on, and $r=2$ from $k=67$ on. Two exact ties lie just outside the columns shown: $(k,d)=(8,16)$ for $r=1$ of Theorem~\ref{p8:thm:8.7} ($8d^3=k^5$), and $(64,128)$ for $r=2$ of Theorem~\ref{p8:thm:8.8} ($8d^3=k^4$; Theorem~\ref{p8:thm:8.8} is not tabulated). Further ties of Theorem~\ref{p8:thm:8.7} ($64d^3=k^4$) occur at $(216,324)$, $(512,1024)$ and $(1000,2500)$. At a tie the inequality fails. The exact ties $(k,d)$ with $d>k\ge2$ of the four integer conditions are the following families, found by comparing prime valuations. Each fails the strict inequality. None of them lies in a displayed row and column of Table~\ref{p8:tab:8.3}.
\begin{itemize}
\item $d^3=k^5$ (Theorem~\ref{p8:thm:8.8}, $r=1$): $(k,d)=(u^3,u^5)$, $u\ge2$. The first are $(8,32)$, $(27,243)$, $(64,1024)$.
\item $8d^3=k^4$ (Theorem~\ref{p8:thm:8.8}, $r=2$): $(k,d)=(8u^3,8u^4)$, $u\ge2$. The first are $(64,128)$, $(216,648)$, $(512,2048)$.
\item $8d^3=k^5$ (Theorem~\ref{p8:thm:8.7}, $r=1$): $(k,d)=(8w^3,16w^5)$, $w\ge1$. The first are $(8,16)$, $(64,512)$, $(216,3888)$.
\item $64d^3=k^4$ (Theorem~\ref{p8:thm:8.7}, $r=2$): $(k,d)=(8u^3,4u^4)$, $u\ge3$. The first are $(216,324)$, $(512,1024)$, $(1000,2500)$.
\end{itemize}
The loss against $p=z^k$ (Theorem~\ref{p8:thm:8.5}: $r=1$ from $d\ge3$, $r=2$ from $d\ge12$) has two sources, both visible in~\eqref{p6:eq:6.1}: $a=3$ instead of $a(\rhog)$, and $\lamp>1$.

\paragraph{Root towers over a general $p$}
For a triangular root tower over $p$ with (Ind) and (ND), one has $\trdeg\ge r$ whenever $r<(n+1)(2-\lamp-\rho)$, where $\rho=\log_k(e_1\cdots e_n)$ (Corollary~\ref{p6:cor:6.3}(i)). Table~\ref{p8:tab:rootp} gives the largest such $r$ for $n=2,\dots,7$.

\begin{table}[ht]
\centering
\caption{Root towers over a general $p$: the largest $r$ with $r<(n+1)(2-\lamp-\rho)$.}\label{p8:tab:rootp}
\begin{tabular}{l|cccccc}
\hline
$(k,d,t)$ & 2 & 3 & 4 & 5 & 6 & 7\\
\hline
$(4,5,2)$ & 1 & 1 & 1 & 2 & 2 & 2\\
$(8,9,2)$ & 1 & 2 & 3 & 3 & 4 & 4\\
$(9,10,3)$ & 1 & 1 & 2 & 2 & 3 & 3\\
$(16,17,2)$ & 2 & 2 & 3 & 4 & 5 & 5\\
$(16,20,4)$ & 1 & 1 & 2 & 2 & 2 & 3\\
$(27,28,3)$ & 1 & 2 & 3 & 3 & 4 & 5\\
\hline
\end{tabular}
\end{table}

Here (Ind) is a hypothesis. No independence theorem for root towers over a general $p$ is proved in this paper. Section~\ref{p7:sec:7.5} is for $z^d$, and Section~\ref{p8:sec:8.6} proves (Ind) only for the two towers above.

\begin{table}[ht]
\centering
\caption{The unit exponent. The largest $r$ from~\eqref{p6:eq:6.1} with $a=n+1$, for $(k,d,t_{\mathrm{root}},\lambda)$. Each cell gives: with (ND$_0$) / without (ND$_0$) ($\upsp=\max(\lamp-\rhol,1)$) / with $\upsp$ replaced by the larger value $\lamp$.}\label{p8:tab:8.4}
\begin{tabular}{l|ccccc}
\hline
$(k,d,t_{\mathrm{root}},\lambda)$ & $n=2$ & $n=3$ & $n=4$ & $n=5$ & $n=7$\\
\hline
$(9,10,1,2)$ & 1/1/1 & 2/1/1 & 2/1/1 & 2/2/1 & 2/2/2\\
$(16,17,1,2)$ & 2/1/1 & 2/1/1 & 2/2/2 & 2/2/2 & 3/2/2\\
$(32,40,1,2)$ & 2/1/1 & 2/2/2 & 2/2/2 & 3/2/2 & 3/3/2\\
$(27,30,1,3)$ & 1/1/1 & 2/1/1 & 2/1/1 & 2/1/1 & 2/2/2\\
$(5,6,1,1)$ & 2/2/2 & 3/3/3 & 4/4/4 & 5/5/5 & 7/7/7\\
\hline
\end{tabular}
\end{table}

The cell $(27,30,1,3)$, $n=5$ of Table~\ref{p8:tab:8.4} is $2/1/1$. Without (ND$_0$), $r=2$ is an exact tie and fails. In the integer form~\eqref{p8:eq:8.0} the tie is $(3^2\cdot81)^6=3^{36}=27^{10}\cdot3^6$. The cell $(16,17,1,2)$, $n=3$, $r=2$ without (ND$_0$) is also an exact tie, $(2^2\cdot32)^4=2^{28}=16^6\cdot2^4$, and fails.

\subsection{Remark: B\"ottcher coordinates}\label{p8:sec:8.7}

This subsection describes a case in which the Main Theorem over a general $p$ applies but a published theorem gives more. It is a consistency check of the Main Theorem over a general $p$, not an application.

\begin{remark}[B\"ottcher coordinates, weaker than Zorin's theorem for linear systems]\label{p8:rem:bottcher}
Let $p=cz^k+\dots+c_dz^d$ with $d>k$, let $\beta$ be the B\"ottcher coordinate at $0$, so that $\beta\circ p=c\beta^k$ and $\beta=z+\cdots$, and put $L=z\beta'/\beta$. Then $L$ satisfies the linear equation
\[
L(z)=\frac{zp'(z)}{k\,p(z)}\,L(p(z)).
\]
So $L,\delta L,\dots,\delta^{m-1}L$ (with $\delta=z\,d/dz$) form a linear triangular system with coefficients rational in $z$. After clearing denominators in $z$ it is a triangular rational fiber (Section~\ref{p8:sec:8.2}) with all $e_i=1$ and $\lambda=1$. Assume that $z,L,\dots,\delta^{m-1}L$ are algebraically independent, and let $\alpha$ be an algebraic point of the basin with $p^j(\alpha)\neq0$ and $p'(p^j(\alpha))\neq0$ for all $j$. Then Corollary~\ref{p6:cor:6.3}(i) gives $\trdeg_\Q\Q(L(\alpha),\dots,\delta^{m-1}L(\alpha))\ge r$ for every $r<(m+1)(2-\lamp)$. This is weaker than Zorin's theorem for linear systems \cite[Theorem~1, Corollaries~3 and~4]{Zor}. That theorem gives transcendence degree at least $m+1-\lamp$ for such systems, and full independence for $\lamp<2$.
\end{remark}
\section{Algebraic values above the threshold}\label{sec:heights}

This section proves Theorem~\ref{intro:thm:heights} and its consequences for the values $G(1/b)$ of
\[
G(z)=z+G(z^d)^t,\qquad G(0)=0,
\]
at the reciprocals of integers $b\ge2$. Theorem~\ref{intro:thm:scalar} gives the transcendence of $G(1/b)$ when $2\rho^2<1$, where $\rho=\log_dt$. In the proof of the Main Theorem the analytic gain of an auxiliary polynomial at level $j$ is compared with the degree $t^j$ of the level field. Above the threshold the gain no longer pays for this degree at a single base. The idea of this section is to let one auxiliary polynomial serve many bases at once. This is the strategy of Masser and of Boxall, Jones and Schmidt for counting algebraic values \cite{Masser11,BoxallJones15,BJS22}, carried out along the tower of the functional equation. A block of its coefficients is a polynomial $Q(z)$ that must vanish at $z=b^{-d^n}$ for every base $b$ at which $G(1/b)$ has a good algebraic approximation. The factors $b^{d^n}z-1$ of $Q$ are then paid for together, by the Mahler measure of $Q$. The argument uses the two ingredients of the proof of Theorem~\ref{intro:thm:scalar}. The first is a Siegel lemma driven by the growth of $G$, which produces the exponent $a(\rhog)$ of Theorem~\ref{p12:thm:A} with $n=1$ and $\rhog=\rho$. The second is a zero estimate, here in the sharper form of Theorem~\ref{p3:thm:one}(b). The threshold $2\rho^2=1$ reappears as the sign of the exponent $\eta_1$ in Theorem~\ref{intro:thm:heights}.

\subsection{Notation}\label{h:sec:notation}

Throughout the section $d,t\ge2$ are integers, $G\in\Z[[z]]$ is the series above, and
\[
\rho:=\log_dt,\qquad\theta_g:=\frac{\rho}{1+\rho},\qquad a:=1+\theta_g=\frac{1+2\rho}{1+\rho}.
\]
These are the growth exponent $\rhog=\rho$ of $G$ (Example~\ref{p12:ex:A}), the number $\theta_g$ of Proposition~\ref{p12:prop:A.3}, and the Siegel exponent $a(\rhog)$ of Theorem~\ref{p12:thm:A} for $n=1$. Note that $t=d^\rho$, $t^n=(dt)^{n\theta_g}$ and $d^n=(dt)^{n(1-\theta_g)}$. Logarithms in this section are natural logarithms. For an integer $b\ge2$ put
\[
L:=\log b,\qquad x_i:=b^{-d^i},\qquad y_i:=G(x_i)\qquad(i\ge0).
\]
The functional equation at $x_i$ reads $y_i=x_i+y_{i+1}^t$.

For an algebraic number $\beta$ in a number field $F$ we use the normalization of Section~\ref{p1:sec:1.1} and write $h(\beta)=h_\infty(\beta)+h_f(\beta)$, with
\[
h_\infty(\beta):=\frac1{[F:\Q]}\sum_\sigma\log^+|\sigma\beta|,\qquad h_f(\beta):=\frac1{[F:\Q]}\sum_v\log^+\nrm{\beta}_v,
\]
the sums running over the embeddings $\sigma$ of $F$ and over its finite places $v$. Both parts are independent of $F$ and invariant under conjugation. For $\beta\in\Q$ with $\beta=u/v$ in lowest terms we have $h_f(\beta)\le\log|v|$, with equality when $|u|\le|v|$. In particular $h_f(x_i)=d^iL$.

Two constants are fixed for the whole section:
\[
c_0:=128(dt+2),\qquad A:=6c_0.
\]

\subsection{Growth and spanning}\label{h:sec:span}

The first lemma is the explicit form of Proposition~\ref{p12:prop:A.2} for $G$, with a bound for the coefficients of the powers of $G$.

\begin{lemma}\label{h:lem:growth}
\begin{enumerate}
\item[(a)] $x\le G(x)\le2x$ for $0\le x\le1/2$. In particular $G(1/2)\le1$, and $y_i\le\frac32x_i$ for all $i$.
\item[(b)] $G$ converges on the unit disc, and $\log\max(1,G(e^{-s}))\le t\,s^{-\rho}$ for all $s>0$.
\item[(c)] For all integers $u,v\ge0$,
\[
0\le[z^u]G^v\le\exp\bigl((1+t)\,u^{\theta_g}v^{1-\theta_g}\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $G_0:=0$ and $G_{k+1}:=z+G_k(z^d)^t$. The coefficients of the $G_k$ are nonnegative integers and increase to those of $G$.

(a) Suppose $G_k(x)\le2x$ on $[0,1/2]$. For $0\le x\le1/2$ we have $2x^d\le1/2$ and $4x^3\le1/2$, so
\[
G_{k+1}(x)\le x+(2x^d)^t\le x+(2x^d)^2\le x+4x^4\le2x.
\]
Letting $k\to\infty$ gives $G(x)\le2x$, and $G(x)\ge x$ is clear. Then $y_i=x_i+y_{i+1}^t\le x_i+(2x_i^d)^2\le x_i+4x_i^4\le\frac32x_i$.

(b) Put $l_k(s):=\log\max(1,G_k(e^{-s}))$. Since $G_{k+1}(e^{-s})\le1+\max(1,G_k(e^{-ds}))^t$, we get $l_{k+1}(s)\le t\,l_k(ds)+\log2$. By (a), $l_k(s)=0$ for $s\ge\log2$. For $s<\log2$ let $j\ge1$ be least with $d^js\ge\log2$. Iterating $j$ times gives $l_k(s)\le(1+t+\dots+t^{j-1})\log2\le t^j\log2$. Since $d^{j-1}s<\log2$, we have $t^{j-1}=(d^{j-1})^\rho<(\log2/s)^\rho$. So $l_k(s)\le t(\log2)^{1+\rho}s^{-\rho}\le ts^{-\rho}$, uniformly in $k$. Letting $k\to\infty$ gives the bound and the convergence.

(c) The coefficients of $G^v$ are nonnegative. So $[z^u]G^v\le e^{us}G(e^{-s})^v\le\exp(us+vts^{-\rho})$ for every $s>0$, by (b). For $u\ge v\ge1$ take $s=(v/u)^{1/(1+\rho)}$. Then $us=u^{\theta_g}v^{1-\theta_g}$ and $vs^{-\rho}=u^{\theta_g}v^{1-\theta_g}$. For $u<v$ the coefficient is $0$, since $\ord G=1$. For $v=0$ the bound is clear.
\end{proof}

The auxiliary polynomials below need a large set of monomials $z^iY^k$ whose values $z^iG^k$ are independent modulo a power of $z$. The zero estimate provides it. Theorem~\ref{p3:thm:one}(b) bounds the order of a polynomial of small degree, and orders add under multiplication. So polynomials of every order can be built from a few of small degree.

\begin{lemma}\label{h:lem:span}
Let $\alpha\ge\beta\ge4dt+8$ be integers, and let $V(\alpha,\beta)$ be the $\Q$-span of the series $z^iG^k$ with $0\le i\le\alpha$ and $0\le k\le\beta$. Every integer $j$ with $0\le j\le\alpha\beta/c_0$ is the order of a nonzero element of $V(\alpha,\beta)$. Hence, for every $\mu\le\alpha\beta/c_0+1$, there is a set of $\mu$ monomials $z^iY^k$ with $i\le\alpha$ and $k\le\beta$ whose values $z^iG^k$ form a basis of $\Q[[z]]/(z^\mu)$.
\end{lemma}

\begin{proof}
Put $\lambda:=\alpha/\beta\ge1$, $C_3:=4\sqrt{2dt+4}$ and $\eta':=1/(4dt+8)$. Then $c_0=4C_3^2$.

\emph{Step 1.} For every real $s\ge1$ there is $0\ne Q_s\in\Q[z,Y]$ with $\deg_zQ_s\le\lambda s$, $\deg_YQ_s\le s$ and
\[
\lambda s^2/2\le\ord Q_s(z,G)\le(2dt+4)\lambda s^2.
\]
Indeed, let $\alpha':=\lfloor\lambda s\rfloor$ and $\beta':=\lfloor s\rfloor$. The space $V(\alpha',\beta')$ has dimension $n':=(\alpha'+1)(\beta'+1)>\lambda s^2$, because $G$ is transcendental over $\C(z)$ (Proposition~\ref{p7:prop:5.5}). The nonzero elements of an $n'$-dimensional space of power series take exactly $n'$ distinct orders. So some element has order at least $n'-1\ge\max(3,\lambda s^2-1)\ge\lambda s^2/2$. By Theorem~\ref{p3:thm:one}(b) every nonzero element has order at most $(1+dt)\alpha'\beta'+\beta'^2+\alpha'\le(dt+3)\lambda s^2\le(2dt+4)\lambda s^2$.

\emph{Step 2.} For every integer $j\ge0$ there is $0\ne R_j\in\Q[z,Y]$ with $\ord R_j(z,G)=j$,
\[
\deg_zR_j\le C_3\sqrt{\lambda j}+(2dt+4)\lambda,\qquad\deg_YR_j\le C_3\sqrt{j/\lambda}.
\]
We argue by induction on $j$. If $j<(2dt+4)\lambda$, take $R_j=z^j$. Otherwise put $s:=\sqrt{j/((2dt+4)\lambda)}\ge1$ and $v:=\ord Q_s(z,G)$. By Step 1, $\eta'j\le v\le j$, and $v\ge1$ since $\eta'j\ge1/2$. Put $R_j:=Q_sR_{j-v}$. Orders add, so $\ord R_j(z,G)=j$. Since $j-v\le(1-\eta')j$,
\[
\deg_YR_j\le s+C_3\sqrt{(1-\eta')j/\lambda}=\sqrt{j/\lambda}\,\Bigl(\frac1{\sqrt{2dt+4}}+C_3\sqrt{1-\eta'}\Bigr)\le C_3\sqrt{j/\lambda},
\]
because $C_3(1-\sqrt{1-\eta'})\ge C_3\eta'/2=1/\sqrt{2dt+4}$. The bound for the degree in $z$ is the same computation with $\lambda s=\sqrt{\lambda j}/\sqrt{2dt+4}$.

\emph{Step 3.} Let $j\le\alpha\beta/c_0=\alpha\beta/(4C_3^2)$. Then $C_3\sqrt{j/\lambda}\le\beta/2$ and $C_3\sqrt{\lambda j}\le\alpha/2$. Also $(2dt+4)\lambda\le\alpha/2$, because $\beta\ge4dt+8$. So $R_j\in V(\alpha,\beta)$. The elements $R_0,\dots,R_{\mu-1}$ have the orders $0,\dots,\mu-1$. So the values of the monomials span $\Q[[z]]/(z^\mu)$, and a basis can be chosen among them.
\end{proof}

\subsection{Auxiliary polynomials}\label{h:sec:aux}

The auxiliary polynomial has two scales. The scale $N$ is the number of powers $Y,\dots,Y^{N-1}$ whose coefficients form the block $Q_1,\dots,Q_{N-1}$. These coefficients have degree at most $M/12$, and the rest of the polynomial is divisible by $z^M$. The extra powers of $z$ make the block cheap.

\begin{proposition}\label{h:prop:aux}
There is a constant $C_P$, depending only on $d$ and $t$, with the following property. Let $N\ge2$ and $M\ge N$ be powers of two, and put $J:=\lfloor M/12\rfloor$ and $m:=4ANM$. There is $P\in\Z[z,Y]$ with
\[
P(z,Y)=P(z,0)+\sum_{k=1}^{N-1}Q_k(z)Y^k+z^MV(z,Y),\qquad V\in\Z[z,Y],\ V(z,0)=0,
\]
such that $\deg Q_k\le J$ for all $k$, some $Q_k$ is nonzero, $\deg_zP\le AM$, $\deg_YP\le(A-1)N$, $\ord P(z,G)\ge m$, and $\log\nrm{P}_1\le C_PNM^{\theta_g}$.
\end{proposition}

We fix such a $P$ for each pair $(N,M)$, and one nonzero block coefficient $Q^*_{N,M}$ of it. Both depend only on $d$, $t$, $N$ and $M$.

\begin{proof}
Let $T_k$ be the truncation of $G^k$ below order $M$. The first group of generators consists of the polynomials $z^i(Y^k-T_k(z))$ with $0\le i\le J$ and $1\le k\le N-1$. There are $F:=(J+1)(N-1)>MN/24$ of them. Put $\mu:=m-M$. By Lemma~\ref{h:lem:span} with $\alpha=(A-1)M$ and $\beta=(A-1)N\ge4dt+8$, there is a set $S$ of $\mu$ monomials $z^iY^k$ with $i\le(A-1)M$ and $k\le(A-1)N$ whose values form a basis of $\Q[[z]]/(z^\mu)$. The lemma applies because $\mu-1<4ANM\le(A-1)^2NM/c_0$, which follows from $(6c_0-1)^2\ge24c_0^2$. The second group consists of the polynomials $z^Mz^iY^k$ with $z^iY^k\in S$.

After the substitution $Y=G$ every generator has order at least $M$. Let $\Phi$ be the $\Z$-linear map that sends a vector of coefficients on the $F+\mu$ generators to the Taylor coefficients of the combination at $z^M,\dots,z^{m-1}$. Its matrix entries are $0$ or coefficients $[z^u]G^k$ with $u<m$ and $k\le(A-1)N$. By Lemma~\ref{h:lem:growth}(c) they lie in $[0,e^\Xi]$, with
\[
\Xi:=(1+t)\,m^{\theta_g}(AN)^{1-\theta_g}\le4(1+t)ANM^{\theta_g}.
\]
Let $H\ge1$ be the integer with $H+1=\lceil\exp(96A(\Xi+\log(5ANM)))\rceil$. There are $(H+1)^{F+\mu}$ vectors with entries in $\{0,\dots,H\}$. Each coordinate of their images lies in $[0,(F+\mu)He^\Xi]$, so there are at most $((H+1)(F+\mu)e^\Xi)^\mu$ images. We have $\mu/F<96A$ and $F+\mu<5ANM$. Hence $(H+1)^F>((F+\mu)e^\Xi)^\mu$, and two vectors have the same image. Their difference is a nonzero vector $e$ with entries in $[-H,H]$ and $\Phi(e)=0$. It has a nonzero entry on the first group. Otherwise a nonzero combination of the values $z^iG^k$, $z^iY^k\in S$, would vanish modulo $z^\mu$, against the choice of $S$.

Let $P$ be the combination with coefficients $e$. Then $\ord P(z,G)\ge m$. The terms of $P$ with $k\ge1$ and degree less than $M$ in $z$ come from the first group only. They are the terms $e_{ik}z^iY^k$ with $i\le J$, and they define the $Q_k$, which are not all zero. The terms $-e_{ik}z^iT_k(z)$ and the terms of the second group with $k=0$ are put into $P(z,0)$. The terms of the second group with $k\ge1$ are divisible by $z^M$, and they define $V$. The polynomial $z^iT_k$ has degree less than $J+M\le AM$. So $\deg_zP\le AM$ and $\deg_YP\le(A-1)N$. Finally $\nrm{T_k}_1\le Me^\Xi$, so $\nrm P_1\le H\bigl(F(1+Me^\Xi)+\mu\bigr)\le10ANM^2He^\Xi$. Since $\log(5ANM)\le\log(5A)+2\log M\le\log(5A)+(2/\theta_g)M^{\theta_g}$, this gives $\log\nrm P_1\le C_PNM^{\theta_g}$.
\end{proof}

\subsection{The tower of an approximation}\label{h:sec:tower}

Let $\xi$ be a real number close to $G(1/b)$. Following the functional equation downwards produces numbers $z_i$ close to $y_i$, and their heights stay under control.

\begin{lemma}\label{h:lem:tower}
Let $b\ge2$, let $\xi$ be real, $\varepsilon_0:=|\xi-y_0|$, and let $n\ge1$ with $\varepsilon_0\le b^{-3td^n}$.
\begin{enumerate}
\item[(a)] The positive real numbers $z_0:=\xi$ and $z_{i+1}:=(z_i-x_i)^{1/t}$ are defined for $i<n$, and $|z_i-y_i|\le\varepsilon_0b^{2(t-1)d^i}$ for $i\le n$. In particular $x_n/2\le z_n\le2x_n$.
\item[(b)] Let $\xi$ be algebraic. Then $\Q(\xi)\subset\Q(z_1)\subset\dots\subset\Q(z_n)$, and $D_n:=[\Q(z_n):\Q]\le[\Q(\xi):\Q]\,t^n$. With $\Lambda:=d^nL$,
\[
h_f(z_n)\le\frac{\Lambda}{dt-1}+\frac{h_f(\xi)}{t^n},\qquad h_\infty(z_n)\le\frac{h_\infty(\xi)}{t^n}+\log2.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose $|z_i-y_i|\le\varepsilon_0b^{2(t-1)d^i}$ for some $i<n$. The right side is less than $b^{-td^n}\le x_{i+1}^t\le y_{i+1}^t$. So $z_i-x_i=y_{i+1}^t+(z_i-y_i)>0$, and $z_{i+1}$ is defined. All terms of $\sum_{l<t}z_{i+1}^ly_{i+1}^{t-1-l}$ are positive, so
\[
|z_{i+1}-y_{i+1}|=\frac{|z_i-y_i|}{\sum_{l<t}z_{i+1}^ly_{i+1}^{t-1-l}}\le|z_i-y_i|\,y_{i+1}^{-(t-1)}\le|z_i-y_i|\,b^{(t-1)d^{i+1}}.
\]
The exponents add up to $(t-1)(d+\dots+d^i)\le2(t-1)d^i$. At $i=n$ we get $|z_n-y_n|\le b^{-(t+2)d^n}\le x_n/2$. With Lemma~\ref{h:lem:growth}(a) this gives $x_n/2\le z_n\le2x_n$.

(b) The relation $z_i=x_i+z_{i+1}^t$ gives the inclusions. The number $z_{i+1}$ is a root of $Y^t-(z_i-x_i)$, which gives the bound for $D_n$. At a finite place $v$ we have $\nrm{z_{i+1}}_v^t\le\max(\nrm{z_i}_v,\nrm{x_i}_v)$, so $t\log^+\nrm{z_{i+1}}_v\le\log^+\nrm{z_i}_v+\log^+\nrm{x_i}_v$. Averaging over the finite places gives $t\,h_f(z_{i+1})\le h_f(z_i)+d^iL$. Hence
\[
h_f(z_n)\le\frac{h_f(\xi)}{t^n}+L\sum_{i<n}\frac{d^i}{t^{n-i}}=\frac{h_f(\xi)}{t^n}+\Lambda\sum_{l=1}^n(dt)^{-l}\le\frac{h_f(\xi)}{t^n}+\frac{\Lambda}{dt-1}.
\]
At an embedding $\sigma$ we have $|\sigma z_{i+1}|^t\le|\sigma z_i|+1\le2\max(1,|\sigma z_i|)$. So $t\log^+|\sigma z_{i+1}|\le\log^+|\sigma z_i|+\log2$, and $h_\infty(z_n)\le h_\infty(\xi)/t^n+\log2\sum_{l\ge1}t^{-l}$.
\end{proof}

\subsection{The vanishing of the block}\label{h:sec:vanish}

The next proposition is the heart of the argument. At a base $b$ with a good approximation $\xi$, the auxiliary polynomial vanishes at $(x_n,z_n)$, and then its whole block vanishes at $x_n$. The second step uses the product formula on the differences $q(z_n)-q(z_n')$ over the conjugates $z_n'$ of $z_n$. It needs only that the degree of the block in $Y$ is less than $[\Q(z_n):\Q]$.

\begin{proposition}\label{h:prop:van}
Let $b\ge2$, $T\ge1$, and let $\xi$ be real algebraic with $h(\xi)\le TL$. Let $n\ge1$ and let $N,M$ be powers of two. Put $\Lambda:=d^nL$, $x:=x_n$, $\tau:=T/(dt)^n$ and $m:=4ANM$. Assume
\begin{enumerate}
\item[(H1)] $\Lambda\ge96A\log2$,
\item[(H2)] $M\ge N$ and $M\ge96AN\tau$,
\item[(H3)] $C_PNM^{\theta_g}\le M\Lambda/24$,
\item[(H4)] $|\xi-G(1/b)|\le b^{-(m+2t)d^n}$,
\item[(H5)] $2\le N\le D_n<2N$, where $D_n$ is the degree of Lemma~\textup{\ref{h:lem:tower}}.
\end{enumerate}
Then $Q^*_{N,M}(x)=0$.
\end{proposition}

\begin{proof}
Let $P$ be the polynomial of Proposition~\ref{h:prop:aux} for $(N,M)$, put $D_Y:=(A-1)N$, and write $z:=z_n$. Hypothesis (H4) implies $\varepsilon_0\le b^{-3td^n}$, so Lemma~\ref{h:lem:tower} applies. It gives $|z-y_n|\le b^{-(m+2)d^n}=x^{m+2}$, and $z,y_n\in[0,2x]$. By Lemma~\ref{h:lem:tower}(b), $h(\xi)/t^n\le TL/t^n=\tau\Lambda$. With (H1) and (H2),
\begin{equation}\label{h:eq:small}
D_Y\,\frac{h(\xi)}{t^n}\le AN\tau\Lambda\le\frac{M\Lambda}{96},\qquad D_Y\log2\le\frac{N\Lambda}{96}.
\end{equation}

\emph{Step 1: $P(x,z)=0$.} Suppose that $\beta:=P(x,z)$ is not $0$. On $|z|\le1/2$ we have $|G|\le G(1/2)\le1$, so $|P(z,G(z))|\le\nrm P_1$ there. The zero of order $m$ at $0$ and Schwarz's lemma give $|P(x,y_n)|\le\nrm P_1(2x)^m$. Also $|P(x,z)-P(x,y_n)|\le D_Y\nrm P_1|z-y_n|\le\nrm P_1x^m2^m$, because $D_Y\le m$. Hence $|\beta|\le2^{m+1}\nrm P_1x^m$. By (H1) and (H3),
\[
-\log|\beta|\ge m\Lambda-(m+1)\log2-\log\nrm P_1\ge4ANM\Lambda-NM\Lambda/8.
\]
On the other hand $\beta$ is a nonzero element of $F:=\Q(z)$, and the identity embedding of $F$ is real. By the product formula, $-\log|\beta|\le D_n\,h(\beta)$. At an embedding $\sigma$ we have $|\sigma\beta|\le\nrm P_1\max(1,|\sigma z|)^{D_Y}$. At a finite place $v$ we have $\nrm\beta_v\le\max(1,\nrm x_v)^{AM}\max(1,\nrm z_v)^{D_Y}$, because $P$ has integer coefficients. Since $h_f(x)=\Lambda$,
\[
-\log|\beta|\le D_n\bigl(\log\nrm P_1+AM\Lambda+D_Yh(z)\bigr).
\]
By Lemma~\ref{h:lem:tower}(b) and \eqref{h:eq:small}, $D_Yh(z)\le D_Y\Lambda/3+M\Lambda/96+N\Lambda/96\le(A-1)N\Lambda/3+M\Lambda/48$. With (H3), (H5) and $N\le M$ the right side is less than $2N(AM\Lambda+AM\Lambda/3+M\Lambda/16)\le3ANM\Lambda$. This contradicts the lower bound.

\emph{Step 2: the block vanishes.} Put $q(Y):=\sum_{k=1}^{N-1}Q_k(x)Y^k\in\Q[Y]$. The polynomial $P(x,Y)=P(x,0)+q(Y)+x^MV(x,Y)$ has rational coefficients and vanishes at $z$. So it vanishes at every conjugate $z'$ of $z$, and
\begin{equation}\label{h:eq:diff}
q(z)-q(z')=-x^M\bigl(V(x,z)-V(x,z')\bigr).
\end{equation}
Suppose that $q\ne0$. Since $\deg q\le N-1<D_n$ and $q(0)=0$, the number $q(z)$ is not rational. Indeed, if $q(z)=c\in\Q$, then $q-c$ is a polynomial of degree less than $D_n$ vanishing at $z$, so $q$ is constant, and $q(0)=0$ gives $q=0$. So there is a conjugate $z'$ with $\delta:=q(z)-q(z')\ne0$. We apply the product formula to $\delta$ in $F':=\Q(z,z')$. At every embedding $\sigma$ of $F'$, \eqref{h:eq:diff} gives
\[
|\sigma\delta|\le2x^M\nrm V_1\max(1,|\sigma z|)^{D_Y}\max(1,|\sigma z'|)^{D_Y}.
\]
At every finite place $v$, since the $Q_k$ have integer coefficients and degree at most $J$,
\[
\nrm\delta_v\le\max(1,\nrm x_v)^J\max(1,\nrm z_v)^{N-1}\max(1,\nrm{z'}_v)^{N-1}.
\]
The numbers $z$ and $z'$ have the same $h_\infty$ and the same $h_f$, and $\nrm V_1\le\nrm P_1$. Summing over all places gives
\[
0\le-M\Lambda+\log2+\log\nrm P_1+J\Lambda+2D_Yh_\infty(z)+2(N-1)h_f(z).
\]
By Lemma~\ref{h:lem:tower}(b), \eqref{h:eq:small} and $N-1\le D_Y$,
\[
2D_Yh_\infty(z)+2(N-1)h_f(z)\le2D_Y\frac{h(\xi)}{t^n}+2D_Y\log2+\frac{2N\Lambda}{dt-1}\le M\Lambda\Bigl(\frac1{24}+\frac23\Bigr).
\]
With $J\le M/12$ and (H3) we get $0\le M\Lambda(-1+\frac1{12}+\frac1{24}+\frac1{24}+\frac23)+\log2=-M\Lambda/6+\log2<0$, by (H1). This contradiction shows $q=0$, that is $Q_k(x)=0$ for every $k$.
\end{proof}

The bound $h_f(z_n)\le\Lambda/(dt-1)$ is where the equation of $G$ enters. It uses that the forcing term $z$ has degree $1$.

\begin{lemma}\label{h:lem:irr}
Assume \textup{(H1)}, $(dt)^n\ge96AT$, $\varepsilon_0\le b^{-3td^n}$, and $h(\xi)\le TL$ with $\xi$ real algebraic. Then $D_n\ge2$.
\end{lemma}

\begin{proof}
Suppose that $z_n$ is rational. Since $0<z_n\le2x_n<1$, Lemma~\ref{h:lem:tower}(a) gives $h(z_n)\ge-\log z_n\ge\Lambda-\log2$. By Lemma~\ref{h:lem:tower}(b), $h(z_n)\le\Lambda/3+TL/t^n+\log2\le\Lambda/3+\Lambda/(96A)+\log2$. So $\Lambda(2/3-1/(96A))\le2\log2\le2\Lambda/(96A)$, which is false.
\end{proof}

\begin{lemma}\label{h:lem:charge}
Let $n\ge0$, and let $N,M$ be powers of two as in Proposition~\textup{\ref{h:prop:aux}}. The integers $b\ge2$ with $Q^*_{N,M}(b^{-d^n})=0$ satisfy
\[
d^n\sum_b\log b\le\log\nrm{Q^*_{N,M}}_1\le C_PNM^{\theta_g}.
\]
\end{lemma}

\begin{proof}
The polynomial $Q^*:=Q^*_{N,M}$ is a nonzero element of $\Z[z]$. Each polynomial $b^{d^n}z-1$ with $Q^*(b^{-d^n})=0$ is primitive and divides $Q^*$ in $\Q[z]$, hence in $\Z[z]$ by Gauss's lemma. These polynomials are pairwise coprime, so their product divides $Q^*$ in $\Z[z]$. Comparing leading coefficients gives $\prod_bb^{d^n}\le\nrm{Q^*}_1\le\nrm P_1$.
\end{proof}

\subsection{Proof of Theorem~\ref{intro:thm:heights}}\label{h:sec:proof}

We now prove Theorem~\ref{intro:thm:heights}. Let $n_0$ be the least integer with $d^{n_0}\ge96A$. Then (H1) holds for every $b\ge2$ and every $n\ge n_0$. For $T\ge1$ let $n_1=n_1(T)$ be the least $n\ge n_0$ with $(dt)^n\ge96AT$. Then
\[
96AT\le(dt)^{n_1}\le c_1T,\qquad c_1:=\max\bigl((dt)^{n_0},96Adt\bigr).
\]
Let $b\in E_r(T;C_r,e)$ with witness $\xi$, where $e=a$ in part (a) and $e=1$ in part (b). The constant $C_r$ is chosen below so that (H4) holds at every level used, and that $\varepsilon_0\le b^{-3td^{n_1}}$. Each base is assigned to a level $n$ and a pair $(N,M)$ of powers of two. By Proposition~\ref{h:prop:van} and Lemma~\ref{h:lem:charge}, the bases assigned to $(n,N,M)$ satisfy
\begin{equation}\label{h:eq:class}
\sum_b\log b\le C_PNM^{\theta_g}/d^n.
\end{equation}

\emph{Part (a).} Use the level $n:=n_1$ for every base. By Lemma~\ref{h:lem:irr}, $D_n\ge2$. Let $N$ be the power of two with $N\le D_n<2N$, so that $2\le N\le rt^n$. Let $M$ be the least power of two with
\[
M\ge N\quad\text{and}\quad M\ge\bigl(24C_PN/(d^nL)\bigr)^{1+\rho}.
\]
Then (H2) holds because $\tau\le1/(96A)$, and (H3) holds because $M^{1-\theta_g}=M^{1/(1+\rho)}$. Since $L\ge\log2$, the pairs that occur have $M\le M_{\max}(N):=2\max\bigl(N,(24C_PN/(d^n\log2))^{1+\rho}\bigr)$. Summing \eqref{h:eq:class} over the powers of two $M\le M_{\max}(N)$ and then over $N\le rt^n$, and using $\theta_g(1+\rho)=\rho$, we get
\[
\sum_b\log b\le K'\,\frac{(rt^n)^{1+\theta_g}+(rt^n)^{1+\rho}d^{-n\rho}}{d^n}=K'r^{1+\theta_g}(dt)^{n\eta_1}+K'r^{1+\rho}(dt)^{n(\rho-1)},
\]
with $K'$ depending on $d$ and $t$. Here we used $\theta_g(1+\theta_g)-(1-\theta_g)=(2\rho^2-1)/(1+\rho)^2=\eta_1$ and $(t/d)^{n(1+\rho)}=(dt)^{n(\rho-1)}$. For $\rho\le(1+\sqrt5)/2$ we have $\rho-1\le\eta_1$, since $\eta_1-(\rho-1)=\rho(1+\rho-\rho^2)/(1+\rho)^2$. Now $96AT\le(dt)^n\le c_1T$ bounds the powers of $(dt)^n$ by powers of $T$ for exponents of either sign. So the sum is at most $K_rT^{\eta_1}$ with $K_r=K(d,t)r^{1+\rho}$.

It remains to choose $C_r$. With $m=4ANM\le4Art^nM_{\max}(rt^n)$,
\[
(m+2t)d^n\le C\bigl(r^2t^{2n}d^n+r^{2+\rho}t^{n(1+\rho)}\bigr)=C\bigl(r^2(dt)^{na}+r^{2+\rho}(dt)^{n\rho}\bigr).
\]
For $\rho\le(1+\sqrt5)/2$ we have $\rho\le a$. So $(m+2t)d^n\le C_rT^a$ with $C_r=C(d,t)r^{2+\rho}$, and (H4) follows from $b\in E_r(T;C_r,a)$.

\emph{Part (b).} By Lemma~\ref{h:lem:irr} there is a least level $s$ with $n_0\le s\le n_1$ and $D_s\ge2$. If $s=n_0$, then $D_s\le rt^{n_0}$. If $s>n_0$, then $D_{s-1}=1$, and $D_s\le t$ because $z_s^t=z_{s-1}-x_{s-1}$ is rational. Let $N$ be the power of two with $N\le D_s<2N$, so that $2\le N\le rt^{n_0}$. Let $M=M(s,N)$ be the least power of two with
\[
M\ge N,\qquad M\ge96ANT/(dt)^s,\qquad M\ge(C_PN)^{1+\rho}.
\]
Hypothesis (H2) holds by construction. Hypothesis (H3) holds because $\Lambda\ge24$. By \eqref{h:eq:class}, the bases assigned to $(s,N)$ satisfy
\[
\sum_b\log b\le\frac{C_PNM^{\theta_g}}{d^s}\le2C_PN\,\frac{N^{\theta_g}+(96ANT/(dt)^s)^{\theta_g}+(C_PN)^\rho}{d^s}.
\]
The sums over $s\ge n_0$ and over the powers of two $N\le rt^{n_0}$ are geometric. They give $\sum_b\log b\le K_rT^{\theta_g}$ with $K_r=K(d,t)r^{1+\rho}$. For (H4), note that $d^s\le(dt)^{n_1}\le c_1T$ and
\[
m\,d^s\le8AN\max\bigl(Nd^s,\,96ANT,\,(C_PN)^{1+\rho}d^s\bigr).
\] So $(m+2t)d^s\le C_rT$ with $C_r=C(d,t)r^{2+\rho}$. The same bound gives $3td^{n_1}\le C_rT$, so the tower exists up to the level $n_1$.

\emph{The combined statement.} For $\rho\le(1+\sqrt5)/2$ it is part (a). For $\rho\ge(1+\sqrt5)/2$ it is part (b), since $E_r(T;C_r,a)\subset E_r(T;C_r,1)$ for $T\ge1$. The exponent $\eta(d,t)$ is less than $1$ in both cases. This proves Theorem~\ref{intro:thm:heights}.\qed

\begin{remark}\label{h:rem:limits}
In part (a) the largest charge comes from the bases whose tower value $z_n$ has the full degree $t^n$ at the level where $(dt)^n$ is of the size of $T$. In part (b) it comes from the bases whose approximation is already irrational at the bounded level $n_0$. For the degree profile $D_n=t^n$ the charge at level $n$ decreases with $n$ exactly when $\rho$ is less than $(1+\sqrt5)/2$. This is why the two rules meet there. The method decides no single base when $2\rho^2>1$.
\end{remark}

\subsection{Consequences}\label{h:sec:cor}

\begin{corollary}\label{h:cor:values}
Let $d,t\ge2$, $\rho=\log_dt$ and $a=(1+2\rho)/(1+\rho)$, and let $\eta=\eta(d,t)$ be the exponent of Theorem~\textup{\ref{intro:thm:heights}}.
\begin{enumerate}
\item[(a)] Let $2\rho^2<1$. For every $r\ge1$ there is $C'_r$ such that
\[
\bigl|G(1/b)-\xi\bigr|>b^{-C'_r\max(1,h(\xi)/\log b)^a}
\]
for every integer $b\ge2$ and every real algebraic $\xi$ of degree at most $r$.
\item[(b)] Let $2\rho^2>1$ and $r\ge1$. There is $c_r>0$ such that $h(G(1/b))\ge c_r(\log b)^{1+1/\eta}$ for every integer $b\ge2$ for which $G(1/b)$ is algebraic of degree at most $r$.
\item[(c)] There is $K$ such that, for every $T\ge1$, the product of the integers $b\ge2$ for which $G(1/b)$ is a rational number with denominator at most $b^T$ is at most $\exp(KT^\eta)$. In particular, for $Q\ge2$ at most $K(\log Q)^\eta$ integers $b\ge2$ give a rational $G(1/b)$ with denominator at most $Q$.
\end{enumerate}
\end{corollary}

Part (a) is a transcendence measure for $G(1/b)$ that is uniform in $b$. It contains the transcendence of $G(1/b)$ given by Theorem~\ref{intro:thm:scalar}.

\begin{proof}
(a) Here $\eta=\eta_1<0$, and part (a) of Theorem~\ref{intro:thm:heights} applies. Every base contributes at least $\log2$ to the sum. Put $T_0:=\max\bigl(1,2(K_r/\log2)^{-1/\eta_1}\bigr)$. For $T\ge T_0$ we have $K_rT^{\eta_1}<\log2$, so $E_r(T;C_r,a)$ is empty. Given $b$ and $\xi$, put $T:=\max(T_0,h(\xi)/\log b)$. Then $h(\xi)\le T\log b$ and $b\notin E_r(T;C_r,a)$, so $|\xi-G(1/b)|>b^{-C_rT^a}$. Since $T\le T_0\max(1,h(\xi)/\log b)$, the claim holds with $C'_r:=C_rT_0^a$.

(b) Here $\eta>0$. Let $\xi=G(1/b)$ be algebraic of degree at most $r$, and put $T:=\max(1,h(\xi)/\log b)$. Then $b\in E_r(T;C_r,a)$, so $\log b\le K_rT^\eta$. If $T>1$ this reads $h(\xi)\ge K_r^{-1/\eta}(\log b)^{1+1/\eta}$. If $T=1$, then $\log b\le K_r$, so there are finitely many such $b$. For each of them $h(\xi)>0$, because $0<G(1/b)<1$ and the only algebraic numbers of height $0$ are $0$ and the roots of unity. Decreasing the constant covers these $b$.

(c) If $G(1/b)=u/v$ in lowest terms with $v\le b^T$, then $0<u<v$ and $h(G(1/b))=\log v\le T\log b$. So $b\in E_1(T;C_1,a)$, with the approximation $\xi=G(1/b)$ itself. Theorem~\ref{intro:thm:heights} with $r=1$ gives $\sum_b\log b\le K_1T^\eta$. For the count take $T=\log Q/\log2$, and use $\log b\ge\log2$.
\end{proof}

Table~\ref{h:tab:eta} lists the exponent for some pairs. A negative value means that Corollary~\ref{h:cor:values}(a) applies. The pairs with $2\rho^2<1$ are those of Theorem~\ref{intro:thm:scalar}.

\begin{table}[ht]
\centering
\begin{tabular}{lcccccccccc}
$(d,t)$ & $(3,2)$ & $(5,3)$ & $(7,4)$ & $(12,6)$ & $(9,5)$ & $(4,3)$ & $(2,2)$ & $(3,3)$ & $(2,3)$ & $(2,4)$\\
\hline
$\eta(d,t)$ & $<0$ & $<0$ & $0.0051$ & $0.0135$ & $0.0244$ & $0.0797$ & $0.25$ & $0.25$ & $0.6020$ & $0.6667$
\end{tabular}
\caption{The exponent $\eta(d,t)$ of Theorem~\ref{intro:thm:heights}.}\label{h:tab:eta}
\end{table}
\section{Exceptional complex points}\label{p9:sec:9}\label{sec:complex}

The value theorems of Section~\ref{p8:sec:8} over $z^d$ assume the nondegeneracy condition (ND) on the orbit of $\alpha$. For real $\alpha\in(0,1)$ it holds because the coefficients are positive. This section treats every algebraic $\alpha$ in the punctured unit disc, for the two root towers that carry the main examples: the family built on $W$ and the jets of $G$. For these towers (ND) is a single condition: the function $W$ (resp.\ $G$) does not vanish at the points $\alpha^{d^l}$, $l\ge1$. The points where it fails form the exceptional set $E$.

The section proves four things. First, $E$ lies in an annulus near the unit circle, it has no real points outside one explicit case, and it is empty when $3\rho^2<1$ (resp.\ $2\rho^2<1$). Second, at every algebraic $\alpha$ the tower inequality holds with the number of jets lowered by a defect $\delta(\alpha)$. The defect is $0$ exactly when $\alpha\notin E$, and passing a level where the function vanishes loses exactly $(t-1)$ times the order of vanishing in jets, and nothing else. Third, at every point of $E$ the unmodified conclusion is false in an explicit range of parameters, so that in this range the tower inequality at all complex algebraic points is equivalent to $E=\emptyset$. No element of $E$ is known, so these failures are proved at every point of $E$ and not at a named point. Fourth, (ND) cannot be dropped from the Main Theorem: an explicit polynomial transport with fiber degree $1$ has an algebraic value at a point where (ND) fails at a single level.

Throughout, $p=z^d$ and the coefficients are rational.

\subsection{Notation and the inputs}\label{p9:sec:9.0}

Let $d,t\ge2$ be integers and $\rho=\log_dt$. Family (I) consists of $U=z+U(z^d)$, $W_c=U+c+W_c(z^d)^t$, $W=W_0$, $V_i=\partial_c^iW_c|_{c=0}$, and the mixed functions $X_{a,i}=\dlog^a\partial_c^iW_c|_{c=0}$ and $U_a=\dlog^aU$, where $\dlog=z\,d/dz$. Family (II) consists of $G=z+G(z^d)^t$ and its jets $\delta^iG$, where $D=\dlog$. The point $\alpha$ is algebraic with $0<|\alpha|<1$, and $x_l=\alpha^{d^l}$.

The series $W(z,c)=W_c(z)\in\Z_{\ge0}[[z,c]]$ converges for $|z|<1$ and $|c|$ small (Section~\ref{p8:sec:8.1}). The explicit region $|z|\le1/4$, $|c|\le1/8$ of convergence and the continuation to the unit disc are in the example following Theorem~\ref{p12:thm:A}. The series $U$, $W$, $V_i$, $G$ have nonnegative integer coefficients, $[z^1]U=[z^1]W=[z^1]G=1$, and $W-z$ and $G-z$ have order at least $2$. Let $Z(f)$ be the set of zeros of $f$ in $0<|z|<1$, and $\Zalgv(f)$ the set of its algebraic elements. Recall $\Phi(n,r,\rho)=(n+1)\rho^2-(n-r)\rho-(n+1-r)$. For a finite set $S\subset\C$, $\trdeg S$ means $\trdeg_\Q\Q(S)$.

\paragraph{Index sets}
Let $I\subset\N^2$ be finite and down-closed, possibly empty. Put $R_k=\{0\}\times\{0,\dots,k\}$ (row), $C_m=\{0,\dots,m\}\times\{0\}$ (column) and $T_M=\{(a,i):a+i\le M\}$ (triangle). For a negative index put $R_k=C_m=T_M=\emptyset$. For $m\ge\max\{a:(a,i)\in I\}$ (and $m\ge0$) put
\[
\TTw(m,I)=(U_0,\dots,U_m;\ X_j\ (j\in I)),\qquad n(m,I)=m+1+|I|,
\]
the number of functions.

The following four statements are the inputs of this section.

\begin{proposition}[(Q1)]\label{p9:prop:Q1}
Let $f_1,\dots,f_n$ be a triangular root tower over $z^d$ with integer coefficients, holomorphic on the unit disc with growth exponent $\rho=\log_d(e_1\cdots e_n)$, and with (Ind). Let $\alpha$ be algebraic with $0<|\alpha|<1$, and assume (ND) in the form of shape (S1). In this section that condition is called \Tbw: $b_i(x_l;f_{<i}(x_{l+1}))\neq0$ for all $l\ge0$, and $f_i(x_{l+1})\neq0$ when $e_i\ge2$. Then $\Phi(n,r,\rho)<0$ implies $\trdeg(f_1(\alpha),\dots,f_n(\alpha))\ge r$.
\end{proposition}

\begin{proof}
Combine Corollary~\ref{p6:cor:6.3}(iii) with Theorem~\ref{p4:thm:4.9} (with $c=1$, $S_f=\emptyset$). The point $\alpha$ is complex in that statement.
\end{proof}

\begin{proposition}[(Q2)]\label{p9:prop:Q2}
The hypotheses of Proposition~\ref{p9:prop:Q1} hold for $\TTw(m,I)$, for every down-closed $I\neq\emptyset$ and all $d,t\ge2$, with \Tbw{} at $\alpha$ given by $W(x_l)\neq0$ for all $l\ge1$.
\end{proposition}

\begin{proof}
(Ind) holds by paragraph~\ref{p7:sec:5.3}, for any finite $I$ and any $m$. Triangular root shape: $U_a=z+d^a\sigma U_a$, and by~\eqref{p7:eq:W1.2} the coordinate $(0,0)$ has $(a,b,e)=(u_0,1,t)$, while every other $(a,i)$ has $e=1$ and $b=d^a\,t\,Y_{0,0}^{t-1}$, with integer polynomials. The coordinates are ordered by any linear extension of the componentwise order, and $e_1\cdots e_n=t$. Integrality, holomorphy on the unit disc and the growth exponent $\rho=\log_dt$ are in Section~\ref{p8:sec:8.1}, by Propositions~\ref{p12:prop:A.1} and~\ref{p12:prop:A.2}: the transport is polynomial of total degree $t$ in $Y$. The form of \Tbw{} is shown in Section~\ref{p9:sec:9.1.1}.
\end{proof}

\begin{proposition}[(Q3)]\label{p9:prop:Q3}
The hypotheses of Proposition~\ref{p9:prop:Q1} hold for the jets $(G,\allowbreak \delta G,\allowbreak\dots,\allowbreak \delta^{k-1}G)$, $k\ge1$, $n=k$, for all $d,t\ge2$, with \Tbw{} at $\alpha$ given by $G(x_l)\neq0$ for all $l\ge1$.
\end{proposition}

\begin{proof}
(Ind) holds by paragraph~\ref{p7:sec:5.5}. The shape is triangular root, with $e=t$ for $G$ and $e=1$ for the derivatives: $\delta^iG=z+d^i\,t\,(\sigma G)^{t-1}\sigma(\delta^iG)$ plus a polynomial in the $\sigma(\delta^{i'}G)$, $i'<i$. Integrality, holomorphy and the growth exponent $\log_dt$ are as in Proposition~\ref{p9:prop:Q2}. The form of \Tbw{} is shown in Section~\ref{p9:sec:9.1.1}.
\end{proof}

\begin{proposition}[(Q4)]\label{p9:prop:Q4}
$U(x)=\sum_{k\ge0}x^{d^k}$ is transcendental for every algebraic $x$ with $0<|x|<1$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{p9:prop:Q1} to the tower $(U)$ with $n=1$ and $r=1$. Here $e=1$, $t=1$, $\rho=0$ and $\Phi(1,1,0)=-1<0$. Condition (ND) is empty, and (Ind) holds by paragraph~\ref{p7:sec:5.1}.
\end{proof}

Proposition~\ref{p9:prop:Q4} is due to Mahler. It is used only for the statements ``$\trdeg\ge1$'' and ``$\trdeg=1$'' below.

\subsection{The exceptional set}\label{p9:sec:9.1}

\subsubsection{What \Tbw{} says}\label{p9:sec:9.1.1}

Condition \Tbw{} requires, for every $l\ge0$ and every $i$, that $b_i(x_l;f_{<i}(x_{l+1}))\neq0$, and that $f_i(x_{l+1})\neq0$ when $e_i\ge2$. For $\TTw(m,I)$ the $b_i$ are nonzero integers, except $b=d^a\,t\,Y_{0,0}^{t-1}$, whose value is $d^a\,t\,W(x_{l+1})^{t-1}$. The only coordinate with $e\ge2$ is $W$. So both clauses are the same condition $W(x_{l+1})\neq0$, $l\ge0$. For the jets of $G$ one has $b=d^i\,t\,G(x_{l+1})^{t-1}$ and $e_G=t$, so the condition is $G(x_{l+1})\neq0$, $l\ge0$. The value at $x_0=\alpha$ does not enter: $W(\alpha)=0$ (resp.\ $G(\alpha)=0$) is allowed.

\begin{definition}\label{p9:def:E}
Let $\EI(d,t)$ be the set of algebraic $\alpha$ with $0<|\alpha|<1$ such that $W(\alpha^{d^l})=0$ for some $l\ge1$. Let $\EII(d,t)$ be the same set with $G$ in place of $W$.
\end{definition}

Since $\alpha$ is algebraic if and only if $\alpha^{d^l}$ is,
\[
E=\bigcup_{l\ge1}\{\alpha:\alpha^{d^l}\in\Zalgv\},\qquad\text{and}\qquad E\neq\emptyset\iff\Zalgv\neq\emptyset.
\]

\subsubsection{A zero-free disc, and discreteness of \texorpdfstring{$E$}{E}}\label{p9:sec:9.1.2}

\begin{lemma}\label{p9:lem:A0}
For all $d,t\ge2$ and $0\le x\le1/4$ one has $G(x)\le2x$. Thus $G(1/4)\le1/2$. The same bound holds for every Picard iterate $G_0=0$, $G_{j+1}=z+G_j(z^d)^t$.
\end{lemma}

\begin{proof}
By induction on $j$, $G_{j+1}(x)\le x+(2x^d)^t\le x+4x^4\le2x$ for $0\le x\le1/4$, since $x^d\le x^2\le1/4$ and $4x^3\le1$. The $G_j$ increase coefficientwise to $G$.
\end{proof}

\begin{lemma}\label{p9:lem:A1}
For all $d,t\ge2$ one has $W(z)\neq0$ and $G(z)\neq0$ for $0<|z|\le1/2$.
\end{lemma}

\begin{proof}
1. Let $f$ be $W$ or $G$. Then $f-z$ has nonnegative coefficients and order at least $2$. So $|f(z)-z|\le f(|z|)-|z|$, and $(f(r)-r)/r$ is nondecreasing in $r\in(0,1)$. Hence it suffices to prove $f(1/2)<1$. Then $|f(z)-z|\le|z|\,(f(1/2)-1/2)/(1/2)<|z|$ for $0<|z|\le1/2$.

2. For $G$: $G(1/4)\le1/2$ by Lemma~\ref{p9:lem:A0}, so $G(1/2)=1/2+G(2^{-d})^t\le1/2+G(1/4)^2\le3/4$.

3. For $W$: put $w_0=0$ and $w_{j+1}(x)=U(x)+w_j(x^d)^t$. Then $W$ is the increasing limit of the $w_j$ on $[0,1)$. We claim that $w_j(x)\le2x$ for $0\le x\le1/4$ and all $j$. By induction: $U(x)\le x+x^2/(1-x^2)\le(19/15)x$, and $w_j(x^d)\le2x^d\le2x^2\le1/8$, so $w_j(x^d)^t\le4x^4\le x/16$. The sum is less than $2x$. So $W(x)\le2x$ on $[0,1/4]$.

4. One has $U(1/4)\le\sum_k4^{-2^k}<0.31644$ and $W(4^{-d})\le W(1/16)\le1/8<1$, so $W(1/4)\le0.31644+1/64<1/3$. Further $U(1/2)\le\sum_k2^{-2^k}<0.81644$ and $W(2^{-d})\le W(1/4)<1/3$, so $W(1/2)<0.81644+1/9<0.928<1$.
\end{proof}

\begin{proposition}\label{p9:prop:A2}
The sets $\EI$ and $\EII$ lie in $\{2^{-1/d}<|\alpha|<1\}$, and $E\cap\{|\alpha|\le r\}$ is finite for every $r<1$. On each orbit $(x_l)_{l\ge0}$ only finitely many $x_l$ are zeros, and none with $|x_l|\le1/2$.
\end{proposition}

\begin{proof}
If $\alpha^{d^l}=\beta\in Z(f)$ with $l\ge1$, then $|\beta|>1/2$ by Lemma~\ref{p9:lem:A1}. So $|\alpha|>2^{-1/d^l}\ge2^{-1/d}$. If also $|\alpha|\le r$, then $r^{d^l}>1/2$, which bounds $l$. For each $l$ the zeros of $f$ in $|z|\le r^{d^l}$ are finitely many, and each has $d^l$ roots.
\end{proof}

So $E$ is a discrete subset of the disc that accumulates only at the unit circle. If $\Zalgv\neq\emptyset$, then $E$ is infinite: it contains all $d^l$-th roots, of unbounded degree.

\subsubsection{Real points and symmetries}\label{p9:sec:9.1.3}

\begin{proposition}\label{p9:prop:A3}
\begin{enumerate}
\item[(a)] $\EI\cap(0,1)=\EII\cap(0,1)=\emptyset$.
\item[(b)] $\EII\cap(-1,0)=\emptyset$ for all $d,t$.
\item[(c)] $\EI\cap(-1,0)=\emptyset$ if $d$ is even or $t$ is odd. If $d$ is odd and $t$ is even, then $\EI\cap(-1,0)=\{-|\beta|^{1/d^l}:l\ge1,\ \beta\in\Zalgv(W)\cap(-1,0)\}$.
\item[(d)] If $\alpha^d\in(0,1)$, then $\alpha\notin\EI\cup\EII$. If $\alpha^d\in\zeta\cdot(0,1)$ with $\zeta^{dt-1}=1$, then $\alpha\notin\EII$.
\item[(e)] $G(\zeta z)=\zeta G(z)$ for $\zeta^{dt-1}=1$. So $Z(G)$ and $\EII$ are stable under multiplication by $(dt-1)$-th roots of unity. If $d$ and $t$ are odd, then $W$ and $G$ are odd functions.
\end{enumerate}
\end{proposition}

\begin{proof}
(a), and the first part of (d): $W>0$ and $G>0$ on $(0,1)$, and $x_l\in(0,1)$ for $l\ge1$.

(e) The iterates $G_0=0$, $G_{j+1}=z+G_j(z^d)^t$ lie in $z\Z[[z^{dt-1}]]$. Indeed, if $G_j$ does, then $G_j(z^d)^t\in z^{dt}\Z[[z^{d(dt-1)}]]\subset z\Z[[z^{dt-1}]]$. For $d$, $t$ odd, $-W(-z)$ and $-G(-z)$ satisfy the equations of $W$ and $G$, since $U$ is odd, and the solutions in $z\C[[z]]$ are unique.

(d), second part: $x_l=\zeta^{d^{l-1}}a^{d^{l-1}}$ with $a\in(0,1)$, and $G(\zeta'x)=\zeta'G(x)\neq0$.

(b) For $d$ even, $x_l>0$ for $l\ge1$. For $d$ odd put $H(y)=-G(-y)$, $0<y<1$. If $t$ is odd, then $H=G>0$. If $t$ is even, then $H(y)=y-H(y^d)^t$. For $0<u\le1/4$ one has $|H(u^d)|\le G(u^d)\le2u^d$ by Lemma~\ref{p9:lem:A0}, so $0\le H(u^d)^t\le4u^4<u$ and $0<H(u)\le u$. If $0<H\le\mathrm{id}$ on $(0,y_1]$, then for $y^d\le y_1$ one has $H(y)\in[y-y^{dt},y]\subset(0,y]$. So $0<H(y)\le y$ on $(0,1)$, that is, $G<0$ on $(-1,0)$.

(c) For $d$ even, argue as in (b). For $d$, $t$ odd, $W$ is odd, so $W<0$ on $(-1,0)$. For $d$ odd and $t$ even, $x_l=\alpha^{d^l}$ runs over negative numbers, and for $\beta<0$ the equation $\alpha^{d^l}=\beta$ has the single real solution $-|\beta|^{1/d^l}$.
\end{proof}

\begin{remark}\label{p9:rem:realscan}
A numerical computation shows that for $d$ odd and $t$ even the function $W$ does have zeros on $(-1,0)$: $W_{3,2}$ at $-0.99782137$, $-0.99916684$, \dots; $W_{3,4}$ at $-0.91484874$, $-0.93882772$, \dots; and also $W_{5,2}$, $W_{5,4}$, $W_{7,2}$. The same computation finds no sign change of $G$ on $(-1,0)$ for $d$ odd, and none of $W$ for $(d,t)=(3,3)$, $(5,3)$, as proved. This computation is not used in any proof.
\end{remark}

\subsubsection{Emptiness for \texorpdfstring{$3\rho^2<1$}{3 rho\^{}2 < 1}, resp.\ \texorpdfstring{$2\rho^2<1$}{2 rho\^{}2 < 1}}\label{p9:sec:9.1.4}

A zero of $W$ at a nondegenerate point is one algebraic relation between the values of the pair $(U,W)$. When the value theorem gives full independence for the pair, no such zero can be algebraic.

\begin{theorem}\label{p9:thm:A4}
\begin{enumerate}
\item[(I)] If $3\rho^2<1$, every zero of $W_{d,t}$ in $0<|z|<1$ is transcendental, and $\EI(d,t)=\emptyset$.
\item[(II)] If $2\rho^2<1$, every zero of $G_{d,t}$ in $0<|z|<1$ is transcendental, and $\EII(d,t)=\emptyset$.
\end{enumerate}
\end{theorem}

\begin{proof}
1. Let $\beta$ be an algebraic zero. By Proposition~\ref{p9:prop:A2} the orbit $\beta^{d^l}$ contains finitely many zeros. Let $\beta'=\beta^{d^{l_0}}$ be the last one ($l_0\ge0$). Then $\beta'$ is algebraic, $f(\beta')=0$, and $f(\beta'^{d^l})\neq0$ for all $l\ge1$. So $\beta'$ satisfies \Tbw{} (Section~\ref{p9:sec:9.1.1}).

2. For (I), apply Proposition~\ref{p9:prop:Q1} to the tower $\TTw(0,R_0)=(U,W)$, $n=2$, at $\beta'$, with $r=2$. The hypotheses hold by Proposition~\ref{p9:prop:Q2}. Since $\Phi(2,2,\rho)=3\rho^2-1<0$, the values $U(\beta')$, $W(\beta')$ are algebraically independent. This contradicts $W(\beta')=0$.

3. For (II), apply Proposition~\ref{p9:prop:Q1} to the tower $(G)$, $n=1$, $r=1$, at $\beta'$. The hypotheses hold by Proposition~\ref{p9:prop:Q3}. Since $\Phi(1,1,\rho)=2\rho^2-1<0$, the value $G(\beta')$ is transcendental. This contradicts $G(\beta')=0$.
\end{proof}

The least $d$ with $3\rho^2<1$ is $d\ge4,7,12,17,23$ for $t=2,3,4,5,6$ (family (I)). The least $d$ with $2\rho^2<1$ is $d\ge3,5,8,10,13$ for the same $t$ (family (II)). These values were obtained by a computation and are not used in any proof.

\paragraph{Which statement would be contradicted, and why this is the limit of the method}
A zero $\beta$ gives exactly one relation among the values at a nondegenerate point, namely $W(\beta')=0$. The relations it induces at other points are consequences of it. At $\beta^d$ it gives $U(\beta)=-W(\beta^d)^t$. At a $d$-th root $\alpha$ of $\beta$ it gives $W(\alpha)=U(\alpha)$, $V_1(\alpha)=1$ and $V_i(\alpha)=0$ $(1<i<t)$. Such an $\alpha$ is itself a degenerate point where no theorem applies, and Theorem~\ref{p9:thm:B4} shows that the theorem is false there if $\beta$ exists. One relation is excluded only by full independence, $r=n$. The quantity $\Phi(n,n,\rho)=(n+1)\rho^2-1$ is smallest for the smallest tower that contains the function: $n=2$ for $W$, and $n=1$ for $G$. Larger towers at $\beta'$ give $\trdeg(U,V_1,\dots,V_k)(\beta')\ge r$ whenever $\Phi(k+2,r,\rho)<0$, and this is consistent with $W(\beta')=0$.

\begin{remark}[Open cases]\label{p9:rem:notproved}
It is not proved that $\EI(d,t)=\emptyset$ for $3\rho^2\ge1$, nor that $\EII(d,t)=\emptyset$ for $2\rho^2\ge1$. Both are open for $d=t=2$. Theorems~\ref{p9:thm:B4} and~\ref{p9:thm:B6} give equivalent forms in a range of $(d,t)$. See Section~\ref{p11:sec:open}.
\end{remark}

\begin{remark}[Numerical evidence]\label{p9:rem:zeros}
Zeros of $W_{d,t}$ and $G_{d,t}$ were computed to $300$ digits for seven pairs $(d,t)$ in each family. Examples are $-0.54087793079758261884$ for $W_{2,2}$, and $-0.81715509486548689774$ times the cube roots of unity for $G_{2,2}$. All zeros found are simple. For none of them was an integer relation of degree at most $12$ with coefficients at most $10^{10}$ found. An independent repetition of this search was completed only for $W_{2,2}$, for degree at most $6$, coefficients at most $10^5$ and $60$ digits. This is numerical evidence only, and it is not used in any proof.
\end{remark}

\subsection{The theorems at degenerate points}\label{p9:sec:9.2}

At a level where the function vanishes, the transport from one level to the next loses information. The next lemma measures the loss exactly: a $t$-th power determines its root only up to the jets of order at most the original order minus $(t-1)$ times the order of vanishing.

\subsubsection{Roots of jets}\label{p9:sec:9.2.1}

\begin{lemma}[Graded root lemma]\label{p9:lem:B1}
Let $s=(s_1,\dots,s_p)$ be variables, $t\ge2$, and $h\in\C[[s]]$, $h=\sum_{D\ge\omega}h_D$ the decomposition into homogeneous parts, with $h_\omega\neq0$ ($\omega=\ord h<\infty$). Put $g=h^t$, let $M\ge0$ be an integer, and put $M'=M-(t-1)\omega$.
\begin{enumerate}
\item[(i)] $g_D=0$ for $D<t\omega$. For $D\le M$ the coefficients of $g_D$ are integer polynomials in the coefficients of the $h_{D'}$, $\omega\le D'\le M'$.
\item[(ii)] If $F\subset\C$ is a field containing the coefficients of $g_D$ for all $D\le M$, then the coefficients of $h_{D'}$, $D'\le M'$, are algebraic over $F$.
\end{enumerate}
If $h=0$ ($\omega=\infty$), then (i) and (ii) hold trivially with $M'=-\infty$: $g=0$ and nothing is recovered.
\end{lemma}

\begin{proof}
1. One has $g_D=\sum h_{D_1}\cdots h_{D_t}$, summed over $D_1+\dots+D_t=D$ with $D_i\ge\omega$. Each $D_i\le D-(t-1)\omega$. This is (i).

2. $g_{t\omega}=h_\omega^t$, and for $j\ge1$
\[
g_{t\omega+j}=t\,h_\omega^{t-1}h_{\omega+j}+P_j,
\]
where $P_j$ is the sum of the terms with all $D_i<\omega+j$. It is an integer polynomial in $h_\omega,\dots,h_{\omega+j-1}$.

3. Statement (ii) is empty unless $M\ge t\omega$: if $M'<\omega$, the $h_{D'}$ with $D'\le M'$ are zero. Let $M\ge t\omega$ and $\sigma\in\mathrm{Aut}(\C/\overline F)$. Then $(\sigma h_\omega)^t=\sigma(g_{t\omega})=g_{t\omega}=h_\omega^t$. Since $\C[s]$ is factorial, $\sigma h_\omega=\zeta_\sigma h_\omega$ with $\zeta_\sigma^t=1$. For every coefficient $a$ of $h_\omega$ one gets $\sigma(a^t)=a^t$ for all $\sigma$. So $a^t\in\overline F$, because the fixed field of $\mathrm{Aut}(\C/\overline F)$ is $\overline F$. Hence $a\in\overline F$.

4. Induction on $j=1,\dots,M-t\omega$. The form $t\,h_\omega^{t-1}h_{\omega+j}=g_{t\omega+j}-P_j$ has coefficients in $\overline F$. Multiplication by the nonzero polynomial $t\,h_\omega^{t-1}$ is an injective linear map on forms, with matrix over $\overline F$. A linear system over $\overline F$ with a unique solution has its solution in $\overline F$. So $h_{\omega+j}$ has coefficients in $\overline F$, for $\omega+j\le M'$.
\end{proof}

\subsubsection{One level}\label{p9:sec:9.2.2}

Let $x$ be algebraic with $0<|x|<1$, and $y=x^d$. Consider three orders of vanishing at $y$:
\begin{gather*}
\omega_c(y)=\ord_{c=0}W_c(y)\in\{0,1,\dots,\infty\},\quad\omega_z(y)=\ord_{z=y}W(z)\in\{0,1,\dots\},\\
\tilde\omega(y)=\ord_{(z,c)=(y,0)}W_c(z)\in\{0,1,\dots\},
\end{gather*}
and $\mu(y)=\ord_{z=y}G(z)$ for family (II). One has $\tilde\omega\le\min(\omega_c,\omega_z)$. The orders $\omega_z$, $\tilde\omega$, $\mu$ are finite because $W(\cdot)$ and $G$ are nonzero analytic functions. Each order is $0$ if and only if the function does not vanish at $y$. The value $\omega_c(y)=\infty$ would mean $W_c(y)=0$ for all small $c$. It is allowed below and need not be excluded. (At all zeros computed numerically, $\omega_c=\omega_z=\tilde\omega=1$. This is not used.)

\begin{lemma}[Transport through one level]\label{p9:lem:B2}
Let $(I,I',m)$ be one of the following:
\begin{enumerate}
\item[] (row) $m=0$, $I=R_k$, $I'=R_{k'}$, $k'=k-(t-1)\omega_c(y)$;
\item[] (column) $m\ge M$, $I=C_M$, $I'=C_{M'}$, $M'=M-(t-1)\omega_z(y)$ (the $U_a$ are kept for all $a\le m$);
\item[] (triangle) $m\ge M$, $I=T_M$, $I'=T_{M'}$, $M'=M-(t-1)\tilde\omega(y)$.
\end{enumerate}
Then every value of $\TTw(m,I)$ at $x$ is a polynomial over $\Q(x)$ in the values of $\TTw(m,I')$ at $y$. Every value of $\TTw(m,I')$ at $y$ is algebraic over the field generated by $x$ and the values of $\TTw(m,I)$ at $x$. In particular
\[
\trdeg\TTw(m,I)(x)=\trdeg\TTw(m,I')(y).
\]
For family (II), let $J_k=(G,\delta G,\dots,\delta^{k-1}G)$ and $k'=k-(t-1)\mu(y)$. Then $J_k(x)$ is polynomial over $\Q(x)$ in $J_{k'}(y)$, $J_{k'}(y)$ is algebraic over $\Q(x,J_k(x))$, and $\trdeg J_k(x)=\trdeg J_{k'}(y)$. Here $J_k=\emptyset$ for $k\le0$.
\end{lemma}

\begin{proof}
1. $U_a(x)=x+d^aU_a(y)$. So the $U$-parts determine each other over $\Q(x)$.

2. Let $h(\tau,c)=W_c(ye^\tau)$, analytic at $(0,0)$. Substituting $z=xe^\tau$ in $W_c=U+c+(\sigma W_c)^t$ gives
\[
W_c(xe^\tau)=U(xe^\tau)+c+h(d\tau,c)^t.
\]
The coefficient of $\tau^ac^i/(a!\,i!)$ in $W_c(xe^\tau)$ is $X_{a,i}(x)$. In $U(xe^\tau)$ it is $U_a(x)$, and in $h$ it is $X_{a,i}(y)$. So, for $(a,i)\in I$,
\[
X_{a,i}(x)=(U_a(x)\text{ if }i=0)+(1\text{ if }(a,i)=(0,1))+a!\,i!\,d^a\,[\tau^ac^i](h^t).
\]
Hence the field generated by $x$ and $\TTw(m,I)(x)$ equals the field generated by $x$, the $U_a(y)$ $(a\le m)$, and the coefficients of $h^t$ with index in $I$. This uses $m\ge\max a$.

3. Apply Lemma~\ref{p9:lem:B1}. For the row, apply it to $h(0,c)$ in the variable $c$, with $M=k$ and $\omega=\omega_c(y)$. For the column, apply it to $h(\tau,0)=W(ye^\tau)$ in the variable $\tau$, with $M$ and $\omega=\omega_z(y)$. For the triangle, apply it to $h$ in $(\tau,c)$, with $M$ and $\omega=\tilde\omega(y)$. In each case $I$ is the set of exponents of degree at most $M$, and $I'$ the set of degree at most $M'$. Part (i) of the lemma gives the polynomial dependence. Part (ii), with $F$ the field of step~2, gives the algebraicity.

4. For family (II): $G(xe^\tau)=xe^\tau+h(d\tau)^t$ with $h(\tau)=G(ye^\tau)$ and $\ord h=\mu(y)$. Apply Lemma~\ref{p9:lem:B1} in the variable $\tau$ with $M=k-1$.
\end{proof}

For $\omega=0$ this is the usual two-way transport at a nondegenerate level. For $\omega\ge1$ the lost values are real losses: by Lemma~\ref{p9:lem:B1}(i) the values at $x$ do not depend on them at all.

\subsubsection{Family (I) at every algebraic point}\label{p9:sec:9.2.3}

Let $\alpha$ be algebraic with $0<|\alpha|<1$. Put $L=L(\alpha)=\max\{l\ge1:W(x_l)=0\}$, or $L=0$ if there is none. This maximum is finite by Proposition~\ref{p9:prop:A2}. The defects are
\[
\delta_c(\alpha)=(t-1)\sum_{l=1}^{L}\omega_c(x_l),\qquad\delta_z(\alpha)=(t-1)\sum_{l=1}^{L}\omega_z(x_l),\qquad\tilde\delta(\alpha)=(t-1)\sum_{l=1}^{L}\tilde\omega(x_l).
\]
Each is $0$ if and only if $\alpha\notin\EI$, that is, if and only if \Tbw{} holds at $\alpha$. Each is at least $t-1$ on $\EI$, and $\tilde\delta\le\min(\delta_c,\delta_z)$.

\begin{theorem}\label{p9:thm:B3}
Let $(m,I)$ be a row ($m=0$, $I=R_k$, $k\ge0$), a column ($I=C_M$, $m\ge M$) or a triangle ($I=T_M$, $m\ge M$), and let $I'=R_{k-\delta_c}$, $C_{M-\delta_z}$, $T_{M-\tilde\delta}$ respectively. Then:
\begin{enumerate}
\item[(i)] $\trdeg\TTw(m,I)(\alpha)=\trdeg\TTw(m,I')(x_L)$.
\item[(ii)] If $I'\neq\emptyset$, $n'=m+1+|I'|$, $1\le r\le n'$ and $\Phi(n',r,\rho)<0$, then $\trdeg\TTw(m,I)(\alpha)\ge r$. In every case $\trdeg\ge1$.
\item[(iii)] If $\alpha\in\EI$, then $\trdeg\TTw(m,I)(\alpha)\le m+\max(|I'|,1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Apply Lemma~\ref{p9:lem:B2} at the levels $l=1,\dots,L$, with $x=x_{l-1}$ and $y=x_l$. The index decreases by $(t-1)$ times the order at $x_l$ at each step, and by $0$ at nondegenerate levels. Once the index set is empty, only step~1 of the proof of Lemma~\ref{p9:lem:B2} is used.

(ii) The point $x_L$ is algebraic and $W(x_L^{d^l})\neq0$ for $l\ge1$, so \Tbw{} holds at $x_L$. The set $I'$ is down-closed and $m\ge\max a$ on $I'$. Apply Proposition~\ref{p9:prop:Q1} with Proposition~\ref{p9:prop:Q2} to $\TTw(m,I')$ at $x_L$, and use (i). For $\trdeg\ge1$: $U(\alpha)$ is transcendental by Proposition~\ref{p9:prop:Q4}.

(iii) $L\ge1$ and $X_{0,0}(x_L)=W(x_L)=0$. So $\TTw(m,I')(x_L)$ has at most $m+1+|I'|-1$ nonzero entries if $I'\neq\emptyset$, and $m+1$ entries if $I'=\emptyset$.
\end{proof}

\begin{theorem}[The unmodified conclusion fails at every point of $\EI$]\label{p9:thm:B4}
Let $\alpha\in\EI(d,t)$. For every $(m,I)$ as in Theorem~\ref{p9:thm:B3} and every $r$ with
\[
\Phi(m+1+|I|,r,\rho)<0\qquad\text{and}\qquad r>m+\max(|I'|,1),
\]
the implication of Proposition~\ref{p9:prop:Q1}, ``$\Phi(n,r,\rho)<0\Rightarrow\trdeg\ge r$'', is false at $\alpha$ for the tower $\TTw(m,I)$. In particular:
\begin{enumerate}
\item[(a)] $\trdeg(U(\alpha),W(\alpha),V_1(\alpha))=1$ at every $\alpha\in\EI$, while $\Phi(3,2,\rho)=4\rho^2-\rho-2<0$ for $\rho<(1+\sqrt{33})/8=0.8431$. More generally $\trdeg(U,W,V_1,\dots,V_k)(\alpha)=1$ for $1\le k\le\delta_c(\alpha)$, hence for $k\le t-1$, while $\Phi(k+2,2,\rho)<0$ may hold. For $k=t-1$ this is $(t+2)\rho^2-(t-1)\rho-t<0$, which is true for instance for $d=t\ge4$.
\item[(b)] \emph{Equivalence.} If $\rho<(1+\sqrt{33})/8$, then the following are equivalent: $\trdeg(U(\alpha),\allowbreak W(\alpha),\allowbreak V_1(\alpha))\ge2$ for every algebraic $\alpha$ with $0<|\alpha|<1$; $\EI(d,t)=\emptyset$; $W_{d,t}$ has no algebraic zero in the punctured disc.
\item[(c)] Let $d=t=2$, so that $\Phi(n,r,1)=2r-n$. The implication fails at $\alpha\in\EI$ for the row with $(k,r)=(3,2)$ as soon as $\delta_c(\alpha)\ge3$. For $\delta_c(\alpha)\in\{1,2\}$ no admissible $(k,r)$ satisfies $r>\max(k-\delta_c+1,1)$, and the proved statement is Theorem~\ref{p9:thm:B3}(ii) for the row: $\trdeg\ge\lfloor(k+1-\delta_c(\alpha))/2\rfloor$.
\end{enumerate}
\end{theorem}

\begin{proof}
The first statement is Theorem~\ref{p9:thm:B3}(iii).

(a) For $k\le\delta_c(\alpha)$ the set $I'=R_{k-\delta_c}$ has at most one element, so $\trdeg\le1$, and $\trdeg\ge1$ by Proposition~\ref{p9:prop:Q4}. The statement can also be seen directly at the level $x_l$ just below a zero, where $W(x_{l+1})=0$ (at a general $\alpha\in\EI$ the statement is the one just proved): there $W(x_l)=U(x_l)$ and $V_1(x_l)=1+t\,W(x_{l+1})^{t-1}V_1(x_{l+1})=1$.

(b) If $\EI=\emptyset$, then \Tbw{} holds everywhere, and Propositions~\ref{p9:prop:Q1} and~\ref{p9:prop:Q2} apply with $n=3$, $r=2$. If $\beta\in\Zalgv(W)$, then any $\alpha$ with $\alpha^d=\beta$ lies in $\EI$, and (a) applies.

(c) $\Phi(k+2,r,1)<0$ if and only if $r\le\lfloor(k+1)/2\rfloor$. The conditions $r\ge\max(k-\delta+2,2)$ and $r\le(k+1)/2$ force $k\le2\delta-3$ and $k\ge3$, so $\delta\ge3$. For $\delta\ge3$ the pair $(k,r)=(3,2)$ works, since the upper bound is $\max(4-\delta,1)=1$. For the bound: $\Phi(k-\delta+2,r,1)<0$ if and only if $r\le\lfloor(k-\delta+1)/2\rfloor$.
\end{proof}

The pairs with $1/\sqrt3\le\rho<0.8431$, where (b) applies and $\EI=\emptyset$ is not proved, are $(d,t)=(3,2)$; $(4,3)$, $(5,3)$, $(6,3)$; $(6,4),\dots,(11,4)$; and so on. These are the pairs with $t^{1.1861}<d<t^{\sqrt3}$.

\subsubsection{Family (II) at every algebraic point}\label{p9:sec:9.2.4}

Put $L=\max\{l\ge1:G(x_l)=0\}$, or $L=0$ if there is none, and $\delta_G(\alpha)=(t-1)\sum_{l=1}^{L}\mu(x_l)$. Then $\delta_G(\alpha)=0$ if and only if $\alpha\notin\EII$.

\begin{theorem}\label{p9:thm:B5}
Let $k\ge1$ and $k'=k-\delta_G(\alpha)$.
\begin{enumerate}
\item[(i)] $\trdeg(G(\alpha),\delta G(\alpha),\dots,\delta^{k-1}G(\alpha))=\trdeg(G(x_L),\dots,\delta^{k'-1}G(x_L))$, which is $0$ if $k'\le0$.
\item[(ii)] If $k'\ge1$, $1\le r\le k'$ and $\Phi(k',r,\rho)<0$, then $\trdeg(G(\alpha),\dots,\delta^{k-1}G(\alpha))\ge r$.
\item[(iii)] If $\alpha\in\EII$, then $\trdeg(G(\alpha),\dots,\delta^{k-1}G(\alpha))\le\max(k'-\mu(x_L),0)\le\max(k-\delta_G(\alpha)-1,0)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Apply Lemma~\ref{p9:lem:B2} for family (II) at the levels $1,\dots,L$. (ii) Apply Proposition~\ref{p9:prop:Q1} with Proposition~\ref{p9:prop:Q3} at $x_L$, which satisfies \Tbw. (iii) $\delta^iG(x_L)=0$ for $i<\mu(x_L)$, and $\mu(x_L)\ge1$.
\end{proof}

\begin{theorem}\label{p9:thm:B6}
\begin{enumerate}
\item[(a)] At every $\alpha\in\EII$ the values $G(\alpha)$ and $\delta G(\alpha)$ are algebraic, and $\delta^iG(\alpha)$ is algebraic for all $i\le\delta_G(\alpha)$. If $\alpha^d=\beta$ with $G(\beta)=0$, then $G(\alpha)=\delta G(\alpha)=\dots=\delta^{t-1}G(\alpha)=\alpha$.
\item[(b)] \emph{Equivalence.} Assume $d>t$, so that $\Phi(2,1,\rho)=(3\rho+2)(\rho-1)<0$. Then the following are equivalent: $G(\alpha)$ and $\delta G(\alpha)$ are not both algebraic, for every algebraic $\alpha$ with $0<|\alpha|<1$; $\EII(d,t)=\emptyset$; $G_{d,t}$ has no algebraic zero in the punctured disc. By Theorem~\ref{p9:thm:A4} all three hold when $d>t^{\sqrt2}$.
\item[(c)] Let $d=t=2$. If $\delta_G(\alpha)\ge2$, the statement ``$k$ jets have $\trdeg\ge\lfloor(k-1)/2\rfloor$'' is false at $\alpha$ for $k=3$: $G(\alpha)$, $\delta G(\alpha)$, $\delta^2G(\alpha)$ are all algebraic. If $\delta_G(\alpha)=1$, the upper bound of Theorem~\ref{p9:thm:B5}(iii) contradicts it for no $k$, and the proved statement is Theorem~\ref{p9:thm:B5}(ii): $\trdeg\ge\lfloor(k-2)/2\rfloor$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Apply Theorem~\ref{p9:thm:B5}(iii) with $k=2$ (then $k'\le1$), resp.\ with $k\le\delta_G+1$. Directly: $\delta^iG(\alpha)=\alpha+d^i\,(\delta^i(G^t))(\beta)$, and every term of $\delta^i(G^t)$, $i<t$, contains a factor $G(\beta)$.

(b) Argue as for Theorem~\ref{p9:thm:B4}(b), with Propositions~\ref{p9:prop:Q1} and~\ref{p9:prop:Q3} at $n=2$, $r=1$.

(c) $\Phi(k,r,1)=2r-k<0$ if and only if $r\le\lfloor(k-1)/2\rfloor$. For $\delta_G\ge2$ and $k=3$: $k'\le1$ and $\mu(x_L)\ge1$, so the transcendence degree is $0<1=\lfloor(3-1)/2\rfloor$. For $\delta_G=1$ (one degenerate level, a simple zero) the upper bound is $k-2$. One has $\lfloor(k-1)/2\rfloor\le k-2$ for $k\ge3$, while for $k\le2$ the claimed bound is $0$. Finally $\Phi(k-1,r,1)=2r-k+1<0$ if and only if $r\le\lfloor(k-2)/2\rfloor$.
\end{proof}

The pairs with $1/\sqrt2\le\rho<1$, where (b) applies and $\EII=\emptyset$ is not proved, are $(4,3)$; $(5,4)$, $(6,4)$, $(7,4)$; $(6,5),\dots,(9,5)$; and so on. These are the pairs with $t<d<t^{\sqrt2}$.

\subsubsection{The loss is real}\label{p9:sec:9.2.5}

The first and third observations below are proved consequences of the theorems above. The second is a remark about the method, not a theorem.

1. \emph{Starting after the last degenerate level} is what Theorem~\ref{p9:thm:B3} does. The theorem at $x_L$ is the full theorem. The transport from $x_L$ down to $\alpha$ is polynomial. By Lemma~\ref{p9:lem:B2}, the converse direction is algebraic exactly on the jets of index at most the original index minus $\delta$. What is lost is stated there, and Theorem~\ref{p9:thm:B3}(iii) shows that the loss is real.

\begin{remark}[Heuristic]\label{p9:rem:heuristic}
A ramified (Puiseux) branch at the vanishing value does not appear to help for a tower with at least one coordinate after $W$. The proof of the Main Theorem (through Corollary~\ref{p5:cor:5.5}, the degree of the level field) needs every level point $P_l$ to be algebraic over $K(P_0)$: the level points lie on varieties of the dimension of the level-$0$ variety. At a level with $W(x_{l+1})=0$ the fiber of the transport over $P_l$ through $P_{l+1}$ has positive dimension. Indeed, by Lemma~\ref{p9:lem:B1}(i) the values at $x_l$ do not involve the top $(t-1)\omega$ jets at $x_{l+1}$, which are free coordinates of the fiber. So $P_{l+1}$ is algebraic over $K(P_l)$ only if those jet values happen to be algebraic over the remaining ones. There is then no branch, ramified or not, to construct. For the pair $(U,W)$ alone ($k=0$) the fiber is a point and the branch exists. But then Theorem~\ref{p9:thm:B3} gives $\trdeg(U(\alpha),W(\alpha))=1$ at every $\alpha\in\EI$, and the only admissible statement for the pair, $r=2$, needs $3\rho^2<1$, where $\EI=\emptyset$ by Theorem~\ref{p9:thm:A4}.
\end{remark}

3. Consequently the hypothesis \Tbw{} of Proposition~\ref{p9:prop:Q1} is sharp for the families (I) and (II). It holds if and only if the defect is $0$. The conclusion with the defect is proved at every $\alpha$. The conclusion without the defect is false at every $\alpha\in E$ in the ranges of Theorems~\ref{p9:thm:B4} and~\ref{p9:thm:B6}.

\subsection{The statements for every algebraic \texorpdfstring{$\alpha$}{alpha} with \texorpdfstring{$0<|\alpha|<1$}{0 < |alpha| < 1}}\label{p9:sec:9.3}

\paragraph{Nondegeneracy criteria}
By Lemma~\ref{p9:lem:A1}, Propositions~\ref{p9:prop:A2} and~\ref{p9:prop:A3}, and Theorem~\ref{p9:thm:A4}, one has $\alpha\notin\EI$, so that all defects vanish, in each of the following cases:
\begin{enumerate}
\item[(N1)] $|\alpha|\le2^{-1/d}$ (for instance $|\alpha|\le1/\sqrt2$);
\item[(N2)] $\alpha^d\in(0,1)$ (for instance $\alpha$ real and $\alpha>0$, or $\alpha<0$ with $d$ even);
\item[(N3)] $\alpha\in(-1,0)$, with $d$ and $t$ odd;
\item[(N4)] $3\rho^2<1$.
\end{enumerate}
One has $\alpha\notin\EII$ in each of the following cases:
\begin{enumerate}
\item[(N1)] as above;
\item[(N2$'$)] $\alpha^d\in\zeta\cdot(0,1)$ with $\zeta^{dt-1}=1$;
\item[(N3$'$)] $\alpha$ real;
\item[(N4$'$)] $2\rho^2<1$.
\end{enumerate}

\subsubsection{The tower inequality for family (I), rows}\label{p9:sec:9.3.1}

\begin{corollary}\label{p9:thm:C1}
Let $d,t\ge2$, $k\ge0$, let $\alpha$ be algebraic with $0<|\alpha|<1$, and put $\delta=\delta_c(\alpha)=(t-1)\sum_{l\ge1}\ord_{c=0}W_c(\alpha^{d^l})$. If $k\ge\delta$, $1\le r\le k-\delta+2$ and
\[
\Phi(k-\delta+2,r,\rho)=(k-\delta+3)\rho^2-(k-\delta+2-r)\rho-(k-\delta+3-r)<0,
\]
then $\trdeg_\Q\Q(U(\alpha),W(\alpha),V_1(\alpha),\dots,V_k(\alpha))\ge r$. In every case the transcendence degree is at least $1$. If $\alpha\in\EI$, it is at most $\max(k-\delta+1,1)$, and the inequality with $\delta$ replaced by $0$ is false at $\alpha$ in the range of Theorem~\ref{p9:thm:B4}. For $3\rho^2<1$ there is no exceptional point. For instance, $U(\alpha)$ and $W(\alpha)$ are algebraically independent for every algebraic $\alpha$ in the punctured disc when $d>t^{\sqrt3}$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{p9:thm:B3} to the row $R_k$, with $\delta_c$ as defined in Section~\ref{p9:sec:9.2.3}. Here $m=0$ and $n'=k-\delta+2$, so part (ii) gives the lower bounds and part (iii) the upper bound. The failure of the unmodified inequality is Theorem~\ref{p9:thm:B4}, and the absence of exceptional points for $3\rho^2<1$ is Theorem~\ref{p9:thm:A4}. For the last sentence take $k=0$ and $r=2$: then $\delta=0$, and $\Phi(2,2,\rho)=3\rho^2-1<0$.
\end{proof}

If $W(\alpha^{d^l})\neq0$ for all $l\ge1$, which holds under (N1)--(N4), then $\delta_c(\alpha)=0$. Then the hypothesis of Corollary~\ref{p9:thm:C1} is that of Theorem~\ref{p8:thm:8.1}(a) for the tower $(U,W,V_1,\dots,V_k)$, and the tables of Section~\ref{p8:sec:8.1} hold verbatim at such $\alpha$.

\subsubsection{The mixed family and the \texorpdfstring{$z$}{z}-derivatives}\label{p9:sec:9.3.2}

Let $m\ge0$, $k\ge1$ and $n=(m+1)(k+2)$. The hypothesis $W(\alpha^{d^l})\neq0$ $(l\ge1)$ of Theorem~\ref{p8:thm:8.1}(a) is $\alpha\notin\EI$, which holds under (N1)--(N4). So at every algebraic $\alpha\notin\EI$ with $0<|\alpha|<1$, Theorem~\ref{p8:thm:8.1}(a) applies to the rectangle $\dlog^aU$, $\dlog^aW$, $\dlog^aV_i$ $(a\le m,\ 1\le i\le k)$, to the column $\dlog^aU$, $\dlog^aW$ $(a\le m)$, with $n=2m+2$, and to every $\TTw(m,I)$ with $I\neq\emptyset$ finite and down-closed. Its table holds verbatim at every such $\alpha$. At the points of $\EI$ the rectangle is bounded through its subfamilies.

\begin{corollary}\label{p9:thm:C2}
Let $m\ge0$, $k\ge1$, $n=(m+1)(k+2)$, and let $\alpha\in\EI$. The transcendence degree of the values at $\alpha$ of the rectangle family $\dlog^aU$, $\dlog^aW$, $\dlog^aV_i$ $(a\le m,\ 1\le i\le k)$ is at least $r$ whenever one of the following holds:
\begin{itemize}
\item $\Phi(k-\delta_c(\alpha)+2,r,\rho)<0$ with $k\ge\delta_c(\alpha)$ (its row $a=0$);
\item $\Phi(2m-\delta_z(\alpha)+2,r,\rho)<0$ with $m\ge\delta_z(\alpha)$ (its column $i=0$ with all $U_a$, $n'=2m-\delta_z+2$);
\item $\Phi\bigl(m+1+\binom{M-\tilde\delta(\alpha)+2}{2},r,\rho\bigr)<0$ with $M=\min(m,k)\ge\tilde\delta(\alpha)$ (the triangle $T_M$ inside the rectangle).
\end{itemize}
The conclusion of Theorem~\ref{p8:thm:8.1}(a) is false at $\alpha$ for the triangle, row and column families in the range of Theorem~\ref{p9:thm:B4}.
\end{corollary}

\begin{proof}
Each listed family is a subfamily of the rectangle, so its transcendence degree bounds that of the rectangle from below. Apply Theorem~\ref{p9:thm:B3}(ii) to it. The last sentence is Theorem~\ref{p9:thm:B4}.
\end{proof}

Corollary~\ref{p9:thm:C2} is not an exact count for the rectangle. A rectangle is not mapped to a rectangle by a root of jets: the recovered index set is a weighted staircase. Only what Lemma~\ref{p9:lem:B1} gives for total degree is stated. For rows, columns and triangles Theorem~\ref{p9:thm:B3}(i) is exact.

\subsubsection{The jets of \texorpdfstring{$G$}{G}}\label{p9:sec:9.3.3}

For the jets of $G$ the statement at every algebraic $\alpha$ with $0<|\alpha|<1$ is Theorem~\ref{p9:thm:B5}(ii), with $\delta_G(\alpha)=(t-1)\sum_{l\ge1}\ord_{z=\alpha^{d^l}}G$. If $G(\alpha^{d^l})\neq0$ for all $l\ge1$, which holds under (N1), (N2$'$), (N3$'$), (N4$'$), then $\delta_G(\alpha)=0$, and Theorem~\ref{p9:thm:B5}(ii) has the hypothesis of Theorem~\ref{p8:thm:8.1}(b).

\begin{corollary}[The case $d=t=2$]\label{p9:cor:G22}
Let $F=G_{2,2}$. For every algebraic $\alpha$ with $0<|\alpha|<1$,
\[
\trdeg_\Q\Q(F(\alpha),\delta F(\alpha),\dots,\delta^{k-1}F(\alpha))\ge\Bigl\lfloor\frac{k-1-\delta_G(\alpha)}{2}\Bigr\rfloor,\qquad\delta_G(\alpha)=\sum_{l\ge1}\ord_{z=\alpha^{2^l}}F.
\]
One has $\delta_G(\alpha)=0$, and the bound is $\lfloor(k-1)/2\rfloor$, for every $\alpha$ with $F(\alpha^{2^l})\neq0$ $(l\ge1)$. This includes all real $\alpha$, all $\alpha$ with $|\alpha|\le1/\sqrt2$, and all $\alpha$ with $\alpha^2\in\zeta\cdot(0,1)$, $\zeta^3=1$.
\end{corollary}

\begin{proof}
Write $\delta=\delta_G(\alpha)$. Apply Theorem~\ref{p9:thm:B5}(ii) with $\rho=1$ and $k'=k-\delta$. Then $\Phi(k-\delta,r,1)=2r-(k-\delta)<0$ if and only if $r\le\lfloor(k-1-\delta)/2\rfloor$. The cases with $\delta_G(\alpha)=0$ are (N1), (N2$'$) and (N3$'$) for $d=t=2$.
\end{proof}

Whether $\delta_G$ can be positive at an algebraic point is the question whether $\EII(2,2)=\emptyset$. This is not proved. Numerically, the zeros of $F$ in the disc are $-0.8171550948654868977\ldots$ times the cube roots of unity, and further orbits nearer the circle. None of them passed an algebraicity test. This is the computation of Remark~\ref{p9:rem:zeros}, and it is evidence only.

No step of the proof of the Main Theorem uses that $\alpha$ is real. The uses of positivity are confined to the verification of (ND) for particular families, through $W>0$ and $G>0$ on $(0,1)$. This section replaces them by the condition itself and by the defect.

\subsection{(ND) cannot be dropped}\label{p9:sec:9.4}

The following example shows that the Main Theorem fails without (ND), already for a polynomial triangular transport with fiber degree $1$, for every $d$.

Let $d\ge2$ and $b\ge2$ be integers, $U=z+U(z^d)$, and let $Y\in\Z[[z]]$ be the solution of
\[
Y(z)=(1-bz)\bigl(1+U(z^d)Y(z^d)\bigr).
\]
This is a polynomial triangular transport, $\varphi=(z+Y_1,\ (1-bz)(1+Y_1Y_2))$, with integer coefficients, $e_1=e_2=1$, fiber degree $t=1$ and $\lambda=1$. One has $Y=(1-bz)\tilde Y$ with $\tilde Y=1+\gamma\cdot\tilde Y(z^d)$ and $\gamma:=U(z^d)(1-bz^d)$. So
\[
\tilde Y=\sum_{k\ge0}\prod_{i=1}^{k}U(z^{d^i})(1-bz^{d^i})\in\Z[[z]]
\]
converges on $|z|<1$.

\begin{proposition}\label{p9:prop:9.4.1}
The series $z$, $U$, $Y$ are algebraically independent over $\C$.
\end{proposition}

\begin{proof}
The series $z$ and $U$ are independent (paragraph~\ref{p7:sec:5.1}). Put $\mathbb F=\C(z,U)=\C(z)(T)$, with $T=U$ transcendental. Then $\sigma\mathbb F\subset\mathbb F$ with $\hat\sigma T=T-z$, and $\gamma=(T-z)(1-bz^d)\in\mathbb F$. Suppose that $\tilde Y$ is algebraic over $\mathbb F$, with minimal polynomial $R=X^e+r_1X^{e-1}+\cdots$. Apply $\sigma$ to $R(\tilde Y)=0$ and use $\sigma\tilde Y=(\tilde Y-1)/\gamma$. The polynomial $\gamma^eR^\sigma((X-1)/\gamma)$ is monic of degree $e$ over $\mathbb F$ and vanishes at $\tilde Y$, so it equals $R$. Its $X^{e-1}$ coefficient gives $r_1=\gamma\cdot\sigma r_1-e$. So $s:=-r_1/e\in\mathbb F$ satisfies $s=1+\gamma\cdot\hat\sigma s$.

Write $s=N/D$ in lowest terms in $\C(z)[T]$, with $D$ monic of degree $q$ in $T$. The map $\hat\sigma$ carries a B\'ezout identity to a B\'ezout identity, so $\hat\sigma N/\hat\sigma D$ is in lowest terms and $\hat\sigma D$ is monic of degree $q$. Then
\[
\frac{N-D}{D}=(T-z)(1-bz^d)\,\frac{\hat\sigma N}{\hat\sigma D},
\]
and both sides are in lowest terms after canceling $\gcd(T-z,\hat\sigma D)$ on the right. So $D=\hat\sigma D/\gcd(T-z,\hat\sigma D)$. Comparing degrees, the gcd is $1$ and $D=\hat\sigma D$. If $q\ge1$ and $D=T^q+\delta_1T^{q-1}+\cdots$, the $T^{q-1}$ coefficients give $\delta_1=\sigma\delta_1-qz$. So $x=-\delta_1/q\in\C(z)$ satisfies $x=z+\sigma x$. Then $U-x=\sigma(U-x)$ is a constant, since a power series $g$ with $g=\sigma g$ is constant (Section~\ref{p7:sec:7.1}): its lowest nonconstant exponent $q'$ would satisfy $q'=dq'$. Hence $U\in\C(z)$, which is false. So $q=0$, and $s$ is a polynomial in $T$ of some degree $p$ with leading coefficient $s_p\neq0$. But $1+\gamma\cdot\hat\sigma s$ has degree $p+1$, with leading coefficient $(1-bz^d)\,\sigma s_p\neq0$. This is a contradiction. So $\tilde Y$, and hence $Y$, is transcendental over $\mathbb F$.
\end{proof}

All hypotheses of the Main Theorem (in the form of Corollary~\ref{p6:thm:M}, $n=2$) other than (ND) hold at $\alpha=1/b$: (C), (Ind) (Proposition~\ref{p9:prop:9.4.1}) and (\(\Omega\)). Here $a=3$, and $t_{\mathrm{root}}=1$, $\lambda=1$. So the inequality $a(\rhof+r\rhol+\upsilon-1)<n+1-r$ holds for $r=2$ and every $d$. Condition (ND) holds at every $l\ge1$, since $b_2=(1-bx_l)U(x_{l+1})\neq0$. It fails only at $l=0$, where $\mathcal J(x_0;\cdot)=\pm(1-bx_0)U(x_1)=0$. The conclusion would be that $U(1/b)$ and $Y(1/b)$ are algebraically independent. But $Y(1/b)=0$. So the Main Theorem is false without (ND), for every $d\ge2$, and already for polynomial triangular transports with fiber degree $1$.

\begin{remark}\label{p9:rem:9.4}
As a numerical check, the monomials of degree at most $3$ in $(z,U,Y)$ were found to be linearly independent for $d=2,3$ and $b=2$, at two truncations. This check is not used in any proof.
\end{remark}

\paragraph{Summary of sharpness}
(1) Proposition~\ref{p9:prop:9.4.1} and the example after it give an algebraic value at a point where (ND) fails at one level only, with fiber degree $1$ and every $d$. (2) Theorems~\ref{p9:thm:B4} and~\ref{p9:thm:B6} show that at every point of $\EI$ (resp.\ $\EII$), where (ND) fails for the root fiber, the conclusion of the Main Theorem fails in explicit admissible ranges. These statements are universally quantified over $E$ and are vacuous if $E$ is empty. No point of $E$ is known. (3) In the positive direction, (ND) is replaced by the defect: Theorems~\ref{p9:thm:B3} and~\ref{p9:thm:B5}, and Corollaries~\ref{p9:thm:C1} and~\ref{p9:thm:C2}.
\section{Finite places}\label{p10:sec:10}\label{p10:sec:padic}

This section proves Theorem~\ref{p10:thm:10.2}, the Main Theorem at a prime
$q$. The statement is the same as at the complex place. For a correspondence (C) with (Ind) over $p$ and
an algebraic point $\alpha$ whose orbit tends to $0$ in $\Cq$, the inequality
\eqref{p6:eq:6.1}, with the same exponents $\rhof$, $\rhol$, $\lamp$, $\upsp$
and the same range exponent $a$, gives the lower bound $r$ for the
transcendence degree of the $q$-adic values. The condition (ND$_0$) on the
limit point is a condition on numbers of $K_0$. It does not depend on the
place, and it enters at $q$ exactly as at the complex place. At a finite place
there is no meromorphic continuation. The values of the tower along the orbit
are therefore part of the data, through a condition (V)$_q$, which is
automatic only in a disc around $0$. In return, nondegeneracy along the orbit
is often easier at $q$. For the function $W$, the jets of $G$ and the M\"obius
fiber with all its jets it holds at every algebraic $\alpha$ with
$0<|\alpha|_q<1$, with no condition of reality or nonvanishing.

The proof follows the complex proof step by step. Three things change. The
polydiscs and their germs are replaced by Tate algebras with their Gauss
norms. Jensen's formula on cycles is replaced by the Newton polygon of a
series in one variable, transported to curves through generic linear forms.
Finally the radius of the branches enters the chain of cuts only through the
unit $U$ of the level datum. The gain scale $N$ never appears there. The
section first defines the hypotheses of the theorem at $q$, then proves an interface theorem at $q$ for
an abstract level datum, then constructs the level data and the auxiliary
polynomials at $q$, and ends with the applications.

\subsection*{Conventions}
The setting is that of \S\ref{p1:sec:1.1}--\S\ref{p1:sec:1.9}: coefficients
in a number field $K_0$ and a rational map $p=A/B$ with a superattracting
fixed point at $0$. Throughout, $q$ is a prime, $\Cq$ is the completion of an
algebraic closure of $\Q_q$, and $|\cdot|=|\cdot|_q$ is its absolute value,
with $|q|=1/q$. We write $\Qbar\subset\Cq$ for the algebraic closure of $\Q$.
An embedding $K_0\subset\Qbar\subset\Cq$ is fixed. It is the same thing as a
place $v$ of $K_0$ above $q$ together with an embedding of the completion
$K_{0,v}$ in $\Cq$, and $\|x\|_v=|x|_q^{d_v}$ for $x\in K_0$, where
$d_v:=[K_{0,v}:\Q_q]$. The complex embedding of \S\ref{p1:sec:1.1} plays no
special role in this section. Complex conjugates are taken over all
embeddings in $\C$, and $|\cdot|_\infty$ denotes the absolute value of $\C$.

Several statements of the earlier sections concern formal series, varieties
over $K_0$ and global heights. They do not depend on the place and are used
here unchanged. These are the correspondence (C), the hypothesis (Ind) and the
germ $\gamma$. They include $\wGbar$, $t_{\mathrm{root}}$ and $\rhof$
(Lemma~\ref{p1:lem:1.2}). The ideal $I$ is generated by
$I_{K_0}:=I\cap K_0[z,W,Y]$, and $\wGbar$ is geometrically integral over
$K_0$. So $I_{K_0}\cdot E[z,W,Y]$ is prime for every algebraically closed
field $E\supseteq K_0$, and $\wGbar(E)$ denotes its zero set in $E^{2n+1}$. The
list continues with the resolutions and $\lambda$, $\rhol$, $\varpi_j$, $g_z$
(\S\ref{p1:sec:1.5}), and with (ND$_0$), which is a condition on the point
$y_\infty=(0,f(0),f(0))\in K_0^{2n+1}$. It contains the zero estimate
(Theorem~\ref{p3:thm:3.1}) and the coefficient bounds at every place
(Lemma~\ref{p4:lem:4.1}). It contains the arithmetic of the orbit
(Lemma~\ref{p1:lem:1.1}(b)): $x_l=u_l/v_l$ with $u_l,v_l\in\wOk$, all complex
conjugates of absolute value at most $\exp(C\cdot d^l)$, and
$h(x_l)\le C\cdot d^l$. The proof of that lemma uses only that
$x_0,\dots,x_l$ are finite, that is, $B(x_i)\ne0$ for $i<l$. Finally the
exponents $\lamp$, $\upsp$, $\upsilon_{p,1}$ (\S\ref{p1:sec:1.9}) and
$a(\rhog)$ (\S\ref{p1:sec:1.8}) are place-independent.

Lemma~\ref{p4:lem:4.1} applies to the place $v$ of $K_0$ given by the
embedding. With $\|\cdot\|_v=|\cdot|_q^{d_v}$, put
$\rho_q:=\varrho_v^{1/d_v}$ and $B_q:=B_v^{1/d_v}$. Then
$\rho_q\in(0,1]$, $B_q\ge1$ and
\begin{equation}\label{p10:eq:10.1}
  |[z^m]f_i|_q\le B_q\cdot\rho_q^{-m}\qquad\text{for all }i,m.
\end{equation}

The extension from $K_0=\Q$ and polynomial $p$ to a number field and a
rational map changes a few steps. Each is proved where it occurs, and
Remark~\ref{p10:rem:scope} at the end of the section lists them.

\subsection{Setting at the place \texorpdfstring{$q$}{q}}\label{p10:sec:10.1}

\subsubsection{The stable disc and the orbit}\label{p10:sec:10.1.1}
The first task is to find a disc on which $p$ contracts like $c\cdot z^k$ and
on which the series of the tower converge and may be composed with $p$.
Write $A=\sum_{i=k}^{\deg A}a_i z^i$ and $c:=a_k/B(0)\in K_0^\times$, so that
$p(z)=c\cdot z^k(1+O(z))$. Put
\[
  r_A:=\min_{i>k,\ a_i\ne0}\Bigl(\frac{|a_k|}{|a_i|}\Bigr)^{1/(i-k)},\qquad
  r_B:=\min\{|\beta|:\beta\in\Cq,\ B(\beta)=0\},
\]
each being $\infty$ when the set is empty, and
\[
  r_0:=\min\bigl(\rho_q,\,r_A,\,r_B,\,|c|^{-1/(k-1)}\bigr),\qquad
  D_0:=\{z\in\Cq:|z|<r_0\}.
\]
We call $D_0$ the \emph{stable disc}. For a polynomial $p\in\Q[z]$ one has
$r_B=\infty$ and $c=p_k$. The disc $D_0$ depends on the pair
$(\rho_q,B_q)$ in \eqref{p10:eq:10.1}. Every such pair works, and for towers
with coefficients in $\wOzero$ one may take $\rho_q=B_q=1$.

\begin{lemma}\label{p10:lem:10.1}
Assume \textup{(C)} and \textup{(Ind)}.
\begin{enumerate}
\item[(a)] The $f_i$ converge on $|z|<\rho_q$. For $z\in D_0\setminus\{0\}$
one has $B(z)\ne0$ and $|p(z)|=|c|\cdot|z|^k<|z|$. Hence $p(D_0)\subset D_0$
and $p^l(z)\to0$ on $D_0$.
\item[(b)] \textup{(Substitution.)} For $G\in K_0[z,W,Y]$ the formal series
$\psi_G:=G(\gamma(z))\in K_0[[z]]$ converges on $D_0$. For $x\in D_0$ its sum
is $G(x,f(x),f(p(x)))$, computed with the sums of the series. For
$0<r_1<r_0$ there is $C_G$ with $|[z^i]\psi_G|\le C_G\cdot r_1^{-i}$ for all
$i$. Hence $\gamma(x)\in\wGbar(\Cq)$ for $x\in D_0$.
\item[(c)] \textup{(Orbit.)} Let $\alpha\in\Cq$ be such that
$x_l:=p^l(\alpha)$ is defined for all $l$, $x_l\to0$ and $x_l\ne0$. There is
$l_0$ with $x_l\in D_0$ for $l\ge l_0$, and for all $j\ge l_0$
\[
  \log(1/|x_j|)=G_q\cdot k^j+u_*,\qquad u_*:=\frac{\log|c|}{k-1},\qquad
  G_q:=k^{-l_0}\bigl(\log(1/|x_{l_0}|)-u_*\bigr)>0.
\]
So there are $g_1,g_2>0$ and $j_0\ge l_0$ with
$g_1 N_j\le\log(1/|x_j|)\le g_2 N_j$ and $|x_j|\le1$ for $j\ge j_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The convergence is \eqref{p10:eq:10.1}. Let $0<|z|<r_0$. Then
$|a_i z^i|<|a_k z^k|$ for $i>k$, so $|A(z)|=|a_k|\cdot|z|^k$. Write
$B(z)=B(0)\prod_\beta(1-z/\beta)$ over the zeros $\beta$ of $B$ with
multiplicity. Since $|z/\beta|<1$, one has $|B(z)|=|B(0)|\ne0$. Hence
$|p(z)|=|c|\cdot|z|^k$, and $|c|\cdot|z|^{k-1}<1$.

(b) Fix $r_1<r_0$. Let $\mathfrak B$ be the algebra of the series
$h=\sum h_i z^i$ over $\Cq$ with $|h|_{r_1}:=\sup_i|h_i|\,r_1^i<\infty$. This
norm is ultrametric, multiplicative on polynomials and submultiplicative on
$\mathfrak B$. For $|x|<r_1$, evaluation $h\mapsto h(x)$ is a ring
homomorphism $\mathfrak B\to\Cq$, since the Cauchy product of two series with
terms tending to $0$ converges to the product. By \eqref{p10:eq:10.1} and
$r_1<\rho_q$, one has $f_i\in\mathfrak B$ with $|f_i|_{r_1}\le B_q$.

The Taylor series of $p$ lies in $\mathfrak B$ with
$|p|_{r_1}=|c|\cdot r_1^k\le r_1$. Indeed $|A|_{r_1}=|a_k|\cdot r_1^k$ since
$r_1<r_A$. Next $1/B=B(0)^{-1}\prod_\beta\sum_m(z/\beta)^m$ has
$|1/B|_{r_1}\le|B(0)|^{-1}$ since $r_1<r_B$, while $|B|_{r_1}=|B(0)|$. So
$|p|_{r_1}\le|c|\cdot r_1^k$. Equality holds because
$|A|_{r_1}\le|p|_{r_1}\cdot|B|_{r_1}$. Finally $|c|\cdot r_1^{k-1}<1$.

Write $p^m=\sum_e\pi_{m,e}z^e$. Then
$|\pi_{m,e}|\,r_1^e\le|p|_{r_1}^m\le(|c|\cdot r_1^k)^m$. The formal series
$f_i\circ p$ has coefficients $\sum_m f_{i,m}\pi_{m,e}$. These sums are
finite, since $\pi_{m,e}=0$ for $e<km$. So
$|f_i\circ p|_{r_1}\le\sup_m|f_{i,m}|\,r_1^m\le B_q$. At a point $x$ with
$|x|<r_1$ the family $f_{i,m}\pi_{m,e}x^e$ ($m\ge0$, $e\ge0$) satisfies
\[
  |f_{i,m}\pi_{m,e}x^e|\le B_q\cdot\Bigl(\frac{|c|\cdot r_1^k}{\rho_q}\Bigr)^m
  \Bigl(\frac{|x|}{r_1}\Bigr)^e,\qquad |c|\cdot r_1^k<r_1<\rho_q,\quad |x|<r_1.
\]
So it tends to $0$ along the filter of cofinite sets. A family tending to $0$
in a complete ultrametric field may be summed in any order. Hence
$(f_i\circ p)(x)=\sum_m f_{i,m}\,p(x)^m=f_i(p(x))$. For rational $p$ the
family is infinite in $e$ for each $m$, and the displayed bound handles this.
The series $\psi_G$ is a polynomial in $z$, $f_i$ and $f_i\circ p$. So
$\psi_G\in\mathfrak B$, and its sum at $x$ is $G(x,f(x),f(p(x)))$. Every
point of $D_0$ lies in such a disc. For $G\in I_{K_0}$ one has $\psi_G=0$,
which gives $\gamma(x)\in\wGbar(\Cq)$.

(c) Since $x_l\to0$ there is $l_0$ with $x_l\in D_0$ for $l\ge l_0$. For
$l\ge l_0$ the number $u_l:=\log(1/|x_l|)$ satisfies
$u_{l+1}=k\cdot u_l-\log|c|$ by (a). That is,
$u_{l+1}-u_*=k\,(u_l-u_*)$. Finally $u_{l_0}>u_*$ because
$|x_{l_0}|<|c|^{-1/(k-1)}$.
\end{proof}

The \emph{$q$-adic basin} of $0$ is the set of $x\in\Cq$ such that $p^l(x)$
is defined for all $l$ and $p^l(x)\to0$. It contains $D_0$ and may be larger.
For $p=c\cdot z^k$ it is the disc $|z|<|c|_q^{-1/(k-1)}$, and for $p=z^d$ it
is the open unit disc. So the analytic scale at $q$ is exactly
$N_j=k^j$. The absolute value $|c|_q$ enters only through an additive
constant and through the size of $D_0$. The arithmetic scale $d^j$, which
governs the height and the denominators of $x_j$, is global and unchanged.

\subsubsection{Values, nondegeneracy, auxiliary polynomials}\label{p10:sec:10.1.2}
At the complex place the values of the tower along the orbit are given by
meromorphic continuation in a domain $\Omega$. At $q$ this is replaced by a
condition on a chosen sequence of points.

\emph{The point.} Let $\alpha\in\Qbar\subset\Cq$ be such that
$x_l:=p^l(\alpha)$ is defined for all $l\ge0$, $x_l\to0$ in $\Cq$ and
$x_l\ne0$. Put $K:=K_0(\alpha)\subset\Cq$, with ring of integers $\wOk$. Let
$l_0$, $G_q$, $g_1$, $g_2$, $j_0$ be as in Lemma~\ref{p10:lem:10.1}(c), and
$u_l$, $v_l$ as in Lemma~\ref{p1:lem:1.1}(b).

\begin{definition}[(V)$_q$, values along the orbit]\label{p10:def:V}
A sequence $P_l\in\Cq^{n}$ $(l\ge0)$ satisfies (V)$_q$ if
\begin{enumerate}
\item[(V1)] $P_l=f(x_l)$, the sums of the series, for all $l\ge l_0$;
\item[(V2)] $y_l:=(x_l,P_l,P_{l+1})\in\wGbar(\Cq)$ for all $l\ge0$.
\end{enumerate}
The \emph{values of the tower at $\alpha$} are $f(\alpha):=P_0$.
\end{definition}

The condition (V)$_q$ replaces ($\Omega$) and (ND)(i) of
\S\ref{p1:sec:1.3} and \S\ref{p1:sec:1.6}. It holds in the following cases,
and in general only under a hypothesis.
\begin{itemize}
\item If $\alpha\in D_0$, then (V)$_q$ holds with $P_l=f(x_l)$ for all $l$,
and no other values satisfy (V1) with $l_0=0$
(Lemma~\ref{p10:lem:10.1}(a),(b)). This is the only case in which (V)$_q$ is
automatic.
\item Consider a rational transport $R_i=W_i\,Q_i(z;Y)-P_i(z;Y)$. Root towers,
polynomial and rational transports, mixed towers and M\"obius fibers are of
this kind. Let $\alpha$ lie in the $q$-adic basin outside $D_0$. The values
are computed backwards, $P_l:=(P_i/Q_i)(x_l;P_{l+1})$ for
$l=l_0-1,\dots,0$, provided $Q_i(x_l;P_{l+1})\ne0$ for every $i$ and every
$l<l_0$. This makes all values finite. The nonvanishing is a hypothesis. It
is not automatic, because there may be poles on the orbit. When it holds,
(V)$_q$ holds with these values and with no others for the same $l_0$.
Indeed, the set $\wcZ\cap\{\prod_iQ_i\ne0\}$ is the graph of $W=P/Q$ over the
open set $\{\prod_iQ_i\ne0\}$ of the $(z,Y)$-space. It is irreducible of
dimension $n+1$. It contains the germ, because $Q_i(z;f\circ p)\ne0$ as a series
by Lemma~\ref{p1:lem:1.2}(a). So it is contained in $\wGbar$, the Zariski
closure of the germ. Hence the points $y_l$ so computed lie in $\wGbar(\Cq)$.
Conversely, (V2) with $Q_i(x_l;P_{l+1})\ne0$ forces $W=P/Q$. For polynomial
transports ($Q_i=1$) the condition is empty, and (V)$_q$ holds at every
$\alpha$ of the $q$-adic basin with $x_l\ne0$.
\item For forward towers $F(p(z))=\Psi(z;F(z))$ the values propagate
forwards, $P_{l+1}=\Psi(x_l;P_l)$, and (V1) determines nothing backwards. For
implicit correspondences several points $y_l$ may lie over $(x_l,P_{l+1})$.
In both cases, outside $D_0$, (V)$_q$ is a hypothesis. The theorem below holds
for every choice of values satisfying (V)$_q$ and (ND)$_q$.
\end{itemize}

\begin{definition}[(ND)$_q$, nondegenerate orbit]\label{p10:def:NDq}
For every $l\ge0$: $\wcJ(y_l)\ne0$ in $\Cq$, and $c_b(y_l)\ne0$ for every block
$b$.
\end{definition}

The condition (ND$_0$) does not depend on the place, and it is needed at $q$
exactly as at the complex place. By Lemma~\ref{p10:lem:10.15} below, for a
polynomial $\Psi$ over $K_0$ one has
$|\Psi(y_l)|_q=|c_\psi|_q\cdot|x_l|_q^{m_\psi}$ for large $l$, where
$c_\psi z^{m_\psi}$ is the first term of the series $\Psi(\gamma(z))$. So
the $q$-adic Jacobian and the $q$-adic values of the $c_b$ along the orbit are
bounded below if and only if $\wcJ(y_\infty)\ne0$ and $c_b(y_\infty)\ne0$. This
is (ND$_0$), a condition on numbers of $K_0$. With (ND$_0$) the radius of the
branches is $\exp(-C(j+1))$, and without it $\exp(-C k^j)$
(Lemma~\ref{p10:lem:10.17}). The unit exponent $\upsp$ is therefore the same
as at the complex place. What is easier at $q$ is (ND)$_q$ itself. For the
towers of $W$, of the jets of $G$, and of the M\"obius fiber $K$ with its
jets, (ND)$_q$ holds at every algebraic $\alpha$ with $0<|\alpha|_q<1$
(Lemmas~\ref{p10:lem:10.26} and~\ref{p10:lem:10.29}).

\begin{definition}[(AUX$_a$)$_q$]\label{p10:def:AUXq}
Let $1\le a\le n+1$. There are $c_0,C_L,C_9>0$ and $\ell_0$ such that for every
$\ell\ge\ell_0$ there is $Q^{(\ell)}\in\Z[z,Y]\setminus\{0\}$ of total degree
at most $\ell$ with $\log\|Q^{(\ell)}\|_1\le C_9\ell^a$ and, for every
$j\ge j_0$ with $C_9\ell^a\le N_j$,
\[
  \exp(-C_L\ell^{n+1}N_j)\le|Q^{(\ell)}(x_j,P_j)|_q\le\exp(-c_0\ell^{n+1}N_j).
\]
\end{definition}

This is (AUX$_a$) of \S\ref{p1:sec:1.7} with $|\cdot|_q$ in place of the
complex absolute value. The property (AUX$_{n+1}$)$_q$ always holds
(Proposition~\ref{p10:prop:10.21}).

With these definitions in place, the Main Theorem at $q$ is
Theorem~\ref{p10:thm:10.2}, stated in \S\ref{p1:sec:statements}. Since
$\upsilon_{p,1}\le\upsp$, the inequality \eqref{p10:eq:10.2} at $r=1$
implies the hypothesis of part (b). The proof of part (a) uses part (b) for
the case of transcendence degree $0$. The inequality \eqref{p10:eq:10.2} is
the inequality \eqref{p6:eq:6.1} of Theorem~\ref{p6:thm:main}, with the same
$\rhof$, $\rhol$, $\lamp$ and $\upsp$. Parts (c) and (d) give the same
exponents $a$ as Theorems~\ref{p4:thm:4.3} and~\ref{p4:thm:4.9}. So the
inequality at $q$ is the complex inequality. The proof of
Theorem~\ref{p10:thm:10.2} is given in \S\ref{p10:sec:10.7.4}, after the
preparations of \S\S\ref{p10:sec:10.2}--\ref{p10:sec:10.8}.

\subsection{The interface theorem at \texorpdfstring{$q$}{q}}\label{p10:sec:10.2}
As at the complex place, the proof separates a statement about one level from
the construction of the levels. The statement of this subsection concerns one
level. It contains no tower, no transformation and no index $j$. It is the
analog of the interface theorem at the complex place,
Theorem~\ref{p2:thm:interface}, with a Tate algebra in place of the
polydisc.

\begin{definition}[Fixed data and $q$-adic level datum]\label{p10:def:D}
The \emph{fixed data} $\wKq$ are: integers $n\ge2$ and $1\le s\le n-1$; the
prime $q$; a number field $K\subset\Cq$ with ring of integers $\wOk$; a point
$\theta\in\Cq^s$ with $|\theta|\le1$ whose coordinates are algebraically
independent over $\Q$; variables $T=(T_1,\dots,T_s)$; positive constants
$\ell_0$ (an integer), $c_0$, $C_L$, $C_f\ge1$, $C_\mu$, $C_3\ge1$, $C_3'$,
$C_0'$, $C_h$.

A \emph{$q$-adic level datum} consists of real numbers $N,B,\varpi,U\ge1$, a
radius $R\in|\Cq^\times|$ with $R\le1$, an integer $D\ge\ell_0$, and the
following.
\begin{enumerate}
\item[(D1)$_q$] \emph{Tate algebra, field, ring.}
$\wOq:=\Cq\langle(T-\theta)/\varpi_R\rangle$ with $|\varpi_R|=R$ is the
algebra of the series $\sum c_\nu(T-\theta)^\nu$ with
$|c_\nu|R^{|\nu|}\to0$, with its Gauss norm $\|\cdot\|_R$. For a complete
field $E\supseteq\Cq$ put $\Delta_R(E):=\{\mathrm p\in E^s:|\mathrm
p-\theta|\le R\}$. $\wLL\subset\operatorname{Frac}\wOq$ is a subfield containing
$\Q(T)$ and $K$, with $\mu:=[\wLL:\Q(T)]\le C_\mu B$. $\wfA\subset\wLL\cap\wOq$ is
a subring containing $\Z[T]$ and $\wOk$, integral over $\Z[T]$.
\item[(D2)$_q$] \emph{Branch.} $\wcP=(\wcP_1,\dots,\wcP_n)\in\wOq^{n}$,
$P:=\wcP(\theta)$, $|P_i|\le C_f$, $\|\wcP_i-P_i\|_R\le1$. Moreover
$\wcP_i=\mathfrak n_i/\mathfrak d_i$ with $\mathfrak n_i,\mathfrak d_i\in\wfA$
and $\mathfrak d_i$ a unit of $\wOq$.
\item[(D3)$_q$] \emph{Base point.} $x\in K$, $0<|x|_q\le1$,
$h(x)\le C_h\varpi U$.
\item[(D4)$_q$] \emph{Auxiliary polynomials.} For $\ell_0\le\ell\le D$:
$Q^{(\ell)}\in\Z[z,Y]\setminus\{0\}$ of total degree at most $\ell$, with
$\log\|Q^{(\ell)}\|_1\le\ell N/2$ and
$\exp(-C_L\ell^{n+1}N)\le|Q^{(\ell)}(x,P)|_q\le\exp(-c_0\ell^{n+1}N)$.
\item[(D5)$_q$] \emph{Archimedean sizes of the ring.} Put
$\wph^{(\ell)}:=Q^{(\ell)}(x,\wcP)\in\wOq$ and
$\bar M_\ell:=\lceil C_3\ell\varpi\rceil$. There is $\mathfrak c^{(\ell)}\in\wfA$,
a unit of $\wOq$, such that $g^{(\ell)}:=\mathfrak c^{(\ell)}\wph^{(\ell)}\in\wfA$
and
$\log|\chi(g^{(\ell)})|_\infty\le\bar M_\ell\,(U+\log^+|\chi(T)|_\infty)$ for
every ring homomorphism $\chi:\wfA\to\C$. Here
$|\chi(T)|_\infty=\max_l|\chi(T_l)|_\infty$.
\item[(D6)$_q$] \emph{Heights.} For every $\mathrm p\in\Delta_R(\Cq)$ with
coordinates in $\Qbar$:
$h(\wcP_i(\mathrm p))\le C_3'\varpi\,(U+\sum_lh(\mathrm p_l))$.
\item[(D7)$_q$] \emph{Scales.} $N\ge\log C_f$, $N\le\varpi U$,
$\log(1/R)\le C_0'U$ and $\log(1/R)\le C_0'N$.
\end{enumerate}
\end{definition}

\begin{theorem}[Interface theorem at $q$]\label{p10:thm:10.3}
There is $C_*$ depending only on $\wKq$ such that every $q$-adic level datum
satisfies
\begin{equation}\label{p10:eq:10.3}
  D^{n+1} N\le C_*\,(D\varpi)^{s+1}BU.
\end{equation}
\end{theorem}

The case $s=0$ is a Liouville estimate. It is needed for the step of
transcendence degree $0$.

\begin{proposition}[The case $s=0$]\label{p10:prop:10.4}
Let $x\in K\subset\Cq$ with $h(x)\le C_h\varpi U^\circ$, where
$U^\circ\ge1$. Let $P\in\Qbar^{n}\subset\Cq^{n}$ with
$[K(P):\Q]\le C_\mu B$ and $h(P_i)\le C_3'\varpi U^\circ$. Let
$Q\in\Z[z,Y]\setminus\{0\}$ have degree at most $D$, with
$\log\|Q\|_1\le DN/2$ and $0<|Q(x,P)|_q\le\exp(-c_0D^{n+1}N)$. Assume
$N\le\varpi U^\circ$. Then $c_0D^{n+1}N\le C\,BD\varpi U^\circ$ with
$C=C_\mu(1+C_h+(n+1)C_3')$.
\end{proposition}

\begin{proof}
The number $\beta:=Q(x,P)$ lies in $K(P)^\times$. At every place $w$ of
$K(P)$ one has
$|\beta|_w\le\|Q\|_1^{\varepsilon_w}\max(1,|x|_w)^D\prod_i\max(1,|P_i|_w)^D$,
with $\varepsilon_w=1$ at the archimedean places and $0$ at the others. This
global estimate is the one of \S\ref{p2:sec:2.1}. With $N\le\varpi U^\circ$ it
gives
\[
  h(\beta)\le\log\|Q\|_1+D\,h(x)+D\sum_ih(P_i)\le D\varpi U^\circ(1+C_h+(n+1)C_3').
\]
Liouville's inequality at the place of $K(P)$ given by $K(P)\subset\Cq$ gives
$\log|\beta|_q\ge-[K(P):\Q]\,h(\beta)$. Together with the upper bound for
$|\beta|_q$ this is the claim.
\end{proof}

The inequality \eqref{p10:eq:10.3} is the inequality \eqref{p2:eq:2.1} of the
complex interface theorem. The datum differs from (D1)--(D7) of
Definition~\ref{p2:def:D} in three ways. The polydisc and the germs are
replaced by the Tate algebra. Condition (D5)$_q$ keeps the
\emph{archimedean} sizes of the complex homomorphisms of the abstract ring,
because they bound the degrees and heights of norms. It has no sup-norm bound
for $\mathfrak c^{(\ell)}$, since such a bound holds automatically by
\eqref{p10:eq:10.4} below. The condition $|\theta|\le1$ is a normalization.
The number field $K$ is arbitrary in the statement. In the application
$K=K_0(\alpha)$.

\subsubsection{First consequences of the datum}\label{p10:sec:10.2.1}
Two facts about the ring $\wfA$ are used repeatedly. Its elements have Gauss
norm at most $1$, and each $g^{(\ell)}$ satisfies a monic equation with
controlled coefficients.

\begin{lemma}\label{p10:lem:ring}
\begin{enumerate}
\item[(i)] Every $h\in\wfA$ satisfies
\begin{equation}\label{p10:eq:10.4}
  \|h\|_R\le1.
\end{equation}
\item[(ii)] For $\ell_0\le\ell\le D$, the characteristic polynomial of
$g=g^{(\ell)}$ in $\wLL/\Q(T)$ is
\begin{equation}\label{p10:eq:10.5}
  X^\mu+\sum_{\kappa}c_\kappa(T)X^{\mu-\kappa},\qquad c_\kappa\in\Z[T],\quad
  \deg c_\kappa\le\kappa\bar M_\ell.
\end{equation}
\item[(iii)] Consequently, for every ring homomorphism $\varrho$ of $\wfA$
into a field and every valuation $v'$ of that field which is $\ge0$ on $\Z$,
\[
  v'(\varrho(g))\ge-\bar M_\ell\sum_l\max(0,-v'(\varrho(T_l))).
\]
For every ring homomorphism $\varepsilon:\wfA\to\Omega'$ into a field with an
ultrametric absolute value extending a $q'$-adic or the trivial absolute value
on $\Q$, one has $|\varepsilon(g)|\le\max(1,|\varepsilon(T)|)^{\bar M_\ell}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The element $h$ satisfies $h^m+\sum_{i\ge1}a_i(T)h^{m-i}=0$ with
$a_i\in\Z[T]$. One has $\|a_i(T)\|_R\le1$, because
$|T|\le\max(|\theta|,R)\le1$ on $\Delta_R$. The Gauss norm is
multiplicative, so $\|h\|^m\le\max_i\|h\|^{m-i}$, which gives $\|h\|\le1$.

(ii) The minimal polynomial $X^e+\sum b_i(T)X^{e-i}$ of $g$ over $\Q(T)$ has
$b_i\in\Z[T]$, since $g$ is integral over the normal ring $\Z[T]$. Let
$t\in\C^s$. Every root of $X^e+\sum b_i(t)X^{e-i}$ is $\chi(g)$ for a ring
homomorphism $\chi:\Z[T][g]\to\C$ with $\chi(T)=t$, because
$\Z[T][g]=\Z[T][X]/(\text{minimal polynomial})$ and the polynomial is monic.
This $\chi$ extends to $\wfA$: by lying-over for the integral extension
$\wfA\supseteq\Z[T][g]$ \cite[Tag~00GQ]{Stacks} there is a prime $\mathfrak P$
of $\wfA$ over $\ker\chi$. The field $\operatorname{Frac}(\wfA/\mathfrak P)$ is
algebraic over $\operatorname{Frac}(\Z[T][g]/\ker\chi)\subset\C$, so $\chi$
extends to an embedding $\wfA/\mathfrak P\to\C$, since $\C$ is algebraically
closed. By (D5)$_q$, $|\chi(g)|_\infty$
is at most $\exp(\bar M_\ell(U+\log^+|t|_\infty))$. So
$|b_i(t)|_\infty\le2^e\exp(i\bar M_\ell(U+\log^+|t|_\infty))$ for all $t$,
and hence $\deg b_i\le i\bar M_\ell$. The characteristic polynomial is a power
of the minimal one.

(iii) The element $\varrho(g)$ is a root of
$X^\mu+\sum c_\kappa(\varrho T)X^{\mu-\kappa}$. So
$v'(\varrho(g))\ge\min_\kappa v'(c_\kappa(\varrho T))/\kappa$. Since
$c_\kappa$ has integer coefficients and degree at most $\kappa\bar M_\ell$,
one has
\[
v'(c_\kappa(\varrho T))\ge-\kappa\bar M_\ell\max_l\max(0,-v'(\varrho T_l)).
\]
The same argument applies with absolute values.
\end{proof}

\begin{lemma}[Analytic consequences]\label{p10:lem:10.5}
Let $\ell_0\le\ell\le D$, let $E\supseteq\Cq$ be complete and algebraically
closed, and let $\mathrm p\in\Delta_R(E)$.
\begin{enumerate}
\item[(a)] $\|\wph^{(\ell)}\|_R\le C_f^\ell$, and
$|Q^{(\ell)}(x,Y)-Q^{(\ell)}(x,Y')|\le C_f^\ell|Y-Y'|$ for
$|Y|,|Y'|\le C_f$.
\item[(b)] $|\wph^{(\ell)}(\mathrm p)-\wph^{(\ell)}(\theta)|\le C_f^\ell|\mathrm
p-\theta|/R$, and $|\wcP(\mathrm p)-P|\le|\mathrm p-\theta|/R$.
\item[(c)] Put $C_L':=C_L+C_0'+2$. If $|\mathrm
p-\theta|\le\exp(-C_L'\ell^{n+1}N)$, then $\mathrm p\in\Delta_R$ and
$\wph^{(\ell)}(\mathrm p)\ne0$.
\item[(d)] Put $C_L'':=C_L+2$. If $|Y-P|\le\exp(-C_L''\ell^{n+1}N)$, then
$Q^{(\ell)}(x,Y)\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The polynomial $Q^{(\ell)}$ has integer coefficients, $|x|\le1$ and
$\|\wcP_i\|_R\le\max(|P_i|,1)\le C_f$. A polynomial $\Psi$ over $\Z$ of degree
at most $\ell$ satisfies
$\Psi(u)-\Psi(u')=\sum_i(u_i-u_i')\Psi_i(u,u')$ with $\Psi_i$ over $\Z$ of
degree at most $\ell-1$.

(b) For $h\in\wOq$ write
$h-h(\theta)=\sum_{\nu\ne0}c_\nu(T-\theta)^\nu$. Then
$|c_\nu|R^{|\nu|}\le\|h-h(\theta)\|_R$, so
$|h(\mathrm p)-h(\theta)|\le\|h-h(\theta)\|_R\,|\mathrm p-\theta|/R$.
Moreover $\|\wph^{(\ell)}-\wph^{(\ell)}(\theta)\|_R\le C_f^\ell$ and
$\|\wcP_i-P_i\|_R\le1$.

(c) First $\exp(-C_L'\ell^{n+1}N)\le\exp(-C_0'N)\le R$. By (b), (D4)$_q$ and
(D7)$_q$,
\[
  |\wph(\mathrm p)-\wph(\theta)|\le\exp(\ell N+C_0'N-C_L'\ell^{n+1}N)
  <\exp(-C_L\ell^{n+1}N)\le|\wph(\theta)|.
\]

(d) By (a),
$|Q^{(\ell)}(x,Y)-Q^{(\ell)}(x,P)|\le\exp(\ell N-C_L''\ell^{n+1}N)<\exp(-C_L\ell^{n+1}N)$.
\end{proof}

\subsection{Ultrametric tools}\label{p10:sec:10.3}
At the complex place the chain of cuts rests on Jensen's formula and on
Lelong's theory of positive currents. At $q$ these are replaced by three
tools. Generic points over a complete field turn Gauss norms into absolute
values. The Newton polygon gives Jensen's formula in one variable. Finiteness
over a generic linear form transports that formula to curves. This
subsection contains neither the level datum nor any of the quantities $N$,
$U$, $R$ of the datum. It concerns complete fields, Tate algebras and smooth
affine curves. The fields $E^\sharp$, $E^\flat$ below are complete and
algebraically closed. For $r\in|E^\times|$ the letter $\varpi_r$ denotes an
element of absolute value $r$. In Lemmas~\ref{p10:lem:10.7}
and~\ref{p10:lem:10.8} and in the proof of Proposition~\ref{p10:prop:10.13}
the letter $U$ denotes a matrix with generic entries, not the unit of the
datum. In this subsection $\Omega$ denotes a field, and $k_E$ the residue
field of a valued field $E$.

\subsubsection*{Generic elements}
Fix a complete algebraically closed field $\Omega\supseteq\Cq$ whose residue
field has infinite transcendence degree over $k_{\Cq}$. For instance, take the
completed algebraic closure of $\Cq(u_1,u_2,\dots)$ with the Gauss norm. All
fields below are complete subfields of $\Omega$, and $O_\Omega$ is the ring of
integers of $\Omega$. For a field $E$, a finite family $\xi\subset O_\Omega$
is \emph{generic over $E$} if the residues $\tilde\xi$ are algebraically
independent over $k_E$. We use four properties of this notion.
\begin{enumerate}
\item[(G1)] If $\xi$ is generic over $E$ and $h\in E\langle X\rangle$ (for
instance $h\in E[X]$), then $|h(\xi)|=\|h\|$, the Gauss norm. Indeed, scale
to $\|h\|=1$. Then the reduction $\tilde h\in k_E[X]$ is nonzero, and
$\tilde h(\tilde\xi)\ne0$. So $|h(\varpi_r\xi)|=\|h\|_r$ for
$h\in E\langle X/\varpi_r\rangle$. For a linear form,
$|\sum_l\xi_lx_l|=\max_l|x_l|$ whenever $x\in E^m$.
\item[(G2)] If $\xi$ is generic over $E$, it is generic over the completed
algebraic closure $\hat E^a$ of $E$ in $\Omega$, whose residue field is
algebraic over $k_E$.
\item[(G3)] $(\xi,\eta)$ is generic over $E$ if and only if $\xi$ is generic
over $E$ and $\eta$ is generic over the closure of $E(\xi)$. By (G1), the
residue field of that closure is the algebraic closure of $k_E(\tilde\xi)$.
So the condition that $\tilde\eta$ be algebraically independent over it is the
same as the condition that $\tilde\eta$ be algebraically independent over
$k_E(\tilde\xi)$.
\item[(G4)] (i) If the entries of $U\in M_m(O_\Omega)$ are generic over $E$,
then $|\det U|=1$ and the entries of $U^{-1}$ are generic over $E$. They
generate $k_E(\tilde U)$, a field of transcendence degree $m^2$.
(ii) The image of a generic vector under a matrix over $O_E$ with surjective
reduction is generic over $E$, since linearly independent linear forms in
independent transcendentals are independent.
(iii) Let $c\in M_{k\times s}(O_\Omega)$, $\gamma\in O_\Omega$ and
$B\in M_k(O_\Omega)$ be jointly generic over $E$, and let $b_k$ be the last
column of $B$. Then $(Bc,\gamma b_k)$ is generic over $E$.
\end{enumerate}

\begin{proof}[Proof of \textup{(G4)(iii)}]
Let $F=k_E(\tilde B\tilde c,\tilde\gamma\tilde b_k)$. Then
$F(\tilde B)=k_E(\tilde c,\tilde\gamma,\tilde B)$ has transcendence degree
$ks+1+k^2$ over $k_E$. Also $F(\tilde B)=F(\tilde\gamma,\text{the columns of
}\tilde B\text{ other than }\tilde b_k)$, because
$\tilde b_k=\tilde\gamma^{-1}\cdot\tilde\gamma\tilde b_k$. So $F(\tilde B)$
has transcendence degree at most $1+k^2-k$ over $F$. Hence $F$ has
transcendence degree at least $ks+k$ over $k_E$, which is the number of its
generators.
\end{proof}

\subsubsection*{One variable}
Let $E$ be complete and algebraically closed, $r\in|E^\times|$, and
$h=\sum h_m\lambda^m\in E\langle\lambda/\varpi_r\rangle\setminus\{0\}$. The
algebra $E\langle\lambda/\varpi_r\rangle$ is a principal ideal domain. It is
isomorphic to the Tate algebra $E\langle\xi\rangle$ with $\xi=\lambda/\varpi_r$,
which is a Euclidean domain by Weierstrass division \cite[Theorem~5.2.1/2]{BGR84}. Let
$\lambda_1,\dots,\lambda_N$ be the zeros of $h$ in $|\lambda|\le r$, with
multiplicity. By Weierstrass preparation \cite[Theorem~5.2.2/1]{BGR84},
$h=u\prod_i(\lambda-\lambda_i)$ with $u$ a unit of the algebra. A unit has no
zero on the disc, so its constant term strictly dominates its Gauss norm, and
$|u(\lambda)|=\|u\|_r$ for all $|\lambda|\le r$. Since $|\lambda_i|\le r$, one
has $\|\lambda-\lambda_i\|_r=r$. The Gauss norm is multiplicative, so
$\|h\|_r=\|u\|_r\,r^N$ and, if $h(0)\neq0$,
$|h(0)|=\|u\|_r\prod_i|\lambda_i|$. This is the Newton polygon. Hence, if
$h(0)\ne0$,
\begin{equation}\label{p10:eq:10.7}
  \sum_i\log(r/|\lambda_i|)=\log\|h\|_r-\log|h(0)|.
\end{equation}
This is Jensen's formula for the disc $|\lambda|\le r$.

\subsubsection*{Curve algebras}
To pass from one variable to the cycles of the chain one needs Jensen's formula
on a curve. The curve is made finite over a generic line, and the norm down to
that line reduces the formula to \eqref{p10:eq:10.7}.

\emph{Setting.} Let $E\subset E^\sharp$ be complete and algebraically closed.
Let $C$ be an affine scheme of finite type over $E$, of pure dimension $1$,
with all local rings regular. So $C$ is a smooth affine curve, possibly
disconnected. Let $x=(x_1,\dots,x_s):C\to\mathbb A^s_E$ be a finite morphism.
For $r\in|E^\times|$ put
\[
  \wcA_r(E^\sharp):=E^\sharp[C]\otimes_{E^\sharp[x]}E^\sharp\langle x/\varpi_r\rangle,
\]
a finite $E^\sharp\langle x/\varpi_r\rangle$-algebra. Here
$E^\sharp[C]:=E[C]\otimes_EE^\sharp$.

\begin{lemma}[Structure]\label{p10:lem:10.6}
\begin{enumerate}
\item[(a)] The maximal ideals of $\wcA_r(E^\sharp)$ are the kernels of the
evaluations at the points $y\in C(E^\sharp)$ with $|x(y)|\le r$. Their residue
field is $E^\sharp$.
\item[(b)] The local ring at $y$ is a discrete valuation ring. The map from the
local ring of $C_{E^\sharp}$ at $y$ is flat and sends a uniformizer to a
uniformizer. So the order $\ord_y$ of a function of $E^\sharp[C]$ is the same
in both rings.
\item[(c)] $\wcA_r(E^\sharp)$ is a finite product of Dedekind domains, none of
them a field.
\item[(d)] For $E^\sharp\subset E^\flat$ one has
$\wcA_r(E^\flat)=\wcA_r(E^\sharp)\otimes_{E^\sharp\langle x/\varpi_r\rangle}
E^\flat\langle x/\varpi_r\rangle$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\wcT=E^\sharp\langle x/\varpi_r\rangle$ and $\wcA=\wcA_r(E^\sharp)$. The
ring $\wcT$ is noetherian \cite[\S5.2.6, Theorem~1]{BGR84}. Every maximal ideal of $\wcT$ is $(x-\mathrm p)$ with
$\mathrm p\in\Delta$, with residue field $E^\sharp$, and
$\wcT/(x-\mathrm p)^m=E^\sharp[x]/(x-\mathrm p)^m$
\cite[Corollary~6.1.2/3 and Theorem~5.2.1/2]{BGR84}. Hence the completions of $E^\sharp[x]$ and of
$\wcT$ at $\mathrm p$ agree, and $E^\sharp[x]\to\wcT$ is flat. Here one uses
that a local homomorphism $A\to B$ of noetherian local rings with
$\hat A\to\hat B$ an isomorphism is flat. Indeed, $A\to\hat A\cong\hat B$ is
flat, and $B\to\hat B$ is faithfully flat. Since the composite $A\to B\to\hat B$
is flat and $B\to\hat B$ is faithfully flat, $A\to B$ is flat
\cite[Theorem~8.8]{Matsumura86}, \cite[Tag~0C4G]{Stacks}.

(a) The ring $\wcA$ is finite over $\wcT$. So a maximal ideal has residue field
finite over $E^\sharp$, hence equal to $E^\sharp$. A homomorphism
$\wcA\to E^\sharp$ is a pair $(y,\mathrm p)$ with $\mathrm p=x(y)\in\Delta$.

(b) Let $\mathfrak m_y\subset E^\sharp[C]$ be the ideal of $y$. Then
$\wcA/\mathfrak m_y\wcA=E^\sharp\otimes_{E^\sharp[x]}\wcT=\wcT/(x-x(y))=E^\sharp$.
So the maximal ideal of $\wcA$ at $y$ is $\mathfrak m_y\wcA$. In the local ring
it is generated by a uniformizer $u$ of $C$ at $y$. The map
$E^\sharp[C]\to\wcA$ is flat, by base change. So the local homomorphism is
faithfully flat and injective, and $u$ is not nilpotent. A noetherian local
ring with principal nonnilpotent maximal ideal is a discrete valuation ring.
Indeed, by Krull's intersection theorem every nonzero element is $u^nv$ with
$v$ a unit. A product of two such elements is a unit times a power of $u$,
hence nonzero. So the ring is a domain, and \cite[Tag~00PD]{Stacks} applies.

(c) A noetherian ring whose localizations at all maximal ideals are discrete
valuation rings is a finite product of Dedekind domains that are not fields
\cite[Tags~030C and~00PD]{Stacks}.

(d) This is associativity of the tensor product.
\end{proof}

\begin{lemma}[Finiteness over a generic line]\label{p10:lem:10.7}
Let $U\in M_s(O_\Omega)$ have entries jointly generic over $E$. Let $c$ be its
first row, $G:=\sum_lc_lx_l$, and let $E^\sharp$ contain $E$ and the entries
of $U$. Then $\wcA_r(E^\sharp)$ is a finite module over
$E^\sharp\langle G/\varpi_r\rangle\subset E^\sharp\langle x/\varpi_r\rangle$.
\end{lemma}

\begin{proof}
Replace $x$ by $x/\varpi_r$. So $r=1$. By (G4)(i) the columns
$a_1,\dots,a_s$ of $U^{-1}$ are jointly generic over $E$, and
$u_i\cdot a_j=\delta_{ij}$ for the rows $u_i$ of $U$. For
$2\le m\le s+1$ let $F_m$ be the completed algebraic closure of
$E(a_m,\dots,a_s)$, with $F_{s+1}=E$. For a field $F'\supseteq F_m$ let
$R_m(F')\subset F'\langle x\rangle$ be the subring of the series invariant
under the translations $x\mapsto x+\lambda a_i$, $i\ge m$. The module
$O^s/(Oa_m+\dots+Oa_s)$ is free of rank $m-1$ over $O_{F_m}$, and $R_m(F')$
is the Tate algebra over $F'$ in the $m-1$ coordinates dual to a basis of it.

We prove by descending induction on $m$ the claim
\begin{center}
$(\mathrm P_m)$: \emph{$\wcA_1(F')$ is finite over $R_m(F')$ for every
$F'\supseteq F_m$.}
\end{center}
The claim $(\mathrm P_{s+1})$ holds, since $R_{s+1}(F')=F'\langle x\rangle$.
Assume $(\mathrm P_m)$ with $m\ge3$. The ring $R_m(F_m)$ has dimension at least
$m-1\ge2$, as the chain of primes generated by $0$, $1$, $2$ coordinates
shows. The ring $\wcA_1(F_m)$ has dimension $1$ by
Lemma~\ref{p10:lem:10.6}(c). A finite injective ring homomorphism preserves
dimension. So there is $h\in R_m(F_m)$ with $\|h\|=1$ and $h=0$ in
$\wcA_1(F_m)$. Then $h=0$ in $\wcA_1(F')$ for $F'\supseteq F_m$, by
Lemma~\ref{p10:lem:10.6}(d). Let $\bar a$ be the image of $a_{m-1}$ in the
quotient lattice. It is generic over $F_m$, by (G3) and (G4)(ii). Take
coordinates $z'$ on the quotient lattice over $O_{F_{m-1}}$ dual to a basis
whose last vector is $\bar a$. Let $\tilde h$ have degree $\delta$ with top
form $\tilde h_\delta$. The coefficient of $z_{m-1}'^{\,\delta}$ in the
reduction of $h$ is $\tilde h_\delta(\tilde{\bar a})\ne0$. So $h$ is
distinguished of order $\delta$ in $z'_{m-1}$. By Weierstrass division
\cite[Theorem~5.2.1/2]{BGR84}, $R_m(F')/(h)$ is finite over the Tate algebra in the
other coordinates, which is $R_{m-1}(F')$, for $F'\supseteq F_{m-1}$. With
$(\mathrm P_m)$ this gives $(\mathrm P_{m-1})$.

Finally $R_2(F')=F'\langle\zeta\rangle$, where $\zeta$ is a linear form over
$O$ with unimodular coefficients vanishing on $a_2,\dots,a_s$. So $\zeta$ is
a unit multiple of $u_1\cdot x=G$.
\end{proof}

\begin{lemma}[Jensen's formula on a curve]\label{p10:lem:10.8}
In the setting of Lemma~\ref{p10:lem:10.7}, let $\varepsilon\in\wcA_r(E)$ be
an idempotent, $\wcB:=\varepsilon\wcA_r(E^\sharp)$, and
$F\in E\langle x/\varpi_r\rangle$ with nonzero image in every factor of
$\wcB$ and $F(y)\ne0$ at the points $y$ with $G(y)=0$. Write ``$y\in\wcB$''
for the points $y\in C(E^\sharp)$ with $|x(y)|\le r$ and $\varepsilon(y)=1$.
Then $\wcB$ is free of finite rank over $\wcT_1:=E^\sharp\langle
G/\varpi_r\rangle$. The zeros of $F$ in $\wcB$ lie in $C(E)$ and satisfy
$|G(y)|=|x(y)|$. With $N(F):=\det(F\mid\wcB)\in\wcT_1$,
\begin{equation}\label{p10:eq:10.8}
  \sum_{y\in\wcB,\,F(y)=0}\ord_y(F)\log(r/|x(y)|)
  =\log\|N(F)\|_r-\sum_{y\in\wcB,\,G(y)=0}\ord_y(G)\log|F(y)|.
\end{equation}
Moreover, let $\gamma\in O_\Omega$ be generic over $E^\sharp$ and
$E^\flat\ni\gamma$. If the fiber $\{y\in C(E^\flat):G(y)=\varpi_r\gamma\}$ is
reduced, then
$\log\|N(F)\|_r=\sum_{y\in\wcB(E^\flat),\,G(y)=\varpi_r\gamma}\log|F(y)|$.
\end{lemma}

\begin{proof}
The ring $\wcB$ is a direct factor of $\wcA_r(E^\sharp)$, finite over the
principal ideal domain $\wcT_1$ (Lemma~\ref{p10:lem:10.7}). It is
torsion-free, because a factor of $\wcB$ that is a domain and not a field
cannot be finite over a quotient field of $\wcT_1$. So $\wcB$ is free, of rank
$\nu$ say. The element $F$ is a nonzero-divisor. The module
$\wcB/F\wcB=\bigoplus_y\wcB_y/F$ has length $\sum_y\ord_y(F)$, which is finite.
Next $\wcB/F\wcB=\varepsilon\cdot(\wcA_r(E)/F)\otimes_EE^\sharp$, and
$\wcA_r(E)/F$ is finite-dimensional over $E$. So the zeros are $E$-points, and
$|G(y)|=|x(y)|$ by (G1), since $c$ is generic over $E$.

By the elementary divisor theorem over $\wcT_1$, the order of $N(F)$ at
$\lambda_0$ is the length of $\wcB/F\wcB$ at $\lambda_0$. This is
$\sum_{G(y)=\lambda_0}\ord_y(F)$, the residue fields being $E^\sharp$.
Moreover
$N(F)(0)=\det(F\mid\wcB/G\wcB)=\prod_{G(y)=0}F(y)^{\ord_y(G)}\ne0$. Indeed
$\wcB/G\wcB=\bigoplus_y\wcB_y/G$, and $F$ acts on a module of length
$\ord_y(G)$ with the single eigenvalue $F(y)$. Now \eqref{p10:eq:10.8} is
\eqref{p10:eq:10.7} for $h=N(F)$.

For the last statement, $|N(F)(\varpi_r\gamma)|=\|N(F)\|_r$ by (G1). The
number $N(F)(\varpi_r\gamma)$ is the determinant of $F$ on
$\wcB\otimes_{\wcT_1}E^\flat$, where $\lambda\mapsto\varpi_r\gamma$. By
Lemma~\ref{p10:lem:10.6}(d) this module is
$\varepsilon\cdot(E^\flat[C]/(G-\varpi_r\gamma))\otimes E^\flat\langle
x/\varpi_r\rangle=\prod_yE^\flat$ over the points of the reduced fiber with
$|x(y)|\le r$ and $\varepsilon(y)=1$. For finite modules the completed tensor
product is the tensor product.
\end{proof}

\subsection{Chow weights with the unit}\label{p10:sec:10.4}
From now on a $q$-adic level datum is fixed. The chain of cuts of
\S\ref{p2:sec:2.6} measures each cycle by a weight that combines degree and
height. This subsection and the next carry that chain over to $q$. It is
written once, for the abstract datum. The scales of the datum enter at a few
places only. The unit $U$ enters through the weight $\mathfrak t(\kappa)$,
hence also through \eqref{p10:eq:10.9}, the example
$\mathfrak t(\wLL)\le C_s\mu U$ and the display in
Lemma~\ref{p10:lem:10.10}. It enters through (D5)$_q$ in
Lemma~\ref{p10:lem:10.9}(b), through
$|\mathrm{Pt}(\mathfrak M)|\le\delta(\kappa)\le\mathfrak t(\kappa)/U$ in
Lemma~\ref{p10:lem:10.12}(a), and through $\log(1/R)\le C_0'U$ in
Lemma~\ref{p10:lem:10.14}. The gain scale $N$ does not occur in this
subsection or the next.

\emph{Coordinatized fields.} A coordinatized field is a pair
$(\kappa,\varrho)$, where $\kappa$ is a finitely generated field of
transcendence degree $k$ over $\Q$ with $0\le k\le s$, and
$\varrho:\wfA\to\kappa$ is a ring homomorphism with $\kappa$ finite over
$\Q(T)$. Here $T_l:=\varrho(T_l)$. In this subsection and the next, $k$ is this
dimension and not the local degree of $p$. Put
$\bar g^{(\ell)}:=\varrho(g^{(\ell)})$.

\emph{The form $A_\kappa$.} Let $c_0,c_1,\dots,c_k$ be rows of $s$
indeterminates each, $c'=(c_1,\dots,c_k)$, and
$\ell_i:=\sum_lc_{il}T_l\in\kappa(c_0,c')$. The following facts are standard
(Noether normalization by generic linear forms, and the primitive element with
indeterminate coefficients, in characteristic $0$). The forms
$\ell_1,\dots,\ell_k$ are algebraically independent over $\Q(c')$. The field
$\kappa(c')$ is finite over $\mathbb F':=\Q(c')(\ell_1,\dots,\ell_k)$, of
degree $\delta(\kappa)$. The image of $\Q[T][c']$ is integral over
$\Q(c')[\ell_1,\dots,\ell_k]$. Finally
$\Q(c_0,c')(\ell_0,\dots,\ell_k)=\Q(T)(c_0,c')$. With
$\Lambda=(\Lambda_1,\dots,\Lambda_k)$ and $X$ new variables, let
\[
  A_\kappa\in\Z[c_0,c',\Lambda,X]\ \text{be primitive and irreducible, with}\
  A_\kappa(c_0,c';\ell_1,\dots,\ell_k;\ell_0)=0.
\]
Let $T^\sigma$ run over the $\delta_Z:=[\Q(T)(c'):\mathbb F']$ conjugates of
$T$ over $\mathbb F'$. Then
$A_\kappa=a\cdot\prod_\sigma(X-\sum_lc_{0l}T_l^\sigma)$ with
$a=a_\kappa\in\Z[c',\Lambda]$. To see this, clear the denominators of a
polynomial in $(c_0,X)$ over $\mathbb F'$ and apply Gauss's lemma. Put
$f(\kappa):=[\kappa:\Q(T)]$. Then
$\delta(\kappa)=f(\kappa)\delta_Z=f(\kappa)\deg_XA_\kappa$. The \emph{weight}
of $(\kappa,\varrho)$ is
\[
  \mathfrak t(\kappa):=f(\kappa)\bigl(\deg A_\kappa\cdot U+\log M(A_\kappa)\bigr),
\]
where $\deg$ is the total degree in all variables and $M$ the Mahler measure in
all variables. Since $\deg A_\kappa\ge\deg_XA_\kappa$ and $M(A_\kappa)\ge1$,
one has $\delta(\kappa)U\le\mathfrak t(\kappa)$ and $\mathfrak t(\kappa)>0$.

\begin{example}\label{p10:ex:weights}
For $k=s$ and $\kappa=\wLL$, with $\varrho$ the inclusion, the form
$A=\det(c')X-c_0\operatorname{adj}(c')\Lambda$ has degree $s+1$ and bounded
length. So $\mathfrak t(\wLL)\le C_s\mu U$.

For $k=0$ the field $\kappa$ is a number field, and
$A_\kappa=a\prod_\sigma(X-c_0T^\sigma)\in\Z[c_0,X]$ with $a\in\Z$. Jensen's
formula in $X$ and in $c_0$, and Gauss's lemma at the finite places, give
\begin{multline}\label{p10:eq:10.9}
  [\Q(T):\Q]\,h(1:T_1:\dots:T_s)\le\log M(A_\kappa)\le[\Q(T):\Q]\bigl(h(1:T_1:\dots:T_s)+\log(s+1)\bigr),\\
  \text{so}\quad[\kappa:\Q]\Bigl(U+\sum_lh(T_l)\Bigr)\le s\,\mathfrak t(\kappa).
\end{multline}
Indeed, the mean of $\log\max(1,|c_0\cdot x|)$ over the torus is at least
$\log^+\max_l|x_l|$ and at most $\log(1+s\max|x_l|)$. Moreover
$\deg A_\kappa\ge\deg_XA_\kappa=[\Q(T):\Q]$ and $h(T_l)\le h(1:T)$.
\end{example}

\emph{Valuations.} Lemma~\ref{p2:lem:2.7} is used as it stands. It is a
statement about a finite extension of a field with a discrete valuation, and
it contains nothing of the place. It consists of the norm formula
$v_0(Nh)=\sum_{v'\mid v_0}f(v')v'(h)$, and of Gauss's lemma
$\sum_{v'}f(v')\max(0,-v'(\xi))=f'\,(v_0(a_\delta)-\min_mv_0(a_m))$ for an
element $\xi$ with primitive minimal polynomial $\sum a_mX^m$ of degree
$\delta$ over the valuation ring, where $f'$ is the degree of the extension
over the field generated by $\xi$.

The next lemma bounds the norm of $\bar g$ along a generic projection. Its
part (c) is where the finite place is simpler than the complex one.

\begin{lemma}[Norm along the generic projection]\label{p10:lem:10.9}
Let $(\kappa,\varrho)$ have dimension $k\ge1$ (the case $k=s$ included), let
$\ell_0\le\ell\le D$, $\bar M=\bar M_\ell$, $\bar g=\bar g^{(\ell)}\ne0$, and
\[
  S_\kappa:=a_\kappa^{\,s\bar Mf(\kappa)}\cdot N_{\kappa(c')/\mathbb F'}(\bar g),
\]
regarded as a function of $(c',\Lambda)$, with $\Lambda_i$ corresponding to
$\ell_i$.
\begin{enumerate}
\item[(a)] $S_\kappa\in\Z[c',\Lambda]\setminus\{0\}$. For every discrete
valuation $v_0$ of $\mathbb F'$ that is $\ge0$ on $\Z[c',\Lambda]$,
\[
  v_0(S_\kappa)\ge\sum_{v'\mid v_0,\ v'(T_l)\ge0\ \forall l}f(v')\,v'(\bar g),
\]
and every term of the sum is $\ge0$.
\item[(b)] $\deg S_\kappa\cdot U+\log\|S_\kappa\|_1\le C_4\bar M\,\mathfrak
t(\kappa)$.
\item[(c)] \textup{($q$-adic, with no error term.)} Let
$(c^\circ,\lambda^\circ)\in O_\Omega^{ks}\times O_\Omega^k$ have coordinates
algebraically independent over $\Q$. Let
$\varepsilon^{(1)},\dots,\varepsilon^{(m)}$ be distinct field embeddings
$\kappa(c')\to\Omega$ with $c'\mapsto c^\circ$, $\ell\mapsto\lambda^\circ$ and
$|\varepsilon^{(\mu)}(T)|_q\le1$. Then
\[
  \sum_{\mu\le m}\log|\varepsilon^{(\mu)}(\bar g)|_q\ge\log|S_\kappa(c^\circ,\lambda^\circ)|_q.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For each $l$,
$A_\kappa(e_l,c';\Lambda;X)=a\prod_\sigma(X-T_l^\sigma)=\mathrm{cont}_l\cdot(A^{(l)})^{m_l}$,
where $A^{(l)}\in\Z[c',\Lambda][X]$ is the primitive minimal polynomial of
$T_l$ over $\mathbb F'$, $m_l=[\Q(T)(c'):\mathbb F'(T_l)]$ and
$\mathrm{cont}_l\in\Z[c',\Lambda]$. So
$a=\mathrm{cont}_l\cdot(\mathrm{lc}\,A^{(l)})^{m_l}$, and $a\cdot T_l$ is
integral over $\Z[c',\Lambda]$. For the $\delta(\kappa)$ embeddings
$\varepsilon_m$ of $\kappa(c')$ over $\mathbb F'$ in an algebraic closure,
\begin{equation}\label{p10:eq:10.10}
  \prod_m(X-\varepsilon_m(T_l))=\bigl(A_\kappa(e_l,c';\Lambda;X)/a\bigr)^{f(\kappa)}.
\end{equation}

(a) Let $v'\mid v_0$. Then $v'\ge0$ on $\Z$, because $v_0\ge0$ on
$\Z[c',\Lambda]$. By Lemma~\ref{p10:lem:ring}(iii),
$v'(\bar g)\ge-\bar M\sum_l\max(0,-v'(T_l))$. Gauss's lemma for $\xi=T_l$,
with $A^{(l)}$ primitive, gives
\[
  \sum_{v'}f(v')\max(0,-v'(T_l))\le f(\kappa)m_l\,v_0(\mathrm{lc}\,A^{(l)})\le f(\kappa)\,v_0(a).
\]
The first step is an inequality and not an equality. For a valuation $v_0$
centered on a prime of height at least $2$, a primitive polynomial can have all
coefficients of positive valuation. So
\[
  v_0(S_\kappa)=s\bar Mf(\kappa)v_0(a)+\sum_{v'}f(v')v'(\bar g)
  \ge\sum_{v'}f(v')\Bigl[v'(\bar g)+\bar M\sum_l\max(0,-v'(T_l))\Bigr],
\]
and all brackets are $\ge0$. Apply this to the valuations $v_P$ of the primes
$P$ of the factorial ring $\Z[c',\Lambda]$. It gives
$S_\kappa\in\Z[c',\Lambda]$. Finally $S_\kappa\ne0$ since $\bar g\ne0$.

(b) Let $(c^\circ,\lambda^\circ)\in\C^{ks+k}$ with
$a(c^\circ,\lambda^\circ)\ne0$. Let $\mathcal O'$ be the integral closure of
$\Z[c',\Lambda,1/a]$ in the algebraic closure of $\mathbb F'$, let
$\mathrm{sp}:\mathcal O'\to\C$ be a homomorphism above
$(c^\circ,\lambda^\circ)$. It exists: by lying-over for the integral
extension $\mathcal O'\supseteq\Z[c',\Lambda,1/a]$ \cite[Tag~00GQ]{Stacks}
there is a prime $\mathfrak P$ of $\mathcal O'$ over the kernel of the
evaluation at $(c^\circ,\lambda^\circ)$, and $\operatorname{Frac}(\mathcal
O'/\mathfrak P)$ is algebraic over a subfield of $\C$, so it embeds in $\C$
over that subfield. Put
$\chi_m:=\mathrm{sp}\circ\varepsilon_m\circ\varrho:\wfA\to\C$. The norm
$N(\bar g)$ lies in $\Z[c',\Lambda,1/a]$, and its value at
$(c^\circ,\lambda^\circ)$ is $\prod_m\chi_m(g)$. By (D5)$_q$,
$\log|\chi_m(g)|_\infty\le\bar M(U+\sum_l\log^+|\chi_m(T_l)|_\infty)$. By
\eqref{p10:eq:10.10},
\begin{multline*}
  \sum_m\log^+|\chi_m(T_l)|_\infty\\
  =f(\kappa)\bigl(\log M_X(A_\kappa(e_l,c^\circ;\lambda^\circ;X))-\log|a(c^\circ,\lambda^\circ)|_\infty\bigr),
\end{multline*}
where $M_X$ is the Mahler measure in $X$. The powers of $a$ cancel, and
\begin{align*}
  \log|S_\kappa(c^\circ,\lambda^\circ)|_\infty
  &\le\bar M\delta(\kappa)U+\bar Mf(\kappa)\sum_{l\le s}\log M_X(A_\kappa(e_l,c^\circ;\lambda^\circ;\cdot))\\
  &\le\bar M\delta(\kappa)U+s\bar Mf(\kappa)\log\bigl(\|A_\kappa\|_1\max(1,|c^\circ|,|\lambda^\circ|)^{\deg A_\kappa}\bigr).
\end{align*}
By continuity this holds everywhere. So
$\deg S_\kappa\le s\bar Mf(\kappa)\deg A_\kappa$ and
\[
  \log\|S_\kappa\|_1\le s(s+1)\log(\deg S_\kappa+1)+\bar M\delta(\kappa)U+s\bar Mf(\kappa)\log\|A_\kappa\|_1,
\]
with $\log\|A_\kappa\|_1\le\log M(A_\kappa)+(s+1)^2\deg A_\kappa\log2$ by
Mahler's inequality $\|A\|_1\le 2^{\,d_1+\dots+d_v}M(A)$ for a polynomial in $v$
variables with degree $d_i$ in the $i$-th variable
\cite[inequality~(4)]{Mahler62}. Here $A_\kappa$ has the
$(s+1)(k+1)\le(s+1)^2$ variables $(c_0,c',\Lambda,X)$ and degree at most
$\deg A_\kappa$ in each, which gives the term $(s+1)^2\deg A_\kappa\log2$.
Since $U\ge1$ and
$\delta(\kappa)\le f(\kappa)\deg A_\kappa$, the sum
$\deg S_\kappa\cdot U+\log\|S_\kappa\|_1$ is at most
$C_4\bar Mf(\kappa)(\deg A_\kappa\cdot U+\log M(A_\kappa))=C_4\bar M\,\mathfrak
t(\kappa)$.

(c) Here $a(c^\circ,\lambda^\circ)\ne0$. Fix an embedding $\mathrm{sp}_0$ of
the algebraic closure of $\mathbb F'$ into $\Omega$ above
$(c^\circ,\lambda^\circ)$. The maps $\chi_m:=\mathrm{sp}_0\circ\varepsilon_m$,
$1\le m\le\delta(\kappa)$, are all the embeddings of $\kappa(c')$ above
$(c^\circ,\lambda^\circ)$. The $\varepsilon^{(\mu)}$ are among them, and
\[
S_\kappa(c^\circ,\lambda^\circ)=a(c^\circ,\lambda^\circ)^{s\bar
Mf(\kappa)}\prod_m\chi_m(\bar g).
\]
By Lemma~\ref{p10:lem:ring}(iii),
$|\chi_m(\bar g)|_q\le\max(1,|\chi_m(T)|_q)^{\bar M}$. So
\[
\log|\chi_m(\bar g)|_q\le b_m:=\bar M\sum_l\log^+|\chi_m(T_l)|_q,
\]
with $b_m\ge0$, and $b_m=0$ for the $\varepsilon^{(\mu)}$. By \eqref{p10:eq:10.10}
and the multiplicativity of the Gauss norm,
\begin{align*}
  \sum_m\log^+|\chi_m(T_l)|_q
  &=f(\kappa)\bigl(\log\|A_\kappa(e_l,c^\circ;\lambda^\circ;X)\|_{\mathrm{Gauss}}-\log|a(c^\circ,\lambda^\circ)|_q\bigr)\\
  &\le-f(\kappa)\log|a(c^\circ,\lambda^\circ)|_q,
\end{align*}
because $A_\kappa$ has integer coefficients and $|c^\circ|,|\lambda^\circ|\le1$.
Hence $s\bar Mf(\kappa)\log|a|_q+\sum_mb_m\le0$, and
\begin{align*}
  \log|S_\kappa(c^\circ,\lambda^\circ)|_q
  &=s\bar Mf(\kappa)\log|a|_q+\sum_\mu\log|\varepsilon^{(\mu)}(\bar g)|_q+\sum_{\textup{other }m}\log|\chi_m(\bar g)|_q\\
  &\le\sum_\mu\log|\varepsilon^{(\mu)}(\bar g)|_q.
\end{align*}
\end{proof}

At the complex place the statement corresponding to (c),
Lemma~\ref{p2:lem:2.8}, has an error term. At a finite place it has none,
because integrality over $\Z[T]$ bounds every sheet by $1$ on the unit
polydisc. The norm is still only a lower bound for the main sheet.

\begin{lemma}[Arithmetic B\'ezout for Chow weights]\label{p10:lem:10.10}
Let $\kappa$, $\ell$, $\bar M$ and $\bar g\ne0$ be as in
Lemma~\ref{p10:lem:10.9}. Let $\mathcal V$ be a set of normalized discrete
valuations $v$ of $\kappa$ with $v\ge0$ on $\varrho(\wfA)$, $v(\bar g)>0$, and
residue field $\kappa_v$ of transcendence degree $k-1$. Each $\kappa_v$ is a
coordinatized field with $\varrho_v=\mathrm{residue}\circ\varrho$. Then
\[
  \sum_{v\in\mathcal V}v(\bar g)\,\mathfrak t(\kappa_v)\le C_4\bar M\,\mathfrak t(\kappa).
\]
\end{lemma}

\begin{proof}
Let $v^c$ be the Gauss extension of $v$ to $\kappa(c')$, given by
$v^c(\sum a_\nu c'^\nu)=\min v(a_\nu)$. It is normalized and trivial on
$\Q(c')$, with residue field $\kappa_v(c')$, and $v^c(T_l)\ge0$. In
$\kappa_v(c')$ the $k$ forms $\ell_1,\dots,\ell_k$ are $k$ generic forms on a
field of dimension $k-1$. Give the names $(c_0,\Lambda,X)$ of $\kappa_v$ to
$(c_k;\Lambda_1,\dots,\Lambda_{k-1};\Lambda_k)$. Then the ideal of relations
of these forms over $\Q(c')$ is generated by $P:=A_{\kappa_v}\in\Z[c',\Lambda]$.
So the center of $v^c$ on $\Q(c')[\Lambda]$ is $(P)$, the restriction of $v^c$
to $\mathbb F'$ is a positive multiple of $v_P$, and its residue degree is
$[\kappa_v(c'):\Q(c')(\bar\ell_1,\dots,\bar\ell_k)]=f(\kappa_v)$. Distinct
$v$ give distinct $v^c$. By Lemma~\ref{p10:lem:10.9}(a),
$v_P(S_\kappa)\ge\sum_{v\in\mathcal V:\,A_{\kappa_v}=P}f(\kappa_v)v(\bar g)$.
Degrees add and Mahler measures multiply over the factorization of $S_\kappa$
in $\Z[c',\Lambda]$, and $M\ge1$ there. So, by
Lemma~\ref{p10:lem:10.9}(b),
\begin{multline*}
  \sum_vv(\bar g)f(\kappa_v)\bigl(\deg A_{\kappa_v}\cdot U+\log M(A_{\kappa_v})\bigr)
  \le\sum_Pv_P(S_\kappa)\bigl(\deg P\cdot U+\log M(P)\bigr)\\
  \le\deg S_\kappa\cdot U+\log\|S_\kappa\|_1\le C_4\bar M\,\mathfrak t(\kappa).
\end{multline*}
\end{proof}

There is only one case here, since $k$ generic forms always form a basis. The
second case of the complex Lemma~\ref{p2:lem:2.9} does not occur, and neither
does its extra hypothesis.

\subsection{Cycles, sections and the cut identity}\label{p10:sec:10.5}
At the complex place the chain consists of marked cycles with a closeness
measured by Lelong numbers along generic slices. At $q$ a cycle is an
algebraic object over $\Q$ together with an idempotent that selects the sheet
of the branch. Its closeness is read off on the section by generic linear
forms. One cut is then the curve formula of Lemma~\ref{p10:lem:10.8} applied
on a generic curve through the section.

\emph{Generic data, fixed once.} Fix rows $c_1,\dots,c_s\in O_\Omega^s$,
jointly generic over $\Cq$. Let $E_i$ be the completed algebraic closure of
$\Cq(c_1,\dots,c_i)$ in $\Omega$, with $E_0=\Cq$. For $0\le k\le s$ put
$\Psi_k(T):=(c_1\cdot T,\dots,c_k\cdot T)$. In this subsection we write
$x=T-\theta$. The base point of (D3)$_q$ is not used here.

\begin{definition}\label{p10:def:cycle}
A \emph{cycle of dimension $k$}, $0\le k\le s$, is a triple
$\mathfrak M=(Y,\varrho,e)$ with the following properties. $Y$ is a normal
integral affine scheme of finite type over $\Q$ of dimension $k$, with function
field $\kappa$. $\varrho:\wfA\to\Q[Y]$ is a ring homomorphism with $\Q[Y]$
finite over $\Q[T]$, and $T_l:=\varrho(T_l)$. Finally $e$ is an idempotent of
$\wcA_Y:=\Q[Y]\otimes_{\Q[T]}\wOq$ such that
\begin{equation}\label{p10:eq:10.11}
  e\cdot(\varrho(h)\otimes1-1\otimes h)=0\ \text{in }\wcA_Y\qquad\text{for all }h\in\wfA\subset\wOq.
\end{equation}
\end{definition}

Then $(\kappa,\varrho)$ is a coordinatized field. A point $y\in Y(\Omega)$ with
$|x(y)|\le R$ defines a homomorphism $\wcA_Y\to\Omega$, and $e(y)\in\{0,1\}$.
The \emph{main sheet} is
$M:=\{y\in Y(\Omega):|x(y)|\le R,\ e(y)=1\}$. By \eqref{p10:eq:10.11},
$\varrho(h)(y)=h(T(y))$ for $y\in M$ and $h\in\wfA$. The \emph{section points}
and the \emph{closeness} are
\[
  \mathrm{Pt}(\mathfrak M):=\{y\in M:\Psi_k(T(y))=\Psi_k(\theta)\},\qquad
  \mathrm{cl}(\mathfrak M):=\sum_{y\in\mathrm{Pt}(\mathfrak M)}\log(R/|x(y)|)\ge0,
\]
and we put $\lambda_y:=\log(1/|x(y)|)\ge\log(R/|x(y)|)$.

\emph{The initial cycle $\mathfrak M_0$.} Let $\tilde A$ be the integral
closure of $\Q[T]$ in $\wLL$. It is finite over $\Q[T]$ and contains $\wfA$. Put
$Y_0:=\Spec\tilde A$. Since $R\in|\Cq^\times|$, the ring $\wOq$ is isomorphic
to the standard Tate algebra $\Cq\langle\xi_1,\dots,\xi_s\rangle$ with
$\xi=(T-\theta)/\varpi_R$, which is noetherian and factorial, hence normal
\cite[\S5.2.6, Theorem~1]{BGR84}. Since $\tilde A\subset\wLL\subset\operatorname{Frac}\wOq$
is integral over $\Q[T]\subset\wOq$, one has $\tilde A\subset\wOq$. Let
$\hat\sigma:\wcA_{Y_0}\to\wOq$ be the map $a\otimes h\mapsto a\cdot h$.

\begin{lemma}\label{p10:lem:10.11}
The kernel of $\hat\sigma$ is generated by an idempotent $1-e_0$. The triple
$(Y_0,\mathrm{incl},e_0)$ is a cycle of dimension $s$ with function field
$\wLL$. Its main sheet $M_0$ is the set of the points
$y_{\mathrm p}:a\mapsto a(\mathrm p)$, $\mathrm p\in\Delta_R(\Omega)$, and
$\mathrm{Pt}(\mathfrak M_0)=\{y_\theta\}$.
\end{lemma}

\begin{proof}
Write $\wcA:=\wcA_{Y_0}=(\tilde A\otimes_\Q\Cq)\otimes_{\Cq[T]}\wOq$. As in
Lemma~\ref{p10:lem:10.6}(a),(b), the maximal ideals of $\wcA$ are the points
$y$ of $Y_0(\Cq)$ over $\Delta_R$. The completion of $\wcA$ at $y$ is the
completion of the local ring of $Y_0\otimes\Cq$ at $y$, because
$H\otimes_{\Cq[T]}\wOq=H$ for a module $H$ of finite length over $\Cq[T]$
supported in $\Delta_R$. The ring $\tilde A\otimes\Cq$ is normal, since the
characteristic is $0$. The completion of a normal local ring essentially of
finite type over a field is a normal domain (Zariski's theorem on analytic
normality \cite{Nagata62}), in two steps: an algebra of finite type over a
field is excellent \cite[Tag~07QW]{Stacks}, so its local rings have normal
formal fibers, and a normal noetherian local ring with normal formal fibers
has normal completion \cite[Tag~0C23]{Stacks}. A noetherian local ring with
normal completion is a normal domain \cite[Tag~0FIZ]{Stacks}. So $\wcA$ is a finite product of normal domains
$\wcA_i$.

The kernel of $\hat\sigma$ is a prime $\mathfrak q$ with
$\wcA/\mathfrak q=\wOq$. It contains the kernel $\mathfrak q_i$ of some
projection $\wcA\to\wcA_i$. The composite $\wOq\to\wcA_i\to\wOq$ is the identity.
The ring $\wcA$ is finite over $\wOq$, because $\tilde A$ is finite over
$\Q[T]$, so each $\wcA_i$ is integral over $\wOq$.
So $\wcA_i$ is an integral extension of the domain $\wOq$, and
$\mathfrak q/\mathfrak q_i$ is a prime of $\wcA_i$ lying over $(0)$. By
incomparability $\mathfrak q=\mathfrak q_i$, which is generated by an
idempotent. Condition \eqref{p10:eq:10.11} holds because
$a\otimes1-1\otimes a\in\ker\hat\sigma$. A point $y$ with $e_0(y)=1$ factors
through $\hat\sigma$. So it is $y_{\mathrm p}$ with $\mathrm p=T(y)$. Finally
$\Psi_s$ is injective, since $|\det(c_1,\dots,c_s)|=1$.
\end{proof}

\emph{Descendants.} Let $\mathfrak M=(Y,\varrho,e)$ have dimension $k\ge1$,
and let $\ell$ be such that $\bar g=\bar g^{(\ell)}\ne0$ in $\kappa$. Let
$\mathcal V=\mathcal V(\mathfrak M,\ell)$ be the finite set of valuations
$v=\ord_{E_v}$ of the prime divisors $E_v$ of $Y$ with $v(\bar g)>0$. Since
$Y$ is normal, the local ring of $Y$ at $E_v$ is the valuation ring of $v$. For
$v\in\mathcal V$ let $Y_v$ be the normalization of $E_v$, let
$\varrho_v:\wfA\to\Q[Y]\to\Q[E_v]\to\Q[Y_v]$, and let $e_v$ be the image of $e$
under $\wcA_Y\to\wcA_{Y_v}$. Then $\mathfrak M_v:=(Y_v,\varrho_v,e_v)$ is a
cycle of dimension $k-1$ whose function field is the residue field $\kappa_v$
of $v$, since \eqref{p10:eq:10.11} and idempotency pass to the image. One has
$v\ge0$ on $\varrho(\wfA)$, because $\varrho(\wfA)$ is integral over
$\Z[T]\subset\Q[Y]$. The element $\bar g^{(\ell)}$ has image $0$ in
$\Q[Y_v]$, that is, $\varrho_v(g^{(\ell)})=0$. For $y'\in Y_v(\Omega)$ with
image $y\in E_v(\Omega)\subset Y(\Omega)$ one has $T(y')=T(y)$ and
$e_v(y')=e(y)$.

\begin{lemma}[Generic fibers]\label{p10:lem:10.12}
Let $\mathfrak M=(Y,\varrho,e)$ be a cycle of dimension $k\ge1$.
\begin{enumerate}
\item[(a)] The fiber
$Y_{(k)}:=\{y\in Y(\Omega):\Psi_k(T(y))=\Psi_k(\theta)\}$ consists of
$\delta(\kappa)$ points, all in $Y(E_k)$. For each of them evaluation is
injective on $\Q[Y]$. So
$|\mathrm{Pt}(\mathfrak M)|\le\delta(\kappa)\le\mathfrak t(\kappa)/U$. For
$k<s$ one has $x(y)\ne0$ on $Y_{(k)}$.
\item[(b)] Let $C$ be the fiber of
$\Psi_{k-1}:Y\otimes_\Q E_{k-1}\to\mathbb A^{k-1}$ over
$\Psi_{k-1}(\theta)$. Then $C$ is a smooth affine curve over $E_{k-1}$, the map
$x:C\to\mathbb A^s$ is finite, $G:=c_k\cdot x$ has simple zeros on $C$, and
its zeros are the points of $Y_{(k)}$.
\item[(c)] Let $\ell$ be such that $\bar g\ne0$ in $\kappa$. Then $\bar g$ is
nonzero on every component of $C$, and its zeros on $C$ are
$E_{k-1}$-points. The map $y'\mapsto y$ is a bijection from
$\bigsqcup_{v\in\mathcal V}(Y_v)_{(k-1)}$ onto the zero set of $\bar g$ on $C$,
and $\ord_y(\bar g|_C)=v(\bar g)$ for $y$ in the image of $(Y_v)_{(k-1)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Regard $c=(c_1,\dots,c_i)$ also as indeterminates. Since
$(c_1,\dots,c_s,\theta)$ is algebraically independent over $\Q$ and $i\le s$,
the point $(c,\Psi_i(\theta))$ has coordinates algebraically independent over
$\Q$. Indeed $\theta$ is a generic point of $\mathbb A^s$ over $\Q(c)$, and
$\Psi_i$ is a linear surjection. So
$\Q(c)(\Lambda_1,\dots,\Lambda_i)\to\Omega$, $\Lambda\mapsto\Psi_i(\theta)$,
is a field embedding $\iota_i$. The fiber of $\Psi_i$ over $\Psi_i(\theta)$ is
the base change by $\iota_i$ of the generic fiber of
$\Psi_i:Y\otimes\Q(c)\to\mathbb A^i$.

(a) Take $i=k$. The generic fiber is $\Spec\kappa(c)$, because $\Q(c)[Y]$ is
integral over $\Q(c)[\ell_1,\dots,\ell_k]$ (\S\ref{p10:sec:10.4}). It is
finite separable of degree $\delta(\kappa)$ over $\mathbb F'$. For $k<s$ one
has $\theta\notin T(Y)(\Omega)$, as the $T_l$ are algebraically dependent on
$Y$.

(b) Take $i=k-1$. The generic fiber is the spectrum of a localization of the
normal domain $\Q(c)[Y]$, of dimension $1$ over the field
$\mathbb F'_{k-1}$. It is a regular scheme, and it is smooth because the
characteristic is $0$. Base change by $\iota_{k-1}$ preserves smoothness. The
ring $\Q[Y]$ is finite over $\Q[T]$. The zero scheme of $G$ on $C$ is the fiber
of $\Psi_k$ over $\Psi_k(\theta)$, which is reduced by (a).

(c) Let $W$ be the generic fiber of $\Psi_{k-1}$ on $Y\otimes\Q(c)$. The
points of $W$ at which $\bar g$ vanishes are the primes of $\Q(c)[Y]$ minimal
over $\bar g$ that lie over $0$ of $\Q(c)[\Lambda]$. The minimal primes are the
extensions of the primes of the $E_v$, by polynomial extension followed by
localization. Each lies over $0$, because $\ell_1,\dots,\ell_{k-1}$ are
independent on $\kappa_v(c)$. The local ring of $W$ at such a point $\eta_v$ is
the local ring of $Y\otimes\Q(c)$ at $E_v\otimes\Q(c)$. This is the valuation
ring of the Gauss extension of $v$. So $\ord_{\eta_v}(\bar g)=v(\bar g)$. The
residue field of $\eta_v$ is $\kappa_v(c)$, finite separable over
$\mathbb F'_{k-1}$. Under the base change $\iota_{k-1}$ the point $\eta_v$
splits into the embeddings of $\kappa_v(c)$ over $\iota_{k-1}$. These are the
points of $(Y_v)_{(k-1)}$, by (a) for $Y_v$. The base change is unramified at
$\eta_v$, and a uniformizer stays a uniformizer. Finally $\bar g$ is nonzero
in $\kappa(c)$, the function field of $W$, hence on every component of $C$.
\end{proof}

The cut identity expresses the closeness of the descendants by values of the
level function $\wph^{(\ell)}$ on the section and on a generic boundary.

\begin{proposition}[The cut identity]\label{p10:prop:10.13}
Let $\mathfrak M$ be a cycle of dimension $k$, $1\le k\le s$. Let $\ell$ be
such that $\bar g=\bar g^{(\ell)}\ne0$ in $\kappa$, put $F:=\wph^{(\ell)}$ and
$\mathcal V=\mathcal V(\mathfrak M,\ell)$. Then
\begin{equation}\label{p10:eq:10.12}
  \sum_{v\in\mathcal V}v(\bar g)\,\mathrm{cl}(\mathfrak M_v)
  =\sum_{y\in\partial\mathfrak M}\log|F(T(y))|-\sum_{y\in\mathrm{Pt}(\mathfrak M)}\log|F(T(y))|.
\end{equation}
Here $\gamma\in O_\Omega$ is generic over a suitable field
$E^\sharp\supseteq E_k$, described in the proof, and
$\partial\mathfrak M:=\{y\in M:c_i\cdot x(y)=0\text{ for }i<k,\ c_k\cdot
x(y)=\varpi_R\gamma\}$.
\end{proposition}

\begin{proof}
Apply Lemma~\ref{p10:lem:10.8} with $E=E_{k-1}$, the curve $C$ of
Lemma~\ref{p10:lem:10.12}(b), $r=R$, $U$ a matrix with first row $c_k$ and the
other rows generic over $E_k$, a field $E^\sharp\supseteq E_k$ containing the
entries of $U$, $\varepsilon$ the image of $e$ in $\wcA_R(E_{k-1})$, and $F$.

On $\wcB$ one has $\bar g=\mathfrak c^{(\ell)}F$ by \eqref{p10:eq:10.11}, with
$\mathfrak c^{(\ell)}$ a unit by (D5)$_q$. The element $\bar g$ is a
nonzero-divisor of $E_{k-1}[C]$ (Lemma~\ref{p10:lem:10.12}(c)), hence of the
flat algebra $\wcA_R$. So $F$ is nonzero in every factor. The zeros of $G$ on
$C$ are points where evaluation is injective on $\Q[Y]$
(Lemma~\ref{p10:lem:10.12}(a)). So $F\ne0$ there. The points ``$y\in\wcB$''
are the points $y\in M$ on $C$.

The zeros of $G$ in $\wcB$ are the points of $\mathrm{Pt}(\mathfrak M)$, with
$\ord_y(G)=1$ (Lemma~\ref{p10:lem:10.12}(b)). The zeros of $F$ in $\wcB$ are,
by Lemma~\ref{p10:lem:10.12}(c) and $e_v(y')=e(y)$, the images of the points
$y'\in\mathrm{Pt}(\mathfrak M_v)$, $v\in\mathcal V$, with
$\ord_y(F)=v(\bar g)$ and $|x(y)|=|x(y')|$. So the left side of
\eqref{p10:eq:10.8} is $\sum_vv(\bar g)\,\mathrm{cl}(\mathfrak M_v)$.

The fiber of $G$ over $\varpi_R\gamma$ on $C$ is the fiber of $\Psi_k$ over
$\Psi_k(\theta)+\varpi_R\gamma e_k$. This is a point with coordinates
algebraically independent over $\Q(c_1,\dots,c_k)$. So the fiber is reduced,
as in Lemma~\ref{p10:lem:10.12}(a). Hence
$\log\|N(F)\|_R=\sum_{\partial\mathfrak M}\log|F|$ by the last statement of
Lemma~\ref{p10:lem:10.8}.
\end{proof}

For $k=s$, \eqref{p10:eq:10.12} reads
$\sum_ww(g)\,\mathrm{cl}(\mathfrak M_w)=\sum_{\partial\mathfrak
M_0}\log|F|-\log|F(\theta)|$. This is Jensen's formula for $F$ on the generic
line through $\theta$.

\begin{lemma}[The boundary term]\label{p10:lem:10.14}
In Proposition~\ref{p10:prop:10.13},
\[
\sum_{y\in\partial\mathfrak M}\log|F(T(y))|\ge-C_5\bar M_\ell\,\mathfrak
t(\kappa),
\]
with $C_5:=(1+C_0')C_4$.
\end{lemma}

\begin{proof}
Choose in addition a matrix $B\in M_k(O_\Omega)$ generic over the closure of
$E^\sharp(\gamma)$. Here $B$ is a matrix and not the scale of the datum. Then
$(c,\gamma,B)$ is generic over $\Cq$, where $c:=(c_1,\dots,c_k)$. Put
$c^\circ:=B\cdot c$, $w:=\gamma\cdot Be_k$ and
$\lambda^\circ:=c^\circ\cdot\theta+\varpi_Rw$. By (G4)(iii), $(c^\circ,w)$ is
generic over $\Cq$. So $(c^\circ,\lambda^\circ)$ is algebraically
independent over $\Q$ and lies in $O_\Omega$. Since $B$ is invertible,
$\partial\mathfrak M=\{y\in M:c^\circ\cdot x(y)=\varpi_Rw\}$ is a set of
points of the fiber of $\Psi_{c^\circ}$ over $\lambda^\circ$. These points give
distinct embeddings $\varepsilon_y$ of $\kappa(c')$ above
$(c^\circ,\lambda^\circ)$, as in Lemma~\ref{p10:lem:10.12}(a). One has
$|T(y)|\le1$ and
$\varepsilon_y(\bar g)=\bar g(y)=\mathfrak c^{(\ell)}(T(y))\cdot F(T(y))$,
with $|\mathfrak c^{(\ell)}|\le1$ by \eqref{p10:eq:10.4}. By
Lemma~\ref{p10:lem:10.9}(c),
\[
  \sum_{y\in\partial\mathfrak M}\log|F(T(y))|\ge\sum_{y\in\partial\mathfrak M}\log|\bar g(y)|
  \ge\log|S_\kappa(c^\circ,c^\circ\cdot\theta+\varpi_Rw)|_q.
\]
The function $S_\kappa(c',c'\cdot\theta+\varpi_RW)$ is a polynomial in
$(c',W)$ over $\Cq$. By (G1) its value at $(c^\circ,w)$ has absolute value
equal to its Gauss norm. Let $\delta_\Lambda$ be the degree of $S_\kappa$ in
$\Lambda$ and $\sum_{|\nu|=\delta_\Lambda}s_\nu(c')\Lambda^\nu$ its part of
degree $\delta_\Lambda$. The coefficient of $W^\nu$ with $|\nu|=\delta_\Lambda$
is $s_\nu(c')\varpi_R^{\delta_\Lambda}$. For $s_\nu\ne0$ the Gauss norm of
$s_\nu\in\Z[c']$ is the largest $|\cdot|_q$ of a nonzero integer of
archimedean absolute value at most $\|S_\kappa\|_1$. Hence it is at least
$1/\|S_\kappa\|_1$. So, by (D7)$_q$ and Lemma~\ref{p10:lem:10.9}(b),
\begin{align*}
  \log|S_\kappa(c^\circ,\lambda^\circ)|_q
  &\ge-\log\|S_\kappa\|_1-\deg S_\kappa\cdot\log(1/R)\\
  &\ge-\log\|S_\kappa\|_1-C_0'\deg S_\kappa\cdot U\ge-(1+C_0')C_4\bar M\,\mathfrak t(\kappa).
\end{align*}
\end{proof}

The base point $\theta$ is transcendental, and its arithmetic is unknown. The
lower bound of Lemma~\ref{p10:lem:10.14} does not see it, because the leading
form of an integer polynomial is invariant under translation.

\subsection{Proof of the interface theorem at \texorpdfstring{$q$}{q}}\label{p10:sec:10.6}
The plan is that of \S\ref{p2:sec:2.7}: a chain of $s$ cuts, then one
algebraic point, a last polynomial and Liouville's inequality. The whole proof
is written out below. Three things differ in substance from the complex
proof. Sections are taken by Gauss-generic linear spaces through $\theta$
instead of coordinate projections. The Lelong--Jensen formula is replaced by
the Newton polygon of one norm function (Lemma~\ref{p10:lem:10.8}), so there is
no comparison of measures and no interior error term. Finally the cycles need
no separation hypothesis, because their points are points of a normal variety
and generic fibers are reduced.

\begin{proof}[Proof of Theorem~\textup{\ref{p10:thm:10.3}}]
Suppose that $D^{n+1}N>C_*(D\varpi)^{s+1}BU$. The constant $C_*$ is fixed at the
end, larger than finitely many thresholds that depend only on $\wKq$. Since
$D\varpi\ge1$ one has $\bar M_D\le2C_3D\varpi$. With $N\le\varpi U$ this gives
\begin{equation}\label{p10:eq:10.13}
  \bar M_D^{\,i}BU\le(2C_3)^{s+1}D^{n+1}N/C_*\quad(1\le i\le s+1),\qquad
  \bar M_D^{\,i}B\le(2C_3)^{s+1}D^{n}/C_*\quad(0\le i\le s).
\end{equation}

\emph{Step 1 (first cut).} One has $g^{(D)}\ne0$, because
$\wph^{(D)}(\theta)=Q^{(D)}(x,P)\ne0$. Apply \eqref{p10:eq:10.12} to
$\mathfrak M_0$ and $\ell=D$, with $\mathcal V_1:=\mathcal V(\mathfrak M_0,D)$,
$m_w:=w(g^{(D)})$ and $\mathrm{Pt}(\mathfrak M_0)=\{y_\theta\}$. By
(D4)$_q$, Lemma~\ref{p10:lem:10.14}, Lemma~\ref{p10:lem:10.10} and
$\mathfrak t(\wLL)\le C_sC_\mu BU$,
\[
  \sum_{w\in\mathcal V_1}m_w\,\mathrm{cl}(\mathfrak M_w)\ge c_0D^{n+1}N-C_7B\bar M_\delta U,\qquad
  \sum_{w\in\mathcal V_1}m_w\,\mathfrak t(\kappa_w)\le C_7B\bar M_\delta U.
\]
By \eqref{p10:eq:10.13} with $i=1$, and for $C_*$ large,
$C_7B\bar M_\delta U\le c_0D^{n+1}N/2$. All $\mathfrak t(\kappa_w)$ are positive. Hence
there is $w_1$ with
\[
  \mathrm{cl}(\mathfrak M^{(1)})\ge\Xi_1\,\mathfrak t(\kappa^{(1)}),\qquad
  \mathfrak M^{(1)}:=\mathfrak M_{w_1},\qquad
  \Xi_1:=\frac{c_0D^{n+1}N}{2C_7B\bar M_\delta U},\qquad\varrho^{(1)}(g^{(D)})=0.
\]

\emph{Step 2 (a later cut).} Let $1\le k\le s-1$, and let $\mathfrak M$ be a
cycle of dimension $k$ with $\varrho(g^{(D)})=0$ and
$\mathrm{cl}(\mathfrak M)>0$. Let
$\rho_*:=\max\{\lambda_y:y\in\mathrm{Pt}(\mathfrak M)\}$, and assume
$\rho_*\ge C_L'\ell_0^{n+1}N$. Let $\ell$ be the largest integer in $[\ell_0,D]$
with $C_L'\ell^{n+1}N\le\rho_*$, and put $F:=\wph^{(\ell)}$. We claim that
$\ell<D$, that $\bar g:=\varrho(g^{(\ell)})\ne0$ in $\kappa$, and that, with
$c_1:=\min(1,c_0/(2^{n+1}C_L'))$ and $\mathcal V=\mathcal V(\mathfrak M,\ell)$,
\begin{gather*}
  \sum_{v\in\mathcal V}v(\bar g)\,\mathrm{cl}(\mathfrak M_v)\ge c_1\,\mathrm{cl}(\mathfrak M)-C_8\bar M_D\,\mathfrak t(\kappa),\\
  \sum_{v\in\mathcal V}v(\bar g)\,\mathfrak t(\kappa_v)\le C_8\bar M_D\,\mathfrak t(\kappa),\qquad
  \varrho_v(g^{(D)})=0.
\end{gather*}

To prove the claim, let $y\in\mathrm{Pt}(\mathfrak M)$. Then
$\mathfrak c^{(D)}(T(y))\,\wph^{(D)}(T(y))=\varrho(g^{(D)})(y)=0$, and
$\mathfrak c^{(D)}$ is a unit. So $\wph^{(D)}(T(y))=0$, and
$\lambda_y<C_L'D^{n+1}N$ by Lemma~\ref{p10:lem:10.5}(c). Hence $\ell<D$ and
$\rho_*<C_L'(\ell+1)^{n+1}N\le2^{n+1}C_L'\ell^{n+1}N$. At the point $y_*$ with
$\lambda_{y_*}=\rho_*$ one has $F(T(y_*))\ne0$ by
Lemma~\ref{p10:lem:10.5}(c). So $\bar g(y_*)\ne0$, and $\bar g\ne0$ in
$\kappa$. For every $y\in\mathrm{Pt}(\mathfrak M)$, Lemma~\ref{p10:lem:10.5}(b)
and (D4)$_q$ give $|F(T(y))|\le\max(|F(\theta)|,C_f^\ell|x(y)|/R)$, so
\[
  -\log|F(T(y))|\ge\min\bigl(c_0\ell^{n+1}N,\ \log(R/|x(y)|)-\ell\log C_f\bigr)
  \ge c_1\log(R/|x(y)|)-D\log C_f.
\]
Indeed $c_0\ell^{n+1}N\ge c_1\rho_*\ge c_1\lambda_y\ge c_1\log(R/|x(y)|)$, and
$\log(R/|x(y)|)\ge0$. Sum over $\mathrm{Pt}(\mathfrak M)$. With
$|\mathrm{Pt}(\mathfrak M)|\le\mathfrak t(\kappa)/U$
(Lemma~\ref{p10:lem:10.12}(a)) and $\log C_f\le N\le\varpi U$ this gives
\[
  -\sum_{y\in\mathrm{Pt}(\mathfrak M)}\log|F(T(y))|\ge c_1\,\mathrm{cl}(\mathfrak M)-D\varpi\,\mathfrak t(\kappa).
\]
Now \eqref{p10:eq:10.12}, Lemma~\ref{p10:lem:10.14},
Lemma~\ref{p10:lem:10.10} and $D\varpi\le\bar M_D$ give the claim. The
descendants inherit $\varrho_v(g^{(D)})=0$. At the complex place this step has
an interior error term from the Lelong--Jensen formula and a comparison of
measures. Here the only error is $D\log C_f$ per section point.

\emph{Step 3 (the chain).} Suppose, for some $2\le i\le s$, that
$\mathfrak M^{(i-1)}$ is a cycle of dimension $k=s-i+1\ge1$ with
$\varrho(g^{(D)})=0$,
$\mathrm{cl}\ge\Xi_{i-1}\,\mathfrak t(\kappa^{(i-1)})>0$ and
$\Xi_{i-1}\ge c\,D^{n+1}N/(B\bar M_\delta^{\,i-1}U)$. Then
$\mathrm{cl}\le\rho_*|\mathrm{Pt}|\le\rho_*\,\mathfrak t/U$. So
$\rho_*\ge\Xi_{i-1}U\ge cD^{n+1}N/(B\bar M_D^{\,i-1})\ge C_L'\ell_0^{n+1}N$, by the
second part of \eqref{p10:eq:10.13} (exponent $i-1\le s$) and for $C_*$ large.
Step 2 applies. Moreover $\Xi_{i-1}\ge2C_8\bar M_D/c_1$, by the first part of
\eqref{p10:eq:10.13} (exponent $i\le s$) and for $C_*$ large. Hence there is
$v$ with
\[
  \mathrm{cl}(\mathfrak M^{(i)})\ge\Xi_i\,\mathfrak t(\kappa^{(i)}),\qquad
  \mathfrak M^{(i)}:=\mathfrak M_v,\qquad\Xi_i:=\frac{c_1\Xi_{i-1}}{2C_8\bar M_D}.
\]
After $s$ cuts we reach a cycle of dimension $0$. It is $Y_s=\Spec\kappa_s$
with $\kappa_s$ a number field. Its points are embeddings
$\sigma_a:\kappa_s\to\Qbar\subset\Cq$, and
$\mathrm{Pt}(\mathfrak M^{(s)})=M^{(s)}$. Put
$\mathrm p_a:=\sigma_a(\varrho_s(T))\in\Delta_R(\Cq)$. By
\eqref{p10:eq:10.9},
\begin{multline}\label{p10:eq:10.14}
  \sum_{a\in M^{(s)}}\log(R/|\mathrm p_a-\theta|)\ge\Xi_s\,\mathfrak t(\kappa_s)
  \ge(\Xi_s/s)\,[\kappa_s:\Q]\Bigl(U+\sum_lh(\varrho_s(T_l))\Bigr),\\
  \Xi_s\ge c_{11}\frac{D^{n+1}N}{B(D\varpi)^sU}.
\end{multline}

\emph{Step 4 (the algebraic point).} For $a\in M^{(s)}$ the map
$\sigma_a\circ\varrho_s$ is the evaluation at $\mathrm p_a$ on $\wfA$. The
$\sigma_a$ are pairwise distinct. On $\wOk\subset\wfA$ the evaluation is the
identity. So $\varrho_s$ embeds $K$ in $\kappa_s$, and every $\sigma_a$ is the
identity on $K$. Put
$y:=(\varrho_s(\mathfrak n_i)/\varrho_s(\mathfrak d_i))_i\in\kappa_s^{n}$.
Here $\varrho_s(\mathfrak d_i)\ne0$ because $\mathfrak d_i(\mathrm p_a)\ne0$.
Then $\sigma_a(y)=\wcP(\mathrm p_a)$. Let $O\subset\Qbar^{n}$ be the set of
conjugates of $y$ over $K$, and $\gamma_O:=[\kappa_s:K(y)]$. Then
$[\kappa_s:\Q]=[K:\Q]\,\gamma_O\,|O|$, and each point of $O$ is $\sigma_a(y)$
for at most $\gamma_O$ indices $a$. By Lemma~\ref{p10:lem:10.5}(b),
$|\sigma_a(y)-P|\le|\mathrm p_a-\theta|/R\le1$. So
$\log(1/|\sigma_a(y)-P|)\ge\log(R/|\mathrm p_a-\theta|)$. Put
$C_3'':=\max(1,C_3')$. By (D6)$_q$,
$h(y):=\sum_ih(y_i)\le(n+1)C_3''\varpi(U+\sum_lh(\varrho_s(T_l)))$. Since
$(n+1)C_3''\ge1$, also $\varpi U\le(n+1)C_3''\varpi U$. So
$\varpi U+h(y)\le2(n+1)C_3''\varpi(U+\sum_lh(\varrho_s(T_l)))$. Put
$\lambda':=\log(1/|y'-P|)$. With \eqref{p10:eq:10.14} this gives
\begin{equation}\label{p10:eq:10.15}
  \sum_{y'\in O,\ |y'-P|\le1}\lambda'\ge\Xi'\,|O|\,(\varpi U+h(y)),\qquad
  \Xi':=\frac{\Xi_s}{2(n+1)sC_3''\varpi}\ge c_{12}\frac{D^{n+1}N}{B(D\varpi)^s\varpi U}.
\end{equation}
Every $y'\in O$ is a zero of $Q^{(D)}(x,\cdot)\in K[Y]$. Indeed $\sigma_a(y)$
is one, since $\wph^{(D)}(\mathrm p_a)=0$, and $O$ is one orbit over $K$. Hence $y'\ne P$ for $y'\in O$, because $Q^{(D)}(x,P)\ne0$. So every
$\lambda'$ is finite.

\emph{Step 5 (the last polynomial).} Put $\rho_O:=\max_{y'\in O}\lambda'$. By
\eqref{p10:eq:10.15},
$\rho_O\ge\Xi'\varpi U\ge cD^{n+1}N/(B(D\varpi)^s)\ge C_L''\ell_0^{n+1}N$, by
\eqref{p10:eq:10.13} and for $C_*$ large. Also $\rho_O<C_L''D^{n+1}N$ by
Lemma~\ref{p10:lem:10.5}(d). Let $\ell''$ be the largest integer in
$[\ell_0,D]$ with $C_L''\ell''^{n+1}N\le\rho_O$, and put
$E'':=Q^{(\ell'')}(x,\cdot)\in K[Y]$. Then $E''\ne0$ at the nearest point of
$O$, by Lemma~\ref{p10:lem:10.5}(d), hence on all of $O$. Let $y'\in O$ with
$|y'-P|\le1$, so that $|y'|\le C_f$. By Lemma~\ref{p10:lem:10.5}(a) and
(D4)$_q$,
\begin{gather*}
  \log|E''(y')|\le\max\bigl(-c_0\ell''^{n+1}N,\ -\lambda'+\ell''\log C_f\bigr)
  \le-c_1''\lambda'+D\log C_f,\\
  c_1'':=\min\bigl(1,c_0/(2^{n+1}C_L'')\bigr),
\end{gather*}
since $\lambda'\le\rho_O<2^{n+1}C_L''\ell''^{n+1}N$. For the other $y'$ one has
$\log|E''(y')|_q\le D\sum_i\log^+|y_i'|_q$, because the coefficients are
integers and $|x|_q\le1$. The $y'\in O$ are the images of $y$ under the
$K$-embeddings of $K(y)$ in $\Cq$. So $\sum_{y'\in O}\log^+|y_i'|_q$ is a sum
of local terms of $h(y_i)$ at places of $K(y)$ above the place of $K$ given by
$K\subset\Cq$. It is therefore at most $[K(y):\Q]\,h(y_i)=[K:\Q]\,|O|\,h(y_i)$.
So, with $\log C_f\le\varpi U$,
\[
  \log\Bigl|\prod_{y'\in O}E''(y')\Bigr|_q\le-c_1''\Xi'|O|(\varpi U+h(y))+C\,D\,|O|(\varpi U+h(y)).
\]

\emph{Step 6 (Liouville at $q$).} The number
$\beta:=\prod_{y'\in O}E''(y')=N_{K(y)/K}(E''(y))$ lies in $K^\times$. By
(D3)$_q$, (D4)$_q$ and $N\le\varpi U$,
\[
  h(\beta)\le|O|\bigl(\log\|Q^{(\ell'')}\|_1+\ell''h(x)+\ell''h(y)\bigr)\le C'D|O|(\varpi U+h(y)).
\]
Liouville's inequality at the place of $K$ given by $K\subset\Cq$ gives
$\log|\beta|_q\ge-[K:\Q]\,h(\beta)$. Hence $c_1''\Xi'\le C''D$. By
\eqref{p10:eq:10.15} this is $D^{n+1}N\le C'''(D\varpi)^{s+1}BU$, with $C'''$
depending only on $\wKq$ and not on $C_*$. Take $C_*\ge C'''$ and larger than
the thresholds of Steps 1, 3 and 5. This is a contradiction.
\end{proof}

\subsection{The level data over \texorpdfstring{$p$}{p} at \texorpdfstring{$q$}{q}, and the proof of the Main Theorem}\label{p10:sec:10.7}
This subsection builds, from the tower and the orbit, a $q$-adic level datum
at each level $j$, and deduces Theorem~\ref{p10:thm:10.2} from
Theorem~\ref{p10:thm:10.3}. The construction is that of \S\ref{p5:sec:5.1}
onwards, with Hensel's lemma in a Tate algebra in place of holomorphic
implicit functions. The one quantitative input is the size of the Jacobian
along the orbit, which decides the radius of the branches.

Throughout this subsection the hypotheses of Theorem~\ref{p10:thm:10.2} hold.
Let $0\le s\le n-1$ with $\trdeg_\Q\Q(P_0)=s$. Put $t:=t_{\mathrm{root}}$,
$B_j:=t^j$ and
\[
  C_f:=\max\bigl(1,\sup_l|x_l|,\sup_{l,i}|P_{l,i}|\bigr)<\infty.
\]
This is finite because $x_l\to0$ and $P_l=f(x_l)\to f(0)$. Elements of
$\wOzero$ and of $\wOk$ have $|\cdot|_q\le1$. So a polynomial $\Psi$ over
$\wOzero$ of total degree at most $g$ satisfies $\|\Psi(u)\|\le C_f^g$ and
$\|\Psi(u)-\Psi(u')\|\le C_f^{g-1}\|u-u'\|$ for $u,u'$ of norm at most $C_f$,
in any ring with a multiplicative ultrametric norm extending $|\cdot|_q$. Its
Taylor coefficients $(1/\nu!)\,\partial^\nu\Psi$ are polynomials over
$\wOzero$. For $K_0=\Q$ this is the usual statement over $\Z$. Let $g_R$ bound
the total degrees of the $R_i$, of $\wcJ$ and of the $c_b$. We write
$\mathbf R:=(R_1,\dots,R_n)$ for the polynomials of (C), to distinguish them
from radii.

\subsubsection{The Jacobian along the orbit}\label{p10:sec:10.7.1}
At a finite place the value of a power series near $0$ has the absolute value
of its first term. Applied along the orbit, this decides when the Jacobian
stays away from $0$.

\begin{lemma}[First term]\label{p10:lem:10.15}
Let $\Psi\in K_0[z,W,Y]$ with $\psi:=\Psi(\gamma(z))\ne0$ in $K_0[[z]]$, and
write $\psi=c_\psi z^{m_\psi}+\cdots$ with $c_\psi\ne0$. There is
$l_\psi\ge l_0$ such that
\[
  |\Psi(y_l)|_q=|c_\psi|_q\cdot|x_l|_q^{m_\psi}\qquad\text{for all }l\ge l_\psi.
\]
Consequently $\Psi(y_l)\ne0$ for large $l$. If $\Psi(y_l)\ne0$ for all $l$,
then $|\Psi(y_l)|\ge\exp(-c_3k^l)$ for all $l$. If $\Psi(y_\infty)\ne0$, then
$|\Psi(y_l)|=|\Psi(y_\infty)|$ for $l\ge l_\psi$, and
$\inf_l|\Psi(y_l)|>0$ if moreover $\Psi(y_l)\ne0$ for all $l$. If
$\Psi(y_\infty)=0$, then $\log(1/|\Psi(y_l)|)\ge m_\psi g_1k^l-C\to\infty$.
\end{lemma}

\begin{proof}
Fix $r_1<r_0$ with $x_{l_0}\in\{|z|<r_1\}$. For $l\ge l_0$ one has
$\Psi(y_l)=\Psi(x_l,f(x_l),f(p(x_l)))=\psi(x_l)$, by (V1) and
Lemma~\ref{p10:lem:10.1}(b), and $|[z^i]\psi|\le C_\Psi r_1^{-i}$. Let
$|x|<r_1\min(1,|c_\psi|r_1^{m_\psi}/C_\Psi)$ and $i>m_\psi$. Then
\[
  |[z^i]\psi\cdot x^i|\le C_\Psi r_1^{-m_\psi}(|x|/r_1)^{i-m_\psi}|x|^{m_\psi}<|c_\psi|\cdot|x|^{m_\psi}.
\]
So $|\psi(x)|=|c_\psi|\cdot|x|^{m_\psi}$. The rest follows from
Lemma~\ref{p10:lem:10.1}(c). One has $m_\psi=0$ exactly when
$\psi(0)=\Psi(y_\infty)\ne0$, and then $c_\psi=\Psi(y_\infty)$.
\end{proof}

By (C) and Lemma~\ref{p1:lem:1.2}(c) this applies to $\wcJ$ and to every
$c_b$. Put
\[
\delta_l:=\min(1,|\wcJ(y_l)|_q,\min_b|c_b(y_l)|_q).
\]
By (ND)$_q$,
\begin{equation}\label{p10:eq:10.16}
\begin{gathered}
  \delta_l\ge\exp(-c_3k^l)\ \text{for all }l;\\
  \text{under (ND$_0$): }\delta_l\ge\delta_*>0\ \text{for all }l;\qquad
  \text{without (ND$_0$): }\delta_l\to0,\ \log(1/\delta_l)\asymp k^l.
\end{gathered}
\end{equation}

\begin{remark}\label{p10:rem:ND0}
The $q$-adic Jacobian stays away from $0$ exactly when its limit
$\wcJ(y_\infty)\in K_0$ is nonzero. So (ND$_0$) is the same condition at every
place. It cannot be dispensed with at $q$ by this method. Take
$f=z+f(z^d)^2$ and $q$ odd. The step of the branch is
$Y\mapsto f(x_{l+1})\,(1+u/f(x_{l+1})^2)^{1/2}$. This is a series in $u$
whose radius of convergence is exactly $|f(x_{l+1})|^2=|x_{l+1}|^2$. Indeed
the binomial series of exponent $1/2$ has radius $1$ for $q$ odd, and a
function $h$ with $h^2=1+w$ cannot be analytic on a disc containing the simple
zero $w=-1$.
\end{remark}

\subsubsection{Hensel's lemma with the Jacobian as constant, and branches}\label{p10:sec:10.7.2}
The branches are built level by level by Newton's method. The next lemma is
the standard implicit function theorem in a complete ultrametric ring, with
the constants written out.

\begin{lemma}[Implicit functions]\label{p10:lem:10.16}
Let $(\wOq,\|\cdot\|)$ be a commutative ring containing $\Cq$, complete for a
multiplicative ultrametric norm extending $|\cdot|_q$. Examples are a Tate
algebra with its Gauss norm, and $\Cq$. Let
$G=(G_1,\dots,G_n)\in\wOq[Y_1,\dots,Y_n]^{n}$ and $Y^0\in\wOq^{n}$, and write
$G(Y^0+H)=G(Y^0)+\mathsf M H+\sum_{|\nu|\ge2}G_\nu H^\nu$. Assume that all
entries of $\mathsf M$ and all coordinates of all $G_\nu$ have norm at most
$C_1$, with $C_1\ge1$. Assume that $\det\mathsf M$ is a unit of $\wOq$ and that
$\delta\in(0,1]$ satisfies $\|(\det\mathsf M)^{-1}\|\le\delta^{-1}$. Assume
that $\varepsilon:=\|G(Y^0)\|$ satisfies $C_I\varepsilon<\delta^2$, where
$C_I:=C_1^{2n-1}$. Then there is exactly one $H\in\wOq^{n}$ with
$G(Y^0+H)=0$ and $\|H\|<\delta/C_1^{n}$. It satisfies
$\|H\|\le C_1^{n-1}\varepsilon/\delta$. If $\mathrm{ev}:\wOq\to\Cq$ is a ring
homomorphism with $|\mathrm{ev}(h)|\le\|h\|$ and $\mathrm{ev}(G(Y^0))=0$, then
$\mathrm{ev}(H)=0$.
\end{lemma}

\begin{proof}
The entries of $\operatorname{adj}(\mathsf M)$ are minors of order $n-1$. So
$\|\mathsf M^{-1}\|\le C_1^{n-1}/\delta$. Put $C_2:=C_1^{n}$ and
$\Phi(H):=-\mathsf M^{-1}(G(Y^0)+\sum_{|\nu|\ge2}G_\nu H^\nu)$. Then
$G(Y^0+H)=0$ if and only if $\Phi(H)=H$. Let
$r:=C_1^{n-1}\varepsilon/\delta\le r'<\delta/C_2$. Such $r'$ exist, because
$r<\delta/C_2$ by $C_I\varepsilon<\delta^2$, and $r'\le1$. On the ball
$\|H\|\le r'$ one has $\|\Phi(H)\|\le\max(r,(C_2/\delta)r'^2)\le r'$. The
difference $H^\nu-H'^\nu$ is a sum of terms with one factor $H_i-H_i'$ and
$|\nu|-1\ge1$ factors of norm at most $r'\le1$. So
$\|\Phi(H)-\Phi(H')\|\le(C_2r'/\delta)\|H-H'\|$, with $C_2r'/\delta<1$. The
ball is complete. So $\Phi$ has exactly one fixed point in it, for every such
$r'$. With $r'=r$ this gives $\|H\|\le r$.

For the last statement, $\mathrm{ev}(H)$ is a solution in $\Cq$ of the system
$\mathrm{ev}(G)$, of absolute value less than $\delta/C_2$. Moreover
$\mathrm{ev}(\det\mathsf M)$ is a unit of $\Cq$ with
$|\mathrm{ev}(\det\mathsf M)^{-1}|\le\delta^{-1}$. The uniqueness just proved,
applied in $\Cq$ to the system $\mathrm{ev}(G)$ with $\varepsilon=0$, gives
$\mathrm{ev}(H)=0$.
\end{proof}

\emph{Level $0$.} Let $s\ge1$. Choose indices $i_1<\dots<i_s$ such that
$P_{0,i_1},\dots,P_{0,i_s}$ is a transcendence basis of $\Q(P_0)$ over $\Q$.
Choose an integer $m_0\ge0$ with $q^{m_0}\ge C_f$, so that
$|q^{m_0}P_{0,i}|_q\le1$. Put
$\theta:=(q^{m_0}P_{0,i_1},\dots,q^{m_0}P_{0,i_s})$. So $|\theta|\le1$, and
the coordinates of $\theta$ are algebraically independent over $\Q$. Let
$F_i\in\Z[T,Y]$ be primitive and irreducible, of positive $Y$-degree $h_i$,
with $F_i(\theta,P_{0,i})=0$, and let $\ell_i\in\Z[T]$ be its leading
coefficient. Then $\ell_i(\theta)\ne0$ and $\partial_YF_i(\theta,P_{0,i})\ne0$,
since the discriminant of $F_i$ is a nonzero polynomial in $T$. Apply
Lemma~\ref{p10:lem:10.16} to one equation in
$\wOq_r:=\Cq\langle(T-\theta)/\varpi_r\rangle$, with $G=F_i(T,\cdot)$ and
$Y^0=P_{0,i}$. Here $\varepsilon\le Cr$, because
$F_i(T,P_{0,i})-F_i(\theta,P_{0,i})$ has norm at most $C_f^{\deg F_i}r$. For
small $r$, $\det\mathsf M=\partial_YF_i(T,P_{0,i})$ is a unit of constant
absolute value $|\partial_YF_i(\theta,P_{0,i})|$. This gives
$r_*\in(0,1]$ with $r_*<\min_i|\ell_i(\theta)|$, a constant $C_1'\ge1$, and
$Y^{(0)}_i\in\wOq_{r_*}$ with $F_i(T,Y^{(0)}_i)=0$,
$Y^{(0)}_i(\theta)=P_{0,i}$ and $\|Y^{(0)}_i-P_{0,i}\|_r\le C_1'r$ for all
$r\le r_*$ in $|\Cq^\times|$. On $\Delta_{r_*}$ one has
$|\ell_i(T)-\ell_i(\theta)|\le|T-\theta|<|\ell_i(\theta)|$. So $\ell_i(T)$ is a
unit of $\wOq_{r_*}$. Put $\wcP_0:=(Y^{(0)}_i)_i$.

\begin{lemma}[Branches]\label{p10:lem:10.17}
Let $s\ge1$. There is $C_0$ with the following property. For every $j$ there
is a radius $R_j\in|\Cq^\times|$ with
\begin{gather*}
  \exp(-C_0k^j-1)\le R_j\le\exp(-C_0k^j)\ \text{in general},\\
  \exp(-C_0(j+1)-1)\le R_j\le\exp(-C_0(j+1))\ \text{under (ND$_0$)},
\end{gather*}
such that, with $\wOq:=\Cq\langle(T-\theta)/\varpi_{R_j}\rangle$, there are
$\wcP_0,\dots,\wcP_j\in\wOq^{n}$ with the following properties.
\begin{enumerate}
\item[(B1)$_q$] $\wcP_l(\theta)=P_l$.
\item[(B2)$_q$] $\|\wcP_l-P_l\|\le1$. So $\|\wcP_l\|\le C_f$.
\item[(B3)$_q$] For $l<j$ and $Y_l:=(x_l;\wcP_l,\wcP_{l+1})\in\wOq^{2n+1}$, the
elements $\wcJ(Y_l)$ and $c_b(Y_l)$ (every $b$) are units of $\wOq$, of constant
absolute value $|\wcJ(y_l)|$, $|c_b(y_l)|$ on $\Delta_{R_j}$.
\item[(B4)$_q$] For $l<j$: $G(Y_l)=0$ in $\wOq$ for every $G\in I_{K_0}$. That
is, $Y_l\in\wGbar(\operatorname{Frac}\wOq)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $C_I':=C_f^{g_R(2n)+1}$, $\Lambda_l:=C_I'/\delta_l\ge1$ and
$\Pi_l:=\prod_{i<l}\Lambda_i$. Let $R\le r_*$ be a radius with
\begin{equation}\label{p10:eq:10.17}
  C_1'R\,\Pi_lC_I'C_f^{g_R}<\delta_l^2\quad(0\le l<j),\qquad C_1'R\,\Pi_j\le1.
\end{equation}
Put $\varepsilon_l:=\|\wcP_l-P_l\|_R$. Then $\varepsilon_0\le C_1'R$.

Suppose that $\wcP_0,\dots,\wcP_l\in\wOq^{n}$ are constructed, with $l<j$ and
$\varepsilon_i\le\Pi_i\varepsilon_0\le1$ for $i\le l$. Apply
Lemma~\ref{p10:lem:10.16} in $\wOq$ to $G(Y):=\mathbf R(x_l,\wcP_l;Y)$ and
$Y^0:=P_{l+1}$. The coefficients of $G(Y^0+H)$ are values at
$(x_l,\wcP_l,P_{l+1})$ of polynomials over $\wOzero$ of degree at most $g_R$. So
$C_1:=C_f^{g_R}$ serves. Next
$G(Y^0)=\mathbf R(x_l,\wcP_l;P_{l+1})-\mathbf R(y_l)$, since
$\mathbf R(y_l)=0$ by (V2) and $R_i\in I_{K_0}$. So
$\varepsilon\le C_f^{g_R}\varepsilon_l$. The determinant
$\det\mathsf M=\wcJ(x_l,\wcP_l;P_{l+1})$ differs from $\wcJ(y_l)$ by an element
of norm at most $C_f^{g_R}\varepsilon_l<\delta_l\le|\wcJ(y_l)|$. So it is
$\wcJ(y_l)(1+w)$ with $\|w\|<1$. This is a unit with
$\|(\det\mathsf M)^{-1}\|=|\wcJ(y_l)|^{-1}\le\delta_l^{-1}$, and
Lemma~\ref{p10:lem:10.16} is used with $\delta:=\delta_l$. Finally
$C_I\varepsilon\le C_f^{g_R(2n-1)+g_R}\varepsilon_l<\delta_l^2$ by
\eqref{p10:eq:10.17}. So there is $H$ with
$\mathbf R(x_l,\wcP_l;P_{l+1}+H)=0$. Put $\wcP_{l+1}:=P_{l+1}+H$. Then
$\varepsilon_{l+1}=\|H\|\le C_1^{n-1}C_f^{g_R}\varepsilon_l/\delta_l\le\Lambda_l\varepsilon_l\le\Pi_{l+1}\varepsilon_0\le1$.
The induction runs to $l=j$.

(B1)$_q$. Evaluation at $\theta$ is a homomorphism $\wOq\to\Cq$ of norm at most
$1$. It maps $G(Y^0)$ to $\mathbf R(y_l)-\mathbf R(y_l)=0$. By
Lemma~\ref{p10:lem:10.16}, $H(\theta)=0$.

(B2)$_q$ is $\varepsilon_l\le1$.

(B3)$_q$. One has
$\|\wcJ(Y_l)-\wcJ(y_l)\|\le C_f^{g_R}\max(\varepsilon_l,\varepsilon_{l+1})\le C_f^{g_R}\Lambda_l\Pi_l\varepsilon_0=C_f^{g_R}C_I'\Pi_l\varepsilon_0/\delta_l<\delta_l$
by \eqref{p10:eq:10.17}. So $\wcJ(Y_l)=\wcJ(y_l)(1+w)$ with $\|w\|<1$. The same
holds for the $c_b$.

(B4)$_q$. The homomorphism $\Cq[z,W,Y]/(R_1,\dots,R_n)\to\wOq$ given by $Y_l$
has a prime kernel $\mathfrak p$, since $\wOq$ is an integral domain. By
(B1)$_q$, composing with the evaluation at $\theta$ shows that $\mathfrak p$
is contained in the maximal ideal $\mathfrak m$ of the point $y_l$. At $y_l$
the Jacobian matrix of $(R_1,\dots,R_n)$ has the nonzero minor $\wcJ(y_l)$. So
the local ring $\mathsf A$ of $\wcZ_{\Cq}$ at $y_l$ is regular of dimension $n+1$,
by the Jacobian criterion, hence an integral domain. The variety $\wGbar_{\Cq}$
is integral of dimension $n+1$ by geometric integrality. It contains $y_l$ by
(V2), and it is contained in $\wcZ$. Its prime in $\mathsf A$ has a quotient of
dimension $n+1=\dim\mathsf A$. So it is the zero ideal of $\mathsf A$, the only
minimal prime. Hence $\mathfrak p\supseteq I_{K_0}\cdot\Cq[z,W,Y]/(\mathbf R)$.

\emph{The size of $R$.} By \eqref{p10:eq:10.16},
$\log\Lambda_l\le C+c_3k^l$ and $\log\Pi_l\le Cl+c_3k^l\le Ck^l$. So
\eqref{p10:eq:10.17} holds for $R=\exp(-C_0k^j)$ with $C_0$ large. Under
(ND$_0$) one has $\Lambda_l\le C_I'/\delta_*$ and $\log\Pi_l\le Cl$, and
\eqref{p10:eq:10.17} holds for $R=\exp(-C_0(j+1))$. Condition
\eqref{p10:eq:10.17} is preserved when $R$ decreases. Choose
$R_j\in|\Cq^\times|=q^{\Q}$ in the stated interval.
\end{proof}

If the datum is integral at $q$ ($C_f=1$) and
$|\wcJ(y_l)|_q=|c_b(y_l)|_q=1$ for all $l$, then $\Lambda_l=1$, and the radius
does not depend on $j$. This changes a power of $j$ only, and no exponent.

\subsubsection{Level field, integral elements, sizes, the level datum}\label{p10:sec:10.7.3}
With the branches in hand, the field, the ring and the sizes of the level
datum are defined exactly as at the complex place. Let $\wOq$ be the Tate
algebra of radius $R_j$, and put
$\wLL_j:=\Q(T)(K,\wcP_0,\dots,\wcP_j)\subset\operatorname{Frac}\wOq$.

\begin{lemma}[Level field]\label{p10:lem:10.18}
One has $\mu_j:=[\wLL_j:\Q(T)]\le C_\mu B_j$ with
$C_\mu:=[K:\Q]\prod_ih_i$. For $s=0$: $P_l\in\Qbar^{n}$ for all $l$, and
$[K(P_0,\dots,P_j):\Q]\le C_\mu B_j$ with $C_\mu:=[K(P_0):\Q]$.
\end{lemma}

\begin{proof}
Lemma~\ref{p5:lem:5.4} is a statement about the variety $\wGbar$ and an
arbitrary field $\mathfrak F\supseteq K_0$ of characteristic $0$. It says that
the set of $Y$ in an algebraic closure of $\mathfrak F$ with
$(z_0,w_0,Y)\in\wGbar$ and $\wcJ(z_0,w_0,Y)\ne0$ has at most $t$ elements, each
generating an extension of degree at most $t$. Apply it in an algebraic
closure of $\operatorname{Frac}\wOq$ with $\mathfrak F=\wLL_l$,
$(z_0,w_0)=(x_l,\wcP_l)$ and $Y=\wcP_{l+1}$, using (B3)$_q$ and (B4)$_q$. This
gives $[\wLL_{l+1}:\wLL_l]\le t$. Moreover
$[\Q(T)(K,\wcP_0):\Q(T)]\le[K:\Q]\prod_ih_i$. For $s=0$ one has
$P_0\in\Qbar^{n}$. With $\mathfrak F=K(P_0,\dots,P_l)$ and $Y=P_{l+1}$, (V2)
and (ND)$_q$ give inductively $P_{l+1}\in\Qbar^{n}$ with
$[\mathfrak F(P_{l+1}):\mathfrak F]\le t$.
\end{proof}

Define elements of $\wLL_j\cap\wOq$ exactly as in \S\ref{p5:sec:5.2} and
Lemma~\ref{p5:lem:5.6}. For a number field and a rational map the power of
one integer used over $\Q$ is replaced by $v_{l-1}^{g_z}$, where
$x_{l-1}=u_{l-1}/v_{l-1}$. Put $\mathfrak d^{(0)}_b:=\prod_i\ell_i(T)$ for
every $b$, and $\mathfrak n^{(0)}_i:=\mathfrak d^{(0)}_bY^{(0)}_i$. For
$l\ge1$ put $\mathfrak y:=(x_{l-1};\wcP_{l-1},\wcP_{l,\beta_{<b}})$ and
\[
  H_b:=v_{l-1}^{g_z}\prod_r(\mathfrak d^{(l-1)}_r)^{a_{b,r}}\prod_{r<b}(\mathfrak d^{(l)}_r)^{l_{b,r}},\qquad
  \mathfrak d^{(l)}_b:=H_b\,c_b(\mathfrak y),\qquad
  \mathfrak n^{(l)}_i:=\mathfrak d^{(l)}_bY^{(l)}_i\quad(i\in\beta_b).
\]
Put $\wfA_j:=\Z[T][\wOk;\mathfrak d^{(l)}_b,\mathfrak n^{(l)}_i\ (l\le j)]$ and
$U^\circ_j:=\max(1,(d/\lambda)^j)=N_j^{\max(\lamp-\rhol,0)}$.

\begin{lemma}[Integral elements and sizes]\label{p10:lem:10.19}
\begin{enumerate}
\item[(a)] All $\mathfrak d^{(l)}_b$ and $\mathfrak n^{(l)}_i$ are integral
over $\Z[T]$, and every $\mathfrak d^{(l)}_b$ is a unit of $\wOq$. So
$\wfA_j\subset\wLL_j\cap\wOq$ is integral over $\Z[T]$ and contains $\Z[T]$ and
$\wOk$.
\item[(b)] Let $\chi:\wfA_j\to\C$ be a ring homomorphism, and put
\[
m^{(l)}_b:=\log\max(1,|\chi(\mathfrak d^{(l)}_b)|_\infty,\max_{i\in\beta_b}|\chi(\mathfrak n^{(l)}_i)|_\infty).
\]
Then the recursion \eqref{p5:eq:5.3} holds, and
$m^{(j)}_b\le C_2\varpi_j(U^\circ_j+\log^+|\chi(T)|_\infty)$.
\item[(c)] For $s=0$ the same holds with the numbers $P_l$ in place of the
series, $\Z$ in place of $\Z[T]$, and the embeddings of $K(P_0,\dots,P_j)$ in
$\C$ as $\chi$. So $h(P_{j,i})\le2C_2\varpi_jU^\circ_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proofs of Lemmas~\ref{p5:lem:5.6} and~\ref{p5:lem:5.7} apply word for
word, with the Tate algebra $\wOq$ in place of the ring of germs. The following
list says what those proofs use, and why each item holds here.
\begin{itemize}
\item \emph{Level $0$.} Integrality of $\ell_i(T)Y^{(0)}_i$ and of
$\mathfrak d^{(0)}$, $\mathfrak n^{(0)}_i$ follows from the equation
$F_i(T,Y^{(0)}_i)=0$, which is an identity in $\wOq_{r_*}$, and from the root
bound \eqref{p5:eq:5.2} for an abstract homomorphism $\chi$. The element
$\mathfrak d^{(0)}$ is a unit of $\wOq$ by the construction at level $0$.
\item \emph{Integrality at level $l$.} This uses ring operations in the
commutative domain $\wOq$, the fact that $c_b$ and $c_{i,\kappa}c_b^{\kappa-1}$
have coefficients in $\wOzero\subset\wOk$ with the degrees of
\S\ref{p1:sec:1.5}, the fact that $u_{l-1},v_{l-1}\in\wOk$, and the identity
$E_i(Y_{l-1})=0$ in $\wOq$. That identity is (B4)$_q$, since $E_i\in I_{K_0}$.
Together these give the monic equation \eqref{p5:eq:5.4} in $\wOq$.
\item \emph{Units.} The element $v_{l-1}$ is a nonzero constant. The element
$c_b(\mathfrak y)$ is a unit of $\wOq$ by (B3)$_q$, since $c_b$ does not involve
$Y_{\beta_{\ge b}}$. Induction completes the argument.
\item \emph{Sizes.} The map $\chi$ is a homomorphism of the abstract ring
$\wfA_j$, and its restriction to $\wOk$ is an embedding of $K$ in $\C$. For every
complex embedding $\tau$ one has
$|\tau(u_{l-1})|_\infty,|\tau(v_{l-1})|_\infty\le\exp(Cd^{l-1})$, by
Lemma~\ref{p1:lem:1.1}(b), which is global. The root bound applies to the
monic equation \eqref{p5:eq:5.4}. This gives \eqref{p5:eq:5.3}. The bound
\eqref{p5:eq:5.5} follows from \eqref{p5:eq:5.3} by linear algebra, as in the
proof of Lemma~\ref{p5:lem:5.7}.
\end{itemize}
The analytic realization of $\wfA_j$ does not enter. For $s=0$ one uses (V2)
and (ND)$_q$ in place of (B4)$_q$ and (B3)$_q$, and the $P_l$ are algebraic by
Lemma~\ref{p10:lem:10.18}. For the last inequality, the numbers
$\mathfrak d^{(j)}_b(\cdot)$ and $\mathfrak n^{(j)}_i(\cdot)$ are algebraic
integers all of whose complex conjugates are at most
$\exp(C_2\varpi_jU^\circ_j)$, and $P_{j,i}$ is their quotient.
\end{proof}

The unit of the level datum is
\[
  U_j:=(j+1)\,U^\circ_j\ \text{under (ND$_0$)},\qquad U_j:=\max(N_j,U^\circ_j)\ \text{otherwise}.
\]
So $U_j\le(j+1)N_j^{\upsp}$. Fix $\sigma_*>a$, chosen in
\S\ref{p10:sec:10.7.4}, and put $D_j:=\lfloor N_j^{1/\sigma_*}\rfloor$.

\begin{lemma}[The tower gives a $q$-adic level datum]\label{p10:lem:10.20}
Let $s\ge1$. There are fixed data $\wKq$, with the number field
$K=K_0(\alpha)$, such that for every large $j$ the following is a $q$-adic
level datum: $N=N_j$, $B=B_j$, $\varpi=\varpi_j$, $U=U_j$, $R=R_j$,
$D=D_j$; $\wLL=\wLL_j$, $\wfA=\wfA_j$; $\wcP=\wcP_j$, $P=P_j$,
$\mathfrak n_i=\mathfrak n^{(j)}_i$, $\mathfrak d_i=\mathfrak d^{(j)}_b$
$(i\in\beta_b)$; $x=x_j$; the $Q^{(\ell)}$ of (AUX$_a$)$_q$; and
$\mathfrak c^{(\ell)}:=v_j^\ell\prod_b(\mathfrak d^{(j)}_b)^\ell$.
\end{lemma}

\begin{proof}
(D1)$_q$ follows from Lemmas~\ref{p10:lem:10.17}, \ref{p10:lem:10.18}
and~\ref{p10:lem:10.19}(a), with $K\subset\wLL_j$ and
$\wOk\subset\Cq\subset\wOq$.

(D2)$_q$ follows from (B1)$_q$, (B2)$_q$, $|P_j|\le C_f$ and
Lemma~\ref{p10:lem:10.19}(a).

(D3)$_q$. One has $|x_j|\le1$ for $j\ge j_0$, and
$h(x_j)\le Cd^j\le C\lambda^jU^\circ_j\le C\varpi_jU_j$ by
Lemma~\ref{p1:lem:1.1}(b).

(D4)$_q$. This is (AUX$_a$)$_q$ with $P_j=f(x_j)$ for $j\ge l_0$. For
$\ell_0\le\ell\le D_j$ one has $C_9\ell^a\le C_9D_j^a\le N_j$ and
$\log\|Q^{(\ell)}\|_1\le C_9\ell^a\le\ell N_j/2$ for large $j$, because
$D_j^a\le N_j^{a/\sigma_*}=o(N_j)$.

(D5)$_q$. Expand $Q^{(\ell)}=\sum Q_{\iota,\nu}z^\iota Y^\nu$. Then
\begin{multline*}
  g^{(\ell)}=\sum_{\iota,\nu}Q_{\iota,\nu}v_j^{\ell-\iota}u_j^\iota\\
  \cdot\prod_b\Bigl[(\mathfrak d^{(j)}_b)^{\ell-\sum_{i\in\beta_b}\nu_i}
  \prod_{i\in\beta_b}(\mathfrak n^{(j)}_i)^{\nu_i}\Bigr]\in\wfA_j.
\end{multline*}
By Lemma~\ref{p10:lem:10.19}(b) and Lemma~\ref{p1:lem:1.1}(b), for every
$\chi$,
\[
  \log|\chi(g^{(\ell)})|_\infty\le\ell N_j/2+C\ell d^j+\ell nC_2\varpi_j(U^\circ_j+\log^+|\chi(T)|_\infty)
  \le C_3\ell\varpi_j(U_j+\log^+|\chi(T)|_\infty),
\]
because $N_j\le d^j\le\varpi_jU^\circ_j$. The element $\mathfrak c^{(\ell)}$
is a unit of $\wOq$, since $v_j\ne0$ is a constant, by
Lemma~\ref{p10:lem:10.19}(a).

(D6)$_q$. Let $\mathrm p\in\Delta_{R_j}(\Cq)$ have coordinates in $\Qbar$.
The evaluation $\mathrm{ev}_{\mathrm p}$ maps $\wfA_j$ into $\Qbar$, since
$\wfA_j$ is integral over $\Z[\mathrm p]$ after evaluation. For every embedding
$\tau:\Qbar\to\C$ the map $\tau\circ\mathrm{ev}_{\mathrm p}$ is a ring
homomorphism $\chi$ with $\chi(T)=\tau(\mathrm p)$. So every complex conjugate
of $\mathfrak n^{(j)}_i(\mathrm p)$ and of $\mathfrak d^{(j)}_b(\mathrm p)$ is
at most $\exp(C_2\varpi_j(U^\circ_j+\sum_l\log^+|\tau\mathrm p_l|_\infty))$. At
a finite place $w$ of $\Qbar$, consider the monic characteristic equation of
$\mathfrak n^{(j)}_i$ (of $\mathfrak d^{(j)}_b$) over $\Z[T]$. Its
coefficients have degree at most $\kappa C_2\varpi_j$, by the argument of
Lemma~\ref{p10:lem:ring}(ii) with Lemma~\ref{p10:lem:10.19}(b) in place of
(D5)$_q$. Evaluated at $\mathrm p$, it gives
$|\mathfrak n^{(j)}_i(\mathrm p)|_w\le\max(1,|\mathrm p|_w)^{C_2\varpi_j}$.
Summing over the places gives
$h(\mathfrak n^{(j)}_i(\mathrm p)),h(\mathfrak d^{(j)}_b(\mathrm p))\le C_2\varpi_j(U^\circ_j+2\sum_lh(\mathrm p_l))$.
The height of the quotient is at most the sum.

(D7)$_q$. One has $N_j\ge\log C_f$ for large $j$, and
$N_j\le d^j\le\varpi_jU^\circ_j\le\varpi_jU_j$. Under (ND$_0$),
$\log(1/R_j)\le C_0(j+1)+1\le CU_j$ and $\le CN_j$. Otherwise
$\log(1/R_j)\le C_0k^j+1\le CN_j\le CU_j$.
\end{proof}

\subsubsection{Proof of the Main Theorem at \texorpdfstring{$q$}{q}}\label{p10:sec:10.7.4}
The proof combines the level data with Theorem~\ref{p10:thm:10.3} when the
values have positive transcendence degree, and with
Proposition~\ref{p10:prop:10.4} when they are algebraic.

\begin{proof}[Proof of Theorem~\textup{\ref{p10:thm:10.2}}]
\emph{Case $1\le s\le n-1$.} Assume \eqref{p10:eq:10.2} for $r=s+1$, so that
$r\ge2$. Put $e_s:=\rhof+(s+1)\rhol+\upsp-1$. Fix $\sigma_*>a$ with
$\sigma_*e_s<n-s$. By Lemma~\ref{p10:lem:10.20} and
Theorem~\ref{p10:thm:10.3}, for large $j$,
\[
  D_j^{n+1}N_j\le C_*(D_j\varpi_j)^{s+1}B_jU_j.
\]
Here $D_j\ge N_j^{1/\sigma_*}/2$, $B_j=N_j^{\rhof}$,
$\varpi_j=(j+1)^{q_b}N_j^{\rhol}$ with $q_b$ the number of blocks, and
$U_j\le(j+1)N_j^{\upsp}$. So the quotient of the right side by the left side
is at most $C(j+1)^cN_j^{e_s-(n-s)/\sigma_*}$, which tends to $0$. This is a
contradiction. Hence the transcendence degree is not $s$.

\emph{Case $s=0$.} Assume $a(\rhof+\rhol+\upsilon_{p,1}-1)<n$ and that all
coordinates of $P_0$ are algebraic. By Lemma~\ref{p10:lem:10.18}, $P_j$ is
algebraic and $[K(P_j):\Q]\le C_\mu B_j$. By Lemma~\ref{p10:lem:10.19}(c),
$h(P_{j,i})\le2C_2\varpi_jU^\circ_j$. Take $\sigma_*>a$ with
$\sigma_*(\rhof+\rhol+\upsilon_{p,1}-1)<n$, $D=D_j$, and $Q=Q^{(D)}$ of
(AUX$_a$)$_q$. Apply Proposition~\ref{p10:prop:10.4} with $U^\circ=U^\circ_j$.
Its hypotheses hold: $h(x_j)\le Cd^j\le C\varpi_jU^\circ_j$,
$N_j\le\varpi_jU^\circ_j$, and $\log\|Q\|_1\le DN_j/2$ as in (D4)$_q$. It
gives $c_0D^{n+1}N_j\le C\,B_jD\varpi_jU^\circ_j$. But
$B_j\varpi_jU^\circ_j/(D^{n}N_j)\to0$. This is a contradiction. No branch,
no radius and no use of (ND$_0$) occur in this case.

\emph{Assembly.} Part (b) is the case $s=0$. For part (a), the inequality
\eqref{p10:eq:10.2} for $r\ge2$ implies the hypothesis of (b), since
$\upsilon_{p,1}\le\upsp$ and $\rhol\ge0$. It also implies
\eqref{p10:eq:10.2} for every $r'=s+1$ with $2\le r'\le r$, because the left
side increases with $r$ and the right side decreases. So the transcendence
degree is not in $\{0,\dots,r-1\}$. Part (c) is
Proposition~\ref{p10:prop:10.21}. Part (d) is Proposition~\ref{p10:prop:10.22}
with Theorem~\ref{p4:thm:4.9}.
\end{proof}

Table~\ref{p10:tab:count} sets the quantities of the proof at $q$ beside those
at the complex place (\S\S\ref{p2:sec:2.1}, \ref{p5:sec:5.1},
\ref{p6:sec:6.1}). Every exponent agrees. Only the error terms of the cuts
are fewer at $q$, and they affect no exponent.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{p{3.2cm}p{4.1cm}p{4.3cm}p{2.2cm}}
\hline
quantity & at $\infty$ & at $q$ & same?\\
\hline
analytic scale $\log(1/|x_j|)$ & $\asymp k^j$ & $=G_q k^j+\log|c|_q/(k-1)$ & yes, $N=k^j$\\
gain $-\log|\wph^{(D)}(\theta)|$ & $\asymp D^{n+1}N$ & $\asymp D^{n+1}N$ & yes\\
range of $D$ & $D^a=o(N)$, from the tail of $Q(z,f)$ & $D^a=o(N)$, from $|c_m|_q$ against the tail (\S\ref{p10:sec:10.8}) & yes, same $a$\\
degree of the level field & $B=t_{\mathrm{root}}^j$ & $B=t_{\mathrm{root}}^j$ (algebraic) & yes\\
degree in the level-$0$ data & $D\varpi$, $\varpi\asymp\lambda^j$ & $D\varpi$ (archimedean sizes of the abstract ring) & yes\\
height per unit of degree & $U^\circ=\max(1,(d/\lambda)^j)$ & $U^\circ$ (global) & yes\\
$h(x_j)$ & $d^j$ & $d^j$ (global) & yes\\
Jacobian along the orbit & $\ge\exp(-ck^l)$; bounded below iff (ND$_0$) & $=|c_\psi|_q|x_l|^{m_\psi}$ for large $l$; bounded below iff (ND$_0$) & yes\\
radius of the branches & $\exp(-C(j+1))$ under (ND$_0$); $\exp(-Ck^j)$ otherwise & the same; constant if integral with unit Jacobian & yes (powers of $j$ aside)\\
unit $U$ & $(j+1)U^\circ$ under (ND$_0$); $\max(N,U^\circ)$ otherwise & the same & yes\\
error terms of the cuts & interior terms, comparison of measures & $D\log C_f$ per point only & fewer, no exponent\\
final inequality & $D^{n+1}N\le C(D\varpi)^{s+1}BU$ & the same \eqref{p10:eq:10.3} & yes\\
\hline
\end{tabular}
\caption{The count at $q$ beside the count at $\infty$.}\label{p10:tab:count}
\end{table}

\subsection{The auxiliary polynomials at \texorpdfstring{$q$}{q}}\label{p10:sec:10.8}
The auxiliary polynomials of \S\ref{p4:sec:4.2} are built from the series
alone, with no point. They serve at every place. What has to be checked at $q$
is the two-sided bound for their values along the orbit. It comes from the
first term of the series $Q(z,f(z))$, whose $q$-adic size is bounded below by
a norm argument.

\begin{proposition}[(AUX$_{n+1}$)$_q$]\label{p10:prop:10.21}
Assume \textup{(C)} and \textup{(Ind)}. Let $\alpha\in\Cq$ be such that
$x_l=p^l(\alpha)$ is defined, $x_l\to0$ and $x_l\ne0$, and assume
\textup{(V1)}. Then \textup{(AUX$_{n+1}$)$_q$} holds, with the polynomials
$Q^{(\ell)}$ of Theorem~\ref{p4:thm:4.3}. These polynomials depend neither on
$q$ nor on $\alpha$.
\end{proposition}

\begin{proof}
Let $Q=Q^{(\ell)}\in\Z[z,Y]$ be the polynomial constructed in the proof of
Theorem~\ref{p4:thm:4.3}. The construction uses (C), (Ind),
Lemma~\ref{p4:lem:4.1} and Siegel's lemma, and no point. It gives
$\log\|Q\|_1\le C_9'\ell^{n+1}$ and
$\mathsf R:=Q(z,f(z))=\sum_{i\ge m}c_iz^i$ with $c_i\in K_0$, $c_m\ne0$, and
$\ell^{n+1}/(3\delta_0\,(n+1)!)\le m\le C_Z\ell^{n+1}$ for $\ell\ge\ell_0$. Moreover
$g^\ell q_0^mc_m\in\wOzero$, with $g$, $q_0$ the integers of
Lemma~\ref{p4:lem:4.1}(a). Finally
$|\tau(c_m)|_\infty\le\|Q\|_1C_f'^{\,\ell}R_0^{-m}$ for every complex embedding
$\tau$ of $K_0$, with $C_f'$, $R_0$ as in Lemma~\ref{p4:lem:4.1}(b).

The element $\mathsf A:=g^\ell q_0^mc_m$ is a nonzero element of $\wOzero$.
Let $N_{K_0/\Q}(\mathsf A):=\prod_\sigma\sigma(\mathsf A)$ over the
$\delta_0$ embeddings $\sigma:K_0\to\Qbar\subset\Cq$, one of which is the
fixed embedding. For $\sigma\ne\mathrm{id}$, $\sigma(\mathsf A)$ is an
algebraic integer, so $|\sigma(\mathsf A)|_q\le1$. This holds for every
$\sigma$, including those lying over other places above $q$. Hence
\[
  |\mathsf A|_q\ge|N(\mathsf A)|_q\ge|N(\mathsf A)|_\infty^{-1}=\prod_\tau|\tau(\mathsf A)|_\infty^{-1},
\]
with $\tau$ over the $\delta_0$ complex embeddings, and
$\prod_\tau|\tau(\mathsf A)|_\infty^{-1}\ge\exp(-C_6\ell^{n+1})$. A monomial of
degree at most $\ell$ in $z$, $f$ has $|[z^i]\cdot|_q\le B_q^\ell\rho_q^{-i}$
by \eqref{p10:eq:10.1}, and $Q$ has integer coefficients. Hence
\[
  |c_m|_q\ge|\mathsf A|_q\ge\exp(-C_6\ell^{n+1}),\qquad|c_i|_q\le B_q^\ell\rho_q^{-i}\quad(\text{all }i).
\]
Let $x\in\Cq$ with $\log(1/|x|)>C_7\ell^{n+1}$, where
$C_7:=C_6+\log B_q+(C_Z+1)\log(1/\rho_q)+1$. For $i>m$,
$|c_ix^i|\le B_q^\ell\rho_q^{-m}(|x|/\rho_q)^{i-m}|x|^m<|c_m|\cdot|x|^m$. So
\[
  |\mathsf R(x)|_q=|c_m|_q|x|_q^m,\qquad
  \exp(-C_6\ell^{n+1})|x|^m\le|\mathsf R(x)|_q\le B_q^\ell\rho_q^{-m}|x|^m.
\]
At $x=x_j$ with $j\ge j_0$ one has
$\mathsf R(x_j)=Q(x_j,f(x_j))=Q(x_j,P_j)$, by Lemma~\ref{p10:lem:10.1}(b)
and (V1), and $g_1N_j\le\log(1/|x_j|)\le g_2N_j$. Put
$C_9:=\max(C_9',2C_7/g_1)$ and let $C_9\ell^{n+1}\le N_j$. Then
\[
  -\log|Q(x_j,P_j)|_q\le C_6\ell^{n+1}+C_Z\ell^{n+1}g_2N_j\le C_L\ell^{n+1}N_j,
\]
and
\[
  -\log|Q(x_j,P_j)|_q\ge m\bigl(g_1N_j-\log(1/\rho_q)\bigr)-\ell\log B_q\ge c_0\ell^{n+1}N_j,
\]
with $c_0:=g_1/(6\delta_0\,(n+1)!)$, after enlarging $j_0$, since $m\ge\ell$.
\end{proof}

When the defect vanishes, the range exponent improves from $n+1$ to
$a(\rhog)$, as at the complex place. The lower bound for the first
coefficient now comes from the product formula, with the place $v$ isolated.

\begin{proposition}[(AUX$_a$)$_q$ with $a<n+1$]\label{p10:prop:10.22}
Assume \textup{(Ind)}, the zero estimate (Theorem~\ref{p3:thm:3.1} under
\textup{(C)}), and the datum \textup{(U1)}, \textup{(U2)} of
\S\ref{p1:sec:1.8} with growth exponent $\rhog$ and defect $\kappa\le0$. Let
$v$ be the place of $K_0$ given by $K_0\subset\Cq$, in $S_f$ or not. If
$v\notin S_f$ put $R_v:=1$. Let $\alpha\in\Cq$ be such that $x_l$ is defined,
$x_l\to0$ and $x_l\ne0$, and assume \textup{(V1)}. Then
\textup{(AUX$_a$)$_q$} holds with $a=a(\rhog)=(1+(n+1)\rhog)/(1+\rhog)$, with the
polynomials $Q^{(\ell)}$ of Theorem~\ref{p4:thm:4.6}.
\end{proposition}

\begin{proof}
Steps 1--4 of the proof of Theorem~\ref{p4:thm:4.6} use (U1), (U2), (Ind), the
zero estimate and Lemma~\ref{p4:lem:4.4}. They use neither (U3) nor any point.
They give the following. First, $Q=Q^{(\ell)}\in\Z[z,Y]\setminus\{0\}$ of
degree at most $\ell$ with $\log\|Q\|_1\le C_5\ell^a$ (Step 3). Second,
$\mathsf R=Q(z,f)=\sum_{i\ge m}c_iz^i$ with $c_i\in K_0$, $c_m\ne0$ and
$\ell^{n+1}/(3\delta_0\,(n+1)!)\le m\le C_Z\ell^{n+1}$ (Step 4). Third, for every finite
place $w$ of $K_0$ and every $i$: if $w\in S_f$, then
$\|c_i\|_w\le B_w(i):=\max(1,R_w)^\ell R_w^{-i}\exp(\Gamma_1E(i))$, and if
$w\notin S_f$, then $\|c_i\|_w\le1$. This is (M1) of that proof, with
$E(i)=\ell^{1-\theta_g}(i+\ell)^{\theta_g}$ and $E(m)\le C\ell^a$. Fourth, for
every complex embedding $\tau$,
$|\tau(c_m)|_\infty\le R_\tau^{-m}\|Q\|_1C_\Omega^\ell\exp(\Gamma_3E(m))$
(Step 4, from (M2)).

Apply the product formula of \S\ref{p1:sec:1.1} to $c_m\in K_0^\times$, and
isolate the place $v$. With the sums over all $\delta_0$ embeddings $\tau$, and
$-\delta_0\kappa=\sum_\tau\log R_\tau+\sum_{w\in S_f}\log R_w$, this gives
\begin{align*}
  \log\|c_m\|_v&=-\sum_\tau\log|\tau(c_m)|_\infty-\sum_{w\ne v}\log\|c_m\|_w
  \ge m\Bigl(\sum_\tau\log R_\tau+\sum_{w\in S_f,\,w\ne v}\log R_w\Bigr)-C_8\ell^a\\
  &=-\delta_0\kappa m-m\log R_v-C_8\ell^a\ge-m\log R_v-C_8\ell^a,
\end{align*}
because $\kappa\le0$. For $i>m$ one has
$E(i)\le E(m)+\ell^{1-\theta_g}(i-m)^{\theta_g}\le E(m)+\ell+(i-m)$. So
$\|c_i\|_v\le R_v^{-i}\exp(C_{10}\ell^a+\Gamma_1(i-m))$, and
$\|c_i\|_v\le1$ for $v\notin S_f$. Hence
\[
  \frac{\|c_ix^i\|_v}{\|c_mx^m\|_v}\le\exp\bigl((C_8+C_{10})\ell^a\bigr)\bigl(e^{\Gamma_1}\|x\|_v/R_v\bigr)^{i-m}<1
  \quad\text{if}\quad\log(R_v/\|x\|_v)>(C_8+C_{10})\ell^a+\Gamma_1.
\]
Since $\|x\|_v=|x|_q^{d_v}$, this holds when $\log(1/|x|_q)\ge C\ell^a$. Then
$|\mathsf R(x)|_q=|c_m|_q|x|_q^m$, with
$\bigl|\log|c_m|_q+(m/d_v)\log R_v\bigr|\le C\ell^a$. At $x=x_j$ with
$j\ge j_0$ one has $\mathsf R(x_j)=Q(x_j,P_j)$, by
Lemma~\ref{p10:lem:10.1}(b) and (V1), since $x_j\in D_0$. Moreover
$g_1N_j\le\log(1/|x_j|)\le g_2N_j$. In the range $C_9\ell^a\le N_j$ this
gives
\[
  m\bigl(g_1N_j-|\log R_v|/d_v\bigr)-C\ell^a\le-\log|Q(x_j,P_j)|_q\le m\bigl(g_2N_j+|\log R_v|/d_v\bigr)+C\ell^a.
\]
This is the two-sided bound of (AUX$_a$)$_q$, after enlarging $j_0$ and
$C_9$.
\end{proof}

For $K_0=\Q$ the product formula reduces to the usual one over $\Q$, and
$d_v=1$.

\begin{remark}\label{p10:rem:count}
At any place the value at $x_j$ is the first term $c_mx_j^m$ once
$\log(1/|x_j|)$ exceeds, per unit of index, the logarithm of the ratio of the
bound for the later coefficients to the lower bound for $c_m$ at that place.
The lower bound for $c_m$ at one place is the product formula applied to the
upper bounds at all other places. At $v\mid q$ the other places include the
archimedean ones, where the bound is the Cauchy estimate $R_\tau^{-m}$ on the
complex domains. At an archimedean place they include the primes. In both
cases the total is $e^{\delta_0\kappa m}\exp(C\ell^a)$. The defect $\kappa$ is
the sum over \emph{all} places of $-\log(\text{radius})$, and it does not
single out a place. For $\kappa=0$ the range is $\ell^a\lesssim N$. For
$\kappa>0$ the term $\kappa m\asymp\ell^{n+1}$ forces $\ell^{n+1}\lesssim N$, which is
$a=n+1$. No exponent $a<n+1$ is proved or claimed for a polynomial
$p\ne c\cdot z^k$ over $\Q$, at any place (\S\ref{p11:sec:open}).
\end{remark}

\begin{proof}[Proof of Theorem~\textup{\ref{p10:thm:10.2}(d)}]
For $p=c\cdot z^k$ the datum of Theorem~\ref{p4:thm:4.9}, with $\Omega_\tau$
the discs $|z|<|\tau(c)|^{-1/(k-1)}$ and $R_w=\|c\|_w^{-1/(k-1)}$, has
$\kappa=0$. Apply Proposition~\ref{p10:prop:10.22}. By
Theorem~\ref{p12:thm:A}, (U1) and (U2) hold automatically for polynomial
transports over $c\cdot z^k$, with $\rhog$ the logarithm to base $k$ of the
weighted fiber degree.
\end{proof}

\begin{remark}\label{p10:rem:check-aux}
The following is a numerical check, made in exact rational arithmetic with two
truncations, and it is not used in any proof. For the mixed tower of
\S\ref{p10:sec:10.10} over $p=z^2+z^3$, with $\ell=2$, $q=2,3$ and $\alpha=q$,
one has $v_q(Q(x_j,f(x_j)))=v_q(c_m)+m\,v_q(x_j)$ for $j=0,1,2$ (with
$m=10$). For $f=z+f(z^2)^2/2$, whose coefficients have denominators
$2^{m/4}$, with $\ell=2,3,4$, $q=2$ and $\alpha=2,4,16$, and with $q=3$ and
$\alpha=3$, the same identity holds for $j\le3$, with
$v_2(c_m)=-1,-2,-4<0$.
\end{remark}

\subsection{Triangular root towers over \texorpdfstring{$z^d$}{z\^{}d}}\label{p10:sec:10.9}
The first application is the case of triangular root towers over $z^d$ with
integer coefficients. Here everything is explicit, and the hypotheses can be
stated on the tower itself. Let $K_0=\Q$, $p=z^d$, $d,t\ge2$, $\rho=\log_dt$,
and $f=(f_1,\dots,f_n)\in\Z[[z]]^{n}$. The hypotheses are the following.
\begin{itemize}
\item (Ind).
\item (T1a) $f_i(z)=a_i(z;f_{<i}(z^d))+b_i(z;f_{<i}(z^d))\,f_i(z^d)^{e_i}$, with
$a_i,b_i\in\Z[z][Y_1,\dots,Y_{i-1}]$, $b_i\ne0$, $e_i\ge1$ and
$e_1\cdots e_n\le t$. This is shape (S1) of \S\ref{p5:sec:5.8}.
\item (T1b)$_q$ For all $l\ge0$ and all $i$: $b_i(x_l;f_{<i}(x_{l+1}))\ne0$
in $\Cq$, and $f_i(x_{l+1})\ne0$ in $\Cq$ whenever $e_i\ge2$. Here
$x_l=\alpha^{d^l}$.
\item (T2) The $f_i$ converge on the complex disc $|z|<1$, and
$\log^+\max_{|z|=e^{-\sigma}}|f_i(z)|_\infty\le\Gamma\sigma^{-\rhog}$ for
$0<\sigma\le\sigma_0$. This is an archimedean hypothesis on the series. It
holds automatically with $\rhog$ the logarithm to base $d$ of the total fiber
degree, by Theorem~\ref{p12:thm:A}.
\end{itemize}

\begin{theorem}\label{p10:thm:10.23}
Let $f$ be as above with \textup{(Ind)}, \textup{(T1a)}, and \textup{(T2)}
with growth exponent $\rhog\ge0$. Let $\alpha\in\Qbar\subset\Cq$ with
$0<|\alpha|_q<1$ satisfy \textup{(T1b)$_q$}. Put
$a=(1+(n+1)\rhog)/(1+\rhog)$, and let $1\le r\le n$. If
\[
  a\rho<n+1-r,
\]
then $\trdeg_\Q\Q(f_1(\alpha),\dots,f_n(\alpha))\ge r$, the values being the
sums of the series in $\Cq$. For $\rhog=\rho$ the condition is
$\Phi(n,r,\rho)=(n+1)\rho^2-(n-r)\rho-(n+1-r)<0$.
\end{theorem}

No zero estimate is assumed. It is Theorem~\ref{p3:thm:3.1}, which holds
under (Ind).

\begin{proof}
Apply Theorem~\ref{p10:thm:10.2} with the data of the following table.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{p{2.6cm}p{11.2cm}}
\hline
Theorem~\ref{p10:thm:10.2} & here\\
\hline
$p$, $k$, $d$ & $p=z^d$: $k=d$, $\lamp=1$, $N_j=d^j$\\
(C) & $R_i:=W_i-a_i(z;Y_{<i})-b_i(z;Y_{<i})Y_i^{e_i}\in\Z[z][W,Y]$;
$\wcJ=\prod_i(-e_ib_iY_i^{e_i-1})$, nonzero on the germ ($b_i\ne0$; $z$,
$f(z^d)$ independent, Lemma~\ref{p1:lem:1.2}(a))\\
resolution & blocks $\{1\},\dots,\{n\}$, $c_i:=b_i(z;Y_{<i})$,
$E_i:=c_iX^{e_i}-(W_i-a_i)$; $A=I$, $L$ strictly lower triangular:
$\lambda=1$, $\rhol=0$ ((S1), \S\ref{p5:sec:5.8})\\
$t_{\mathrm{root}}$ & $\le e_1\cdots e_n\le t$: $\rhof\le\rho$\\
$\alpha$, (V)$_q$ & $f\in\Z[[z]]$, $p=z^d$: $\rho_q=1$, $r_0=1$, $D_0$ is the
open unit disc; $0<|\alpha|_q<1$ gives $\alpha\in D_0$, $x_l\ne0$, and
(V)$_q$ with $P_l=f(x_l)$\\
(ND)$_q$ & $\wcJ(y_l)=\prod_i(-e_ib_i(x_l;f_{<i}(x_{l+1}))f_i(x_{l+1})^{e_i-1})$
and $c_i(y_l)=b_i(x_l;f_{<i}(x_{l+1}))$: nonzero exactly under (T1b)$_q$
($e_i\ne0$ in $\Cq$ also when $q\mid e_i$)\\
(AUX$_a$)$_q$ & Proposition~\ref{p10:prop:10.22} with $S_f=\emptyset$,
$\Omega$ the complex unit disc ($R_\infty=1$, $G=\log(1/|z|)$),
(U2) $=$ (T2): $\kappa=0$, $a=(1+(n+1)\rhog)/(1+\rhog)$\\
\eqref{p10:eq:10.2} & $\lamp=1$, $\rhol=0$: $\upsp=\upsilon_{p,1}=1$.
\eqref{p10:eq:10.2} and the hypothesis of (b) read $a\rhof<n+1-r$, implied by
$a\rho<n+1-r$\\
\hline
\end{tabular}
\end{center}
\end{proof}

The treatment of $e_i$-th roots when $q\mid e_i$ is contained in
Lemma~\ref{p10:lem:10.16}: $|e_i|_q$ is a factor of $|\wcJ(y_l)|_q$. In the
level datum of this case $U=N_j$, and $R=\exp(-C_0N_j)$ in general.

\subsection{Applications}\label{p10:sec:10.10}
In every statement of this subsection, $q$ is an arbitrary prime and
$K_0=\Q$. The values are the sums of the series in $\Cq$, or the values
(V)$_q$. ``Independent'' means algebraically independent over $\Q$. We say
that (ND)$_q$ is automatic when it holds at every algebraic $\alpha$ in the
stated disc. The inequalities are those of \S\ref{p6:sec:6.1} and
\S\ref{p8:sec:8.0}. The tables of \S\ref{p8:sec:8.0}--\S\ref{p8:sec:8.6}
apply unchanged at every finite place.

\subsubsection{Forward towers}\label{p10:sec:10.10.1}

\begin{theorem}\label{p10:thm:10.24}
Let $p\in\Q[z]$ with $\ord_0p=k\ge2$ and $\deg p=d$. Let
$F=(F_1,\dots,F_n)\in\Q[[z]]^{n}$ have positive radius and satisfy (Ind) and
$F(p(z))=\Psi(z;F(z))$, with
$\Psi_i=\sum_\nu n_{i,\nu}(z)Y^\nu/(q_\Psi\Delta(z)^{e_\Psi})$, where
$n_{i,\nu},\Delta\in\Z[z]$, $\Delta(0)\ne0$, of total degree $t\ge1$ in $Y$.
Put $\rho:=\log_kt$. Let $\alpha\in\Qbar\cap D_0$, $\alpha\ne0$, with
$\Delta(p^l(\alpha))\ne0$ for all $l\ge0$. If
$(n+1)(r\rho+\max(\lamp-\rho,0)-1)<n+1-r$, then $\trdeg_\Q\Q(F(\alpha))\ge r$ in
$\Cq$.
\end{theorem}

\begin{proof}
This is shape (S2) of \S\ref{p5:sec:5.8}. Condition (C) holds with
$R_i:=q_\Psi\Delta^{e_\Psi}Y_i-\sum n_{i,\nu}W^\nu$, and
$\wcJ=(q_\Psi\Delta^{e_\Psi})^{n}$. There is one block, with
$c_1=q_\Psi\Delta^{e_\Psi}$, degree matrix $A=(t)$ and $\lambda=t$. Moreover
$t_{\mathrm{root}}=1$. Condition (V)$_q$ holds because $\alpha\in D_0$, and
$x_l\ne0$ by Lemma~\ref{p10:lem:10.1}(a). Condition (ND)$_q$ is
$\Delta(x_l)\ne0$, and (ND$_0$) holds since $\Delta(0)\ne0$. One has $a=n+1$ by
Proposition~\ref{p10:prop:10.21}. With
$\upsp=\upsilon_{p,1}=\max(\lamp-\rho,0)$, the inequality
\eqref{p10:eq:10.2} and the hypothesis of (b) are the stated inequality.
\end{proof}

Condition (ND)$_q$ is automatic when $\Delta$ is constant, and in general for
large $l$. Theorem~\ref{p10:thm:10.24} is Corollary~\ref{p6:cor:6.5} at $q$,
with the same inequality.

\subsubsection{The H\'enon tower}\label{p10:sec:10.10.2}
Let $F=z+F(p(z))^2+F(p(p(z)))$ with $F(0)=0$, and put $f_1=F$, $f_2=F\circ p$.
Then $F\in z\Z_{\ge0}[[z]]$.

\begin{theorem}\label{p10:thm:10.25}
\begin{enumerate}
\item[(a)] Let $p=z^d$ with $d\ge2$, and let $\alpha\in\Qbar$ with
$0<|\alpha|_q<1$. Then at least one of $F(\alpha)$, $F(\alpha^d)\in\Cq$ is
transcendental. For $d\ge4$ they are independent.
\item[(b)] Let $p=z^k+z^d$ with $d>k\ge2$, and let $\alpha\in\Qbar$ with
$0<|\alpha|_q<1$. At least one of $F(\alpha)$, $F(p(\alpha))$ is
transcendental if $d^3<k^5$. They are independent if $8d^3<k^4$.
\end{enumerate}
\end{theorem}

\begin{proof}
The series have integer coefficients, and $p\in\Z[z]$ has $c=1$. So
$\rho_q=1$, $r_0=1$, and $D_0$ is the open unit disc. Condition (C) holds with
$R_1=W_1-z-Y_2-Y_1^2$ and $R_2=W_2-Y_1$, and $\wcJ=-1$. There is one block, with
$c_1=1$, $\lambda=2$ and $t_{\mathrm{root}}=1$ (\S\ref{p8:sec:8.3}). Condition
(ND)$_q$ holds at every point, and (ND$_0$) holds. Condition (Ind) is
\S\ref{p7:sec:5.6} for $z^d$, and Remark~\ref{p8:rem:6.5} in
\S\ref{p8:sec:8.6} for $z^k+z^d$.

(a) Condition (AUX$_a$)$_q$ holds with $a=(1+3x)/(1+x)$, where $x=\log_d2$.
This is Proposition~\ref{p10:prop:10.22} with $S_f=\emptyset$ and the growth
exponent $x$ (Lemma~\ref{p7:lem:H4.1} and Theorem~\ref{p12:thm:A}). One has
$\upsp=1-x$, and \eqref{p10:eq:10.2} reads $a(r-1)x<3-r$. This is true for
$r=1$. For $r=2$ it is $3x^2<1$, that is, $d\ge4$.

(b) Here $a=3$ and $\upsp=\lamp-x$ with $x=\log_k2$. The inequality reads
$3((r-1)x+\lamp-1)<3-r$.
\end{proof}

Condition (ND)$_q$ is automatic. The thresholds are those of
Theorems~\ref{p8:thm:8.4} and~\ref{p8:thm:8.8}.

\subsubsection{The M\"obius fiber with its jets}\label{p10:sec:10.10.3}
Let $d\ge2$, $U=\sum_{i\ge0}z^{d^i}$ and $\delta=z\,d/dz$. Let
$K_c\in\Z[[z,c]]$ be the series without constant term with
$K_c\,(1+K_c(z^d))=U+c$. Put $X_{a,i}:=\delta^a\partial_c^iK_c|_{c=0}\in\Z[[z]]$,
$K=X_{0,0}$ and $K^{(i)}=X_{0,i}$ (\S\ref{p7:sec:7.5.4a}). At the complex
place the values of this tower need conditions on the orbit. At $q$ the
following lemma removes them.

\begin{lemma}\label{p10:lem:10.26}
For every $x\in\Cq$ with $0<|x|_q<1$ one has
$|U(x)|_q=|K(x)|_q=|x|_q$ and $|1+K(x^d)|_q=1$.
\end{lemma}

\begin{proof}
One has $U\in z+z^2\Z[[z]]$, and $K=U/(1+K(z^d))\in z+z^2\Z[[z]]$ because
$K\in z\Z[[z]]$. A series $z+\sum_{i\ge2}c_iz^i$ over $\Z$ has absolute value
$|x|$ at $x$. Finally $|K(x^d)|<1$.
\end{proof}

\begin{theorem}\label{p10:thm:10.27}
Let $q$ be a prime, $d\ge2$, $\alpha\in\Qbar$ with $0<|\alpha|_q<1$, and
$m,k\ge0$. Then the $(m+1)(k+2)$ numbers $\delta^aU(\alpha)$ and
$\delta^aK^{(i)}(\alpha)$ $(a\le m,\ i\le k)$ of $\Cq$ are algebraically
independent over $\Q$. No further condition on $\alpha$ is needed, since
(ND)$_q$ is automatic.
\end{theorem}

\begin{proof}
Take the tower of Theorem~\ref{p8:thm:8.2}. It has $n=(m+1)(k+2)$, with
coordinates $U_a=\delta^aU$ and $X_j$, $j\in\{0,\dots,m\}\times\{0,\dots,k\}$.
It is a triangular rational transport over $p=z^d$ with
$U_a=z+d^aY_{U_a}$, $X_j=P_j/Q_j$, $Q_j=(1+Y_0)^{|j|+1}$ and $P_j$ over $\Z$,
every $Y_i$-degree being equal to $1$ (proof of Theorem~\ref{p8:thm:8.2}). So
$t_{\mathrm{root}}=1$ and $\lambda=1$ (\S\ref{p8:sec:8.2}, triangular rational
fibers), and $\rhof=\rhol=0$. The leading coefficients are $c_{U_a}=-d^a$,
$c_0=W_0$ and $c_j=d^{a_j}(z+Y_{U_0})(1+Y_0)^{|j|-1}$, and $\wcJ$ is their
product up to sign. Condition (Ind) is \S\ref{p7:sec:5.4}. All series lie in
$\Z[[z]]$. So $D_0$ is the open unit disc, and (V)$_q$ holds with
$P_l=f(x_l)$.

For (ND)$_q$: at $y_l$ the leading coefficients are $-d^a$, $K(x_l)$ and
$d^{a_j}U(x_l)(1+K(x_{l+1}))^{|j|-1}$. Their absolute values are $|d|^a$,
$|x_l|$ and $|d|^{a_j}|x_l|$, by Lemma~\ref{p10:lem:10.26}. None is $0$, since
$d\ne0$ in $\Cq$ also when $q\mid d$. One has $a=n+1$ by
Proposition~\ref{p10:prop:10.21}. Since $\lamp=1$ and $\rhol=0$, one has
$\upsp=\upsilon_{p,1}=1$. Here (ND$_0$) fails, because
$c_0(y_\infty)=K(0)=0$, but it is not needed. The inequalities read
$(n+1)\cdot0<n+1-r$, which is true for every $r\le n$.
\end{proof}

So the complex result, full independence for every $d$
(Theorem~\ref{p8:thm:8.2}), holds $q$-adically at every algebraic $\alpha$
with $0<|\alpha|_q<1$. The complex conditions that $U(\alpha^{d^l})\ne0$ and
that $K$ be holomorphic at $\alpha^{d^l}$ have no counterpart at $q$.

\begin{remark}\label{p10:rem:check-mobius}
As a numerical check, not used in any proof:
$v_q(K(x_l))=v_q(U(x_l))=v_q(x_l)$ and $v_q(1+K(x_{l+1}))=0$ for
$d=2,3,4,6$, $q=2,3,5$ and $l\le2$.
\end{remark}

\subsubsection{The mixed tower}\label{p10:sec:10.10.4}
Let $A=z-1+B(p(z))+A(p(z))^4$ and $B=A(p(z))^2$ with $A(0)=B(0)=1$. Then
$A-1,B-1\in z\Z_{\ge0}[[z]]$. The tower has root degree $2$ and size factor
$2$ (\S\S\ref{p8:sec:8.4}, \ref{p8:sec:8.6}).

\begin{theorem}\label{p10:thm:10.28}
Let $\alpha\in\Qbar$ with $0<|\alpha|_q<1$.
\begin{enumerate}
\item[(a)] Let $p=z^d$. If $d\ge3$, at least one of $A(\alpha)$,
$A(\alpha^d)\in\Cq$ is transcendental. If $d\ge12$ they are independent.
\item[(b)] Let $p=z^k+z^d$ with $d>k\ge2$. At least one of $A(\alpha)$,
$A(p(\alpha))$ is transcendental if $8d^3<k^5$. They are independent if
$64d^3<k^4$.
\end{enumerate}
\end{theorem}

\begin{proof}
The stable disc $D_0$ is the open unit disc, since the coefficients are
integers and $c=1$. Condition (C) holds with $\wGbar=\wcZ$,
$t_{\mathrm{root}}=2$, one block with $c_1=1$, $\lambda=2$ and $\wcJ=-2Y_1$
(\S\S\ref{p8:sec:8.4}, \ref{p8:sec:8.6}). For (ND)$_q$: $\wcJ(y_l)=-2A(x_{l+1})$,
and $|A(x)-1|_q\le|x|_q<1$ gives $|A(x)|_q=1$. So $|\wcJ(y_l)|_q=|2|_q\ne0$ for
every $l$, at every $\alpha$. Condition (ND$_0$) holds, since
$\wcJ(y_\infty)=-2$. Condition (Ind) is \S\ref{p7:sec:7.5.7}, and
Proposition~\ref{p8:prop:6.3} in \S\ref{p8:sec:8.6}.

(a) Condition (AUX$_a$)$_q$ holds with $a=(1+6x)/(1+2x)$, where $x=\log_d2$,
by Proposition~\ref{p10:prop:10.22} with $S_f=\emptyset$ and growth exponent
$2x$. One has $\upsp=1-x$. The inequality reads $arx<3-r$, as in
Theorem~\ref{p8:thm:8.5}.

(b) Here $a=3$ and $\upsp=\lamp-x$ with $x=\log_k2$. The inequality reads
$3(rx+\lamp-1)<3-r$, as in Theorem~\ref{p8:thm:8.7}.

Finally $\Q(A(\alpha),B(\alpha))=\Q(A(\alpha),A(p(\alpha))^2)$.
\end{proof}

Condition (ND)$_q$ is automatic. At the complex place it is the condition
$A(p^l(\alpha))\ne0$ for $l\ge1$. Part (b) concerns a tower over a map
$p\ne c\cdot z^k$.

\begin{remark}\label{p10:rem:check-mixed}
As a numerical check, not used in any proof: $v_q(A(x_l))=0$ for $p=z^2$,
$z^3$, $z^2+z^3$ and $q=2,3$.
\end{remark}

\subsubsection{Root towers: \texorpdfstring{$U$}{U}, \texorpdfstring{$W$}{W}, \texorpdfstring{$V_i$}{V\_i}, mixed jets, and jets of \texorpdfstring{$G$}{G}}\label{p10:sec:10.10.5}
The towers and their data are as in \S\ref{p8:sec:8.1}. All series lie in
$\Z[[z]]$. Condition (Ind) is \S\S\ref{p7:sec:5.1}, \ref{p7:sec:5.3},
\ref{p7:sec:5.5}, and (T2) with $\rhog=\rho$ is \S\ref{p8:sec:8.1}(iii).

\begin{lemma}\label{p10:lem:10.29}
For every prime $q$, all $d,t\ge2$ and every $x\in\Cq$ with $0<|x|_q<1$, one
has $|W(x)|_q=|x|_q$ and $|G(x)|_q=|x|_q$. So (T1b)$_q$, which is (ND)$_q$,
holds for the towers $\mathfrak T(m,I)$ of \S\ref{p8:sec:8.1} and for the
jets of $G$ at every $\alpha\in\Qbar\subset\Cq$ with $0<|\alpha|_q<1$.
\end{lemma}

\begin{proof}
One has $W=U+W(z^d)^t$ with $U=z+z^d+\cdots$ and $W(0)=0$. So
$W\in z+z^2\Z[[z]]$. Likewise $G=z+G(z^d)^t\in z+z^2\Z[[z]]$. A series
$z+\sum_{i\ge2}c_iz^i$ with $c_i\in\Z$ has absolute value $|x|$ at $x$. By
\S\ref{p8:sec:8.1}(ii),(iv) the conditions of (T1b)$_q$ are
$W(x_{l+1})\ne0$, respectively $G(x_{l+1})\ne0$. Indeed, at $W$ the triple is
$(z+Y_{U_0},1,t)$. Every other $b$ is a nonzero integer times
$W(x_{l+1})^{t-1}$, respectively $d^itG(x_{l+1})^{t-1}$ for the jets, and
$e=t$ at $G$. These numbers are nonzero also when $q\mid dt$.
\end{proof}

\begin{remark}\label{p10:rem:check-G}
As a numerical check, not used in any proof, $v_q(G(q^{d^l}))=d^l$, computed
with two truncations.
\end{remark}

\begin{theorem}\label{p10:thm:10.30}
Let $q$ be a prime, $d,t\ge2$, $\rho=\log_dt$, and
$\alpha\in\Qbar\subset\Cq$ with $0<|\alpha|_q<1$. The statements (a), (b),
(c), (d) of Theorem~\ref{p8:thm:8.1} hold for the $q$-adic values, with no
condition on $\alpha$ beyond $0<|\alpha|_q<1$. In particular the following
hold.
\begin{itemize}
\item If $\Phi(k+2,r,\rho)<0$, then
$\trdeg_\Q\Q(U(\alpha),W(\alpha),V_1(\alpha),\dots,V_k(\alpha))\ge r$.
\item If $\Phi(k,r,\rho)<0$, then
$\trdeg_\Q\Q(G(\alpha),\delta G(\alpha),\dots,\delta^{k-1}G(\alpha))\ge r$.
\item At $d=t=2$, $\trdeg_\Q\Q(G(\alpha),\dots,\delta^{k-1}G(\alpha))\ge\lfloor(k-1)/2\rfloor$
for $k\ge3$.
\item If $d>t^{\sqrt{n+1}}$, all the $n$ values are algebraically independent
in $\Cq$.
\end{itemize}
\end{theorem}

\begin{proof}
Parts (a), (b) and (d) follow from Theorem~\ref{p10:thm:10.23} with
$\rhog=\rho$, Lemma~\ref{p10:lem:10.29}, and the data of \S\ref{p8:sec:8.1}
(shape, integrality, growth, (Ind)). Part (c) follows from
Theorem~\ref{p10:thm:10.2}(a)--(c) for the root tower $U_0,\dots,U_m$ with
all $e_i=1$. Here $t_{\mathrm{root}}=1$, $\lambda=1$ and $a=n+1$, and (ND)$_q$ is
$d^a\ne0$. The inequality is $(n+1)\cdot0<n+1-r$ for every $r$.
\end{proof}

The mixed jets $\mathfrak T(m,I)$ and part (c) are instances of
Theorems~\ref{p10:thm:10.23} and~\ref{p10:thm:10.2}, with the data of
\S\ref{p8:sec:8.1}.

\emph{Natural points.} Take $\alpha=q$. Then $|\alpha|_q=1/q$. The complex
series diverge at $q$, so only the $q$-adic theorem applies, and it concerns
numbers of $\Z_q$. For instance $G(q),\delta G(q),\ldots\in q\Z_q$. Take
$\alpha=1/b$ with $b\ge2$ an integer. Then $|\alpha|_q\ge1$ for every $q$, and
only the complex theorem applies. Take $\alpha=a/b\in\Q$ with $q\mid a$,
$q\nmid b$ and $0<|a|<|b|$. Then $\alpha$ lies in the complex disc and in the
$q$-adic disc, exactly for the primes $q$ dividing its numerator. A statement
at $q$ and the statement at $\infty$ for the same $\alpha$ concern different
numbers, the sums of one series at two places. Neither implies the other, and
no relation between the fields they generate is asserted.

\subsubsection{M\"obius fibers over \texorpdfstring{$U$}{U}, with poles on the orbit}\label{p10:sec:10.10.6}
For a general M\"obius fiber the orbit may meet poles. At $q$ the values are
then defined in $\PP^1(\Cq)$ by the backward recursion, and a M\"obius change
of the fiber coordinate moves the poles off the orbit.

\begin{proposition}\label{p10:prop:10.31}
Let $d\ge2$ and $U=\sum z^{d^i}$. Let
$\mathbf M=\begin{pmatrix}A&B\\C&E\end{pmatrix}\in M_2(\Z[z,T])$ with
$\Delta=AE-BC\ne0$. Here $A$, $B$ are entries of $\mathbf M$, not the
numerator and denominator of $p$. Let $Y\in\Q[[z]]$ have positive radius and
satisfy $Y\,(C\,Y(z^d)+E)=A\,Y(z^d)+B$, the entries being taken at
$(z,U(z))$. Let $\alpha\in\Qbar$ with $0<|\alpha|_q<1$, and
$x_l=\alpha^{d^l}$. Assume
\begin{itemize}
\item[(H1)] $z$, $U$, $Y$ are algebraically independent;
\item[(H3)$_q$] $\Delta(x_l,U(x_l))\ne0$ in $\Cq$ for all $l\ge0$.
\end{itemize}
Define $Y_l\in\PP^1(\Cq)$ by $Y_l:=Y(x_l)$ for $l\ge l_0$ and
$[Y_l:1]=\mathbf M(x_l,U(x_l))\cdot[Y_{l+1}:1]$ for $l<l_0$, and assume
\begin{itemize}
\item[(H2)$_q$] $Y_0\ne\infty$.
\end{itemize}
Then $U(\alpha)$ and $Y_0\in\Cq$ are algebraically independent over $\Q$.
\end{proposition}

\begin{proof}
\emph{The tower.} Take $f_1=U$ and $f_2=Y$. This is a rational transport with
$t_{\mathrm{root}}=1$, since $Y_2$ is a M\"obius function of $W_2$ over
$\Q(z,W_1)$ with determinant $\Delta\ne0$. The blocks are $\{1\}$, $\{2\}$,
with $\lambda=1$, $\wcJ=A-C\,W_2$, $c_2=C\,W_2-A$ and $c_1=1$, the entries being
taken at $(z,W_1)$ (\S\ref{p8:sec:8.2}, triangular rational fibers). By
(H3)$_q$ the recursion for $l<l_0$ is given by invertible matrices. So
$Y_l\in\PP^1(\Cq)$ is defined, and the same recursion holds for $l\ge l_0$ by
Lemma~\ref{p10:lem:10.1}(b).

\emph{Poles.} The set
$\mathsf S:=\{Y(0)\}\cup\{Y_l:l\ge0,\ Y_l\ne\infty\}\subset\Cq$ consists of
the terms and the limit of a convergent sequence, since $Y_l=Y(x_l)\to Y(0)$
as $x_l\to0$. Some integer $c$ lies outside $\mathsf S$. To see this, if
$|Y(0)|>1$ take $\varepsilon:=1$. Otherwise fix an integer $c_0\ne Y(0)$, an
integer $M$ with $q^{-M}<|c_0-Y(0)|$, and put $\varepsilon:=|c_0-Y(0)|$. In
both cases infinitely many integers $c$ have $|c-Y(0)|\ge\varepsilon$. In the
first case all integers do. In the second case all $c\equiv c_0\bmod q^M$ do,
since then $|c-Y(0)|=|c_0-Y(0)|$. Only finitely many elements of $\mathsf S$
lie at distance at least $\varepsilon$ from $Y(0)$. So one of these integers
is not in $\mathsf S$.

Put $Y':=1/(Y-c)\in\Q[[z]]$, which is possible since $Y(0)\ne c$, and
$Y'_l:=1/(Y_l-c)\in\Cq$. These are finite for all $l$, and $Y'_l=0$ where
$Y_l=\infty$. Let $S=\begin{pmatrix}0&1\\1&-c\end{pmatrix}$, so that
$[Y':1]=S\cdot[Y:1]$, and $\mathbf M':=S\,\mathbf M\operatorname{adj}(S)\in
M_2(\Z[z,T])$. Then $\det\mathbf M'=\Delta$, and $Y'$ satisfies the M\"obius
equation with $\mathbf M'$. The denominator series $C'Y'(z^d)+E'$ is not zero,
since otherwise the numerator would vanish too, against $\Delta\ne0$. One has
$Y'_l=Y'(x_l)$ for large $l$, the recursion holds with $\mathbf M'$,
$\Q(U(\alpha),Y'_0)=\Q(U(\alpha),Y_0)$, and $z$, $U$, $Y'$ are independent. So
we may assume that all $Y_l$ are finite.

\emph{(V)$_q$ and (ND)$_q$.} Put $P_l:=(U(x_l),Y_l)$. At $y_l$ the equation
$R_2=W_2(C\,Y_2+E)-(A\,Y_2+B)=0$ holds. If $e:=C\,Y_{l+1}+E$ vanished, then
$A\,Y_{l+1}+B=0$ too, against $\Delta(x_l,U(x_l))\ne0$. So $e\ne0$, and $y_l$
lies on the graph of the transport, hence in $\wGbar$. The argument of
\S\ref{p10:sec:10.1.2} applies verbatim although the entries of $\mathbf M$
depend on $W_1$, because $R_1=W_1-z-Y_1$ makes $\wcZ\cap\{C\,Y_2+E\ne0\}$ the
graph of $(W_1,W_2)$ over the open set of $(z,Y_1,Y_2)$. Finally
$e\,(A-C\,Y_l)=A\,e-C\,(A\,Y_{l+1}+B)=\Delta(x_l,U(x_l))\ne0$ gives
$\wcJ(y_l)\ne0$ and $c_2(y_l)\ne0$.

\emph{The inequality.} One has $a=3$ by Proposition~\ref{p10:prop:10.21},
$\rhof=\rhol=0$ and $\upsp=1$. The inequality is $3\cdot0<3-2$.
\end{proof}

For $K$ one has $\mathbf M=\begin{pmatrix}0&T\\1&1\end{pmatrix}$ and
$\Delta=-U$, and (H3)$_q$, (H2)$_q$ hold at every $\alpha$ by
Lemma~\ref{p10:lem:10.26}. The complex statement is
Proposition~\ref{p8:prop:8.2a}.

\subsubsection{Summary}\label{p10:sec:10.10.7}
Table~\ref{p10:tab:summary} collects the applications at $q$. In each row the
inequality is the same as at the complex place.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{p{3.1cm}p{1.6cm}p{2.6cm}p{2.7cm}p{3.6cm}}
\hline
tower & $p$ & (ND)$_q$ & at $\infty$ the condition on $\alpha$ is & $q$-adic result (same inequality)\\
\hline
root towers $U$, $W$, $V_i$, mixed jets; jets of $G$ & $z^d$ & automatic & $\alpha$ real, or nonvanishing & Theorem~\ref{p10:thm:10.30}\\
forward tower, leading coefficient $\Delta$ & any polynomial $p$ & $\Delta(x_l)\ne0$; automatic for $\Delta$ constant & the same & Theorem~\ref{p10:thm:10.24}\\
H\'enon & $z^d$ & automatic & none & $r=1$ for $d\ge2$, $r=2$ for $d\ge4$\\
H\'enon & $z^k+z^d$ & automatic & none & $r=1$ for $d^3<k^5$, $r=2$ for $8d^3<k^4$\\
M\"obius fiber $K$ with jets & $z^d$ & automatic & $U(x_l)\ne0$, $K$ holomorphic at $x_l$ & all $(m+1)(\nu+2)$ values independent, every $d$\\
mixed $A$, $B$ & $z^d$ & automatic & $A(x_l)\ne0$ & $r=1$ for $d\ge3$, $r=2$ for $d\ge12$\\
mixed $A$, $B$ & $z^k+z^d$ & automatic & $A(x_l)\ne0$ & $r=1$ for $8d^3<k^5$, $r=2$ for $64d^3<k^4$\\
M\"obius fiber over $U$, general $\mathbf M$ & $z^d$ & $\Delta(x_l,U(x_l))\ne0$, $Y_0\ne\infty$ & the same & $U(\alpha)$, $Y(\alpha)$ independent\\
\hline
\end{tabular}
\caption{The applications at a finite place $q$. In this table $k$ is the local degree of $p$, and in the row of the M\"obius fiber we write $\nu$ for the number $k$ of Theorem~\ref{p10:thm:10.27}.}\label{p10:tab:summary}
\end{table}

\subsection{Scope}\label{p10:sec:10.11}
This section, like \S\S\ref{p1:sec:1.1}--\ref{p6:sec:6.1}, is written over a
number field $K_0$ with a fixed embedding $K_0\subset\Cq$, that is, a place
$v$ above $q$, and for a rational map $p$ with a superattracting fixed point
at $0$.

\begin{remark}\label{p10:rem:scope}
Theorem~\ref{p10:thm:10.2}, Theorem~\ref{p10:thm:10.3} with
Proposition~\ref{p10:prop:10.4}, the level data (Lemmas~\ref{p10:lem:10.1}
and~\ref{p10:lem:10.15}--\ref{p10:lem:10.20}) and
Propositions~\ref{p10:prop:10.21} and~\ref{p10:prop:10.22} are proved in this
generality. For $K_0=\Q$ and a polynomial $p$ the arguments simplify. The
general case needs more than a change of letters at four places only.
\begin{enumerate}
\item In Lemma~\ref{p10:lem:10.1}: the stable disc with the term $r_B$, the
equality $|p|_{r_1}=|c|\cdot r_1^k$ for the Taylor series of a rational $p$,
and the summation of the doubly infinite family in (b).
\item In \S\ref{p10:sec:10.7}: $\wOzero$ in place of $\Z$ as coefficient ring
of the $R_i$, $\wcJ$ and $c_b$, all of absolute value at most $1$, and the
elements $u_l$, $v_l$ of Lemma~\ref{p1:lem:1.1}(b) in
Lemmas~\ref{p10:lem:10.19} and~\ref{p10:lem:10.20}, as in
Lemmas~\ref{p5:lem:5.6} and~\ref{p5:lem:5.8}.
\item In Proposition~\ref{p10:prop:10.21}: the lower bound
$|\mathsf A|_q\ge|N_{K_0/\Q}(\mathsf A)|_q$ for $\mathsf A\in\wOzero$.
\item In Proposition~\ref{p10:prop:10.22}: the product formula over $K_0$ with
the place $v$ isolated, and $\|\cdot\|_v=|\cdot|_q^{d_v}$.
\end{enumerate}
The interface theorem at $q$ (\S\S\ref{p10:sec:10.2}--\ref{p10:sec:10.6}) is
stated for an arbitrary number field $K\subset\Cq$ and auxiliary polynomials
over $\Z$, and nothing changes there. The applications of
\S\ref{p10:sec:10.10} are stated over $\Q$.
\end{remark}

\begin{remark}\label{p10:rem:not-claimed}
The following are not claimed. First, that the inequality is best possible at
$q$. This is part of the first problem of \S\ref{p11:sec:open} and of the
question of sharpness at $\infty$. Second, any exponent $a<n+1$ for a
polynomial $p\ne c\cdot z^k$. Third, any relation between the $q$-adic and
the complex values at one $\alpha$, or any statement combining places.
Fourth, the existence of values (V)$_q$ for $\alpha$ outside the stable disc
$D_0$ when the correspondence is not a rational transport with nonvanishing
denominators along the orbit. There (V)$_q$ is a hypothesis. Finally, for
$\rhog=0$ Theorem~\ref{p10:thm:10.23} is vacuous, because a bounded power
series with integer coefficients is a polynomial, against (Ind).
\end{remark}
\section{Open problems}\label{p11:sec:open}\label{sec:open}

We list the questions left open by the results of this paper. None of them is used in any proof.

\begin{problem}[The Siegel exponent for $\lamp>1$]\label{p11:prob:1}
For a polynomial $p\neq c\,z^k$ over $\Q$, the defect of every datum with $\Omega$ inside the filled Julia set $K_p$ and with $R_q\le r_q(p)$ at every prime is positive (Corollary~\ref{p4:cor:4.12}), and the exponent proved is $a=n+1$ (Theorem~\ref{p4:thm:4.3}). It is not known whether (AUX$_a$) holds with some $a<n+1$ for such $p$, with auxiliary polynomials that are not built from the Taylor coefficients at $0$. The question is open at the complex place and at every finite place. Whether the inequality of the general theorem is best possible, at the complex place or at a finite place, is part of the same question. One may also ask whether a uniform zero estimate along the fibers $p^{-J}(0)$, bounding the sum of the orders of vanishing by $CL^{n+1}$ uniformly in $J$, would give, for $r=1$ and root towers over a monic integer polynomial $p$, the condition $a_*\rho<(n+1)(2-\lamp)-1$ with $a_*=n+1-n/(\lamp+\rhog)$, in place of $(n+1)\rho<(n+1)(2-\lamp)-1$. This implication is not proved in this paper.
\end{problem}

\begin{problem}[Algebraic zeros of $W$ and $G$ for small $d$]\label{p11:prob:2}
Let $W=U+W(z^d)^t$ and $G=z+G(z^d)^t$, and $\rho=\log_dt$. Does $W$ have an algebraic zero $\alpha$ with $0<|\alpha|<1$ when $3\rho^2\ge1$, and does $G$ have one when $2\rho^2\ge1$? The first case is $d=t=2$. For $3\rho^2<1$, respectively $2\rho^2<1$, there is no such zero (Theorem~\ref{p9:thm:A4}).
\end{problem}

\begin{problem}[The H\'enon tower for $d=2,3$]\label{p11:prob:3}
Let $F=z+F(z^d)^2+F(z^{d^2})$. Are $F(\alpha)$ and $F(\alpha^d)$ algebraically independent for $d=2$ and $d=3$? Theorem~\ref{p8:thm:8.4} gives one transcendental value for $d=2,3$ and independence for $d\ge4$.
\end{problem}

\begin{problem}[Form conditions for the remaining signatures]\label{p11:prob:4}
Find explicit form conditions for dihedral structures with $N\le2t$, for polyhedral structures and for nonisotrivial Latt\`es structures. For these only the form condition of Proposition~\ref{p7:prop:2.8}(d)(ii) is proved, and no instance with a solution outside the base is known.
\end{problem}

\begin{problem}[A bound on the iterate in the pair theorem]\label{p11:prob:5}
Find a bound on the iterate $J$ in Theorem~\ref{p7:thm:2.13}, so that the criterion for towers becomes a finite check for all rational fibers.
\end{problem}

\begin{problem}[Resonant jets]\label{p11:prob:6}
Decide the independence of mixed jets when one direction is resonant, and of jets with resonance in the parameter direction. Decide whether the case of transcendence degree $3$ in Remark~\ref{p7:rem:4.8} occurs.
\end{problem}

\begin{problem}[The constant of the zero estimate]\label{p11:prob:7}
Theorem~\ref{p3:thm:3.1} gives $\ord_0P(z,f)\le C_Z\ell^{n+1}$ with a constant $C_Z$ of tower-exponential size, defined in the proof in terms of invariants of the correspondence. Over $z^d$ the constant is explicit in three cases (Section~\ref{p3:sec:3.9}): one function given by a rational transport regular at $0$, with the constant $dt$ for $G=z+G(z^d)^t$, which is the least valid for every degree and is attained in degree $1$, two functions, and polynomial or rational transports with $(n-2)\rho_1<1$. Determine the size of $C_Z$ for correspondences over a rational map $p\ne cz^k$, for forward towers and their mixtures with root towers, and for transports over $z^d$ with $(n-2)\rho_1\ge1$. Determine the sharp constant for $n\ge2$. The sharp constant depends on the coordinates. The functions $f_1=G$ and $f_2=\delta G+G^2$ form a polynomial transport over $z^d$ with (Ind), since $(z,f_1,f_2)$ is the image of the jets $(z,G,\delta G)$ under the automorphism $W_2\mapsto W_2+W_1^2$. In total degree $1$ the largest order along $(z,f_1,f_2)$ is $dt$, because $\delta G$ has no term $z^2$. In total degree $2$ the polynomial $dtW_1-(W_2-W_1^2)-(dt-1)z$ has order $d^2t+dt-d$, which exceeds $8dt$ for $d\ge8$. So the sharp constant is not the value in degree $1$ in general. The exponent $n+1$ cannot be lowered. Indeed the polynomials of total degree at most $\ell$ in $n+1$ variables form a space of dimension $\binom{\ell+n+1}{n+1}$, so by linear algebra some nonzero one vanishes at $0$ along $(z,f)$ to order at least $\binom{\ell+n+1}{n+1}-1$.
\end{problem}

\begin{problem}[A single base above the threshold]\label{p11:prob:8}
Let $G=z+G(z^d)^t$ with $2\rho^2>1$, for instance $(d,t)=(2,2)$ or $(7,4)$. Is $G(1/b)$ irrational for some integer $b\ge2$? Theorem~\ref{intro:thm:heights} shows that the integers $b$ for which $G(1/b)$ has an algebraic approximation of bounded degree and small height are sparse. It says nothing about a single base.
\end{problem}

Several limits of scope are not problems of the same kind, and they are listed here. Condition (Ind) for root towers and M\"obius fibers over a transformation $p$ other than $z^d$ is a hypothesis in Corollary~\ref{p6:cor:6.3} and in Example~\ref{p12:ex:C.2}. It is proved over $p=z^k+z^d$ only for the two towers of Section~\ref{p8:sec:8.6}. The independence results of Sections~\ref{p7:sec:7} and~\ref{p7:sec:7.5}, the results of Sections~\ref{p8:sec:8} and~\ref{p9:sec:9}, and the applications in Section~\ref{p10:sec:10} are not stated for number-field coefficients. The existence of values (V)$_q$ outside the stable disc, for correspondences that are not rational transports, is a hypothesis of Theorem~\ref{p10:thm:10.2}. No relation is asserted between the values of one series at different places.

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}